%% file: paper.tex
\documentclass[10pt,a4paper,oneside]{report}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,enumitem,microtype}
\usepackage[a4paper,margin=21mm,headheight=13pt,headsep=5mm,footskip=11mm]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{navy}{HTML}{173F59}
\usepackage[pdfencoding=auto,psdextra,colorlinks,allcolors=navy,bookmarksdepth=2]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Small Mahler measures and the sharp Schinzel--Zassenhaus bound},
 pdfauthor={Stefan Ringer},pdfsubject={Number theory},pdfcreator={}}
\pdftrailerid{}
\allowdisplaybreaks[2]
\renewcommand{\thechapter}{\Roman{chapter}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}
\newtheorem{mainresult}{Theorem}

\numberwithin{equation}{section}
\makeatletter
\renewcommand{\@makechapterhead}[1]{%
 {\parindent\z@\raggedright\normalfont\Large\bfseries
 \thechapter.\enspace #1\par\nobreak\vskip 1.2ex}}
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
 {-2.6ex plus -.6ex minus -.2ex}{1.2ex plus .15ex}{\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
 {-2ex plus -.4ex minus -.2ex}{.85ex plus .15ex}{\normalfont\normalsize\bfseries}}
\renewcommand{\l@chapter}[2]{\par\addvspace{.5ex}\noindent
 \begingroup\def\numberline##1{\makebox[2.8em][l]{##1.}}%
 #1\nobreak\enspace\dotfill\nobreak\enspace #2\par\endgroup}
\newcommand{\contentshere}{\@starttoc{toc}}
\let\savedbib\thebibliography
\renewcommand{\thebibliography}[1]{\begingroup\let\chapter\section
 \renewcommand{\bibname}{References for Chapter \thechapter}%
 \let\@mkboth\@gobbletwo\small\savedbib{#1}\setlength{\itemsep}{.25ex}}
\let\savedendbib\endthebibliography
\renewcommand{\endthebibliography}{\savedendbib\endgroup}
\makeatother
\newcommand{\route}[1]{\hyperref[ch:#1]{Chapter~#1}}
\newcommand{\topic}[1]{\section*{#1}\addcontentsline{toc}{section}{#1}}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[0]{Small Mahler measures and the sharp Schinzel--Zassenhaus bound}{title}
\begin{center}
 {\Large\bfseries Small Mahler measures\\[3pt] and the sharp Schinzel--Zassenhaus bound\par}
 \vspace{1.8ex}
 {\large\scshape Stefan Ringer\par}
 \vspace{.8ex}
 22 December 2026
\end{center}
\medskip
\begin{list}{}{\leftmargin=6mm\rightmargin=6mm\listparindent=1em}
\item\small\noindent\textsc{Abstract.}\enspace\input{abstract}
\end{list}
\medskip
\begin{center}\large\bfseries Contents\end{center}
\contentshere
\medskip
\noindent\textit{Reading guide.}
For the sharp house constant start with \hyperref[hs:ord:upper]{Theorem~\ref*{hs:ord:upper}};
for the dimension bound see \hyperref[dim:dim40]{Theorem~\ref*{dim:dim40}}.
The quadratic bound is \hyperref[hs:rel:main]{Theorem~\ref*{hs:rel:main}};
the first three values outside reciprocal units are in
\hyperref[nonrec:minima]{Theorem~\ref*{nonrec:minima}}.
\par\smallskip
\begingroup\small
\noindent\begin{tabular}{@{}ll@{\qquad}ll@{}}
A & \hyperref[hs:rel:main]{Relative moments} &
 B & \hyperref[hs:ord:upper]{House}, \hyperref[hs:rec:main]{reciprocal case}, \hyperref[thm:salem-minimum]{Salem minimum}\\
C & \hyperref[dim:dim40]{Dimension}, \hyperref[dim:nrec]{nonreciprocal case} &
 D & \hyperref[thm:flammang-completion]{Trinomials}, \hyperref[lem:irreducible-finiteness]{first accumulation}\\
E & \hyperref[completion:main]{Completion}, \hyperref[completion:power-transfer]{local test} &
 F & \hyperref[counting:count]{All polynomials}, \hyperref[completion:asym]{regular thresholds}, \hyperref[exp:count]{expanding case}\\
G & \multicolumn{3}{l}{\hyperref[ht:main]{Relative degree}, \hyperref[ht:ranks]{Sylow ranks}, \hyperref[ht:absbound]{abelian subfields}, \hyperref[rad:sol]{radicals}}\\

 & \multicolumn{3}{l}{\hyperref[sa48:first]{Length-six Salem minima}, \hyperref[salpower:main]{powers of Salem numbers}, \hyperref[rad:power]{power substitutions and Perron numbers}}\\[-1pt]
\end{tabular}\par
\endgroup
\vfill
{\small\noindent\input{note}\par}
\clearpage
\phantomsection
\addcontentsline{toc}{chapter}{Introduction and main results}
\markboth{Introduction and main results}{}
\input{introduction}
\input{chapters}

\end{document}

%% file: abstract.tex
For every nonzero algebraic integer of infinite order, degree $d$ and
house $H$, we prove Boyd's conjecture (B) on the sharp Schinzel--Zassenhaus bound
$d\log H\ge(3/2)\log\theta_0$, where $\theta_0$ is the least Pisot number.
Equality holds precisely for the minimal polynomials $X^{3g}+\epsilon X^{2g}-\epsilon$,
$g\ge1$, $\epsilon=\pm1$. In several variables, irreducible integer
Laurent polynomials of Newton dimension $n\ge2$ satisfy
$\log M\gg1$ and $M\gg n^{1/4}/\sqrt{\log(2n)}$.

A single multiplier of measure one gives short multiples of every
member of a coprime tuple, with a length bound depending only on
the joint height and tuple size. This controls successive accumulation
points of nonreciprocal irreducible measures. For primitive irreducible
nonreciprocal $P\in\mathbb Z[X]$ with $P(0)\ne0$, completion to signed
trinomials below $7710970/5579403$ gives an explicit classification
below $M(1+X+Y)$.

For every nonzero algebraic number of infinite order we obtain the
all-place bound $d h_2>0.428448647$, also valid for $d h_p$ when
$2\le p\le\infty$. For units the degree over the maximal abelian
extension of the rationals suffices. For nontorsion numbers expressible
by radicals, bounded measure leaves only finitely many minimal
polynomials up to power substitution.

At each fixed measure bound $B\ge1$, the number of nonzero integer
polynomials of degree at most $d$ is $\exp(\Theta_B(\sqrt d))$.
The irreducible nonreciprocal count is polynomially bounded, with a
rational leading coefficient at regular thresholds whenever nonempty.
For each fixed measure $>1$ attained by a monic integer polynomial,
the logarithmic count in exact degree $d$ is asymptotic to
$\sqrt{105\zeta(3)d}/\pi$ in the monic class. Expanding monic integer polynomials with
constant term $\pm2$ have count asymptotic to $10d^3/9$ through degree $d$.

Outside the reciprocal units we determine the first three values of
$d h_2$ and the minimum of $d h_p$ for $1\le p\le9/2$: the minimizer
changes from a cubic to a quintic family at $p=2.85171526\ldots$.
Among Salem numbers Lehmer's number uniquely minimizes $d h_p$ for
$p\ge7/4$ and is the smallest through degree $130$. All Salem numbers
through degree $1400$ exceed $1.0428$. The sharp house bound, the
explicit moment and Salem bounds and the trinomial classification
use computer-assisted proofs.

%% file: note.tex
This paper was prepared with substantial assistance from AI systems, including
Claude (Anthropic) and GPT (OpenAI), in developing proofs, writing and checking
code, and drafting the text. The author takes responsibility for the content.

%% file: introduction.tex
\topic{A cubic and two different minima}
The reciprocal of the least Pisot number is the real zero of
$X^3+X^2-1$. The other two zeros are complex conjugates of modulus
$\sqrt{\theta_0}$, where $\theta_0=1.324717957\ldots$ solves
$\theta_0^3=\theta_0+1$. Replacing $X$ by $X^g$ divides all logarithmic
moduli by $g$ and repeats each of them $g$ times. Thus the Mahler
measure stays fixed, as does the product of the degree and the
logarithm of the largest modulus. The latter product is
$\tfrac32\log\theta_0$. We show that no nonzero algebraic integer of
infinite order has a smaller product. This gives the sharp constant in
Boyd's conjecture (B) on the Schinzel--Zassenhaus problem.

Power substitution can make the degree arbitrarily large at fixed
measure. Two other notions of size behave differently. For irreducible
integer Laurent polynomials, bounded measure forces bounded Newton
dimension, and in dimension at least two there is an absolute gap above
one (Theorem~C). For \emph{all} nonzero integer polynomials of degree at
most $d$ and measure at most a fixed $B\ge1$, the logarithm of the count
has order $\sqrt d$ (Theorem~F). For nontorsion numbers expressible by
radicals, all minimal polynomials at bounded measure come from a finite
list by power substitution (Theorem~G).

Inverting these zeros preserves the measure but doubles that product.
It leaves every absolute logarithmic moment unchanged.
Write $H(x)=\max_\sigma|\sigma x|$ for the house, $d=[\mathbb Q(x):\mathbb Q]$
and $h$ for absolute logarithmic Weil height. If $x\ne0$ belongs to a
number field $K$, set
\[
 h_p(x)=\left(\sum_{w}\sum_{v\mid w}
  \frac{[K_v:\mathbb Q_w]}{[K:\mathbb Q]}\,|\log|x|_v|^p\right)^{1/p},
 \qquad m_p(x)=d h_p(x).
\]
Absolute values extend the ordinary ones on $\mathbb Q$, and $h_\infty$
is the supremum. The product formula gives $m_1=2d h=2\log M(x)$,
where $M(x)$ is the Mahler measure of the primitive minimal polynomial.
For units the finite places disappear. In particular,
\[
 m_2(x)^2=d\sum_\sigma\log^2|\sigma x|,\qquad
 h_\infty(x)=\log\max\{H(x),H(x^{-1})\}.
\]

\begin{mainresult}[$L^p$ Lehmer, including $p=2$]
For every nonzero algebraic number $x$ of infinite order,
\[
 \boxed{\quad d h_2(x)>0.428448647.\quad}
\]
The same bound holds for $d h_p(x)$ for every $2\le p\le\infty$.
For units both bounds hold with $d$ replaced by
$R=[E(x):E]$, where $E=\mathbb Q^{\rm ab}B$, $B/\mathbb Q$ is Galois
and totally real, and $2$ splits completely in each of its finite
subextensions. In particular $E=\mathbb Q^{\rm ab}$ is allowed.
Moreover
\[
 R h_\infty(x)>\log\frac{\sqrt{17}-1}{2}.
\]
Without total reality, retaining the splitting assumption, the unit
bound for $R h_p$, $2\le p\le\infty$, is
$\sqrt{7\zeta(3)\log4/(10\pi^2)}>0.3437$.
\end{mainresult}

The change of degree does not change the average defining $h_p$.
Earlier absolute bounds for the quadratic problem of Fili and Miner include
$\sqrt{(\log 2)/5}$ (\href{https://doi.org/10.5281/zenodo.24143384}{Zenodo 24143384}),
$\sqrt2/(3+\sqrt2)$ (\href{https://doi.org/10.5281/zenodo.25185433}{Huang})
and $\sqrt{2/19}$ (\href{https://hexagonmath.org/2612.03175v1}{Ma Yicen}).
Here both the constant and the degree in the unit bound matter.
For example, in a field of degree $D$ the Euclidean norm of the vector
of logarithms of a nontorsion unit, one entry per embedding, exceeds
$0.428448647/\sqrt D$.
For nonunits a single finite place above
a prime $q$, of ramification index $e$ and residue degree $f$ in
$\mathbb Q(x)$, with $|x|_v\ne1$, gives
$d h_p\ge(d/e)^{1-1/p}f^{1/p}\log q\ge\log 2$.
For units, monotonicity of probability norms reduces the range
$p\ge2$ to one exponent.

\paragraph{Where the second moment enters.}
The capacity argument of \route{II} bounds the logarithmic capacity
of a union of $n$ radial segments with logarithmic lengths $\ell_i$.
With $S=\sum\ell_i$ and $C=7\zeta(3)/\pi^2$ it gives
\[
 n\sum_i\ell_i^2\ \ge\ S^2+4C(\log4-S+n\log\operatorname{cap}K).
\]
In \route{III} two distinct polynomials congruent modulo four yield
an integral, nonrational square-root series. A nonzero Hankel
determinant has nonzero integral norm. Taking norms before passing to
the limit gives a nonnegative \emph{average} of the logarithmic
capacities; individual terms may be negative. For $n=2R$ the
average of $S$ vanishes and that of $\sum\ell_i^2$ is at most
$20(Rh_2)^2/R$. Dropping $S^2$ proves the last bound in A.

For the sharper constant, complex conjugation is central on the base.
The nonsymmetric case admits a direct height estimate. In the
symmetric case a shorter segment on the same ray can be removed.
Pairing the remaining lengths and using the dual capacity functional
reduces the comparison to
\[
 2\beta U+b\ \le\ R h_2\sqrt U+o(1),\qquad
 \beta,b>0,\qquad 8\beta b>(0.428448647)^2.
\]
The left side is one global tangent bound, certified with rational
endpoints. Minimizing $(2\beta U+b)/\sqrt U$ gives
the second-moment bound in A. A separate tangent argument gives
the stronger symmetric-house bound. In particular,
the loss in passing to the first moment is explicit:
$2(Rh)(Rh_\infty)\ge(Rh_2)^2$. A lower bound for the second moment
alone does not settle the classical Lehmer problem.

\begin{mainresult}[The ordinary house and the Salem minimum]
For every nonzero algebraic integer $x$ of infinite order,
\[
 d\log H(x)\ge\tfrac32\log\theta_0=0.421799361\ldots .
\]
The minimal polynomials attaining equality are precisely
$X^{3g}+\epsilon X^{2g}-\epsilon$ with $g\ge1$ and $\epsilon=\pm1$.
They are the only ones with $d\log H\le0.4218$.
For reciprocal units $d\log H>0.450$; if no conjugate lies on the
unit circle, then $d\log H>0.5681$ and $m_2>0.540$.

For Salem numbers $\tau$ and $7/4\le p\le\infty$,
\[
 m_p(\tau)\ge 2^{1/p}10^{1-1/p}\log\lambda,
 \qquad\text{with equality precisely at }\tau=\lambda ,
\]
where $\lambda=1.176280818\ldots$ is Lehmer's number.
\end{mainresult}

For the first assertion the reciprocal case is already excluded by A.
For the other case, compare a polynomial with its reversal at their
first coefficient discrepancy and again at twice that index. The
remaining possibilities force the cubic from the opening example.
The stronger reciprocal estimates instead use cuts adapted to both
ends of a Laurent expansion (\route{III}). There is also an algorithmic
consequence of the counting method: for each $d\ge2$, \route{V} computes
the minimum house and all minimizers among nonreciprocal algebraic
integers of degree $d$ in polynomially many bit operations in $d$.
For odd $d$ this is the unrestricted minimum.

For a Salem number just two logarithms are nonzero, so
$m_p(\tau)=2^{1/p}d^{1-1/p}\log\tau$. At $p=2$ the minimum is
$\sqrt{20}\log\lambda=0.726085314\ldots$. For $d>10$ the ratio to the
value at $\lambda$ increases with $p$, which explains the role of
$7/4$. The trace-field argument in \route{II} also shows that
$\lambda$ is the least Salem number through degree $130$ and that all
Salem numbers through degree $1400$ exceed $1.0428$. The respective
cutoffs rise to $148$ and $1642$ under the generalized Riemann
hypothesis for the Dedekind zeta functions of the trace fields.

\paragraph{A change of minimizer outside the reciprocal units.}
On the class in A with reciprocal units removed, the first three distinct
values of $m_2$ are
\[
 \tfrac3{\sqrt2}\log\theta_0=0.59651437761\ldots,\qquad
 0.61386091796\ldots,\qquad 0.64572539611\ldots .
\]
Their respective minimal polynomials, up to reversal and sign, are
$Q_j(\pm X^g)$, $g\ge1$, where
\[
 Q_3=X^3-X-1,\qquad Q_5=(X^7+X^2+1)/\Phi_3,\qquad
 Q_9=(X^{11}+X^4+1)/\Phi_3 .
\]
Every other value exceeds $0.6461$. For $1\le p\le9/2$ the minimum
switches from the cubic family to the quintic family at a unique
$2.8517152602<p_*<2.8517152603$, with both families at equality there.
The classification in D reduces this to trinomials. Four roots near the
unit circle supply the variance needed to exclude large exponents
(\route{II}). The unrestricted sharp quadratic minimum remains open.

\topic{How many variables can small measure support?}
For a nonzero integral Laurent polynomial $F$ let
$m(F)=\int\log|F|$ on the unit torus with Haar probability and
$M(F)=\exp m(F)$. Its Newton dimension $n$ is the affine dimension of
its support. For instance $1+X^aY^b$ has dimension one. Monomial
translation and passage to the lattice generated by support
differences leave $M$ unchanged. Write $F^*(X)=F(X^{-1})$; reciprocity
means association with $F^*$ over the rational Laurent ring.

\begin{mainresult}[Dimension]
If $F$ is irreducible over $\mathbb Q$ and $n\ge2$, then
\[
 \log M(F)\gg1,\qquad n\ll M(F)^4(1+\log M(F))^2,\qquad
 M(F)\gg\frac{n^{1/4}}{\sqrt{\log(2n)}} .
\]
For nonreciprocal $F$ of positive dimension, $M(F)^4>1+n/2$.
\end{mainresult}

Thus a fixed measure bound controls the Newton dimension, as asked by
Boyd (see Amoroso in \route{I}). Irreducibility is essential: $\prod_{i=1}^n(1-X_i)$ has measure one.
In the opposite direction the irreducible sum $1+X_1+\cdots+X_n$
has measure at most $\sqrt{n+1}$ by Parseval. The rank-one reciprocal
case is precisely where one cannot use a second direction.

\paragraph{The determinant estimate.}
For a direction $u$ and support width $w_u$, charge a Fourier
frequency $\nu$ the cost $|u(\nu)|/w_u$. The key step of \route{I}
is to majorize $f=\log|F|$ by a function $g$ with
\[
 \sum_\nu\frac{|u(\nu)|}{w_u}|\widehat g(\nu)|^2
       +\int(g-f)\ll m(F).
\]
The majorant removes the singularities at the zeros without charging
the full energy of $f$. The lower estimate uses integrality of a
mixed resultant; the upper estimate controls a block Toeplitz
determinant by varying its positive matrix symbol. Comparing the
result along a nested sequence of faces gives C. An intermediate
geometric conclusion applies even to products: a rational linear
image of the Newton polytope is a zonotope with dimension loss at most
$O(T^2\exp(100\sqrt{1+\log T}))$ for $T=M(F)$.

\topic{From a reversal quotient to a short multiple}
\begin{mainresult}[Trinomials and accumulation]
Put $\gamma=M(1+X+Y)=1.381356444\ldots$. A primitive irreducible
nonreciprocal $P\in\mathbb Z[X]$ with $P(0)\ne0$ and
$M(P)<7710970/5579403$ becomes a trinomial with coefficients $\pm1$
after multiplication by a product of cyclotomic polynomials, possibly
empty. For $M(P)<\gamma$ the following three families exhaust
the possibilities up to sign, reversal and signed power substitution.
\end{mainresult}

As a consequence we recover the known first accumulation point $\gamma$
of the distinct measures in this class. In fact it is the only
accumulation point below $7710970/5579403$. In Newton dimension at least
two, the same threshold leaves only the nonreciprocal irreducibles
$1\pm X^u\pm X^v$ with $u,v$ independent, up to Laurent units. Thus
$\gamma$ is an isolated minimum in that class (\route{V}).

In one variable and in the strict range $M<\gamma$ the list is particularly short.
Up to sign and reversal the polynomials are $Q(\pm X^g)$, $g\ge1$.
For coprime $a,b$ with $b>2a>0$, Voutier's comparison applied to the
completion gives precisely
\[
 \begin{array}{ll}
 (X^b+X^a+1)/(X^2+X+1), &3\mid a+b,\\
 X^b-X^a+1, & b\text{ odd},\quad 3\nmid a+b,\\
 X^b-X^a-1, & b\text{ even},\quad 3\nmid a+b .
 \end{array}
\]
For products the extra reciprocal factor matters. Indeed the same
first accumulation point for all nonreciprocal polynomials is
equivalent to finiteness of the irreducible reciprocal measures in
$(1,C]$ for every $1<C<\gamma/\theta_0$ (\route{II}).

\begin{mainresult}[Simultaneous completion]
Let $P_1,\ldots,P_s$, $s\ge2$, be nonzero integral Laurent polynomials
with no common nonunit factor over $\mathbb Q$. If
\[
 \exp\int\log\left(\sum_i|P_i|^2\right)^{1/2}\le T ,
\]
one integral Laurent polynomial $C$ of measure one satisfies
$\sum_i L(CP_i)\ll_{T,s}1$, where $L$ is the sum of absolute
coefficients. The bound is independent of all degrees and the
number of variables.
\end{mainresult}

Apply E to $(P,P^*)$. On the torus the two moduli coincide, so the
joint height is exactly $\sqrt2 M(P)$. If $\gcd(P,P^*)=1$, one gets a
bounded-length multiple at every fixed threshold. The proof uses
entropy to make a convolution error strictly smaller than one in each
coordinate; integrality then turns approximation into an identity.
In \route{IV} the measures from this coprime class in dimension at
least $r$ form a closed set $\mathcal S_r$ with
$\mathcal S_r'\subseteq\mathcal S_{r+1}$. The same assertions hold
for the irreducible nonreciprocal class. Each bounded window has only
finitely many nonempty derived levels. Globally, however, no level
is empty. For either spectrum $E$ at $r=1$ its $j$th derived set satisfies
\[
 (j+1)^{1/4}\ll\min E^{(j)}\le\sqrt{2j+2}\qquad(j\ge1).
\]
Thus one can follow the successive minima beyond the first limit point.
The same bounds hold, with a width-dependent constant, for primitive
irreducibles admitting a direction of bounded positive width on their
support lattice, even without the nonreciprocity assumption.

For a primitive irreducible noncyclotomic $P=\sum_{i=0}^d p_i X^i$,
$d>0$, $p_0\ne0$, the existence of uniformly short cyclotomic
completions on a family is equivalent to a finite recurrence test:
there must be a nonzero integer vector of uniformly bounded $\ell^1$
norm solving
\[
 \sum_{i=0}^d p_i v_{j-i}=0,\qquad d\le j<3d,\qquad v\in\mathbb Z^{3d}.
\]
The equivalence also holds for reciprocal families, where E cannot
be applied to the reversal pair.

In fact, at $M(P)\le T$ the size of the entries can be discarded.
A nonzero rational solution supported on at most $s$ indices gives
an integral solution of norm at most $(2M(P))^{C(s)}$. Even one
solution modulo $p^e$ suffices if $p\nmid p_0p_d$, the solution is
nonzero modulo $p$, its support modulo $p^e$ has size at most $s$,
and $p^e>D(T,s)$. The resulting integral solution need not lift the
given one. For Lehmer's polynomial the least support is nine over
each of $\mathbb F_2$ and $\mathbb F_3$, and a vector with nine entries
$\pm1$ works over $\mathbb Z$. The open step for a general reciprocal
family is to produce the sparse solutions.

\topic{Three counts at the same threshold}
\begin{mainresult}[Counting]
Let $N(d,B)$ count all nonzero integer polynomials of degree at most
$d$ with $M\le B$. For every fixed $B\ge1$,
\[
 \log N(d,B)\asymp_B\sqrt d.
\]
For every sequence $b_d\ge0$ tending to zero,
\[
 \log N(d,e^{b_d})=\left(\frac{\sqrt{105\zeta(3)}}{\pi}+o(1)\right)\sqrt d.
\]
For fixed $B>1$, the primitive irreducible nonreciprocal count with
nonzero constant term and positive leading coefficient is
$O_B(d^{\lceil 2B^4-2\rceil-1})$. Outside the closed countable set
$\mathcal S_1$ every nonempty such count has the form
$c d^r+O_B(d^{r-1}\log(2d))$ with $c$ positive rational and $r$ a
positive integer.
\end{mainresult}

Already products of subsets of the first $\lfloor\sqrt d\rfloor$
cyclotomic polynomials give the lower order of growth. For the upper
bound, reflect the exterior roots into the disk. The quotient between
the original and reflected products has constant boundary modulus.
It controls the error of predicting the next power sum from its
predecessors. Newton's identities put the admissible next values on a
lattice; most predictions therefore cost no new choice (\route{V}).
For the asymptotic formula \route{IV} instead counts specializations
of finitely many short polynomials.

The constant in the shrinking window reappears when we fix the
measure \emph{exactly}. For any $\eta>1$ realized by a monic integer
polynomial, the number $N_\eta(d)$ of monic integer polynomials of
exact degree $d$ and measure $\eta$ satisfies
\[
 \log N_\eta(d)\sim\frac{\sqrt{105\zeta(3)}}{\pi}\sqrt d .
\]
This remains true if zero roots are forbidden (\route{VII}).

At $B=2$ the general irreducible nonreciprocal upper bound is $O(d^{29})$;
for units a variance estimate improves this to $O(d^{27})$.
With at most eight terms, the count of representatives with nonzero
constant term is $\asymp d^5$. The same order holds for their distinct
normalized irreducible nonreciprocal factors of degree at most $d$,
even if the representative has unrestricted degree. For a Salem
polynomial of coefficient length six, the ratio of its degree to the
degree of its Salem number is at most $18/5$, with two equality cases;
the number is at least $(17/6)^{5/306}>1.017$ (\route{VI}).

In fact the only Salem numbers at most $6/5$ represented at length six
are $\lambda$ and the degree-$18$ number $1.18836814\ldots$, with
$15$ and $4$ representatives respectively, using the enumeration of
McKee and Smyth. The latter is the least of cyclotomic shortness
exactly six. Raising a Salem number $\tau$ to a power is quite different
from substituting $X^n$ in a polynomial. If \emph{any} nonzero integral
polynomial of length $K$ vanishes at $\tau^n$, then
$\log n\ll K\log K\log\log(3K)$, uniformly in $\tau$ (\route{VI}).

Another count at measure two is exact to leading order.
Let $E(d)$ count monic integer polynomials of degree $d$ with constant
term $\pm2$ and every root outside the unit circle. Then
\[
 d^2\ll E(d)\ll d^2\log\log(3d),\qquad
 \sum_{d\le D}E(d)=\tfrac{10}{9}D^3+O(D^2\log(2D)).
\]
Here the decisive object is a positive measure of mass three on
roots of unity with integral Fourier coefficients. The error constant
is ineffective because the reduction uses compactness. The corresponding
summatory constant for affine classes of two-digit attractors is
$5/9$, distinct from the constant $5/8$ obtained by identifying
polynomials under reflection (\route{VII}).

\topic{Simultaneous conjugates and relative degree}
The same measure can come from different configurations of exterior
roots. For example, $X^4-X^3-3X^2-X+1$ and $X^4+X^3+3X^2+X+1$
have respectively one and two exterior roots but equal measure.
Writing $Y=X+X^{-1}$ reduces the two equations to $Y^2-Y-5=0$
and $Y^2+Y+1=0$. If $\beta$ is an exterior root of the second
quartic, then $|\beta|^2+|\beta|^{-2}$ is the larger root of the
first quadratic. Thus $|\beta|^2$ is the real exterior root of
the first quartic. \route{VII} treats the least degrees and the sizes
of such fibres.

For a multiplicatively independent tuple $\xi_1,\ldots,\xi_k$, the
angular distribution of its simultaneous Galois orbit has discrepancy
over products of arcs
\[
 \Delta\ll_k\left(\sum_i h(\xi_i)\right)^{1/3}.
\]
For Salem conjugates one may take any fixed number from distinct
inverse pairs: moving one selected conjugate to the real exterior
root and taking moduli isolates its exponent in any relation.
For every sufficiently large even $d$, \route{VIII} gives at least
$\exp(c\sqrt d)$ distinct Salem numbers of degree $d$ for \emph{each}
prescribed integral trace $t\ge-\sqrt{d/27.183}$, with an absolute $c>0$.

\begin{mainresult}[Relative first moments]
Let $x\ne0$ have infinite order, $\mathbb Q\subseteq E\subseteq
\mathbb Q^{\rm ab}$, $R=[E(x):E]$, and $s=[E\cap\mathbb Q(x):\mathbb Q]$.
Then
\[
 R h(x)\gg\frac{(\log\log(5R))^{2+1/0.677}}{(\log(2R))^{2677/677}} .
\]
If the Sylow subgroups of $\operatorname{Gal}((E\cap\mathbb Q(x))/\mathbb Q)$
have ranks at most eleven outside a fixed set $\Sigma$ of primes with
$\sum_{\ell\in\Sigma}1/\ell<\infty$, then
$R h(x)\gg_\Sigma(\log\log(5R)/\log(2R))^3$.
As $d\to\infty$, if $\log M(x)=o((\log d)^2/\log\log d)$, then
\[
 \log M(x)\ge(9/4-o(1))\,s\left(\frac{\log\log d}{\log d}\right)^3 .
\]
If $x$ is expressible by radicals over $\mathbb Q$, then $R h(x)\gg1$.
Their measures form a locally finite set. More strongly, for each fixed
measure bound the primitive minimal polynomials of such nontorsion
numbers have the form $Q(X^k)$ with $Q$ in a finite list.
\end{mainresult}

The first estimate uses a positive proportion of primes $p$ for which
$p-1$ has a prime factor exceeding $p^{0.677}$. The exponent $2677/677$ is unconditional.
Assuming the Poisson--Dirichlet law for prime predecessors stated in
the OpenAI preprint cited in \route{IX}, one obtains $3+\varepsilon$
for every $\varepsilon>0$. The cubic estimate with the rank restriction
uses entire inertia subgroups in one determinant. Without that restriction,
the elementary inertia and Frobenius bounds alone cannot force the
cubic rate in this determinant model. This is a limitation of the
comparison, not a counterexample to the height bound.

For the last assertion of G, identify conjugates differing by a root of
unity and then identify inverse classes. If the action on the resulting
$n$ classes is solvable, \route{X} gives the stronger estimate
$Rh(x)\gg_\varepsilon n^{1-\varepsilon}$ for $0<\varepsilon<1$.
For $E=\mathbb Q^{\rm ab}$ each class before inversion is a coset of
the full group of $k$th roots of unity for some $k$. Passing to $x^k$
removes exactly the power substitution. For a Perron number expressible
by radicals, $k=1$ and $\log M(x)\gg_\varepsilon d^{1-\varepsilon}$.
In contrast, for bounded $Rh(x)$ and $n\to\infty$ the permutation group
$G$ on the lines satisfies $\log|G|\sim n\log n$ and contains independent
alternating groups on large blocks. See \route{X} for the precise statement
and the comparison with Zhang's result.

\paragraph{What would equality force?}
Put $T=\log d/\log\log d$. If monic minimal polynomials $P$ of nontorsion
numbers satisfy $T^3\log M(P)\to9/4$ as $d\to\infty$, \route{IX}
determines the profile of the successive Euclidean minima $\lambda_i$
of the coefficient lattice of $P^k B$, $\deg B<n=\lfloor kdT/2\rfloor-kd$,
$B\in\mathbb Z[X]$. For $k/T\to\infty$ and $i/n\to u<1$,
\[
 \frac{\log\lambda_i}{k\log\log d}\longrightarrow
 2-\tfrac32\sqrt{1-u}.
\]
For Salem numbers, \route{X} computes the degree of adjoining simultaneous
$k$th roots of the conjugates over the normal closure composed with
$\mathbb Q^{\rm ab}$. For every Salem number $\tau$ square-rootable over
$\mathbb Q$ the lower bound doubles to
$\log\tau\ge(9/2-o(1))T^{-3}$, without a hypothesis on the Galois group.

\paragraph{Computational proofs.}
The separate certificate archive groups the finite checks by chapter. For
example, the sharp house uses rational interval exclusions, whereas
the length-six result reduces to integer exponent triples and exact
polynomial divisibility. In both cases the analytic reduction and the
test applied to the finite list are given in the text.

%% file: chapters.tex
\chapter[Rank and directional energy]{Mahler measure in several variables}\label{ch:I}
\input{chapters/I}

\chapter[Small spectra and Salem minima]{Trinomials, radial stars and Salem minima}\label{ch:II}
\input{chapters/II}

\chapter[Logarithmic moments and houses]{Relative logarithmic moments and sharp houses}\label{ch:III}
\input{chapters/III}
\chapter[Cyclotomic completion]{Cyclotomic completion and derived spectra}\label{ch:IV}
\input{chapters/IV}
\chapter[Counting by prediction]{Counting integer polynomials of bounded measure}\label{ch:V}
\input{chapters/V}
\chapter[Sparse representatives]{Sparse representatives and short Salem polynomials}\label{ch:VI}
\input{chapters/VI}
\chapter[Expanding polynomials and inverse images]{Expanding polynomials, inverse images and specializations}\label{ch:VII}
\input{chapters/VII}

\chapter[Distribution and Salem numbers]{Angular distribution and Salem numbers}\label{ch:VIII}
\input{chapters/VIII}

\chapter[Relative heights]{Relative heights and local contacts}\label{ch:IX}
\input{chapters/IX}

\chapter[Galois groups and radicals]{Solvable groups and division of Salem conjugates}\label{ch:X}
\input{chapters/X}

%% file: chapters/I.tex
\section{Rank and directional energy}
For a nonzero integral Laurent polynomial $A$ write $P_A$ for its Newton
polytope, $m(A)=\int\log|A|$ and $M(A)=e^{m(A)}$, with probability
Haar measure throughout. Rank means $\dim P_A$. Monomial translation
and passage to the lattice of support differences preserve these
quantities by Haar invariance. Jensen on circles separating the exponents
gives $m(A)\ge0$; the logarithm lies in $L^2$ since each centered
linear factor has uniformly bounded logarithmic $L^2$ norm and the
slice means lie between zero and $\log\|A\|_\infty$.
We use the same integral notation for complex polynomials, without
asserting nonnegativity in general.

Unless otherwise stated, $F$ is integral, irreducible over $\mathbb{Q}$, of
rank $n\ge2$ in its support-difference lattice $\Lambda$. Put
$P=P_F$, $f=\log|F|$, $m=m(F)$. The support width $w_u=w_u(F)$
is a norm on the dual space. For a nonzero integral covector $u$ set
\[
 D_u(\nu)=|u(\nu)|/w_u,\quad E_u(h)=\sum_\nu D_u(\nu)|\widehat h(\nu)|^2,
 \quad X_u(R)=\inf_{\substack{h\in L^2_\mathbb{R}\\ h\ge f}}
 \left(E_u(h)+R\int(h-f)\right).
\]
We use a multiplier also for its operator. Implied constants are
absolute unless indicated.
\begin{theorem}\label{dim:main40}
For every $u$ as above, $X_u(1)\ll m$.
\end{theorem}
\begin{theorem}[Dimension bound]\label{dim:dim40}
One has $m\gg1$ and
\[
 n\ll M(F)^4(1+m)^2,\qquad M(F)\gg n^{1/4}/\sqrt{\log(2n)} .
\]
\end{theorem}
For Boyd's question see Amoroso \cite{dim:amoroso}. The determinant argument,
motivated by \cite{dim:chen,dim:guo}, uses symbols varying exponentially with
section size. A long rectangle controls a bounded obstacle density;
rotating its short direction recovers a logarithmic gain. We then
compare energies along a flag of faces. The projection loss is first
bounded by $45M(F)^4$, then reduced to $M(F)^{2+o(1)}$.
The family $\prod_i(1-X_i)$ shows why irreducibility matters;
$1+\sum_{i=1}^n X_i$ is irreducible with $M\le\sqrt{n+1}$ by Parseval.

\subsection{The obstacle and a mixed resultant}
For $R>0$ use the extended energy and let $\operatorname{ord}_F G$ denote
the multiplicity in the rational Laurent ring.
For integral $u$, the semigroup $P_s=e^{-sD_u}$ averages on
the $u$-circles with the Poisson kernel at time $s/w_u$.
Root factorization, applied after translating the lowest power to zero,
gives
\[
 D_u f\le\tfrac12,\qquad
 \frac{I-P_s}{s}f\le\tfrac12 .
\]
The first inequality is distributional. Indeed a centered linear
factor has logarithm $\log|1-\beta z|$ with $|\beta|\le1$ and
its circle derivative of symbol $|j|$ is half of one minus a
probability density or point mass, for Haar probability. The second
inequality follows by integrating the first after Poisson smoothing.

\begin{lemma}\label{dim:ob}
The infimum is attained by an inversion-invariant $h$. Write
$E=E_u(h)$ and $\delta=\int(h-f)$. There is an inversion-invariant
density
\[
       p=1-2D_u h,\quad 0\le p\le R+1,\quad \int p=1,\quad
       p=R+1\ \text{on }\{h>f\}.
\]
For every nonzero integral Laurent polynomial $G$,
\begin{equation}\label{dim:ar40}
 \int p\log|G|\ge -(m+\delta)\frac{w_u(G)}{w_u}
                     -(2E+R\delta)\operatorname{ord}_F G .
\end{equation}
\end{lemma}
\begin{proof}
Minimize first on $f\le h\le\log\|F\|_\infty$. Upper truncation
decreases the energy by the positive difference-kernel formula
for $(I-P_s)/s$ followed by $s\downarrow0$. This bounded closed
convex interval in $L^2$ is weakly compact, and the energy is
weakly lower semicontinuous by finite Fourier sums. Symmetrize by
inversion. The minimizer also minimizes, without constraints,
\[
 J(H)=E_u(H)-\int H+(R+1)\int(H-f)^+ .
\]
Indeed replacing $H$ by $\max(H,f)$ does not increase $J$.
For $b=(f-H)^+$, $L_s=(I-P_s)/s$, one has
$\langle b,L_s\max(H,f)\rangle\le\langle b,L_s f\rangle$
by positivity of $P_s$ and disjointness. Hence the quadratic
increase is at most $\int b$, first for $L_s$, then in the limit.
Taking a right derivative in every real trigonometric polynomial
direction $a$ shows
\[
 -\int_{\{h=f\}} a^-
 \le \frac{\langle 1-2D_u h,a\rangle}{R+1}-\int_{\{h>f\}} a
 \le \int_{\{h=f\}}a^+ .
\]
In particular the functional is continuous in the $L^1$ norm.
This gives the stated density and contact rule by density of
trigonometric polynomials. Thus $-\int pf=2E+R\delta-m$.

It remains to treat $G$ coprime to $F$. Put $g=\log|G|$,
$w=w_u$, $l=w_u(G)$. For $s>0$ the mixed resultant gives
\[
             2\langle f,D_u P_s g\rangle
            \le m(G)+(l/w)m+sl/(2w).
\]
Slice the two polynomials as functions of $z$
after the substitution $X\mapsto X z^u$ and remove the lowest powers.
They are coprime over $\mathbb{Q}(X)$, since the substitution is an
automorphism before localization and the two Laurent polynomials
are coprime. Their resultant is nonzero and integral, hence its
logarithmic measure in $X$ is nonnegative. For each pair of roots
use $\beta(a)=a/\max(1,|a|)^2$ and $\rho=e^{-s/w}$ in
\[
 |a-b|\le\max(1,|a|)\max(1,|b|)
                \rho^{-1/2}|1-\rho\beta(a)\overline{\beta(b)}|.
\]
This follows by squaring at $\rho=1$ and using
$|1-\rho t|^2-\rho|1-t|^2=(1-\rho)(1-\rho|t|^2)$.
The leading coefficients and maximum factors give $wm(G)+lm$.
The damping term is $sl/2$. Expanding the last log gives the
term $-2w\langle f,D_u P_sg\rangle$ because on each slice the
positive $j$-th Fourier coefficient is $-\sum\overline{\beta(a)}^j/(2j)$.
Integration in $X$ identifies the slice pairing with the global
one by Haar invariance. The expansion at $\rho<1$ is absolutely
summable. If $l=0$ the pairing is zero.

Since $h-f\ge0$ and $D_uP_sg\le l/(2w)$, replacing $f$ by $h$
adds at most $l\delta/w$ to the right. Let $s\downarrow0$ using
$D_u h\in L^\infty$. This proves \eqref{dim:ar40} for coprime $G$.
For general $G$ divide out all powers of the primitive integral
associate of $F$ and use the exact identity for $-\int pf$.
Indeed for content $c\ge1$, the cost for that associate under $p$ is
$2E+R\delta-m+\log c\le2E+R\delta$.
\end{proof}

\section{An anisotropic determinant bound}\label{dim:sec:spd}

On a circle write $\theta$ for
the angle in radians. A smooth positive definite Hermitian matrix
function $W$ gives the block Toeplitz Gram matrix $T_N(W)$ of
$1,z,\ldots,z^{N-1}$ with all vector coordinates, $z=e^{i\theta}$.
For a Hermitian variation $V$ put
\[
  \|V\|_W^2=\int\operatorname{Tr}\big((W^{-1/2}VW^{-1/2})^2\big).
\]

\begin{lemma}\label{dim:lem:spd}
Let $W_s$, $0\le s<\infty$, be a smooth path of smooth positive
definite Hermitian matrix functions on the circle. Assume that for
some $c>0$ the path in $r=e^{-s/c}$ extends smoothly to $[0,1]$,
remaining positive definite, and that $W_\infty$ is constant in
$\theta$. For every $N\ge1$,
\[
  \log\det T_N(W_0)-N\int\log\det W_0
  \ \le\ \sqrt2\int_0^\infty
        \|\partial_s W_s\|_{W_s}\|\partial_\theta W_s\|_{W_s}\,ds .
\]
For a scalar real smooth $V$ one has the precise upper bound
\[
  \log\det T_N(e^V)-N\int V
                 \ \le\ \tfrac12\sum_{k\in\mathbb Z}|k||\widehat V(k)|^2 .
\]
\end{lemma}
\begin{proof}

First construct $W=G^*G=F^*F$, where $G,G^{-1}$ have nonnegative
frequencies and $F,F^{-1}$ nonpositive frequencies (here $F$ is local
notation). For a fixed $W$
join $I$ to $W$ by $W(t)=(1-t)I+tW$. Write $P$ for projection onto
strictly positive Fourier modes plus half the constant mode. Solve
\[
  \dot G=P\big(G^{-*}\dot W G^{-1}\big)G,\qquad G(0)=I,
\]
where $G^{-*}=(G^*)^{-1}$. This is a locally Lipschitz equation in
the group of invertible elements of the nonnegative-frequency
Sobolev algebra $H^2$ (two square-integrable derivatives). Its solution
satisfies $G^*G=W(t)$ by differentiation. To justify continuation,
both $G$ and $G^{-1}$ are bounded in supremum norm by this identity.
The current $J=G_\theta G^{-1}$ has strictly positive frequencies and
\[
      J+J^*=G^{-*}W_\theta G^{-1}.
\]
Thus $\|J\|_{L^2}^2=\frac12\|W_\theta\|_W^2$, with the
Hilbert--Schmidt norm inside the integral. The first derivatives of
$G$ and $G^{-1}$ are bounded in $L^2$. The right side in the current
identity is now bounded in $H^1$, hence so is $J$ by Fourier projection.
The equations $G_\theta=JG$ and $(G^{-1})_\theta=-G^{-1}J$
bound both factors in $H^2$. In particular the velocities of $G$
and $G^{-1}$ in the algebra stay bounded, so the solution extends
to the endpoint. Iterating the current identity gives any additional
regularity. The other factor is constructed with reversed frequencies.
All bounds used here are uniform when $W$ varies in a compact smooth
family of positive definite symbols.

Let $P_+$ project onto the nonnegative modes in vector $L^2$ and let
$P_N$ project onto the modes $0,\ldots,N-1$. Put $U=GF^{-1}$,
a unitary matrix function, and $V_N=z^NU$. Multiplication by $G$
carries the range of $P_N$ onto
\[
     \operatorname{ran}P_+\ \cap\ V_N\ker P_+ .
\]
Indeed the nonnegative-mode space is preserved by $G$ and its
inverse, while the strictly negative-mode space is preserved by $F$
and its inverse. Denote the orthogonal projection onto this
intersection by $Q_N$. Then, in trace norm,
\[
          Q_N=P_+-V_NP_+V_N^*+o(1)\qquad(N\to\infty).
\]
To see this, $(I-P_+)V_NP_+$ tends to zero in trace norm since
its norm is bounded by
$\sum_{j>N}(j-N)\|\widehat U(-j)\|_1$, using the matrix trace norm
on the right. This tends to zero uniformly by smoothness.
On $\operatorname{ran}P_+$ the operator $T=P_+V_N|_{\operatorname{ran}P_+}$
therefore satisfies $T^*T=I+o(1)$ in trace norm. Its range is closed
for large $N$ and the orthogonal complement of this range within
$\operatorname{ran}P_+$ is exactly the desired intersection.
Substitute $T(T^*T)^{-1}T^*$ for the range projection and remove
the outer compressions using the same trace norm estimate.

For a differentiable parameter $r$ in the symbol, let
$C=G^{-*}W_rG^{-1}$. By differentiating the finite Gram determinant,
\[
 \partial_r\left(\log\det T_N(W)-N\int\log\det W\right)
             =\operatorname{Tr}((Q_N-P_N)C).
\]
Here $C$ denotes multiplication, and $Q_N$ is the projection onto
the span of the weighted columns $Gz^je_l$. The difference
$P_+-V_NP_+V_N^*-P_N$ is the conjugate by $z^N$ of
$P_+-UP_+U^*$. This last operator has smooth kernel
\[
 \frac{I-U(\theta)U(\varphi)^*}{1-e^{i(\theta-\varphi)}}
\]
with its removable diagonal filled in, as follows also by taking
Abel limits of the Fourier projection. Its diagonal is
$U_\theta U^*/i$. Tracing against $C$ therefore gives, uniformly
on the compact path,
\[
 \partial_r\left(\log\det T_N(W)-N\int\log\det W\right)
      =\int\operatorname{Tr}\big((U_\theta U^*/i)C\big)+o(1).
\]
Both currents in
$U_\theta U^*=G_\theta G^{-1}-U(F_\theta F^{-1})U^*$
have $L^2$ norm $2^{-1/2}\|W_\theta\|_W$. Also
$\|C\|_{L^2}=\|W_r\|_W$. Integrating the Cauchy--Schwarz bound
from the constant endpoint proves the first inequality in the
limit. The parameter change to $s$ preserves the integral.

The determinant excess is nondecreasing in $N$. Indeed its
increment before subtracting the mean is the log determinant of
the Schur complement for one more vector mode. This complement is
$\int R^* W R$ for a matrix polynomial $R$ with leading coefficient
$I$, obtained by orthogonally projecting the last block of columns
off the previous columns. Concavity of $\log\det$ and
$\int\log|\det R|\ge0$ give the claim. This proves the bound for
each finite $N$.
For the scalar path $W=e^{rV}$, use
$G=\exp(rPV)$ and $F=\overline G$. Then $U_\theta U^*/i$ has
Fourier coefficients $r|k|\widehat V(k)$. Integration of the
derivative identity over $0\le r\le1$ and the same monotonicity
give the scalar bound.
\end{proof}

Let $u,v$ be independent integer covectors on a rank $n$ lattice
$\Lambda$, and let $A,B>0$. Use the following multipliers on the
dual torus:
\[
 D_1:\ |v(\nu)|/A,\qquad D_2:\ |u(\nu)|/B,\qquad
 \partial_2:\ i u(\nu)/B .
\]
Split off $\ker v\cap\ker u$ and choose coordinates on it. Thus the
exponents can be written as $(a,b,c)$ with $(a,b)=(v(\nu),u(\nu))$
ranging over a finite-index sublattice $\Gamma\subseteq\mathbb Z^2$
and $c\in\mathbb Z^{n-2}$. For a positive integer $d$ take
\[
 S_d=\{(a,b)\in\Gamma: |a|\le d A/2,\ |b|\le d B/2\}
                       \times\{0,\ldots,d^2-1\}^{n-2}.
\]
Write $T_S(g)$ for the Gram matrix of characters from $S$ in weight $g$.

\begin{lemma}\label{dim:lem:anisotropy}
Let $H=H_0$ be a real trigonometric polynomial and $H_s$ a real smooth
extension to $s\ge0$, with fixed finite frequency support. Assume
$H_s$ is smooth up to the endpoints in $r=e^{-s/c_0}$ for some $c_0>0$
and that $D_2 H_\infty=0$. Then with absolute $C$,
\[
\begin{split}
 \frac{\log\det T_{S_d}(e^{-2dH})}{2d|S_d|}
 &\le -\int H+\langle H,D_1H\rangle\\
 &\quad + C\int_0^\infty\!\!\int
   (1+|D_1H_s|)\big(|\partial_s H_s|^2+|\partial_2H_s|^2\big)\,ds
       +o(1)
\end{split}
\]
as $d\to\infty$ with all other data fixed.
\end{lemma}
\begin{proof}
First work on the two-dimensional torus with all frequencies in
$\mathbb Z^2$, with angles $x,y$ and the remaining torus variables
fixed. Denote the two interval lengths in lattice points by
$N_1=dA+O(1)$ and $N_2=dB+O(1)$. The Gram matrix on this rectangle
is the block Toeplitz matrix in $y$ with symbol
\[
         W_s(y)=T_{N_1,x}(e^{-2dH_s(x,y)})
\]
at $s=0$. For fixed $s,y$ let $K_s(x,y)$ be the sum of squared
moduli of an orthonormal basis of the span of
$e^{-dH_s(x,y)}e^{ijx}$, $0\le j<N_1$, in unweighted circle $L^2$.
The relative derivatives of $W_s$ for $\xi=s,y$ are the
compressions of multiplication by $-2d\partial_\xi H_s$ to this
subspace, in orthonormal coordinates. Thus
\[
       \|\partial_\xi W_s\|_{W_s}^2
             \le4d^2\iint K_s|\partial_\xi H_s|^2.
\]

We use the pointwise estimate, uniform in $s,x,y$ for large $d$,
\[
         K_s(x,y)\le C d A(1+|D_1 H_s(x,y)|).
\]
Indeed let $\mathcal P_\sigma$ be circle Poisson averaging of
multiplier $e^{-\sigma |j|}$ in $x$. For every nonzero polynomial
$R$ of degree less than $N_1$,
$\log|R|\le \mathcal P_\sigma\log|R|+N_1\sigma/2$.
Factor out the roots and use
$|1-e^{-\sigma}z|\ge e^{-\sigma/2}|1-z|$ for $|z|\le1$.
At the point in question take
$\sigma=(dA(1+|D_1H_s(x,y)|))^{-1}$. Since the data are smooth,
$\mathcal P_\sigma H_s-H_s=-\sigma A D_1H_s+O_H(\sigma^2)$
uniformly. Hence
\[
     |R e^{-dH_s}|^2(x)\le C\mathcal P_\sigma(|R e^{-dH_s}|^2)(x)
                    \le C'\sigma^{-1}\|R e^{-dH_s}\|_2^2
\]
by Jensen. Taking the supremum of the evaluation ratio proves the
pointwise estimate.

Apply Lemma~\ref{dim:lem:spd} to $W_s$ and use
$\partial_y H_s=B\partial_2H_s$. Cauchy--Schwarz or
$2ab\le a^2+b^2$ shows that its matrix error is bounded by
\[
      C d^3AB\int_0^\infty\!\!\iint
      (1+|D_1H_s|)(|\partial_s H_s|^2+|\partial_2 H_s|^2)\,ds .
\]
For each fixed $y$, apply the scalar bound in the $x$-variable with
$V=-2dH(\cdot,y)$, multiply by $N_2$, and integrate in $y$.
After division by $2dN_1N_2$ its linear term is $-\int H$
and its quadratic term is $(dA/N_1)\langle H,D_1H\rangle$,
giving the assertion on a full rectangle.

For frequencies restricted to $\Gamma$, view the symbol on the
covering two-torus. The full Gram matrix splits over the finitely
many cosets of $\Gamma$. Translate each coset by a fixed representative
back into $\Gamma$. The resulting sets of columns differ from the
original $\Gamma$-section by $O_{A,B,\Gamma}(d)$ points. All eigenvalues
are between $e^{-2d\|H\|_\infty}$ and $e^{2d\|H\|_\infty}$ by comparison
of quadratic forms. Interlacing on the common set of columns shows
that normalized log determinants, after the additional division by
$2d$, differ by $o(1)$. Thus no index enters the leading estimate.

For the remaining variables, approximate $e^{-2dH}$ by truncating the
exponential series at $\lceil C_Hd\rceil$, with uniform relative error
at most $e^{-d}$ by taking $C_H$ large. Its transverse degrees are
$O_H(d)$. Replace transverse integration by a uniform grid of side
$M=d^2+O_H(d)$ larger than $d^2$ plus those degrees. The original
Gram matrix for the approximating weight is unchanged. Enlarge the
transverse exponent box to side $M$ on this grid. By orthogonality the
enlarged matrix has eigenvalues between $e^{-O_H(d)}$ and $e^{O_H(d)}$.
Interlacing changes the log determinant by $o(d|S_d|)$ since the
relative increase in size is $o(1)$ for fixed $n$.
A transverse Fourier transform gives the two-dimensional blocks
above, one per grid point. Restoring the weight changes each log
eigenvalue by $O(e^{-d})$ by comparison of forms. The bounds above
are uniform in transverse parameters, and the final averages converge
by Riemann sums and dominated convergence, using the smoothness at the
constant endpoint for decay in $s$. This completes the proof.
\end{proof}

\subsection{Rectangular sections and the density}
\begin{proposition}\label{dim:rect}
Let $u,v$ be independent integral covectors. Suppose an even probability
density $0\le p\le R+1$, $R\ge1$ an integer, satisfies
\[
  \int p\log|G|\ge -a\,w_u(G)/w_u-b\,\operatorname{ord}_F G
\]
for all nonzero integral Laurent polynomials $G$, with $a,b\ge0$.
Then for every integer $T\ge2$,
\begin{equation}\label{dim:recteq}
   \sum_{\kappa(\nu)>0}\frac{|\widehat p(\nu)|^2}{\kappa(\nu)}
          \le C(RTa+b),\qquad \kappa=D_v+D_u/T ,
\end{equation}
with an absolute $C$.
\end{proposition}
\begin{proof}
Use the two-dimensional section $S_d$ with
$A=w_v$, $B=RTw_u$, hence $D_1=D_v$, $D_2=D_u/(RT)$.
The exponent box need not be unimodular. Each nonzero polynomial
in the box has $u$-width at most $dRTw_u$ but is divisible by at
most $d$ copies of $F$, by its $v$-width.

Let $p_N$ be a symmetric product Fej\'er mean of $p$, with multipliers
between zero and one converging pointwise to one. Write $q$ for $p_N$
minus its projection on $\ker\kappa$, the latter being conditional
averaging. Then $\|q\|_\infty\le R+1$. For a small absolute number
$0<\epsilon\le1$ let
\[
      H=-\epsilon\kappa^{-1}q,\qquad
      H_s=e^{-s\kappa/R}H,\qquad
      Z=\sum_{\kappa(\nu)>0}|\widehat q(\nu)|^2/\kappa(\nu).
\]
All inverses are taken as zero at zero. The extension meets the
smoothness requirement in Lemma~\ref{dim:lem:anisotropy}, since the
exponents are rational and their number is finite. We claim
\begin{equation}\label{dim:cubic}
 \limsup_{d\to\infty}
      \frac{\log\det T_{S_d}(e^{-2dH})}{2d|S_d|}
                 \le C_1\epsilon^2 Z
\end{equation}
with $C_1$ absolute. The first energy is at most $\epsilon^2 Z$
and $\int H=0$. Put $B_s=\kappa H_s$. The product Poisson kernel
gives $\|B_s\|_\infty\le\epsilon(R+1)$.
The three functions
\[
         D_1 H_s,\qquad R\partial_s H_s,\qquad R\partial_2 H_s
\]
have $L^j$ norms at most $C\|B_s\|_j$ for $j=2,4$, uniformly in
all parameters. For $j=2$ this follows from Parseval. For $j=4$
the relevant symbols are $-1$ and ratios of the form
$|x|/(|x|+|y|)$, possibly multiplied by $i\operatorname{sgn}x$,
where $x,y$ are linear forms. Indeed,
\[
   \frac{|x|}{|x|+|y|}
     =\int_0^\infty {\bf1}_{|y|<t|x|}\frac{dt}{(1+t)^2}.
\]
The integrand is a sum of two disjoint intersections of two strict
half spaces. Each half-space projection is absolutely bounded on
$L^4$. To see this on a finite spectrum, one may approximate the
defining form by an integer direction after scaling, preserving signs
and zeros there. This uses rationality of the span of the frequencies
where equality holds. On that circle a real trigonometric polynomial
$g$ with conjugate $\widetilde g$ has
$\int(g+i\widetilde g)^4=(\int g)^4$. Taking real parts and using
Cauchy--Schwarz gives $\|\widetilde g\|_4\ll\|g\|_4$. This proves
the assertion by taking real and imaginary parts, adding the constant
projection if needed, and integrating on the torus. Thus the
half-space argument works without dimension loss.

By Cauchy--Schwarz, the inner integral in the error term of
Lemma~\ref{dim:lem:anisotropy} is at most
\[
 \frac{C}{R^2}\left(\|B_s\|_2^2+\|B_s\|_2\|B_s\|_4^2\right)
 \le \frac{C'}R\|B_s\|_2^2 .
\]
On integration, $\int_0^\infty\|B_s\|_2^2\,ds
=\frac R2\epsilon^2 Z$. This proves \eqref{dim:cubic}. The factor $R$
in the long side pays for a cubic term, even if $p$ is highly
concentrated.

Since $H$ is real and even the Gram matrix is real. Minkowski's
convex body theorem, using the cube inscribed in the Euclidean ball,
gives a nonzero integral $G$ supported in $S_d$ with
\[
   \log\|G e^{-dH}\|_2\le
      \frac{\log\det T_{S_d}(e^{-2dH})}{2|S_d|}
                         +\tfrac12\log |S_d|.
\]
On the other hand Jensen against $p$ gives
\[
 -d(RTa+b)\le\int p\log|G|\le
 d\int pH+\log\|G e^{-dH}\|_2+\tfrac12\log(R+1).
\]
Divide by $d$ and let $d\to\infty$ with the other data fixed.
As $\int pH\le-\epsilon Z$ by the Fej\'er multipliers, we obtain
$(\epsilon-C_1\epsilon^2)Z\le RTa+b$. Fixing a sufficiently
small absolute $\epsilon$ and exhausting the Fourier modes proves
\eqref{dim:recteq}.
\end{proof}

\subsection{Rotation and comparison of energies}
Choose a primitive covector $u_1$ in the desired direction.
Take two support points whose difference $b_0$ satisfies
$u_1(b_0)=w_{u_1}$. Choose any nonzero primitive integral $u_2$
with $u_2(b_0)=0$. This is where $n\ge2$ is needed.
Put $e_i=u_i/w_{u_i}$ and for a frequency $\nu$ put
\[
       x_i=|e_i(\nu)|,\qquad r=(x_1^2+x_2^2)^{1/2}.
\]
Write $h_i,p_i,E_i,\delta_i$ for the objects of Lemma~\ref{dim:ob}
in direction $u_i$ with the same $R$.
For $v_\theta=e_1\cos\theta+e_2\sin\theta$ one has
$w_{v_\theta}\ge1/3$: the width is at least $|\cos\theta|$
by evaluation at $b_0$ and at least $|\sin\theta|-|\cos\theta|$
by the triangle inequality.

\begin{lemma}\label{dim:angle}
For $i=1,2$ and integers $R\ge1$, $T\ge2$,
\[
 B_i:=\sum_{r>0}\frac{x_i^2}{r}|\widehat h_i(\nu)|^2
  \le \frac{C}{\log T}\big(RT(m+\delta_i)+ E_i\big).
\]
\end{lemma}
\begin{proof}
Apply Proposition~\ref{dim:rect} to $p_i$ in the directions $u_i,v_\theta$
using \eqref{dim:ar40}, first with a rational ray for $v_\theta$
independent of $u_i$. Scaling directions has no effect after width
normalization. For finite subsets of modes with $x_i>0$ the inequality
extends by continuity to all angles. For each such mode,
\[
 \int_0^{2\pi}\frac{d\theta/(2\pi)}
 {|v_\theta(\nu)|/w_{v_\theta}+x_i/T}
  \ \ge\ \frac1r\int_0^{2\pi}\frac{d\theta/(2\pi)}
                          {3|\cos\theta|+1/T}
  \ \gg\ \frac{\log T}r .
\]
Since $\widehat p_i(\nu)=-2x_i\widehat h_i(\nu)$ there, exhaustion
proves the lemma.
\end{proof}

\begin{lemma}\label{dim:glue}
With an absolute constant,
\[
             E_1+E_2\le C(B_1+B_2+R(\delta_1+\delta_2)).
\]
\end{lemma}
\begin{proof}
Write $\Delta_i(t)$ for the sum of translations by $\pm t e_i$
minus twice the identity, in radian coordinates. First,
\[
               \|\Delta_i(t)h_i\|_\infty\le C Rt \qquad(t>0).
\]
Indeed $\|D_{u_i} h_i\|_\infty\le R/2$ by Lemma~\ref{dim:ob}.
On the $u_i$-circle the inverse derivative kernel with the constant
removed is $-2\log|2\sin(z/2)|$. Its centered second difference at
step $a$ has $L^1$ norm $O(|a|)$: within $2|a|$ of zero rescale the
logarithms, and outside use the bound $O(a^2/z^2)$. For large $a$
use integrability and translation invariance. The inverse operator
contributes the factor $w_{u_i}$ and the step is $t/w_{u_i}$.
This argument applies by convolution on the torus, since the
difference kills the circle mean.

For $0<\eta<1$ and $H\in L^2$ put
\[
 J(H)=\int_0^\infty\int_1^2\int_1^2
 \|\Delta_1(at)\Delta_2(b\eta t)H\|_2^2\,da\,db\,\frac{dt}{t^2}.
\]
Parseval gives
\[
 J(H)\asymp\sum_\nu\min(x_1,\eta x_2)|\widehat H(\nu)|^2
\]
with absolute constants. Indeed the averaged squared multiplier
of either difference is comparable to $\min(1,z^4)$ at argument
$z$, by Taylor expansion, positivity on compact intervals off zero
and averaging the cosines at infinity. Integrate the product, splitting
at the reciprocal of the smaller frequency. The tail alone gives
the lower bound.

For $A=\Delta_1(at)\Delta_2(b\eta t)$, $|Ah_1|\le C Rt$.
Also $|Ah_1|\le |Ah_2|+|A(h_1-h_2)|$. Combining the bounds gives
\[
 J(h_1)\le C J(h_2)+ C R\|h_1-h_2\|_1 .
\]
In fact the square of $\min(C Rt,|A(h_1-h_2)|)$ is bounded by an
absolute constant times the sum over the nine translates of
$\min(Rt,|h_1-h_2|)^2$ at those points. Integrate in space first
and use $\int_0^\infty\min(Rt,z)^2\,dt/t^2=2Rz$. This step avoids
a loss for each frequency scale.

On $x_1\le\eta x_2$ the first energy is bounded by $C J(h_1)$
and elsewhere it is at most $2B_1/\eta$. Since $J(h_2)\ll\eta E_2$
and $\|h_1-h_2\|_1\le\delta_1+\delta_2$, we obtain
\[
 E_1\le C\big(\eta^{-1}B_1+\eta E_2+R(\delta_1+\delta_2)\big).
\]
Interchange the roles (including the position of $\eta$), add,
and fix an absolute $\eta$ small enough to absorb both energy terms.
\end{proof}

\subsection{Variable smoothing and the penalty scale}
Write $\mathbb{T}=\mathbb{R}/\mathbb{Z}$ on an additive circle and let $L$ be the
Fourier multiplier $|j|$. Put $D(h)=\langle h,Lh\rangle$ in the
quadratic form sense. The real kernel
$K(x)=\log|2\sin\pi x|$ has mean zero and Fourier coefficients
$-1/(2|j|)$ for $j\ne0$.
Let $w>0$ and let $\mu$ be a probability measure. Put
\[
     v=c+w K*\mu,\qquad Lv=\tfrac w2(1-\mu).
\]
Thus $v\in L^2$, even for atomic $\mu$. A comparison function
$b_0\in L^2$ of finite energy is arbitrary. Write
$B_0=D(b_0)/w+\|v-b_0\|_1$.

\begin{lemma}[Packing]\label{dim:pack}
Let $Q$ be the maximal half-open dyadic arcs with
$\mu(Q)>8|Q|$, from one fixed grid. Then
\[
                  T_0=w\sum_Q |Q|^2\ll B_0 .
\]
\end{lemma}
\begin{proof}
The arcs are disjoint, $\mu(Q)\le16|Q|$ by maximality, and the
restriction to their complement is dominated by $8\,\mathrm{d} x$ by
dyadic differentiation, or by covering open sets with dyadic arcs.
For precision on the last point, on any dyadic interval its
intersection with the complement has zero restricted mass
if contained in a bad arc, and otherwise mass at most eight times
the interval length. Extend by the dyadic algebra.
Work first with a finite subfamily. Write $a_Q=|Q|$, $x_Q$ for
its center, and $d$ for circle distance. Set
\[
 S_Q=\sum_{a_R\ge a_Q}
      \frac{a_R^2}{(a_R+d(x_Q,x_R))^2}.
\]
Then $\sum a_Q^2S_Q\ll\sum a_Q^2$. Indeed, fixing $R$,
replace $a_Q^2$ by $a_R a_Q$ and the remaining kernel by a constant
times its average on $Q$. Disjointness and integration give
$O(a_R^2)$. Keep the $Q$ with $S_Q\le C$ for a large absolute $C$,
retaining at least half the sum of squares.

Take smooth nonnegative bumps $\chi_Q$ equal to one on $Q$,
at most one and supported in $2Q$, scaled from a fixed function.
For $\phi=\sum_{\rm kept}a_Q\chi_Q$ we have
\[
      \|L\phi\|_\infty\ll1,\qquad
      D(\phi)\ll\sum a_Q^2 .
\]
In fact $|L(a_Q\chi_Q)(x)|\ll
a_Q^2/(a_Q+d(x,x_Q))^2$. Near $Q$ this follows by summing
$|j|a_Q^2(1+a_Q|j|)^{-3}$, and away from $Q$ by the kernel
$O(d^{-2})$ of $L$, obtained by Abel summation of its Fourier
series. For fixed $x$, take a kept $Q_*$ minimizing
$D_*=a_Q+d(x,x_Q)$. Terms of size $a_R\ge D_*$ sum to
$O(S_{Q_*})$ by the triangle inequality. For smaller kept arcs
the sum is bounded by a constant times
$\sum_R D_* a_R/(D_*+d(x,x_R))^2\ll1$, by minimality and
disjointness. Integrating $\phi L\phi$ proves the energy bound.

With $T'=w\sum a_Q^2$ for the finite family,
$\int\phi(\,\mathrm{d}\mu-\,\mathrm{d} x)\ge6\sum_{\rm kept}a_Q^2$.
Pair $Lv$ with $\phi$ and split $v=b_0+(v-b_0)$ to get
$T'\ll\sqrt{T'D(b_0)/w}+\|v-b_0\|_1$ by Cauchy--Schwarz.
Absorb the square root and exhaust the family.
\end{proof}

\begin{lemma}[Variable smoothing scale]\label{dim:smooth}
For every integer $j\ge0$ there is a real function $v_j$ with
the same mean as $v$ and
\[
    \|v_j-v\|_1\ll 2^{-j}B_0,\qquad
    D(v_j)/w\ll (j+1)B_0,\qquad
    Lv_j\le w/2.
\]
\end{lemma}
\begin{proof}
Use all the maximal arcs in Lemma~\ref{dim:pack} and put
\[
 R(x)=\sup_Q (a_Q-d(x,Q))^+ ,
\]
with empty supremum zero. This function is 1-Lipschitz and
$\int R\,\mathrm{d} x\le3\sum a_Q^2$. On $Q$ it is at least $a_Q$,
so its supremum there is at most twice its infimum. By the upper
mass bounds of Lemma~\ref{dim:pack},
$w\int R\,\mathrm{d}\mu\ll T_0$.

For $0<\tau\le1/4$ replace each unit of mass at $y$ by the
uniform probability on the arc of radius $\tau R(y)$ about $y$,
leaving it fixed at radius zero. The resulting measure
$\mu_\tau$ has density bounded by $C/\tau$. Indeed the unmoved
part is bounded by $8\,\mathrm{d} x$. Any moving center contributing at
$x$ has $R(y)\asymp R(x)>0$ and $d(x,y)\le2\tau R(x)$.
The original mass of this ball is $O(R(x))$: each bad arc meeting
it has length at most $2R(x)$ by the Lipschitz bound, and the
arcs are disjoint. Dividing by the length of the averaging
interval proves the density assertion.

For the uniform arc kernel $U_s$ of radius $s\le1/4$,
$\|K-K*U_s\|_1\ll s$. On $d(x,0)\le2s$ rescale the logarithmic
singularity by $s$; the additive $\log s$ cancels and the remaining
logarithms have bounded rescaled integral. Elsewhere the symmetric
second-order remainder is $O(s^2/d(x,0)^2)$. Apply this estimate
to each mass and use Tonelli. With $\tau_j=2^{-j}/4$ and
$v_j=c+wK*\mu_{\tau_j}$ we obtain
\[
     \|v_j-v\|_1\ll 2^{-j}T_0,\qquad
     \|Lv_j\|_\infty\ll w2^j,
\]
and $Lv_j=w(1-\mu_{\tau_j})/2\le w/2$. For the initial energy,
\[
 D(v_0)\le \sqrt{D(v_0)D(b_0)}
      +\|Lv_0\|_\infty\big(\|v_0-v\|_1+\|v-b_0\|_1\big)
       \quad\Longrightarrow\quad D(v_0)\ll wB_0 .
\]
Put $d_0=v_0$ and $d_i=v_i-v_{i-1}$ for $i\ge1$.
For $j\ge i$ with $j>0$, self-adjointness gives
$|\langle d_j,Ld_i\rangle|\ll w2^{i-j}T_0$.
Summing these bounds and the initial energy proves the bounds.
\end{proof}

All choices are measurable for a measurable family of probability
measures. The arcs are selected by countably many mass comparisons,
and $R$ is a countable supremum. The finite selections in the packing
proof are used only for the estimate.

\begin{lemma}\label{dim:loggrowth}
For each primitive $u$ and $j\ge0$ one has
\[
             X_u(2^j)\le C(1+j)X_u(1).
\]
\end{lemma}
\begin{proof}
Apply Lemma~\ref{dim:smooth} on each $u$-circle to the logarithm $f$.
The probability measure there is the average of the $w_u$ Poisson
measures at the folded roots, allowing atoms. Use the minimizer at
$R=1$ as $b_0$ on each circle. The average of $B_0$ is $X_u(1)$
by Parseval. The resulting $H$ has the same mean as $f$ and satisfies
\[
 E_u(H)\ll(1+j)X_u(1),\qquad \|H-f\|_1\ll 2^{-j}X_u(1).
\]
It belongs to $L^2$ by the slice representation, since the slice means
are square integrable and $K\in L^2$. Replace $H$ by $\max(H,f)$.
As in Lemma~\ref{dim:ob}, this increases the energy by at most
$\int(f-H)^+$. The conclusion follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{dim:main40}]
Let $S(R)=X_{u_1}(R)+X_{u_2}(R)$.
By Lemmas~\ref{dim:angle} and \ref{dim:glue}, with $\Delta(R)=\delta_1+\delta_2$,
\[
 S(R)\le \frac C{\log T}\big(S(R)+RT(m+\Delta(R))\big)
                           + C R\Delta(R).
\]
Fix a sufficiently large absolute integer $T$ to absorb the first
term on the right. Thus for an absolute $K\ge1$ independent of $R$
we have
\[
 S(R)\le K R(m+\Delta(R)).
\]
For $R=2^j$ with $j\ge1$, testing the preceding minimum on the new
minimizers gives
\[
      S(R)-S(R/2)\ \ge\ R\Delta(R)/2.
\]
If $S(1)=0$ there is nothing to prove. Otherwise for some
$1\le j\le J$, with $J$ absolute,
$K R\Delta(R)\le S(R)/2$. Indeed failure at each step implies
$S(2^J)>(1-1/(4K))^{-J}S(1)$, contradicting
Lemma~\ref{dim:loggrowth} for large enough fixed $J$. At the selected
step $S(1)\le S(R)\le 2K2^J m$. Since the first direction was
arbitrary, and scaling it does not change $D_u$, this proves the
claim. All potentially large constants were fixed independently of
the polynomial and its rank.
\end{proof}

\section{A rank inequality and a first projection bound}
\subsection{Prediction and specialization}
For two polynomials put $\mathcal{E}(A,B)=\exp\int\log(|A|^2+|B|^2)$.
First take $A,B\in\mathbb{Z}[z]$, $a=A(0)$, $b=B(0)\ne0$, $f=A/B$.
Let $S_N$ be the minimum squared coefficient norm of a real pair $(J,K)$
of degree $\le N$ with $K_0=b$, $J=fK\bmod z^{N+1}$.

\begin{lemma}\label{dim:step}
$S_0=a^2+b^2$, $S_N\le\mathcal{E}(A,B)$. For $N\ge1$ take the preceding
minimizer $(J,K)$ and $r=b[z^N](fK-J)$. Then
\[
 S_N=S_{N-1}+r^2/S_{N-1},\qquad
 S_N^2-S_{N-1}^2=2r^2+r^4/S_{N-1}^2 .
\]
\end{lemma}
\begin{proof}
Factor $|A|^2+|B|^2=|C|^2$ on the circle by retaining the exterior
roots of the reciprocal Laurent polynomial and half the multiplicities
of unit roots (even by positivity), with $C$ real and $C(0)>0$.
Unit roots cancel in both quotients by the sum of squares. Truncate
$C(0)(A,B)/C$, analytic on the closed disk with squared norm
$C(0)^2=\mathcal{E}(A,B)$ by Jensen.

In the old affine constraints extended to degree $N$, the new constraint
is $[z^N](J'K-K'J)=r$ since $K_0=K'_0=b$. Its normal
$V=z^N(K(z^{-1}),-J(z^{-1}))$ is tangent to the old constraints:
both constants vanish, and $V_1=fV_2\bmod z^N$ is precisely stationarity
$K_i+\sum_{h=0}^{N-1-i} f_hJ_{i+h}=0$ for $1\le i<N$.
The old minimum extends by zeros; adding $rV/S_{N-1}$ gives the new
one by orthogonality.
\end{proof}

\begin{theorem}\label{dim:project}
For fixed constants $a,b$ as above, degrees at most $d$, $\mathcal{E}\le s$ with $s\ge a^2+b^2$
and all pairwise cross products $A_1B_2-A_2B_1$ in $q\mathbb{Z}[z]$, $q\ge1$,
there are $O_{s,q}((1+d)^k)$ distinct quotients, where
$k=\max(0,\lceil(s^2-(a^2+b^2)^2)/(2q^2)\rceil-1)$.
\end{theorem}
\begin{proof}
Use the tree of realizable prefixes through degree $2d$, which
determines the quotient by cross multiplication. At a common prefix
through degree $N-1$ the old pair is fixed, so sibling residuals
differ by $b^2(f_N-f'_N)=[z^N](AB'-A'B)$ and are
thus $q$-separated; all have modulus $\le s$. Choose $0<\eta<q/2$ with
\[
 (k+1)\big(2(q-\eta)^2+(q-\eta)^4/s^2\big)>s^2-(a^2+b^2)^2,
\]
possible even at equality in the quadratic term. By Lemma~\ref{dim:step}
at most $k$ choices have $|r|\ge q-\eta$; record positions and branch
numbers. Elsewhere ignore these branches. Whenever several remain,
all have $|r|\ge\eta$; record just the choice in order. There are
at most $s^2/(2\eta^2)$ such choices and at most $1+2s/q$ siblings.
Traversal decodes the record.
\end{proof}

\begin{theorem}\label{dim:bridge}
Let nonzero integral Laurent polynomials $A,B$ be coprime over $\mathbb{Q}$
and their combined support affinely span $\mathbb{Q}^n$, $n\ge1$. Order by a
real form $u$ injective on the lattice, translating the first exponent
to zero and exchanging the pair if necessary so $b=B_0\ne0$; put $a=A_0$.
For any $\epsilon>0$ and all large $D$, integer $v$ in $D$ times
a fixed small box about $u$ give $\gg D^n$ distinct quotients under
$X^\nu\mapsto z^{v(\nu)}$, with the same constants, degrees $O(D)$
and joint mean at most $\mathcal{E}(A,B)+\epsilon$. Constants may depend on
the pair and order.
\end{theorem}
\begin{proof}
Expand $A/B$ geometrically at $b$ in the monoid of support exponents,
finite below each $u$-level by positivity on nonzero generators.
Its series support spans $\mathbb{Q}^n$: otherwise a nonzero integral form
$\ell$ annihilates it and the twist $X^\nu\mapsto t^{\ell(\nu)}X^\nu$
gives $A_tB=B_tA$. Comparing powers of $t$ and using coprimality
shows that $A_t,B_t$ have a common multiplier relative to $A,B$.
Widths add, so this is a monomial; supports and $b$ force it to be
one, contradicting spanning.

Fix an initial segment containing $n$ independent exponents. In a
small box all generators retain half their weight or more, so only
finitely many comparisons are needed to preserve this segment and
its order. The positions of the corresponding nonzero coefficients
determine $v$. There are $\gg D^n$ integer choices, of degrees $O(D)$.
Majorize the joint logarithm by adding a small positive constant
inside it (means converge by integrability), then approximate uniformly
by a trigonometric polynomial. Outside $O(D^{n-1})$ vectors killing
one of its nonzero frequencies, its circle and torus averages coincide.
\end{proof}

\begin{lemma}\label{dim:rank}
In Theorem~\ref{dim:bridge}, let $n\ge1$ and suppose
$q\mid A_iB_j-A_jB_i$ for every pair of exponents, $q\ge1$,
with absent coefficients zero. Then
\[
 (a^2+b^2)^2+2nq^2<\mathcal{E}(A,B)^2 .
\]
\end{lemma}
\begin{proof}
Cross products of specializations have coefficients in $q\mathbb{Z}$ by
expansion. If the bound failed, the strict inequality in the proof
of Theorem~\ref{dim:project} would hold with $k=n-1$, $s=\mathcal{E}(A,B)+\epsilon$
and sufficiently small $\epsilon,\eta>0$, by the positive fourth
power term. Thus $O(D^{n-1})$ quotients would suffice, a contradiction.
\end{proof}

\begin{corollary}\label{dim:nrec}
An irreducible nonreciprocal integral Laurent polynomial $A$ has
$\dim P_A<2(M(A)^4-1)$.
\end{corollary}
\begin{proof}
In the support-difference lattice take $B$ the simultaneous inverse
of $A$ in its variables. Nonassociation implies coprimality.
Translate both first terms separately to zero in the same order.
Now $\mathcal{E}=2M(A)^2$, $a^2+b^2\ge2$; apply Lemma~\ref{dim:rank} with $q=1$.
\end{proof}

\subsection{Jumps and quotient chains}
\begin{theorem}\label{dim:project40}
Every nonzero integral Laurent polynomial $A$ admits a rational
linear image of $P_A$ which is a zonotope (a sum of segments up to
translation) of dimension at least $\dim P_A-45M(A)^4$.
\end{theorem}

For a polytope $P\subset V$ write $J_0(x)$ for its generic maximizing
vertex, $x\in V^*$. On a flag $0=U_0<\cdots<U_j$, $\dim U_i=i$,
choose $u_i\in U_i\setminus U_{i-1}$. For generic $x\in U_i^\perp$
define
\[
 J_i(x)=J_{i-1}(x+0^+ y_i)-J_{i-1}(x-0^+ y_i),
 \qquad y_i\in U_{i-1}^\perp,\quad y_i(u_i)>0 .
\]
Here $0^+$ denotes a sufficiently small positive perturbation.
Restrict the arrangement orthogonal to vertex differences at each
step, ignoring improper hyperplanes. Off its walls the jumps are
locally constant and independent of the transverse vector up to
orientation. A flag is active if its last jump is nonzero somewhere
generic. Each step then adjoins a wall normal, so active flags are
finite in number, rational for rational $P$, and end in
$\operatorname{span}(P-P)$. Their maximum length is the order
(zero for points).

Jumps add under Minkowski sums. For $x\in U_j^\perp$, the maximizing
face $P_x$ satisfies $J_j(P_x;z)=J_j(P;x+0^+z)$ for generic
$z\in U_j^\perp$: the gap to other vertices persists through all
smaller perturbations. Thus constant jumps persist on these faces.
For generic $x\in U_j^\perp$ the face $P_x$ is parallel to $U_j$:
a difference of maximizing vertices outside $U_j$ would impose a
proper hyperplane condition on $x$. Hence $J_j(P_x;z)$ is constant
in $z\in U_j^\perp$, since such $z$ are constant on the face.
If all further jumps vanish, a jump is constant by crossing one
wall at a time. Central symmetry gives $J_j(-x)=(-1)^{j+1}J_j(x)$
for $j\ge1$, starting from the constant sum of opposite vertices.
If every face is centrally symmetric, every second jump vanishes:
at a generic $x$ it is the constant jump on $P_x$, zero by parity.
Order at most one characterizes zonotopes: each edge direction has
a constant first jump, hence one segment per direction with that
vector reproduces all jumps, determining the maximizing vertex up
to translation. The converse follows by additivity.

Let $T_b=(3/2)^b$ for integers $b\ge0$, and $\mathcal C_b$ consist
of translates of linear images of $P_A$ with $M(A)^4\le T_b$.
These classes are closed under faces: pull back an exposing form,
replace it by a rational form exposing the same original face
(strict inequalities in a rational subspace), and apply Jensen after
clearing denominators. For a noncentrally symmetric member some
factor must be nonreciprocal, since Newton polytopes add by
multiplication of initial forms. By Corollary~\ref{dim:nrec} this factor
has fourth power of measure $>3/2$. Removing it gives
\[
 b\ge1,\qquad P=R+N,\qquad R\in\mathcal C_{b-1},\quad\dim N\le2T_b .
\]

\begin{lemma}\label{dim:order40}
Members of $\mathcal C_b$ have order at most $8T_b$.
\end{lemma}
\begin{proof}
At $b=0$ all faces are centrally symmetric. Inductively each
noncentrally symmetric member has order at most
$L=\max(8T_{b-1},2T_b)$ by the splitting. At the least even order
$l>L$, every jump on any member is zero: pass at a generic point
to the corresponding face and use either this bound or parity.
Now $l\le L+2\le8T_b$.
\end{proof}

For a chain $0=X_0<\cdots<X_d\subseteq V$ write $\pi_i$ for quotient
by $X_i$. Mark any steps $i$ admitting on $\pi_{i-1}P$ a flag of
length $r_i\ge2$ with constant nonzero last jump and terminal space
$U_i\subseteq X_i/X_{i-1}$. Its cost is $r_i$; unmarked steps cost zero.
\begin{lemma}\label{dim:chain40}
For $P\in\mathcal C_b$ the total cost is at most $30T_b$.
\end{lemma}
\begin{proof}
Class zero has no marks. Induct first for noncentrally symmetric
$P=R+N$ as above. Put $D=\operatorname{span}(N-N)$. Whenever the
marked jump on $\pi_{i-1}N$ is nonzero anywhere, $U_i\subseteq\pi_{i-1}D$,
so
\[
 r_i\le\dim(D\cap X_i)-\dim(D\cap X_{i-1}).
\]
Unmark these steps at total cost $\le2T_b$; the rest persist on $R$,
costing at most $30T_{b-1}$.

For arbitrary $P$, at the last mark $j$ the image $\pi_{j-1}P$
has a noncentrally symmetric face since its order is at least two.
Lift its exposing form to $x\in X_{j-1}^\perp$. The face $P_x$
is not centrally symmetric and retains all earlier marks by locality:
$x$ annihilates their terminal spaces and taking such faces commutes
with projection. Adding the last cost $\le8T_b$ gives
$10T_b+30T_{b-1}=30T_b$.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{dim:project40}]
In the direction space of $P_A$, repeatedly quotient by exactly
the terminal space of a longest active flag while the order is at
least two. Its final jump is constant, all spaces are rational,
and the cost equals the dimension lost. Take the least $b$ with
$T_b\ge M(A)^4$ and apply Lemma~\ref{dim:chain40}.
\end{proof}

\section{Signs and flags of faces}
\begin{theorem}\label{dim:power}
If $P$ has a rational zonotopal image of rank $r\ge2$, then
\[
 m\ge \tfrac14\log r-\tfrac12\log(1+m)-O(1).
\]
More precisely, for large $r$, with $N$ distinct generator directions,
$k=\lfloor r/4\rfloor$, $p=\lceil4\log_2\log(2k)\rceil$ and
$\alpha=(r-k-p)/(N-k)$,
\[
 m\ge\tfrac{1+\alpha}{4}\log\!\big(k/(1+m)^2\big)-O(1).
\]
\end{theorem}
\begin{proof}
Bounded $r$ in the first assertion is absorbed by its absolute constant,
since $m\ge0$. Henceforth take $r$ sufficiently large, define $k,p$
as above and assume $m\le\log k$, the other case being immediate.
For any primitive $u$ take the minimizer $g$ of Lemma~\ref{dim:ob}
with $R$ a power of two between $k^3$ and $2k^3$.
By Theorem~\ref{dim:main40} and Lemma~\ref{dim:loggrowth},
$E_u(g)\ll m\log(2k)$ and $0\le\int(g-f)\le 1/k$ for large $k$.

For a rational codimension-$p$ subspace $X$ of $\Lambda\otimes\mathbb{R}$ let
$D_X=(\Lambda\cap X)+2\Lambda$ and let $H$ be its annihilator.
The group consists of $2^p$ sign twists by saturation.
For $1\ne\eta\in H$, $T_\eta F=F(\eta\,\cdot)$ is integral and
coprime to $F$ over $\mathbb{Q}$. Indeed, it is irreducible, and if it were
associate to $F$, the sign would be constant on the support, hence
trivial on the difference lattice. Put $\delta=\int(g-f)$.
The coprime part of \eqref{dim:ar40}, or its proof with $G=T_\eta F$,
gives
\[
 \langle D_u g,T_\eta f\rangle\le m+\delta/2,\qquad
 \langle D_u g,T_\eta g\rangle\le m+\delta ,
\]
where the second estimate uses $D_u g\le1/2$ and $g\ge f$.
Averaging and using the direct bound at the identity gives
\begin{equation}\label{dim:par}
 \|g-f\|_1\le 1/k,\qquad
 \sum_{\nu\in D_X}D_u(\nu)|\widehat g(\nu)|^2
       \le m+1/k+C m\log(2k)/2^p .
\end{equation}
This holds also for nonprimitive $u$ by scaling.

Write $\pi P=\sum_{j=1}^N[0,b_j]$ up to translation, merging
parallel segments. The $b_j$ are rational since each is an edge
vector (expose by a generic form perpendicular to it).
Starting at $W_0=0$, at step $i\le k$ choose a nonzero rational form
$\theta_i$ annihilating $W_{i-1}$, scaled so $u_i=\theta_i\pi$ is
integral. Before sampling, choose a rational codimension-$p$ space
$V_i$ containing $W_{i-1}$ and the $r-i+1-p$ heaviest generators
outside $W_{i-1}$ by $|\theta_i(b_j)|$. These fit by dimension and carry
at least the fraction $(r-i+1-p)/(N-i+1)\ge\alpha$ of the total
weight $w=\sum_j|\theta_i(b_j)|$, since at least $i-1$ generators
already lie in $W_{i-1}$. Take $g^{(i)}$ from \eqref{dim:par} for
$u_i,X=\pi^{-1}V_i$. Sample $b_j$ with probability
$|\theta_i(b_j)|/w$ and set $W_i=W_{i-1}+\mathbb{R} b_j$. Almost surely
$\dim W_i=i$ and $\ker(\theta_i|_{W_i})=W_{i-1}$.

Set $\Lambda_i=\Lambda\cap\pi^{-1}W_i$, $q_i=1$ if $W_i\subset V_i$
and $q_i=2$ otherwise, and $\Gamma_i=\Lambda_{i-1}+q_i\Lambda_i
\subseteq D_X$. Then
\[
 d_i=\sum_{b_j\in W_i}|\theta_i(b_j)|,\qquad
 B_i=d_i^{-1}\sum_{\nu\in\Gamma_i\setminus\Lambda_{i-1}}
    |u_i(\nu)|\,|\widehat{g^{(i)}}(\nu)|^2 .
\]
Conditionally on the past, each frequency outside $\Lambda_{i-1}$
can occur only for $W_i=W_{i-1}+\mathbb{R}\pi\nu$, of probability $d_i/w$
if available. Thus \eqref{dim:par} gives
\[
 \mathbb{E} B_i\le m+1/k+C m\log(2k)/2^p=m+o(1),
 \qquad \mathbb{E}(1/q_i)\ge(1+\alpha)/2 .
\]

Fix the flag. A rational form annihilating $W_k$ and nonzero on
every generator outside it exists by avoiding finitely many proper
hyperplanes. Pull it back and clear denominators. The exposed face
$P_k$ projects onto a translate of the sum of segments in $W_k$.
Descending from $i=k$ to $1$, the two ends of $P_i$ in direction
$u_i$ both project onto translates of the sum in $W_{i-1}$; retain
as $P_{i-1}$ the one whose face polynomial has smaller measure.
Reverse $u_i$ if necessary so this is the lower end. These are
rationally exposed faces of $P$: add successively sufficiently small
positive rational multiples of the signed exposing forms, preserving
all earlier strict inequalities.

Let $a_i$ be the log modulus of the polynomial on $P_i$,
$a_{k+1}=f$, and $\mathbb{E}_i$ conditional expectation onto the characters
of $\Lambda_i$, $\mathbb{E}_{k+1}=I$. After a monomial shift each face has
support in $\Lambda_i$. Jensen gives
\[
 e_i=\mathbb{E}_{i-1}a_i-a_{i-1}\ge0,\quad
 \Delta_i=\int e_i,\quad\sum_{i=1}^{k+1}\Delta_i\le m,\qquad
 \mathbb{E}_i f-a_i=\sum_{j>i}\mathbb{E}_i e_j .
\]
For $i=k+1$ average first along the exposing circle and then over
the remaining complementary variables; $\int a_0\ge0$ by integrality.
The saturated inclusion $\Lambda_{i-1}\subset\Lambda_i$ admits a
primitive last coordinate $\lambda_i$ with this kernel. Orient it
by $u_i$ and shift powers to start at zero. The degree $D_i$ on
its circle satisfies $|u_i(\nu)|/d_i=|\lambda_i(\nu)|/D_i$ on
$\Lambda_i$, since the projected width is $d_i$. For its roots
$\alpha_b$ put $h_b=|\log|\alpha_b||$; the integral of $\sum_b h_b$
is the sum of the two Jensen losses, at most $2\Delta_i$.

Let $Q_i$ on this filtration level average the $q_i$ equal rotations
of the last angle $x$, projecting onto $\Gamma_i$. Write
$G_i=q_i Q_i\mathbb{E}_i g^{(i)}$, $b_i^*=q_i Q_i a_i$.
In $y=q_i x\bmod 2\pi$, up to a term from earlier variables,
\[
 b_i^*=\sum_b\log|1-e^{-q_i h_b}e^{i(y-q_i\arg\alpha_b)}|.
\]
Put $L=1+m$. For $L^2/k\le t\le1/10$ set $z=kt/L^2$, $s=t/D_i$
and let $T_i$ have multiplier $s|j|e^{-s|j|}$ in $y$.
With $\mathcal P_s(y)=\sinh s/(\cosh s-\cos y)$ set
\[
 \psi_i=\max_b s\mathcal P_s(y-q_i\arg\alpha_b),\qquad
 \phi_i=T_i\psi_i .
\]
These are measurable by measurable ordering of the finite root sets.
Conditionally on earlier angles,
$\int\psi_i\le t$, $\int\psi_i^2\le D_i s^2\coth s\le t(1+O(t^2))$
and $\|\psi_i\|_\infty\le3$. Thus $\phi_i$ are martingale differences
with second moments at most $2t$ and supremum at most 12 by Parseval
and $|s\partial_s\mathcal P_s|\le4\mathcal P_s$.
For any preceding indicator $J_i$,
\[
 -\int J_i b_i^*\phi_i\ge(t/2)\int J_i-t^2/2-q_i\Delta_i/2.
\]
Indeed $T_i b_i^*=(s/2)(D_i-\sum_b\mathcal P_{s+q_i h_b}
(y-q_i\arg\alpha_b))$; pairing each summand with its own kernel
gives at least $s\coth((2s+q_i h_b)/2)\ge1-q_i h_b/(2s)$.

Stop after the first partial sum of $\phi_i$ exceeding
$z^{1/6}\sqrt{kt}$ in modulus, with $J_i$ indicating inclusion of
step $i$. The stopped sum has second moment at most $2kt$ by
orthogonality, so $\int J_i\ge1-2z^{-1/3}$; every stopped prefix
has modulus $\le z^{1/6}\sqrt{kt}+12$. Since $Q_i$ fixes $J_i\phi_i$,
\[
 \sum_i\int J_i\phi_i(G_i-b_i^*)/q_i
 =\sum_i\int J_i\phi_i(g^{(i)}-f)
   +\sum_{j=2}^{k+1}\int e_j\sum_{i<j}J_i\phi_i
 \le12+m(z^{1/6}\sqrt{kt}+12)\ll kt z^{-1/3}.
\]
Complete the square against $J_i\psi_i$ and use $\sum\Delta_i\le m$
to obtain
\[
 \sum_i\frac{\|T_iG_i\|_2^2}{q_i}
 \ge\sum_i\frac{-\int J_iG_i\phi_i-\tfrac14\int J_i\psi_i^2}{q_i}
 \ge \frac t4\sum_i q_i^{-1}-O(kt(t+z^{-1/3})).
\]
Parseval gives $\int_0^\infty\|T_iG_i\|_2^2\,dt/t^2=q_iB_i/2$:
the new index is $\lambda_i(\nu)/q_i$ and
$\int_0^\infty(ta e^{-ta})^2dt/t^2=a/2$ for $a\ge0$.
Integrate the inequality against $dt/t^2$ on the indicated interval
and average over flags. Since $\int_{L^2/k}^{1/10}(t+z^{-1/3})\,dt/t
\ll1$, this yields
$k(m+o(1))/2\ge k(1+\alpha)\log(k/L^2)/8-O(k)$, proving both claims.
\end{proof}
For example, $N=r+O(r/\log r)$ gives $1-\alpha=O(1/\log r)$,
hence $M(F)\gg\sqrt r/\log(2r)$. Theorem~\ref{dim:thm:gp41}
below removes this logarithmic loss even for $N=O(r)$.

\begin{proof}[Proof of the rank bounds in Theorem~\ref{dim:dim40}]
Theorem~\ref{dim:project40} gives a rational zonotopal
image with $r\ge n-45e^{4m}$. If $r<n/2$ then $n\le90e^{4m}$.
Otherwise Theorem~\ref{dim:power} gives $n\ll e^{4m}(1+m)^2$, after
enlarging the constant for bounded ranks. In both cases
\[
                       n\ll M(F)^4(1+\log M(F))^2.
\]
If $m>\log(2n)$ the conclusion is immediate. Otherwise substitute
$m\le\log(2n)$ into the last factor.
\end{proof}

\subsection{Uniform gap and factor ranks}
The next estimate proves the remaining assertion of Theorem~\ref{dim:dim40}.
\begin{corollary}\label{dim:gap40}
There is an absolute $c_1>0$ such that $m(F)\ge c_1$ for every
irreducible integral Laurent polynomial of rank at least two.
\end{corollary}
\begin{proof}
Choose a primitive integral direction separating the support, with
width $w$. The sum of the radial deviations $h_b=|\log|\alpha_b||$
of the slice roots, integrated over the other variables, is at most
$2m$, since both endpoint coefficients are nonzero integers up to
characters. In the Poisson test of Theorem~\ref{dim:power} take $q=1$, $D=w$, $t=1/10$,
$s=t/w$, with no conditioning or stopping. Thus
\[
  \psi=\max_b s\mathcal P_s(x-\arg\alpha_b),\quad
  T_s(j)=s|j|e^{-s|j|},\quad
  -\langle f,T_s\psi\rangle\ge t(1-t)/2-m/2.
\]
Indeed each root contributes at least $(s/2)(1-h_b/(2s))$
before averaging and subtracting the constant-mode cost $t^2/2$.
For the minimizer $h$ at penalty one, $\delta=\|h-f\|_1$,
we have $\|T_s\psi\|_\infty\le12$ and
$\|T_sh\|_2^2\le t E_u(h)$ since $(a e^{-a})^2\le a$.
Consequently
\[
 t(1-t)/2\le m/2+12\delta+\sqrt{2t}\sqrt{tE_u(h)}
             \ll m+\sqrt m
\]
by Theorem~\ref{dim:main40}. The left side is fixed and positive.
\end{proof}

\begin{corollary}\label{dim:total40}
For any nonzero integral Laurent polynomial $A$ put $M=M(A)$.
With factors counted with multiplicity,
\[
      \sum_{\substack{B\mid A\ \mathrm{irreducible}\\ \dim P_B\ge 2}}
                  \dim P_B\ll M^4(1+\log M)^2.
\]
In particular, after removing all rank-one factors, the dimension
of the remaining Newton polytope satisfies the same bound.
\end{corollary}
\begin{proof}
Use primitive representatives up to monomials and signs.
With $x=m(B)$ the preceding gap and Theorem~\ref{dim:dim40}, in the
form proved above, give $\dim P_B\ll (e^{4x}-1)(1+x)^2$.
Sum, using $x\le\log M$ and
$\sum (e^{4x}-1)\le e^{4\sum x}-1\le M^4-1$.
Dimension of a Minkowski sum is at most the sum of dimensions.
\end{proof}

The same rank bound for products with no positive-rank factor
of measure one is equivalent to Lehmer's conjecture. Indeed a univariate
gap bounds the number of remaining rank-one factors by $O(\log M)$,
each being univariate in a primitive character. Conversely, for
irreducible univariate $P$ with $x=m(P)>0$ tending to zero, the
products $\prod_{i\le\lfloor1/x\rfloor}P(X_i)$ have unbounded rank
and measure at most $e$, with all factors still irreducible.

\section{A nearly quadratic projection loss}
\begin{theorem}\label{dim:proj41}
For every nonzero integral Laurent polynomial of measure $T$, a
rational zonotopal image loses at most
\[
 O\big(T^2\exp(100\sqrt{1+\log T})\big)
   = O_\epsilon(T^{2+\epsilon})\qquad(\epsilon>0)
\]
dimensions. Reducible polynomials are allowed.
\end{theorem}

\subsection{Discrepancies along a flag}
For real weights $a_j$ and complex polynomials $p_j(0)=1$, $1\le j\le3$, put
$s_j=m(p_j)$, $u=\sum_j a_j\log|p_j|$, $|a_j|\le N$, $N\ge1$.
If $\sum_j a_j\log p_j$ first differs from zero at $cz^l$, then
\begin{equation}\label{dim:fd41}
 |c|\ll N e^{\sum s_j}\left(\sum s_j+\|u\|_1\right).
\end{equation}
Indeed write $p_j=I_j\exp G_j$ by reflecting interior zeros, with
$I_j$ inner and $G_j(0)=s_j$. Multiply the logarithmic derivative
$z\partial_z\sum a_j\log p_j$ by $I=\prod I_j$, extract degree $l$
and divide by $l$. The result is $ce^{-\sum s_j}$. In the term
$(z\partial_z I_j)\prod_{k\ne j} I_k$, the contribution of the
other factors' constant term costs at most
$|[z^l]I_j|\le1-e^{-2s_j}\le2s_j$ by averaging over $l$th roots
of unity and applying Schwarz--Pick in $z^l$. The remaining convolution
costs $O(\sqrt{s_j\sum_{k\ne j}s_k})$ by Parseval and Cauchy--Schwarz
on nonconstant modes. The positive coefficients of $\sum a_jG_j$
for real $a_j$ are twice those of $u$ (expand linear factors, also
in $L^1$ for circle zeros). Thus the outer contribution is twice
the integral of $uz^{-l}$ times the Fej\'er mean
$\sum_{k<l}(1-k/l)[z^k]I\,z^k$, of modulus at most one.

In ordered coordinates $Y_1,\ldots,Y_d$ descend from three nonzero
integral polynomials $A,U,B$, taking either end in $Y_i$ at level
$i$ to obtain $A_{i-1},U_{i-1},B_{i-1}$ from $A_i,U_i,B_i$;
zero widths persist. Ends need not agree. Here subscripts denote
levels within one descent. Put $g_i=a\log|A_i|+\log|U_i|-\log|B_i|$,
$1\le a\le N$. Write $E_{i-1}$ for averaging in $Y_i$, $s_i$ for
the sum of the three nonnegative Jensen differences such as
$E_{i-1}\log|A_i|-\log|A_{i-1}|$, and $b_i=s_i+E_{i-1}|g_i-g_{i-1}|$.
If $S=m(A)+m(U)+m(B)$, $H=\|g_d\|_1$, then
\[
 \sum_i\int s_i\le S,\quad \|g_i\|_1\le H+NS,\qquad
 \sum_i\mathrm{GM}(b_i)^2\ll D^2,\quad D=1+H+NS ,
\]
where $\mathrm{GM}(b)=\exp\int\log b$ may vanish. The first bounds
follow by telescoping and $|E_{i-1}g_i-g_{i-1}|\le Ns_i$.
For the last, put $\Phi(x)=\sqrt{D^2+x^2}$, $x=g_{i-1}$,
$v=g_i-x$, $L=E_{i-1}|v|$. The Taylor remainder dominates
$cD^2v^2/((D+|x|)^2(D+|x|+|v|))$ by integrating $\Phi''$ up to
parameter $(D+|x|)/(2(D+|x|+|v|))$. Conditional Cauchy--Schwarz gives
\[
 R_i=E_{i-1}\Phi(g_i)-\Phi(x)+Ns_i
 \gg\frac{D^2 L^2}{(D+|x|)^2(D+|x|+L)},\qquad \sum_i\int R_i\ll D .
\]
Hence $D^2 b_i^2\ll(D+|x|)^2(D+|x|+b_i)(R_i+s_i)$.
Take geometric means and use $\int(|x|+b_i)\ll D$ to conclude.

At a common end orient $Y_i$ accordingly, remove initial powers
and divide each polynomial by its constant coefficient. For the
first nonzero logarithmic coefficient $c_i$ with weights $(a,1,-1)$,
\eqref{dim:fd41} applies almost everywhere: over the preceding fraction
field the first index is unchanged off a null set. Thus
\begin{equation}\label{dim:ineq41}
 |c_i|\ll N e^{s_i} b_i,\qquad
 \exp\int\log|c_i|\ll N e^{\int s_i}\mathrm{GM}(b_i).
\end{equation}

\subsection{Extremal chains}
\begin{proof}[Proof of Theorem~\ref{dim:proj41}]
Use the rational chains of Lemma~\ref{dim:chain40}, requiring equality
$U_i=X_i/X_{i-1}$ at each mark, in arbitrary ambient lattices.
For a polynomial of measure $T$ put
$h=1+\log T$, $N=\lceil\sqrt h\rceil$, $\theta=e^{-4N}$ and
$W(T)=T^2e^{100\sqrt h}$. Under any cap on $T$, the supremum of
cost divided by $W(T)$ is finite by Lemma~\ref{dim:chain40}.
If these suprema are unbounded, choose examples within a factor
$1+\theta$ of them, using the smaller $\theta$ of the cap in the
selection. Along a sequence $T\to\infty$ their costs $R\ge W(T)$
satisfy, for every polynomial $L$ of measure $\le T$ carrying cost $r'$,
\begin{equation}\label{dim:ext41}
 r'\le(1+\theta)R\,W(M(L))/W(T)
    \le(1+\theta)R\,(M(L)/T)^2 .
\end{equation}

Refine marked blocks by their flags, unmarked ones arbitrarily, and
complete the chain by unmarked coordinates. A basis adapted to the
saturated sublattices gives one coordinate per level. Each descent
will use at most the highest $b=\lfloor\theta R\rfloor$ remaining
marked levels, possibly crossing unmarked ones. Earlier complete
marks persist under any later end choices by locality after projection.
Within a marked block the last jump is the difference of the two
prefix jumps on its ends: in the quotient by earlier blocks the
current polytope lies, up to translation, in the prefix space, and
the defining perturbations evaluate the two ends first. In particular
one can preserve a nonzero prefix jump by choosing an appropriate end.
Count any remaining singleton prefix as unmarked. After at most $N$
descents the retained cost is at least $R-N(b+1)=(1-O(N\theta))R$.

We construct successive triples $(A_a,U_a,B_a)$, now indexed by
stage $a$, with $A_a$ carrying this retained chain. For $1\le a\le N+1$
the inductive bounds are
\begin{equation}\label{dim:ind41}
 M(A_a)\le T,\qquad M(B_a)\le T\exp(-40(a-1)\sqrt h),\qquad
 m(U_a)\ll 2^aN^2\theta .
\end{equation}
Also $H_a=\|a\log|A_a|+\log|U_a|-\log|B_a|\|_1=O(N^2h)$.
Start with $A_1=B_1=F$ the extremal polynomial and $U_1=1$.
Within stage $a$ denote the three polynomials at level $i$ by $\widetilde A_i,\widetilde U_i,\widetilde B_i$.

\paragraph{The first descent.}
At the top of each marked block choose ends of the two copies so
their prefix jumps differ: varying the first choice changes its
jump by a nonzero amount. At each lower level choose common ends
preserving the difference by subtraction, using either common end
at the last level. At each such common level the discrepancy is
nonzero: otherwise $\widetilde A_i/\widetilde B_i$ is independent of $Y_i$ up to a monomial,
and cross multiplication gives equal last jumps, since polytopes
in earlier coordinates contribute none. There are at least
$b/2-O(1)$ such levels among the first $b$ marks counted by coordinate.
Choose one with $\mathrm{GM}(b_i)\ll h/\sqrt b$. At its first
discrepancy index $l$ put $P=\widetilde A_{i-1}$, $Q=\widetilde B_{i-1}$ and
\[
 B_2=[Y_i^l](\widetilde A_i Q-\widetilde B_i P)=P Q c_i,\qquad U_2=1 .
\]
This is nonzero integral, and \eqref{dim:ineq41} gives
$M(B_2)\ll T^2 h/\sqrt b$ (use weight bound one in both estimates).
Take $A_2=P$ or $Q$ with nonzero remaining prefix jump, either if
the block ends. The ratio $A_2^2/B_2$ equals $P/Q$ or $Q/P$ divided
by $c_i$.

\paragraph{The large factor at subsequent stages.}
For $2\le a\le N$ choose common ends preserving nonzero prefix jumps
of $A_a$, arbitrarily on unmarked steps. At every level through the
first $b$ marked coordinates, including the level just below, $\widetilde A_i$
has retained cost $(1-O(N\theta))R$. This is at most the sum of ranks
of its irreducible factors of rank at least two: rank-one factors
have no such jumps, and the span of the other factor directions
pays for all marks by the intersection inequality in Lemma~\ref{dim:chain40}.
By Corollaries~\ref{dim:gap40} and \ref{dim:total40} there are $O(h)$ such
factors, each of rank $\ll M(L)^4h^2$. Thus one unique factor $L_i$
satisfies
\[
 M(L_i)\ge c R^{1/4}/h^{3/4}\ge T^{1/2}e^{20\sqrt h}
\]
for large $T$ with absolute $c>0$; uniqueness follows from
$M(\widetilde A_i)\le T$. Its complement has
higher-rank sum $O(T^2h^2e^{-80\sqrt h})=o(\theta R)$.
Unmark the blocks where this complement contributes any nonzero
last jump; their cost is at most that sum by the same intersection
argument. The remaining marks on $L_i$ and \eqref{dim:ext41} give
\[
 (1-O(N\theta))R\le(1+\theta)R\,(M(L_i)/T)^2,
 \qquad m(\widetilde A_i/L_i)=O(N\theta).
\]
In particular the complement now has no higher-rank factors at all,
by Corollary~\ref{dim:gap40}. Thus every marked level whose current
prefix has length at least two has positive $Y_i$-width on $L_i$:
its nonzero jump must come from $L_i$, whose projected span contains
the entire prefix. There are $\gg b$ such levels, as only one per
block can be lost. Moreover $L_i$ cannot divide $\widetilde B_i$ or $\widetilde U_i$ by
\eqref{dim:ind41}, Jensen and $M(L_i)\gg T$.

\paragraph{Divisibility.}
At each of these levels $\widetilde A_i^a \widetilde U_i/\widetilde B_i$ is nonconstant in $Y_i$ up to
a monomial by the uncancelled factor. Choose one with
$\mathrm{GM}(b_i)\ll (1+H_a+Nh)/\sqrt b$. Write
$P=\widetilde A_{i-1}$, $Q=\widetilde B_{i-1}$, $V=\widetilde U_{i-1}$, $L=L_{i-1}$, $C=P/L$.
At the first logarithmic discrepancy $l$ the integral polynomial
\[
 D_l=[Y_i^l](\widetilde A_i^a \widetilde U_i Q-P^a V \widetilde B_i)=P^a V Q c_i\ne0
\]
is divisible by $L^{a-1}$. Indeed in the preceding Laurent ring
over $\mathbb{Q}$ localized at $(L)$, $V,Q$ are units. Through order $l-1$
the power $(\widetilde A_i/P)^a$ agrees with $(\widetilde B_i/Q)/(\widetilde U_i/V)$, hence extracting
its formal root with constant one puts the coefficients of $\widetilde A_i/P$
through that order in the local ring (only division by $a$ is needed).
Thus every coefficient of $\widetilde A_i$ below $l$ is divisible
by $L$. At total degree $l$ at least $a-1$ of the $a$ indices are below $l$.
Primitivity of $L$ and Gauss's lemma give integral divisibility.
Set
\[
 A_{a+1}=P,\quad U_{a+1}=C^{a-1}V^2,\quad
 B_{a+1}=D_l/L^{a-1}=P C^{a-1}V Q c_i .
\]
Here the new subscripts denote stages. The new ratio
$A_{a+1}^{a+1}U_{a+1}/B_{a+1}$ equals $P^a V/(Q c_i)$.

\paragraph{Uniform estimates.}
In every step $S\ll h$ by the input bounds. Equation~\eqref{dim:ineq41}
and $\int b_i\ll H_a+Nh$ give
$\int\log^+|c_i|\ll h+\log(2+N(H_a+Nh))$ by Jensen.
The nonzero integral numerator before division gives
$\int\log|c_i|\ge-O(Nh)$. The new ratio identities and conditioning
therefore imply
$H_{a+1}\le H_a+C_0(Nh+\log(2+H_a))$ with absolute $C_0$.
From $H_1=0$ induction gives $H_a\le C_1(a-1)Nh$ for $a\le N+1$:
on this range the logarithm of the proposed bound plus two is
$o(Nh)$, so $C_1=3C_0+1$ suffices for large $T$.
Also $m(U_{a+1})\le2m(U_a)+O(N^2\theta)$, proving the last
bound of \eqref{dim:ind41} by summation, with $2^{N+1}N^2\theta=o(1)$.
In particular, uniformly in every stage,
\[
 M(C)^{a-1}\le\exp(O(N^2\theta)),\qquad
 M(U_a)\le\exp(O(2^N N^2\theta)).
\]
Both are bounded by two for large $T$. The factor $e^{\int s_i}$
in \eqref{dim:ineq41} converts $M(P)M(V)M(Q)$ exactly to
$M(\widetilde A_i)M(\widetilde U_i)M(\widetilde B_i)$, at most $T M(U_a)M(B_a)$ in stage notation.
Thus, including the first descent,
\[
 \frac{M(B_{a+1})}{M(B_a)}
 \le C_2 N^3h\,T/\sqrt{\theta R}
 \le C_2 N^3h\,e^{2N-50\sqrt h}\le e^{-40\sqrt h}
\]
with absolute $C_2$. This closes the simultaneous induction without
assuming a bound for the next comparison polynomial. At $a=N+1$
it forces $M(B_a)<1$, impossible. Hence the cost is $O(W(T))$;
apply the exact quotient chain of Theorem~\ref{dim:project40}.
\end{proof}

If $P_F$ has $v$ vertices, this also gives
$n-\log_2 v\ll T^2\exp(100\sqrt{1+\log T})$: projection cannot
increase vertex count and a rank-$r$ zonotope has at least $2^r$
vertices, by prescribing signs on a basis of generators. Distinct
generic sign patterns give different vertices since a maximizing sum
must maximize each segment separately.

\section{Square-root bounds and vertex growth}
\subsection{Parallelotope images}
\begin{theorem}\label{dim:thm:boxes41}
If $P$ has a rational parallelotope image of rank $r$, then
$M(F)\gg\sqrt r$. In particular a rational zonotopal image of rank
$l$ with $N$ directions gives $M(F)\gg\sqrt{N/(N-l+1)}$.
\end{theorem}
For the deduction, the row space of the rational generator matrix
has codimension $N-l$ and thus meets every coordinate space on
$N-l+1$ indices nontrivially. Use disjoint such blocks and the
corresponding linear forms to get a box of rank $\lfloor N/(N-l+1)\rfloor$.

\paragraph{Two circle estimates.}
For the log modulus $a$ of a degree-$d$ polynomial with nonzero
constant term, $d\ge1$, let $D=|j|/d$ on Fourier modes and take the
obstacle minimizer $h$ at penalty $R>0$. Write $E=\int hDh$,
$\delta=\int(h-a)$, $U=2Dh$, and $H$ for the sum of absolute log
moduli of the roots. The variational proof of Lemma~\ref{dim:ob} uses
neither integrality nor irreducibility. It gives
$-R\le U\le1$, $U=-R$ on $\{h>a\}$, and $\int U^2\le R$ by zero mean.
We claim that for some absolute $1/2\le R_*<1$,
\begin{align}
 2E+(R_*-1)\delta&\ge0 &&(R=R_*),\label{dim:eq:small41}\\
 2E+(R-p)\delta&\ge\log R-O(1+RH) &&(R\ge2,\ p\le R/2).
 \label{dim:eq:large41}
\end{align}
For $1/2\le R\le1$, $h$ is continuous by the integrable inverse
kernel, so $\{V=h-a>0\}$ is open and is not the whole circle by
contact and zero mean. At each contact point $x$ the Poisson average
$P_s V(x)$ at multiplier $e^{-s|j|}$ is $\le sd$ since $DV\ge-1$
and $V$ is continuous there. At an endpoint of each component $I$,
Fatou applied to $P_s V(x)/s$ gives $\int_I V\ll d|I|^2$, since
the limiting kernel on $I$ dominates $c/|I|^2$. For finitely many
components let $b$ sum fixed nonnegative smooth bumps scaled to
their middle halves with heights $|I|$. Each has energy
$O(|I|^2/d)$ by Cauchy--Schwarz on the function and its derivative;
cross terms are nonpositive by disjointness and the positive Poisson
kernel. Thus
\[
 \sum_I|I|^2\ll-\int bDh\le\sqrt{E\int bDb}
 \ll\sqrt{E d^{-1}\sum_I|I|^2}.
\]
Exhaustion yields $\delta\ll E$, proving \eqref{dim:eq:small41} for
$R_*$ close to one. For \eqref{dim:eq:large41} use the Poisson test
of Theorem~\ref{dim:power} with $q=1$, $s=t/d$ and multiplier
$T_s=s|j|e^{-s|j|}$. It gives
\[
 \|T_s h\|_2^2\ge-\int hT_s\psi-\tfrac14\int\psi^2
 \ge t/4-O(t^2+H)-12\delta.
\]
Integrate against $4\,dt/t^2$ from $100/R$ to $1/10$. The full
left integral is $2E$, the gap costs $\le0.48R\delta$, and bounded
$R$ are harmless.

\begin{proof}[Proof of Theorem~\ref{dim:thm:boxes41}]
In rational box coordinates descend from $A_r=F$ to a smaller-measure
end $A_{i-1}$ in coordinate $i$. As in Theorem~\ref{dim:power} write
$a_i=\log|A_i|$, $m_i=m(A_i)$, $b_i=m-m_i$, and condition on
characters over the first $i$ axes, including the kernel. Then
\[
 e_i=\mathbb{E}_{i-1}a_i-a_{i-1}\ge0,\quad\Delta_i=\int e_i=m_i-m_{i-1},
 \qquad Z_i=\mathbb{E}_i f-a_i=\sum_{j>i}\mathbb{E}_i e_j\ge0 .
\]
For $1\le i<r$ the width of $A_i$ in coordinate $i$ equals that
of $F$, so its normalized multiplier $D_i$ on the primitive last
angle is $|j|/d_i$ for the actual degree $d_i$. The root sum satisfies
$\int H_i\le2\Delta_i$. Choose $R_i$ from a finite set using preceding
variables only. Circle minimizers $h_i$ can be taken measurably:
for each fixed penalty minimize on the product torus as in
Lemma~\ref{dim:ob}; the derivative bounds and contact rule imply the
variational inequality on almost every circle separately. Select by
the preceding variables. With the preceding circle notation,
\begin{equation}\label{dim:eq:cross41}
 2m-b_i\ge\int (2E_i+(R_i-1)\delta_i)+\int Z_iU_i .
\end{equation}
Indeed $A_i$ is coprime to $F$ by smaller projected dimension.
The mixed resultant gives
$2\langle f,D_i e^{-sD_i}a_i\rangle\le m+m_i+s/2$.
Replacing $a_i$ by $h_i$ costs at most $\int\delta_i$ since
$D_i e^{-sD_i}f\le1/2$. Let $s\downarrow0$ and use contact,
$\int a_iU_i=\int(2E_i+R_i\delta_i)$.

Group consecutive indices by $L\le1+b_i<2L$ for dyadic $L\ge1$.
Discard the first in each group so that $\sum\Delta_i\le2L$ there.
For a group with $k\ge64L^2$ retained indices put
$R=k/(16L^2)$, $H=k/L$. Start at stage $j=0$ with penalty $R/8^j$.
Advance to the next stage, resetting the sum, after the absolute
sum of $U_i$ in this stage first exceeds $H/2^j$. When the penalty
would fall below two, use $R_*$ permanently.

Conditionally on reaching an ordinary stage its exit probability is
at most $k(R/8^j)/(H/2^j)^2\le1/16$ by orthogonality of stopped
increments. Thus $\mathbb{E}\log(R/R_i)=O(1)$ even including the fallback,
and every prefix sum of ordinary increments is
$O(\sum_j(H/2^j+R/8^j))=O(H)$. By \eqref{dim:eq:small41}--\eqref{dim:eq:large41}
the first integrals in \eqref{dim:eq:cross41} sum to at least
$k\log R-O(k+RL)$. With $J_i$ indicating ordinary stages,
\[
 \sum_i\int Z_i J_iU_i=\sum_j\int e_j\sum_{i<j}J_iU_i\ge-O(HL),
\]
since the total $\int e_j$ beyond the first retained index is at
most $2L$. Fallback terms cost at most $R_*\sum_i b_i$.
Consequently $2m\ge\log k-2\log L+(1-R_*)(L-1)-O(1)$.
Summing $k\ll e^{2m}L^2e^{-(1-R_*)L}$ gives $O(e^{2m})$;
short groups and discarded indices contribute $O((1+m)^2)$.
\end{proof}

\subsection{Many segment directions}
\begin{theorem}\label{dim:thm:gp41}
Suppose $P$ has a rational zonotopal image of rank $r$ with $N$
distinct directions. If $N\le r^{5/4}/\log^3(2r)$ then
$M(F)\gg r/\sqrt N$; in particular $M(F)\gg_A\sqrt r$ for $N\le Ar$.
If every $r$ generators are independent and $N\le r^{3/2}/\log^5(2r)$,
then $M(F)\gg\sqrt r$.
\end{theorem}
\begin{proof}
Take $r$ large, $\ell=\log(2r)$ and write $\pi$ for the projection.
Select $s=\lfloor r/2\rfloor$ generators $b_i$ successively, with
rational forms $v_i$ killing earlier choices, $u_i=v_i\pi$ integral,
and $p_i=w_{u_i}(F)/|v_i(b_i)|\le2N/\sqrt r$. Indeed in rational
quotient coordinates the orthogonal projector onto the row space of
the generator matrix has trace at least $r/2$. Some diagonal entry
$l\ge r/(2N)$ has row of Euclidean norm $\sqrt l$, hence $\ell^1$
norm $\le\sqrt{Nl}$. Use this row, clearing denominators.

In the independent case keep all $s$. Otherwise retain each with
probability $s/(2N)$. Any extra generator in their original span
requires at least two chosen vectors, by nonparallelism. The expected
number of extras still spanned is at most $N(s/(2N))^2$. Delete one
needed vector per such extra. Some outcome leaves $t\ge s^2/(4N)$
ordered choices. In either case their span $W$ contains no other
generator, $t\gg r^{3/4}$ and $\max p_i=O(t/\ell^5)$.
It suffices to treat $m\le\tfrac12\log t$.

Expose the box parallel to $W$ by a rational generic form killing
$W$ as above. Its lifted face polynomial $A$ has $a=\log|A|$,
$m(A)\le m$. Every factor projects onto a box in a subset of these
axes: the support functions of Minkowski summands are linear on
each orthant by convexity, and continuity across walls makes each
gradient coordinate depend only on its own sign. For a factor $C$
of projected rank $l\ge2$, Theorem~\ref{dim:thm:boxes41} and
Corollary~\ref{dim:gap40} give $l\ll M(C)^2-1$. Their ranks thus sum
to $O(M(F)^2)$ by multiplicativity. If the sum reaches $t/2$ we
are done. Otherwise discard the affected axes, leaving $k\ge t/2$.
Group the factors projecting onto each retained axis into $H_i$,
with $a_i=\log|H_i|$, $m_i=m(H_i)$; then
$w_{u_i}(H_i)=|v_i(b_i)|$ and $\sum_i m_i\le m$.

Write $\mathbb{E}_V$ for projection onto characters in $\pi^{-1}V$;
$Z=\mathbb{E}_W f-a\ge0$ by Jensen, $\int Z\le m$. Conditional on kernel
phases, the primitive angles on the retained lines are independent
uniform variables, independent also of characters over discarded
directions: no nontrivial combination of their primitive lifts lies
over the discarded span. This character test requires no saturation
of their joint span. Up to monomials $H_i$ uses only the kernel and
angle $i$, and $a-\sum_i a_i$ uses no retained angles.

Take the circle obstacles for $a_i$ with multiplier $D_i=|j|/d_i$
at its actual degree. First at $\rho=1/\ell$ we have
\begin{equation}\label{dim:eq:onecost41}
 \int\delta_i(\rho)\le(1+p_i/\rho)m .
\end{equation}
Indeed for $V_i=\mathbb{R} b_i$ the competitor
$G_i=\mathbb{E}_{V_i}f-\mathbb{E}_0(a-a_i)$ satisfies $G_i-a_i=\mathbb{E}_{V_i}Z$.
Apply the mixed resultant to $F(X),F(\eta X)$ with $\eta$ varying
on the connected torus annihilating $\pi^{-1}V_i$. In free torus
parameters these polynomials are integral and coprime: association
would force every support difference into $\pi^{-1}V_i$. Averaging
the twist gives
$2\langle G_i,D_i e^{-sD_i/p_i}G_i\rangle/p_i\le2m+s/2$,
since $D_{u_i}=D_i/p_i$ here and the subtracted term is constant
in this angle. Let $s\downarrow0$ and test the minimum on $G_i$.

Now choose $R_i$ from the kernel and preceding retained angles.
As in \eqref{dim:eq:cross41}, the mixed resultant for $F,H_i$ gives
\[
 m+p_i m_i\ge\int(2E_i+(R_i-p_i)\delta_i)+\int ZU_i .
\]
Indeed $u_i$ kills preceding phases, so the multiplier is still
$D_i/p_i$ on the selected obstacle. Replacement costs $\int\delta_i$
before multiplication by $p_i$; all other terms of $a$ pair to zero
with $U_i$ by its conditional zero mean.

Put $R=k/\ell^4$, $T=k/\ell$; then $p_i\le R/2$ for large $r$.
Use $R_i=R$ until the absolute sum of $U_i$ first exceeds $T$,
then $\rho$. Conditional on kernel phases the all-$R$ increments
are independent, centered, bounded by $R$ with variance $\le R$.
Taylor expansion bounds their exponential moments by $e^{2v^2R}$
for $|v|\le1/R$. Exponential Markov with $v=\pm T/(4kR)$ and a
union bound over prefixes give switching probability $\le e^{-c\ell^2}$.
The actual sum is $\ge-T-R-k\rho$, so the $Z$ terms cost $O(k)$.
On ordinary steps apply \eqref{dim:eq:large41}, with integrated root
sum $\le2m_i$ by Jensen at both ends. On fallback steps the expected
loss is at most $e^{-c\ell^2}p_i(1+p_i/\rho)m$ by \eqref{dim:eq:onecost41},
since the fallback circle gap depends only on kernel phases. Summing
gives $km\ge k\log R-O(k+Rm+m\max_i p_i)$, contradicting
$m\le\tfrac12\log t$ for large $r$.
\end{proof}

\subsection{Vertex counts and binary images}
\begin{theorem}
If $P$ has $v\le A^n$ vertices for fixed $A>1$, then
\[
 M(F)\gg_A\sqrt n\,e^{-50\sqrt{1+\log n}}
 \gg_\epsilon n^{1/2-\epsilon}.
\]
For a zonotope itself one has $M(F)\gg_A\sqrt n$ under the same
vertex bound. If $v\le n^{\alpha n}$, $0<\alpha<1/4$, then
$M(F)\gg_{\alpha,\epsilon}n^{(1-\alpha)/2-\epsilon}$.
\end{theorem}
\begin{proof}
For a rank-$r$ rational zonotope let $L$ be the fewest remaining
nonzero directions after quotient by at most $k<r$ generators.
There are at least $\binom Lk$ vertices. Indeed they correspond
to chambers of the dual generator arrangement by the sign argument
above. Deletion and restriction split the chamber count additively:
the cut chambers contribute exactly the restricted count.
Restriction amounts to quotienting by one generator and merging
parallel classes. After $i$ deletions and $j$ restrictions at most
$i$ hyperplanes are missing from the corresponding full restriction,
since restriction cannot increase this deficit. Thus one can split
until depth $L$ or $k$ restrictions. The positions of $k$ restrictions
give $\binom Lk$ paths to nonempty leaves.

Set $T=M(F)$. If $n\le2C T^2 e^{100\sqrt{1+\log T}}$ with $C$ from
Theorem~\ref{dim:proj41}, compare $T$ with $\sqrt n$ for the first claim.
Otherwise project to a zonotope of rank $r\ge n/2$ with at most $v$
vertices, starting directly at $r=n$ for zonotopes. With
$k=\lfloor r/2\rfloor$, $\binom Lk\ge(L/k)^k$ for $L\ge k$
implies $L\ll_A r$ for large $r$. The minimizing quotient has rank
at least $r/2$; apply Theorem~\ref{dim:thm:gp41}.
For the last assertion assume $T\le n^{(1-\alpha)/2}$, so projection
loses $o(n)$ dimensions. Take $k=\lfloor(1-\delta)r\rfloor$ with
$\alpha/(1-\delta)<\min(1/4,\alpha+2\epsilon)$, $\delta>0$.
Then $L\le n^{1+\alpha/(1-\delta)+o(1)}$ and rank at least $\delta r$
remains. Apply the first bound of Theorem~\ref{dim:thm:gp41}.
\end{proof}

This covers multiaffine polynomials: in affine dimension $n$, some
$n$ coordinate projections separate their binary supports. More
generally, if an integral affine map sends the support into
$S\subseteq\{0,1\}^r$, with $S$ the image, its VC dimension $d$
(the most coordinates realizing every binary pattern) satisfies
\[
 d\ll M(F)^2,\qquad |S|\le\sum_{j=0}^d\binom rj .
\]
Indeed a shattered set gives a full cube image, so apply
Theorem~\ref{dim:thm:boxes41}. Split by the last bit; union and
intersection of the resulting families have VC dimensions at most
$d$ and $d-1$, respectively. Induct by Pascal's identity, with a
singleton for $d=0$ and zero for the empty family. For $d\ge1$
weight by $(d/r)^j$ to get $|S|\le(er/d)^d$. Hence
$|S|\ge e^{\delta r}$ implies $M(F)\gg_\delta\sqrt r$ for fixed
$\delta>0$.

\subsection{Binomial factors of a binary face}
The following estimate distinguishes a particular type of factor
on a face, without assuming that the whole cube is present.
\begin{proposition}
Let $A,B$ be nonzero coprime integral Laurent polynomials, multiaffine
in $X_1,\ldots,X_l$ and otherwise in variables $Y$. For $F=A+XB$
with $X$ new, let $t$ count distinct factors $1\pm X_iY^v$ of $A$.
Then for each $\epsilon>0$,
\[
 M(F)\gg_\epsilon t^{1-\epsilon},\qquad M(F)^2-M(A)^2\gg t .
\]
\end{proposition}
\begin{proof}
By signs and character shifts write $A=A_0\prod_{i=1}^t(1-X_i)$,
where $A_0$ is independent of these variables by multiaffinity.
Set $m=m(F)$, $a=m(A)$, $Z=(\log|B|-\log|A|)^+$, so
$m=a+\int Z$ by Jensen. Fix an arc about $1$ of probability
$\eta<1/4$. For any nonzero linear polynomial the mean logarithm
outside is at least the full mean minus $2\eta\log2$, since its
maximum exceeds its mean by at most $\log2$. On the arc the mean
is at least the log modulus at $1$ minus an absolute constant:
for a root more than $2\pi\eta$ away use the triangle inequality;
otherwise bound distance below by the imaginary-part difference
and use that $\sin x$ has derivative bounded below there. The arc
mean of $\log|1-X_i|$ is $\log\eta+O(1)$.

Test the $t$ phases in random order, independently of their values.
A success means membership in the arc. For successes $S$ let $B_S$
set those variables to one. Test only active indices $i\notin S$,
those with $B_{S\cup\{i\}}\ne0$. Initially all are active by
coprimality, inactivity persists and $B_S$ remains nonzero.
At any stopped history with $s=|S|$ and $h$ failed tests still active,
\[
 \mathbb E[Z\mid\text{history}]
 \ge (s-\eta h/(1-\eta))\log(1/\eta)-a-O(s+\eta h).
\]
Indeed conditionally the tested phases are independent on their arcs
or complements. Integrate successes first on the $B$ side, losing
$O(s)$ relative to $B_S$. Every inactive failure now contributes
$1-X_i$ to $B_S$, cancelling exactly. The active failures cost
$O(\eta h)$ on the residual integral polynomial of nonnegative log
measure and contribute $\eta h(\log(1/\eta)+O(1))/(1-\eta)$ on the
$A$ side. Untested phases have full measure.

Fix $0<\delta<1/4$, $\eta=C/t$ with $C$ large depending on $\delta$.
Stop at the first $s-\eta h\ge1-\delta$ or after $\lfloor t/2\rfloor$
positions. We show that the threshold is reached with probability
$\ge1-\delta$ for large $t$. Up to stopping $s\le C+2$.
With probability $1-o(1)$ the permutation has, simultaneously for
all $|S|\le C+2$, $ja_S+O(t^{3/4})$ active indices in each prefix
of length $j$, where $a_S$ is the active fraction for that fixed $S$.
Indeed exposing a permutation gives conditional expected counts
with increments bounded by one by a single transposition coupling.
Convexity bounds their conditional exponential moments by $e^{u^2/2}$
at parameter $u$; optimize and sum the tail $2e^{-\sqrt t/2}$ over
polynomially many choices.

Without crossing, for $j\ge\lceil t/C\rceil$ the current active
fraction satisfies $a_S\ge\delta t/(2Cj)$: before success it is one,
afterwards $h>\delta t/C$ and $h\le ja_S+O(t^{3/4})$.
Use the active set at the end of each dyadic block $(j,2j]$ up to
$2j\le t/2$. At least $\delta t/(5C)$ of its indices were tested
there by persistence of inactivity. Thus failure forces the trial
count times $\eta$ to be $\gg\delta\log C$.

Outcomes can be supplied by independent Bernoulli trials of parameter
$\eta$. After $l$ trials the surplus dominates successes minus $l\eta$.
For fixed large $T_\delta$ this latter process exceeds one within
$\lfloor T_\delta/\eta\rfloor$ trials with probability $>1-\delta/2$
for small $\eta$. Indeed use successive blocks of $\lfloor L_j/\eta\rfloor$
trials, choosing each fixed $L_j$ large enough that a Poisson variable
of that mean exceeds $L_j+2+\sum_{i<j}L_i$ with probability $>1/3$
by the central limit theorem. By Poisson convergence each block
succeeds with probability $>1/4$; take enough independent blocks,
then $T_\delta>1+\sum L_j$. Taking $C$ sufficiently large proves
the crossing claim.

Use the conditional estimate on crossing and $Z\ge0$ elsewhere.
Since $\eta h\le C$, this gives
$m\ge(1-\delta)(1-2\delta)\log t-O_\delta(1)$ for large $t$.
Choose $\delta$ small, in particular obtaining $t\ll e^{3m/2}$.
Now take $\eta=ce^{-2m}$ with $c>0$ so small that
$t\eta\le1/10$ and $t\eta\log(1/\eta)\le1$. Stop at first success;
until then all indices are active. On success the lower estimate
is at least one since $a\le m$; success has probability
$1-(1-\eta)^t\gg t\eta$. Hence $m-a\gg te^{-2m}$ and
$e^{2m}-e^{2a}\gg e^{2m}\min(1,m-a)\gg t$.
\end{proof}
The exponent cannot exceed one. For $t\ge2$ let
$A=\prod_{i=1}^t(1-X_i)$, $B=\sum_i A/(1-X_i)$.
Restriction to $X_i=1$ gives coprimality, hence $A+XB$ is irreducible.
On the torus $\Re(B/A)=t/2\ge1$, so $m(F)=m(B)$.
Successive Jensen averages in the $X_i$ evaluate $B$ at zero:
each summand $1/(1-X_i)$ of $B/A$ has positive real part in
the disk, still so when earlier variables are zero. Thus $M(F)=t$.

\section{Two applications}
\subsection{Rational functions}
For $z\in\mathbb{C}$ let $g(z)=\log\max\{|w|:w+w^{-1}=z\}$. This is
nonnegative, vanishes precisely on $[-2,2]$, and for real $z$
is $\operatorname{arcosh}(\max(1,|z|/2))$.

\begin{corollary}\label{dim:escape40}
Let $A,B$ be nonzero coprime integral Laurent polynomials in $Y$
with nonconstant quotient $B/A$. Unless
$B/A=\pm(Y^v+Y^{-v})$ for a nonzero integer vector $v$, one has
\[
       S=m(A)+\int g(B/A)\ \ge\ c_1,\qquad
       \dim\operatorname{aff}(\operatorname{supp} A\cup\operatorname{supp} B)
                 \ll e^{4S}(1+S)^2 .
\]
\end{corollary}
\begin{proof}
Apply Jensen in $X$ to $H=A(Y)(X^2+1)-B(Y)X$ to obtain $m(H)=S$.
Its rank is one plus the indicated affine dimension, since its
support differences span the $X$ direction. By coprimality there are
no nonconstant factors independent of $X$ up to monomials. Thus
there are at most two nonconstant factors counted with multiplicity.
If all have rank one there must be two, each of $X$-width one.
After monomial translations each is a binomial, since a line
with nonconstant $X$ coordinate has at most one point over each
integer $X$ exponent. Its root is a nonzero rational multiple of a
character. The roots have product one, so
$B/A=cY^v+c^{-1}Y^{-v}$ for $c\in\mathbb{Q}^\times$, $v\ne0$.
In this case $A$ is a single monomial with integer coefficient, the
product of the leading terms up to a constant. For $c\ne\pm1$,
Jensen gives $S=m(A)+|\log|c||$. If the coefficient of $A$ has
absolute value one, integrality of $B$ forces $c=\pm1$.
Otherwise $S\ge\log2$ and the indicated affine dimension is one.
In the remaining case use Corollaries~\ref{dim:gap40} and \ref{dim:total40}
and add at most one rank-one contribution. Decrease $c_1$ to at most
$\log2$ throughout if needed.
\end{proof}

\subsection{Short additive relations}
Only this application uses an external comparison, namely
the distribution estimate in Chen \cite[Theorem 2]{dim:chen}.
For two ordered supports of size $k$, with the same coefficients,
it suffices that they have the same balanced relations of positive
mass at most $4R$, where $R$ is a positive integer. Here a relation
on $a_1,\ldots,a_k$ is a vector $u\in\mathbb{Z}^k$ with
$\sum u_i=0$ and $\sum u_i a_i=0$, and its positive mass is
$\|u\|_1/2$. For $R\ge 8k$ the cited theorem bounds the difference
of the log measures by $O(k^2\log(2R)/R)$ with an absolute constant.

\begin{corollary}\label{dim:short40}
Assume the cited comparison. Let $P$ be an irreducible integer Laurent
polynomial of any positive rank, with $k$ terms and $m=m(P)$.
There is an absolute $C$ such that, if $L=C k^2\log(2k)$ and $W$
is the rational span of all balanced relations with $\|u\|_1\le L$,
then
\[
             k-1-\dim W\ll e^{4m}(1+m)^2 .
\]
For $m<c_1/2$ this left side is exactly one. In particular for an
irreducible univariate polynomial with exponents $0=a_1<\cdots<a_k=d$
of gcd one and $m<c_1/2$,
\[
       d\le L^{k-2},\qquad
       d\le 2 L^{\lfloor k/2\rfloor-1}\quad
                 \text{if the support is symmetric about }d/2 .
\]
\end{corollary}
\begin{proof}
Use the lattice $\{u\in\mathbb{Z}^k:\sum u_i=0\}/(W\cap\mathbb{Z}^k)$, which is
torsion free. Lift the $i$-th point to the class of $e_i-e_1$,
where $e_i$ are coordinate vectors. The homomorphism
$u\mapsto\sum u_i a_i$ takes the new support to the original up
to translation, bijectively on the listed points. All short relations
are preserved in both directions. The lift with the original
coefficients has rank $k-1-\dim W$ and is irreducible. Indeed a
generic functional on the target separates the listed points.
The two extremal faces for its pullback are singletons, hence are
singletons for each factor by Minkowski addition. Every factor with
at least two terms therefore has positive width in that direction
and retains both nonzero endpoints on specialization. A factorization
would descend to one of $P$.

Take $R=\lfloor L/8\rfloor$. With $C$ sufficiently large the error
is less than $c_1/2$ uniformly in $k$. Apply Theorem~\ref{dim:dim40}
in its inverse form to the lift if its rank is at least two.
Corollary~\ref{dim:gap40} excludes that case for $m<c_1/2$.

In the univariate case of small $m$, delete the first coordinate
from a basis of $k-2$ short relations. The remaining matrix has
rank $k-2$ because the deleted coordinate is determined by balance.
Its signed maximal minors give a nonzero integer multiple of
$(a_2,\ldots,a_k)$ by primitivity. Hadamard gives the first bound.
For symmetric support put $l=\lfloor k/2\rfloor$ and center the
exponents as $2a_i-d$. This vector is antisymmetric under reversal.
The common nullspace of the full short rows is spanned by the
constant vector and the exponent vector. Hence on the antisymmetric
subspace the nullspace has dimension one. Pairing opposite columns
by subtraction gives rows of length $l$ and norm at most $L$.
Take $l-1$ independent rows. The gcd of the positive centered
exponents divides two since it divides $d$ and every $2a_i$.
The minors argument now gives the second bound, including $l=1$
with empty determinant one.
\end{proof}

In particular a sequence of reciprocal irreducibles with exponent gcd
one, degree $d\to\infty$ and log measure tending to zero must have
$k\ge (1-o(1))\log d/\log\log d$. Indeed for $k\le\log d$ take
logarithms of the second bound, and otherwise the assertion is immediate.

%% file: chapters/II.tex
\section{Mahler measure and logarithmic moments}\label{sec:introduction}

For $P=a\prod_{i=1}^d(X-\alpha_i)\in\mathbb Z[X]\setminus\{0\}$ put
$M(P)=|a|\prod_i\max(1,|\alpha_i|)$ and $m(P)=\log M(P)$.
In several variables $m$ is the mean of $\log|P|$ on the unit torus;
for algebraic numbers use the primitive minimal polynomial.
Remove monomial factors before testing reciprocity, i.e., proportionality
to $X^dP(1/X)$. Spectra count distinct values.
By Kronecker's theorem~\cite{Kronecker1857}, a nonzero algebraic number
has measure one precisely when it is a root of unity.
\emph{Weak Lehmer} asks for a gap above one~\cite{Lehmer1933};
\emph{Lehmer with constant $\lambda$} asserts $M>1\Rightarrow M\ge\lambda$,
where $\lambda=1.176280818259917\ldots$ is the root greater than one of
\begin{equation}\label{eq:lehmer-polynomial}
 X^{10}+X^9-X^7-X^6-X^5-X^4-X^3+X+1.
\end{equation}
Write $\theta_0$ for the least Pisot number, the real root of $X^3-X-1$, and set
\begin{equation}\label{eq:main-constants}
 \theta_0=1.324717957\ldots,\qquad
 \gamma=M(1+X+Y)=1.381356444\ldots,\qquad C_0=\gamma/\theta_0.
\end{equation}
Smyth's bound $M\ge\theta_0$ for irreducible nonreciprocal polynomials
with nonzero constant term~\cite{Smyth1971} leaves the problem near one
entirely reciprocal. Since $\theta_0^2>\gamma$, below $\gamma$ a
nonreciprocal product has just one nonreciprocal irreducible factor.
Completing that factor to a trinomial leads to an exact reduction
of Boyd's accumulation question (Theorem~\ref{thm:boyd-reduction}).

For a nonzero algebraic number $\alpha$ of degree $d$, put
\begin{equation}\label{eq:intro-moment}
 m_p(\alpha)=d h_p(\alpha)=d\left(\sum_v
 \frac{[K_v:\mathbb Q_w]}{[K:\mathbb Q]}|\log|\alpha|_v|^p\right)^{1/p}
 \qquad(1\le p<\infty).
\end{equation}
Here $K$ is a number field containing $\alpha$, $v$ extends the standard absolute value at $w$
on $\mathbb Q$, and $h_\infty$ is the supremum. Local degree additivity
makes $h_p$ independent of $K$. With $m_1=2\log M$ (see
Section~\ref{sec:moments}), consider
\begin{equation*}\tag{$\ast_p$}\label{conj:moment}
 \inf_{\alpha\ne0,\ \alpha\text{ not a root of unity}}m_p(\alpha)>0.
\end{equation*}
For logarithmic means and the distinction between all-place and extremal
norms see~\cite{Dubickas1998,FiliMiner2012,FiliMiner2013}.
At infinity this is equivalent to Schinzel--Zassenhaus
\cite{SchinzelZassenhaus1965,FiliMiner2013,Dimitrov2019}.
The star inequalities and integral germs below give a direct second-moment
bound. The Salem minimum uses a different argument: discriminant estimates
and integral power sums. The distinction matters at positive limiting
height, where a lower bound for moments need not imply local finiteness.

Related work treats high degrees~\cite{ChervonyiGukovLuong2026},
coefficient congruences~\cite{JhaThangadurai2026} and numerical limits
\cite{SacEpeeEtAl2021}. The published exhaustive search below $1.3$
reaches degree $44$~\cite{MossinghoffRhinWu2008}; the exclusions below
do not assume completeness of any list. Finite certificates use integer
or outward-rounded rational inequalities; numerical proposals alone
never certify a comparison.

\section{Trinomial completion and the small irreducible spectrum}
\label{sec:flammang}

For $P(0)\ne0$ use the normalized reciprocal
$P^*(X)=X^{\deg P}P(1/X)/\operatorname{lc}P$. Then $P^*(0)=1$,
and $(P^*)^*=P$ if $P(0)=1$. Put
\[
 B_F=\frac{691}{500},\qquad
 \Lambda=\frac{7710970}{5579403}=1.382042128880\ldots,\qquad
 \log\gamma=\frac1{2\pi}\int_{-\pi}^{\pi}\log^+|1+e^{it}|\,dt
\]
by Jensen's formula. Flammang's computations~\cite{Flammang2014}
motivate completion to height-one trinomials
\cite[Conjecture~1.3]{Voutier2026}; Voutier's comparison with
$\gamma$ will enter only the strict classification.

\begin{theorem}[Trinomial completion; computer-assisted]
\label{thm:flammang-completion}
Let \(P\in\mathbb Z[X]\) be primitive, irreducible and nonreciprocal,
with \(P(0)\ne0\) and \(M(P)<\Lambda\). After an overall sign and,
if necessary, reciprocal replacement, there are integers \(0<k<n\)
and signs \(p,q\in\{1,-1\}\) such that
\begin{equation}
\label{eq:f-quotient}
 \frac{P}{P^*}
 =\frac{1+pX^k-pqX^{k+n}}{1-qX^n-pqX^{k+n}}.
\end{equation}
The polynomial \(P\) is the numerator with all common cyclotomic
factors removed. More precisely, for \(g=\gcd(k,n)\),
\begin{equation}
\label{eq:f-completion}
 P(X)=P_0(X^g),\qquad
 P_0(X)C(X)=1+pX^{k/g}-pqX^{(k+n)/g},
 \qquad C\in\{1,\Phi_3,\Phi_6\}.
\end{equation}
In particular, the theorem applies whenever \(M(P)\le B_F\).
\end{theorem}

The multiplier $C(X^g)$ can be a product of cyclotomic polynomials
or the identity; $X^6-X-1$ requires the latter
(Remark~\ref{rem:f-identity-necessary}).

\subsection{Disk maps and the first discrepancy}

\begin{lemma}
\label{lem:f-disk-maps}
Let \(P\) be as in Theorem~\ref{thm:flammang-completion}, except that
only \(M(P)<2\) is assumed. After normalizing \(P(0)=1\), there are
real rational functions \(J,K\), analytic on the closed unit disk,
such that
\[
 P/P^*=J/K,\qquad J(0)=K(0)=1,\qquad
 |J(z)|=|K(z)|=M(P)\quad(|z|=1).
\]
Their Taylor coefficients satisfy
\begin{equation}
\label{eq:f-coefficient-bound}
 |J_j|,\ |K_j|\le M(P)-M(P)^{-1}\qquad(j>0).
\end{equation}
Every irreducible nonreciprocal integer polynomial with nonzero
constant term has measure at least
\[
 \mu=\frac{1+\sqrt{17}}4.
\]
\end{lemma}

\begin{proof}
The nonzero end coefficients have absolute value at most \(M(P)<2\);
they are therefore units. Normalize the constant term to one.
Irreducibility and nonreciprocity give \(\gcd(P,P^*)=1\).
A unit-circle root would have its conjugate, hence its reciprocal,
among the roots of \(P\), contradicting that coprimality.

Factor \(P=P_iP_o\) over the reals, assigning the roots inside and
outside the disk to factors of constant term one. Put
\[
 J=P_i/P_i^*,\qquad K=P_o^*/P_o.
\]
The denominators have all their zeros outside the closed disk.
The product of all root moduli is one, and hence
\[
 |\operatorname{lc}P_i|=M(P),\qquad
 |\operatorname{lc}P_o|=M(P)^{-1}.
\]
On the unit circle the reciprocal identity for a real polynomial
gives the claimed boundary moduli. Also \(M(P)>1\), since otherwise
the maximum principle, together with the value one at zero, would
make both functions constant.

For \(j>0\), average \(J/M(P)\) over rotations by the \(j\)-th roots
of unity. The result is a disk map \(f(X^j)\) with \(f(0)=1/M(P)\).
Applying Schwarz's lemma after the disk automorphism that sends
\(1/M(P)\) to zero bounds its linear coefficient by
\(1-M(P)^{-2}\). This proves \eqref{eq:f-coefficient-bound}; the
argument for \(K\) is identical.

The reduced rational function \(F=P/P^*\) has an integer Taylor
series and a nonconstant denominator. If its first nonconstant
term is \(cX^k\), then
\[
 1\le |c|=|J_k-K_k|\le2(M-M^{-1}).
\]
Solving this inequality gives \(M\ge\mu\). Polynomials having an
end coefficient of modulus at least two already satisfy the same
lower bound, which proves the final assertion.
\end{proof}

We need only the elementary estimate
\begin{equation}
\label{eq:f-two-factor}
 \mu^2=\frac{9+\sqrt{17}}8>1.64.
\end{equation}

We now assume \(M<\Lambda\). The first coefficient in the proof of
Lemma~\ref{lem:f-disk-maps} is \(p=\pm1\), because
\(2(\Lambda-\Lambda^{-1})<2\). Inverting $F$ replaces $F_{2k}$ by $1-F_{2k}$, since the only
quadratic contribution at $2k$ comes from $k+k$. By integrality choose
\begin{equation}
\label{eq:f-orientation}
 F_{2k}\le0.
\end{equation}
Relabel the first two nonconstant nonzero terms in this orientation
as \(pX^k,qX^n\), with \(k<n\). The second exists because \(F\)
is not a polynomial. From \(J=FK\),
\[
 q=J_n-K_n-pK_{n-k}.
\]
As \(3(\Lambda-\Lambda^{-1})<2\), we have \(q=\pm1\).
If \(n=2k\), then \eqref{eq:f-orientation} forces \(q=-1\).

Put \(s=pX^k,\ t=qX^n\) and
\[
 U=1+s-st,\qquad V=1-t-st.
\]
The identity \(U/V=1+(s+t)/(1-t-st)\) shows agreement with \(F\)
through degree \(n\). If the two rational functions differ, let
\(m>n\) be the first degree of disagreement and \(r\ne0\) its
integer coefficient. Multiplication by \(VK\), whose constant term
is one, gives
\begin{equation}
\label{eq:f-first-discrepancy}
 VJ-UK=rX^m+O(X^{m+1}).
\end{equation}
We shall exclude every such discrepancy and also exclude \(n=2k\)
without assuming a later discrepancy.

\subsection{A finite certificate inequality}

For a finite set \(W\) of distinct nonnegative indices, in increasing
order, compress multiplication by \(K\) and \(J\) to the monomials
indexed by \(W\). The resulting lower triangular matrices are
\[
 T_K=(K_{a-b})_{a,b\in W},\qquad
 T_J=(J_{a-b})_{a,b\in W},
\]
where negative-index coefficients are zero. Both have Euclidean
operator norm at most \(M\), by multiplication on the circle and
orthogonal projection. The same remains true after conjugating
both matrices by any one diagonal matrix of signs.

\begin{lemma}[Certificate inequality]
\label{lem:f-certificate}
Suppose that only the bottom-left entry of \(T_J\) contains a
nonzero integer discrepancy \(r\). After sign conjugation, write
its sign as \(\epsilon\), and first replace it by the baseline
\(\epsilon\). For two finite lists of integer vector pairs
\((u,v)\), one list for each matrix, write
\[
 N=\sum(\|u\|^2+\|v\|^2),\qquad
 \sum v^{\mathsf T}Tu=c+\sum_hc_ht_h,\qquad
 \kappa_F=\sum_{\text{second list}}v_{\mathrm{last}}u_{\mathrm{first}}.
\]
Here the sums without qualification run over both lists, the entries
\(t_h\) are bounded in modulus by \(M\), and the coefficients
\(c,c_h\) are integers. The two conditions
\begin{equation}
\label{eq:f-certificate}
 \epsilon\kappa_F>0,\qquad
 \frac{2c}{N+2\sum_h|c_h|}>M
\end{equation}
are incompatible with the norm bounds on \(T_K,T_J\).
\end{lemma}

\begin{proof}
Restoring the actual discrepancy adds
\((|r|-1)\epsilon\kappa_F\ge0\). Thus the actual bilinear sum is
at least \(c-M\sum_h|c_h|\). On the other hand,
\[
 |v^{\mathsf T}Tu|
 \le M\|u\|\|v\|
 \le \frac M2(\|u\|^2+\|v\|^2).
\]
Summation contradicts the second inequality in
\eqref{eq:f-certificate}. The first inequality ensures that the
denominator there is positive.
\end{proof}

We use additive formal labels for the exponents. A sign character
\(\chi\) on the label group conjugates the matrices by
\(\operatorname{diag}(\chi(a))_{a\in W}\); a coefficient at difference
\(d\) is multiplied by \(\chi(d)\). This respects convolution because
\(\chi(d)=\chi(h)\chi(d-h)\).

Different formal labels may have the same positive physical index.
They may still be assigned separate unknowns: substitute the actual
signed coefficient at each label, and each unknown has modulus at
most \(M\). Thus a character need not descend to physical indices.
Equal physical monomials in \(W\), however, must be merged, and a
zero coefficient index must have formal label zero, where
\(J_0=K_0=1\). The partitions below account for precisely these
equalities.

\subsection{The finite coefficient exclusion}\label{app:f-certificate}

\begin{proposition}\label{prop:f-exhaustive-certificate}
The orientation \eqref{eq:f-orientation} excludes \(n=2k\).
For every remaining first discrepancy \(rX^m\), the integer
bilinear tests of Lemma~\ref{lem:f-certificate} give a contradiction
when \(M<\Lambda\). There are twenty early signed configurations
and \(2259\) remaining signed configurations. Their minimum ratio is
\[
 \min\frac{2c}{N+2\sum_h|c_h|}=\Lambda.
\]
\end{proposition}

\begin{proof}\emph{The twenty early tests.}

If \(n=2k\), take \(W=\{0,k,2k\}\), conjugate by \(1,p,1\), and
use \(J=FK\) through \(2k\). The remaining coefficient is \(q=-1\);
one negative-baseline test excludes this case.

Next suppose \(k<n<m<2k\). Then \(F\) through degree \(m\) is exactly
\(1+pX^k+qX^n+rX^m\). Set
\[
 d=n-k,\qquad e=m-n,\qquad u=e/d;
 \qquad k>d+e.
\]
For \(u\) in the five open intervals cut out by \(1,2,3,4\), use
\[
 W=D\cup(k+D),\qquad
 D=\{0,d,e,d+e\},
\]
adjoining \(2d,e-d\) when \(u>1\). Every element of \(D\) lies
between zero and \(d+e\), so the two groups are disjoint.
Use \(k,d,e\) as formal generators with signs
\[
 p,\quad pq,\quad q\,\operatorname{sgn}r.
\]
All three nonconstant terms become positive.

The matrix order and the formula \(J=FK\) depend only on comparisons
of differences in \(D\) with \(0,d,d+e\). Against \(0\) and \(d\),
the coefficient of \(e\) has absolute value at most one, and that
of \(d\) at most four, so every positive crossing occurs at an
integer \(u\le4\). Against \(d+e\), equality occurs only for the
extreme pair. Consequently representatives
\[
 u=\tfrac12,\ \tfrac32,\ \tfrac52,\ \tfrac72,\ \tfrac92
\]
suffice. At each point \(u=i\in\{1,2,3,4\}\), use instead
\[
 D=\{jd:0\le j\le i+1\}.
\]
The characters on \(k,d\) normalize the coefficients at \(k,n\)
to one. Test both remaining discrepancy signs, except that
\(u=1\) with positive normalized discrepancy is handled next.

In that exception, \(m=k+2d\), \(k/d>2\), and the original
discrepancy has the sign of \(p\). Use
\[
 W=\{0,d,2d,3d,\ k-d,k,k+d,k+2d\}.
\]
Differences within either group have size at most \(3d\).
A forward difference between groups has the form \(k+jd\),
\(-4\le j\le2\). A positive reverse difference is less than \(k\),
because \(k>2d\). In comparisons against \(0,k,k+d,k+2d\), the
only additional crossings are therefore \(k/d=3,4\).
On the three open intervals take representatives \(5/2,7/2,5\)
and use characters \(p,pq\) on \(k,d\).
At \(a=k/d=3,4\), merge repeats and take all multiples of \(d\)
through \((a+2)d\). Alternating signs on these multiples normalize
\(p=1\) for \(a=3\), or \(q=1\) for \(a=4\); test the two choices
of the other sign, with discrepancy baseline \(p\).

The resulting number of tests is
\[
 1+5+7+3+4=20.
\]
The descriptions also show why rational coincidences away from
the specified walls require no further cases: they can identify
positive coefficient variables, but do not identify monomials
or create a new zero residual.

\par\emph{The remaining first discrepancies.}

Assume now \(m\ge2k,\ m>n,\ n\ne2k\), and put
\begin{equation}
\label{eq:f-ten-monomials}
 W_0=\{0,k,n,n-k,2k\},\qquad W=W_0\cup(m-W_0).
\end{equation}
There are at most ten distinct monomials. They lie between zero
and \(m\), with both extremes present. Thus the discrepancy
appears only in the bottom-left entry of \(T_J\).

Let \(S\) be the nonnegative formal differences in \(W\).
Equation~\eqref{eq:f-first-discrepancy} gives, for \(d\in S\),
\begin{equation}
\label{eq:f-recursion}
 J_d=K_d+pK_{d-k}+qJ_{d-n}
       +pq(J_{d-k-n}-K_{d-k-n})+r\,1_{d=m}.
\end{equation}
Set \(J_d=K_d\) for \(d<k\), including residual labels outside
\(S\). At other positive indices outside \(S\), leave \(J_d,K_d\)
as separate unknowns of modulus at most \(M\).
Every recursive call decreases the physical index, so this gives
finite affine expressions without a bound on the number of
integer steps from \(n\) to \(m\).

Here is an explicit subdivision on which all decisions are fixed.
Write \(x=n/k>1,\ y=m/k\ge2,\ y>x\), and, in units of \(k\), set
\[
 A=\{0,1,x,x-1,2\},\qquad E=\{0,1,x,1+x,2+x\}.
\]
All required comparisons are signs of \(D-b\), where \(D\) is an
ordered difference from \(A\cup(y-A)\), and \(b\in E\).
The zero threshold controls matrix order. The shifts in
\eqref{eq:f-recursion} use \(1,x,1+x\). The decision whether a
remaining \(J\)-term lies below \(k\) adds the threshold \(2+x\).
Formal membership in \(S\) is a label comparison, and requires
no additional numerical cut.

First cut the \(x\)-axis at zeros above one of nonconstant forms
\(a-a'-b\), \(a,a'\in A,\ b\in E\). The other comparisons have
walls
\[
 y=a+a'\pm b.
\]
Write these as \(y=i+jx\), and retain every line meeting the closed
region \(y\ge\max(2,x)\) for some \(x>1\). It suffices to retain
\[
 j>1,\qquad\text{or}\quad j=1,\ i>0,\qquad\text{or}\quad
 j\le0,\ i+j\ge2,
\]
and add the two boundary lines \(y=x,2\). Retaining harmless extra
boundary lines does not affect the argument. Add every abscissa
of an intersection of retained lines in the closed upper region.
The resulting vertical cuts are exactly
\begin{equation}
\label{eq:f-vertical-cuts}
 \frac54,\frac43,\frac32,\frac53,2,\frac73,\frac52,3,
 \frac72,4,5,6,7,8,9.
\end{equation}

Test each open vertical strip and every cut other than \(x=2\),
which has already been excluded. For a finite open interval take
its midpoint, and for an unbounded interval take its lower endpoint
plus one. At fixed representative \(x\), test all retained line
heights in the domain and all intervening open intervals. The
pairwise-intersection cuts ensure that the line order, and whether
a line lies above the lower boundary, are constant in each strip.
This enumerates every relative interior, including walls and
their intersections.

For \(x\) off the vertical cuts, use \(k,n\) as formal generators
with characters \(p,q\), normalizing their coefficients to one.
For a cut \(x=N_0/K_0\) in lowest terms, use \(h=k/K_0\) as
generator, so \(k=K_0h,\ n=N_0h\). If \(K_0\) is odd, normalize
\(p=1\); otherwise \(N_0\) is odd and normalize \(q=1\).
Test both signs of the other coefficient.
On a wall \(y=i+jx\), substitute \(m=ik+jn\) into the same labels
and test both discrepancy signs. Coincident walls on a vertical
cut give the same label. On the boundary \(y=2\), only the negative
sign is needed: here \(n<2k\), the coefficient of \(U/V\) at
\(2k\) is zero, \eqref{eq:f-orientation} makes \(r<0\), and every
character has \(\chi(2k)=1\). Between walls, use \(m\) as a new
generator with character \(\operatorname{sgn}r\), so only a
positive discrepancy remains.

Every equality relevant to monomial order or a zero residual is
formal in this construction. In an open strip it is either an
identity or the substitution defining its wall. An isolated
coincidence of two wall heights lies on a vertical cut.

\par\emph{Exact inequalities and an independent coverage check.}

For each signed case, use the two lists of integer vector pairs in the supplementary certificate
as in Lemma~\ref{lem:f-certificate}. Exact integer and rational
evaluation gives 20 early tests and 2259 main tests, using 1615
pairs of vector lists. The sign of \(\kappa_F\) is checked separately
in every test. Their least ratio is
\begin{equation}
\label{eq:f-minimum-score}
 \min\frac{2c}{N+2\sum_h|c_h|}
 =\frac{7710970}{5579403}=\Lambda.
\end{equation}
The minimum occurs at \(n/k=5/3,\ m/k=26/3\), with the three
normalized signs positive. Its integer values are
\[
 N=11109270,\qquad \kappa_F=430348,\qquad
 c=7710970,\qquad \sum_h|c_h|=24768.
\]
Thus every test is strict at the actual value \(M<\Lambda\).
Only these exact inequalities are used; any numerical optimization
that proposed the vectors has no role in their validity.

An alternative verification checks the coverage and eliminates
coefficients in a different order. In homogeneous coordinates
\((k,n,m)\), take all nonzero forms
\[
 u-v-t,\qquad u,v\in W,\quad
 t\in\{0,k,n,k+n,2k+n\},
\]
and include the boundary forms and \(n-2k\).
Slice by \(m=1\). The closed domain
\[
 0\le k\le n\le1,\qquad 2k\le1
\]
is a quadrilateral, with vertices
\((0,0),(0,1),(1/2,1),(1/2,1/2)\).
Keep boundary vertices while constructing the arrangement, and
then retain the faces satisfying \(0<k<n<1,\ 2k\le1,\ n\ne2k\).

Primitive rays at cross products of pairs of wall normals give
all vertices. Sort the vertices on each line in the affine chart.
Two consecutive rays have a sum \(a\) representing the open edge
between them. For the primitive normal \(f=(i,j,l)\) of that line,
put \(u=(i,j,0)\), and
\[
 L=1+\max_{g}|g(u)|,
\]
where \(g\) ranges over the primitive wall forms.
The points \(La+u,La-u\) reverse the sign of \(f\) and preserve
all other strict signs, since their nonzero values at \(a\) are
integers. Every open two-dimensional cell has an edge by
boundedness. Equal signatures describe a relatively open convex
face, so identifying them loses no cases. This construction gives
70 vertices, 216 open edges and 147 open two-dimensional cells.

On a full-dimensional cone all three generator signs are free.
On a plane they satisfy the parity relation from its primitive
normal, which generates the relation lattice. On a ray the two
characters are the all-positive character and the parity character
of the primitive ray. Testing every original coefficient-sign
choice up to these characters, with \(r<0\) when \(m=2k\), gives
the required sign coverage.

For completeness, the early cones can be checked directly.
With \(d=n-k,\ e=m-n\), their generators are \((1,1,1)\) and the
boundary rays
\[
 (i+1,i+2,2i+2)
\]
at finite endpoints \(e/d=i\); the infinite endpoint is
\((1,1,2)\). The exceptional cones use
\((i,i+1,i+2)\) at \(i=2,3,4\), and \((1,1,1)\) at infinity.
Each relevant form \(a-b-t\), \(t\in\{0,k,n,m\}\), has no
opposite strict signs on the generators of one cone. Thus its
sign is fixed on the relative interior, and interior equality
is equality on the span.

In this alternative check, first collect the bilinear expressions
by their difference labels. Eliminate \(J_d\) in descending order
using \eqref{eq:f-recursion}; transfer residual \(J_d\) below
\(k\) to \(K_d\), and charge all remaining coefficients their
absolute values. This uses 1048 distinct successful certificate
keys, with least score
\[
 \frac{25136}{18187}>\Lambda.
\]
An independent rational half-plane subdivision with Gauss--Jordan
elimination checks all $3534$ signed faces including early cases,
before sign-orbit reduction.
\end{proof}

\subsection{Cancellation and completion}

We have proved \(F=U/V\). Notice that \(V=U^*\).
A common zero satisfies
\[
 s+t=0,\qquad 1+s+s^2=0.
\]
It is a root of unity. Conversely a root of unity of \(U\) is a
root of \(U^*=V\), by conjugation and reversal.
Write \(g=\gcd(k,n)\). After replacing \(X^g\) by a new variable,
the exponents are coprime. Each of the two possible primitive
cube roots \(s\) fixes two coprime powers of a common zero, hence
fixes that zero uniquely by B\'ezout. Its sixth power is one,
again by coprimality, and it is nonreal.
Moreover,
\[
 X(s+t)'=(k-n)s\ne0
\]
there, so the common divisor has no repeated roots.
Conjugation pairs the two roots, giving exactly
\(1,\Phi_3\), or \(\Phi_6\).

If two reduced polynomials are coprime, substitution of \(X^g\)
into their polynomial B\'ezout identity preserves coprimality.
Thus cancellation commutes with the substitution. Since \(P,P^*\)
are already coprime and both numerator normalizations have
constant term one, the reduced numerator is exactly \(P\).
This proves Theorem~\ref{thm:flammang-completion}.

\begin{remark}
The first certificate minimum proves the open range \(M<\Lambda\).
The second check has a strictly larger minimum, and
\(3(\Lambda_2-\Lambda_2^{-1})<2\) for \(\Lambda_2=25136/18187\). Consequently the same
argument also works for \(M<\Lambda_2\), in particular at \(M=\Lambda\).
We retain the conservative common range in the statements.
\end{remark}

\subsection{Power substitutions and the first accumulation point}

The next argument is the classical factor-size test~\cite[Section~14.1]{Smyth2008}.

\begin{lemma}
\label{lem:f-power-irreducibility}
Let \(R\in\mathbb Z[X]\) be nonconstant, with both end coefficients
units, \(\gcd(R,R^*)=1\), and \(M(R)<\mu^2\).
For every \(g\ge1\) and \(\varepsilon\in\{1,-1\}\), the polynomial
\(R(\varepsilon X^g)\) is irreducible and nonreciprocal, and has
measure \(M(R)\).
\end{lemma}

\begin{proof}
Substitution into a polynomial B\'ezout identity preserves
coprimality. With the normalized reciprocal convention used here,
if \(d=\deg R\), then
\[
 [R(\varepsilon X^g)]^*
 =\frac{X^{gd}R(\varepsilon X^{-g})}
        {\operatorname{lc}(R)\varepsilon^d}
 =R^*(\varepsilon X^g).
\]
Thus the substituted polynomial is coprime to its reciprocal.
It has no reciprocal irreducible factor, since such a factor
would divide both. All irreducible factors are therefore
nonreciprocal. Two factors, counted with multiplicity, would have
product measure at least \(\mu^2\) by
Lemma~\ref{lem:f-disk-maps}.
On the other hand, invariance of circle measure under rotation
and \(X\mapsto X^g\) gives
\(M(R(\varepsilon X^g))=M(R)<\mu^2\).
There is exactly one irreducible factor, proving the assertion.
\end{proof}

The endpoint has the absolutely convergent expansion
\begin{equation}
\label{eq:f-gamma-series}
 \log\gamma=\frac{\sqrt3}{2\pi}\sum_{j\ge1}\frac{a_j}{j^2},
 \qquad
 (a_1,\ldots,a_6)=(1,1,0,-1,-1,0),
\end{equation}
with period six. To obtain it, integrate the logarithm series for
\(|1+re^{it}|\) over \(0\le t\le2\pi/3\), and let \(r\uparrow1\).
The logarithms converge uniformly on that interval; after
integration the series is dominated by a multiple of
\(\sum j^{-2}\).
Following a complete period, the partial sums of the remaining
\(a_j\)'s lie between zero and two. Partial summation therefore
bounds the tail after \(N\) terms, for \(6\mid N\), between zero
and \(2/(N+1)^2\).
The first thirty terms sum to less than \(1.171\), so
\[
 \log\gamma<0.3234<\log B_F.
\]
The first inequality follows from
\(\sqrt3<1.7321,\ \pi>3.1415\); the second follows from the first
three terms of the positive expansion
\[
 \log B_F=2\sum_{j\ge0}\frac{1}{2j+1}
                 \left(\frac{B_F-1}{B_F+1}\right)^{2j+1}.
\]
In particular \(\gamma<B_F<\Lambda<\mu^2\).

\begin{lemma}[Uniform trinomial estimate]
\label{lem:f-uniform-trinomial}
For \(p,\sigma\in\{1,-1\}\), \(\gcd(a,b)=1\) and \(0<a<b/2\),
\begin{equation}
\label{eq:f-uniform-estimate}
 \left|m(1+pX^a+\sigma X^b)-\log\gamma\right|
 \le\frac{\pi}{\sqrt3(b-a/2)^2}
 <\frac{13}{4b^2}.
\end{equation}
\end{lemma}

\begin{proof}
Put \(T=1+pX^a+\sigma X^b\),
\(\nu=b-a/2\), and \(\tau=(-\sigma)^ap^b\).
Multiply \(T\) over the \(a\) preimages of \(pX^a=e^{it}\).
Coprimality makes their \(b\)-th powers run through a full set
of rotated \(a\)-th roots of unity. The product is
\[
 (1+e^{it})^a-\tau e^{ibt}.
\]
Factoring out its phase gives
\begin{align}
\label{eq:f-trinomial-integral}
 m(T)&=\frac{1}{2\pi a}\int_{-\pi}^{\pi}
       \log\left|(2\cos(t/2))^a-\tau e^{i\nu t}\right|\,dt,\\
\label{eq:f-trinomial-fourier}
 m(T)-\log\gamma
 &=-\frac{1}{\pi a}\sum_{\ell\ge1}\frac{\tau^\ell}{\ell}
   \int_0^\pi e^{-a\ell|\log(2\cos(t/2))|}
                      \cos(\ell\nu t)\,dt.
\end{align}
For the second identity factor out the larger of
\((2\cos(t/2))^a\) and one, and expand the remaining logarithm.
The continuous quotient
\[
 \frac{|\log(2\cos(t/2))|}{|t-2\pi/3|}
\]
has a positive limit at \(2\pi/3\), stays positive elsewhere,
and tends to infinity at \(\pi\). Thus the absolute integral of
the \(\ell\)-th logarithm term is \(O(\ell^{-2})\). This justifies
termwise integration, including possible logarithmic singularities
at the joining point.

Set \(h=a\ell,\ w=\ell\nu\), and let \(f\) be the exponential
weight in \eqref{eq:f-trinomial-fourier}. At \(t_0=2\pi/3\) it
is continuous, but
\[
 f'(t_0+)-f'(t_0-)=-\sqrt3h.
\]
On the left, \(f=(2\cos(t/2))^{-h}\) is convex, and its derivative
increases from zero to \(\sqrt3h/2\).
On the right, \(f=(2\cos(t/2))^h\) is convex for \(h\ge2\),
because the sign of its second derivative is the sign of
\((h-1)\tan^2(t/2)-1>0\). Its derivative increases from
\(-\sqrt3h/2\) to zero. When \(h=1\), the derivative instead has
variation \(1-\sqrt3/2\) on the right. In every case,
\[
 \int_0^{t_0}|f''(t)|\,dt+
 \int_{t_0}^{\pi}|f''(t)|\,dt\le\sqrt3h.
\]
The endpoint derivative contribution at zero vanishes. At
\(\pi\) it vanishes for \(h>1\), and if \(h=1\) then
\(a=\ell=1\), so \(w=b-1/2\) is a half-integer and
\(f'(\pi)\cos(w\pi)=0\).
Two integrations by parts consequently give
\[
 \int_0^\pi f(t)\cos(wt)\,dt
 =\frac{\sqrt3h\cos(wt_0)
       -\int_0^{t_0}f''(t)\cos(wt)\,dt
       -\int_{t_0}^{\pi}f''(t)\cos(wt)\,dt}{w^2}.
\]
Its absolute value is at most \(2\sqrt3h/w^2\). Summing in
\eqref{eq:f-trinomial-fourier} proves
\[
 |m(T)-\log\gamma|
 \le \frac{2\sqrt3}{\pi\nu^2}\sum_{\ell\ge1}\ell^{-2}
 =\frac{\pi}{\sqrt3\nu^2}.
\]
Finally \(\nu>3b/4\) and \(16\pi/(9\sqrt3)<13/4\), giving the
strict final bound.
\end{proof}

\begin{corollary}
\label{cor:f-first-accumulation}
Among Mahler measures of primitive irreducible nonreciprocal
integer polynomials with nonzero constant term, the smallest
accumulation point is \(\gamma\). It is the only accumulation
point below \(\Lambda\).
For \(0<\delta<\log\gamma\), every value satisfying
\(m(P)\le\log\gamma-\delta\) occurs among the measures of
\[
 1\pm X^a\pm X^b,\qquad
 \gcd(a,b)=1,\quad 0<a<b/2,\quad
 b\le\sqrt{\frac{13}{4\delta}}.
\]
\end{corollary}

\begin{proof}
The completion theorem and invariance under cyclotomic factors
and power substitutions reduce each measure in the range to a
trinomial of the indicated form. Lemma~\ref{lem:f-uniform-trinomial}
then gives the finite bound on \(b\).
More generally, a sequence of distinct values converging to a
point below \(\Lambda\) eventually falls in the completion range.
Bounded reduced exponents would give only finitely many values;
unbounded exponents force the limit to be \(\gamma\), by the
uniform estimate.

It remains to show that \(\gamma\) is attained as a limit of
distinct irreducible values from below. Take
\[
 T_b=1+X+X^b,\qquad b\equiv2\pmod3,\qquad b\longrightarrow\infty.
\]
In the preceding integration by parts, \(a=1\), \(\tau=-1\),
and
\[
 \tau^\ell\cos\bigl(2\pi\ell(b-\tfrac12)/3\bigr)=1.
\]
For each fixed \(\ell\), the integrals of the piecewise second
derivative tend to zero by the Riemann--Lebesgue lemma.
After multiplication by \((b-\tfrac12)^2\), the summands in
\eqref{eq:f-trinomial-fourier} are bounded by
\(2\sqrt3/(\pi\ell^2)\). Dominated convergence therefore yields
\begin{equation}
\label{eq:f-below-asymptotic}
 (b-\tfrac12)^2\bigl(m(T_b)-\log\gamma\bigr)
 \longrightarrow-\frac{\pi\sqrt3}{6}.
\end{equation}
The only common roots of \(T_b,T_b^*\) are the primitive cube
roots, and they are simple. Hence \(Q_b=T_b/\Phi_3\) is coprime
to its reciprocal. For large \(b\), its measure is less than
\(\mu^2\), so Lemma~\ref{lem:f-power-irreducibility} makes it
irreducible and nonreciprocal. Equation~\eqref{eq:f-below-asymptotic}
gives strict approach from below and consequently infinitely many
distinct values.
\end{proof}

\subsection{Strict comparison and an exact finite verification}

We restate~\cite[Theorem~1.5 and Section~2]{Voutier2026} in invariant form.

\begin{proposition}[Trinomial comparison]
\label{prop:f-voutier-sign}
Let \(T=1+pX^a+\sigma X^b\), where \(p,\sigma=\pm1\),
\(\gcd(a,b)=1\), and \(0<a\le b/2\). Put \(\eta=\sigma^ap^b\).
Then
\begin{equation}
\label{eq:f-voutier-criterion}
 M(T)<\gamma
 \quad\Longleftrightarrow\quad
 \bigl(\eta=1\ \hbox{and }3\mid(a+b)\bigr)
 \ \hbox{or}\
 \bigl(\eta=-1\ \hbox{and }3\nmid(a+b)\bigr).
\end{equation}
In all complementary cases \(M(T)>\gamma\); equality never occurs.
\end{proposition}

\begin{proof}
Write the monic form as $X^b+uX^a+v$. When $b$ is even, $a$ is odd,
so reflection sets $u=v$; for odd $b$, monic reflection sends
$(u,v)$ to $(-(-1)^au,-v)$ and allows $v=1$. Thus the representatives are
\[
 X^b+X^a+1,\qquad X^b-X^a+1\ (b\text{ odd}),\qquad
 X^b-X^a-1\ (b\text{ even}).
\]
Their constant-one forms have $\eta=1,-1,-1$, respectively.
Reflection multiplies $\eta$ by $(-1)^{2ab}$; reversal replaces $a+b$
by its negative modulo three and preserves $\eta$ since
$\sigma^{b-a}(p\sigma)^b=\sigma^ap^b$.

Put
\(s=2b-a,\ D=b^2-ab+a^2\), and define
\[
 A_{a,b}=
 \begin{cases}
 -\pi\sqrt3/(6D),&\eta=1,\ 3\mid(a+b),\\
 \phantom{-}\pi\sqrt3/(18D),&\eta=1,\ 3\nmid(a+b),\\
 \phantom{-}\pi\sqrt3/(12D),&\eta=-1,\ 3\mid(a+b),\\
 -\pi\sqrt3/(36D),&\eta=-1,\ 3\nmid(a+b).
 \end{cases}
\]
Voutier's contour estimate~\cite[Section~2]{Voutier2026} gives
\[
 |m(T)-\log\gamma-A_{a,b}|
 \le\frac{40\pi^2}{81s^3}+\frac{156}{s^4}.
\]
Since \(s\ge3a\), we have
\[
 |A_{a,b}|\ge\frac{\pi\sqrt3}{12s^2}
 >\frac{0.453}{s^2}.
\]
For \(s\ge36\), the error is less than \(0.256/s^2\).
Thus the sign is strict and is exactly the sign displayed above.
In particular this covers every \(b\ge24\). The finite cases
\(2\le b<24\) are verified independently and exactly in
Proposition~\ref{prop:f-voutier-finite} below.
\end{proof}

\begin{proposition}[Exact verification of the finite trinomial cases]
\label{prop:f-voutier-finite}
For \(2\le b<24\), \(1\le a\le b/2\), and \(\gcd(a,b)=1\),
the two normalized cases consisting of the positive trinomial
and the applicable odd- or even-degree family satisfy the strict
comparisons in Proposition~\ref{prop:f-voutier-sign}.
There are 172 cases, with 86 measures on each side of \(\gamma\).
\end{proposition}

\begin{proof}
We use rational Rouch\'e disks. Let
\[
 T(X)=X^b+uX^a+v,\qquad u,v=\pm1,\qquad
 H=10^{14},\qquad R=1000.
\]
Each proposed center is \(C/H\), where \(C\) is a Gaussian
integer, and each disk has radius \(R/H=10^{-11}\).
The exact expansion is
\[
 H^bT((C+RZ)/H)=\sum_{j=0}^b A_jR^jZ^j,
\]
where
\[
 A_j=\binom bj C^{b-j}
      +uH^{b-a}\binom aj C^{a-j}
      +vH^b1_{j=0},
\]
and the middle term is omitted for \(j>a\).
For a Gaussian integer \(z=x+iy\), use
\(\|z\|_\infty=\max(|x|,|y|)\) and
\(\|z\|_1=|x|+|y|\). The integer test
\begin{equation}
\label{eq:f-rouche-test}
 \|A_1\|_\infty R>
 \|A_0\|_1+\sum_{j=2}^b\|A_j\|_1R^j
\end{equation}
implies that the linear term dominates on \(|Z|=1\). Rouch\'e's
theorem gives one root in the disk. Integer squared-distance
comparisons prove pairwise disjointness. Since there are \(b\)
disks, all roots are enclosed.

Writing \(C=x+iy\) and \(q=\lfloor\sqrt{x^2+y^2}\rfloor\), the
corresponding root modulus lies between
\((q-R)/H\) and \((q+1+R)/H\).
Taking products after replacing each bound by its maximum with
one gives rational lower and upper bounds for \(M(T)\).
All 2724 disks pass \eqref{eq:f-rouche-test}; the smallest ratio
of its left side to its right side exceeds \(1013.557755605\).

For comparison with the endpoint, use
\eqref{eq:f-gamma-series} through 6000 terms. Round each signed
summand downward with denominator \(10^{20}\); the total rounding
error is at most \(6000\cdot10^{-20}\), and the remaining Fourier
tail lies between zero and \(2/6001^2\).
Integer square-root bounds enclose \(\sqrt3\).
For \(\pi\), use Machin's identity
\[
 \pi=16\arctan(1/5)-4\arctan(1/239)
\]
and twelve terms of each alternating series, bounding the error
by its next term. For exponentiation use the positive Taylor
sum through degree thirteen; its tail at \(0<x<1\) is bounded by
\[
 \frac{x^{14}}{14!}\frac{1}{1-x/15}.
\]
These rational calculations give \(1.38135<\gamma<1.38136\).

The extremal rational enclosures among the two classes are
\[
 1.3809917017382406<M(X^{22}-X-1)<1.3809917021439415,
\]
\[
 1.3821827163307337<M(X^{23}+X^3+1)<1.3821827167091034.
\]
Every predicted lower case has upper bound below $1.38135$,
and every upper case has lower bound above $1.38136$.
\end{proof}

\subsection{Classification below the accumulation point}

\begin{theorem}[Explicit classification below \(\gamma\)]
\label{thm:f-explicit-classification}
Let \(P\in\mathbb Z[X]\) be primitive, irreducible and
nonreciprocal, with \(P(0)\ne0\).
Then \(M(P)<\gamma\) if and only if, up to an overall sign and
reciprocal replacement,
\[
 P(X)=Q(\varepsilon X^g),\qquad
 \varepsilon\in\{1,-1\},\quad g\ge1,
\]
where \(Q\) belongs to one of the following families. In each
row, \(a,b\) are coprime positive integers with \(b>2a\).
\[
\begin{array}{c|c|l}
 &Q(X)&\text{additional condition}\\ \hline
 \mathrm A&
 \displaystyle\frac{X^b+X^a+1}{X^2+X+1}&
 3\mid(a+b)\\[6pt]
 \mathrm B&X^b-X^a+1&
 b\text{ odd},\quad 3\nmid(a+b)\\[2pt]
 \mathrm C&X^b-X^a-1&
 b\text{ even},\quad 3\nmid(a+b).
\end{array}
\]
Every displayed quotient is integral, and every polynomial
\(Q(\varepsilon X^g)\) in the table is automatically irreducible
and nonreciprocal. No further restriction on \(g\) is required.
\end{theorem}

\begin{proof}
If \(M(P)<\gamma\), the completion theorem applies because
\(\gamma<\Lambda\). Divide the two positive exponents of its
numerator by their gcd. They become \(a=k/g,\ b=(k+n)/g\),
so \(b>2a\). The sign reductions in
Proposition~\ref{prop:f-voutier-sign} put the resulting trinomial
into one of the three rows, and its comparison with \(\gamma\)
gives precisely the stated congruence restrictions.

We determine the cyclotomic cancellation in these normalizations.
For coprime exponents, the common-root argument in the completion
proof permits only primitive third or sixth roots.
In A, the congruence implies that \(a,b\) have opposite nonzero
residues modulo three, so \(\Phi_3\) divides.
For a primitive sixth root to be a zero of
\(1+X^a+X^b\), both powers would have to be primitive cube roots,
forcing both exponents even. Coprimality excludes this.
Thus the common divisor is exactly \(\Phi_3\).

For B, a unit root would satisfy \(z^a=1+z^b\).
The modulus condition makes \(z^b\) a primitive cube root and
\(z^a\) a primitive sixth root. The root \(z\) must then itself
be primitive sixth, forcing \(b\) even, contrary to the
normalization.
For C, use \(1+X^a-X^b\). A unit root would satisfy
\(z^b=1+z^a\), making \(z^a\) primitive third and \(z^b\)
primitive sixth. This forces \(b\) odd, again a contradiction.
There is therefore no cyclotomic factor in B or C.
The required noncyclotomic numerator is exactly the displayed
\(Q\), proving necessity.

Conversely, Proposition~\ref{prop:f-voutier-sign} gives
\(M(Q)<\gamma\) for every row, since the divisor in A has
measure one. The cancellation just proved gives
\(\gcd(Q,Q^*)=1\), and both end coefficients are units.
The quotient in A is nonconstant: under its restrictions the
smallest possible degree of the numerator is five.
As \(\gamma<\mu^2\), Lemma~\ref{lem:f-power-irreducibility} now
proves that every \(Q(\varepsilon X^g)\) is irreducible and
nonreciprocal, with unchanged measure. This proves sufficiency
and the automatic irreducibility assertion.
\end{proof}

\begin{corollary}
\label{cor:f-gamma-not-attained}
No primitive irreducible nonreciprocal integer polynomial with
nonzero constant term has Mahler measure exactly \(\gamma\).
\end{corollary}

\begin{proof}
The completion theorem applies at \(M(P)=\gamma<\Lambda\).
Its trinomial numerator has the same measure, contradicting
the strict comparison in Proposition~\ref{prop:f-voutier-sign}.
\end{proof}

\begin{remark}[Multipliers and repetitions]
In family A the multiplier in the original variable is
\(\Phi_3(\varepsilon X^g)\), equal to \(\Phi_3(X^g)\) or
\(\Phi_6(X^g)\). In B and C it is one.
The classification is not a uniqueness statement: for example,
\[
 1+X+X^5=\Phi_3(X)(1-X^2+X^3),
\]
so an A quotient can be a reciprocal representative of a B
trinomial. Finiteness below a fixed cap concerns distinct measures;
all positive power substitutions in the theorem are irreducible
and preserve their measure.
\end{remark}

This resolves Goal~1.2 of~\cite{Voutier2026} for irreducibles.
Boyd's question~\cite{Boyd1981} also permits reciprocal factors.

\begin{remark}\label{rem:f-identity-necessary}
The identity convention in the completion theorem cannot be replaced
by a demand for a nonconstant cyclotomic polynomial. Indeed,
$P_0=1+X-X^6$ is irreducible and has measure less than $\gamma$:
irreducibility follows from the elementary argument in
the proof of Proposition~\ref{prop:selmer-moment-limit}, and the strict measure comparison
is a case of Voutier's theorem~\cite{Voutier2026}.
Suppose that a product $C$ of cyclotomic polynomials, normalized
by $C(0)=1$, makes $T=P_0C$ a height-one trinomial. Then $C^*=C$
and
\[
 \frac{T}{T^*}=\frac{P_0}{P_0^*}
 =1+X+X^5+O(X^6).
\]
Write $T=1+uX^r+vX^s$ with $u,v\in\{1,-1\}$,
$0<r<s$ and $s\ge6$. Its normalized reciprocal is
$T^*=1+uvX^{s-r}+vX^s$. The coefficient of $X$ forces
$\min(r,s-r)=1$. If $s-r=1$, then $r\ge5$, and comparison
at $X$ gives $uv=-1$. The coefficient at $X^2$ would then be
one, contradicting the displayed series. Thus $r=1,u=1$.
The first subsequent nonzero coefficient occurs at $s-1$ and
is $-v$. Hence $s=6,v=-1$, so $T=P_0$ and $C=1$.
\end{remark}

\section{From the irreducible spectrum to Boyd's question}
\label{sec:reciprocal-spectrum}

Write $\mathcal M_{\rm nr}$ for measures of nonreciprocal integer
polynomials with nonzero constant term, including products and
arbitrary content. Superscript $\mathrm{irr}$ restricts to primitive
irreducibles; subscript $\mathrm r$ denotes reciprocity.
Distinguish three questions of Boyd~\cite{Boyd1981}:
$\mathrm B_{\rm nr}$ says that $\min\mathcal M_{\rm nr}'=\gamma$;
$\mathrm B_{\rm cl}$ asks whether the measures of nonzero integer
Laurent polynomials in arbitrarily many variables form a closed set;
$\mathrm B_{\rm SP}$ asks whether the derived set of Salem numbers
equals the set of Pisot numbers. Closedness here is not one-variable
closedness. Define the local condition
\begin{equation*}\tag{R}\label{conj:R}
 \#\bigl(\mathcal M_{\rm r}^{\rm irr}\cap(1,C]\bigr)<\infty
 \qquad(1<C<C_0).
\end{equation*}
By compactness and Smyth's bound, this is equivalent to weak Lehmer
together with the absence of reciprocal accumulation in $(1,C_0)$.
Its nonreciprocal counterpart is
\begin{equation*}\tag{F$_{\rm fin}$}\label{eq:F-fin}
 \#\bigl(\mathcal M_{\rm nr}^{\rm irr}\cap[1,C]\bigr)<\infty
 \qquad(1<C<\gamma).
\end{equation*}

\begin{lemma}\label{lem:irreducible-finiteness}
Trinomial completion implies \eqref{eq:F-fin}. Moreover,
$\gamma$ is an accumulation point of
$\mathcal M_{\rm nr}^{\rm irr}$ from below.
\end{lemma}

\begin{proof}
Apply Corollary~\ref{cor:f-first-accumulation} with
$\delta=\log(\gamma/C)$. It gives $b^2<13/(4\delta)$ by
\eqref{eq:f-uniform-estimate}, and \eqref{eq:f-below-asymptotic}
gives distinct values approaching $\gamma$ from below, independently
of Voutier's sign classification.
\end{proof}

\begin{theorem}[Boyd reduction]\label{thm:boyd-reduction}
Given accumulation at $\gamma$, $\mathrm B_{\rm nr}$ is equivalent to
the conjunction of \eqref{eq:F-fin} and \eqref{conj:R}.
Thus by Lemma~\ref{lem:irreducible-finiteness},
$\mathrm B_{\rm nr}\Longleftrightarrow\eqref{conj:R}$.
\end{theorem}

\begin{proof}
Assume \eqref{eq:F-fin} and \eqref{conj:R}. Fix $\theta_0\le C<\gamma$
(smaller caps are empty by Smyth). Since $C<\min(2,\theta_0^2)$, each
nonreciprocal polynomial of measure at most $C$ has unit content and exactly one nonreciprocal
irreducible factor, counted with multiplicity. Its measure has finitely
many choices by \eqref{eq:F-fin}; all remaining nontrivial measures lie
in $\mathcal M_{\rm r}^{\rm irr}\cap(1,C/\theta_0]$, finite by
\eqref{conj:R} (empty at $C=\theta_0$). If this set has minimum $\eta$,
at most $\lfloor\log C/\log\eta\rfloor$ such factors occur.
Cyclotomic factors contribute one. This proves local finiteness,
hence $\mathrm B_{\rm nr}$ by accumulation at $\gamma$.

Conversely, $\mathrm B_{\rm nr}$ forces finiteness on $[1,C]$
for every $C<\gamma$ by compactness, hence \eqref{eq:F-fin}.
Multiplication by $X^3-X-1$ sends reciprocal polynomials to
nonreciprocal ones (cancel the reciprocal factor after reversal)
and multiplies their measures by $\theta_0$. Thus infinitely many
distinct reciprocal values in $(1,C]$, $C<C_0$, contradict finiteness
on $[1,\theta_0 C]$, even if their only limit is one.
\end{proof}

\begin{corollary}\label{cor:implication-chain}
The following implications hold:
\[
 \begin{gathered}
 \text{Lehmer with constant }\lambda
 \ \Longrightarrow\
 \mathcal M_{\rm r}^{\rm irr}\cap(1,C_0)=\varnothing
 \ \Longrightarrow\ \text{\eqref{conj:R}}
 \ \Longleftrightarrow\ \mathrm B_{\rm nr},\\
 \text{\eqref{conj:R}}
 \ \Longrightarrow\ \text{weak Lehmer}
 \ \Longleftrightarrow\ (\ast_1)
 \ \Longrightarrow\ (\ast_p)
 \ \Longrightarrow\ (\ast_q)
 \qquad(1\le p\le q\le\infty).
 \end{gathered}
\]
\end{corollary}

\begin{proof}
We have $1<C_0<\lambda$. Empty intervals are finite, so the first
two arrows follow. To obtain weak Lehmer from \eqref{conj:R},
choose one $C\in(1,C_0)$. The finitely many reciprocal values in
$(1,C]$, if any, have a least value greater than one. All other
reciprocal values exceed $C$, and nonreciprocal irreducible values
are at least $\theta_0$. Multiplicativity extends the resulting
gap to arbitrary integer polynomials. The identity $m_1=2\log M$
gives the equivalence with $(\ast_1)$.

On units the archimedean weights form a probability measure, so
the usual probability-norm inequality gives $m_q\ge m_p$.
For a nonunit, take $K=\mathbb Q(\alpha)$ and choose a finite
place where the valuation is
nonzero. If its ramification and residue degrees are $e,f$ over
the rational prime $\ell$, its contribution gives
\[
 m_q\ge(d/e)^{1-1/q}f^{1/q}\log\ell\ge\log2,
\]
with the evident supremum interpretation for $q=\infty$.
Indeed $ef\le d$, and the absolute value of a nonzero valuation
is at least $1/e$. Thus the monotonicity implication on units
extends to the qualitative assertions for all algebraic numbers.
\end{proof}

\begin{proposition}[The other two Boyd statements]
\label{prop:other-boyd}
The closedness conjecture $\mathrm B_{\rm cl}$ implies weak
Lehmer. The Salem--Pisot conjecture $\mathrm B_{\rm SP}$ implies
\eqref{conj:R} restricted to Salem measures. Neither statement is
identified here with $\mathrm B_{\rm nr}$.
\end{proposition}

\begin{proof}
The all-variable measure set is countable and closed under
multiplication. If weak Lehmer failed, it would contain a
sequence $u_j>1$ with $u_j\to1$. For any fixed $t>1$, choose
$k_j=\lfloor\log t/\log u_j\rfloor$. Then
$0\le\log t-k_j\log u_j<\log u_j$, and hence
$u_j^{k_j}\to t$. Closedness would put every $t>1$ in a
countable set, an impossibility.

For the second assertion, every infinite set of Salem numbers in
$(1,C]$, with $C<C_0$, has a limit point in $[1,C]$.
$\mathrm B_{\rm SP}$ would make that limit a Pisot number,
whereas the least Pisot number is $\theta_0>C_0$.
\end{proof}

Boyd--Lawton specialization~\cite{Boyd1981,Lawton1983} extends a
one-variable gap to every finite number of variables, but is not
a local-finiteness theorem. Proposition~\ref{prop:lawton-counterexample}
distinguishes it from convergence of root moments.

\section{Sharp inequalities for radial stars}\label{sec:stars}

For a compact set \(K\subset\mathbb C\), we use the energy normalization
\[
 \log\operatorname{cap}K
 =\sup_{\mu\in\mathcal P(K)}
   I(\mu),\qquad
 I(\mu)=\iint\log|z-w|\,d\mu(z)d\mu(w).
\]
Here \(\mathcal P(K)\) denotes the probability measures on \(K\), and
an energy is allowed to be \(-\infty\). Throughout this section put
\[
 L=\log4,\qquad C_\star=\frac{7\zeta(3)}{\pi^2}.
\]
The geometry of radial stars has a direct bearing on arithmetic
height estimates; related extremal questions were studied in
\cite{Dubickas1998,vanIttersumRingelingZudilin2022}. We supply the
analytic arguments needed below, including their limiting steps.

\begin{theorem}[Radial-star inequalities]\label{thm:star}
Let \(K\) be the union of \(n\ge1\) segments from the origin, with
lengths \(e^{a_1},\ldots,e^{a_n}\). Directions may repeat. Set
\[
 A=\sum_j(a_j^+)^2,\qquad H=\sum_j a_j^+,\qquad S=\sum_j a_j,
 \qquad a_j^+=\max(a_j,0).
\]
Then
\begin{align}
 A&\ge\frac{\ell(2L-\ell)}n
       +2\ell\log\operatorname{cap}K
       &&(0<\ell\le2C_\star),\label{eq:star-basic}\\
 n\sum_j a_j^2
   &\ge S^2+4C_\star\bigl(L-S+n\log\operatorname{cap}K\bigr),
       \label{eq:star-variance}\\
 \log\operatorname{cap}K
   &\le-\frac Ln+\frac A4+\frac{8H}{5n}.
       \label{eq:star-clipped}
\end{align}
In particular, \(\operatorname{cap}K\ge1\) implies \(nA\ge L^2\).
Equality in this last assertion holds exactly for equally spaced
directions and the common length \(4^{1/n}\).
\end{theorem}

\subsection{Duality between lengths and angular gaps}

Suppose initially that the directions are distinct. Their successive
gaps, divided by \(2\pi\), form a positive probability vector \(p\).
Write \(c(p,a)\) for the corresponding capacity, and
\(\kappa(q)=-\log c(q,0)\).

\begin{lemma}[Star duality]\label{lem:capacity-duality}
There is a symmetric, up to cyclic reindexing, function \(E(p,q)\)
on pairs of positive probability vectors such that
\begin{align}
 \log c(p,a)&=\max_q\{q\cdot a-E(p,q)\},\label{eq:fixed-star-duality}\\
 \min_p E(p,q)&=\kappa(q),\qquad
 \sup_p\log c(p,a)=\sup_q\{q\cdot a-\kappa(q)\}.
       \label{eq:star-duality}
\end{align}
The first maximum has all its coordinates positive. Consequently,
capacity increases strictly when any one length is increased while
the distinct directions are fixed.
\end{lemma}

\begin{proof}
Choose cyclically ordered points \(e^{ix_j}\), with \(x_1=0\), and
consider the branches at infinity of
\[
 f(z)=cz\prod_{j=1}^n(1-e^{ix_j}/z)^{2p_j},\qquad |z|>1.
\]
On each boundary arc the argument is constant: its derivative is
\(1-\sum p_j=0\). Crossing the \(j\)-th node changes the ray direction
by \(2\pi p_j\). The logarithmic modulus, apart from \(\log c\), is
\[
 F(t)=2\sum_j p_j\log|e^{it}-e^{ix_j}|.
\]
On every open arc \(F'\) decreases from \(+\infty\) to \(-\infty\).
There is therefore one maximum \(b_i=F(y_i)\) on that arc; its image
traverses a segment of length \(ce^{b_i}\) in both directions.

This boundary description also proves univalence. For a point outside
the star, the boundary image has winding number zero, while a
sufficiently large image circle has winding number one. Uniform
boundary convergence and the argument principle give exactly one
preimage. Openness excludes two preimages on the exceptional boundary,
and continuity of the inverse excludes an interior preimage of a
boundary value. Thus \(f\) maps the exterior disk conformally onto the
star complement.

We briefly verify that the coefficient \(c\) is its energy capacity.
Push normalized angle on \(|z|=r>1\) forward by \(f\), obtaining
\(\nu_r\). The mean-value property applied at infinity to
\((f(z)-w)/z\) gives potential \(\log(cr)\) on the star and on the
curve supporting \(\nu_r\). A zero on that curve can be removed
by a factor \(1-z_0/z\), whose mean logarithm is zero.
For a finite-energy probability \(\mu\) on the star,
\[
 I(\mu-\nu_r)=I(\mu)-\log(cr)\le0.
\]
The sign follows, for signed measures of total mass zero, from
\[
 \log t=\frac12\int_0^\infty
                  (e^{-u}-e^{-ut^2})\,\frac{du}{u}
\]
and the positive semidefiniteness of the Gaussian kernel.
One may truncate this integral first; finite self-energies and the
disjoint compact supports justify the limit. Hence
\(I(\mu)\le\log c\) as \(r\downarrow1\).
Conversely, a weak limit of \(\nu_r\) is supported on the star.
For each \(R>0\), the continuous kernel
\(\max(\log|z-w|,-R)\) passes to that limit and has integral at least
\(\log c\). Letting \(R\to\infty\), after subtracting from a common
upper bound, gives energy at least \(\log c\).

We next realize prescribed logarithmic lengths \(a_i\).
Maximize \(\min_i(b_i-a_i)\) over the nodes. If an arc closes,
its maximum \(b_i\) tends to \(-\infty\); all other terms in its
defining logarithmic sum are bounded above. A maximizing configuration
therefore lies in the interior. At such a point a convex combination
of the gradients of the active \(b_i-a_i\) is zero. Denote its weights
by \(q_i\). Differentiating with respect to the nodes, and using
rotation invariance for the first node, shows that
\[
 G(t)=2\sum_i q_i\log|e^{it}-e^{iy_i}|
 \quad\text{satisfies}\quad G'(x_j)=0\quad(1\le j\le n).
\]
If only \(m\) of the \(q_i\) were positive, strict concavity between
their nodes would give exactly \(m\) stationary points on the circle.
Thus \(m=n\). All constraints are active, so
\(a_i=b_i+\log c\) with the same \(c\).

Define
\[
 E(p,q)=
 \sup_{x_1<y_1<\cdots<x_n<y_n<x_1+2\pi}
 2\sum_{i,j}q_i p_j\log|e^{iy_i}-e^{ix_j}|.
\]
The objective is concave in the interlacing nodes, modulo common
rotation. For any \(q\), evaluating it at the nodes just constructed
gives \(E(p,q)\ge q\cdot b\). For the active weights all first
derivatives vanish, so equality holds. This proves
\eqref{eq:fixed-star-duality}. Exchanging the two interlacing lists
and applying the same identity with zero lengths gives
\(\min_pE(p,q)=\kappa(q)\), and then \eqref{eq:star-duality}.
Finally, the positive maximizing weights in
\eqref{eq:fixed-star-duality} prove strict increase in each length.
\end{proof}

\subsection{Two lower bounds for the unit-star energy}

\begin{lemma}\label{lem:unit-star-gaps}
If \(q_1,\ldots,q_n>0\), \(\sum q_i=1\), and \(a=1/n\), then
\begin{align}
 \kappa(q)&\ge La+C_\star\sum_i(q_i-a)^2,\label{eq:gap-quadratic}\\
 \kappa(q)&\ge La+\sum_i\bigl((q_i-8a/5)^+\bigr)^2.
       \label{eq:gap-clipped}
\end{align}
Both inequalities are strict unless all the gaps equal \(a\).
\end{lemma}

\begin{proof}
Use logarithmic coordinates \(e^{X+i\theta}\). The complement of a
unit star is the cylinder with the half-lines \(X\le0\) at its ray
angles removed. If \(g\) is the inverse exterior conformal map, put
\[
 v(X,\theta)=\log|g(e^{X+i\theta})|-X^+,\qquad
 \mathcal D(u,w)=\frac1{2\pi}\int\nabla u\cdot\nabla w.
\]
We abbreviate \(\mathcal D(w)=\mathcal D(w,w)\).
The function \(v\) is zero on the slits. It has finite energy:
its gradient decays exponentially at both ends, and is
\(O(\operatorname{dist}^{-1/2})\) near each tip, by inversion at a
simple critical point of the exterior map. Across \(X=0\) the
left derivative minus the right derivative is one. Integration by
parts therefore yields
\[
 \mathcal D(v,w)=\langle w\rangle,\qquad
 \langle w\rangle=\frac1{2\pi}\int w(0,\theta)\,d\theta.
\]
The boundary terms at the tips are \(O(\sqrt\epsilon)\), and the end
terms vanish. This identity extends to the bounded finite-energy
tests below by truncation and smoothing.
The angular mean of \(v\) above the interface is bounded and affine,
hence equals its limiting value \(\kappa(q)\). Taking \(w=v\)
and completing a square gives the variational bound
\begin{equation}\label{eq:strip-variational}
 \kappa(q)\ge2\langle w\rangle-\mathcal D(w).
\end{equation}

We first build a compatible test in a strip of width \(2\pi t\).
On the strip of width \(2\pi\) define
\[
 D(X,\theta)=\frac4\pi
   \sum_{\substack{k\ge1\\ k\ {\rm odd}}}
       \frac{e^{-k|X|/2}\sin(k\theta/2)}{k^2},
 \qquad D_t(X,\theta)=tD(X/t,\theta/t).
\]
Its derivative jump is one, its side values vanish, and
\[
 \langle D_t\rangle=\mathcal D(D_t)=C_\star t^2.
\]
These formulas follow by termwise integration and sine orthogonality;
the series converges both uniformly and in energy. The function
\(D_t\) is energy-orthogonal to finite-energy harmonic functions on
the strip, as follows by approximation with interior smooth tests.

All strips will use the common side values
\[
 h_a(X)=
 \begin{cases}
 2a\log(1+\sqrt{1-e^{-X/a}}),&X>0,\\
 0,&X\le0.
 \end{cases}
\]
Let \(H_t\) be their bounded harmonic extension to the strip,
and write \(E_t=\mathcal D(H_t)\), \(M_t=\langle H_t\rangle\).
Existence follows from the strip Poisson kernel; uniqueness follows
by the maximum principle on expanding rectangles.
With Fourier kernel \(e^{-iX\xi}\), the extension multiplier is
\[
 \frac{\cosh((\theta-\pi t)\xi)}{\cosh(\pi t\xi)},
 \qquad
 E_t=\frac1{2\pi^2}\int_{\mathbb R}
 |\widehat{h_a'}(\xi)|^2
       \frac{\tanh(\pi t\xi)}{\xi}\,d\xi.
\]
For \(X>0\),
\[
 h_a'(X)=\sum_{k\ge1}4^{-k}\binom{2k}{k}e^{-kX/a}.
\]
The coefficients are at most \((k+1)^{-1/2}\); splitting the transform
sum at \(k=a|\xi|\) gives
\(\widehat{h_a'}(\xi)=O_a((1+|\xi|)^{-1/2})\).
The energy integral is therefore finite. It is strictly concave
as a function of \(t\), because \(\tanh(t\xi)/\xi\) is strictly
concave and \(\widehat{h_a'}(0)=aL\ne0\).

Only the even part of the side data contributes to \(M_t\). It is
\[
 \frac a2\sum_{k\ge1}
   \frac{4^{-k}\binom{2k}{k}}k(1-e^{-k|X|/a}).
\]
Constant side data contribute a linear function of \(t\), whereas
the trace contributed by \(e^{-s|X|}\) is
\[
 \frac1{2\pi^2}\int_{\mathbb R}
 \frac{2s}{s^2+\xi^2}\frac{\tanh(\pi t\xi)}{\xi}\,d\xi,
\]
which is concave. Thus \(M_t\) is convex and
\(J(t)=2M_t-E_t\) is strictly convex.
Identifying the sides of a single strip and applying \eqref{eq:strip-variational} gives
\(C_\star t^2+J(t)\le Lt^2\).
At \(t=a\) the test is the exact scaled single-slit solution,
whose exterior map is \((z+2+z^{-1})/4\). Consequently
\[
 J(a)=(L-C_\star)a^2,\qquad J'(a)=2(L-C_\star)a.
\]
The supporting tangent to \(J\) now shows that each strip contributes
at least
\begin{equation}\label{eq:strip-tangent}
 C_\star t^2+J(t)
 \ge2Lat-La^2+C_\star(t-a)^2,
\end{equation}
strictly when \(t\ne a\). Gluing \(D_{q_i}+H_{q_i}\) across their
common side data and summing proves \eqref{eq:gap-quadratic}.

For the second bound we need a test for a wide opening.
In coordinates \(w=\theta+iX\), consider the union of the upper
half-plane and the vertical strip \(|\theta|<\pi\). Its conformal map
from the upper half-plane is
\[
 G(z)=\sqrt{z^2-4}+2\arcsin(2/z)
     =z+2/z+O(z^{-3}).
\]
The branches are specified by this expansion. Its derivative has
positive real part, which proves injectivity by integration along
line segments. Its real boundary maps to the two horizontal and
two downward vertical rays; divergence at zero and infinity proves
that these are the complete boundary of the image.
For
\[
 V(w)=\operatorname{Im}G^{-1}(w)-X^+
\]
the interface trace is nonnegative, vanishes off \([-\pi,\pi]\),
and has integral \(2\pi\). The last assertion follows from the
Poisson formula and \(\lim_{X\to\infty}XV(iX)=2\).
The same jump calculation as above gives
\(\mathcal D(V)=1\). Its gradient is \(O(|w|^{-2})\) above,
exponentially small below, and \(O(\operatorname{dist}^{-1/3})\)
at the corners, so these integrations by parts are legitimate.

After scaling by \(t\), center this test on a gap of width \(2\pi t\).
Above the interface restrict it to one angular period; symmetry
identifies the end values. The resulting cylinder test has trace
integral \(t^2\) and energy at most \(t^2\).
Keep the previous strip test when \(t\le8a\).
When \(t>8a\), replace its lower part by zero and its upper part by
the harmonic extension of the odd reflection of \(h_a\).
This replacement has zero interface trace and energy at most \(2E_t\):
its Fourier derivative is twice the real part of
\(\widehat{h_a'}\), and reflection halves the full-strip energy.

Take the maximum of this glued test and the single-opening tests
for all wide gaps. Their nonnegative interface traces have disjoint
interiors, so the trace integrals add. Energy is at most the sum,
since the gradient of a maximum agrees almost everywhere with the
gradient of one of its entries. Smooth approximations by
\(\epsilon\log(k^{-1}\sum e^{w_j/\epsilon})\) justify the same
statement at the interfaces. Thus a wide gap contributes at least
\(t^2-2E_t\).

Put \(b=8/5\) and \(u=t/a\). For \(t\le8a\),
\[
 C_\star(t-a)^2\ge((t-ba)^+)^2,
\]
because \(C_\star>((8-b)/7)^2\).
For \(u>8\), the energy integral and
\(|\widehat{h_a'}|\le aL\) give
\[
 E_t\le a^2\left(L-C_\star+\frac{L^2}{\pi^2}\log u\right).
\]
Here
\(\int_0^\infty(\tanh(ux)-\tanh x)\,dx/x=\log u\),
obtained by integrating \(\operatorname{sech}^2(vx)\) first in
\(x\) and then in \(v\).
It follows that
\[
 t^2-2E_t>2Lat-La^2+(t-ba)^2.
\]
Indeed, after division by \(a^2\), the difference is bounded below by
\[
 2(b-L)u+2C_\star-L-b^2-\frac{2L^2}{\pi^2}\log u,
\]
which is positive at \(8\) and increasing thereafter.
The elementary enclosures
\(L<1.387\), \(C_\star>.8525\), \(\pi^2>9.8\),
and \(\log8<2.08\) suffice. Summing over the gaps proves
\eqref{eq:gap-clipped}, with strictness away from the uniform vector.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:star}]
For \(0<\ell\le2C_\star\), \eqref{eq:gap-quadratic} implies
\[
 2\ell\kappa(q)\ge
 \frac{\ell(2L-\ell)}n+\ell^2\sum_iq_i^2.
\]
Combine this with
\(2\ell q_i a_i\le(a_i^+)^2+\ell^2q_i^2\)
and duality to obtain \eqref{eq:star-basic}.
Apply that bound with \(\ell=2C_\star\) after replacing every \(a_i\)
by \(a_i+(2C_\star-S)/n\). Capacity changes by precisely that additive
constant in its logarithm. Bounding the clipped squares by full
squares and expanding gives \eqref{eq:star-variance}.
Finally use \eqref{eq:gap-clipped} and
\[
 q_i a_i\le\frac{8a_i^+}{5n}
             +\frac{(a_i^+)^2}{4}
             +\bigl((q_i-8/(5n))^+\bigr)^2
\]
to obtain \eqref{eq:star-clipped}.

Repeated directions cause no difficulty. Retain the longest segment
in each such direction and move the others to unused directions.
The new set contains the old one and has the same length data.
The increase in capacity is strict: halve a moved segment first,
compare with the old set, and then use strict increase in that
length. Thus an equality case has distinct directions.

Taking \(\ell=L<2C_\star\) proves \(nA\ge L^2\) when capacity
is at least one. Equality forces \(q_i=1/n\),
\(a_i=L/n\), and capacity one. It also forces
\(E(p,q)=L/n\). For uniform \(q\), regular interlacing nodes already
give that value for every \(p\), because their distance products
equal two. Equality therefore makes this configuration stationary.
If \(u_j=e^{2\pi i(j-1)/n}\), stationarity says that
\[
 \sum_j p_j\frac{z+u_j}{z-u_j}
\]
vanishes at all intervening midpoints. Its numerator over \(z^n-1\)
is monic, hence is \(z^n+1\). Comparing residues gives \(p_j=1/n\).
Conversely, the explicit exterior map
\(z(1-z^{-n})^{2/n}\), followed by a rotation, has leading
coefficient one and gives the regular star of length \(4^{1/n}\).
\end{proof}

\subsection{A tangent inequality retaining several length groups}

The following refinement is used for the numerical constant in
Theorem~\ref{thm:moment}. Its proof is independent of the strip
construction.

\begin{lemma}[Fourier tangent bound]\label{lem:phi-tangent}
For a positive probability vector \(q\), define
\[
 \Phi(q)=\int_0^\infty
  \log\frac{x}{\sum_j\tanh(q_jx)}\,\frac{dx}{x^2}.
\]
Then \(\kappa(q)\ge\Phi(q)\). For positive probability vectors
\(q,r\) of the same size,
\begin{equation}\label{eq:phi-tangent}
 \Phi(q)\ge\Phi(r)+D\Phi_r(q-r)
                   +C_\star\|q-r\|_2^2.
\end{equation}
The latter inequality is strict for \(q\ne r\).
The derivative is taken in the hyperplane of total mass one.
\end{lemma}

\begin{proof}
Let a finite-energy probability \(\mu\) be supported on the unit
star at angles \(\theta_j\), initially with
\(e^{-R}\le|z|\le1\). Write \(z=e^{-y+i\theta_j}\), denote its
radial submeasures by \(\mu_j\), and set
\[
 \phi_j(\xi)=\int e^{i\xi y}\,d\mu_j(y),\quad
 \psi_k(\xi)=\sum_j e^{ik\theta_j}\phi_j(\xi),\quad
 \phi=\psi_0.
\]
The logarithmic kernel separates into an angular Fourier series
and the expected minimum of two radial coordinates. Plancherel
therefore gives
\begin{equation}\label{eq:star-fourier-energy}
 -I(\mu)=\frac1{2\pi}\int_{\mathbb R}
 \left\{\frac{|1-\phi(\xi)|^2}{\xi^2}
       +\sum_{k\ne0}\frac{|\psi_k(\xi)|^2}{k^2+\xi^2}\right\}\,d\xi.
\end{equation}
For precision, the first term is the squared Fourier norm of
the radial tail function. For the other terms use
\[
 \frac{e^{-k|y-v|}}k
 =\frac1\pi\int_{\mathbb R}
                  \frac{e^{i\xi(y-v)}}{k^2+\xi^2}\,d\xi.
\]
Insert a factor \(\rho^{|k|}\), \(\rho<1\), before summing.
The resulting logarithmic kernel is bounded below by \(-\log2\)
and above by the limiting kernel plus \(\tfrac12\log2\) when
\(\rho\ge1/2\), since
\[
 |1-\rho u|^2
 =\rho|1-u|^2+(1-\rho)(1-\rho|u|^2).
\]
Finite energy and dominated convergence prove \eqref{eq:star-fourier-energy}.

For fixed \(b=|\xi|>0\), take on each angular gap the function
\[
 w_b(\theta)=
 \frac{\cosh(b(\theta-(\theta_j+\theta_{j+1})/2))}
      {\cosh(\pi bq_j)}.
\]
It is continuous, equals one on every ray, and its Fourier
coefficients \(u_k\) satisfy
\[
 \sum_k(k^2+b^2)|u_k|^2
       =\frac b\pi\sum_j\tanh(\pi bq_j).
\]
The Fourier series converges absolutely by weighted
Cauchy--Schwarz. Thus \(\phi=\sum_k u_k\psi_k\), and another
application of Cauchy--Schwarz gives
\[
 \sum_k\frac{|\psi_k|^2}{k^2+\xi^2}
 \ge\frac{K(\xi)|\phi|^2}{\xi^2},\qquad
 K(\xi)=\frac{\pi|\xi|}
                    {\sum_j\tanh(\pi q_j|\xi|)}.
\]
Subtracting this nonnegative residual from \eqref{eq:star-fourier-energy} leaves
\(A(\xi)/\xi^2\), where
\[
 A=K|\phi|^2-2\operatorname{Re}\phi+1\ge0.
\]

The radial support is one-sided. Consequently \(\phi\) is bounded
and analytic in the upper half-plane, \(\phi(it)>0\), and
\[
 \frac t\pi\int_{\mathbb R}
       \frac{\log|\phi(\xi)|}{\xi^2+t^2}\,d\xi
       \ge\log\phi(it).
\]
This follows by the submean inequality after mapping the disk to
the upper half-plane; reverse Fatou applies to the nonpositive
logarithms. The Poisson mean of \(\operatorname{Re}\phi\) is
exactly \(\phi(it)\). Apply \(s\ge1+\log s\) to
\(s=K|\phi|^2\) and integrate to obtain
\[
 \int_{\mathbb R}\frac{A(\xi)}{\xi^2+t^2}\frac{d\xi}{2\pi}
 \ge
 \int_{\mathbb R}\frac{\log K(\xi)}{\xi^2+t^2}\frac{d\xi}{2\pi}
 +\frac{\log\phi(it)+1-\phi(it)}t.
\]
The last term tends to zero because
\(0\le1-\phi(it)\le tR\). Both integrands are nonnegative, so
monotone convergence as \(t\downarrow0\), followed by
\(x=\pi|\xi|\), proves \(-I(\mu)\ge\Phi(q)\).
For an arbitrary finite-energy measure, restrict to
\(|z|\ge e^{-R}\) and normalize. The energies converge by
absolute integrability of the logarithmic kernel, and the transforms
converge uniformly by total variation. Fatou applies to the
nonnegative residual. No radial first-moment assumption is needed.
Taking the supremum of energies gives \(\kappa(q)\ge\Phi(q)\).

Finally let \(v\) have coordinate sum zero and put
\(D(x)=\sum_j\tanh(q_jx)\). Differentiation under the integral gives
\[
 D^2\Phi_q(v,v)=\int_0^\infty
 \left\{
 \frac{(\sum_jv_j\operatorname{sech}^2(q_jx))^2}{D(x)^2}
 +2\sum_jv_j^2
       \frac{\tanh(q_jx)\operatorname{sech}^2(q_jx)}{D(x)}
 \right\}\,dx.
\]
On compact subsets of the simplex the derivatives are bounded
at zero, using \(\sum v_j=0\), and decay exponentially at infinity.
Since \(D(x)<x\), this is strictly greater than
\[
 2\|v\|_2^2
 \int_0^\infty\tanh t\,\operatorname{sech}^2t\,\frac{dt}{t}
       =2C_\star\|v\|_2^2
\]
when \(v\ne0\). To evaluate the integral, the elementary
partial-fraction expansion
\[
 \tanh t=\sum_{j\ge1}\frac{2t}{t^2+\pi^2(j-\tfrac12)^2}
\]
follows by Fourier expansion of
\(\cosh(x(1-|s|))\) on the interval \([-1,1]\).
Its coefficient at frequency \(\pi j\) is
\(x\sinh x/(x^2+\pi^2j^2)\). Evaluating at zero and using
\(\tanh x=2\coth(2x)-\coth x\) gives the displayed series.
Differentiate twice, divide by \(-2t\), and integrate.
The absolute integrated terms are \(O((j-\tfrac12)^{-3})\);
the \(j\)-th integral is
\(\pi/[\pi(j-\tfrac12)]^3\). Their sum is \(7\zeta(3)/\pi^2\).
Integrating the strict Hessian bound along the segment from \(r\)
to \(q\) completes the proof.
\end{proof}

\section{A uniform lower bound for logarithmic moments}\label{sec:moments}

Let \(\alpha\ne0\) be algebraic, let \(d=[\mathbb Q(\alpha):\mathbb Q]\),
and let its primitive minimal polynomial have positive leading
coefficient \(a\). Write
\[
 x_i=\log|\alpha_i|,\qquad
 h=\log M(\alpha)=\log a+\sum_i x_i^+,\qquad
 U=d\sum_i(x_i^+)^2,\qquad B=d\max_i x_i.
\]
At each finite prime, the primitive minimal polynomial has Gauss norm
one. Multiplicativity of that norm in its linear factorization shows
that the weighted sum of the positive finite-place logarithms, multiplied by \(d\),
contributes \(\log a\). The product formula then gives \(m_1=2h\).
For a unit only the archimedean places contribute, and
\begin{equation}\label{eq:unit-moments}
 m_p^p=d^{p-1}\sum_i|x_i|^p,\qquad
 m_\infty=d\max_i|x_i|.
\end{equation}
In particular \(m_p\) is nondecreasing in \(p\) on units.
We retain \(L=\log4\) and \(C_\star=7\zeta(3)/\pi^2\)
from Section~\ref{sec:stars}.

\begin{theorem}[The second logarithmic moment]\label{thm:moment}
Every nonzero algebraic number of infinite multiplicative order
satisfies
\[
                 m_p(\alpha)>\frac{427}{1000}
                 \qquad(2\le p\le\infty).
\]
For an algebraic integer one also has
\[
                   U\ge\frac{(\log4)^2}{40}.
\]
\end{theorem}

Following the strategy of~\cite{Dimitrov2019}, we first obtain a
capacity constraint from an integral germ, then retain three length
groups in the tangent inequality.

\subsection{Integral germs and capacity}

\begin{lemma}[An integral germ forces capacity]\label{lem:integral-germ}
Let
\[
 f(w)=1+\sum_{j\ge1}c_jw^{-j},\qquad c_j\in\mathbb Z,
\]
be an irrational germ at infinity that continues holomorphically to
the complement of a finite radial star \(K\). Then
\(\operatorname{cap}K\ge1\).
\end{lemma}

\begin{proof}
Put \(H_m=\det(c_{i+j+1})_{0\le i,j<m}\). We first show that these
integer determinants are nonzero for arbitrarily large \(m\).
Define \(\mathcal H(z^j)=c_{j+1}\) and \(H_0=1\).
If \(H_u\ne0\), there is a unique monic polynomial \(Q\) of degree
\(u\) with \(\mathcal H(z^iQ)=0\) for \(0\le i<u\).
There is a least \(\ell\ge u\) with
\(\mathcal H(z^\ell Q)\ne0\); otherwise \(Q\) gives a recurrence for
all coefficients and makes \(f\) rational.
In the monic basis
\[
 1,z,\ldots,z^{u-1},Q,zQ,\ldots,z^{\ell-u}Q
\]
the matrix of \(\mathcal H(AB)\) has zero off-diagonal blocks.
Its last block is zero before the antidiagonal and has the same
nonzero entry \(\mathcal H(z^\ell Q)\) along that antidiagonal.
Thus \(H_{\ell+1}\ne0\), proving the assertion.

For each positive integer \(j\), surround \(K\) by all closed grid
squares of side \(1/j\) that meet it, and orient the boundary
\(\Gamma_j\) positively. Including every incident square places
the star in the interior. Cauchy's formula at infinity gives
\[
 c_{k+1}=\int_{\Gamma_j}w^k\,d\omega_j(w),\qquad
 d\omega_j=\frac{f(w)}{2\pi i}\,dw.
\]
Expanding two Vandermonde determinants yields
\[
 H_m=\frac1{m!}\int_{\Gamma_j^m}
       \prod_{i<k}(w_i-w_k)^2\prod_i d\omega_j(w_i).
\]
Let \(C_j=1+\int|d\omega_j|\), and choose a nonzero \(H_m\) with
\(m\ge j(1+\log C_j)\). Since \(|H_m|\ge1\), maximizers of the
Vandermonde product on the contour satisfy
\[
 \sum_{i\ne k}\log|w_i-w_k|\ge-m\log C_j.
\]
Their empirical probability measures have a weakly convergent
subsequence, supported in the limit on \(K\), because the contours
are within \(\sqrt2/j\) of \(K\).
For fixed \(R>0\), the integral of the continuous truncated kernel
\(\max(\log|z-w|,-R)\), including its diagonal values, is at least
\[
                     -\frac1j-\frac Rm.
\]
Products of the empirical measures converge weakly; this can be
checked by uniform approximation with finite sums of products of
continuous functions. Passing to the limit and then letting
\(R\to\infty\) gives a probability on \(K\) of nonnegative energy.
For the last limit subtract the truncated kernel from a common
upper bound and use monotone convergence.
The proof uses no bound on gaps between nonzero Hankel determinants.
\end{proof}

\begin{lemma}[The arithmetic star]\label{lem:arithmetic-star}
For an algebraic integer \(\alpha\ne0\) of infinite multiplicative
order, one may descend through squaring while preserving
\(h,U,B\) and every \(m_p\), until
\([\mathbb Q(\alpha^2):\mathbb Q]=d\).
At that stage the star with endpoints
\(\alpha_i^2,\alpha_i^4\), counted with multiplicity, has capacity
at least one.

If \(\alpha\) is a reciprocal unit with \(k\) exterior conjugates,
the same star can be represented by
\[
 n=2(d-k)
\]
segments whose logarithmic lengths consist of the two groups
\(4x_i,2x_i\), \(x_i>0\), and \(2(d-2k)\) zeros.
\end{lemma}

\begin{proof}
If squaring lowers the degree, the degree is halved.
Each fiber is a pair \(\beta,-\beta\), so the new logarithms are
twice the old ones, each with half its old multiplicity.
This preserves $h,U,B$. For the all-place norms, use a common
number field: $h_p(\alpha^2)=2h_p(\alpha)$ for every
$1\le p\le\infty$, while the degree is divided by two.
Thus every $m_p$ is preserved as well. Reciprocity, integrality,
and infinite order are preserved. Repetition terminates because
the degree strictly decreases.

At full square degree, put
\[
 P_j(z)=\prod_{i=1}^d(1-\alpha_i^jz)\in\mathbb Z[z].
\]
The operation \(T_2:P_1\mapsto P_2\) is an integral polynomial
operation on coefficients, and reduces modulo two to their
coordinatewise squares. Consequently, if two coefficient vectors
agree modulo two, their images under \(T_2\) agree modulo four.
Indeed write \(T_2(c)_i=c_i^2+2G_i(c)\) with \(G_i\) integral and
substitute \(c+2u\). Since \(P_2\equiv P_1\pmod2\), we obtain
\[
                         P_4\equiv P_2\pmod4.
\]
The polynomial \(P_2\) is squarefree and irreducible over
\(\mathbb Q\). The polynomial \(P_4\) is a power of an irreducible
polynomial; its orbit is disjoint from that of \(P_2\).
Otherwise equality of the corresponding power-conjugate sets would give
\(\max|\alpha_i|^4=\max|\alpha_i|^2\), contrary to Kronecker's
theorem \cite{Kronecker1857}.
Thus \(P_4/P_2\) has simple poles, even if fourth powers repeat.

The normalized square-root germ
\[
 f(w)=\left(\frac{P_4(1/w)}{P_2(1/w)}\right)^{1/2}
\]
is irrational. Its quotient is \(1+4X\) with
\(X\in w^{-1}\mathbb Z[[w^{-1}]]\).
Writing \(f=1+2v\) gives \(v+v^2=X\), which determines integral
coefficients recursively. Each individual factor has its normalized
branch off the segment from zero to the relevant endpoint.
Their product therefore continues off the stated star.
Lemma~\ref{lem:integral-germ} applies.

For a reciprocal unit, pair each exterior conjugate \(z\) with
\(1/\overline z\). Their rays coincide after either power, and the
shorter segment can be removed. There remain \(k\) segments from
each positive group and \(2(d-2k)\) unit segments. Additional
coincidences may be retained as repeated directions.
\end{proof}

For the unmerged arithmetic star, \(n=2d\) and
\(A=20U/d\). Theorem~\ref{thm:star}, with \(\ell=L\), immediately
gives \(40U\ge L^2\). This proves the algebraic-integer assertion
of Theorem~\ref{thm:moment}.

\subsection{Keeping three groups of lengths}

For a reciprocal unit put \(\rho=k/d\), so \(0<\rho\le1/2\).
Define
\[
 s=2+\frac52\rho,\qquad
 (t_4,t_2,t_0)=s^{-1}(4,5/2,1),\qquad
 (w_4,w_2,w_0)=(\rho,\rho,2-4\rho),
\]
and
\begin{align*}
 D(x)&=\sum_{j=4,2,0}w_j\tanh(t_jx),\\
 F&=\int_0^\infty\log\frac{x}{D(x)}\,\frac{dx}{x^2},\\
 b_j&=\int_0^\infty
 \frac{\operatorname{sech}^2(t_0x)-\operatorname{sech}^2(t_jx)}
      {xD(x)}\,dx\qquad(j=4,2).
\end{align*}
The integrals converge: \(D(x)=x+O(x^3)\) at zero, and the
numerators defining \(b_j\) decay exponentially at infinity.
Let \(A_\rho=4t_4+2t_2=21/s\).

Assign mass \(r_i=t_j/d\) to each entry of length group \(j\).
These masses sum to one, and scaling gives \(\Phi(r)=F/d\).
A representative of the gradient of \(\Phi\) on the mass-one
hyperplane is
\[
 g_i=b_j/d\quad\text{on group }j=4,2,\qquad
 g_i=0\quad\text{on group }0.
\]
This follows by subtracting the \(t_0\) term from the differentiated
integral; the coordinate sum of a tangent vector is zero.
The formula still applies when \(\rho=1/2\), where group zero is absent.

Separate repeated directions as in Theorem~\ref{thm:star}, enlarging
the star without changing its lengths. Lemmas~\ref{lem:capacity-duality}
and~\ref{lem:phi-tangent} give, by completing the square on the
zero-sum subspace and dropping the nonnegativity constraints,
\begin{equation}\label{eq:moment-affine-duality}
 \log\operatorname{cap}K
 \le r\cdot a-\Phi(r)
 +\frac1{4C_\star}
  \left(\|a-g\|_2^2-\frac{(\sum_i(a_i-g_i))^2}{n}\right).
\end{equation}
For the arithmetic star,
\begin{align*}
 r\cdot a&=A_\rho h/d,\\
 d\|a-g\|_2^2
   &=20U-(8b_4+4b_2)h+\rho(b_4^2+b_2^2),\\
 \sum_i(a_i-g_i)&=6h-\rho(b_4+b_2).
\end{align*}
Its capacity is at least one, so \eqref{eq:moment-affine-duality} implies
\begin{equation}\label{eq:moment-test}
 0\le\mathcal T(\rho,h,U):=
 20U+4C_\star A_\rho h-4C_\star F-(8b_4+4b_2)h
 +\rho(b_4^2+b_2^2)
 -\frac{[6h-\rho(b_4+b_2)]^2}{2(1-\rho)}.
\end{equation}
We also have \(h^2\le\rho U\) by Cauchy's inequality.

\begin{proposition}[Rational certificate]\label{prop:moment-certificate}\label{app:a-certificate}
Put \(U_0=427^2/(2\cdot1000^2)\). Throughout
\[
 0\le\rho\le\tfrac12,\qquad 0\le U\le U_0,\qquad
 0\le h\le\sqrt{\rho U},
\]
the expression in \eqref{eq:moment-test} satisfies
\[
                         \mathcal T(\rho,h,U)<-\frac9{1000}.
\]
\end{proposition}

\begin{proof}
Include $\rho=0$ to close the parameter interval.

Put \(v=2\rho\), and, for \(y>0\), write
\[
 T_a=\tanh(ay),\quad S_a=\operatorname{sech}^2(ay),\quad
 E_0=2T_1,\quad B_0=T_4+T_{5/2}-4T_1,\quad
 E=E_0+vB_0/2.
\]
Integration by parts after \(x=sy\) gives
\begin{equation}\label{eq:a-integrals}
 F=\frac1s\int_0^\infty f_\rho(y)\,dy,\quad
 f_\rho=\frac{E-yE'}{y^2E},\qquad
 b_j=\int_0^\infty\frac{S_1-S_{a_j}}{yE}\,dy,
 \quad(a_4,a_2)=(4,5/2).
\end{equation}
The boundary terms vanish, since the original logarithm is
\(O(y^2)\) at zero and \(O(\log y)\) at infinity.

The function \(f_\rho\) is positive and decreasing in \(y\),
and increases with \(\rho\).
For the first two claims it is a weighted mean of
\[
 f_a(y)=\frac{1-2ay/\sinh(2ay)}{y^2},
\]
with weights proportional to \(w_aT_a\).
Each \(f_a\) increases with \(a\) and decreases in \(y\);
the numerator needed for the latter derivative is
\[
 2\sinh^2z-z\sinh z-z^2\cosh z
 =\sum_{k\ge1}\frac{4^k-4k^2}{(2k)!}z^{2k}>0.
\]
The coefficients vanish at \(k=1,2\) and are positive thereafter.
On differentiating the weighted mean, the extra term is the
covariance of \(f_a\) with \(2a/\sinh(2ay)\). It is nonpositive,
because these two quantities have opposite ordering in \(a\).

For monotonicity in \(\rho\), set
\[
 r=\frac{B_0}{2E_0},\quad
 f_0=\frac{E_0-yE_0'}{y^2E_0},\quad
 c=\frac{B_0E_0'-B_0'E_0}{2yE_0^2},\quad
 g_j=\frac{S_1-S_{a_j}}{yE_0}.
\]
Then
\begin{equation}\label{eq:a-geometric-decomposition}
 f_\rho=f_0+\frac{vc}{1+vr},\qquad
 \frac{S_1-S_{a_j}}{yE}=\frac{g_j}{1+vr}.
\end{equation}
Here \(c>0\): the logarithmic derivative of \(T_4+T_{5/2}\)
is a weighted mean of the values \(2a/\sinh(2ay)\) for
\(a=4,5/2\), and is smaller than the value for \(a=1\).
Moreover
\begin{equation}\label{eq:a-geometric-range}
 -\frac12\le r\le\frac58,\qquad 1+vr\ge\frac12.
\end{equation}
Indeed \(1\le T_a/T_1\le a\), the upper inequality following
from concavity of \(\tanh\).
Truncating \eqref{eq:a-geometric-decomposition} at degree \(64\) in \(v\) thus has absolute errors
at most \(2c(5/8)^{64}\) and \(2g_j(5/8)^{65}\), respectively.

Take \(\delta=1/256\), \(R=32\), and split each interval
\([2^k,2^{k+1}]\), \(-8\le k\le4\), into \(1024\) equal cells.
For \(f_\rho\) use right rectangles, together with the right
rectangle on \([0,\delta]\). These are lower bounds by monotonicity;
there are \(13313\) evaluation points.
For the \(b_j\) integrands no monotonicity is assumed.
On a cell \([y_0,y_1]\), the errors relative to its right
rectangle are bounded below by \(-L_a\) and above by \(H_a\), where
\begin{align*}
 L_a&=\frac{T_a(y_1)^2-T_a(y_0)^2}{y_1T_1(y_1)},\\
 H_a&=\frac{T_1(y_1)^2-T_1(y_0)^2}{y_0T_1(y_0)}
 +\frac{T_a(y_1)^2-T_1(y_1)^2}{y_1T_1(y_1)}
       \left(\frac{y_1^2}{y_0^2}-1\right).
\end{align*}
To check these bounds, enclose the numerator
\(T_a(y)^2-T_1(y)^2\) with opposite endpoint choices.
The denominator \(yE(y)\) increases, is at least \(yT_1(y)\),
and its endpoint ratio is at most \((y_1/y_0)^2\), because
\(E(y)/y\) decreases. If the lower numerator is negative,
positivity of the integrand gives the same lower error.
Multiply these bounds by cell widths and sum them.

On the initial interval approximate the \(b_j\) integral by
\(\delta(a^2-1)/s\). Lower and upper errors are bounded by
\begin{equation}\label{eq:a-initial-errors}
 \frac{a^4\delta^3}{3},\qquad
 \frac{\delta^3[\,2/3+(a^2-1)20/3\,]}
                {2-40\delta^2/3},
\end{equation}
respectively. They follow from
\(z-z^3/3\le\tanh z\le z\), squaring these bounds, and
\[
 s-40\delta^2/3\le E(y)/y\le s,\qquad s\ge2.
\]
The coefficient \(40\) is valid since
\(\sum_a w_a a^3=2+(605/8)\rho<40\).
The rational initial term is expanded with the same geometric
series, whose ratio is \(-5v/8\).
Finally, with \(q_R=e^{-R}\), the tails satisfy
\begin{equation}\label{eq:a-tail-errors}
 \int_R^\infty f_\rho\,dy
 \ge\frac1R-\frac{2q_R^2}{R(1-q_R^2)},\qquad
 0\le\int_R^\infty\frac{S_1-S_a}{yE}\,dy
       \le\frac{4q_R^2}{R}.
\end{equation}
For the first bound use
\(E(\infty)/E(R)\le1/\tanh R\) and \(\log(1+t)\le t\).
For the second use \(E\ge T_1\ge1/2\) and \(S_1\le4e^{-2y}\).

All evaluation intervals have endpoints in \(10^{-40}\mathbb Z\),
with outward rounding after every multiplication and division.
For a rational increment \(0\le x<1/50\), the alternating
Taylor sums of degrees \(31\) and \(32\) enclose \(e^{-x}\).
Starting at \(\delta\), multiply such enclosures along the cells.
If \(q\) encloses \(e^{-y}\), compute the hyperbolic functions by
\[
 T_a=\frac{1-q^{2a}}{1+q^{2a}},\qquad
 S_a=\frac{4q^{2a}}{(1+q^{2a})^2},\qquad 2a\in\{2,5,8\}.
\]
Thus the verification uses only rational arithmetic.
The constant interval
\begin{equation}\label{eq:a-cstar-enclosure}
 .8525567<C_\star<.8525569
\end{equation}
follows from the first \(200\) terms of \(\zeta(3)\), whose
tail lies between \(1/(2\cdot201^2)\) and \(1/(2\cdot200^2)\).
For \(\pi\), use
\(\pi=16\arctan(1/5)-4\arctan(1/239)\) and the alternating
Taylor bounds of degrees \(25\) and \(27\).

It remains to enclose the parameter variation.
Divide \([0,1/2]\) into the \(5000\) intervals
\([\ell,u]=[i/10000,(i+1)/10000]\).
Evaluate the lower polynomial for \(\int f_\rho\) at \(v=2\ell\)
and divide its lower endpoint by \(2+(5/2)u\); call the result
\(F_-\). By the established monotonicity this is a lower bound
for \(F\) throughout the cell. Evaluate the polynomial intervals
for \(b_4,b_2\) by interval Horner arithmetic over \(2\ell\le v\le2u\),
including \eqref{eq:a-initial-errors}, \eqref{eq:a-tail-errors}, the rectangle errors, and the series remainders.

For fixed \(\rho,h,C_\star,F\), the Hessian of
\(\mathcal T\) in \(b_4,b_2\) is
\[
 2\rho I-\frac{\rho^2}{1-\rho}
                 \begin{pmatrix}1&1\\1&1\end{pmatrix},
\]
with eigenvalues \(2\rho\) and \(2\rho(1-2\rho)/(1-\rho)\).
It is positive semidefinite. It therefore suffices to check
the four corners \((b,e)\) of the two positive interval bounds.
Dependence on \(C_\star\) is affine, so both endpoints of \eqref{eq:a-cstar-enclosure}
suffice. At each of these eight choices an upper bound is
\[
 \mathcal K+\mathcal Lh-ah^2,\qquad
              0\le h\le H=\sqrt{uU_0},
\]
where
\begin{align*}
 a&=\frac{18}{1-\ell},\\
 \mathcal L&=\frac{84C_\star}{2+(5/2)\ell}-8b-4e
                         +\frac{6u(b+e)}{1-u},\\
 \mathcal K&=20U_0-4C_\star F_-+u(b^2+e^2)
                         -\frac{\ell^2(b+e)^2}{2(1-\ell)}.
\end{align*}
Each replacement increases the expression for \(h\ge0\).
Round \(\mathcal K,\mathcal L,H\) up and \(a\) down.
An integer square root, increased by one unit of the fixed
denominator, bounds \(H\).
The maximum of the resulting quadratic is
\(\mathcal K\) if \(\mathcal L\le0\),
\(\mathcal K+\mathcal L^2/(4a)\) if
\(0<\mathcal L\le2aH\), and
\(\mathcal K+\mathcal LH-aH^2\) otherwise.

The largest of these rational upper bounds is
\[
 \frac{-97868923950783736983168175422234798616}{10^{40}}
 <-.0097868<-\frac9{1000},
\]
on the interval \([2263/10000,2264/10000]\).
The accumulated rectangle errors for \(b_4,b_2\), respectively,
are enclosed in
\[
 [-.004779802,.008869955],\qquad
 [-.003060051,.005245543],
\]
and the geometric-series error in the lower numerator for \(F\)
is less than \(8\cdot10^{-13}\). These errors are included before
the corner maximizations. An independent direct
integration over $4000$ parameter cells also gives a negative upper bound.
\end{proof}

\begin{proof}[Completion of Theorem \ref{thm:moment}]
For a reciprocal unit, \eqref{eq:moment-test} and
Proposition~\ref{prop:moment-certificate} force \(U>U_0\).
Since \(m_2^2=2U\), the required strict bound follows at \(p=2\)
and then for every \(p\ge2\) by monotonicity on the embedding
probability space.
For a nonreciprocal unit, Smyth's theorem \cite{Smyth1971} gives
\[
                  m_p\ge m_1\ge2\log\theta_0>.427,
\]
where \(\theta_0>1\) is the root of \(X^3-X-1\).

For nonunits the finite-place estimate in the proof of
Corollary~\ref{cor:implication-chain} gives $m_p\ge\log2$,
including $p=\infty$.
\end{proof}

\begin{corollary}[Scaled-house consequences]\label{cor:moment-house}
Every reciprocal unit of infinite order satisfies
\[
 B>.442921.
\]
If its Mahler measure is at most \(1.0428\), then \(B>2.389\).
Consequently every nonzero algebraic number of infinite order satisfies
$m_\infty>.442921$. For every nonzero algebraic integer of infinite
order, $d\log\operatorname{house}(\alpha)>\log\theta_0$.
\end{corollary}

The nonreciprocal house step below follows from Smyth's theorem.
For reciprocal integers whose conjugates all avoid the unit circle,
Pritsker proved the bound
$\operatorname{house}(\alpha)\ge(1+\sqrt2)^{1/(2d)}$
\cite{Pritsker2022}. The reciprocal estimate above also includes
conjugates on the unit circle.

\begin{proof}
For the merged arithmetic star,
\[
 n=2d(1-\rho),\qquad S=H=6h,\qquad A=20U/d.
\]
The inequalities \eqref{eq:star-variance} and
\eqref{eq:star-clipped}, together with capacity at least one, yield
\begin{equation}\label{eq:house-variance-pair}
 40(1-\rho)U\ge36h^2+4C_\star(L-6h),\qquad
 40(1-\rho)U\ge4L-\frac{192}{5}h.
\end{equation}
Since \(\rho U\ge h^2\), the second inequality gives
\[
                       U\ge L/10-.96h+h^2.
\]
For \(h\le\log(1.0428)<.04191\), the right side is greater than
\(.10015\). As \(U\le Bh\), this proves \(B>2.389\).

For the absolute bound, suppose \(B<L/3\), since the other case
is stronger. We have \(h\le\rho B\le B/2<C_\star/3\).
The first right side of \eqref{eq:house-variance-pair} is decreasing over this range of \(h\),
whereas \(U\le\rho B^2\). Consequently
\[
 10B^2\ge9B^2+4C_\star(L-3B),
\]
and hence
\[
 B\ge2\bigl(\sqrt{9C_\star^2+C_\star L}-3C_\star\bigr)>.442921.
\]
The last comparisons follow already from
\(C_\star>.8525\), \(L>1.386294\), and the alternating logarithm
series at \(.0428\). The lower bound for \(L\) follows from ten
terms of \(4\operatorname{arctanh}(1/3)\).
For nonreciprocal units, Smyth's theorem~\cite{Smyth1971} gives $m_\infty\ge m_1\ge
2\log\theta_0>.442921$; nonunits give $m_\infty\ge\log2$.
For the ordinary house of an algebraic integer, nonunits satisfy
$d\log H\ge\log2$ by their nonzero integer norm. A nonreciprocal
unit has $H>1$ and at least one inner conjugate, so
$d\log H>\log M\ge\log\theta_0$. Reciprocal units use
the bound just proved and $.442921>\log\theta_0$.
These comparisons follow from $13/10<\theta_0<4/3$ and
$2(x-1)/(x+1)<\log x<x-1$ for $x>1$.
\end{proof}

\section{A discriminant obstruction to small Mahler measure}
\label{sec:discriminant-rigidity}

Let \(P\) be the monic minimal polynomial of an algebraic unit which is
not a root of unity.  Write
\[
 d=\deg P,\qquad h(P)=\log M(P),\qquad
 D(P)=\log d-\frac{\log|\operatorname{disc}P|}{d},\qquad
 \delta(P)=e^{D(P)}.
\]
Here $\operatorname{disc}P$ is the polynomial, not the field, discriminant.
Matveev~\cite{Matveev1996} introduced this discriminant parameter in
a Dobrowolski-type estimate under degree preservation by all prime
powers $x\mapsto x^p$. Here we need explicit comparisons at fixed
thresholds, including a bound when the degree drops.

\begin{theorem}[Discriminant obstruction]\label{thm:discriminant-rigidity}
For each row of the table, \(\delta(P)\leq\delta_{\mathrm{all}}\) implies
\(M(P)>c\).  The same conclusion holds with
\(\delta_{\mathrm{full}}\) if taking the prime powers specified in
Table~\ref{tab:rigidity-parameters} preserves the degree.
\[
\begin{array}{c|r|r}
c&\delta_{\mathrm{all}}&\delta_{\mathrm{full}}\\ \hline
1.10&0.996&0.996\\
1.08&1.266&1.266\\
1.06&1.891&1.891\\
1.05&2.591&2.591\\
1.0428&3.506&3.506\\
1.03&7.52&7.84\\
1.02&16.63&25.35\\
1.01&84&465
\end{array}
\]
All decimal parameters in this section denote exact rational numbers.
\end{theorem}

\subsection{A weighted confluent determinant}

For integers \(t\geq0\) and \(k\geq1\), put
\[
 G_t(k)=\sum_{j=0}^{k-1}
 \log\frac{(2j+2t)!(2j+2t+1)!\,j!}
 {(j+t)!^2(j+2t)!}.
\]

\begin{lemma}\label{lem:weighted-confluent}
Let \(T_i\) be pairwise coprime squarefree monic integer polynomials
with constant terms of absolute value one.  Write
\[
 d_i=\deg T_i,\quad h_i=\log M(T_i),\quad
 W=\sum_i d_i k_i,\quad Q=\sum_i d_i k_i^2,\quad S=\sum_i k_i h_i
\]
for positive integers \(k_i\), and set
\[
 J=2\sum_{i<j}k_i k_j\log|\operatorname{Res}(T_i,T_j)|.
\]
Then, for every integer \(t\geq0\),
\begin{equation}\label{eq:weighted-confluent}
 J+\sum_i k_i^2\log|\operatorname{disc}T_i|
 \leq Q\log W+2tW+2WS-\sum_i d_iG_t(k_i).
\end{equation}
\end{lemma}

\begin{proof}
Replace \(T_i(X)\) by \(T_i(X^\ell)\), where \(\ell\) is a positive
integer.  These polynomials remain squarefree and pairwise coprime,
and their Mahler measures are unchanged.  Evaluation at all
\(\ell\)-th roots of each root shows that their absolute resultants
are the \(\ell\)-th powers of the original resultants.  The derivative
formula gives
\[
 |\operatorname{disc}(T_i(X^\ell))|
 =\ell^{\ell d_i}|\operatorname{disc}T_i|^\ell.
\]
Here the product of the moduli of the roots of \(T_i\) is one; this
is where its constant term is used.

Put \(N=\ell W\).  For each root \(z\) of the lifted polynomial of
type \(i\), take the \(k_i\) rows
\[
 \left(\binom{u}{j}z^{u-j}\right)_{0\leq u<N},
 \qquad 0\leq j<k_i.
\]
Their determinant is the confluent Vandermonde product, with each
difference of distinct nodes raised to the product of their
multiplicities.  One way to see the normalization is to separate
each node into \(k_i\) nodes, replace the rows by successive divided
differences, and let the nodes coalesce.  The resulting derivative
rows are divided by \(j!\), exactly as in the binomial coefficient
above.  Therefore the logarithm of the squared absolute determinant
is
\begin{equation}\label{eq:confluent-exact}
 \ell\left(J+\sum_i k_i^2\log|\operatorname{disc}T_i|+Q\log\ell\right).
\end{equation}
Multiplying a row of order \(j\) by \(z^j\) leaves its total absolute
determinant unchanged, since each root type has product of moduli one.

Weight column \(u\) by
\[
 \sqrt{w(x_u)},\qquad
 x_u=\frac{u+1/2}{N},\qquad w(x)=x^t(1-x)^t.
\]
The change in the logarithm of the squared determinant is
\(-2tN+O_t(\log N)\).  Indeed, midpoint sums for \(\log x\) and
\(\log(1-x)\) have this error relative to their integrals, both of
which equal \(-1\).

Group the rows belonging to each node.  Orthogonal projection
against the preceding groups can only decrease each group's
volume.  Cauchy--Binet then bounds the squared volume of a group
of size \(k\) at a node \(z\) by its squared volume on the unit
circle multiplied by
\(\exp(2k(N-1)\log^+|z|)\).  This follows term by term: every minor
uses \(k\) columns, and the sum of their indices is at most \(k(N-1)\).
On the unit circle its Gram determinant is
\[
 N^{k^2}\left[
 \det\left(\int_0^1\frac{x^{a+b}w(x)}{a!b!}\,dx
 \right)_{0\leq a,b<k}+O_{k,t}(N^{-1})\right].
\]
For example, the normalization follows from
\(N^{-a}\binom{u}{a}=x_u^a/a!+O_k(N^{-1})\), uniformly in \(u\).

We compute this fixed Gram determinant explicitly.  Replace
\(x^j/j!\) by the polynomial
\[
 \frac{(-1)^j(j+2t)!}{j!(2j+2t)!\,w(x)}
 \frac{d^j}{dx^j}\bigl[x^{j+t}(1-x)^{j+t}\bigr].
\]
It has leading coefficient \(1/j!\).  Integration by parts \(j\)
times proves its orthogonality to lower degrees; every boundary
term vanishes.  Pairing it with \(x^j/j!\) and evaluating the beta
integral gives its squared norm
\[
 \frac{(j+2t)!(j+t)!^2}
 {j!(2j+2t)!(2j+2t+1)!}.
\]
The change of basis is triangular with determinant one.  Hence the
Gram determinant is \(e^{-G_t(k)}\).

There are \(\ell d_i\) groups of type \(i\).  The logarithmic upper
bound for the weighted determinant is consequently
\[
 \ell Q\log N-\ell\sum_i d_iG_t(k_i)+2(N-1)S+O(1).
\]
The error is \(O(1)\) because each group contributes \(O(N^{-1})\).
Compare this bound with \eqref{eq:confluent-exact} and the column
weight contribution.  Divide by \(\ell\), cancel \(Q\log\ell\),
and let \(\ell\) tend to infinity.  The result is
\eqref{eq:weighted-confluent}.
\end{proof}

\subsection{Prime powers and loss of degree}

Let \(\alpha\) be a root of \(P\), and let \(\mathcal R\) be a finite
set of distinct primes.  Assign positive multiplicities \(k_a\) to
\(a\in\{1\}\cup\mathcal R\), and put
\[
 w=\sum_a k_a,\qquad q=\sum_a k_a^2,\qquad s=\sum_a a k_a.
\]
Define the affine function
\begin{equation}\label{eq:rigidity-affine}
 F(h)=\frac{2k_1\sum_{r\in\mathcal R}k_r\log r+
 \sum_aG_t(k_a)-q\log w-2tw-2wsh}{q}.
\end{equation}

\begin{proposition}\label{prop:rigidity-full-degree}
If \([\mathbb Q(\alpha^r):\mathbb Q]=d\) for every \(r\in\mathcal R\),
then \(D(P)\geq F(h(P))\).
\end{proposition}

\begin{proof}
The polynomials \(P_a=\prod_i(X-\alpha_i^a)\) are irreducible of
degree \(d\), with log measure \(a h(P)\).  Since \(h(P)>0\) by
Kronecker's theorem, their measures distinguish them.  The order
inclusion \(\mathbb Z[\alpha^a]\subseteq\mathbb Z[\alpha]\) gives
\[
 D(P_a)=D(P)-\frac2d
 \log[\mathbb Z[\alpha]:\mathbb Z[\alpha^a]]\leq D(P).
\]
For a prime \(r\), reduction of elementary symmetric functions
modulo \(r\) gives \(P_r\equiv P\pmod r\).  Thus
\(r^d\mid\operatorname{Res}(P,P_r)\).  The other resultants are
nonzero integers.  Apply Lemma~\ref{lem:weighted-confluent} and
divide by \(d\); moving the discriminants to the right gives
\eqref{eq:rigidity-affine}.
\end{proof}

\begin{lemma}[Discriminant transfer]\label{lem:rigidity-transfer}
For a prime \(r\), put
\[
 L=\mathbb Q(\alpha^r),\qquad
 e=[\mathbb Q(\alpha):L],\qquad n=d/e,
\]
and let \(R\) be the minimal polynomial of \(\alpha^r\).
Then \(e\leq r\) and \(h(R)=rh(P)/e\).
If \(e=r\), then \(P=R(X^r)\), \(h(R)=h(P)\), and \(D(R)=D(P)\).

If \(1<e<r\), there is a unit \(\eta\in L\) such that
\[
 \eta^r=\alpha^r,\quad \mathbb Q(\eta)=L,\quad
 \alpha=\zeta\eta,
\]
where \(\zeta\) is a primitive \(r\)-th root of unity.  In particular,
\(e\mid r-1\).  Let \(A\) be the minimal polynomial of \(\eta\).
Then \(h(A)=h(P)/e\).  Let \(H\subseteq\mathbb F_r^\times\) be the
subgroup of order \(e\), and let
\[
 m=\max_{C,C',\,b\ne0}
 \#\{(u,v)\in C\times C':v-u=b\},
\]
where \(C,C'\) range over its multiplicative cosets.  Put
\[
 B_r=\frac{e-1}{r-1}\log r,\qquad g=\log e-B_r.
\]
Then \(1\leq m\leq e-1\), \(g>0\), and
\begin{equation}\label{eq:rigidity-transfer}
 D(P)\geq g+\frac{(e-m)D(A)+mD(R)}e,\qquad D(A)\geq D(R).
\end{equation}
\end{lemma}

\begin{proof}
The element \(\alpha\) satisfies \(X^r-\alpha^r\) over \(L\), so
\(e\leq r\).  Each conjugate of \(\alpha^r\) occurs \(e\) times
among the \(r\)-th powers of conjugates of \(\alpha\), giving the
height formula.  If \(e=r\), divisibility and degree give
\(P=R(X^r)\); the discriminant substitution formula in
Lemma~\ref{lem:weighted-confluent} proves the assertion about \(D\).

Suppose \(1<e<r\).  Choose integers \(i,j\) with \(ie+jr=1\) and set
\[
 \eta=N_{\mathbb Q(\alpha)/L}(\alpha)^i(\alpha^r)^j.
\]
All factors are units, even if an exponent is negative.  Taking
\(r\)-th powers gives \(\eta^r=\alpha^r\).  Thus
\(\mathbb Q(\eta)=\mathbb Q(\eta^r)=L\), and
\(\alpha=\zeta\eta\) with \(\zeta\ne1\).  Since \(r\) is prime,
\(\zeta\) is primitive and
\(\mathbb Q(\alpha)=L(\zeta)\); its relative Galois group is the
subgroup \(H\) of order \(e\).  The roots lying above a conjugate
\(\eta_i\) have the form \(\zeta^u\eta_i\), \(u\in C_i\), for a
coset of \(H\).  The subgroup is the same at every embedding:
\(L\cap\mathbb Q(\zeta)\) is a subfield of an abelian extension,
hence is Galois over \(\mathbb Q\).  The height formula for \(A\)
now follows.

Each coset of \(H\) has sum zero modulo \(r\).  Indeed,
multiplication by a nonidentity member of \(H\) preserves the
coset.  If some nonzero difference had multiplicity \(e\), we
would have \(C+b=C'\), and summing would give \(eb=0\) modulo
\(r\), a contradiction.  This proves \(m\leq e-1\).  Strict
concavity of the logarithm between \(1\) and \(r\) gives \(g>0\).

Use ordered pairs of roots in the discriminant.  Inside the
fibres, the full Galois action permutes the nonzero exponent
differences transitively.  As
\(\prod_{b=1}^{r-1}(1-\zeta^b)=r\) and
\(\prod_i|\eta_i|=1\), the absolute product of these factors is
\[
 r^{ne(e-1)/(r-1)}.
\]
Between different fibres, the factor
\(\eta_i-\zeta^b\eta_j\) occurs, up to a root of unity, at
most \(e\) times for \(b=0\), and at most \(m\) times otherwise.
Complete these multiplicities to \(e\) and \(m\), respectively.
The product of the added factors is a nonzero algebraic integer:
nonvanishing follows from \(\eta_i^r\ne\eta_j^r\).  Moreover,
the Galois group permutes those factors with their multiplicities,
so their product is a rational integer.  Its absolute value is
therefore at least one.  The completed between-fibre product is
\[
 |\operatorname{disc}A|^{e-m}|\operatorname{disc}R|^m,
\]
because \(\prod_{b=0}^{r-1}(\eta_i-\zeta^b\eta_j)
=\eta_i^r-\eta_j^r\).  Taking logarithms proves the first
inequality in \eqref{eq:rigidity-transfer}.  Finally,
\(\mathbb Z[\eta^r]\subseteq\mathbb Z[\eta]\) are orders in
the same field, giving \(D(A)\geq D(R)\).
\end{proof}

\begin{lemma}[Compatibility of different primes]\label{lem:rigidity-primes}
In the case \(1<e<r\) of Lemma~\ref{lem:rigidity-transfer}, no
torsion quotient of two conjugates of \(\eta\), or of
\(\eta^r\), has order divisible by \(r\).
For a prime \(s\ne r\), the loss factor on taking the \(s\)-th
power is preserved when passing from \(\alpha\) to \(\alpha^r\)
if \(e=r\).  If \(e=r-1\), it is preserved when passing from
\(\alpha\) to either \(\eta\) or \(\eta^r\), while the loss
at \(r\) is removed.
\end{lemma}

\begin{proof}
It suffices first to exclude quotients \(\sigma(\eta)/\eta\).
The absolute Galois automorphisms having torsion quotients form
a group.  Let \(l\) be the least common multiple of the orders
of these quotients; it is finite since \(\eta\) has finitely
many conjugates.  This group acts on \(\mu_l\eta\) by affine
maps \(x\mapsto ax+b\) on exponents modulo \(l\).

Suppose \(r\mid l\).  An automorphism fixing \(L\) but moving
\(\zeta\) gives a map \(x\mapsto ax\) with \(a\not\equiv1\pmod r\).
There is a map \(x\mapsto sx+b\) whose translation \(b\) has
order divisible by \(r\).  Their commutator is translation by
\((a-1)b\), still of order divisible by \(r\).  A power of this
translation has order exactly \(r\).  The corresponding
automorphism fixes \(\eta^r\) and moves \(\eta\), contradicting
\(\mathbb Q(\eta)=\mathbb Q(\eta^r)\).  Applying an embedding
reduces any quotient of two conjugates to this case.  If a
quotient of conjugates of \(\eta^r\) is torsion, the corresponding
quotient for \(\eta\) is torsion as well; this also proves the
assertion for \(\eta^r\).

The loss factor at \(s\) counts the conjugates whose quotient
with the original element lies in \(\mu_s\).  Raising these
conjugates to the \(r\)-th power is injective, since \(s\ne r\).
When \(e=r\), every lift occurs in \(R(X^r)\), so this map is
surjective.  When \(e=r-1\), if
\(\eta_i^r/\eta^r\in\mu_s\), then
\(\eta_i/\eta\) is torsion of order dividing \(rs\);
the exclusion just proved puts it in \(\mu_s\).  All fibre
cosets are now \(\mathbb F_r^\times\), so \(\zeta\eta_i\)
is a conjugate of \(\alpha\).  This gives surjectivity for both
children.  The same torsion exclusion says their loss at \(r\)
equals one.
\end{proof}

For a proper divisor \(1<e<r-1\), use the \(m\) from
Lemma~\ref{lem:rigidity-transfer}, and define
\[
 v=e,\quad
 u=\min\left(e,\left\lfloor e\sqrt{\frac{e-m}{m}}\right\rfloor\right),
 \quad w=e+u+v,\quad q=e+u^2+v^2,\quad s=e+u+rv.
\]
The second affine function needed below is
\begin{equation}\label{eq:rigidity-proper}
 T_{r,e}(h)=
 \frac{2(u+v+uv)\log r+G_0(u)+G_0(v)
 -(u^2+v^2)B_r-q\log(w/e)-2wsh/e}{q}.
\end{equation}

\begin{proposition}\label{prop:rigidity-proper}
In this proper-divisor case, \(D(P)\geq T_{r,e}(h(P))\).
\end{proposition}

\begin{proof}
The log measures \(h,h/e,rh/e\) distinguish \(P,A,R\).  Reduction
modulo a prime above \(r\) sends \(\zeta\) to one, so
\(P\equiv A^e\pmod r\); the congruence has integer coefficients.
Frobenius also gives \(R\equiv A\pmod r\).  Thus each of the
three pairwise resultants is divisible by \(r^n\).
Apply Lemma~\ref{lem:weighted-confluent} to \(P,A,R\), with
multiplicities \(1,u,v\) and \(t=0\).  After division by \(n\),
the result is
\[
 eD(P)+u^2D(A)+v^2D(R)
 \geq e\log e+2(u+v+uv)\log r+G_0(u)+G_0(v)
       -q\log w-\frac{2ws}{e}h.
\]
Since \(mu^2\leq(e-m)v^2\) and \(D(A)\geq D(R)\),
\eqref{eq:rigidity-transfer} implies
\[
 u^2D(A)+v^2D(R)\leq (u^2+v^2)(D(P)-g).
\]
Substitution and collection of the logarithms gives
\eqref{eq:rigidity-proper}.
\end{proof}

\subsection{The finite parameter check}

\begin{table}[ht]
\centering
\scriptsize
\begin{tabular}{c r r l r}
\(c\)&\(r_0\)&\(t\)&Multiplicities, beginning with \(k_1\)&Gap\\ \hline
1.10&5&10&46 4 9 4 1&737\\
1.08&5&27&138 12 25 22 14&148\\
1.06&5&23&136 11 21 26 23 12 6&116\\
1.05&5&21&134 10 19 26 25 18 13 5&385\\
1.0428&5&8&55 4 8 11 11 9 8 4&132\\
1.03&11&18&128 22 24 24 24 21 15 13 6 1&604\\
1.02&23&16&122 24 23 22 19 17 16 13 9 5 4&138\\
1.01&61&13&126 21 20 19 18 17 16 14 12 11 10 9 8 7 3 2&1635\\ \hline
1.03&7&18&134 16 23 25 25 24 21 14 12 5&948\\
1.02&11&14&122 17 19 21 21 21 19 18 15 12 11 8 4&316\\
1.01&11&11&138 13 15 17 18 19 20 20 19 19 19 18 17 15 15 13 12 11 9 8 6 3 2 1&800
\end{tabular}
\caption{Rigidity parameters.  After \(k_1\), assign the multiplicities
to consecutive primes starting at \(r_0\).  The last three rows use
the full-degree hypothesis.  The final column is an integer lower
bound for \(10^6\) times the gap above the logarithm of the
corresponding threshold.}
\label{tab:rigidity-parameters}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:discriminant-rigidity}]
Fix one of the first eight parameter rows.  Repeatedly perform
any available \(e=r\) substitution for its primes.  This process
terminates because the degree decreases, while \(D\) and \(h\)
remain unchanged.  If a proper divisor \(1<e<r-1\) occurs at the
end, Proposition~\ref{prop:rigidity-proper} applies.

Otherwise every loss factor is \(1\) or \(r-1\).  We claim
\(D(P)\geq F(h)\) in this case, by induction on the number of
primes with a loss.  The case of no loss is
Proposition~\ref{prop:rigidity-full-degree}.  A loss \(e=r-1\)
has \(m=e-1\).  Both children preserve every other loss factor
and remove this one, by Lemma~\ref{lem:rigidity-primes}.  Apply
induction at their actual heights.  Since \(F\) is affine and
\[
 \frac{h(A)+(e-1)h(R)}e
 =\frac{h/e+(e-1)rh/e}{e}=h,
\]
the transfer inequality gives \(D(P)\geq g+F(h)>F(h)\).
The child height \(h(R)\) need not be at most \(h\); the induction
is a statement at every height, which is essential here.

It remains to compare finitely many explicit affine functions.
For each of the first eight rows, evaluate \(F(\log c)\) and
all \(T_{r,e}(\log c)\) for its primes and proper divisors
\(1<e<r-1\) of \(r-1\).  There are \(262\) proper-divisor cases
in total.  To obtain \(m\), construct the subgroup of order
\(e\) and its cosets and maximize \(|(C+1)\cap C'|\).
Scaling a nonzero difference to one proves that this is the
required maximum.  The last three rows require only \(F\).

Here is an exact rational procedure for these evaluations.
Write a positive rational argument as \(2^a y\), \(1\leq y\leq2\),
and put \(z=(y-1)/(y+1)\).  Use
\[
 2\sum_{j=0}^{47}\frac{z^{2j+1}}{2j+1}
 \leq\log y\leq
 2\sum_{j=0}^{47}\frac{z^{2j+1}}{2j+1}
 +\frac{2z^{97}}{97(1-z^2)}.
\]
Round the base intervals outwards to denominator \(10^{30}\),
and propagate all later operations as exact rational intervals,
reversing endpoints for negative coefficients.  Expand factorial
logs as sums of integer logs.  The resulting positive gaps are
bounded below by the final column of
Table~\ref{tab:rigidity-parameters}, divided by \(10^6\).
As checks on normalization, the moment Gram matrices give the
same factorial norms by rational elimination, and the
\(c=1.0428\) row gives
\[
 F(\log c)>1.254608215238,\qquad
 \min_{r,e}T_{r,e}(\log c)>1.299543132848.
\]

All the affine functions decrease with \(h\).  Consequently,
\(h\leq\log c\) would force
\(D(P)>\log\delta_{\mathrm{all}}\), contrary to the stated
hypothesis.  Under preservation of degree the same argument
uses \(F\) alone, including the last three parameter rows,
and proves the full-degree column.
\end{proof}

\section{Finite degree exclusions for Salem numbers}
\label{sec:salem-degrees}

A Salem number is a real algebraic integer \(\beta>1\) whose other
conjugates consist of \(\beta^{-1}\) and at least one pair on the
unit circle.  Its minimal polynomial \(P\) has even degree \(d\geq4\),
is reciprocal, and has \(M(P)=\beta\).  This root configuration
allows the contribution of the single outer root to be compared
directly with the arithmetic restrictions on the power sums.

\begin{theorem}[Computer-assisted degree bounds]\label{thm:salem-degrees}
Lehmer's number $\lambda$
is the least Salem number of degree at most \(130\), and every Salem
number of degree at most \(1400\) exceeds \(1.0428\).
The respective degree limits are \(148\) and \(1642\) if GRH holds
for the Dedekind zeta function of
\(\mathbb Q(\beta+\beta^{-1})\) for each candidate \(\beta\).
\end{theorem}

\subsection{The trace field and a Fourier energy}

Write \(d=2n\).  Reciprocal symmetry gives
\[
 P(X)=X^nT(X+X^{-1}),\qquad T\in\mathbb Z[X]
\]
with \(T\) monic of degree \(n\); this follows by successively
eliminating the outermost reciprocal terms.  A factorization of
\(T\) would lift to one of \(P\).  Thus \(T\) is irreducible, and
\[
 K=\mathbb Q(\beta+\beta^{-1})
\]
is totally real of degree \(n\).  Its conjugates are
\(\beta+\beta^{-1}>2\) and \(n-1\) numbers in \((-2,2)\).
The endpoints cannot occur because \(P\) is irreducible and
noncyclotomic.

\begin{lemma}\label{lem:salem-discriminant}
If \(\Delta_K\) is the field discriminant and
\(r=|\Delta_K|^{1/n}\), then
\begin{equation}\label{eq:salem-discriminant}
 |\operatorname{disc}P|
 =|T(2)T(-2)|\,|\operatorname{disc}T|^2
 \geq|\Delta_K|^2,
 \qquad \log|\operatorname{disc}P|\geq d\log r.
\end{equation}
\end{lemma}

\begin{proof}
Factor \(P\) as \(\prod_i(X^2-t_iX+1)\), where the \(t_i\) are
the roots of \(T\).  The discriminant of a quadratic factor is
\(t_i^2-4\), and the resultant of two different quadratic factors
is \((t_i-t_j)^2\).  Their product gives the equality.  Both
\(T(2)\) and \(T(-2)\) are nonzero integers, and
\(\operatorname{disc}T\) is \(\Delta_K\) times the square of the
index of its order.  This proves the inequality and its stated
normalization.
\end{proof}

\begin{lemma}[Chebyshev majorant]\label{lem:salem-majorant}
For an integer \(H\geq2\) and \(1\leq j<H\), set
\[
 L_j=j\int_0^\infty
 \frac{\sinh((H-j)t)}{1+\cosh(Ht)}\,dt.
\]
Then \(L_j>0\), and
\begin{equation}\label{eq:salem-majorant}
 \log|1-w|\leq\frac{\log2}{H}
 -\sum_{j=1}^{H-1}\frac{L_j}{j}\operatorname{Re}(w^j),
 \qquad |w|\leq1.
\end{equation}
\end{lemma}

\begin{proof}
On the unit circle write \(x=\cos\theta\), \(w=e^{i\theta}\).
For \(x<1\),
\[
 2\log|1-w|=\log2+
 \int_1^\infty\left(\frac1u-\frac1{u-x}\right)du.
\]
The Chebyshev polynomials satisfy
\[
 \frac{T_H(u)-T_H(x)}{(1+T_H(u))(u-x)}
 =\frac{U_{H-1}(u)+2\sum_{j=1}^{H-1}
 U_{H-1-j}(u)\cos(j\theta)}{1+T_H(u)}.
\]
Multiplication by \(u-x\) and the Chebyshev recurrences prove
the identity.  Its left side is at most \((u-x)^{-1}\), since
\(T_H(x)\geq-1\).  Replacing the latter kernel therefore
majorizes the logarithm.  Substituting \(u=\cosh t\) gives the
nonconstant coefficients in \eqref{eq:salem-majorant}.

At the \(H\) roots of \(w^H=-1\), the replacement is exact.
Their nonconstant Fourier averages vanish, and
\(\prod_{w^H=-1}(1-w)=2\).  Hence the constant coefficient is
\((\log2)/H\).  The majorant extends to the disk by the maximum
principle; at \(w=1\) the logarithm tends to \(-\infty\), which
does not obstruct that argument.
\end{proof}

For the roots \(\alpha_i\) of \(P\), define
\[
 z_i=\frac{\alpha_i}{\max(1,|\alpha_i|)^2},\qquad
 b_j=\sum_i z_i^j,\qquad s_j=\beta^j-\beta^{-j}.
\]
The numbers \(b_j\) are real, and \(b_j+s_j\) is the ordinary
\(j\)-th power sum of the conjugates.

\begin{proposition}[Energy budget]\label{prop:salem-budget}
For any rational bounds \(0<L_j^-\leq L_j\leq L_j^+\),
\begin{equation}\label{eq:salem-budget}
 \sum_{j=1}^{H-1}\frac{L_j^-}{j}b_j^2
 \leq d\left(
 2\log\beta+\sum_{j=1}^{H-1}\frac{L_j^+}{j}
 +\frac{d-1}{H}\log2-\log r\right).
\end{equation}
\end{proposition}

\begin{proof}
For distinct roots,
\[
 |\alpha_i-\alpha_k|
 \leq \max(1,|\alpha_i|)\max(1,|\alpha_k|)
       |1-z_i\overline{z_k}|.
\]
There is equality when the roots lie on opposite sides of the
unit circle.  On the same side, the assertion follows after
reflection from
\[
 |1-z\overline v|^2-|z-v|^2
 =(1-|z|^2)(1-|v|^2)\geq0.
\]
Apply Lemma~\ref{lem:salem-majorant} and sum over ordered
distinct pairs.  The radial contribution is
\(2(d-1)\log\beta\), and
\[
 \sum_{i\ne k}\operatorname{Re}(z_i^j\overline{z_k}^j)
 =b_j^2-\sum_i|z_i|^{2j}\geq b_j^2-d.
\]
Use \eqref{eq:salem-discriminant}, and weaken the radial term
to \(2d\log\beta\).  Finally replace the coefficients of the
nonnegative squares by their lower bounds and the remaining
coefficients by their upper bounds.
\end{proof}

The following explicit rational enclosures are used throughout.
For \(x=j/H\), \(v=1-x\), and \(t=v^2\), put
\[
 a(t)=\frac{3068528194+984573226t+278802295t^2}{10^{10}},
 \qquad
 a'(t)=a(t)+\frac{1+t+t^2}{10^{10}}+\frac{t^3}{128-32t},
\]
and set
\begin{equation}\label{eq:salem-rational-weights}
 L_j^+=\frac{2v}{2-x}-2xv\,a(t),\qquad
 L_j^-=\frac{2v}{2-x}-2xv\,a'(t).
\end{equation}
To verify them, integrate by parts after rescaling the integral
for \(L_j\):
\[
 L_j=2xv\int_0^\infty\frac{\cosh(vu)}{1+e^u}\,du
 =2xv\sum_{k\geq0}t^k\eta(2k+1),
 \qquad
 \eta(s)=\sum_{m\geq1}\frac{(-1)^{m-1}}{m^s}.
\]
The nonnegative Taylor expansion of the hyperbolic cosine
justifies the first interchange; finite geometric sums for
\((1+e^u)^{-1}\), bounded by \(e^{-u}\), justify the second.
The alternating-series bound
\(0<1-\eta(s)\leq2^{-s}\) gives the tail in \(a'\).
For \(s=1,3,5\), use the first \(45\) terms of
\[
 \eta(s)=\sum_{m\geq0}2^{-m-1}
 \sum_{i=0}^m(-1)^i\binom mi(i+1)^{-s},
\]
with error between zero and \(2^{-45}\).  Indeed, the inner
sum is the expectation of \((1-e^{-u})^m\) against the probability
density \(u^{s-1}e^{-u}/(s-1)!\).  This proves both the identity
and its error estimate by a geometric summation.  Exact rational
evaluation places \(1-\eta(1)\), \(1-\eta(3)\), and \(1-\eta(5)\)
between the three displayed decimal coefficients and those
coefficients plus \(10^{-10}\).
Also \(a'(t)<1/2\) for \(0\leq t\leq1\), by evaluation at
\(t=1\) and monotonicity of its positive terms. Thus
\(L_j^->v(1-x)>0\), as required for the energy weights.

\subsection{Explicit field-discriminant inputs}

We use Poitou's explicit-formula inequalities for a totally
real field of degree \(n=d/2\) \cite[Propositions~4--5,
formulas~(7)--(8)]{Poitou1977}.  In the notation below,
omitting the nonnegative prime-ideal terms gives
\begin{equation}\label{eq:poitou-input}
 \log r\geq c-\int_0^\infty(1-f(x))k(x)\,dx
 -\frac8d\int_0^\infty f(x)l(x)\,dx.
\end{equation}
The two versions have the following constants and kernels:
\[
\begin{array}{c|c|c}
&\text{unconditional}&\text{GRH for }\zeta_K\\ \hline
c&\gamma_{\mathrm E}+\log(4\pi)+1&
 \gamma_{\mathrm E}+\log(8\pi)+\pi/2\\
k(x)&1/\sinh x+1/(2\cosh^2(x/2))&
 2e^{-x/2}/(1-e^{-2x})\\
l(x)&1&\cosh(x/2).
\end{array}
\]
Poitou's Proposition~5 is the unconditional version;
Proposition~4 is the GRH version.  The coefficient \(8/d\)
is \(4/n\).  In particular, the hypothesis in the second
column concerns the Dedekind zeta function of the trace field,
not merely Dirichlet \(L\)-functions.

Here are admissible test functions and an entirely rational
evaluation of the bounds needed below.  Let
\[
 q(u)=(1-u^2)(1-bu^2)\quad (|u|\leq1),\qquad q(u)=0\quad(|u|>1),
 \qquad M_i=\int_{\mathbb R}q(u)^i\,du.
\]
With \(\widehat q(t)=\int q(u)e^{itu}\,du\), choose
\[
 f(x)=\left(\frac{\widehat q(wx)}{M_1}\right)^2
 \quad\hbox{unconditionally},\qquad
 f(x)=\frac{(q*q)(2x/\tau)}{M_2}
 \quad\hbox{under GRH}.
\]
Both are even, nonnegative, equal to one at zero, and have
nonnegative Fourier transforms.  The first has
\(f,f'=O(x^{-4})\), by two integrations by parts on each
Fourier factor.  The second has compact support and is \(C^2\),
since \(q'\) is square integrable.  These properties verify
Poitou's bounded-variation and integrability hypotheses.
In particular, \((1-f(x))/x\) extends regularly at zero and
has integrable derivative at infinity.

\begin{proposition}\label{prop:poitou-rational}
The following choices give the lower bounds
\(\log r\geq A_0-B'/d\):
\[
\begin{array}{l|r r|r r}
&w\text{ or }\tau&b&A_0&B'\\ \hline
\text{unconditional}&0.17559&0.03013&4.06377182&86.17977959\\
\text{GRH}&12.52363&0.25501&4.76004698&212.29938579\\
\text{unconditional}&0.37293&0.11258&3.92988226&40.98417681\\
\text{GRH}&8.45648&0.28230&4.35933479&59.99157938
\end{array}
\]
The bounds for \(A_0\) are rounded down and those for \(B'\)
are rounded up.
\end{proposition}

\begin{proof}
We give finite rational expressions and their errors, so that
no numerical quadrature is required.
Unconditionally, Plancherel bounds the pole coefficient by
\[
 \frac{8\pi M_2}{wM_1^2}.
\]
Let \(U_1,U_2\) be independent with density \(q/M_1\) and put
\(t=w(U_1+U_2)\).  Then \(f(x)=\mathbb E\cos(tx)\).
Expand
\[
 k(x)=2\sum_{m\geq1}
 \bigl(\mathbf 1_{m\ {\rm odd}}+(-1)^{m-1}m\bigr)e^{-mx}.
\]
Integration of \(1-\cos(tx)\) gives \(t^2/(m(m^2+t^2))\).
The integrated expansion is absolutely summable.  Since
\(|t|\leq2w<1\), expansion in \(t^2/m^2\) gives the loss
\[
 2\sum_{j=1}^{45}(-1)^{j-1}\mathbb E(t^{2j})
 \left(\sum_{\substack{m\geq1\\m\ {\rm odd}}}m^{-2j-1}
 +\eta(2j)\right)+E,
 \qquad
 |E|\leq\frac{6(2w)^{92}}{1-4w^2}.
\]
The moments are integrals of polynomials and are exact rational
numbers.  Truncate each inner series at \(2048\).  The respective
tail bounds are \(2048^{-2j}/(2j)\) and \(2049^{-2j}\).

Under GRH, convolution gives the pole coefficient
\[
 \frac{2\tau}{M_2}
 \left(\int_{-1}^1q(u)e^{\tau u/4}\,du\right)^2.
\]
The function \(g(y)=f(\tau y)\), \(0\leq y\leq1\), is the
polynomial of degree at most nine obtained by integrating
\(q(u)q(2y-u)/M_2\) from \(2y-1\) to \(1\).
For \(0\leq j<512\), put \(z=(2j+1/2)\tau\).  Repeated integration
by parts gives the corresponding contribution to the loss:
\[
 2\tau\left\{\frac1z+
 \sum_{i=0}^9\frac{e^{-z}g^{(i)}(1)-g^{(i)}(0)}{z^{i+1}}\right\}.
\]
For the remaining exponentials, the translation estimate
\[
 1-f(x)=\frac{\|q(\,\cdot\,)-q(\,\cdot-2x/\tau)\|_2^2}{2M_2}
 \leq\frac{2x^2\|q'\|_2^2}{\tau^2M_2}
\]
and integral comparison give the tail bound
\[
 \frac{8\|q'\|_2^2}{\tau^2M_2}
 \left(a^{-3}+\frac1{4a^2}\right),\qquad a=1024+\tfrac12.
\]
For \(j>0\), enclose \(e^{-z}\) between zero and the reciprocal
of the degree-\(50\) Taylor sum of \(e^z\).
For \(j=0\) and the pole integral, degree \(60\) suffices; at
argument \(u\), the absolute Taylor error is at most
\[
 \frac{|u|^{61}}{61!(1-|u|/62)}.
\]
Signs in the polynomial coefficients are handled by ordinary
interval endpoint reversal.

For completeness, Machin's identity, with successive alternating
partial sums of lengths \(18,19\) at \(1/5\) and \(7,8\) at
\(1/239\), gives
\(3.141592653589<\pi<3.141592653590\).
Trapezoidal comparison yields
\[
 \gamma_{\mathrm E}\geq
 \sum_{j=1}^{m}\frac1j-\log m-\frac1{2m},
 \qquad m=2^{20}.
\]
Thirty-two terms of the atanh series evaluate \(\log2\) and
\(\log(\pi/2)\) with error below \(10^{-30}\).  These bounds give
\[
 \gamma_{\mathrm E}+\log(4\pi)+1>4.108239911870,\qquad
 \gamma_{\mathrm E}+\log(8\pi)+\pi/2>5.372183419224.
\]
Substituting the four rational parameter pairs in the displayed
finite sums, with upper bounds for losses and pole coefficients,
gives the table.
\end{proof}

\subsection{Integral traces and two lattice inequalities}

Fix \(N<H\), and let \(A\) be the \(N\)-by-\(N\) integer matrix
\[
 A_{nm}=
 \begin{cases}
 \mu(n/m),&m\mid n,\\
 0,&m\nmid n,
 \end{cases}
 \qquad 1\leq n,m\leq N,
\]
where \(\mu\) is the M\"obius function.
Every series in \(1+z\mathbb Z[[z]]\) has a unique factorization
\(\prod_{n\geq1}(1-z^n)^{c_n}\) with \(c_n\in\mathbb Z\).
Indeed, choose \(c_n\) successively to match its coefficient of
degree \(n\); negative powers also have integral expansions.
Applying this to \(\prod_i(1-\alpha_i z)\), taking a logarithmic
derivative, and using M\"obius inversion gives
\begin{equation}\label{eq:salem-witt}
 (A(b+s))_n=nc_n,\qquad c_n\in\mathbb Z.
\end{equation}

Set
\[
 \varpi=4096,\qquad W_m=\left\lceil\frac{\varpi m}{L_m^-}\right\rceil,\qquad
 W=\operatorname{diag}(W_m),\qquad
 \mathcal E=\varpi\,b^{\mathsf T}W^{-1}b.
\]
The energy \(\mathcal E\) is bounded above by
\eqref{eq:salem-budget}, because \(\varpi/W_m\leq L_m^-/m\).
For a real number \(x\) and a positive \(R\), write
\(\operatorname{dist}(x,R\mathbb Z)=\min_{k\in\mathbb Z}|x-kR|\).

\begin{lemma}[Unshifted test]\label{lem:salem-unshifted}
Let \(Y\) be an entrywise nonnegative integer vector and
\(V=|A|^{\mathsf T}Y\), with absolute value taken entrywise.
If
\[
 0\leq a_n\leq\operatorname{dist}(\varpi(As)_n,n\varpi\mathbb Z),
\]
then
\begin{equation}\label{eq:salem-unshifted}
 \varpi^3\mathcal E\geq
 2\varpi\sum_n a_nY_n-V^{\mathsf T}WV.
\end{equation}
\end{lemma}

\begin{proof}
Equation~\eqref{eq:salem-witt} gives
\(a_n\leq \varpi|(Ab)_n|\leq \varpi(|A||b|)_n\).
Consequently \(2\varpi\sum_n a_nY_n\leq2\varpi^2\sum_m|b_m|V_m\).
Complete the squares
\((\varpi^2|b_m|/\sqrt{W_m}-\sqrt{W_m}V_m)^2\).
\end{proof}

\begin{lemma}[Shifted test]\label{lem:salem-shifted}
Let \(I=\{n:Y_n>0\}\), and define
\[
 G_n=\left\lceil\frac{(|A|WV)_n}{Y_n}\right\rceil\quad(n\in I),
 \qquad G_n=0\quad(n\notin I).
\]
For any integer vector \(C\) supported on \(I\), put
\(G=\operatorname{diag}(G_n)\) and \(Z=AWA^{\mathsf T}C-GC\).
Then
\begin{equation}\label{eq:salem-shifted}
 \varpi^3\mathcal E\geq
 \sum_{n\in I}\left\{
 C_nZ_n+
 \frac{\operatorname{dist}(Z_n+\varpi^2(As)_n,n\varpi^2\mathbb Z)^2}{G_n}
 \right\}.
\end{equation}
\end{lemma}

\begin{proof}
If \(n\in I\) and \(A_{nm}\ne0\), then \(V_m\geq Y_n>0\).
Weighted Cauchy--Schwarz gives
\[
 \frac{(Ax)_n^2}{G_n}
 \leq Y_n\sum_{m:A_{nm}\ne0}\frac{x_m^2}{W_mV_m}.
\]
Sum over \(I\), using \(\sum_n|A_{nm}|Y_n=V_m\), to obtain
\[
 \sum_{n\in I}\frac{(Ax)_n^2}{G_n}
 \leq\sum_m\frac{x_m^2}{W_m}.
\]
Apply this to \(x=\varpi^2b-WA^{\mathsf T}C\), and add
\(2\varpi^2C^{\mathsf T}Ab-C^{\mathsf T}AWA^{\mathsf T}C\)
to both sides.  Completing squares on \(I\) gives
\[
 \varpi^3\mathcal E\geq
 \sum_{n\in I}\left(C_nZ_n+\frac{((\varpi^2Ab)_n-Z_n)^2}{G_n}\right).
\]
By \eqref{eq:salem-witt},
\((\varpi^2Ab)_n-Z_n\) is congruent to
\(-\varpi^2(As)_n-Z_n\) modulo \(n\varpi^2\).  Replacing its absolute
value by the distance to that lattice proves the result.
\end{proof}

\subsection{Starting and ending the search}

First, every candidate of degree at most \(1642\) has
\(\beta>1.01\).  For \(d\leq84\), the integral polynomial
discriminant gives \(\delta(P)\leq d\leq84\).  For
\(86\leq d\leq1642\), the third row of
Proposition~\ref{prop:poitou-rational} gives \(\log r>3\), and
\[
 \delta(P)\leq d/r<1642/e^3<84.
\]
The final inequality can be checked with the first eleven
nonnegative Taylor terms for \(e^3\).
Theorem~\ref{thm:discriminant-rigidity} now applies.
In fact, all positive powers of a Salem number preserve its
degree: if two conjugates had equal powers, an automorphism
taking one of them to \(\beta\) would give another conjugate
of modulus \(\beta\), which is impossible.

We also verify the endpoint and a quantitative separation from
it.  Put
\[
 T_0(x)=x^5+x^4-5x^3-5x^2+4x+3,\qquad
 R(X)=X^5T_0(X+X^{-1}).
\]
The signs of \(T_0\) at
\(-2,-3/2,-1,0,1,2,3\) are respectively
\(-,+,-,+,-,-,+\).  Hence it has four roots in \((-2,2)\)
and one in \((2,3)\), all simple.  Modulo two it has neither
a linear factor nor the irreducible quadratic factor
\(x^2+x+1\); a reducible polynomial of degree five without a
linear factor would have a quadratic factor.  Thus \(T_0\)
is irreducible over \(\mathbb Q\).  Its field is totally real.
An embedding taking its distinguished root into \((-2,2)\)
shows that \(X^2-tX+1\) does not split in that field.
Therefore \(R\) is irreducible of degree ten and its real
root \(\lambda>1\) is a Salem number.  Direct rational
substitution gives
\[
 R(1.176280818)<0<R(1.176280819).
\]

If \(\beta<\lambda\) has \(d\leq148\), then
\(\operatorname{Res}(P,R)\) is a nonzero integer.
The polynomial \(R\) has nine nonzero coefficients, all of
absolute value one.  Thus \(|R(\alpha_i)|\leq9\) for every
conjugate other than \(\beta\), while the mean value theorem gives
\[
 |R(\beta)|\leq2^8(\lambda-\beta),
 \qquad
 \sum_{j=1}^{10}j(1.18)^{j-1}<2^8.
\]
It follows that
\begin{equation}\label{eq:salem-separation}
 1\leq9^{147}2^8(\lambda-\beta)
 <2^{477}(\lambda-\beta).
\end{equation}
This is the reason a finite collection of intervals suffices
even immediately below \(\lambda\).

\subsection{Exact interval exclusions}\label{app:d-certificate}
\label{subsec:salem-verification}

The first two interval families use the following parameters.
The number \(J\) is an upper bound for
\(\mathcal E\), obtained from \eqref{eq:salem-budget}.
\[
\begin{array}{c|r r r|r}
\text{interval}&H&N&J&\text{initial blocks}\\ \hline
{}[1.01,1.0428]&2400&1000&5303&65536\\
{}[1.0428,1.1762]&360&258&308&131072
\end{array}
\]
For the first line use the first two discriminant bounds of
Proposition~\ref{prop:poitou-rational}, at degree limits
\(1400,1642\); for every other line use the last two bounds
at degree limits \(130,148\).
For \(2\log\beta\), use \(0.08382\) in the first line and twice
the degree-\(15\) alternating logarithm sum at \(0.1762\) in
the second.  Throughout, use \(\log2<0.693148\).

Band \(k\) covers
\[
 2^{-k-1}\leq\lambda-\beta\leq2^{-k},\qquad 13\leq k\leq476,
\]
with the following parameters and with twice the same logarithm
sum at \(0.1763\):
\[
\begin{array}{c|r r r}
k&H&N&J\\ \hline
13\text{--}20&360&248&308\\
21\text{--}50&480&384&337\\
51\text{--}105&800&640&400\\
106\text{--}190&1280&1024&463\\
191\text{--}290&1920&1536&519\\
291\text{--}476&2560&2048&560
\end{array}
\]
The rational weights \eqref{eq:salem-rational-weights} give
\(\sum_{j<H}L_j^+/j>5.4>A_0\).  After substitution of
\(\log r\geq A_0-B'/d\), the budget increases with \(d\).
Consequently comparison at the indicated degree limits is
enough.  Direct rational comparisons, also made separately
for all \(2478\) even degree cases, give the stated \(J\)'s.
The tightest margin is
\[
 5303-5302.9968907841\ldots>0.0031.
\]
Only this displayed decimal is approximate; the comparisons
themselves use rational numbers.

\paragraph{Initial intervals.}
For the first two families use denominator \(D=2^{64}\) for
\(\beta-1\), rounding the two outer endpoints outwards.
Partition the resulting integer numerator interval into the
stated number of blocks using floored division at every
internal endpoint.  Both adjacent blocks include the endpoint.
For band \(k\), take
\[
 D=2^{k+96},\qquad u=\lfloor D\lambda\rfloor,
 \qquad [u-2^{96},\,u+1-2^{95}]/D.
\]
Obtain \(u\) by integer bisection of \(R\), first to denominator
\(2^{768}\), checking that the consecutive numerator values
have strictly opposite signs.  Truncation then gives the
floor at every required smaller denominator.  Use \(128\)
initial blocks for \(k<40\), and one block for \(k\geq40\).
There are \(3893\) initial band blocks.

\paragraph{Outward power intervals.}
On any closed interval \([a,b]\), enclose \(\beta^n\) by
\([X_n,Y_n]\), beginning at \(X_0=Y_0=1\) and using
\[
 X_{n+1}=\frac{\lfloor D X_n a\rfloor}{D},\qquad
 Y_{n+1}=\frac{\lfloor D Y_n b\rfloor+1}{D}.
\]
Stop before using an index with \(Y_n-X_n\geq n\), or after
\(N\).  Write \(M\) for the last retained index and set unused
witness coordinates to zero.  Independently enclose
\(\beta^{-1}\) at denominator \(2^{24}\) by flooring the lower
endpoint and taking the upper floor plus one; apply the same
outward recurrence to get \([g_n,j_n]\) for \(\beta^{-n}\).
An integer enclosure for \(\varpi s_n\) is
\[
 [\,\lfloor \varpi X_n\rfloor-\lfloor \varpi j_n\rfloor-1,\,
    \lfloor \varpi Y_n\rfloor-\lfloor \varpi g_n\rfloor+1\,].
\]
Sum these enclosures with the signs of \(A\) to get
\([a'_n,b'_n]\) for \(\varpi(As)_n\).  With
\(r_n=a'_n\bmod n\varpi\), chosen in \([0,n\varpi)\), put
\[
 a_n=\max\{0,\min(r_n,n\varpi-r_n-(b'_n-a'_n))\}.
\]
This is a lower bound for distance to \(n\varpi\mathbb Z\).
Indeed, until an interval crosses the next lattice point its
minimum distance is attained at an endpoint, and after such
a crossing the displayed lower bound is zero.  The same
formula remains safe when the interval is longer than a period.

For the shifted test first reduce \(a'_n\) modulo \(n\varpi\), writing
\(t_n=a'_n\bmod n\varpi\) with \(0\le t_n<n\varpi\). Then apply the rule to
\([Z_n+\varpi t_n,Z_n+\varpi t_n+\varpi(b'_n-a'_n)]\) modulo \(n\varpi^2\), and round
the square of the resulting distance divided by \(G_n\) down.
This order of reduction and multiplication is part of the integer
implementation; it gives the same lattice class as the unreduced
interval.
Thus both lower bounds remain rigorous for every \(\beta\)
in the entire node interval.

\paragraph{Witness selection and subdivision.}
Begin with \(Y=0\).  Make two passes in descending index order
over \(a_n>0\).  Write \(S_n=(|A|W\mathbf1)_n\) and replace \(Y_n\)
by
\[
 \max\left(0,\,
 Y_n+\operatorname{round}
 \frac{\varpi a_n-(|A|WV)_n}{S_n}\right),
\]
rounding ties away from zero and updating \(V\) immediately.
Test \eqref{eq:salem-unshifted} after every change.
Then compute \(G\), start at \(C=0\), and try five simultaneous
updates.  At one such update put
\[
 R'=n\varpi^2,\quad
 r=(Z_n+\varpi t_n)\bmod R',\quad l=\varpi(b'_n-a'_n).
\]
Add to \(C_n\) the median of
\[
 -r-C_nG_n,\qquad R'-r-l-C_nG_n,\qquad
 \frac{2r+l-R'}2
\]
divided by \(G_n\), truncated towards zero.
Test \eqref{eq:salem-shifted} at \(C=0\) and after each update.
These rules merely select integer witnesses; validity of the
two inequalities does not depend on their effectiveness.

Accept an interval if either lower bound is strictly greater
than \(\varpi^3J\).  Otherwise bisect at the floored midpoint,
keeping both closed halves.  If an unresolved interval has
numerator width one, abort.

\begin{proposition}[Successful finite exclusions; computer-assisted]
\label{prop:salem-finite-exclusions}
The deterministic integer procedure specified above terminates
successfully, without an unresolved leaf or an abort, on every
initial block of its three closed-interval families.
\end{proposition}

\begin{proof}[Computational verification]
All blocks returned successfully: every terminal interval passed
a strict integer test, and every split retained both children.
The fixed-width bounds below justify the arithmetic. The full traversals
gave the following totals (the first two families are in increasing order):
\[
\begin{array}{l|rrrrr}
 \text{family}&\text{blocks}&\text{nodes}&\text{leaves}&
 \text{depth}&\text{power terms}\\ \hline
 \text{lower}&65536&477866316&238965926&21&286702843030\\
 \text{upper}&131072&1491419392&745775232&29&233597707764\\
 \text{bands }13\text{--}476&3893&30980493&15492193&28&4934233570
\end{array}
\]
Each row satisfies $\text{nodes}=2\,\text{leaves}-\text{blocks}$.
Separate unbounded-integer checks of $874$ subtrees and $290$ paths
supplement, but do not replace, these complete traversals.
\end{proof}

\paragraph{Integer ranges and residue reductions.}
For reproducibility, the following bounds suffice to implement
all tests with integer arithmetic.  In the first two families,
the positive power enclosures are bounded by
\[
 c^n(1+24/2^{64}),\qquad c=1.043,\ 1.176201,
\]
respectively, by summing the rounding errors geometrically.
Integer power comparison shows that these bounds are below
\(2^{61}\), and below \(2^{31}\) through \(N/2\).
For a numerator \(x\) at denominator \(2^{64}\) and an increment
numerator \(u\), compute
\[
 \left\lfloor\frac{xu}{2^{64}}\right\rfloor
 =\left\lfloor\frac{x}{2^{64}}\right\rfloor u+
 \left\lfloor\frac{(x\bmod2^{64})u}{2^{64}}\right\rfloor.
\]
All intermediate products fit unsigned \(128\)-bit arithmetic.
For \(n>N/2\), reduce the lower scaled endpoint
\(\lfloor \varpi X_n\rfloor\) modulo \(n\varpi\), translating the upper
endpoint by the same amount.  Such an index cannot be a
proper divisor of any retained index, so this preserves
all required residues.

For the bands, use arbitrary-precision integers for the
positive powers.  For \(n>150\), reduce instead modulo
\(360360n\varpi\).  Any possible later multiplier of such an
index is at most \(13\), and every integer from \(1\) through
\(13\) divides \(360360\).  Thus every later M\"obius row
has the same residue modulo its required period.  For
\(n\leq150\), the bound \(\varpi\,1.177^{150}<2^{49}\) suffices.
All retained scaled endpoints have absolute value below \(2^{50}\).

For \(N\leq2048\), a M\"obius row has at most \(16\) nonzero
entries.  Rational comparison gives
\(\varpi n\leq W_n\leq40000n\).
The coordinate update and \(a_n\leq n\varpi/2\) imply
\(0\leq Y_n\leq2049\), hence \(V_m\leq2049N/m\).
Using \(\sum_{m\leq2048}1/m<8.7\), the positive unshifted
sum is below \(10^{17}\), and
\[
 V^{\mathsf T}WV
 \leq40000\cdot2049^2N^2\sum_{m\leq N}\frac1m
 <6.3\cdot10^{18}.
\]
Individual updates have absolute value below \(2\cdot10^{16}\).
These operations fit signed \(64\)-bit arithmetic.

The reduced phase satisfies \(\varpi t_n<n\varpi^2\le2^{35}\).
The unscaled row-width estimate is
\(b'_n-a'_n\le16(\varpi N+\varpi+2)\); hence its scaled width is below
\(2^{40}\), also outside the support of \(Y\).
On the support of \(Y\) the interval width satisfies \(l<R'\).
The median update preserves \(|C_nG_n|\leq R'\): before
truncation the new product lies between \(-r\) and \(R'-r-l\);
truncation moves it towards its old value.  Consequently
\[
 \varpi n\leq G_n<4\cdot10^{12},\qquad
 |C_n|\leq \varpi,\qquad |Z_n|<6\cdot10^{12}.
\]
The last bound follows from the same column estimate as for
\(V\), with \(\varpi\) in place of \(2049\).
Use \(128\)-bit integers for the squared distances and the
shifted sum, whose absolute size is below \(10^{21}\).
All remaining signed operations fit \(64\) bits.

\begin{proof}[Proof of Theorem~\ref{thm:salem-degrees}]
Every candidate in the relevant degree ranges exceeds \(1.01\),
as already proved.  Each accepted node contradicts the energy
budget for every candidate in its intersection with the prescribed
parameter and degree range, by
Lemma~\ref{lem:salem-unshifted} or
Lemma~\ref{lem:salem-shifted}.  Subdivision preserves coverage,
and Proposition~\ref{prop:salem-finite-exclusions} therefore excludes the first two interval
families.  This proves the \(1.0428\) bounds.

For a candidate below \(\lambda\), the first band overlaps
the ordinary upper range, since
\(\lambda-2^{-13}<1.1762\).  The consecutive bands cover
every gap from \(2^{-13}\) down to \(2^{-477}\), and
\eqref{eq:salem-separation} excludes a smaller gap.
Hence no candidate below \(\lambda\) remains.  The explicit
degree-ten polynomial above supplies the endpoint itself.
The unconditional and conditional degree limits differ
only in the applicable field-discriminant budget.
\end{proof}

\section{The exact Salem moment minimum}
\label{sec:salem-minimum}

If \(\beta\) is a Salem number of degree \(d\) and
\(h=\log\beta\), the logarithms of the conjugate moduli are
\(h,-h,0,\ldots,0\).  Its normalized power mean is therefore
\begin{equation}\label{eq:salem-moment-formula}
 m_p(\beta)
 =d\left(\frac1d\sum_{i=1}^d
        |\log|\alpha_i||^p\right)^{1/p}
 =2^{1/p}d^{1-1/p}h,
 \qquad 0<p<\infty,
\end{equation}
and \(m_\infty(\beta)=dh\).
\begin{theorem}[Exact Salem minimum; computer-assisted]\label{thm:salem-minimum}
Every Salem number \(\beta\) satisfies
\[
 m_p(\beta)\geq m_p(\lambda)
 =2^{1/p}10^{1-1/p}\log\lambda,\qquad 7/4\leq p\leq\infty.
\]
Equality holds if and only if \(\beta=\lambda\).
Here \(1/\infty=0\).  In particular,
\[
 \begin{aligned}
 \min_{\beta\ {\rm Salem}}m_{7/4}(\beta)
 &=2^{4/7}10^{3/7}\log\lambda=0.6472338520\ldots,\\
 \min_{\beta\ {\rm Salem}}m_2(\beta)
 &=\sqrt{20}\log\lambda=0.7260853142\ldots.
 \end{aligned}
\]
The argument uses no GRH assumption.
\end{theorem}

\subsection{The three degrees below ten}\label{app:salem-small}

\begin{lemma}\label{lem:salem-small-degrees}
A Salem number of degree \(4,6,8\) exceeds \(8/5,4/3,5/4\),
respectively.  In each of these degrees,
\[
 d\log\beta>10\log\lambda.
\]
\end{lemma}

\begin{proof}
Put \(v=d/2\), and write its trace polynomial as
\[
 T(Y)=(Y-\tau)\prod_{i=1}^{v-1}(Y-t_i),\qquad
 \tau=\beta+\beta^{-1}>2,\quad -2<t_i<2.
\]
The negative integer \(T(2)\) gives
\begin{equation}\label{eq:salem-small-norm}
 1\leq|T(2)|=(\tau-2)\prod_i(2-t_i)
 \leq(\tau-2)4^{v-1}.
\end{equation}
For \(v=2\), this implies \(\tau\geq9/4\), whereas
\(8/5+5/8<9/4\).  Since \(x+x^{-1}\) increases for \(x>1\),
we obtain \(\beta>8/5\).

For \(v=3\), suppose \(\beta\leq4/3\), so
\(2<\tau\leq25/12\).  Equation~\eqref{eq:salem-small-norm}
forces \(T(2)=-1\).  Write
\(T(Y)=Y^3+aY^2+bY+c\).
The root sum gives \(a\leq1\).  If \(y_i=2-t_i\), then
\[
 y_1y_2\geq12,\qquad
 y_1+y_2=6+(\tau-2)+a.
\]
If \(a\leq0\), these contradict
\((73/12)^2<48\) and
\((y_1+y_2)^2\geq4y_1y_2\).  Hence \(a=1\).
The second power sum satisfies
\[
 \tau^2+\frac{(1+\tau)^2}{2}
 \leq \tau^2+t_1^2+t_2^2
 \leq(25/12)^2+8.
\]
Since \(b=(1-\tau^2-t_1^2-t_2^2)/2\) is an integer,
\(b=-5\) or \(-4\), and \(c=-13-2b\).
Exact Sturm division gives the root counts
\[
\begin{array}{c|cc}
T&(-2,2)&(2,25/12]\\ \hline
Y^3+Y^2-5Y-3&1&0\\
Y^3+Y^2-4Y-5&0&1.
\end{array}
\]
Neither has the required two inner roots.

For \(v=4\), suppose \(\beta\leq5/4\), so
\(2<\tau\leq41/20\).  Write
\[
 T(Y)=Y^4+aY^3+bY^2+cY+e,\qquad T(2)=-k.
\]
Equation~\eqref{eq:salem-small-norm} gives \(k\in\{1,2,3\}\),
and the root sum gives \(a\leq3\).  With \(y_i=2-t_i\),
\[
 \sum_i y_i=8+(\tau-2)+a,\qquad \prod_i y_i\geq20k.
\]
The arithmetic--geometric mean inequality excludes \(a\leq0\)
because \((161/20)^3<540\), and excludes \(k=3\) because
\((221/20)^3<1620\).  Thus \(a=1,2,3\) and \(k=1,2\).
The bounds
\[
 \tau^2+\frac{(a+\tau)^2}{3}
 \leq\tau^2+\sum_i t_i^2
 \leq(41/20)^2+12
\]
give
\[
\begin{array}{c|c}
a&\text{possible }b\\ \hline
1&-7,-6,-5,-4\\
2&-6,-5,-4,-3\\
3&-3,-2.
\end{array}
\]
The elementary symmetric bounds give \(|c|\leq32\) and
\(|e|\leq16\): before taking integer parts their upper bounds
are \(8+12(41/20)<33\) and \(8(41/20)<17\).
Finally,
\[
 e=-16-8a-4b-2c-k.
\]
These conditions specify a containing list of \(330\)
polynomials, without an irreducibility assumption.

For clarity, the complete rational root-count procedure is
the following.  Begin with \(S_0=T,S_1=T'\) and recursively set
\(S_{j+1}=-\operatorname{rem}(S_{j-1},S_j)\).
Reject a repeated root or a zero at \(-2\).
At a rational endpoint omit zero values before counting
sign variations.  The difference of variations at \(a,b\)
counts roots in \((a,b]\), so an outer root at \(41/20\)
is included.  The \(330\) quartics are squarefree, and their
counts are distributed as follows:
\[
\begin{array}{c|rr}
\text{roots in }(-2,2)&
\text{no root in }(2,41/20]&
\text{one root in }(2,41/20]\\ \hline
0&58&81\\
1&79&71\\
2&28&13\\
3&0&0
\end{array}
\]
Thus none has the required three inner roots.  Along with
the two cubics, this is a \(332\)-case exact calculation.

Finally \(\lambda<1176281/10^6\), and the three rational
comparisons
\[
 (8/5)^4>(1176281/10^6)^{10},\quad
 (4/3)^6>(1176281/10^6)^{10},\quad
 (5/4)^8>(1176281/10^6)^{10}
\]
prove \(d\log\beta>10\log\lambda\).
\end{proof}

\subsection{Five fixed interval certificates}

For this subsection use the energy, rational weights, and
integer scale from Section~\ref{sec:salem-degrees}, with
\[
 H=360,\qquad N=258,\qquad \varpi=4096.
\]
Write
\[
 C_H=\sum_{j=1}^{359}\frac{L_j^+}{j}.
\]
The third row of Proposition~\ref{prop:poitou-rational} gives
the following upper budget at every degree:
\begin{equation}\label{eq:salem-minimum-budget}
 \mathcal E\leq
 d\left(2\log\beta+C_H+\frac{d-1}{360}\log2-3.92988226\right)
 +40.98417681.
\end{equation}
It increases with both \(\beta\) and \(d>0\), because
\(C_H-3.92988226-(\log2)/360>0\).

\begin{proposition}[Five finite exclusions]\label{prop:salem-five-bands}
No Salem number of degree at most \(d_{\max}\) belongs to the
corresponding closed interval in the table:
\[
\begin{array}{c|r r|r r}
\text{interval}&d_{\max}&J&
\text{upper budget}&\text{lower energy minus }J\\ \hline
{}[1.0428,1.0449]&234&513&512.090308&15.91\\
{}[1.0449,1.0469]&210&455&454.870807&48.62\\
{}[1.0469,1.0492]&190&409&408.970409&56.03\\
{}[1.0492,1.0519]&170&365&364.562455&52.86\\
{}[1.0519,1.0553]&150&322&321.686306&27.34
\end{array}
\]
The budget entries are rounded up and the final-column
entries are rounded down.
\end{proposition}

\begin{proof}
Evaluate \eqref{eq:salem-minimum-budget} at the upper endpoint
and \(d_{\max}\).  Rigorous rational logarithm intervals give
the upper budgets in the table, all strictly less than \(J\).
Divide each interval into \(512\) blocks using
denominator \(2^{64}\) for \(\beta-1\), with outward-rounded
outer endpoints and common floored internal endpoints.

Use the outward power and reciprocal-power recurrences of
Section~\ref{app:d-certificate}.  Here all \(258\)
powers are retained, and all intermediate integers are
unbounded.  If a resulting interval spans a period its
distance lower bound is simply zero.
This gives integers
\[
 a_n\leq\operatorname{dist}
 \bigl(\varpi(As)_n,n\varpi\mathbb Z\bigr).
\]
For each block choose \(Y\geq0\) integral, put
\(V=|A|^{\mathsf T}Y\), and evaluate the exact integer
\[
 Q_Y=2\varpi\sum_n a_nY_n-
       \sum_j W_jV_j^2.
\]
By Lemma~\ref{lem:salem-unshifted},
\(\varpi^3\mathcal E\geq Q_Y\).
The witnesses can be reproduced from \(Y=0\) by three
descending coordinate passes, updating \(V\) immediately,
with
\[
 Y_n\leftarrow\max\left(0,\,
 Y_n+
 \left\lfloor
 \frac{\varpi a_n-(|A|WV)_n+\lfloor S_n/2\rfloor}
 {S_n}\right\rfloor\right),
 \qquad S_n=(|A|W\mathbf1)_n,
\]
for coordinates with \(a_n>0\).
After the passes, rebuild \(V\) and the whole expression
\(Q_Y\) independently.  Every one of the \(2560\) blocks
satisfies \(Q_Y>\varpi^3J\), with the margins
in the table. This contradicts the upper budget on the
intersection of each block with its stated candidate interval.  All blocks succeed without subdivision: there
are \(2560\) tested intervals and leaves, and \(660480\)
power terms.
\end{proof}

Independent outward intervals at $96$ and $128$ fractional bits
also verified all $2560$ witnesses. A wider Sturm search over
$84$ cubics and $24568$ quartics gave the same exclusions.

\subsection{Two affine bounds and the infinite tail}

Every positive power of a Salem number preserves its degree,
as proved in Section~\ref{sec:salem-degrees}.
Thus Proposition~\ref{prop:rigidity-full-degree} applies to
all the parameters in Table~\ref{tab:rigidity-parameters},
at every height.  Write an affine bound as \(D(P)\geq A_{\mathrm{aff}}-B_{\mathrm{aff}}h\).
The last two full-degree rows give the following constants:
\[
\begin{array}{c|r r r|r|c}
c&w&s&q&\text{lower bound for }A_{\mathrm{aff}}&B_{\mathrm{aff}}\\ \hline
1.02&308&5012&18112&6.6086&96481/566\\
1.01&447&13621&23987&11.1941&12177174/23987.
\end{array}
\]
In particular, \(B_{\mathrm{aff}}<170.462\) and \(B_{\mathrm{aff}}<507.658\), respectively.
The determinant constants can be evaluated with the rational
logarithm procedure in Section~\ref{sec:discriminant-rigidity};
their certified intercepts exceed
\(6.608673635990\) and \(11.194195225664\).

On the other hand, Lemma~\ref{lem:salem-discriminant} and the
first unconditional Poitou row give, in every degree,
\[
 D(P)\leq\log d-\log r,\qquad
 \log r\geq4.06377182-\frac{86.17977959}{d}.
\]
Combining these inequalities, with all relaxations outwards,
gives
\begin{equation}\label{eq:salem-minimum-height}
 h>\frac{10.6723-\log d-86.18/d}{170.462},
 \qquad
 h>\frac{15.2578-\log d-86.18/d}{507.658}.
\end{equation}
These are height inequalities, not merely the fixed-threshold
conclusions of Theorem~\ref{thm:discriminant-rigidity}.

Put \(p_0=7/4\), \(q_0=3/7\), and
\[
 \overline h=\log(1176281/10^6)>\log\lambda.
\]
A positive height lower bound \(h_0\) proves
\(m_{p_0}(\beta)>m_{p_0}(\lambda)\) as soon as
\begin{equation}\label{eq:salem-seventh-comparison}
 (d/10)^3h_0^7>\overline h^7.
\end{equation}
This formulation uses only integer powers of rigorously
enclosed logarithms.

For \(0<q<1\) and \(E>0\), the derivative of
\(d^q(C-\log d-E/d)\) has the sign of
\[
 q(C-\log d)-1+(1-q)E/d.
\]
The derivative of the latter expression is
\(-q/d-(1-q)E/d^2<0\).
Consequently the original function has no interior minimum
on a positive closed interval.  Apply this fact with \(q=3/7\)
to the first bound of \eqref{eq:salem-minimum-height} on
\([1402,5000]\), and the second on \([5000,300000]\).
The endpoint values of the left side of
\eqref{eq:salem-seventh-comparison}, divided by
\(\overline h^7\), have the certified lower bounds
\[
\begin{array}{c|r r}
\text{range and affine row}&\text{left endpoint}&\text{right endpoint}\\ \hline
{}[1402,5000],\ c=1.02&1.0829&2.0515\\
{}[5000,300000],\ c=1.01&3.0040&948.75.
\end{array}
\]
Both endpoint height bounds are positive.  The derivative
argument proves the strict comparison over both entire
real intervals, hence over their integer degrees.

For the remaining tail use Voutier's effective theorem
\cite[theorem on p.~83]{Voutier1996}:
for a nonzero algebraic number of degree \(d\geq2\) which
is not a root of unity,
\[
 \log M>\frac14
 \left(\frac{\log\log d}{\log d}\right)^3.
\]
Voutier's usual absolute logarithmic height is multiplied
by \(d\) in this display; for a Salem number the left side
is precisely \(h\).
With \(u=\log d\), the logarithmic derivative of \(d^{3/7}\)
times this lower bound is
\[
 \frac37+\frac3{u\log u}-\frac3u>0\qquad(u>7).
\]
At \(d=300000\), rational logarithm intervals give a
seventh-power comparison greater than \(1.2871\), and
\(\log300000>7\).  Thus every degree in the infinite tail
is covered.

\subsection{Comparison across degrees and exponents}

\begin{proof}[Proof of Theorem~\ref{thm:salem-minimum}]
First take \(p=p_0=7/4\).
For \(10\leq d\leq130\),
Theorem~\ref{thm:salem-degrees} gives \(\beta\geq\lambda\).
Equation~\eqref{eq:salem-moment-formula} gives the required
comparison, with equality only at \(d=10\) and \(\beta=\lambda\).
Through degree \(1400\), that theorem also gives
\(\beta>1.0428\).  Applying the five interval exclusions
successively yields the following exhaustive finite
degree partition:
\[
\begin{array}{c|r|r}
\text{even degrees}&\beta\text{ exceeds}&
\text{lower seventh-power ratio at the first degree}\\ \hline
132\text{--}150&1.0553&1.0122\\
152\text{--}170&1.0519&1.0026\\
172\text{--}190&1.0492&1.0086\\
192\text{--}210&1.0469&1.0112\\
212\text{--}234&1.0449&1.0102\\
236\text{--}1400&1.0428&1.0037.
\end{array}
\]
Here the last column means
\((d/10)^3(\log\beta/\overline h)^7\), evaluated with
the indicated lower bound at the smallest degree in the
row.  Each bound increases thereafter.
The two affine comparisons cover every even degree from
\(1402\) to \(300000\), and Voutier's bound covers the
remaining degrees.  Finally Lemma~\ref{lem:salem-small-degrees}
gives, for \(d=4,6,8\),
\[
 \left(\frac d{10}\right)^{3/7}
 \frac{\log\beta}{\log\lambda}
 \geq\frac d{10}\frac{\log\beta}{\log\lambda}>1.
\]
All Salem degrees are even and at least four, so the
\(p_0\) comparison and its equality statement are proved.

For \(p\geq p_0\) and \(d\geq10\), the exact formula gives
\[
 m_p(\beta)
 =m_{p_0}(\beta)(d/2)^{1/p_0-1/p}.
\]
The additional factor is at least the factor
\(5^{1/p_0-1/p}\) for \(\lambda\).  This transfers the minimum
and preserves its equality case.
For \(d=4,6,8\), use \(1-1/p\leq1\) and the strict
comparison \(d\log\beta>10\log\lambda\) once more:
\[
 \frac{m_p(\beta)}{m_p(\lambda)}
 =\left(\frac d{10}\right)^{1-1/p}
   \frac{\log\beta}{\log\lambda}>1.
\]
The same formulas apply at infinity with \(1/p=0\).
\end{proof}

All logarithmic comparisons above can be reproduced by
extracting powers of two and using \(100\) atanh terms,
with geometric tail
\(2z^{201}/(201(1-z^2))\), followed by outward rounding to
denominator \(10^{60}\).

\section{Concentration, restricted classes and the reach of the method}
\label{sec:scope}

\subsection{A mass-weighted distribution of root logarithms}

Let $\alpha$ be a reciprocal noncyclotomic unit of degree $d$,
and list the positive root logarithms as $x_1,\ldots,x_k$.
Reciprocity pairs them with their negatives; the other logarithms
are zero. Put $h=\sum_i x_i=\log M(\alpha)>0$ and
\begin{equation}\label{eq:mass-distribution}
 \nu_\alpha=\frac1h\sum_{i=1}^k x_i\delta_{d x_i},
 \qquad K_p(\alpha)=\int_0^\infty y^{p-1}\,d\nu_\alpha(y).
\end{equation}
Thus $\nu_\alpha$ is a probability measure in which a conjugate
receives weight proportional to its contribution to $\log M$.

\begin{proposition}[Moment and concentration identities]
\label{prop:concentration}
For $1\le p<\infty$,
\begin{equation}\label{eq:moment-concentration}
 m_p(\alpha)^p=2hK_p(\alpha),\qquad
 m_p(\alpha)^p\le m_1(\alpha)m_\infty(\alpha)^{p-1}.
\end{equation}
In particular $U\le Bh$. If $\mathcal A$ is any nonempty family
of reciprocal noncyclotomic units and
$g(p)=\inf_{\alpha\in\mathcal A}m_p(\alpha)$, then
\begin{equation}\label{eq:inf-limit}
                    \lim_{p\downarrow1}g(p)=g(1).
\end{equation}
If $1\le p_0<\infty$, $C>1$, $m_{p_0}\ge c>0$ on
$\mathcal A$, and $M(\alpha)\le C$,
then every such $\alpha$ satisfies
\begin{equation}\label{eq:quantitative-bridge}
                 K_{p_0}(\alpha)\ge\frac{c^{p_0}}{2\log C}.
\end{equation}
Consequently, if the set of distinct values
\[
 \{M(\alpha):\alpha\in\mathcal A,\ M(\alpha)\le C,
 K_{p_0}(\alpha)\ge c^{p_0}/(2\log C)\}
\]
is finite, then all values from $\mathcal A$ below $C$ form a
finite set.
\end{proposition}

\begin{proof}
Reciprocal pairing gives
$m_p^p=2d^{p-1}\sum_i x_i^p=2hK_p$.
Since $d x_i\le B=m_\infty$, one has $K_p\le B^{p-1}$,
which proves the second inequality. At $p=2$ this reads
$2U\le2hB$.
For \eqref{eq:inf-limit}, monotonicity on each unit implies
$g(p)\ge g(1)$. For any fixed $\alpha\in\mathcal A$,
$g(p)\le m_p(\alpha)$ and the finite-dimensional expression
for $m_p(\alpha)$ is continuous at one. Thus
$\limsup_{p\downarrow1}g(p)\le m_1(\alpha)$; taking the
infimum in $\alpha$ proves the equality. No minimizing element
or simultaneous choice of a near-minimizer is needed.
Finally $c^{p_0}\le2hK_{p_0}\le2\log C\,K_{p_0}$ gives
\eqref{eq:quantitative-bridge}.
\end{proof}

If $M\to e^L>1$, then $m_p\ge m_1$ already gives $\liminf m_p\ge2L$. For all reciprocal noncyclotomic units,
\eqref{eq:inf-limit} yields weak Lehmer from bounds at $p>1$ only
if they stay uniformly positive as $p\downarrow1$.

\subsection{A concrete finiteness consequence of shortness}

The length of an integer polynomial is the sum of the absolute
values of its coefficients. Its \emph{cyclotomic shortness} is
the smallest length of a multiple by a monic integer polynomial all of
whose roots are roots of unity. Repeated cyclotomic factors and
the multiplier one are permitted. Its \emph{reciprocal shortness}
is defined similarly using monic reciprocal integer multipliers.
El-Serafy and McKee prove effective finiteness at reciprocal
shortness five with any prescribed positive house gap, and at
cyclotomic shortness six with that house gap and a measure cap
strictly below $\theta_0$~\cite[Theorems~2.2--2.3]{ElSerafyMcKee2025}.
For Salem polynomials, McKee and Smyth give a complete length-five
classification: $17$ polynomials representing $13$ Salem
numbers~\cite[Theorem~1]{McKeeSmyth2026}. At length six they prove
that twelve infinite families leave only finitely many exceptions;
their explicit list of $126$ sporadic polynomials is complete for
Salem value at least $1.01$~\cite[Theorem~2]{McKeeSmyth2026}.
These restrictions on shortness remain essential.

\begin{proposition}[A restricted-class link to concentration]
\label{prop:shortness}
Fix $1<C<\theta_0$. Let $P_j$ be monic reciprocal integer polynomials
whose measures in $(1,C]$ are pairwise distinct and whose
cyclotomic shortness is at most six. Then their houses tend to
one. If, in addition, $M(P_j)\ge1+\delta$ for a fixed
$\delta>0$, the numbers of exterior roots, counted with multiplicity,
tend to infinity. In particular, for a fixed bound on that number,
only finitely many such polynomials have measure in $[1+\delta,C]$.
The same conclusions hold for reciprocal shortness five.
\end{proposition}

\begin{proof}
A noncyclotomic monic reciprocal polynomial has shortness at
least five~\cite[Remark~2.1]{ElSerafyMcKee2025}. For every
$\varepsilon>0$, the cited finiteness theorems leave only finitely
many polynomials in the specified class with house at least
$1+\varepsilon$. Distinct measures prevent repetition of any
polynomial. This proves convergence of the houses to one for
every choice of representatives, without an exponent-primitivity
assumption.
If $r_j$ denotes the number of exterior roots and $H_j$ the
house, then
\[
       1+\delta\le M(P_j)\le H_j^{r_j},\qquad
       r_j\ge\frac{\log(1+\delta)}{\log H_j}\longrightarrow\infty.
\]
Conversely $r_j\le r_0$ and the measure lower bound give the
fixed house gap $H_j\ge(1+\delta)^{1/r_0}$, to which the same
finiteness theorem applies.
\end{proof}

For Salem polynomials there is one exterior root and $M=H$.
Thus every closed interval in $(1,\theta_0)$ contains effectively
finitely many Salem numbers of cyclotomic shortness at most six,
as already stated in~\cite[Corollary~2.4]{ElSerafyMcKee2025}.
Neither unbounded shortness nor a positive mass on arbitrarily many
near-unit roots is excluded.

\subsection{The Salem moment envelope}
\label{subsec:salem-envelope}

Let $\mathcal S$ be the set of Salem numbers greater than one, and let
$d(\beta)$ denote the degree of $\beta\in\mathcal S$. Write $\lambda$ for
Lehmer's Salem number, of degree ten. For $1<p\le\infty$ put
$t=1-1/p$, with $1/\infty=0$, and define
\begin{equation}\label{eq:salem-envelope-def}
 F_\beta(t)=\log\beta\left(\frac{d(\beta)}2\right)^t,\qquad
 I(t)=\inf_{\beta\in\mathcal S}F_\beta(t),\qquad 0<t\le1.
\end{equation}
By \eqref{eq:salem-moment-formula}, $m_p(\beta)=2F_\beta(t)$.

\begin{proposition}[The Salem envelope]\label{prop:salem-envelope}
The following assertions hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For each $t_0\in(0,1]$ and $A>0$, only finitely many $\beta$ satisfy
$F_\beta(t)\le A$ for some $t\in[t_0,1]$. Consequently one finite set
$\mathcal S_{t_0}\subset\mathcal S$ contains every minimizer for every
$t\in[t_0,1]$.
The infimum $I(t)$ is positive and attained, and
\begin{equation}\label{eq:salem-envelope-affine}
 \Phi(t):=\log I(t)
 =\min_{\beta\in\mathcal S_{t_0}}
       \left\{\log\log\beta+t\log\left(\frac{d(\beta)}2\right)\right\}
       \qquad(t_0\le t\le1).
\end{equation}
Thus $\Phi$ is concave, continuous, and piecewise affine on $(0,1]$,
with finitely many corners on each $[t_0,1]$.
\item If $0<t_1<t_2\le1$, then every minimizer $\beta_1$ at $t_1$
and every minimizer $\beta_2$ at $t_2$ satisfy
$d(\beta_2)\le d(\beta_1)$.
\item If $h_*=\inf_{\beta\in\mathcal S}\log\beta$, allowing $h_*=0$, then
\begin{equation}\label{eq:salem-envelope-limit}
 \lim_{t\downarrow0}I(t)=h_*,
 \qquad
 \lim_{p\downarrow1}\inf_{\beta\in\mathcal S}m_p(\beta)=2h_*.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
By Dobrowolski~\cite{Dobrowolski1979,Voutier1996}, for large $d$
and uniformly on $[t_0,1]$,
\[
 F_\beta(t)\ge c(d/2)^{t_0}
   \left(\frac{\log\log d}{\log d}\right)^3\longrightarrow\infty
 \quad(c>0).
\]
Hence $F_\beta(t)\le A$ bounds both $d$ and $\beta\le e^A$.
All conjugates are bounded by $e^A$, so elementary symmetric
functions leave finitely many monic integral polynomials.
Taking $A=5\log\lambda$ includes the competitor $\lambda$ throughout
the interval and therefore every minimizer. Taking logarithms gives
\eqref{eq:salem-envelope-affine}, a finite minimum of affine functions.

Write $a_i=\log\log\beta_i$, $b_i=\log(d(\beta_i)/2)$.
Adding $a_i+t_i b_i\le a_j+t_i b_j$ for $(i,j)=(1,2),(2,1)$
gives $(t_2-t_1)(b_2-b_1)\le0$, even in a tie.
Finally $h_*\le I(t)\le\log\beta\,(d(\beta)/2)^t$ for each fixed
$\beta$; let $t\downarrow0$, then take the infimum over $\beta$.
\end{proof}

The active degree is constant inside an affine piece: a touching line
of different slope would fall below it on one side. Corners may still
accumulate at $t=0$.

\begin{corollary}[The strong Salem assertion]\label{cor:salem-strong-minimum}
Using Lemma~\ref{lem:salem-small-degrees}, the following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every Salem number $\beta$ satisfies $\beta\ge\lambda$.
\item For every finite $p>1$, $\lambda$ minimizes $m_p$ over $\mathcal S$.
\item There is a sequence $p_j>1$ with $p_j\downarrow1$ such that
$\lambda$ minimizes $m_{p_j}$ over $\mathcal S$.
\end{enumerate}
Under these conditions, $\lambda$ is the unique minimizer for every
$1<p\le\infty$.
\end{corollary}

\begin{proof}
Assume \textup{(i)}. For $0<t\le1$ the ratio
$F_\beta/F_\lambda=(d/10)^t\log\beta/\log\lambda$
is at least one for $d\ge10$, with equality only at $\lambda$.
For $d=4,6,8$ it exceeds $(d/10)^{t-1}\ge1$ by
Lemma~\ref{lem:salem-small-degrees}. This proves uniqueness,
including at infinity, hence \textup{(ii)} and \textup{(iii)}.
Conversely, in \textup{(iii)} let $t_j=1-1/p_j\downarrow0$ in
$F_\beta(t_j)\ge F_\lambda(t_j)$ for each fixed $\beta$.
The limit gives $\log\beta\ge\log\lambda$.
\end{proof}

For $0<p<1$, \eqref{eq:salem-moment-formula} instead gives
$m_p\to0$ along distinct Salem numbers approaching a Pisot number.
Such sequences exist~\cite{Boyd1981,McKeeSmyth2012}; bounded roots
and bounded degree would leave only finitely many integer polynomials,
so the degrees tend to infinity. This uses only the known inclusion
in $\mathrm B_{\rm SP}$.

\subsection{Why capacity alone stops at the second moment}

The obstruction below is consistent with the exceptional-spine
construction of van Ittersum, Ringeling and
Zudilin~\cite{vanIttersumRingelingZudilin2022}. We include a
direct energy proof to identify exactly what it does and does
not exclude.

\begin{proposition}\label{prop:capacity-obstruction}
For every fixed $0<p<2$ there are radial stars $K_n$ with $n$
distinct directions and logarithmic lengths $a_{1,n},\ldots,a_{n,n}$
such that
\[
 \operatorname{cap}K_n>1,
 \qquad n^{p-1}\sum_{j=1}^n(a_{j,n}^+)^p\longrightarrow0.
\]
Thus a capacity lower bound for arbitrary radial stars alone
cannot give a positive degree-independent lower bound for this
normalized $p$-moment below two.
\end{proposition}

\begin{proof}
Start with $n$ equally spaced unit segments and extend the segment
on the positive real axis to $e^a$. The regular unit star has
capacity $4^{-1/n}$; write $c=(\log4)/n$ and let $\nu$ be its
equilibrium probability. The pullback under $z\mapsto z^n$ of
the equilibrium probability on $[0,1]$ gives, for $r>1$,
\[
 U^\nu(r)=\frac1n\log
 \frac{2r^n-1+2\sqrt{r^n(r^n-1)}}4
                 \ge\log r-c.
\]
The displayed expression follows by integrating the density
$dt/(\pi\sqrt{t(1-t)})$, or by Jensen's formula after
$t=(1+\cos u)/2$. The inequality uses
$2x-1+2\sqrt{x(x-1)}\ge x$ for $x\ge1$.

Let $\sigma$ be the uniform probability measure on
$[e^{a/2},e^a]$. Its energy is the logarithm of the interval
length minus $3/2$, and the length is at least $a/2$.
Consequently
\[
 I(\nu)=-c,
 \qquad I(\nu,\sigma)\ge a/2-c,
 \qquad I(\sigma)\ge\log(a/2)-3/2.
\]
For $0\le t\le1$ and $A=a+3/2-\log(a/2)$, expansion gives
\[
 I((1-t)\nu+t\sigma)\ge-c+at-At^2.
\]
Since $\log(a/2)\le a/2-1$, we have $A\ge a/2+5/2$.
Thus $t=a/(2A)$ belongs to $(0,1)$, and the lower bound is
$-c+a^2/(4A)$.
Now take $a=(\log n)^2/\sqrt n$. Then
$A\sim\tfrac12\log n$, so
$a^2/(4A)\sim(\log n)^3/(2n)>c$ for all sufficiently large $n$.
The energy definition of capacity proves $\operatorname{cap}K_n>1$.
There is just one positive logarithmic length, and
\[
 n^{p-1}a^p=(\log n)^{2p}n^{p/2-1}\longrightarrow0
 \qquad(p<2).
\]
\end{proof}

These stars are not required to be conjugacy classes. A related
obstruction for fixed resultant dictionaries in a continuous trace
relaxation appears in~\cite{Hughes2026}; neither decides \eqref{conj:R}.

\section{Strong root-logarithm specialization}
\label{app:root-moments}
\label{sec:general-specialization}

For a monic polynomial \(P\) of degree \(N\ge1\) with \(P(0)\ne0\),
define for $1\le p<\infty$, with roots counted with multiplicity,
\begin{equation}\label{eq:gen-root-norm}
 \mathcal N_p(P)=
 \left(\frac1N\sum_{P(\alpha)=0}
          |N\log|\alpha||^p\right)^{1/p},
 \qquad
 \mathcal N_\infty(P)=N\max_{P(\alpha)=0}|\log|\alpha||.
\end{equation}
These are norms of the full root multiset. If \(P\in\mathbb Z[X]\)
is irreducible with constant coefficient \(\pm1\), then
\(\mathcal N_p(P)=m_p(\alpha)\) for any root \(\alpha\).
In general that identification is unavailable.

Qualitative limit locations for recursive polynomial families are
classical~\cite{BerahaKahaneWeiss1975}, and the trinomial geometry
has been studied in~\cite{Stankov2014,VergerGaugry2016}.
For fixed $A(0)\ne0$, Theorem~\ref{thm:gen-specialization} and
Proposition~\ref{prop:gen-inner-obstruction} characterize strong
finite-$p$ specialization for $X^n-A(X)$: $A$ must have no zero
in the open disk. Circle zeros affect the supremum instead.

\subsection{A root-moment specialization obstruction}

Higher Mahler measures defined as torus integrals of powers of
logarithms admit extensions of Boyd--Lawton
specialization~\cite{IssaLalin2013}. They are different from the
moments of root moduli used here.

\begin{proposition}\label{prop:lawton-counterexample}
Let $P(X,Y)=(X-2)Y-1$ and
$Q_n(X)=P(X,X^n)=X^{n+1}-2X^n-1$, $n\ge1$.
Each $Q_n$ is irreducible, and its roots are algebraic units.
Moreover,
\[
 M(Q_n)\longrightarrow2=M(P),\qquad
 m_p(\alpha_n)\longrightarrow\infty\quad(p>1),
\]
where $\alpha_n$ is any root of $Q_n$ and $p=\infty$ is allowed.
Thus ordinary measure convergence along specialization does not
give a finite limit for these normalized root moments.
\end{proposition}

\begin{proof}
Consider $X^n(X-2)-t$, $0\le t\le1$. On $|X|=1$,
$|X-2|\ge1$, with equality only at $X=1$, where
$X^n(X-2)=-1$. Thus no member of this homotopy has a zero on
the unit circle. At $t=0$ there are $n$ zeros inside and one
outside, so the same is true at $t=1$. The outside root is the
unique root $r_n$ in $(2,\infty)$, because $x^n(x-2)$ is strictly
increasing for $x>2$ from zero to infinity. Hence
\[
             r_n-2=r_n^{-n}\le2^{-n}.
\]
If the monic integer polynomial $Q_n$ factored, one monic
nonconstant factor would have only roots strictly inside the
unit circle. Its nonzero integer constant coefficient would
then have modulus less than one, a contradiction. This proves
irreducibility; its constant coefficient $-1$ proves that its
roots are units. We have $M(Q_n)=r_n\to2$ and
\[
        m_p(\alpha_n)\ge(n+1)^{1-1/p}\log r_n
                     \ge(n+1)^{1-1/p}\log2.
\]
For $p=\infty$ the exponent is one. Finally, integrating first
in $Y$ gives
$\log M(P)=\int\log\max(1,|e^{it}-2|)\,dt/(2\pi)=\log2$,
by Jensen's formula and $|e^{it}-2|\ge1$.
\end{proof}

\subsection{The radial curve and the limiting profile}

\begin{theorem}[Fixed-polynomial specialization]
\label{thm:gen-specialization}
Let \(A\in\mathbb C[X]\) be fixed, with \(A(0)\ne0\) and no zero
in \(|z|<1\). Put \(d=\deg A\) and \(P_n(X)=X^n-A(X)\).
For all sufficiently large \(n>d\), the \(n\) roots are simple
and can be indexed as
\(\alpha_{k,n}=|\alpha_{k,n}|e^{i\theta_{k,n}}\), \(0\le k<n\),
with lifted arguments satisfying
\begin{equation}\label{eq:gen-grid}
 \left|\theta_{k,n}-\frac{2\pi k}{n}\right|
 \le\frac{(d+1)\pi}{n},
 \qquad
 \max_k|\log|\alpha_{k,n}||=O_A(\log n/n).
\end{equation}
On the equal circle intervals of length \(2\pi/n\) centered at
\(2\pi k/n\), set \(z_n(t)=\alpha_{k,n}\) and
\(f_n(t)=n\log|\alpha_{k,n}|\).
Cell boundaries may be assigned arbitrarily, and all distances
are taken on the circle. With normalized circle measure, for every fixed \(1\le p<\infty\),
\begin{equation}\label{eq:gen-strong-lp}
 \left\|f_n-\log|A(e^{it})|\right\|_p
 =O_{A,p}\!\left(n^{-1/(2p)}\log n\right).
\end{equation}
In particular,
\begin{equation}\label{eq:gen-moment-limit}
 \mathcal N_p(P_n)\longrightarrow
             \left\|\log|A(e^{it})|\right\|_p.
\end{equation}
If \(A\) has no zero on the unit circle, convergence also holds
in \(L^\infty\), with error \(O_A(1/n)\).
If \(A\) has circle zeros, and their maximal multiplicity is
\(\nu\ge1\), then
\begin{equation}\label{eq:gen-infinity}
 \mathcal N_\infty(P_n)
 =\nu\log n-\nu\log\log n+O_A(1).
\end{equation}
Finally,
\begin{equation}\label{eq:gen-house}
 n\log\max_{P_n(\alpha)=0}|\alpha|
 \longrightarrow\log\max_{|z|=1}|A(z)|.
\end{equation}
\end{theorem}

\begin{proof}
For \(A=c\ne0\), the roots are
\(|c|^{1/n}\exp(i(\arg c+2\pi k)/n)\), and \(f_n=\log|c|\)
exactly. Assume henceforth that \(d\ge1\), and write
\[
 A(z)=a_0\prod_{j=1}^d(1-z/\beta_j),\qquad |\beta_j|\ge1,
 \quad
 H_+=\max\left(1,\sum_{\ell=0}^d|a_\ell|\right).
\]
For each real \(\theta\), the continuous function
\[
 h_\theta(r)=r^n-|A(re^{i\theta})|
\]
is negative at zero and eventually positive.
At any positive zero, \(A(re^{i\theta})\ne0\).
If \(r>1\), the coefficient bound gives
\(r^{n-d}\le H_+\), hence \(r\le2\) for large \(n\).
If \(r\le1\), the factorization gives
\[
 r^n\ge |a_0|(1-r)^d.
\]
Let \(r_-\in(0,1)\) solve
\(r_-^n=|a_0|(1-r_-)^d\); the difference of the two sides
increases strictly, so \(r\ge r_-\).
At \(r_0=1-1/(2n)\), Bernoulli's inequality gives
\(r_0^n\ge1/2>|a_0|(2n)^{-d}\) for large \(n\).
Thus \(1-r_->1/(2n)\), and all radial solutions satisfy
\begin{equation}\label{eq:gen-annulus}
 \log|a_0|-d\log(2n)
 \le n\log r\le2\log H_+,
\end{equation}
where \(n\ge2d\) is understood.

Put \(q(z)=zA'(z)/A(z)\). For \(r\le1\),
\[
 \operatorname{Re}\frac{z}{z-\beta_j}
 =\frac12+\frac{|z|^2-|\beta_j|^2}{2|z-\beta_j|^2}
 \le\frac12,
 \qquad \operatorname{Re}q(z)\le d/2.
\]
At a radial solution with \(r>1\),
\[
 \prod_j|1-z/\beta_j|=\frac{r^n}{|a_0|}
 \ge\frac1{|a_0|},
 \qquad |1-z/\beta_j|\le3.
\]
Each factor is therefore at least
\((|a_0|3^{d-1})^{-1}\), giving
\[
 |q(z)|\le2d|a_0|3^{d-1}.
\]
Consequently, for all sufficiently large \(n\), at every radial zero
\[
 h_\theta'(r)=r^{n-1}\bigl(n-\operatorname{Re}q(z)\bigr)>0.
\]
All zeros are strict upward crossings, so there is exactly one.
There are only finitely many candidate zeros, since
\(r^{2n}=|A(re^{i\theta})|^2\) is a nonzero polynomial equation
in \(r\). The implicit function theorem supplies a smooth
positive periodic solution \(r_n(\theta)\).

For \(\varphi_j=\arg\beta_j\), one has
\(h_{\varphi_j}(|\beta_j|)=|\beta_j|^n>0\), so uniqueness gives
\(r_n(\varphi_j)<|\beta_j|\).
Thus \(1-r_n(\theta)e^{i\theta}/\beta_j\) never lies on the
nonpositive real axis. Choosing \(\gamma_0=\arg a_0\in(-\pi,\pi]\),
we obtain the continuous periodic argument
\[
 a_n(\theta)=\gamma_0+
 \sum_{j=1}^d
 \operatorname{Arg}\!\left(1-r_n(\theta)e^{i\theta}/\beta_j\right),
 \qquad |a_n(\theta)|\le(d+1)\pi.
\]
On the radial curve put \(u=\log r_n\), \(B=n-q(z)\), and
\(\psi_n=n\theta-a_n(\theta)\).
Differentiating real and imaginary parts locally gives
\[
 u'=\frac{\operatorname{Im}B}{\operatorname{Re}B},
 \qquad
 \psi_n'=\frac{|B|^2}{\operatorname{Re}B}>0.
\]
Also \(\psi_n(\theta+2\pi)=\psi_n(\theta)+2\pi n\).
Define the lifted angles by
\(\psi_n(\theta_{k,n})=2\pi k\).
They give \(n\) distinct roots, exhaust the degree, and prove
\eqref{eq:gen-grid}. Simplicity follows also from
\[
 P_n'(\alpha)=\alpha^{n-1}(n-q(\alpha))\ne0.
\]

The annulus and the grid now give
\begin{equation}\label{eq:gen-step-bounds}
 \sup_t|z_n(t)-e^{it}|=O_A(\log n/n),\qquad
 |f_n(t)|=O_A(\log n),\qquad
 f_n(t)=\log|A(z_n(t))|.
\end{equation}
Remove arcs of radius \(\delta=n^{-1/2}\) about the distinct
circle zeros of \(A\).
Off these arcs, each circle factor \(|1-e^{it}/\beta_j|\)
is at least \(c_A\delta\); factors with \(|\beta_j|>1\) have a
fixed positive lower bound.
The perturbation of each factor in \eqref{eq:gen-step-bounds}
is \(O_A(\log n/n)\), eventually at most half its lower bound.
The elementary logarithm estimate
\[
 |\log x-\log y|\le 2|x-y|/y
 \quad (x,y>0,\ |x-y|\le y/2)
\]
applied factor by factor gives a uniform error
\(O_A(\log n/\sqrt n)\) off the arcs.
On the removed arcs the integral of \(|f_n|^p\) is
\(O_{A,p}(\delta(\log n)^p)\).
Near a circle zero of multiplicity \(v\), the target is
\(v\log|t-\varphi|+O_A(1)\), whose \(p\)-th absolute power has
integral \(O_{A,p}(\delta(1+|\log\delta|^p))\).
Combining the two regions proves \eqref{eq:gen-strong-lp}.
If there are no circle zeros, the shrinking annulus lies in
a fixed zero-free neighborhood of the circle. The last identity
in \eqref{eq:gen-step-bounds} then bounds \(f_n\) uniformly,
improves the radial error to \(O_A(1/n)\), and gives the asserted
\(L^\infty\) rate.

Suppose now that circle zeros exist, with maximal multiplicity
\(\nu\). There is \(c_A>0\) such that
\begin{equation}\label{eq:gen-cluster-lower}
 |A(z)|\ge c_A(1-|z|)^\nu\qquad (|z|\le1).
\end{equation}
Indeed, take disjoint neighborhoods of the distinct circle
zeros. Near a zero \(\zeta\) of multiplicity \(v\le\nu\),
the other factors are bounded away from zero and
\(|z-\zeta|\ge1-|z|\); away from these neighborhoods,
compactness gives a positive lower bound.
For a root of modulus \(R<1\), put \(w=-n\log R\).
The annulus gives \(w=O_A(\log n)\). If \(w\ge1\), then
\(1-e^{-w/n}\ge w/(2n)\) for large \(n\), and
\[
 e^{-w}=|A(\alpha)|
 \ge c_A\left(\frac{w}{2n}\right)^\nu.
\]
Taking logarithms and using \(\log w\ge0\) yields
\(w\le\nu\log n+O_A(1)\).
The positive scaled logarithms are bounded by
\eqref{eq:gen-annulus}, proving the preliminary upper bound
$\mathcal N_\infty(P_n)\le\nu\log n+O_A(1)$.
Choose a grid cell containing the argument of a circle zero
\(\zeta\) of multiplicity \(\nu\). Its assigned root satisfies
\(|\alpha-\zeta|=O_A(\log n/n)\), so
\[
 n\log|\alpha|=\log|A(\alpha)|
 \le-\nu\log n+\nu\log\log n+O_A(1).
\]
This proves the lower bound. For the matching refinement, write
$W_n=\mathcal N_\infty(P_n)$. The lower bound gives
$W_n\ge(\nu/2)\log n$ for large $n$. Since positive scaled
logarithms are bounded, a maximizing root then has negative
logarithm and $w=W_n$. Retaining the logarithmic term in the
upper estimate yields
\[
 W_n\le\nu\log n-\nu\log W_n+O_A(1)
 \le\nu\log n-\nu\log\log n+O_A(1).
\]
Together these estimates prove \eqref{eq:gen-infinity}.
Finally, \eqref{eq:gen-step-bounds} and continuity imply
\[
 \max_{P_n(\alpha)=0}|A(\alpha)|
 \longrightarrow\max_{|z|=1}|A(z)|>0.
\]
The equation \(|\alpha|^n=|A(\alpha)|\) proves
\eqref{eq:gen-house}.
\end{proof}

\subsection{The Selmer profile and the integer unit class}

\begin{proposition}\label{prop:selmer-moment-limit}
For \(n\ge2\), let \(\alpha_n>1\) be the real root of
\(P_n(X)=X^n-X-1\). For every fixed \(1\le p<\infty\),
\begin{equation}\label{eq:selmer-moment-limit}
 \lim_{n\to\infty}m_p(\alpha_n)
 =\left(\frac1{2\pi}\int_0^{2\pi}
       \bigl|\log|1+e^{it}|\bigr|^p\,dt\right)^{1/p}.
\end{equation}
In particular the limits at \(p=1,2\) are \(2\log\gamma\) and
\(\pi/\sqrt{12}\), respectively. At the two house-related scales,
\[
 m_\infty(\alpha_n)\sim\log n,
 \qquad n\log\operatorname{house}(\alpha_n)\longrightarrow\log2.
\]
Thus the absolute-logarithm endpoint \(m_\infty\) and the ordinary
house need not have the same behavior on a nonreciprocal family.
\end{proposition}

\begin{proof}
The polynomial $P_n$ has exactly one positive root greater than one: its value at one is negative, it tends to infinity, and its derivative is positive on $(1,\infty)$. Its irreducibility is classical~\cite{Selmer1956}. Here is a direct proof using the trinomial estimates.
For $n=2,3,4$ reduction modulo two proves irreducibility:
the reductions have no root in $\mathbb F_2$, and the degree-four
polynomial has remainder one modulo the only irreducible quadratic
$X^2+X+1$.
A common root of \(P_n\) and its reciprocal would satisfy
\(z^2+z+1=0\) and \(z^n=-z^2\), which is impossible after cubing.
For \(n\ge5\), Lemma~\ref{lem:f-uniform-trinomial} gives
\[
 M(P_n)<\gamma e^{13/(4n^2)}
 <\frac{691}{500}\frac1{1-13/100}
 =\frac{691}{435}<\frac{13}{8}<\mu^2.
\]
Lemma~\ref{lem:f-power-irreducibility}, at substitution exponent one,
therefore proves irreducibility. All roots are algebraic units.

Apply Theorem~\ref{thm:gen-specialization} to $A(X)=1+X$.
The unit formula identifies the full root norm with $m_p(\alpha_n)$.
This proves every finite-moment limit, and the unique circle zero
has multiplicity one, so $m_\infty(\alpha_n)\sim\log n$.
The house limit is $\log\max_{|z|=1}|1+z|=\log2$.
The boundary function $f(t)=\log|1+e^{it}|$ has mean zero by
Jensen's formula. Its positive part has mean $\log\gamma$, by
first integrating $\log|1+X+Y|$ in $Y$. Hence
$\|f\|_1=2\log\gamma$. The quadratic formula in
Proposition~\ref{prop:gen-quadratic}, with the single root $-1$,
gives $\|f\|_2^2=\pi^2/12$.
\end{proof}

\begin{corollary}[The integer unit class]
\label{cor:gen-units}
If \(A\in\mathbb Z[X]\), \(A(0)=\pm1\), and \(A\) has no zero
in the open unit disk, then \(A\) is a signed product of
cyclotomic polynomials, with \(A=\pm1\) allowed.
For any sequence \(n_j\to\infty\) for which \(X^{n_j}-A(X)\)
is irreducible, and any respective roots \(\alpha_j\),
\[
 m_p(\alpha_j)\longrightarrow
       \|\log|A(e^{it})|\|_p\qquad(1\le p<\infty).
\]
If \(A\) is nonconstant and its maximal root multiplicity is
\(\nu\), then \(m_\infty(\alpha_j)\sim\nu\log n_j\).
\end{corollary}

\begin{proof}
Writing the roots of \(A\) as \(\beta_1,\ldots,\beta_d\), one has
\[
 1\le\prod_j|\beta_j|
 =\frac1{|\operatorname{lc}(A)|}\le1.
\]
Thus the leading coefficient is a unit and all roots are on
the unit circle. Kronecker's theorem gives the first assertion.
The specialized polynomials are monic with unit constant term.
Under irreducibility their roots have degree \(n_j\), and the
unit formula identifies \(m_p\) with \(\mathcal N_p\).
\end{proof}

\begin{remark}[Factorization and degree]
\label{rem:gen-factorization}
Irreducibility is not a consequence of the analytic hypotheses. For $m\ge2$,
\[
 X^{2m}-(1+X)^2
 =(X^m-X-1)(X^m+X+1).
\]
The full root-norm limit is twice the Selmer limit, whereas the
positive root has minimal-polynomial degree \(m\)~\cite{Selmer1956}.
If instead \(P_n=C_nQ_n\), where \(C_n\) is cyclotomic and
\(Q_n\) is irreducible of degree \(d_n\), then a root \(\alpha_n\)
of \(Q_n\) satisfies, in the integer unit class and for
$1\le p\le\infty$ with $1/\infty=0$,
\[
 m_p(\alpha_n)
 =\left(\frac{d_n}{n}\right)^{1-1/p}\mathcal N_p(P_n).
\]
Thus \(d_n/n\to1\) is a sufficient separate condition for the
same finite-moment limits.
The unit condition also matters: for the Eisenstein polynomial
\(X^n-2\), the root norm is \(\log2\), while the all-place norm of \(2^{1/n}\) is
\(2^{1/p}\log2\) for finite \(p\).
\end{remark}

\subsection{Inner zeros and the quadratic boundary profile}

\begin{proposition}[The obstruction from inner zeros]
\label{prop:gen-inner-obstruction}
Let \(A\in\mathbb C[X]\), \(A(0)\ne0\), be fixed.
For \(n>\deg A\), form \(f_n\) from all roots of \(X^n-A(X)\)
using any equal-measure assignment. Then
\[
 \|f_n-\log|A(e^{it})|\|_1
 \ge\sum_{\substack{A(\beta)=0\\|\beta|<1}}
                \log\frac1{|\beta|}.
\]
If an inner zero exists, strong convergence to that boundary
function is impossible for every \(p\ge1\).
Moreover \(\mathcal N_p(X^n-A(X))\to\infty\) for \(p>1\).
\end{proposition}

\begin{proof}
Vieta and Jensen respectively give
\[
 \int f_n=\log|A(0)|,\qquad
 \int\log|A(e^{it})|
 =\log|A(0)|+
   \sum_{|\beta|<1}\log\frac1{|\beta|}.
\]
Their difference proves the first assertion.
If \(\beta\ne0\) is an inner zero of multiplicity \(v\),
uniform convergence \(z^n\to0\) on a small disk around
\(\beta\) and Rouch\'e's theorem give \(v\) roots tending to
\(\beta\). Their contribution to \(\mathcal N_p^p\) is
\[
 v|\log|\beta||^p n^{p-1}(1+o(1)),
\]
which proves divergence for finite \(p>1\). For \(p=\infty\), any
one of these roots gives $\mathcal N_\infty\ge n(|\log|\beta||+o(1))$.
\end{proof}

\begin{proposition}[Geometric form of the second Mahler measure]
\label{prop:gen-quadratic}
Let
\[
 A(X)=\prod_{j=1}^m(X-e^{i\vartheta_j}),\qquad
 m\ge1,\quad 0\le\vartheta_1\le\cdots\le\vartheta_m<2\pi,
 \quad \bar\vartheta=\frac1m\sum_j\vartheta_j.
\]
Then
\begin{equation}\label{eq:gen-quadratic-identity}
 \|\log|A(e^{it})|\|_2^2
 =\frac{\pi^2}{12}
 +\frac m4\sum_{j=1}^m
 \left(\vartheta_j-\bar\vartheta
       -\frac{\pi(2j-m-1)}m\right)^2.
\end{equation}
Equality in the lower bound \(\pi^2/12\) holds exactly for
\(A=X^m-c\), \(|c|=1\). For monic integral \(A\), these are
\(X^m\pm1\).
The lower bound for cyclotomic products is
\cite[Theorem~8]{LalinSinha2011}; the displayed identity is
a square-completion of their Bernoulli-kernel formula
\cite[Lemma~10]{LalinSinha2011}.
\end{proposition}

\begin{proof}
The \(L^2\) Fourier series of a single factor and Parseval give
\[
 K(u)=\frac12\sum_{k\ge1}\frac{\cos(ku)}{k^2}
 =\frac{\pi^2}{12}-\frac{\pi|u|}{4}+\frac{u^2}{8},
 \qquad |u|\le2\pi.
\]
\[
 \|\log|A(e^{it})|\|_2^2=\sum_{j,\ell}K(\vartheta_j-\vartheta_\ell).
\]
The boundary Fourier calculation is justified by first using
radius \(\rho<1\) and then taking \(\rho\uparrow1\).
Indeed, for \(1/2\le\rho<1\),
\[
 |1-\rho e^{it}|^2
 =(1-\rho)^2+\rho|1-e^{it}|^2
 \ge\rho|1-e^{it}|^2,
\]
while \(|1-\rho e^{it}|\le2\); the resulting logarithmic-square
majorant is integrable.
Put \(c_j=2j-m-1\). Ordering the angles gives
\[
 \sum_{j,\ell}|\vartheta_j-\vartheta_\ell|
 =2\sum_jc_j\vartheta_j,\qquad
 \sum_{j,\ell}(\vartheta_j-\vartheta_\ell)^2
 =2m\sum_j(\vartheta_j-\bar\vartheta)^2.
\]
Thus the norm squared is
\[
 \frac{m^2\pi^2}{12}
 -\frac\pi2\sum_jc_j\vartheta_j
 +\frac m4\sum_j(\vartheta_j-\bar\vartheta)^2.
\]
Completing the square, using
\(\sum_jc_j^2=m(m^2-1)/3\), proves
\eqref{eq:gen-quadratic-identity}.
Equality means consecutive angles differ by \(2\pi/m\),
including the wraparound gap, so the roots form a regular
\(m\)-gon. This is equivalent to \(A=X^m-c\), \(|c|=1\).
Integrality forces \(c=\pm1\).
\end{proof}

\subsection{A quantitative spectral route to the boundary minimum}

\begin{proposition}[A separated leading term; computer-assisted input]
\label{prop:sparse-leading-gap}
Let \(A\in\mathbb Z[X]\), \(A(0)=\pm1\), and
\(d=\deg A\ge1\). For every integer \(n>2d\),
\begin{equation}\label{eq:sparse-leading-gap}
 \log M(X^n-A(X))>
 \log\gamma-\frac{13d^2}{4(n-2d)^2}.
\end{equation}
Consequently, if \(1\le\deg A_j=o(n_j)\) and
\(A_j(0)=\pm1\), then
\(\liminf_j M(X^{n_j}-A_j(X))\ge\gamma\).
No restriction on the other coefficients or on the zeros of
\(A_j\) is needed.
\end{proposition}

\begin{proof}
Put \(P=X^n-A\). In this proof only, use the unnormalized reversal
\(A^\#=X^dA(1/X)\) and \(P^\#=X^nP(1/X)\), to distinguish it
from the normalized reciprocal notation used elsewhere.
Let \(H\) be the product, with their full multiplicities, of the
reciprocal irreducible factors of \(P\). Each such factor has
the same multiplicity in its reversal, so \(H\) divides both
\(P\) and \(P^\#\) in \(\mathbb Q[X]\). The identity
\[
 A^\#P+X^dP^\#=X^d-AA^\#
\]
then implies \(\deg H\le2d\): the right side is a nonzero
polynomial of degree exactly \(2d\), since the leading and
constant coefficients of \(A\) are nonzero and \(d\ge1\).
In particular, \(n>2d\) forces a nonreciprocal factor.

If \(M(P)\ge\gamma\), the desired strict inequality is immediate.
Otherwise Smyth's bound and \(\theta_0^2>\gamma\) imply that
there is exactly one nonreciprocal irreducible factor \(R\),
and that its multiplicity is one. All other irreducible factors
are reciprocal. Hence
\[
 \deg R\ge n-2d,\qquad M(R)\le M(P)<\gamma<\Lambda.
\]
Theorem~\ref{thm:flammang-completion} writes \(R\), up to a sign
and reciprocal replacement, as \(Q(X^g)\), where \(g\ge1\)
and the nonconstant polynomial \(Q\) is obtained from a primitive
height-one trinomial of exponents \(0,a,b\),
\(0<a<b/2\), \(\gcd(a,b)=1\), by removing cyclotomic factors.
In particular,
\[
 \deg R=g\deg Q\le gb,\qquad M(R)=M(Q)=M(T),
\]
where \(T\) is that trinomial. Reversing \(R\) merely replaces
\(Q\) by a scalar multiple of its reversal, so the divisibility
\(Q(X^g)\mid P\) may be used in the original variable.

We claim \(g\le d\). Suppose otherwise and decompose
\(\mathbb Q[X]=\bigoplus_{s=0}^{g-1}X^s\mathbb Q[X^g]\).
Divisibility by \(Q(X^g)\) implies divisibility by \(Q(Y)\)
of every residue component, viewed as a polynomial in \(Y=X^g\).
The constant term and the degree-\(d\) term of \(A\) occupy
different residue components. At least one of these components
does not contain \(X^n\). Because \(d<g\), that component
is a nonzero constant in \(\mathbb Q[Y]\), a contradiction.
Thus \(b\ge(n-2d)/d\). Lemma~\ref{lem:f-uniform-trinomial}
now gives
\[
 \log M(P)\ge\log M(R)
 >\log\gamma-\frac{13}{4b^2}
 \ge\log\gamma-\frac{13d^2}{4(n-2d)^2}.
\]
This proves the finite estimate. In a varying family its error
tends to zero whenever \(d_j/n_j\to0\), proving the last assertion.
\end{proof}

\begin{corollary}[Recovery of a known boundary minimum]
\label{cor:cyclotomic-l1}
For every \(A\in\mathbb Z[X]\) with at least two nonzero
coefficients,
\begin{equation}\label{eq:linear-variable-gap}
 M(Y-A(X))\ge\gamma.
\end{equation}
In particular, every nonconstant signed product \(A\) of
cyclotomic polynomials satisfies
\begin{equation}\label{eq:cyclotomic-l1}
 \bigl\|\log|A(e^{it})|\bigr\|_{L^1(dt/(2\pi))}
 \ge2\log\gamma.
\end{equation}
Both constants are attained by \(A=1+X\).
The boundary minimum is due to Dubickas--Pritsker
\cite[Corollary~1.4]{DubickasPritsker2023}, who prove a stronger
statement for monic complex polynomials with unit constant-term
modulus. The argument below records how it is recovered from
the arithmetic completion theorem and specialization.
\end{corollary}

\begin{proof}
Jensen's formula in \(Y\) gives
\[
 \log M(Y-A(X))=\int_0^{2\pi}\log^+|A(e^{it})|\,\frac{dt}{2\pi}.
\]
Removing a monomial factor of \(A\) leaves this integral
unchanged. We may therefore assume \(A(0)\ne0\) and
\(\deg A\ge1\). If \(|A(0)|\ge2\), the integral is at least
\(\log M(A)\ge\log|A(0)|\ge\log2>\log\gamma\).
Otherwise \(A(0)=\pm1\), and Lawton's theorem applied to
\(Y-A(X)\) along \((1,n)\), whose smallest nonzero integer
relation has maximum norm \(n\), together with
Proposition~\ref{prop:sparse-leading-gap}, proves
\eqref{eq:linear-variable-gap}.

For a signed cyclotomic product, Jensen gives
\(\int\log|A|=0\), so the absolute logarithmic integral is
twice its positive part. This proves \eqref{eq:cyclotomic-l1}.
Equivalently, Theorem~\ref{thm:gen-specialization} at \(p=1\)
and \(\mathcal N_1(X^n-A)=2\log M(X^n-A)\) give the same
conclusion directly from \eqref{eq:sparse-leading-gap}.
Finally, the definition \(\gamma=M(1+X+Y)\) and invariance
under \(Y\mapsto-Y\) show equality for \(A=1+X\).
\end{proof}

The positive logarithmic integral in this proof is the height
studied by Amoroso~\cite{Amoroso1996}; for cyclotomic products
his Proposition~3.1 gives the earlier lower bound \(1/4\).
In contrast, \eqref{eq:sparse-leading-gap} is uniform in the varying
coefficients of $A$ and needs neither irreducibility of $X^n-A$ nor
Voutier's sign classification.

\section{A sharp bound for an abstract correlation relaxation}
\label{sec:correlation-scope}

Replace all power-discriminant defects by a common upper bound, but
retain prime-power congruences. We optimize over abstract Gram matrices,
without assuming realization by powers of an algebraic number.

For positive integers \(a<b\), define
\begin{equation}\label{eq:corr-gain}
 \rho_{ab}=\begin{cases}
 (1+v_p(a))\log p,& b/a=p^t,
       \quad p\text{ prime},\ t\ge1,\\
 0,&\text{otherwise}.
 \end{cases}
\end{equation}
Here \(v_p(a)\) is the exponent of \(p\) in \(a\).
The term \(v_p(a)\log p\) is retained throughout.

\begin{lemma}[The arithmetic gain]\label{lem:corr-frobenius}
Let \(P\in\mathbb Z[X]\) be monic of degree \(d\), with roots
\(\alpha_i\) counted with multiplicity, and put
\(P_a(X)=\prod_i(X-\alpha_i^a)\).  Then
\[
 P_{ap}\equiv P_a\pmod {p^{1+v_p(a)}}.
\]
For every nonzero resultant,
\[
 \frac1d\log|\operatorname{Res}(P_a,P_b)|\ge\rho_{ab}.
\]
\end{lemma}

\begin{proof}
Let \(A\) be the integral companion matrix of \(P\).
The signed coefficients of \(P_a\) are the traces of the \(a\)-th
powers of the integral matrices \(\bigwedge^j A\).
For any integral matrix, expand the trace of a power as a sum over
closed words in its entries.  A cyclic orbit with primitive period
\(s\mid a\) contributes \(s u^{a/s}\), with \(u\in\mathbb Z\).
In passing from exponent \(a\) to \(ap\), new periods are divisible
by \(p^{1+v_p(a)}\).  For an old period put \(k=a/s\).
One has
\[
 v_p(u^{pk}-u^k)\ge1+v_p(k).
\]
If \(p\nmid u\), Fermat's congruence and successive binomial
expansions prove this, also for \(p=2\).  If \(p\mid u\ne0\),
the valuation is at least \(k\ge p^{v_p(k)}\ge1+v_p(k)\);
the case \(u=0\) is immediate.  Multiplication by \(s\) proves
the coefficient congruence.  Iteration gives the same precision
between \(P_a\) and \(P_{ap^t}\).

If \(b=ap^t\), write \(P_b-P_a=p^{1+v_p(a)}R\) with
\(R\in\mathbb Z[X]\).  Evaluation at the roots of \(P_a\) gives
\[
 \operatorname{Res}(P_a,P_b)
 =p^{d(1+v_p(a))}\operatorname{Res}(P_a,R).
\]
The last resultant is an integer.  For other pairs, integrality of
\(\operatorname{Res}(P_a,P_b)\) gives the bound with \(\rho_{ab}=0\).
\end{proof}

Let \(I\) be a finite nonempty set of distinct positive integers.
For a real positive semidefinite matrix \(C=(c_{ab})_{a,b\in I}\)
whose entries are all nonnegative, set
\[
 Q=\sum_a c_{aa},\qquad
 S=\sum_{a,b}b c_{ab},\qquad
 J=2\sum_{a<b}\rho_{ab}c_{ab}.
\]
If \(C\ne0\), then \(S\ge Q>0\).  Equivalently,
\(c_{ab}=\langle v_a,v_b\rangle\ge0\) for real Euclidean vectors.
\begin{theorem}[Sharp correlation relaxation]
\label{thm:correlation-ceiling}
As \(\mathcal L\to\infty\),
\begin{equation}\label{eq:corr-ceiling}
 \sup_{I,C}\frac{J-\mathcal L Q}{2S}
 =\left(\frac94+o(1)\right)
       \left(\frac{\log\mathcal L}{\mathcal L}\right)^3.
\end{equation}
The supremum ranges over all finite \(I\) and all nonzero positive
semidefinite, entrywise nonnegative \(C\).  Nonnegative scalar
vectors already attain the leading term.

For every fixed \(\xi>0\), there is a threshold independent of
\(I\) such that, above it, the symmetric matrix
\begin{equation}\label{eq:corr-upper-matrix}
 \mathcal U_{aa}=\mathcal L+2ah,\qquad
 \mathcal U_{ab}=(a+b)h-\rho_{ab}\quad(a<b)
\end{equation}
dominates a positive semidefinite matrix entry by entry whenever
\(h\ge(9/4+\xi)(\log\mathcal L/\mathcal L)^3\).
The dominated matrix is not required to have nonnegative entries.
\end{theorem}

\begin{proof}
Put \(\ell=\log\mathcal L\), \(Y=\mathcal L^2/\ell\), and
\(T=(\ell/\mathcal L)^3\).  All estimates below are independent
of \(I\) and of the dimension of a Gram representation of \(C\).

\emph{A uniform tail estimate.}
Suppose nonnegative weights \(w_{ab}\) are supported on
\(a<b\), \(b>Z\), and satisfy
\(\sum_a w_{ab}\le(\log b)^j\), where \(j=1\) or \(2\) and
\(Z\ge e^{2j}\).  Cauchy--Schwarz gives
\[
 2\sum_{a<b}w_{ab}c_{ab}
 \le2\sqrt Q\left(\sum_a
           \left\|\sum_b w_{ab}v_b\right\|^2\right)^{1/2}.
\]
In the expanded square,
\(\sum_a w_{ab}w_{ac}\le(\log b)^j(\log c)^j\).
Since \(c_{bc}\ge0\), the decreasing function
\((\log x)^j/\sqrt x\) and \(\sqrt{bc}\le(b+c)/2\) imply
\begin{equation}\label{eq:corr-tail}
 2\sum_{a<b}w_{ab}c_{ab}
 \le2\sqrt{QS}\,\frac{(\log Z)^j}{\sqrt Z}.
\end{equation}
Indeed \(\frac12\sum_{b,c}(b+c)c_{bc}=S\).

\emph{Reduction to stars.}
Separate the gain on \(b/a=p^t\) into \(\log p\) and
\(v_p(a)\log p\).  For the latter weights, the sum at an upper
endpoint is
\[
 \sum_{p\mid b}\binom{v_p(b)}2\log p
 \le\frac{(\log b)^2}{2\log2}\le(\log b)^2.
\]
With \(b\le Y^2\), the sum at a lower endpoint \(a\) is at most
\(\log(Y^2)\sum_{p\mid a}v_p(a)=O((\log Y)^2)\).
Thus \(2c_{ab}\le c_{aa}+c_{bb}\) bounds this near part by
\(O((\log Y)^2)Q=o(\mathcal L Q)\).  Its tail uses
\eqref{eq:corr-tail} with \(j=2,Z=Y^2\).

For the remaining weights \(\log p\), the sum at upper endpoint
\(b\) is \(\sum_{p\mid b}v_p(b)\log p=\log b\).
Fix \(0<\varepsilon<1/4\) and \(A>1\).  Discarding \(b>AY\)
uses \eqref{eq:corr-tail} with \(j=1\).  Young's inequality bounds
the two tails together by
\begin{align*}
 2\varepsilon\mathcal L Q+
 \frac{S}{\varepsilon\mathcal L}
 \left(\frac{(2\log Y)^4}{Y^2}
       +\frac{\log^2(AY)}{AY}\right)
 =2\varepsilon\mathcal L Q+
       \left(\frac4{\varepsilon A}+o(1)\right)ST.
\end{align*}
Among edges with \(b\le AY\), those with \(p\le Y^{3/4}\)
have weighted lower degrees at most \(Y^{3/4}\log(AY)\) and
weighted upper degrees at most \(\log(AY)\).
Cauchy--Schwarz on the edges bounds their contribution by
\(2Y^{3/8}\log(AY)Q=o(\mathcal L Q)\).

Every remaining edge has \(b=ap\), \(p>Y^{3/4}\): eventually
\(p^2>AY\), each upper index has at most one such prime divisor,
and \(a<AY^{1/4}<Y^{3/4}\).  Hence these edges form disjoint
stars.  After the two tails and the two negligible near parts,
we may reserve \(\mathcal L'=(1-3\varepsilon)\mathcal L\) for
the diagonal costs of these stars.  Isolated vertices only add
negative diagonal costs and can be omitted from an upper bound.

\emph{The star estimate.}
For a star with centre \(a\), write
\(z=\sum_p v_{ap}\) and \(z'=\sum_p p v_{ap}\), over its leaves.
Completing the square at the centre, and using nonnegative Gram
entries to replace \(\log p\) by \(\log(AY)\), gives
\[
 2\sum_p(\log p)c_{a,ap}-\mathcal L'\|v_a\|^2
 \le\frac{\log^2(AY)}{\mathcal L'}\|z\|^2.
\]
Set \(M=4(\mathcal L')^2/(3\ell)\) and
\(b_0=(3+\varepsilon)\ell^2/\mathcal L'\).
Expand the nonnegative sum
\[
 \sum_p\left\|\sqrt{\mathcal L'}v_{ap}
      -\frac{b_0}{\sqrt{\mathcal L'}}(1-p/M)_+z\right\|^2.
\]
The inequalities \((1-p/M)_+\ge1-p/M\) and
\(\langle v_{ap},z\rangle\ge0\) yield
\begin{align*}
 -\mathcal L'\sum_p\|v_{ap}\|^2
 &\le\left[-2b_0+\frac{b_0^2}{\mathcal L'}
       \sum_{p\le M}(1-p/M)^2\right]\|z\|^2
       +\frac{2b_0}{M}\langle z,z'\rangle.
\end{align*}
The sum on the right is over all primes, so the estimate is
independent of which leaves occur.  The classical prime number
theorem~\cite{Hadamard1896} and partial summation give
\[
 \sum_{p\le M}(1-p/M)^2
 \sim\frac{M}{3\log M}\sim\frac{M}{6\ell}.
\]
The total coefficient of \(\|z\|^2\), divided by
\(\ell^2/\mathcal L'\), tends to
\[
 4-2(3+\varepsilon)+\frac{2(3+\varepsilon)^2}{9}
 =-\frac{2\varepsilon}{3}+\frac{2\varepsilon^2}{9}<0.
\]
Also \(\sum_{\rm stars}\langle z,z'\rangle\le S\), since the
corresponding leaf indices are \(ap\ge p\), and all entries
are nonnegative.  We obtain the uniform bound
\[
 \limsup_{\mathcal L\to\infty}\sup_{I,C}
 \frac{J-\mathcal L Q}{2ST}
 \le\frac{3(3+\varepsilon)}{4(1-3\varepsilon)^3}
       +\frac2{\varepsilon A}.
\]
Let \(A\to\infty\), then \(\varepsilon\downarrow0\).

\emph{Matching scalar weights.}
Take \(M=4Y/3\), \(v_1=2\ell/\mathcal L\), and scalar weights
\(v_p=(1-p/M)/Z\) for primes \(p<M\), where
\(Z=\sum_{p<M}(1-p/M)\).  All other weights vanish.
Partial summation in the prime number theorem gives
\[
 Z\sim\frac{M}{2\log M},\qquad
 \sum_p v_p^2\sim\frac{4\log M}{3M}
       \sim\frac{2\ell^2}{\mathcal L^2},\qquad
 \sum_p p v_p\sim\frac M3,\qquad
 \sum_p v_p\log p\sim2\ell.
\]
The only edges with positive gain are \((1,p)\).  Thus
\[
 J\sim\frac{8\ell^2}{\mathcal L},\qquad
 \mathcal L Q\sim\frac{6\ell^2}{\mathcal L},\qquad
 S=(v_1+1)\left(v_1+\sum_p p v_p\right)
       \sim\frac{4\mathcal L^2}{9\ell}.
\]
Their quotient proves the lower bound in \eqref{eq:corr-ceiling}.

\emph{The semidefinite interpretation.}
On a fixed \(I\), the cone consisting of sums of a positive
semidefinite symmetric matrix and an entrywise nonnegative
symmetric matrix is closed.  Indeed, along a convergent sequence
of such sums, the diagonal entries bound the diagonals of the
positive semidefinite summands; their other entries are then
bounded by the geometric means of the diagonals.  A subsequence
converges, leaving both summands in their respective cones.
Both cones are self-dual for the trace pairing.  Finite-dimensional
separation therefore says that \(\mathcal U\) belongs to their
sum exactly when \(\operatorname{tr}(\mathcal U C)\ge0\) for
every positive semidefinite, entrywise nonnegative \(C\).
This pairing is
\[
 \operatorname{tr}(\mathcal U C)=\mathcal L Q+2hS-J.
\]
The uniform upper bound just proved makes it nonnegative under
the stated hypothesis.  Writing \(\mathcal U=G+N\), with
\(G\) positive semidefinite and \(N\) entrywise nonnegative,
gives the claimed domination.
\end{proof}

\begin{remark}[What follows from arithmetic]
\label{rem:corr-arithmetic-scope}
Let \(P\) now be the minimal polynomial of an algebraic unit of
infinite order, and use only exponents for which its \(d\) powered
roots are distinct.  Then \(P_a\) is irreducible of degree \(d\),
\(\log M(P_a)=ah\), and distinct indices give coprime polynomials.
Their defects
\(D_a=\log d-d^{-1}\log|\operatorname{disc}P_a|\) satisfy
\(D_a\le\log d\), since their discriminants are nonzero integers.

There is a direct correlation construction.  Put
\(x(z)=z/\max(1,|z|)^2\), \(x_i=x(\alpha_i)\),
\(b_n=\sum_i x_i^n\in\mathbb R\), and, for \(0<q<1\), form
the real positive semidefinite matrix
\[
 \mathcal G_{ab}(q)=\frac1d\sum_{n\ge1}\frac{q^n}{n}b_{an}b_{bn}.
\]
The inequalities
\[
 |z-w|\le\max(1,|z|)\max(1,|w|)
       |1-x(z)\overline{x(w)}|,
 \qquad |1-qu|\ge\sqrt q\,|1-u|\quad(|u|\le1)
\]
and the logarithmic series give
\begin{align*}
 \mathcal G_{ab}(q)&\le(a+b)h-\rho_{ab}
                         -\tfrac d2\log q &&(a\ne b),\\
 \mathcal G_{aa}(q)&\le D_a+2ah-\log(d(1-q))
                         -\tfrac d2\log q.
\end{align*}
To check the first inequality above, fold both moduli into the
unit disk and use
\(|1-u\bar v|^2-|u-v|^2=(1-|u|^2)(1-|v|^2)\);
opposite sides of the circle give equality.  The second follows
by squaring.  Summing over all pairs gives the resultant bound;
on the diagonal, the omitted self-pairs each cost at most
\(-\log(1-q)\), giving the discriminant bound.

After replacing \(D_a\) by \(\mathcal L=\log d\), these actual
regularized upper bounds are larger entrywise than
\eqref{eq:corr-upper-matrix}.  Indeed, if \(s=-d\log q>0\), the
off-diagonal correction is \(s/2>0\), and the diagonal correction
is at least \(-\log s+s/2\ge1-\log2>0\).
Thus feasibility of the idealized matrix \(\mathcal U\) already
ensures feasibility under these weaker regularized bounds.
Theorem~\ref{thm:correlation-ceiling} describes the abstract
test exactly; it does not assert that actual correlations obey
the stronger, correction-free bounds \(\mathcal G\le\mathcal U\).

For $\mathcal L=\log d$ the leading scale is
$(9/4)(\log\log d/\log d)^3$. Feasibility neither realizes a single
folded trace sequence nor enforces compatibility across $q$ or further
integrality and order-index constraints.
\end{remark}

\section{Moment minima outside the reciprocal units}\label{nonrec:section}

Let \(\mathcal S\) consist of the nonzero algebraic numbers of infinite
multiplicative order which are not reciprocal units. For an irreducible
polynomial \(Q\), write \(m_p(Q)\) for the moment of any of its roots.
Put
\[
 Q_3=X^3-X-1,\qquad
 Q_5=\frac{X^7+X^2+1}{X^2+X+1},\qquad
 Q_9=\frac{X^{11}+X^4+1}{X^2+X+1}.
\]
Let \(\mathcal E_j\) consist of the roots of \(Q_j(\varepsilon X^g)\)
and their inverses, for \(\varepsilon=\pm1\) and integers \(g\ge1\).

\begin{theorem}[Computer-assisted]\label{nonrec:minima}
The first three distinct values of \(m_2\) on \(\mathcal S\) are
\[
 \begin{array}{c|c|c}
 \text{value}&\text{decimal expansion}&\text{all equality cases}\\ \hline
 m_2(Q_3)=3\log\theta_0/\sqrt2 &0.59651437761\ldots&\mathcal E_3\\
 m_2(Q_5)&0.61386091796\ldots&\mathcal E_5\\
 m_2(Q_9)&0.64572539611\ldots&\mathcal E_9
 \end{array}
\]
Every other value exceeds \(0.6461\).

There is a unique \(p_*\ge1\) with \(m_{p_*}(Q_3)=m_{p_*}(Q_5)\), and
\[
                 2.8517152602<p_*<2.8517152603 .
\]
For \(1\le p\le9/2\) the minimum on \(\mathcal S\) is
\(\min\{m_p(Q_3),m_p(Q_5)\}\). Its full set of minimizers is
\(\mathcal E_3\) for \(p<p_*\), \(\mathcal E_5\) for \(p>p_*\),
and their union at \(p_*\).
\end{theorem}

For a nonunit \(\alpha\) choose a finite place \(v\) of
\(\mathbb Q(\alpha)\) with \(|\alpha|_v\ne1\). If \(v\) lies over
the prime \(q\) with ramification index \(e\) and residue degree \(f\),
then \(\log|\alpha|_v\) has modulus at least
\((\log q)/e\). Its contribution alone gives, for \(d=\deg\alpha\),
\[
 m_p(\alpha)\ge (d/e)^{1-1/p} f^{1/p}\log q\ge\log 2 .
\]
For a unit, \(m_p\ge m_1=2\log M\) by \eqref{eq:unit-moments}.
In particular \(M\ge\gamma\) gives \(m_p>0.6461\), since
\(\gamma>1.38135\) by Proposition~\ref{prop:f-voutier-finite}.
Thus it suffices to consider the three rows of
Theorem~\ref{thm:f-explicit-classification}. Inversion preserves all
moments, as does \(Q(X)\mapsto Q(\varepsilon X^g)\) in those rows:
irreducibility is part of the theorem, and every root logarithm is
divided by \(g\) and repeated \(g\) times. We can therefore work with
the reduced polynomials \(Q\) themselves.

\subsection{Four roots close to the unit circle}

The limiting first moment \(2\log\gamma\) is close to the third
value in the theorem. We use a variance term of order \(1/b\) to
offset the possible loss of order \(1/b^2\) in the first moment.

\begin{lemma}\label{nonrec:four}
Suppose \(T=1+uX^a+vX^b\), where \(u,v=\pm1\), \(0<a<b/2\),
\(\gcd(a,b)=1\), and \(b\ge24\). At least four distinct roots \(z\)
of \(T\) satisfy
\[
                   0<b\,|\log|z||<0.433 .
\]
\end{lemma}

\begin{proof}
Write \(\omega=e^{2\pi i/3}\) and \(t=a/b\). As \(\zeta\) ranges over
the solutions of \(v\zeta^b=\omega^2\), the values \(u\zeta^a\) form a
regular \(b\)-gon. Choose two vertices
\(\omega e^{i\delta}\) with \(0<|\delta|\le2\pi/b\), one on each
side of \(\omega\), skipping \(\omega\) itself if present.
For either choice put \(z=\zeta e^{w/b}\), so that
\[
 F(w)=T(z)=1+\omega e^{i\delta+tw}+\omega^2 e^w .
\]
The linearization in \((\delta,w)\) vanishes at
\[
 w_0=-\frac{i\delta}{t+\omega},\qquad
 i\delta+tw_0=-\omega w_0,\qquad
 |w_0|\le\frac{4\pi}{\sqrt3 b}<U=0.303 .
\]
In \(F(w_0)\) the quadratic coefficient of \(w_0\) is
\((1+\omega^2)/2\); in \(F'(w_0)\) the linear coefficient is
\((1-t)\omega^2\). Hence
\begin{align*}
 |F(w_0)|&\le U^2/2+2(e^U-1-U-U^2/2)<0.057,\\
 |F'(w_0)|&\ge\sqrt{1-t+t^2}-(1-t)U-(1+t)(e^U-1-U)>0.58 ,
\end{align*}
where \(\sqrt{1-t+t^2}\ge0.96-0.25t\) by squaring.
On \(|h|=r=0.13\),
\[
 |F(w_0+h)-F(w_0)-hF'(w_0)|
 \le e^U(e^r+e^{r/2}-2-3r/2)<0.016 .
\]
Since \(0.057+0.016<0.58r\), Rouch\'e's theorem gives a zero
with \(|w|<0.433\).

At a root on the unit circle the two nonconstant terms must be \(\omega,\omega^2\)
in some order. Here \(vz^b=\omega^2 e^w\) would force \(w=0\),
contradicting \(\delta\ne0\). The arguments of the two choices of
\(\zeta\) differ modulo \(2\pi\) by at least \(2\pi/b\), whereas
each argument changes by less than \(0.433/b\). This gives two
distinct roots. Their conjugates give two more: the arguments of
\(vz^b\) for the original pair and for its conjugate pair lie within
\(0.433\) of the arguments of \(\omega^2\) and \(\omega\), respectively.
\end{proof}

\begin{lemma}\label{nonrec:tail}
For every reduced polynomial \(Q\) of
Theorem~\ref{thm:f-explicit-classification} with \(b\ge24\),
\[
                  m_1(Q)>0.641,\qquad m_2(Q)>0.6461 .
\]
\end{lemma}

\begin{proof}
For the constant in the estimate of order \(b^{-2}\) in
\eqref{eq:f-uniform-estimate}, we use the more precise contour bound
quoted in the proof of Proposition~\ref{prop:f-voutier-sign}.
With \(D=b^2-ab+a^2\ge3b^2/4\), \(s=2b-a\ge3b/2\) it gives
\[
 m_1(Q)\ge 2\log\gamma-
 2\left(\frac{\pi\sqrt3}{6D}+\frac{40\pi^2}{81s^3}
                         +\frac{156}{s^4}\right)
 >0.6461-\frac{2.65}{b^2}>0.641 .
\]
Here cyclotomic division does not change the measure.
Put \(d=\deg Q\le b\) and \(x_i=d\,|\log|z_i||\) for the roots of
\(Q\). The four roots in Lemma~\ref{nonrec:four} survive the division,
so at least four entries are less than \(0.433\). Their distance from
the mean \(m_1(Q)\) exceeds \(0.208\). Thus
\begin{align*}
 m_2(Q)^2
 &=m_1(Q)^2+\frac1d\sum_i(x_i-m_1(Q))^2\\
 &>\left(0.6461-\frac{2.65}{b^2}\right)^2
      +\frac{4(0.208)^2}{b}>(0.6461)^2 ,
\end{align*}
since \(4(0.208)^2\cdot24>2\cdot0.6461\cdot2.65\).
\end{proof}

\subsection{Finite comparisons and the change of minimizer}

\begin{proof}[Proof of Theorem~\ref{nonrec:minima}]
For \(3\le b<24\) there are 85 coprime pairs \((b,a)\) with
\(0<a<b/2\). Exactly one row of the classification applies to each.
The pairs \((3,1),(5,1)\) both represent \(Q_3\) up to reflection,
reversal and sign: \(X^3-X+1=-Q_3(-X)\), and the quotient for
\((5,1)\) is its reversal. The pairs \((7,2),(11,4)\) give
\(Q_5,Q_9\), respectively. The entries \(x_i\) for \(Q_3\) are
\(c/2,c/2,c\), where \(c=3\log\theta_0\), by the product formula
and complex conjugation. This gives the stated expression for \(m_2\).

The following strict finite comparisons, including the decimal
truncations in the theorem, use rational intervals as detailed below:
\begin{itemize}
\item The 82 cases left after removing the two cubic representatives
      and \(Q_5\) have \(m_1>0.6148\). The 81 remaining after removal
      of \(Q_9\) as well have \(m_2>0.6549\).
\item For \(Q_5\) the five entries \(y_i=5\,|\log|z_i||\) lie in
      \((0.458,0.750)\), whereas \(0.421<c/2<0.422\) and
      \(0.843<c<0.844\). Moreover \(m_{9/2}(Q_5)<0.64504\).
\item At \(p=2.8517152602\) the cubic has strictly smaller
      \(m_p^p\) than the quintic; at \(p=2.8517152603\) it has
      strictly larger \(m_p^p\).
\end{itemize}
Together with Lemma~\ref{nonrec:tail} and the initial reduction this
proves the assertion about \(m_2\). For \(1\le p\le2\) every other
competitor besides the cubic and quintic families has \(m_p>0.6148\),
while \(m_p(Q_3)\le m_2(Q_3)<0.597\). For \(2\le p\le9/2\) all
such competitors have \(m_p\ge m_2(Q_9)>0.64504\), while
\(m_p(Q_5)\le m_{9/2}(Q_5)<0.64504\).

To prove uniqueness of the crossing, consider
\[
 G(p)=\frac{1+2\cdot2^{-p}}3-\frac15\sum_{i=1}^5(y_i/c)^p .
\]
For \(p\ge1\) this is the difference of the two \(p\)-th powers
divided by \(c^p\). Since \(c/2<y_i<c\), the function
\[
 2^pG'(p)=-\frac23\log2+
             \frac15\sum_i\log(c/y_i)(2y_i/c)^p
\]
is strictly increasing. As \(G(0)=0\), Rolle's theorem allows at
most one further zero on the positive axis. The two strict signs
prove existence and the asserted order on either side.

For reproducibility, the verifier in
\texttt{certificates/II/minima/} takes only the integer centers of
Proposition~\ref{prop:f-voutier-finite} for the indicated trinomials.
It repeats \eqref{eq:f-rouche-test} and the disjointness test with
\(H=10^{14}\) and the smaller \(R=1\). For a center \(C/H\),
put \(q=\lfloor |C|\rfloor\); the root modulus lies in
\([(q-1)/H,(q+2)/H]\). Exactly \(d\) intervals avoid one, so by
the classification these are precisely the roots of \(Q\).
For logarithms, inverting the argument if necessary, use
\[
 \log x=2\sum_{j=0}^{35}\frac{t^{2j+1}}{2j+1}+E,\quad
 t=\frac{x-1}{x+1},\quad 1\le x\le3,\quad
 0\le E\le\frac{2t^{73}}{73(1-t^2)} .
\]
For nonintegral powers of \(0<x<1\) use \(1/\exp(p\log(1/x))\).
At arguments \(0\le u\le5\) the exponential sum through degree
40 has remainder at most \(u^{41}/(41!(1-u/42))\). Logarithm and
exponential endpoints are rounded outwards to multiples of
\(10^{-20}\). All comparisons are made on the powers \(m_p^p\),
without extracting a final root.
\end{proof}

%% file: chapters/III.tex
\section{Relative logarithmic moments and the symmetric house}

For a nonzero algebraic number $x$ of infinite multiplicative order put
$d=[\mathbb Q(x):\mathbb Q]$ and write $h(x)=\log M(x)/d$ for its absolute logarithmic Weil height.
As in Chapter~\ref{ch:II}, for a number field $K$ containing $x$ and $1\le p<\infty$ put
\[
 h_p(x)=\left(\sum_w\sum_{v\mid w}\frac{[K_v:\mathbb Q_w]}{[K:\mathbb Q]}
                    |\log|x|_v|^p\right)^{1/p},
 \qquad h_\infty(x)=\max_v|\log|x|_v|.
\]
The sum runs over all places $v$ with their underlying places $w$ of $\mathbb Q$;
absolute values extend the standard ones. Thus $h_1=2h$ by the product
formula. For units these are probability norms over the complex embeddings;
$h_\infty$ is the logarithm of the larger of the houses of $x$ and $x^{-1}$.
The ordinary house $H(x)=\max_\sigma|\sigma x|$ need not give this norm.
Write
\[
 L=\log4,\qquad C_\star=7\zeta(3)/\pi^2,\qquad M_0=0.428448647,\qquad
 J=\log\frac{\sqrt{17}-1}{2}=0.445680719\ldots .
\]
In this section $B/\mathbb Q$ is Galois, possibly infinite, and $2$ splits
completely in every finite subextension of $B$. Put
$E=\mathbb Q^{\mathrm{ab}} B$ and $R=[E(x):E]$.

\begin{theorem}[Relative moments; computer-assisted at $M_0$]\label{hs:rel:main}
For every algebraic unit $x$ of infinite order and $2\le p\le\infty$,
\[
 R h_p(x)\ge\sqrt{C_\star L/10}>0.3437 .
\]
If in addition $B$ is totally real (in particular if $B=\mathbb Q$), then
\[
 R h_p(x)>M_0,\qquad R h_\infty(x)>J,\qquad
 (R h_\infty(x))(R h(x))>M_0^2/2.
\]
The bounds persist on replacing $E$ by a subfield. With $d$ instead of
$R$, the two bounds $d h_p(x)>M_0$ and $d h_\infty(x)>J$ hold also for
nonunits.
\end{theorem}

For the absolute quantity $d h_2$ compare
\href{https://doi.org/10.5281/zenodo.24143384}{\emph{A uniform lower bound for the degree-scaled
$L^2$ height}} ($\sqrt{(\log2)/5}$), Z.~Huang,
\href{https://doi.org/10.5281/zenodo.25185433}{\emph{The $L^p$ Lehmer problem and the
first minimum of the unit lattice}}, Theorem~1 ($\sqrt2/(3+\sqrt2)$),
and Ma Yicen, \href{https://hexagonmath.org/2612.03175v1}{\emph{A Quadratic Lehmer
Bound from Radial Capacity}}, Theorem~5 ($\sqrt{2/19}$).
Here the constant $M_0$ improves those bounds even with $d$ replaced
on units by the degree over $\mathbb Q^{\mathrm{ab}}$.
We use Dimitrov's arithmetic power series method, averaging capacities
before optimizing the lengths. This step matters: individual embeddings
need not give stars of capacity at least one.

For a unit, $(R h_2)^2\le 2(R h_\infty)(R h)$ by pointwise comparison.
Thus, when $B$ is totally real, any upper bound $R h_\infty\le A$
gives $R h>M_0^2/(2A)$; no uniform bound for $R h$ alone follows.
For a nonunit, take $K=\mathbb Q(x)$ and a finite place above a prime $q$
where $|x|_v\ne1$, of ramification index $e$ and residue degree $f$.
The logarithm has modulus at least $(\log q)/e$, so
$d h_p\ge(d/e)^{1-1/p} f^{1/p}\log q\ge\log 2$, including the limit
$p=\infty$. It remains to treat units.

\subsection{Relative conjugates and the capacity average}
Since $E$ contains the roots of unity, adjoining $x$ to $E(x^2)$
has degree one or two. In the latter case replace $x$ by $x^2$,
which halves $R$ and preserves every $R h_p$ as well as $R h$.
Repeat until $[E(x^2):E]=R$. Now all higher $2$-powers also preserve
the degree. Otherwise the quotient of two distinct relative conjugates
has order a power of two. The multipliers that preserve the orbit
form a group and would then include $-1$, a contradiction.
Here a quotient equal to a root of unity preserves the entire orbit
since it is fixed by the group over $E$.

From now on $x$ denotes the resulting unit. Let $U$ be the list of the $R$ conjugates over $E$, and set
\[
 f_j(T)=\prod_{u\in U}(1-u^jT).
\]
Among all twists of $x$ by roots of unity choose one with $a$ minimal
such that the coefficients of $f_1$ belong to a field
$F=F_0(\mu_{2^a})$, with $F_0$ the compositum of an odd cyclotomic
field and a finite Galois subfield of $B$. Here $a=0$ or $a\ge2$.
Such a field exists by Kronecker--Weber. Retain the notation $x,U,f_j$ for this twist; $R,h_p$ are unchanged. The field $F_0$ is
unramified at 2, and $F$ is Galois. The operation $f_j\mapsto f_{2j}$
is integral on coefficients by
$f_j(T)f_j(-T)=f_{2j}(T^2)$ and is coordinatewise squaring
modulo 2. Thus two forms congruent modulo 2 produce forms
congruent modulo 4.

\begin{lemma}\label{hs:rel:pairs}
There are two distinct irreducible forms $P,Q$ over $E$ with constant
term one, congruent modulo $4\mathcal O_F$, of the following types:
\[
 \begin{array}{c|c|c}
       &P&Q\\ \hline
 a=0& \kappa f_2& f_4\\
 a\ge2& \kappa f_2& f_2 .
 \end{array}
\]
Here $\kappa\in\operatorname{Gal}(F/\mathbb Q)$ acts on the coefficients.
\end{lemma}
\begin{proof}
If $a=0$, take the automorphism acting as Frobenius on the odd
cyclotomic field and trivially on the totally $2$-adic field.
It exists and acts as arithmetic Frobenius at every place over 2,
since these two restrictions hold for each such Frobenius.
Consequently $\kappa f_1\equiv f_2\pmod2$. Apply the coefficient
operation. The two forms are distinct by height. Irreducibility
is preserved because $E/\mathbb Q$ is normal and powering is injective.

If $a\ge2$, take the automorphism fixing $F_0$ and sending a
primitive $2^a$-th root $\zeta$ to $-\zeta$. It exists since
$\mathbb Q(\zeta)$ is totally ramified at 2. At every place over 2 the
integral ring is generated over the unramified integers by $\zeta$,
as $1-\zeta$ is an Eisenstein uniformizer. Therefore
$\kappa f_1\equiv f_1\pmod 2$ and $\kappa f_2\equiv f_2\pmod 4$.
If $\kappa f_2=f_2$, a lift of $\kappa$ maps $x$ to a member of
$U$ or its negative. Hence $\kappa U=U$ or $\kappa U=-U$.
In the second case $\zeta U$ is fixed, and in the first $U$ is fixed.
In either case its coefficients descend to $F_0(\mu_{2^{a-1}})$,
contradicting the minimality of $a$.
\end{proof}

For each embedding $\sigma$ of $F$ let $K_\sigma$ consist of the segments
from zero to the inverse roots of $(\sigma P)(\sigma Q)$. Write $\mathbb E$ for
the mean over these embeddings. Then
\begin{equation}\label{hs:rel:avg}
  \mathbb E\log\operatorname{cap}K_\sigma\ge0 .
\end{equation}
Indeed, $W=\sqrt{P/Q}=\sum b_jT^j$, normalized by $b_0=1$, is integral:
write $P/Q=1+4Y$, $W=1+2Z$ and solve $Z+Z^2=Y$ recursively with $Z(0)=0$.
It is irrational since the zeros of $P$ are simple and disjoint from $Q$.
For each $\sigma$ the germ $(\sigma W)(1/z)$ continues off $K_\sigma$
by taking the factors $\sqrt{1-u/z}$ separately. The proof of the
integral-germ lemma of Chapter~\ref{ch:II} applies over $F$: irrationality gives
arbitrarily large $m$ with $\Delta_m=\det(b_{i+j+1})_{0\le i,j<m}\ne0$
by the same monic orthogonalization. For each $\sigma$ the contour
Vandermonde estimate gives
$\limsup m^{-2}\log|\sigma\Delta_m|\le\log\operatorname{cap}K_\sigma$.
On the common nonzero subsequence $|N_{F/\mathbb Q}\Delta_m|\ge1$, giving
\eqref{hs:rel:avg}.

By star duality, the Fourier tangent bound and the radial-star inequalities
of Chapter~\ref{ch:II}, for a star with $n$ logarithmic lengths $\ell_i$,
\begin{align}
 \log\operatorname{cap}K&\le
 \sup_q\left(\sum_i q_i\ell_i-\Phi(q)\right),&
 \Phi(q)&=\int_0^\infty\log\frac{z}{\sum_i\tanh(q_i z)}
                      \frac{dz}{z^2},\label{hs:rel:dual}\\
 n\sum_i\ell_i^2&\ge S^2+4C_\star(L-S+n\log\operatorname{cap}K),
 &S&=\sum_i\ell_i .\label{hs:rel:variance}
\end{align}
The supremum is over positive probability vectors. With repeated
directions, use only a longest ray at each angle in \eqref{hs:rel:dual}
and let any discarded coordinates tend to zero. The integral is
continuous up to this boundary, by the Taylor series at zero and the
presence of some coordinate at least $1/n$.

Write $s=[F:\mathbb Q]$, $d'=sR$ and $Y=R h_2(x)$. The list of
$\sigma U$ over all $\sigma$ gives the absolute distribution of $x$,
since the polynomial is irreducible over $F$ and $F$ is Galois.
The same is true with $\sigma\kappa$ in place of $\sigma$. Thus
for the unshortened stars $n=2R$, the mean of $S$ is zero and
the mean of $\sum_i\ell_i^2$ is at most $20Y^2/R$.
Equations \eqref{hs:rel:avg} and \eqref{hs:rel:variance} give $40Y^2\ge4C_\star L$,
proving the first bound of Theorem~\ref{hs:rel:main}.

\subsection{The obstruction to reflection symmetry}
Assume henceforth that $B$ is totally real. Complex conjugation
on $E$ is central, since it is central on the two generating fields.
Put $f=f_1$ and denote its leading coefficient by $c_f$. Call $f$ self-inversive if
$f^\dagger(T)=T^R\overline{f}(1/T)/\overline{c_f}=f(T)$.

For the next result let $U$ be any full orbit of a nonzero algebraic number over $E$, without powering or twisting.
\begin{proposition}\label{hs:rel:inner}
If $f\ne f^\dagger$, then $2R h(x)\ge\log((1+\sqrt5)/2)$.
This statement uses the ordinary Weil height and allows nonunits.
\end{proposition}
\begin{proof}
Take a finite Galois field $F\subset E$ containing the coefficients.
Use the local weights $n_v=[F_v:\mathbb Q_p]/[F:\mathbb Q]$ for $v\mid p$.
At each finite place of $F$ let
\[
 m_v^\pm=\sum_{u\in U}\log^+|u^{\pm1}|_v,\qquad
 T_\pm=\sum_{v\text{ finite}} n_v m_v^\pm,\quad T=T_++T_- .
\]
Here $\bar v$ denotes the place obtained by conjugation. The root sums are independent of the extension of $v$.
Thus $2Rh(x)=T+\mathbb E\sum_{u\in\sigma U}|\log|u||$.
Write $w_\sigma=\log|\sigma c_f|$ and $w_v=\log|c_f|_v$.

If $c_f\overline{c_f}\ne1$, the product formula for
$c_f\overline{c_f}-1$, centrality of conjugation and concavity of $\log\sinh$ give
\[
 0\le \log(2\sinh \mathbb E|w_\sigma|)
     +\mathbb E w_\sigma+2\sum_{v\text{ finite}} n_v w_v^+
 \le \log(2\sinh \mathbb E|w_\sigma|)+T.
\]
Indeed $\log|e^{2w}-1|=w+\log(2\sinh|w|)$ for real $w\ne0$,
$\mathbb E w_\sigma=-\sum_v n_v w_v$ with the sum over finite
places, and $|w_v|\le m_v^++m_v^-$. Consequently
$2Rh(x)\ge T+\operatorname{arsinh}(e^{-T}/2)$, which increases
with $T\ge0$ and has the claimed minimum.

If $c_f\overline{c_f}=1$, let $\gamma T^j$ be the initial term of
$f-f^\dagger$. Here $j\ge1$ and $\gamma\ne0$.
On the unit circle the moduli of $\sigma f$ and
$\sigma f^\dagger$ are equal. Removing every zero in the open disk
from $\sigma f$ by reflection produces a polynomial $D$ with no
zeros there and the same boundary modulus. Use the normalization
\[
 D(0)=e^{m_\sigma},\qquad
 m_\sigma=\sum_{u\in \sigma U}\log^+|u| .
\]
Both quotients by $D$ map the disk to the closed disk, with common
constant term $e^{-m_\sigma}$ (boundary zeros cancel).
In such a quotient the modulus of coefficient $j$ is at most
$1-e^{-2m_\sigma}$. Indeed average over the $j$th roots of unity and
apply Schwarz--Pick to the resulting function of $T^j$ at zero.
Subtracting the quotients gives
$|\sigma\gamma|\le4\sinh m_\sigma$.
The coefficient bounds for products of linear factors give
$\log^+|\gamma|_v\le\max(m_v^+,m_{\bar v}^-)$,
since $f^\dagger$ uses the inverses of the complex conjugates.
Thus $0\le T+\log(4\sinh\mathbb E m_\sigma)$ by the product formula
and Jensen. As $w_\sigma=0$, we have
\[
 2Rh(x)=T+2\mathbb E m_\sigma
   \ge T+2\operatorname{arsinh}(e^{-T}/4)
   \ge 2\operatorname{arsinh}(1/4)>\log((1+\sqrt5)/2).
\]
The penultimate inequality follows by differentiation.
\end{proof}

\subsection{Averaging the reflected pairs}
Return to units, retaining the normalization of Lemma~\ref{hs:rel:pairs}.
Since $\log((1+\sqrt5)/2)>J>M_0$ and $h_p\ge h_1$ for units,
Proposition~\ref{hs:rel:inner} lets us assume $f=f^\dagger$.
By centrality, every $\sigma U$ is closed under
$u\mapsto 1/\bar u$. For a positive logarithm $x_i=\log|u|$,
the shorter ray of its pair is redundant at either power.
Over all embeddings, let $k$ count the positive $x_i$. Then
\[
 0<k\le d'/2,\qquad
 \sum_{i=1}^k x_i^2=d'Y^2/(2R^2).
\]
The remaining logarithms over all embeddings have the form
$(4x_i,2x_i)$ for $a=0$, or $(2x_i,2x_i)$ for $a\ge2$,
and there are $2d'-4k$ zeros. Here $a$ is the conductor exponent
from Lemma~\ref{hs:rel:pairs}. The two entries arising from $x_i$ may occur at
different embeddings.

In each star take a probability $q_\sigma$ approaching the supremum in
\eqref{hs:rel:dual} up to arbitrarily small error and concatenate all
$q_\sigma/s$ into one probability $q$. Jensen's inequality for
$-\log$ gives
\[
 F_q=d'\Phi(q)=\int_0^\infty\log\frac{z}{D_q(z)}\,\frac{dz}{z^2}
       \le R\,\mathbb E\Phi(q_\sigma),\qquad
 D_q(z)=\frac{1}{d'}\sum_{t\in d'q}\tanh(tz).
\]
Indeed $D_q$ is the average of $R^{-1}\sum_j\tanh(R q_{\sigma,j}z)$.
Write the entries of $d'q$ as $(u_i,w_i)$ on the pairs and $c_j$
elsewhere. In the equal-power case arrange $u_i\ge w_i$. Define
\[
 U_q=\frac{1}{2d'}\sum_{i=1}^k (4u_i+2w_i)^2,\qquad
 Y'=\begin{cases}Y,&a=0,\\ 2Y/3,&a\ge2.\end{cases}
\]
Since $2u_i+2w_i\le(2/3)(4u_i+2w_i)$ in the second case,
\eqref{hs:rel:avg}, \eqref{hs:rel:dual} and Cauchy--Schwarz give
\begin{equation}\label{hs:rel:bound}
 F_q\le \frac{R}{d'}\frac{Y'}{Y}\sum_i(4u_i+2w_i)x_i+o(1)
      \le Y'\sqrt{U_q}+o(1).
\end{equation}
The error tends to zero as the suprema are approached, with $x$
fixed. In particular we never require an individual star to have
capacity at least one.

\subsection{A tangent bound for the second moment}
The following bound holds simultaneously for all the positive
vectors above. The letters $a,b,c$ now denote real parameters.
Set
\[
 \begin{split}
 \rho&=0.23650529135273,\quad A_0=4.200820049789,\quad B_0=2.468911031681,\\
 c&=(\rho(A_0+B_0)+2-4\rho)^{-1},\quad a=A_0c,\quad b=B_0c,\\
 \beta&=0.03769984593066,\qquad v=4a+2b,\qquad U_*=\rho v^2/2 .
 \end{split}
\]
Define
\[
 D_*(z)=\rho(\tanh(az)+\tanh(bz))+(2-4\rho)\tanh(cz),\qquad
 F_*=\int_0^\infty\log\frac{z}{D_*(z)}\frac{dz}{z^2}.
\]
The parameters approximate a stationary point for $F_*/\sqrt{U_*}$.
We use only the displayed rational values.

\begin{lemma}\label{hs:rel:tangent}
With $\varepsilon=10^{-11}$ and
$B_*=1.21730101786-2\beta U_*-4\varepsilon$,
\[
 F_q\ge 2\beta U_q+B_*,\qquad 8\beta B_*>M_0^2.
\]
\end{lemma}
\begin{proof}
For $t>0$ put
\[
 V(t)=\int_0^\infty\frac{tz\operatorname{sech}^2(cz)-\tanh(tz)}
                               {z^2D_*(z)}\,dz,\qquad
 \Gamma=V(a)+V(b)-4V(c).
\]
The linear term regularizes the integrand at zero and gives
$V'(c)=0$. Differentiation is valid by the Taylor expansions at zero
and exponential decay of the derivatives at infinity, locally
uniformly in $t>0$. Since $D_*(z)\le z$,
\[
 V''(t)=2\int_0^\infty
 \frac{\tanh(tz)\operatorname{sech}^2(tz)}{D_*(z)}\,dz
 \ge 2\int_0^\infty\tanh z\operatorname{sech}^2 z\,\frac{dz}{z}
 =2C_\star,
\]
by the integral evaluation in the Fourier tangent proof of Chapter~\ref{ch:II}. The tangent inequality
for $-\log$ at $D_*$ and equality of the first moments give
\[
 F_q\ge F_*+\frac1{d'}\sum_{t\in d'q}V(t)-2V(c)-\rho\Gamma .
\]
The function
\[
 B(u,w)=V(u)+V(w)-4V(c)-\beta(4u+2w)^2
\]
is convex since $C_\star>0.84>20\beta$.
The certificate below proves
\[
 F_*>1.21730101786,\qquad
 \max\{|\Gamma-\beta v^2|,\ |V'(a)-8\beta v|,\
                         |V'(b)-4\beta v|\}<\varepsilon .
\]
Thus $B(u,w)\ge-\varepsilon(1+u+w+a+b)$ by its tangent at $(a,b)$.
Use also $V(c_j)\ge V(c)$, $k\le d'/2$ and $\sum_i(u_i+w_i)\le d'$.
Summing gives
\[
 F_q\ge 2\beta U_q+F_*-2\beta U_*
              -\varepsilon\bigl(\rho+1+(1+a+b)/2\bigr)
       \ge 2\beta U_q+B_* .
\]
The last comparison $8\beta B_*>M_0^2$ is rational arithmetic.
\end{proof}

Combining \eqref{hs:rel:bound} and Lemma~\ref{hs:rel:tangent} yields
$B_*\le (Y')^2/(8\beta)$ by maximizing $Y'\sqrt U-2\beta U$.
This proves $Y'>M_0$. For a self-inversive polynomial with conductor exponent at least two this even gives $Y>0.6426729705$. This proves the moment bound by monotonicity.

\paragraph{Verification of the tangent.}
The accompanying \texttt{moment\_cert.py} uses Python's integer
arithmetic and rational numbers. Integration by parts gives
$F_*=\int_0^\infty(D_*-zD_*')/(z^2D_*)\,dz$.
For $V'(a)$ and $V'(b)$ use the numerators
$z(\operatorname{sech}^2(cz)-\operatorname{sech}^2(tz))$
over the same denominator. For $\Gamma$ take
$(a+b-4c)z\operatorname{sech}^2(cz)-\tanh(az)-\tanh(bz)+4\tanh(cz)$.
The resulting enclosures, rounded outwards, are
\[
 \begin{array}{c|cc}
     & \text{lower} &\text{upper}\\ \hline
 F_* &1.2173010178698796&1.2173010178698817\\
 V'(a)&2.4918582777750790&2.4918582777750811\\
 V'(b)&1.2459291388874657&1.2459291388874678\\
 \Gamma&2.5735175118225184&2.5735175118225205
 \end{array}
\]

Here are bounds for all errors not handled by interval arithmetic.
Split each dyadic interval of $[2^{-60},128]$ into eight equal
subintervals. If $h$ is the midpoint, $u=(z-h)/h$ has modulus at most
$1/17$ on that subinterval. Each of the four integrands is holomorphic
and bounded by $2^{36}$ on $|u|\le1/4$. Indeed, if $h\ge1/8$ then
$\Re z\ge3/32$ and for $\lambda\in\{a,b,c\}\subset(0.37,1.61)$
one has $\Re(\lambda z)>0.034$. Thus $|\tanh(\lambda z)|<31$,
$|\operatorname{sech}^2(\lambda z)|<900$ and
$\Re D_*(z)>0.03$, while $|1/z|<11$. Substitution gives the stated
bound. If $h\le1/8$ then $|w|=|\lambda z|<0.26$ and the series for
sinh and cosh give $|\tanh w|\le 2|w|$.
Consequently $|\operatorname{sech}^2 w-1|\le4|w|^2$ and
$|\tanh w-w|\le4|w|^3/3$. Since the weighted first moment is one,
$|D_*|\ge0.9|z|$. Cancellation of the linear terms in the four
numerators bounds all four integrands by $1000$ there.

Integrate the Taylor series through degree 54 in $u$.
Cauchy's estimate bounds the total omitted contribution by
$128\cdot 2^{36}4^{-55}(4/3)$, using $4/17<1/4$.
The missing initial interval costs at most $1000\cdot2^{-60}$.
On $[128,\infty)$ use $1/z^2$ for the first integrand, zero for
the next two and $2/((2-2\rho)z^2)$ for the last.
The errors integrate to less than $10^{-30}$ by
$1-\tanh(\lambda z)\le2e^{-0.74z}$ and
$\operatorname{sech}^2(\lambda z)\le4e^{-0.74z}$.
In total $10^{-15}$ suffices for each integral.

All other operations enclose real numbers by rounding both interval
ends outwards to multiples of $10^{-100}$. To initialize the series
evaluate $e^{-2\lambda h/1024}$ through degree 59 with error
at most $1/60!<10^{-81}$ and square ten times. For
$T=\tanh(\lambda h(1+u))$ use $T'=\lambda h(1-T^2)$.
The script checks every numerical comparison in
Lemma~\ref{hs:rel:tangent} by integer arithmetic.

\subsection{The symmetric house}
\begin{proof}[Conclusion of the proof]
For the remaining self-inversive case apply the same averaging argument. With
$A=R h_\infty(x)=R\max_{\tau:\mathbb Q(x)\hookrightarrow\mathbb C}|\log|\tau x||$,
we obtain
\[
 F_q\le\frac A{d'}\sum_{i=1}^k(4u_i+2w_i)+o(1)
\]
by bounding $x_i\le A/R$. This time use
\[
 b=(\sqrt{17}-1)/4,\qquad a=2-b=2b^2,\qquad
 D(z)=\tfrac12(\tanh(az)+\tanh(bz)).
\]
For any $a+b=2$ with $a,b>0$ the corresponding integral is
\[
 F(a,b)=\int_0^\infty\log(z/D(z))\,\frac{dz}{z^2}
       =L+a\log a+b\log b.
\]
Indeed $D=\sinh(2z)/(2\cosh(az)\cosh(bz))$. When $a=b=1$,
the duplication formula turns the integral up to $X$ into
$2\int_X^{2X}\log(\sinh z/z)\,dz/z^2$, which tends to $L$.
For general $a,b$,
the change in the truncated integral is
$a\,I(aX)+b\,I(bX)-2I(X)$, where
$I(X)=\int_0^X\log(\cosh z)\,dz/z^2=\log X+O(1)$ and
$I(X)-\log X$ converges. Our chosen $a,b$ give
\[
 F(a,b)=(2a+b)J,\qquad \frac{d}{da}F(a,2-a)=\log(a/b)=J.
\]

Use $V$ from the preceding proof with $D$ in place of $D_*$ and $b$
in place of $c$. Define $W(t)=V(t)+2Jt$. By differentiation of
$F$, $V'(a)-V'(b)=2J$ and $V'(b)=0$. Thus $W'(a)=4J$,
$W'(b)=2J$ and $W''\ge 2C_\star$. We claim that
\[
 4\inf_{t>0} W(t)\ \ge\ W(a)+W(b)-2F(a,b).
\]
In fact $D(z)\ge\tanh(bz)$ and the numerator of $V(b)$ is
nonpositive. Integration by parts in the formula for $F(1,1)$
therefore gives $V(b)\ge-bL$. Also
$\inf W\ge W(b)-J^2/C_\star$ by the quadratic tangent at $b$,
and $W(a)-W(b)\le4J(a-b)$ by convexity. Hence the difference
between the left and right sides is at least
\[
 2b(2J-L)-4J^2/C_\star-4J(a-b)+2(2a+b)J>0.
\]
For instance use $0.78<b<0.79$, $0.44<J<0.45$, $L<1.39$ and
$C_\star>0.84$.

As before the tangent of $-\log$ gives
\[
 F_q\ge F(a,b)+\frac1{d'}\sum_{t\in d'q}W(t)-\frac{W(a)+W(b)}2 .
\]
Each pair contributes at least
$J(4u_i+2w_i)+W(a)+W(b)-2F(a,b)$ by convexity.
The $2d'-4k$ other entries contribute at least
$(d'/2-k)(W(a)+W(b)-2F(a,b))$ by the claim.
It follows that $F_q\ge (J/d')\sum_i(4u_i+2w_i)$.
By concavity of $\tanh$ and padding with zeros, $D_q(z)\le2\tanh(z/2)$.
Hence $F_q\ge F(1,1)/2=L/2$ and the normalized sum stays away
from zero. This gives $A\ge J$. In this case the logarithms of the conjugate moduli occur in opposite pairs, so $A=R\log H(x)$.
Equality is impossible. Indeed $e^{2A}$ is
an algebraic unit whereas $e^{2J}$ has quadratic norm $16$. This finishes Theorem~\ref{hs:rel:main}.
\end{proof}

\section{The sharp constant for the ordinary house}

Let $\theta_0>1$ be the root of $X^3-X-1$. The following result
settles the uniform constant in Boyd's conjecture~(B)
(\emph{Math.\ Comp.} \textbf{45} (1985), 243--249, \S2).
The proof uses finite rational certificates; all terminating decimals
in inequalities and input data denote exact rationals.

\begin{theorem}[Ordinary house; computer-assisted]\label{hs:ord:upper}
For a nonzero algebraic integer $\alpha$ of infinite order and degree $d$,
\[
 d\log H(\alpha)\ge c_{\mathrm B}:=\tfrac32\log\theta_0
                         =0.42179936148\ldots .
\]
The only minimal polynomials with $d\log H(\alpha)\le .4218$ are
\[
        X^{3g}+\epsilon X^{2g}-\epsilon,\qquad
        g\ge1,\quad\epsilon\in\{1,-1\}.
\]
All are irreducible, give equality and have $2g$ exterior roots.
Thus the minimum house in degree $3g$ is $\theta_0^{1/(2g)}$;
$c_{\mathrm B}$ is also optimal in $H(\alpha)>1+c_{\mathrm B}/d$.
\end{theorem}

Nonunits give $d\log H\ge\log 2$ by the norm. For a reciprocal unit,
meaning that the orbit is stable under inversion, $h_\infty=\log H$,
so the preceding section gives $d\log H>J>.4218$.
We treat a nonreciprocal unit with $d\log H\le c=.4218$ and write
$m=\log M(\alpha)$. By Smyth's bound recalled in Chapter~\ref{ch:II},
$m\ge\log\theta_0>.28119$. We shall force a gap after the first
nonconstant coefficient in an integral quotient, then obtain incompatible
bounds at twice its index unless a cubic vanishes.

\subsection{The first discrepancy and a trace inequality}
For the conjugates $\alpha_i$ of $\alpha$ put
\[
 R=e^{c/d},\qquad E=e^c,\qquad A_0=E-E^{-1},\qquad
 S_j=\sum_{i=1}^d\alpha_i^j,\]
\[
 A(z)=\prod_i(1-\alpha_i z),\qquad P(z)=\prod_i(1-z/\alpha_i).
\]
The two polynomials have integer coefficients, constant term one and
no common zero. In particular no conjugate is on the unit circle.
Write
\[
 F(z)=P(z)/A(z)=1+p z^k+O(z^{k+1}),
 \qquad k\ge1,\qquad p\in\mathbb Z\setminus\{0\}.
\]
If $l$ conjugates are inside the unit disk, $P-vA$ has exactly $l$
interior zeros for $0<v<1$ by Rouch\'e, since $|P|=|A|$ on the circle.
Passing to $v=1$ gives $k\le l$ by continuity on a small disk around
zero. Thus, with $t=k/d$, $u=ct$, $r=e^u$, we have
\begin{equation}\label{hs:ord:traceT1}
 0<u\le c-m,\qquad tm\le u(1-u/c),
\end{equation}
since $m\le(d-l)c/d$.

In particular $u\le .14061$ and $t<T=.3334$. We need the trace bound
\begin{equation}\label{hs:ord:traceT2}
 \sum_{j\ge1}\frac{S_j^2}{jR^{4j}}
 \le d\left(2c-t\log\frac{1+t}{1-t}\right)\le d(2c-2t^2).
\end{equation}
Indeed, put $q=R^{-4}$. For $z=\alpha_i\alpha_h$ we have
$|1-qz|^2-q|1-z|^2=(1-q)(1-q|z|^2)\ge0$.
The product of $|1-\alpha_i\alpha_h|$ over all ordered pairs is the
absolute value of the nonzero integer resultant of $P$ and $A$.

Since $qR^2<1$, expansion of $-\sum_{i,h}\log|1-q\alpha_i\alpha_h|$
gives the left side ($S_j$ is real). The product bound gives $2cd$
minus the sum of the nonnegative logarithms of
$|1-qz|/(\sqrt q|1-z|)$.
Writing
$x_i=-d\log|\alpha_i|$ for an interior conjugate and taking $\alpha_j=\overline{\alpha_i}$, we have
\[
 \frac{|1-R^{-4}\alpha_i\alpha_j|}{R^{-2}|1-\alpha_i\alpha_j|}
 =\frac{\sinh((2c+x_i)/d)}{\sinh(x_i/d)}\ge1+\frac{2c}{x_i}.
\]
If $l$ conjugates are interior then $\sum x_i=dm$. By convexity
of $\log(1+2c/x)$ and \eqref{hs:ord:traceT1}, the sum of the excess logarithms is at least
\[
 l\log(1+2cl/(dm))\ge td\log(1+2u/(c-u)),
\]
as $l\ge k$, $m\le c-u$. This proves \eqref{hs:ord:traceT2}.

Let $B(z)=P(Rz)/A(z/R)=\sum_{j\ge0}b_j z^j$.
This map is analytic in the disk and has constant boundary modulus
$E$ by reversal. Any zeros of the denominator on the boundary cancel
by the same identity. Since $b_0=1$, the shift orthogonality of $B$
gives
\[
 |b_k|^2=\left|\sum_{j\ge1} b_j b_{j+k}\right|^2
 \le (E^2-1)\left(E^2-1-\sum_{j=1}^k|b_j|^2\right).
\]
Consequently, using $\sqrt{1-x}\le1-x/2$,
\begin{equation}\label{hs:ord:trace-orth}
 |b_k|\le A_0-\frac1{2E}\sum_{1\le j<k}|b_j|^2.
\end{equation}
Through order $k$, the coefficients of $\log B$ at positive indices are
$-D_j+p r\mathbf1_{j=k}$, where $D_j=2\sinh(cj/d) S_j/j$.
This follows from $B(z)=F(Rz)A(Rz)/A(z/R)$ as a formal identity
near zero. Differentiating $B=\exp(\log B)$ yields
\[
 p r=b_k+D_k+\sum_{1\le j<k}(j/k)D_j b_{k-j}.
\]

\begin{lemma}\label{hs:ord:weighted-jet}
One has
\[
 |p|r\le A_0+|D_k|+\frac{E}{8}\sum_{1\le j<k}\frac kj |D_j|^2.
\]
\end{lemma}
\begin{proof}
Put $x_j=j/k$ and
$w_0(x)=E^{-1}\max(1/(8x)-x^2/2,0)$ for $0<x<1$.
For $1\le j<k$ logarithmic differentiation gives
$x_j b_j=-\sum_{i=1}^j b_{j-i}x_iD_i$.
The squared norm of any initial block of $(x_j b_j)_{1\le j<k}$
is therefore at most $E^2$ times that of the corresponding block of
$(x_j D_j)_{1\le j<k}$, by Parseval applied to multiplication by $B$.
As $w_0(x)/x^2$ is nonincreasing, partial summation gives
\[
 \sum_{1\le j<k} w_0(x_j)|b_j|^2
 \le E^2\sum_{1\le j<k} w_0(x_j)|D_j|^2 .
\]
Bound $x_j |D_j b_{k-j}|$ by
\[
 \frac{x_j^2|D_j|^2}{4(1/(2E)+w_0(1-x_j))}
 +\left(\frac1{2E}+w_0(1-x_j)\right)|b_{k-j}|^2 .
\]
Summing and using \eqref{hs:ord:trace-orth}, it suffices to check
\[
 \frac{x^3}{4(1/(2E)+w_0(1-x))}+E^2x w_0(x)\le E/8 .
\]
When $w_0(x)>0$ this follows by dropping $w_0(1-x)$ in the
denominator. Otherwise $y=1-x<.38$, so $w_0(y)>0$ and it suffices that
$y^4-13y^3/4+3y^2-3y/4+1/16\ge0$.
Writing $v=y-1/6$ gives
$v^4-31v^3/12+37v^2/24-v/432+17/2592>0$
since $|v|<.22$.

\end{proof}

\subsection{An interval free of further discrepancies}
\begin{lemma}\label{hs:ord:gapthm}
We have $|p|=1$ and $F(z)=1+pz^k+O(z^{2k})$.
\end{lemma}
\begin{proof}
In this proof only, $u$ will denote an integer shift, $M=E$, $s=A_0$,
and we write $D$ for the unrotated disk map $B$ (not its logarithm).
Put
\[
 D(z)=\frac{P(Rz)}{A(z/R)},\quad
 G(z)=\frac{A(Rz)}{A(z/R)},\quad
 \ell=\log G,\qquad D=G F(Rz).
\]
We use subscripts for Taylor coefficients at zero.

Define $x_i=i/d$, $C_i=2\sinh(cx_i)/x_i$, $Y_i=S_i/d$ and
$E_i=Y_i^2/(x_i e^{4cx_i})$. Then
\begin{equation}\label{hs:ord:gapen}
 \ell_i=-C_i Y_i,\qquad \sum_{i\ge1}E_i\le 2c-2t^2.
\end{equation}

The first identity is the logarithmic expansion; the second follows from
\eqref{hs:ord:traceT2} after division by $d$.
For $i\ge1$ put $B_i=C_i^2x_i e^{2cx_i}$.
More generally than needed for $G$ alone, let $L$ be obtained by
deleting a set $I$ of monomials from $\ell$.
If $\Re L\le b$ on the circle of radius $\rho_i=R^{-2} e^{-1/i}$, then
\begin{equation}\label{hs:ord:gaprem}
 |[z^i](e^L-1-L)|\le
 \frac{e^b-1-b}{2b^2} B_i\sum_{j<i,\ j\notin I} E_j.
\end{equation}
Indeed the logarithm is analytic on this closed disk and
$(e^L-1-L)/L^2$ has modulus at most $(e^b-1-b)/b^2$
by Taylor's integral formula. In the coefficient at $i$ we may
replace the other two factors $L$ by their truncations through
$i-1$. Cauchy's integral and Parseval give the bound
\[
 \frac{e^b-1-b}{b^2}\rho_i^{-i}\sum_{j<i}|L_j|^2\rho_i^{2j}.
\]
Since $C_j\le C_i$ and $j e^{-2j/i}\le i/(2e)$, this proves
\eqref{hs:ord:gaprem}. We may take $b=c$ for $L=\ell$, as
$|1-Rw|\le R|1-w/R|$ whenever $|w|\le1$. In particular, for
$i\le k$,
\[
 |\ell_i|\le .847\sqrt{2cT e^{4cT}}<.61,\qquad
 |G_i-\ell_i|\le .29 B_i\sum_{j<i}E_j
     \le .29\cdot .847^2 T e^{2cT}2c<.080.
\]
Thus $|G_i|<.71$. The two-index compression of multiplication
by $D$ to $0,k$ has norm at most $M$, whence $|D_k|\le s<.869$.
As $D_k=G_k+pR^k$ and $p$ is an integer, this proves $|p|=1$.

\paragraph{A four-index compression.}
Suppose $n=k+u$ is the first nonzero coefficient of $F$ after $k$,
with $0<u<k$. Write $F_n=\sigma\in\mathbb Z\setminus\{0\}$,
$r=R^k$, $a=.576$, and $v=u/k$.
Compress multiplication by $D$ to the four indices $0,u,k,n$.
For $q=\pm1$ use the input $(1,q,pa,pqa)$ and test vector
$(a,qa,p,pq)$. Their norm product is $2(1+a^2)$ and the diagonal
contributes $4a$, so
\begin{equation}\label{hs:ord:gapcompress}
 2pD_k+q\left(pD_n+2aD_u+pD_{k-u}\right)
     \le 2s+2M(a-1/M)^2 < 2s+.020.
\end{equation}
Take $q$ such that $pq\sigma>0$ and put
$Q=2(r-s)+R^n-.020$. Here $D_u=G_u$, $D_{k-u}=G_{k-u}$ and
$s+2a<2.021$.

\paragraph{Deleting one monomial for $v\le3/4$.}
Put $Z=\exp(\ell-\ell_k z^k)$. As $n<2k$, we have exactly
\[
 D_n=Z_n+(pr+\ell_k)G_u+\sigma R^n
     =Z_n+(D_k-(G_k-\ell_k))G_u+\sigma R^n .
\]
Thus \eqref{hs:ord:gapcompress} gives
\begin{equation}\label{hs:ord:gapone}
 Q\le 2|\ell_k|+2.71|G_k-\ell_k|
    +2.021|G_u|+|Z_n|+|G_{k-u}|.
\end{equation}
At radius $\rho_n$, $|\ell_k|\rho_n^k\le.847\sqrt{2cT/e}<.28$,
so in \eqref{hs:ord:gaprem} we may use $b=.71$ for $Z_n-\ell_n$.
This gives the factor $.322$ in place of $(e^b-1-b)/(2b^2)$
and omits the term $E_k$.

\paragraph{Deleting two monomials for $v>3/4$.}
Now set $Z=\exp(\ell-\ell_k z^k-\ell_u z^u)$, $W=G_{k-u}$.
As $k<2u$ and $n<3u$, multiplication gives
\begin{align*}
 G_u&=\ell_u+Z_u,\qquad G_k=\ell_k+\ell_u W+Z_k,\\
 D_n&=\sigma R^n+Z_n+(pr+\ell_k)G_u+\ell_u Z_k+\tfrac12\ell_u^2 W\\
    &=\sigma R^n+Z_n+D_k G_u-Z_k Z_u-(\tfrac12\ell_u^2+\ell_u Z_u)W .
\end{align*}
Put $J=q\ell_u$, $K=qZ_u$. We have $|J|<.61$ and $|K|<.080$.
The total factor on $pqW$ on the left of \eqref{hs:ord:gapcompress} is
$1+2J-J^2/2-JK$. If $J\le0$ its absolute value is at most one.
If $J>0$ its absolute value is at most $1+2.08 J$, and
$-(pD_k+2a)+2.08|W|<2.021$. Using $|pD_k+2a|<2.021$
in both cases, we obtain
\begin{equation}\label{hs:ord:gaptwo}
 Q\le 2|\ell_k|+2.08|Z_k|+2.021(|\ell_u|+|Z_u|)
         +|Z_n|+|W|.
\end{equation}
For $Z_k$ use \eqref{hs:ord:gaprem} deleting only $u$, since $Z_k$
is the remainder at order $k$ after that deletion. Here
$|\ell_u|\rho_k^u\le .847\sqrt{2cT/(2e)}<.20$.
For $Z_n-\ell_n$ delete both terms. By Cauchy--Schwarz,
\[
 |\ell_k|\rho_n^k+|\ell_u|\rho_n^u
 \le .847\sqrt{2c\,(t e^{-2k/n}+tv e^{-2u/n})}
 \le .847\sqrt{4cT/e}<.39 ,
\]
using $x e^{-2x}\le1/(2e)$ and $n/d\le2T$.
Thus we may use $b=.622,.812$ and the factors $.312,.335$,
respectively. For $Z_u=G_u-\ell_u$ use the original factor $.29$.

\paragraph{Scalar comparison.}
Write $i_b=(k,u,n,k-u)_b$ for $1\le b\le4$, and
\[
 w=(2,2.021,1,1),\qquad \bar C=(.847,.847,.855,.847).
\]
Use the appropriate row
\[
 h'=\begin{cases}
 (2.71\cdot.29,2.021\cdot.29,.322,.29), & v\le3/4,\\
 (2.08\cdot.312,2.021\cdot.29,.335,.29),& v>3/4.
 \end{cases}
\]
We have $C_{i_b}\le\bar C_b$. Choose any
$a_b\ge h'_b\bar C_b^2 x_{i_b}e^{2cx_{i_b}}$ and set
\[
 p_j=.61+\sum_{b:i_b\le j}a_b+\mathbf{1}_{j=k}a_3+
     \mathbf{1}_{j=u,\ v>3/4}(a_1+a_3).
\]
By \eqref{hs:ord:gapen} and the remainder bounds just obtained, the
right hand side of \eqref{hs:ord:gapone} or \eqref{hs:ord:gaptwo} is at most
\[
 (2c-2t^2)(.61+\textstyle\sum_b a_b)
       +\sum_b w_b\bar C_b|Y_{i_b}|-\sum_{j\ge1}p_j E_j.
\]
The extra charges in $p_j$ correspond exactly to the deleted
monomials. Combine the two weights at $u=k-u$ when $v=1/2$.
For each of the remaining distinct indices use
\[
   b|Y_j|-p_j E_j\le b^2 x_j e^{4cx_j}/(4p_j).
\]
For the choices of $a_b$ specified next, the resulting bound is strictly below $Q$, a contradiction.

The last comparison uses exact rational arithmetic in
\texttt{gap\_full.py}. On a box in $(t,v)$ take upper endpoints
for $x_{i_b}$ to define $a_b$ and in the numerators of the squares.
In $p_j$ retain only comparisons $i_b\le j$ certified on the entire
box, including equal labels. In $2(r-s)+R^n$ take lower endpoints
for $x_k,x_n$, and use the lower endpoint of $t$ in $2c-2t^2$.
For $0\le x<1$ round the degree fourteen Taylor sum for $e^x$
down to a multiple of $10^{-10}$ and add $2\cdot10^{-10}$
for the upper bound by the geometric remainder. Bisecting undecided
boxes gives respectively sixteen and eleven accepted boxes for
distinct labels covering $[0,T]\times[0,3/4]$ and
$[0,T]\times[3/4,1]$, and ten on $v=1/2$ with combined weights.

\end{proof}

\subsection{Auxiliary inequalities for two traces}
Restore $u=ct$. Choose $|\zeta|=1$ with $\zeta^k=p$ and use the rotated
coefficients
\[
 b_j=[z^j]B(\zeta z),\qquad D_j=\frac{2\sinh(cj/d)}j\zeta^j S_j.
\]

Thus $b_k,b_{2k},D_k,D_{2k}$ are real. Put $z_i=\epsilon\alpha_i^k$,
$y_h=d^{-1}\sum_i z_i^h$, choosing $\epsilon=\pm1$ so $y_1\ge0$.
Then $|z_i|\le r$, $|D_k|=(2\sinh u/t)y_1$ and
$D_{2k}=(\sinh(2u)/t)y_2$. Write
\[
 P_w(y)=\sum_{h=1}^{12}\frac{y_h^2}{h w^{4h-4}},\qquad
 J(t)=t^2\log\frac{1+t}{1-t},\quad
 a=\tfrac12+\frac1{E-1},\quad B_*=-A_0+aA_0^2 .
\]
For now suppose that, for both signs $\epsilon$,
\[
 C_3(\epsilon\alpha^k)C_4(\epsilon\alpha^k)\ne0,\qquad
 C_3=X^3-X^2+1,\quad C_4=X^4-X^3+1.
\]
We prove $u>.0418$ and, with the parameters below,
\begin{equation}\label{hs:ord:E:mixLP}
 D_k+.18D_{2k}+qZ < r-A_0+.18(B_*-r^2/2).
\end{equation}
\[
\begin{array}{c|ccc}
 u & C & j_0 & q\\ \hline
 [.04,.085]&.850&0&.34\\
 {}[.085,.09824]&.850&0&.31\\
 {}[.09824,.14061]&.855&J(t)&.265
\end{array}
\]

Set $Z=C^2((2u-j_0)e^{4u}-P_r(y))$ and
\[
 L=\sum_{1\le j<k}\frac kj e^{4u(1-j/k)}|D_j|^2,\qquad
 H_1=\sum_{k<j<2k}\frac kj e^{4u(1-j/k)}|D_j|^2.
\]

Then $L+H_1\le Z$: multiply \eqref{hs:ord:traceT2} by $kr^4/d^2$, reserve
the terms $k,2k,\ldots,12k$ (their sum is $P_r(y)$), and use
$2\sinh(cj/d)/(j/d)\le C$ through $2k$. Either row applies at a
shared endpoint.

\paragraph{One certificate scheme.}
The following table lists the interval $[l_0,U]$ for $u$, a radius
$w>e^U$, and the parameters of the auxiliary inequalities. Its last
column bounds the excess over the required upper bound.
\[
\begin{array}{cc|ccc|r}
 l_0&U&w&\nu&H_0&\text{excess below}\\\hline
 0&.0418&1.042686&.85&.116&-.0015\\
 .04&.085&1.088718&.24&.1534&-.0168\\
 .085&.09824&1.103228&.20&.1723&-.0014\\
.135&.14061&1.150976&.426082 &.1923386&-.0010\\
 .125&.135  &1.144537&.4051131&.1900443&-.0023\\
 .110&.125  &1.133149&.3669765&.1858494&-.0064\\
 .09824&.110&1.116279&.3263957&.1779857&-.0155
\end{array}
\]

For each row the auxiliary inequality is
\begin{equation}\label{hs:ord:trace-aux}
 \Re\sum_{h=1}^{12}f_h z^h+\sum_j a_j\log|\Phi_j(z)|
                 -\nu\log^+|z|<H_0\qquad (|z|\le w).
\end{equation}
The arrays $10^7 a_j\ge0$ and $10^7 f_h$ are the second and third
entries in the corresponding rows of \texttt{cases} in
\texttt{weighted.py} (row 3), \texttt{boyd\_dual.py} (rows 2 and 1),
and \texttt{extended.py} (all four rows), respectively. The polynomials
are the cyclotomic polynomials of indices $1,4,6,8,9,10,12,14$,
with index $15$ appended in the last two programs and $C_3,C_4$ appended
after it in the last program. Each logarithm with nonzero weight has
nonnegative mean over the $z_i$ by the nonzero integer norm. Since the
mean of $\log^+|z_i|$ is $tm$, we get
$\sum f_h y_h\le H_0+\nu u(1-u/c)$.
For $a'>0$ and coefficients $\xi_1,\xi_2$ this gives by completing squares
\begin{equation}\label{hs:ord:complete}
 \xi_1y_1+\xi_2y_2-a'P_w(y)
 \le H_0+\nu u(1-u/c)+V/(4a'),\quad
 V=\sum_{h=1}^{12}h w^{4h-4}
 (f_h-\xi_1\mathbf1_{h=1}-\xi_2\mathbf1_{h=2})^2 .
\end{equation}

\paragraph{Excluding $u\le .0418$.}
In the first row let $\xi_1=.84385$, $\xi_2=0$ and $a'=E \xi_1^2/8$.
Then $|D_j|\le \xi_1|S_j|/d$ through $k$. Lemma~\ref{hs:ord:weighted-jet}
(unchanged in absolute value by rotation) and \eqref{hs:ord:traceT2}, again
reserving the twelve multiples, give
\[
 r\le A_0+\xi_1 y_1+a'(2u e^{4u}-P_w(y)).
\]
Here we may round $E$ upwards before applying \eqref{hs:ord:complete}, since the
parenthesis is nonnegative. Hence
$0\le A_0+H_0+V/(4a')+\nu u(1-u/c)+2a'u e^{4u}-e^u$,
contrary to the first row.

\paragraph{The mixed bound.}
Take $a'=qC^2$, $\xi_2=.18C$. In the next two rows $\xi_1=.845$ gives
$D_k\le \xi_1 y_1$ and $.18D_{2k}\le \xi_2 y_2+.0015$, since
$2c\le\sinh(2u)/t\le C$ and $.18(C-2c)w^2<.0015$.
Thus \eqref{hs:ord:complete} bounds the left side of \eqref{hs:ord:E:mixLP} by
\[
 H_0+\nu u(1-u/c)+V/(4a')+.0015+2a'u e^{4u}.
\]
For all three rows so far, upper-bound the excess by replacing $-e^u$
by $-1-u-u^2/2$ and positive exponentials $e^{ju}$ ($j=2,4$) by
$1+(w^j-1)u/U$. The quadratic maxima at endpoints or a stationary
point give the stated strict comparisons.

In the last four rows take $\xi_1=.847$, $p_*=.18$.
Since $D_k\le.847y_1$ and
$2c(1+2u^2/3)\le\sinh(2u)/t\le.855$, for either sign of $y_2$,
\[
 p_*D_{2k}\le .855p_*y_2+p_*\big(.855-2c(1+2u^2/3)\big)w^2 .
\]
Complete squares as before. On a subinterval $[x,y]$ of the row,
an upper bound for the excess in \eqref{hs:ord:E:mixLP} is
\begin{align*}
 A_0+V/(4a')+H_0-p_*B_* &+
 p_*\big(.855-2c(1+2x^2/3)\big)w^2 +\nu y(1-y/c)\\
 &+a'\big(2y-J_0(x/c)\big)e^{4y}+p_*e^{2y}/2-e^x ,
\end{align*}
where $J_0(v)=2v^3(1+v^2/3+v^4/5)\le J(v)$ by the power series.
Here $y<c/2$, so the radial contribution increases throughout.
The script subdivides each row into 600 equal closed intervals
and uses the exponential series through degree eight, with an
upper tail of $10^{-12}$ for arguments below $.141$, before taking
squares and fourth powers. The resulting rational bounds are strictly
below the last column.

\paragraph{Pointwise verification.}
The subharmonic maximum principle on the unit disk and on the
annulus $1\le |z|\le w$ reduces \eqref{hs:ord:trace-aux} to the two boundary
circles. On $|z|=v$ put $x=\cos(\arg z)$. The polynomial part is
$\sum f_h v^h T_h(x)$ and the squared auxiliary moduli are also
Chebyshev polynomials in the sense of finite expansions in the $T_h$,
by multiplication with the complex conjugate. For each such expansion
$\sum g_j T_j(x)$ an upper enclosure on a dyadic interval is its midpoint
value plus the half-length times $\sum j^2|g_j|$, since $|T'_j|\le j^2$.
The script rounds coefficients downward in units of $10^{-14}$, charging
one unit per term for the center and accounting for this rounding also
in the derivative bound. It evaluates the midpoint recurrence exactly.

For positive logarithm arguments reduce by powers of two to $[1,2]$.
Use twelve terms of $2\operatorname{arctanh}((z-1)/(z+1))$ with upward
rounding and a tail allowance $10^{-11}$. The parameter before rounding
is at most $1/3$, so the allowance dominates the geometric tail.
A separate lower sum is used when multiplying $\log 2$ by a negative
exponent. For the negative radial term on the outer circle use
$\log w\ge U$. The programs use an exponential Taylor polynomial
through degree 24 and a geometric tail for the remaining elementary constants.
All these comparisons use rational arithmetic with assertions enabled.

\subsection{The contradiction at twice the first index}
Put $h=r-D_k$, $s=b_k$, $\Delta=A_0-s$ and
$V=\sum_{1\le j<k}|b_j|^2$. We claim
\[
     |h-s|\le p_0 L,\qquad p_0=.29e^{-2u},
     \qquad V\le1.55L.
\]
Indeed let $\ell=\log(A(R\zeta z)/A(\zeta z/R))=-\sum D_j z^j$.
On $|z|<R^{-2}$ it is analytic with $\Re\ell\le c$, using
$|1-Rv|\le R|1-v/R|$ for $|v|\le1$. The functions
$(e^\ell-1)/\ell$ and $(e^\ell-1-\ell)/\ell^2$ are bounded there
by $(E-1)/c$ and $(E-1-c)/c^2<.58$ respectively by integration.
Below $k$, $b_j=[z^j]e^\ell$. At $k$,
$s-h=[z^k](e^\ell-1-\ell)$.
Apply the second bound at radius $\rho=R^{-2}e^{-1/k}$, truncating
both factors of $\ell^2$ below $k$ in computing the coefficient.
We obtain
\[
 |s-h|\le.58\rho^{-k}\sum_{j<k,\ j\ge1}|D_j|^2\rho^{2j}
 \le .29 e^{-2u} L
\]
by $x e^{-2x}\le1/(2e)$ at $x=j/k$.
For the first bound on the quotient, multiply by the same truncation of
$\ell$ and use Parseval, letting the radius increase to $R^{-2}$:
\[
 V\le e^{4u}((E-1)/c)^2\sum_{1\le j<k}e^{-4uj/k}|D_j|^2\le1.55L.
\]
By \eqref{hs:ord:trace-orth}, $|s|\le A_0$. With $U_j=[z^j]U$, put
\[
 U=(1+z^k/E)B(\zeta z)-(1+Ez^k),\qquad W=\sum_{k<j<2k}|U_j|^2.
\]
The constant boundary modulus gives $\|U\|_2^2=2E\Delta$ by expanding
the scalar product, hence $V+W\le2E\Delta$. Logarithmic differentiation
at $k$ gives $h-s=\sum_{1\le j<k}(j/k)D_j b_{k-j}$.
\paragraph{The second coefficient.}
For $G$ analytic in the unit disk with $\|G\|_\infty\le N$, $N>1$, with $G(0)=1$
and real coefficients $G_k,G_{2k}$, one has
\begin{equation}\label{hs:ord:E:twoSchur}
 -(N-N^{-1})+\frac{G_k^2}{N+1}
 \ \le\ G_{2k}\ \le\ N-N^{-1}-\frac{G_k^2}{N-1}.
\end{equation}
Indeed, averaging over $k$th roots of unity and viewing the result
as a power series in $z^k$ gives the same bound on the disk.
Composing the average divided by $N$ with $w\mapsto(w-1/N)/(1-w/N)$
and dividing by the new variable gives a Schur function with value
$G_k/(N-N^{-1})$ at zero. The derivative bound of Schwarz--Pick
is exactly \eqref{hs:ord:E:twoSchur}.

Write $f=[z^{2k}]F\in\mathbb Z$. First we show that $f\ge0$.
Factor $P=P_iP_o$ into real
constant-one factors according to interior and exterior roots.
There are no unit-circle roots by coprimality with $A$.
With stars denoting reversal divided by leading coefficient,
$J=P_i/P_i^*$ and $K=P_o^*/P_o$ are analytic on the closed disk
and have constant boundary modulus $M=e^m$, since the leading
coefficient moduli of $P_i,P_o$ are $M,M^{-1}$.
We have $F=J/K$. Rotate $J,K$ by $\zeta$ as before, denoting
their coefficients after rotation by $J_j,K_j$. Since $F(\zeta z)=1+z^k+fz^{2k}+O(z^{2k+1})$ by Lemma~\ref{hs:ord:gapthm}, comparing $J=F K$ after rotation gives
\[
 J_k=b,\qquad K_k=b-1,\qquad J_{2k}-K_{2k}=f+b-1 .
\]
Here $M\le e^{c-u}\le e^{.3818}<1.465$ and
$M-M^{-1}<.7824$, so $0<b<.7824$. Applying \eqref{hs:ord:E:twoSchur}
to $J$ and $K$ yields
\[
 f+1\ge 2-b-2(M-M^{-1})+\frac{b^2}{M+1}+\frac{(1-b)^2}{M-1}
 >2-3(.7824)+\frac{.7824^2}{2.465}+\frac{(1-.7824)^2}{.465}>0 .
\]
For the middle comparison first replace $M$ by its upper bounds
and then use monotonicity in $b$ on this interval. Integrality gives
$f\ge0$.

At $2k$ the logarithmic coefficient of the rotated $B$ is
$r^2(f-1/2)-D_{2k}$. Logarithmic differentiation now gives exactly
\begin{align*}
 b_{2k}={}&r^2(f-1/2)-D_{2k}+\tfrac12 h s+\frac{h-s}{2E}\\
  &-\sum_{1\le j<k}\frac{j}{2k}D_j U_{2k-j}
   -\sum_{k<j<2k}\frac{j}{2k}D_j b_{2k-j}.
\end{align*}
We used $b_{2k-j}=U_{2k-j}-b_{k-j}/E$ in the first sum and the
coefficient identity at $k$. By weighted Cauchy--Schwarz the
absolute value of the two sums together is bounded by
\[
 G_0=\frac12\sqrt{L W}+\sqrt{2r^4 H_1 V}.
\]
Using $f\ge0$ and the upper bound in \eqref{hs:ord:E:twoSchur} for $B$,
\[
 D_{2k}\ge-r^2/2+hs/2+(h-s)/(2E)-A_0+s^2/(E-1)-G_0 .
\]

\paragraph{Final comparison.}
Write $\lambda=.18$, $a=1/2+1/(E-1)$,
$\eta=1-\lambda(s+E^{-1})/2>0$. As $D_k=r-h$ and
$h-s\le p_0 L$, we obtain
\begin{align*}
 D_k+\lambda D_{2k}+q Z
 &\ge r-s+\lambda(-r^2/2-A_0+a s^2)\\
 &\hspace{12mm} +(q-p_0\eta)L+q H_1-\lambda G_0 .
\end{align*}
Write $b_*=.0806$. We need the following scalar inequality:
\begin{equation}\label{hs:ord:scalarend}
 q-p_0\eta>
 \frac{\lambda^2}{16b_*}
 +1.55\max\left(0,\frac{\lambda^2 r^4}{2q}-b_*\right).
\end{equation}
In the first two rows, $\eta\le1.02$ since $|s|\le A_0$,
and $p_0\le.269$. Thus the left side exceeds $.035$.
The right side is below $.026$, using $r^4<1.482$ and $q\ge.31$.
In the last row use $s\ge r-|D_k|-p_0 L$ and
$D_k^2\le .855^2 y_1^2\le.855^2(2u-J(t))r^4$.
More precisely, in this lower bound for $s$ replace the terms
of $D_k^2$ and $L$ by $Z_0=.855^2(2u-2t^3)e^{4u}$, which bounds both
$D_k^2$ and $L$. The latter expression is increasing because
$3u^2<c^3$ here. On the four intervals with endpoints
\[
  .09824,\quad .115,\quad .125,\quad .133,\quad .14061
\]
take $r$ at the lower end in the bound for $s$, $p_0$ at the
lower end and $Z_0$ at the upper end. This gives $s>.56$ in each.
In \eqref{hs:ord:scalarend} use this lower bound for $s$, the same upper
bound for $p_0$ and $r^4$ at the upper end. The differences exceed
$.0025,.0033,.0023,.0005$ respectively, by the rational calculations
in \texttt{high.py} using the exponential series through degree 24.

Now $\lambda\sqrt{LW}/2\le b_*W+\lambda^2 L/(16b_*)$
and $\lambda\sqrt{2r^4 H_1 V}\le qH_1+\lambda^2 r^4 V/(2q)$.
Using $V\le1.55L$ in the excess over $b_*V$, we have
\[
 \lambda G_0-(q-p_0\eta)L-q H_1
 \le b_*(W+V)\le 2E b_*\Delta\le .246\Delta .
\]
But $1-2\lambda a A_0>.246$, using $1.5247<E<1.525$, $A_0<.869$. Consequently
\[
 -s+\lambda a s^2-(-A_0+\lambda a A_0^2)
 =\Delta(1-\lambda a(s+A_0))\ge .246\Delta.
\]
Combining these estimates gives
\[
 D_k+\lambda D_{2k}+q Z\ge r-A_0+
   \lambda(-r^2/2-A_0+a A_0^2).
\]
This contradicts \eqref{hs:ord:E:mixLP}.
Only a vanishing auxiliary norm can remain.

\subsection{The exceptional norms and equality}
Both $C_3$ and $C_4$ are irreducible. For $C_3$ use the rational
root test. For $C_4$ reduce modulo two, where there is neither a
linear factor nor the irreducible quadratic $X^2+X+1$.
If $C_4(\epsilon\alpha^k)=0$, then all four zeros have modulus
at most $r\le e^{.14061}$. There are no real zeros since
$x^4-x^3+1>0$ on the real axis. Factoring into the two real
quadratics of the conjugate pairs gives
\[
 C_4=(X^2-yX+b)(X^2-zX+b^{-1}),\quad
 1\le b\le e^{.28122}<1.325 .
\]
As $y+z=1$ and $y/b+zb=0$, we have $b>1$ and
$yz=-b^2/(b^2-1)^2$. The quadratic coefficient gives
$v(v^2-4)=1$ with $v=b+1/b$. This is impossible for
$2\le v\le1.325+1/1.325<2.081$.

If $C_3(\epsilon\alpha^k)=0$, the measure of $C_3$ is $\theta_0$ by inversion
and a sign change in $X^3-X-1$. Thus
$\alpha$ is a root of $C_3(\epsilon X^k)$.
Both signed cubic substitutions have measure $\theta_0$, because
taking all $k$th roots preserves the product of exterior moduli.
They are coprime to their reversals by substitution in a B\'ezout
identity for the cubic and its reversal. Every irreducible factor is
therefore nonreciprocal. Two factors counted with multiplicity would
give measure at least $\theta_0^2$ by Smyth. Hence each substitution
is irreducible. Its monic normalization has precisely the form in
Theorem~\ref{hs:ord:upper}, with sign $-\epsilon$.
The two exterior roots of $C_3$ have modulus $\sqrt{\theta_0}$,
since $X^3-X-1$ has a single real root. This gives the claimed equality
and proves the classification. Finally $d(H-1)\to c_{\mathrm B}$ along
these families whereas always $H\ge e^{c_{\mathrm B}/d}>1+c_{\mathrm B}/d$,
completing Theorem~\ref{hs:ord:upper}.

\section{Sharper inequalities for reciprocal units}
\newcommand{\hsavg}[1]{\langle #1\rangle}
\begin{theorem}[Reciprocal house; computer-assisted]\label{hs:rec:main}
Let $\alpha$ be a reciprocal algebraic unit of infinite order and degree $d$.
Write $H$ for its largest conjugate modulus. We have
\[
 \boxed{\ d\log H>0.450\ ,\qquad
 d\log H>0.5681\quad\text{if no conjugate lies on the unit circle.}\ }
\]
\end{theorem}

Pritsker (\emph{J.\ Number Theory} \textbf{236} (2022), 388--403,
Theorem~1) gives $d\log H\ge\tfrac12\log(1+\sqrt2)=0.440686\ldots$
when no conjugate lies on the circle. The first inequality here also
covers conjugates on the circle. We use both expansions of an integral
germ to replace rays from the origin by short radial cuts. The remaining
branch points admit two complementary systems of circular cuts; bounding
the sum of their energies will suffice.

\subsection{Integral Laurent moments}
If squaring reduces the degree, the conjugates come in pairs
$\{\beta,-\beta\}$ and the new degree is $d/2$. Replacing $\alpha$ by
$\alpha^2$ preserves $d\log H$, reciprocity and the proportion
$\rho=k/d$ of exterior conjugates. Repeat until $[\mathbb Q(\alpha^2):\mathbb Q]=d$.
Put $P_j(Z)=\prod_i(1-\alpha_i^jZ)$ and consider
\[
 f(w)=\sqrt{P_4(1/w)/P_2(1/w)}=\sum_{j\ge0}a_j w^{-j},\qquad a_0=1 .
\]
The operation $P_j\mapsto P_{2j}$ on coefficients is polynomial over
$\mathbb Z$ by the identity $P_j(X)P_j(-X)=P_{2j}(X^2)$, and each
component is its input squared plus twice an integer polynomial.
Thus $P_2\equiv P_1\pmod 2$ implies $P_4\equiv P_2\pmod4$.
Since $(1+2v)^2=1+4(v+v^2)$, recursion gives $a_j\in\mathbb Z$.
The distinct values in each powered list form a single Galois orbit. The two orbits are disjoint by their distinct houses, as
$H>1$ by Kronecker. Full square degree gives simple roots of $P_2$,
so the germ is irrational.

Use the cylinder
\[
 (x,y)=(d\log|w|,d\arg w),\qquad y\bmod 2\pi d.
\]
For each exterior conjugate $z$ and $j=2,4$, join $z^j$ to
$1/\overline z^j$ along the radial slit $|x|\le j d\log|z|$
at their common angle. There are $k$ slits of each kind with
multiplicities allowed. At $x=0$ list the on-circle powered conjugates
in cyclic order with multiplicities. Their number is
$N=2(d-2k)$. If $N>0$, join them pairwise along alternating arcs,
using either of the two matchings. Indeed $f^2$ is a quotient of products of linear factors in $w$ of equal degree. Pair their zeros and poles as prescribed: each pair has even total order, so its square root is single-valued off the joining cut, also for coincident endpoints. Multiplying these branches works even when cuts intersect. The resulting germ near zero is
$s\sum_{j\ge0}a_j w^j$, $s\in\{1,-1\}$, by reciprocity.
For a resulting compact set $K$ in the $w$-plane put
\[
 \mathcal I(\mu)=\iint\log\frac{|z-w|}{\sqrt{|zw|}}\,d\mu(z)d\mu(w).
\]

\begin{lemma}\label{hs:rec:two}
For each of these choices of $K$, some probability measure on $K$
satisfies $\mathcal I(\mu)\ge0$.
\end{lemma}
\begin{proof}
The moments $m_j=\int_{\partial V}w^jf(w)\,dw/(2\pi i w)$ for
a small piecewise smooth neighbourhood $V$ of $K$ are $a_j$ for
$j>0$, $(1-s)a_0$ for $j=0$ and $-s a_{-j}$ for $j<0$.
Here one subtracts the small circle integral from the large circle
integral, with boundary components of holes included. In particular
$m_{-j}=-s m_j$.

The contiguous principal determinants
$\det(m_{i-j})_{0\le i,j<n}$ are nonzero for arbitrarily large $n$.
Take a nonsingular size $r$, starting with the empty matrix. If size $r+1$ is nonsingular we are done with this step.
For $B(X^i,X^j)=m_{i-j}$ let $Q$ be monic of degree $r$ with
$B(Q,X^j)=0$ for $0\le j<r$. If size $r+1$ is singular, then
$B(Q,X^r)=0$ as well. The kernel is one-dimensional by the minor of size $r$ and is invariant under
coefficient reversal (reversal conjugates the matrix to its transpose, equal to $-s$ times the matrix), so $Q(0)\ne0$ and $Q^*=\pm Q$. Let $h\ge1$
be the first index with $B(Q,X^{r+h})\ne0$. It exists since otherwise
the $a_j$ eventually satisfy a nontrivial linear recurrence. Reversal
gives the corresponding nonzero pairing at $-h$, with zeros strictly
between $-h$ and $r+h$. In degrees below $r+2h$ take the basis
\[
 X^h,\ldots,X^{h+r-1},\quad Q,XQ,\ldots,X^{2h-1}Q.
\]
This is a basis by the nonzero constant and leading coefficients of $Q$.
Its two groups are orthogonal. In the last block of the Gram matrix,
entries at distances below $h$ vanish and those at distance $h$ are
nonzero. Splitting this block into halves gives invertible triangular
off-diagonal blocks. Thus size $r+2h$ is nonsingular.

Expand the determinant as the integral of a Vandermonde in $w_i$
and one in $w_i^{-1}$ divided by $n!$. Its absolute value is at
least one for the above subsequence, so on the contour there are
$n$ points with
\[
 \sum_{i\ne j}\log\frac{|w_i-w_j|}{\sqrt{|w_iw_j|}}\ge
 -n\log\left(1+\int_{\partial V}|f(w)\,dw/(2\pi w)|\right).
\]
Shrink the neighbourhoods to $K$ and choose $n$ so large at each
stage that the right side is $o(n^2)$. Pass to a weak limit of the
empirical measures, truncating the kernel below at $-R$ first.
The diagonal then costs $R/n$, and letting $R\to\infty$ proves the claim.
\end{proof}

\subsection{A variational inequality on the cylinder}
Write
\[
 \hsavg{u}=\frac1{2\pi}\int_0^{2\pi d}u(0,y)\,dy,\quad
 \mathcal D(u,v)=\frac1{2\pi}\int\nabla u\cdot\nabla v\,dx\,dy,\quad
 \mathcal J(u)=\hsavg{u}+\tfrac14\mathcal D(u,u).
\]
We abbreviate $\mathcal D(u,u)$ by $\mathcal D(u)$. These quantities are not divided by $d$.
For any bounded finite-energy function with Sobolev trace
$u\ge |x|$ on all designated cuts,
\begin{equation}\label{hs:rec:test}
           0\le \mathcal J(u)/d .
\end{equation}
Indeed, take a probability $\mu$ supported on the cuts, initially with smooth line densities, and $\nu$
uniform on $x=0$. The cylindrical kernel
$L(z,w)=d\log(|z-w|/\sqrt{|zw|})$ has potential $|x|/2$
against $\nu$ and distributional Laplacian $2\pi d\delta_w$.
For $V=(L/d)*(\mu-\nu)$, integration by parts gives $\int u\,d(\mu-\nu)=-\mathcal D(u,V)$. Expanding the energy about $\nu$ and completing the square gives
\[
 d\mathcal I(\mu)=\int|x|\,d\mu-d\mathcal D(V)
 \le \hsavg{u}/d-\mathcal D(u,V)-d\mathcal D(V)\le \mathcal J(u)/d .
\]
The potential $V$ has exponentially decaying gradients at the two
ends, so there are no boundary terms there.
Every finite-energy probability on the cuts is approximable in energy
by such measures. First restrict to closed subsegments away from all
vertices and renormalize, which converges by integrability. Then smooth
along each segment. For the singular part $\log|s-t|$ the averaged
kernel at scale $\epsilon$ is bounded below by
$\log|s-t|-O(1)$, by separating $|s-t|\ge4\epsilon$ and its complement
and rescaling in the latter. Dominated convergence applies.
Lemma~\ref{hs:rec:two} now gives \eqref{hs:rec:test}.

\subsection{Trial functions for a radial slit}
We use two boundary conditions, denoted by $o$ and $c$.
In the open case $o$ only the radial slits are prescribed. In the
closed case $c$ we additionally require $u=0$ on $x=0$.
For $t,h>0$ put $a=h/(2t)$ and define
\[
\begin{array}{c|cc}
 & o & c\\\hline
 s &\sinh a&\cosh a\\
 F(z)&\sinh z&\cosh z\\
 W(x)&\cosh(x/(2t))&\sinh(x/(2t))\quad(x\ge0)
\end{array}
\]
On a cylinder of circumference $2\pi t$ with a central slit
$|x|\le h$ at $y=0$, set
\[
 G=2t\left|\Re\operatorname{arccosh}\left(F((x+iy)/(2t))/s\right)\right|,
 \quad u_{t,h}=|x|-G,\qquad
 A_{t,h}(x)=2t\operatorname{arsinh}(W(|x|)/s).
\]
The function $|\Re\operatorname{arccosh} z|$ is harmonic off $[-1,1]$
and zero there. This shows that $G$ is harmonic outside the prescribed
cuts, zero on them and even in $x$. At $|x|\to\infty$,
$G=|x|-2t\log s+O(e^{-|x|/t})$. For fixed $x$, the maximum
of $G$ occurs on $y=\pm\pi t$ and equals $A_{t,h}$.
Indeed the images of constant $x$ lie on a centred ellipse with
its imaginary semiaxis $W(|x|)/s$ and its real semiaxis
$|F(|x|/(2t))|/s$. The confocal ellipse of the indicated maximum
has the same imaginary semiaxis and a larger real semiaxis.
The difference of the squared real semiaxes is $1+1/s^2$ in case $o$
and $1-1/s^2$ in case $c$.

On this cylinder,
\begin{equation}\label{hs:rec:exact}
 \mathcal J(u_{t,h})=t^2\log s,\qquad
 \mathcal J(u_{t,h}+v)=\mathcal J(u_{t,h})+\mathcal D(v)/4
\end{equation}
when $v$ vanishes on the prescribed cuts. The second identity follows
from the Euler equation $\Delta u_{t,h}=2\delta_{x=0}-\Delta G$.
For the first identity Green's formula for $G,|x|$ on $|x|<R$
gives $\int |x|\Delta G/(2\pi)=4t^2\log s+2\hsavg{G}$ in the limit.
Insert this into the energy of $u_{t,h}$, using $u_{t,h}=|x|$ on
the support of $\Delta G$. The cut tips have the usual square-root
singularities and the gradients have finite local squared integral,
so these identities follow also by deleting shrinking disks.

Take a reference pair $t_0,h_0$ for the same boundary condition.
Write $A_0=A_{t_0,h_0}$ and $b=|x|-A_0(x)$. The cost of this
angle-independent function per unit of circumference divided by $2\pi$ is
\[
 B_0=\mathcal J(b)/d=t_0(2\log s_0-a_0\eta_0),\quad
 \eta_0=\begin{cases}\coth a_0 & o,\\ \tanh a_0 & c.\end{cases}
\]
To check the formula, integrate $(1-A_0')^2$ on the positive half-line
by writing it as $2(1-A_0')-(1-(A_0')^2)$. The second term has
integral $2t_0a_0\eta_0$ by the substitution $u=\tanh(x/(2t_0))$.
The function $A_0$ is convex, hence
$\hsavg{v}+\mathcal D(b,v)/2=\int v\,\Delta A_0/(4\pi)\ge0$
for every nonnegative bounded finite-energy $v$.

For an individual slit of half-height at most $h$, employ the strip
$|y|\le\pi t$ around it, taking $t<d$. Set $A=A_{t,h}$,
$r=A_0/A$ with the limiting value at zero in case $c$, and put
\[
 u_i=|x|-rG=b+v_i,\qquad v_i=r(A-G)\ge0 .
\]
The correction $v_i$ is zero on the two sides. Extend it by zero to the
large cylinder. The resulting $b+v_i$ equals $|x|$ on the slit and
never exceeds $|x|$. In case $c$ its trace is zero at $x=0$.
Within the strip its cost is at most
\begin{equation}\label{hs:rec:price}
 J_{t,h}=t^2\log s+\frac{t}{2}\int_0^\infty
 \left(A_0'-\frac{A'}{A}A_0\right)^2dx .
\end{equation}
In fact, identifying the two sides, use \eqref{hs:rec:exact} with
$v=(1-r)G$. Harmonicity and the zero boundary values of $G$ give
$\mathcal D((1-r)G)=\int G^2|\nabla r|^2/(2\pi)$.
The end terms vanish since $1-r=O(1/|x|)$ and $G=O(|x|)$.
Now bound $G\le A$.

Take $u=b+\max_i v_i$ over all the slits. The energy of the maximum
of nonnegative corrections is bounded by the sum of their energies.
The same is true of the linear terms by positivity of $\Delta A_0$. A strip therefore adds at most $J_{t,h}-tB_0$ to the cost $dB_0$ of $b$.
Thus for $d\log H\le B$, choosing parameters $t_2,t_4$ with
$t_2+t_4=2$,
\begin{equation}\label{hs:rec:bound}
 \mathcal J(u)/d\le (1-2\rho)B_0+2\rho J_*,\qquad
 J_*=(J_{t_2,2B}+J_{t_4,4B})/2.
\end{equation}
In case $o$ the trace of $u$ on $x=0$ is at least $-c_0=-A_0(0)$.
With no on-circle roots $\rho=1/2$. The first row of the table
below gives a contradiction to \eqref{hs:rec:test} at $B=0.5681$.

\subsection{Complementary matchings on the circle}
Suppose now $N>0$. We compare the two systems of circular cuts.
Set $\tau=N/d=2-4\rho$. Work temporarily on $|x|<R$ with free end
conditions, taking $R>4B$. Use the enlarged slits of half-heights
$2B$ and $4B$. Let $v$ minimize $\mathcal J$ with closed conditions, including
$v=|x|$ on all slits. Write $L_v(g)=\hsavg{g}+\mathcal D(v,g)/2$ for the
first variation. The constrained minimizer exists by the direct method
and the trace Poincar\'e inequality. The trace on $x=0$ is fixed.
Clipping below at zero and above at $|x|$ shows $0\le v\le |x|$.
For the upper clipping use
$\mathcal D(|x|,(v-|x|)_+)\ge0$, by integration in $x$ and nonnegativity
of the end traces. If $g$ vanishes on the radial slits, then
$L_v(g)$ depends only on its trace at zero and
\begin{equation}\label{hs:rec:lv}
             0\le L_v(g)\le\hsavg{g}
       \qquad\text{when }g(0,\cdot)\ge0 .
\end{equation}
Indeed, by stationarity one may replace $g$ by
$g(1-|x|/\epsilon)_+$. In the derivative term the part with
$\nabla g$ is $o(1)$ by absolute continuity of the integral.
The other part is
\[
 -\frac1{4\pi\epsilon}\int
 [v(\epsilon,y)+v(-\epsilon,y)]g(0,y)\,dy+o(1),
\]
by the fundamental theorem along almost all radial lines. Replacing
$g(x,y)$ by $g(0,y)$ costs $o(1)$ by Cauchy--Schwarz and
$\int_{|x|<\epsilon}|g(x,y)-g(0,y)|^2\le
\epsilon^2\int_{|x|<\epsilon}|\partial_xg|^2$. The bounds on $v$
prove \eqref{hs:rec:lv}.

Let $u$ minimize $\mathcal J$ with open conditions and the trace barrier
$u(0,\cdot)\ge-c_0$. Existence follows as before since there is a
radial slit of positive length. In terms of $\delta=v-u$ this
minimizes $\mathcal D(\delta)/4-L_v(\delta)$ under $\delta=0$ on the
radial slits and $\delta(0,\cdot)\le c_0$. By \eqref{hs:rec:lv}, truncation to
$[0,c_0]$ cannot increase the functional. Thus $0\le\delta\le c_0$
throughout. For every bounded nonnegative finite-energy $g$ vanishing
on the radial slits,
\begin{equation}\label{hs:rec:lu}
                   0\le L_u(g)\le L_v(g) .
\end{equation}
The first inequality is the upward variation. For the other, take
an increasing Lipschitz cutoff $\chi_\epsilon(\delta)$ which is zero
up to $c_0-2\epsilon$ and one above $c_0-\epsilon$.
Both variations are admissible on $g(1-\chi_\epsilon)$ for sufficiently
small amplitudes. Thus $L_u(g)=L_u(g\chi_\epsilon)$.
But $\mathcal D(\delta,g\chi_\epsilon)\ge-o(1)$ since
$g\chi_\epsilon'|\nabla\delta|^2\ge0$ and $\nabla\delta=0$ almost
everywhere on $\{\delta=c_0\}$. This proves \eqref{hs:rec:lu} from
$L_u=L_v-\mathcal D(\delta,\cdot)/2$ and \eqref{hs:rec:lv}.

For either sign choose finite-energy functions $0\le p_\pm\le1$ with trace zero on the
arcs used in the corresponding matching. At zero put
$p=p_++p_-$, so $p\le1$ and $p^2=p_+^2+p_-^2$ there.
The functions $w_\pm=v-p_\pm\delta$ satisfy the matching conditions.
Expansion for either $q=p_\pm$ gives
\[
 \mathcal J(v-q\delta)=\mathcal J(v)-L_v((q-q^2/2)\delta)
 -\tfrac12L_u(q^2\delta)+\frac1{8\pi}\int\delta^2|\nabla q|^2.
\]
Here $\mathcal D(q\delta)=\mathcal D(\delta,q^2\delta)+\int\delta^2|\nabla q|^2/(2\pi)$.
Subtract $\mathcal J(v)+\mathcal J(u)$ from the sum and use \eqref{hs:rec:lu} on the
term $L_u((1-p^2)\delta)/2$ (any nonnegative bounded extension
with this trace and zero on the radial slits suffices). This gives
\begin{equation}\label{hs:rec:switch}
 \mathcal J(w_+)+\mathcal J(w_-)\le\mathcal J(v)+\mathcal J(u)+c_0\hsavg{1-p}
          +\tfrac14 c_0^2(\mathcal D(p_+)+\mathcal D(p_-)).
\end{equation}
Stationarity on tests of zero trace at both kinds of cut ensures that
only the stated traces enter the linear terms.

On each free arc choose the trace of the corresponding $p_\pm$ to
be $1-(1-z/T)_+^2$ where $z$ is distance to the closer endpoint.
Its opposite trace is zero. Then $\hsavg{1-p}\le NT/(3\pi)$.
Take the bounded harmonic extensions into the two half-cylinders.
For a trace $q(y)$ and its extension the full energy is
\[
 \mathcal D(q)=\frac1{2\pi^2}\int_{\mathbb R}\int_0^{2\pi d}
       \frac{|q(y+z)-q(y)|^2}{z^2}\,dy\,dz,
\]
as follows by Fourier series using $\int_{\mathbb R}(1-\cos z)z^{-2}dz=\pi$.
Nonnegative functions with disjoint supports have subadditive
energy by this formula. Thus the sum of the energies for the two
signs is at most the sum of the individual line energies of the
arc functions, extended by zero to the line. This also follows
pointwise by decomposing each periodic trace into all its translates
of the individual arcs and then unfolding the $y$ integral.

For an arc of length $l$ the line energy equals
$-\pi^{-2}\iint q'(x)q'(y)\log(|x-y|/T)\,dx\,dy$, by integration
by parts (or smoothing the piecewise Lipschitz functions first).
The increasing and decreasing parts of $q$ have derivative magnitudes,
in units of $T$, given by $2(1-u)$ on
$0\le u\le \min(1,l/(2T))$. Each self-term before the prefactor is
bounded above by
\[
  -4\int_0^1\int_0^1(1-u)(1-v)\log|u-v|\,du\,dv=7/4,
\]
since the integrand is nonnegative. Each cross term is at most
$\log(1+l/T)$ by the bound on distance and total variation one
on each side. Summing by concavity of the logarithm gives
\[
 (\mathcal D(p_+)+\mathcal D(p_-))/d\le
 \frac{2\tau}{\pi^2}\left(\frac74+\log\left(1+\frac{2\pi}{T\tau}\right)\right).
\]

All estimates pass to the full cylinder. Indeed the finite minimizers
are bounded above in cost by restriction of the trial functions from
\eqref{hs:rec:bound}. The traces of $w_\pm$ at zero lie between $-c_0$ and
zero, hence their energies are uniformly bounded by \eqref{hs:rec:switch}.
Weak local compactness in $H^1$ and lower semicontinuity along $R\to\infty$
give admissible limits, with the same upper bound for the sum.
If necessary clip the limits above $4B$ and below $-c_0$, keeping
the traces and reducing energy. Apply \eqref{hs:rec:test} to each limit.

Denote the two reference costs in \eqref{hs:rec:bound} by $V_0,W_0$ (open
and closed), and the corresponding $J_*$ by $U,V$. With $T=3c_0/(2\pi)$,
the result of the comparison is
\begin{equation}\label{hs:rec:final}
 0\le F+\tau\left[\frac{V_0+W_0-F}{2}
        +\frac{c_0^2}{2\pi^2}\left(\frac{11}4+\log\left(1+\frac{2\pi}{T\tau}\right)\right)\right],
 \qquad F=U+V.
\end{equation}

\subsection{A bound on the number of points on the circle}
The star joining zero to every powered conjugate has capacity at least
one by the integral-germ lemma of Chapter~\ref{ch:II} applied to $f$. For a star
with $n$ logarithmic lengths $a_i$, recall the dual bound
\begin{equation}\label{hs:rec:input}
 \log\operatorname{cap}K\le\sup_{q_i>0,\ \sum q_i=1}
 \left(\sum q_i a_i-\Phi(q)\right),\quad
 \Phi(q)=\int_0^\infty\log\frac{x}{\sum_i\tanh(q_ix)}\frac{dx}{x^2}.
\end{equation}

By merging each reflected pair and enlarging to $d\log H\le B$,
the log lengths may be taken to be $4B/d,2B/d,0$, with counts
$k,k,N$ and $n=2(d-k)$. Coincidences can be retained since one
may move redundant rays to unused angles while enlarging the union.

We strengthen the uniform tangent in \eqref{hs:rec:input}. Put
$\lambda=\pi^2/8-1/2$. For any positive probability vector $q$ and
$z_i=nq_i-1$,
\[
 \Phi(q)\ge\frac{\log4}{n}+\frac1{n^2}\sum_i
 \left(\lambda z_i^2+2(1-\lambda)
             ((1+z_i)\log(1+z_i)-z_i)\right).
\]

At the uniform vector $\Phi=(\log4)/n$ by scaling the integral for
$F(1,1)$ in the symmetric house proof. The first variation vanishes
by symmetry. For the Hessian,
discard the nonnegative square from differentiating the logarithm and
use $\sum_i\tanh(q_ix)\le n\tanh(x/n)$. The coefficient of the
square of a variation in coordinate $i$ is at least, for $r=nq_i$,
\[
 \frac2r\int_0^\infty\tanh y\,\operatorname{sech}^2y\,\coth(y/r)\,dy
 \ \ge\ 2\lambda+2(1-\lambda)/r .
\]
The last step is the tangent at $r=1$ since $r\mapsto\coth(y/r)$
is convex by $(y/r)\coth(y/r)\ge1$. The integral inside the prefactor equals one at $r=1$; its slope there, by $t=\tanh y$ and the power series for $\operatorname{artanh}$, is $\int_0^1(1-t^2)\operatorname{artanh}(t)\,dt/t=\lambda$.
Differentiation is valid by exponential decay at infinity and Taylor
expansion at zero on compact subsets of the positive simplex.
Integrate along a segment from the uniform vector.

For any $v$ bound the conjugate of this scalar expression by
$G(v)=\lambda v^2/4+(1-\lambda)(2e^{v/2}-2-v)$, by separate
maximization. Taking $v_i=n a_i-\ell$, using $\sum z_i=0$ and multiplying
\eqref{hs:rec:input} by $n$, we obtain for $w=2-2\rho$ and any $\ell$,
\begin{equation}\label{hs:rec:starfinal}
 0\le 6B\rho+
 \frac{\rho G(4Bw-\ell)+\rho G(2Bw-\ell)+\tau G(-\ell)}{w}-\log4 .
\end{equation}

\subsection{Interval bounds and conclusion}
The table records input values and upper bounds from \eqref{hs:rec:price}.
The reference data $V_0,W_0$ are the baseline costs $B_0$
in the last two rows.
\[
\begin{array}{c|c|rrrr|c}
 B&\text{condition}&t_0&h_0&t_2&t_4&J_*<\\\hline
 .5681&o&1.037&1.815&.875&1.125&-.00165\\
 .450&o&.96&1.34&.895&1.105&-.29159\\
 .450&c&1.13&1.505&.707&1.293&.23792
\end{array}
\]
The first row rules out $d\log H\le .5681$ if $N=0$. For $N>0$, $B=.450$ and $\ell=1.33$, the right side of
\eqref{hs:rec:starfinal} is increasing on $0\le\rho\le.485$
and less than $-.000412$ at the upper endpoint. Thus $\rho>.485$
and $\tau<.060$. In \eqref{hs:rec:final} insert the actual interval
upper bounds for $U,V$. This substitution is allowed because
the coefficient of their sum is $1-\tau/2>0$. The resulting
right side is increasing on $0<\tau\le .060$ and is less than
$-.00156$ at $.060$, a contradiction. This proves Theorem~\ref{hs:rec:main}.

Here are the details of the interval calculation. The certificate \texttt{cylinder.py} runs with
Python 3 and \texttt{mpmath.iv} (tested with version 1.3.0, precision 25
decimal digits). For $Q=A_0'-A'A_0/A$ it uses
$Q'=A_0''-A'' A_0/A-A'Q/A$. On a cell of width $b$ with midpoint
value bounded in absolute value by $v$ and $|Q'|\le M$,
the integral of $Q^2$ is at most
$b(v^2+vMb/2+M^2b^2/12)$. The grid is $x_i=32(i/2600)^2$.
On the first cell $|Q|\le3$. In the closed case
$A\ge x/s$, $A_0\le x$, $0\le A',A_0'\le1$ and $s<2$.
In the open case the displayed parameters give $A(0)>1$,
$A_0(0)<3$ and $A'\le x/(2t)$.

For the tail let $k=-2t\log s$, $|k|<2$. For $x\ge32$,
$A=x+k+O(e^{-x/t})$ and $A'=1+O(e^{-x/t})$ with both constants
at most $20$. Indeed, putting $E=e^{-x/t}$ the first error equals
\[
 2t\log\frac{1\pm E+\sqrt{(1\pm E)^2+4s^2E}}2
\]
and $A'=(1\mp E)/\sqrt{(1\pm E)^2+4s^2E}$. Use $s<2$,
$t\le1.30$ and $E<3\cdot10^{-11}$. It follows that
$|A_0'A-A'A_0|\le|k-k_0|+10^{-6}$ and $A\ge x+k-10^{-6}$,
giving the final elementary integral in the code.
The derivative of the right side of \eqref{hs:rec:starfinal} is checked
on 485 intervals of width $.001$ with lower bound $.7$.
For \eqref{hs:rec:final} differentiate
$\tau\log(1+a/\tau)$ using
$\log(1+a/\tau)-a/(\tau+a)\ge\log(1+a/.060)-1$.
The resulting derivative lower bound exceeds $.645$.

\subsection{Two refinements away from the circle}
\begin{theorem}[Variable lengths; computer-assisted]\label{hs:rec:mom}
Under the no-circle hypothesis of Theorem~\ref{hs:rec:main},
\[
 \begin{split}
  d\log H\le .5775&\quad\Longrightarrow\quad
     \log M(\alpha)>.2815>\log\theta_0,\\
 m_2(\alpha)&=\left(d\sum_i\log^2|\alpha_i|\right)^{1/2}>.540 .
 \end{split}
\]

In particular, if $M(\alpha)\le\theta_0$, then $d\log H>.5775$.
\end{theorem}
\begin{proof}
The normalized house, $\log M$ and $m_2$ are invariant under the full squaring descent used above.
Use open conditions with fixed $t_0=1.037$, $h_0=1.83$, so
$B_0<-1.29$, $c_0<1.83$, and
$c_0-k_0<1.84$ with $k_0=-2t_0\log s_0$.
Put $y_i=d\log|\alpha_i|$ for each exterior conjugate, so there
are $d/2$ positive entries. For a single entry $y$ and an upper
endpoint $z\ge y$, a bound for the cost of the corresponding pair
of slits is
\[
 K=(2-t_2-t_4)B_0+J_{t_2,2z}+J_{t_4,4z}.
\]
This allocates exactly $2B_0$ of baseline per pair. The maximum
construction proves $0\le \mathcal J(u)\le\sum_i K_i$. In particular the
strip widths may now be chosen independently for every cell of a
partition of the range of $y$.

For the first assertion fix $t_2=.875,t_4=1.125$.
The interval verification \texttt{small\_measure.py} on 19 cells
$[l,z]$ covering $[0,.5775]$ gives $K<3(l-.563)$.
Hence $0<\sum_i(y_i-.563)=d(\log M(\alpha)-.2815)$.
The comparison with $\theta_0$ follows by substitution of the lower
Taylor bound $\sum_{k=0}^4(.2815)^k/k!$ into its cubic.

For the second assertion suppose $m_2\le .54$, so
$y_i\le .54\sqrt{d/2}$. The script \texttt{cylinder\_moment.py}
tests 66 cells $[l,z]$ covering $[0,6]$, now allowing both widths
to vary with the cell. It verifies
\[
 t_2,t_4<\max\{2,2(l/.54)^2\}\le d,\qquad
 K<4.1(l^2-.54^2).
\]
For $y\ge6$ we prove the same estimate directly.
For half-height $h=2y$ or $4y$, hence $h<\pi d$, use the plane with
coordinates $(x,Y)$ centred at the corresponding angular location.
Take the positive correction
\[
 v_0=|x|-|\Re\sqrt{(x+iY)^2-h^2}|,\qquad
 v_1=c_0\min\{1,(2-|x|/h)_+\}(1-|Y|/h)_+ .
\]
Here $v_0\ge0$ follows by squaring, and it equals $|x|$ on the slit.
Restrict to $|Y|\le\pi d$ and identify the equal side values.
Thus $b+v_0+v_1\ge |x|$ there on the slit, since $b\ge-c_0$.
For this application dominance on the cuts suffices.

On the plane, the one-sided normal derivatives give
\[
 \Delta v_0=2\left(1-\frac{|Y|}{\sqrt{Y^2+h^2}}\right)\delta_{x=0}
     -\frac{2|x|\mathbf1_{|x|<h}}{\sqrt{h^2-x^2}}\,\delta_{Y=0},
\]
where the second density is understood as zero outside the slit.
Indeed on $x=0$ the absolute real part of the square root has inward
slope $|Y|/\sqrt{Y^2+h^2}$, while on the slit the normal slope is
$|x|/\sqrt{h^2-x^2}$. The tip singularities are integrable. Since
$v_0(0,Y)=0$ and $v_0=O(1/|x+iY|)$ at infinity, pairing with $-v_0$ gives
\[
 \mathcal D(v_0)=\frac1{\pi}\int_{-h}^h\frac{x^2}{\sqrt{h^2-x^2}}\,dx=h^2/2 .
\]
Moreover $\int_{\mathbb R} v_0(x,Y)\,dY\le 2h|x|$.
The integral vanishes at $x=0$ and its right derivative there is
$\int_{\mathbb R}(1-|Y|/\sqrt{Y^2+h^2})\,dY=2h$ (the square-root expansion gives an integrable $O_h(Y^{-2})$ derivative bound at infinity for bounded $x$). Integrating the Laplacian in $Y$ gives a nonpositive second derivative for $x>0$.
Therefore
\[
 \hsavg{v_0}+\mathcal D(b,v_0)/2\le
 \frac h\pi\int_0^\infty x A_0''(x)\,dx
 =\frac h\pi(c_0-k_0)<.59h.
\]
The corresponding linear cost of $v_1$ is at most
$c_0 h/(2\pi)<.292h$ by $\int_{\mathbb R} A_0''=2$,
and $\mathcal D(v_1)=10c_0^2/(3\pi)$. All plane bounds carry over upon
restriction since the linear cost has nonnegative density.
Cauchy--Schwarz for the cross term now gives
\[
 \mathcal J(b+v_0+v_1)-\mathcal J(b)\le h^2/8+1.55h+.9 .
\]
The maximum argument therefore charges at most
$2.5y^2+9.3y+1.8+2B_0<4.1(y^2-.54^2)$
per pair for $y\ge6$. Summing all charges contradicts
$2\sum_i y_i^2/d=m_2^2\le .54^2$.

For the first refinement the preceding quadrature is used with
3000 cells, now with $|k|<8$. For the second, use 1200 cells
up to $X=32\max(t,1.1)$ for each strip, with
$.7\le t\le8$, $s<3$, $A(0)>1$ and $|k|<20$.
The reference parameter $t_0$ is at most $1.1$. The same midpoint
bounds apply with $X$ in place of $32$. In the tail one can use
$|A-x-k|,|A'-1|\le200e^{-x/t}$ from the displayed formulas,
and likewise for $A_0$. Since $X\le256$ and $X/t,X/t_0\ge32$,
the error in $A_0'A-A'A_0$ is below $10^{-6}$ also here.
\end{proof}

\subsection{Restrictions from reduction modulo two}
For a monic irreducible reciprocal noncyclotomic $P\in\mathbb Z[X]$
write $B(P)=(\deg P)\log H(P)$, $P_2(X)=\prod(1-\alpha_i^2X)$
and let $D(P)\in\mathbb F_2[X]$ be the product of those monic
irreducible factors of $\overline P$ having odd multiplicity.
Assume $P(X)\ne P(-X)$ and likewise for $Q$ in part 3, by squaring descent.

\begin{proposition}\label{hs:rec:parity}
Let $L=\log 4$.
\begin{enumerate}
\item If $D(P)=1$, then $B(P)\ge L$. If
$P_2\equiv P(\pm X)\pmod4$ for either choice of sign, then
$B(P)\ge L/\sqrt{5/2}$.
\item Suppose the roots of $D(P)$ are a union of complete sets of
elements of given odd orders in $\overline{\mathbb F}_2^\times$.
Writing $d=\deg P$ and $e=\deg D(P)$, one has
\[
                  B(P)\ge \frac{L}{\sqrt{1+2e/d}}
                           \ge\frac{L}{\sqrt3}>\log 2 .
\]
In particular such a polynomial cannot minimize the ordinary house
among nonzero noncyclotomic algebraic integers of its degree. This
conclusion also applies if the condition holds after squaring descent.
\item If $B(P),B(Q)\le\log 2$, $\deg P=\deg Q$ and
$D(P)=D(Q)$, then $Q(X)=P(X)$ or $P(-X)$.
For degrees in any one dyadic interval $[m,2m]$ the same assertion
holds with $B(P),B(Q)<4L/9=0.61613\ldots$.
\end{enumerate}
\end{proposition}

\begin{proof}

By Chapter~\ref{ch:II} an irrational integral germ at infinity continuing off
a star of $n$ rays with nonnegative logarithmic lengths $a_i$ forces
$n\sum a_i^2\ge L^2$. Join each inverse root to zero.
For a polynomial $R$ with constant coefficient one write
$G_R(X)=R(-X)/R(X)$. If $\overline R$ is a square then every
odd coefficient is even and $G_R\equiv1\pmod4$. Thus
$\sqrt{G_R(1/w)}$ has integral coefficients. Apply this first to
$R=P$, for which the germ is irrational by irreducibility and the
non-even hypothesis. Each of the two layers has $k$ exterior roots
and $d-2k$ roots on the unit circle. Merging reflected pairs gives
$n=2(d-k)$ and $\sum a_i^2\le2k(B(P)/d)^2$. Hence
$L^2\le4k(d-k)B(P)^2/d^2\le B(P)^2$.
For the second congruence in part 1 use instead the square root
of $P_2/P(\pm X)$ at $1/w$. The powered and signed orbits are
disjoint by their houses. The factor 2 in the sum of squares is
replaced by 5, as claimed.

For part 2 choose the product $Q$ of the cyclotomic polynomials of
the indicated orders, normalizing the constant term to one.
Odd orders ensure separability of $X^r-1$ modulo two for each order
$r$. Induction on divisors shows $\overline Q=D(P)$.
Now $\overline{PQ}$ is a square. The same germ for $R=PQ$ is
irrational because the simple noncyclotomic poles cannot cancel.
The new layers add $2e$ unit rays, so
\[
 L^2\le4k(d-k+e)B(P)^2/d^2\le(1+2e/d)B(P)^2.
\]
Compare with the Eisenstein polynomial $X^d-2$.

For part 3 exclude the two stated coincidences. Again take $R=PQ$.
The four noncyclotomic orbits are disjoint, $\overline{PQ}$ is
a square and the germ is irrational. Put $e=\deg Q$, assume
$d\le e$, and let $k,l$ be the two exterior counts. With
$B=\max(B(P),B(Q))$ we obtain
\[
 L^2\le4(d+e-k-l)(k/d^2+l/e^2)B^2.
\]
If $d=e$ the factor is at most 4. Equality at $B=\log2$ is
impossible since equality throughout would require an algebraic
unit of modulus $2^{1/d}$, contradicting that
$(\alpha\overline\alpha)^d$ is a unit. For $r=e/d\in[1,2]$
write $x=k/d$, $y=l/e$. The factor is
$4(1+r-x-ry)(x+y/r)$. This increases in $x$ on $[0,1/2]$
since $y\le1/2$ and $r\ge1$. At $x=1/2$ its unconstrained
maximum in $y$ is $(1+(r+r^{-1})/2)^2\le81/16$.
This proves the last assertion.
\end{proof}

For part 2 it suffices that $-1,2$ generate $(\mathbb Z/r\mathbb Z)^\times$
at each order $r$ present: the roots of $D(P)$ are stable under inversion and squaring.

%% file: chapters/IV.tex
\section{Simultaneous completion}
The dimension estimates of Chapter~\ref{ch:I} concern the support of a polynomial.
Here the question is whether multiplication by a factor of measure one
can bound the sum of its absolute coefficients, independently of all degrees.

For a nonzero Laurent polynomial $P$ with integer coefficients, in any finite
number of variables, let $L(P)=\sum |P_\alpha|$ and
$M(P)=\exp\int\log|P|$ with Haar probability measure on the torus.
For a tuple of $s\ge2$ nonzero such polynomials put
\[
  {\mathcal{H}}(\mathbf P)=\exp\int\log\left(\sum_{i=1}^s|P_i|^2\right)^{1/2}.
\]
Coprime means that there is no nonunit common divisor in the Laurent
ring over ${\mathbb{Q}}$. In particular, we allow an arbitrary common integer content.
A completion is a multiple by an integer Laurent polynomial of measure one.
In one variable its multiplier is a product of cyclotomic polynomials up
to a signed monomial.

\begin{theorem}[Joint completion]\label{completion:main}
For every $T\ge1$ and fixed $s\ge2$ there is $K=K(T,s)$
with the following property. For every coprime tuple with ${\mathcal{H}}(\mathbf P)\le T$
there is one multiplier $C$ such that
\[
  \boxed{ \qquad M(C)=1,\qquad \sum_{i=1}^s L(CP_i)\le K. \qquad }
\]
The bound is independent of every degree, the exponents and the dimension.
Conversely a multiplier as displayed gives ${\mathcal{H}}(\mathbf P)\le K$.
\end{theorem}

Write $P^*(X)=P(X^{-1})$ in the Laurent ring; in one variable we also use the ordinary reversal $X^{\deg P}P^*(X)$, an associate. For $r\ge1$ write ${\mathcal{S}}_r$ for the set of
$M(P)$ of integer Laurent polynomials of Newton dimension at least $r$
such that $\gcd(P,P^*)=1$. The Newton dimension is the affine dimension
of the support. Write ${\mathcal{I}}_r$ for its subset represented by primitive
irreducible nonreciprocal polynomials of Newton dimension at least $r$.
All numbers of variables are allowed. A prime denotes the set of real
accumulation points.
\begin{theorem}[Nonreciprocal spectra]\label{completion:spectra}
Every $P$ as in ${\mathcal{S}}_1$ with $M(P)\le T$ has a completion of length
bounded solely in terms of $T$. Both ${\mathcal{S}}_r$ and ${\mathcal{I}}_r$ are closed,
and
\[
       {\mathcal{S}}_r'\subseteq{\mathcal{S}}_{r+1},\qquad {\mathcal{I}}_r'\subseteq{\mathcal{I}}_{r+1}.
\]
In each bounded window both spectra have finite Cantor--Bendixson rank.
In particular the analogue of Smyth's Conjecture 19 in \emph{Closed sets of Mahler measures} holds in these
classes.
\end{theorem}
The completion follows by applying Theorem~\ref{completion:main} to $(P,P^*)$,
whose joint height is $\sqrt 2 M(P)$.

\section{An integer relation from square-summable coefficients}

We use the lexicographic order on $G={\mathbb{Z}}^d$. We work with real sequences
and use natural logarithms for entropy. Write $*$ for convolution when
it occurs between two sequences.
\begin{lemma}\label{completion:round}
Given $B\ge1$ and $s\ge2$, suppose $a_1,\ldots,a_s\in\ell^2(G,{\mathbb{R}})$
satisfy $\sum_i\|a_i\|_2^2\le B$. There are finitely supported integer
sequences $u_1,\ldots,u_s$, not all zero, with
\[
 \sum_i\|u_i\|_1\le K_0(B,s),\qquad
 \max_{2\le i\le s}\|a_1*u_i-a_i*u_1\|_\infty<1.
\]
\end{lemma}

\begin{proof}
Here are two elementary entropy estimates. For independent uniform
variables $X_j$ on $\{-q,\ldots,q\}$, $q\ge2$, let $Z=\sum c_j X_j$ and
$\sigma^2=q^2\sum c_j^2$ for a finite sum. If $D$ is the nearest integer to
$2Z$ (ties fixed), then
\begin{equation}\label{completion:entropy}
 H(D)\le \log(C(1+\sigma)),\qquad H(D)\le C\sigma^2
\end{equation}
for an absolute $C$. Indeed
${\mathbb{E}}\exp(tZ)\le\exp(t^2\sigma^2/2)$ by symmetry and
$\cosh x\le\exp(x^2/2)$.
For the first bound compare the distribution of $D$ to the probability
proportional to $\exp(-|k|/(1+\sigma))$ on ${\mathbb{Z}}$. Nonnegativity of
relative entropy and ${\mathbb{E}}|D|\le2\sigma+1/2$ give the bound.
For the second it suffices to treat $0<\sigma\le1$.
For integers $l\ge1$,
$\Pr(|D|\ge l)\le2\exp(-l^2/(32\sigma^2))$.
Thus ${\mathbb{E}}|D|\ll\exp(-1/(32\sigma^2))$ in this range. Comparison with
probability proportional to $\exp(-|k|/(64\sigma^2))$ now gives the
second assertion. At $\sigma=0$ the rounded variable is zero.

Put $\eta=1/(4(s-1))$. Choose $q=q(B,s)$ so large that
\begin{equation}\label{completion:choice}
 (s-1)(1+\eta)\log(C(1+q\sqrt B))+1<s\log(2q+1).
\end{equation}
Choose $\epsilon>0$ with $C(s-1)q^2\epsilon<1$.
All parameters in what follows depend only on $B,s$.

For a finite set $S\subset G$ containing zero and of size at most $m$
there exists $F\subset G$, nonempty and of size at most $N(m)$,
with $|F+S|\le(1+\eta)|F|$. To see this take $F=jS$ for some
$j\ge0$, with $0S=\{0\}$. Since $|jS|\le(j+1)^m$, the growth factor
must be at most $1+\eta$ at some step before an integer $J=J(m,\eta)$
with $(1+\eta)^J>(J+1)^m$. One can take $N(m)=(J+1)^m$.

We separate three coefficient scales. Start at $\delta_0=1$, and,
given $\delta_j$, set $m_j=1+\lceil B/\delta_j^2\rceil$ and
\[
 \delta_{j+1}=\min\{\delta_j/2,\ 1/(100 q N(m_j))\}.
\]
For some $0\le j<1+\lceil B/\epsilon\rceil$ the total squared mass of
all coefficients with $\delta_{j+1}<|a_i(x)|\le\delta_j$ is at most
$\epsilon$, by disjointness. Split each sequence $a_i=b_i+c_i+e_i$
into its large, intermediate and tiny coefficients, respectively,
with these two cutoffs. Let $S$ contain zero and the supports of
all $b_i$, so $|S|\le m_j$. Choose $F$ as above. Its cardinality is
bounded in terms of $B,s$ despite the variable ambient rank.

Choose independent polynomial coefficients $X_i(x)$ uniformly in
$\{-q,\ldots,q\}$ on $F$, and zero elsewhere. For each $2\le i\le s$
record the rounded coefficients of
\[
       2\big((b_1+c_1)*X_i-(b_i+c_i)*X_1\big).
\]
There are only finitely many coordinates here. On $F+S$ each coordinate
before doubling has parameter $\sigma^2\le q^2 B$, so the entropy there
is at most $(s-1)(1+\eta)|F|\log(C(1+q\sqrt B))$. Outside $F+S$ only
$c_1,c_i$ contribute. For each $i$ summing the squared parameters there
costs at most $q^2 |F|(\|c_1\|_2^2+\|c_i\|_2^2)$. The second bound
in \eqref{completion:entropy} shows that the total entropy outside is at most
$C(s-1)q^2|F|\epsilon<|F|$. Subadditivity of entropy and \eqref{completion:choice} give strictly less than the input entropy $s|F|\log(2q+1)$.
Thus two distinct inputs have identical records.

Subtract the inputs to get $u_i$. The retained wedge coefficients have
absolute value at most $1/2$, and the discarded part is at most
$4q|F|\delta_{j+1}\le1/25$ at each coordinate. This proves the claim,
since $\sum\|u_i\|_1\le 2sq|F|$.
\end{proof}

\section{From approximation to an exact simultaneous multiple}

Suppose first only that ${\mathcal{H}}(\mathbf P)\le T$, without coprimality.
For $t>0$ let $w=\log(t+\sum_i |P_i|^2)$. This is a real even smooth
function on the torus with absolutely summable real Fourier coefficients.
The series
\[
     D=\exp\left(-\sum_{k>0}\widehat w(k)X^k\right)
\]
in the convolution algebra $\ell^1(G)$ has support in $k\ge0$ and
constant term 1, using the fixed additive order. It satisfies
$|D|^2=\exp(\widehat w(0)-w)$. Thus the Fourier coefficients $a_i$ of
$DP_i$ are real and satisfy
\[
      \sum\|a_i\|_2^2\le \exp\widehat w(0)\le 2T^2
\]
for sufficiently small $t>0$, by monotone convergence and integrability
of the logarithm of a nonzero polynomial. Lemma~\ref{completion:round} gives short
integer Laurent polynomials $U_i$ with
$\|D(P_1U_i-P_iU_1)\|_{\ell^\infty}<1$, where the norm refers to
coefficients. The first coefficient in lexicographic order of any
nonzero integer Laurent polynomial is unchanged on multiplication by
$D$. It has modulus at least one. Therefore
\begin{equation}\label{completion:wedge}
                       P_1 U_i=P_i U_1\quad (2\le i\le s).
\end{equation}
In particular $U_1\ne0$, and none of the $U_i$ vanish.
This is the step using integrality. The lengths of all $U_i$ are
uniformly bounded, but at this stage the common multiplier could
have large measure.

\section{Removing common factors of positive measure}

For a homomorphism $\phi:{\mathbb{Z}}^l\to{\mathbb{Z}}^d$, write $F_\phi$ for the
monomial substitution $X^k\mapsto X^{\phi(k)}$.
Call a sequence of such homomorphisms separating if every fixed nonzero
$k\in{\mathbb{Z}}^l$ is eventually outside the kernel. Target ranks are allowed
to vary. We use two established facts.
\begin{enumerate}
\item For separating maps, $M(F_\phi)\to M(F)$ for each fixed nonzero
Laurent polynomial $F$. This follows from the one-dimensional
Boyd--Lawton theorem (Lawton, J. Number Theory 16 (1983), 356--362). Indeed for the $j$th map choose an
integer linear form on its target avoiding the images of every
non-killed vector of norm at most $j$ in the source, and approximating
$M(F_{\phi_j})$ within $1/j$ after further substitution. Both conditions
hold along a sequence of target forms of growing shortest relation.
The composed maps to ${\mathbb{Z}}$ are separating. Zero target rank can be
handled by adjoining a dummy variable.
\item If $W$ is a fixed irreducible subvariety of codimension at least
two of the algebraic torus of dimension $l$ defined over
$\overline{\mathbb{Q}}$, then for a nontorsion $\alpha\in\overline{\mathbb{Q}}^\times$
and $(\alpha^{a_1},\ldots,\alpha^{a_l})\in W$ there is a nonzero
$b\in{\mathbb{Z}}^l$ of bounded size depending only on $W$ with $a\cdot b=0$.
This is the Bombieri--Zannier theorem in the form recalled in
Amoroso--Leroux--Sombra, \emph{Overdetermined systems of sparse polynomial equations}, Theorem 3.1. The descent below follows the principle of
Algorithm 4.2 there.
\end{enumerate}
\begin{lemma}\label{completion:special}
If a fixed integer Laurent tuple $\mathbf V$ has gcd one over ${\mathbb{Q}}$,
then for separating $\phi_j$ the primitive gcd over ${\mathbb{Q}}$ of
$(V_i)_{\phi_j}$ has measure one for all sufficiently large $j$.
\end{lemma}
\begin{proof}
The common zero set has no component of codimension one, also over
$\overline{\mathbb{Q}}$, by multiplying any common irreducible factor by its
distinct Galois conjugates after normalizing a coefficient.
The second fact gives a fixed finite set $B$ of possible short nonzero
relations, taking a union over all components. For large $j$ no
$b\in B$ is killed. If the primitive common divisor $H$ had $M(H)>1$,
choose a univariate specialization of the target given by a linear form
$v$ avoiding every $\phi_j(b)$ for $b\in B$, separating the exponents
of $H$, keeping the tuple entries nonzero and with $M(H_v)>1$.
This is possible by the first fact applied with $j$ fixed.
The specialized $H_v$ is primitive. It has a nonzero nontorsion root
$\alpha$, since a primitive univariate Laurent polynomial having only
torsion roots is cyclotomic up to a unit. The point with exponents
$a_i=v(\phi_j(e_i))$ at $\alpha$ is a common zero. This forces a
relation in $B$, a contradiction. Integer polynomials have measure
at least one by iterated Jensen.
\end{proof}
\begin{lemma}\label{completion:lift}
Any sequence of nonzero integer Laurent tuples of bounded total length
and fixed tuple size has a subsequence of the form
$\mathbf U_j=(\mathbf U)_{\phi_j}$ for one fixed tuple $\mathbf U$
and separating $\phi_j$.
\end{lemma}
\begin{proof}
Pass to a subsequence with the same list of nonzero coefficients and
give every term a formal basis exponent in ${\mathbb{Z}}^N$. Map these exponents
to their actual positions for each tuple. Diagonal extraction makes
membership in the kernel eventually constant for each fixed vector.
The subgroup of eventual relations is saturated, and finitely generated.
After dropping finitely many indices all maps factor through the same
free abelian quotient. This gives the asserted tuple and separating maps.
\end{proof}

\begin{corollary}[Reduction of a short quotient]\label{completion:reduce}
Suppose a coprime integral tuple of bounded common integer content
is proportional over the fraction field to an integral tuple of bounded
total length, with the number of entries fixed. It has a common
completion of bounded total length.
\end{corollary}
\begin{proof}
Divide out the common content and restore it at the end. Since any nonzero
integer scalar commutes with completion, this costs only that bounded factor.
If the conclusion fails for primitive tuples take a sequence whose
least total completion length tends to infinity. By proportionality and
Lemma~\ref{completion:lift}, pass to a subsequence with the short proportional tuples
coming from a fixed $\mathbf U$. Divide $\mathbf U$ by its common
integer content and its primitive Laurent gcd to obtain $\mathbf V$.
The common factor specializes to a nonzero polynomial, so proportionality still
holds with $(\mathbf V)_{\phi_j}$. For large $j$ the total content is
one by separation, and Lemma~\ref{completion:special} gives a common gcd of
measure one. Since the original tuple $\mathbf P_j$ is coprime and of
total content one, unique factorization over ${\mathbb{Z}}$ and proportionality imply
$(\mathbf V)_{\phi_j}=C_j\mathbf P_j$ with $C_j$ an integer Laurent
polynomial of measure one. But total length is bounded by the fixed
total length of $\mathbf V$, a contradiction.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{completion:main}]
The common integer content is at most ${\mathcal{H}}(\mathbf P)$ by Jensen.
Apply Corollary~\ref{completion:reduce} to \eqref{completion:wedge}. The converse follows by
integrating $\log|C|$ and bounding by the sum of lengths.
\end{proof}

\section{Height gaps, reciprocal tests and bounded width}

We record an exact test including reciprocal inputs. A binomial log means
$\log|1-X^a|$ for a nonzero lattice vector $a$. All bounds in the next
result are uniform across the family, with no restriction on exponents.

\begin{corollary}\label{completion:partner}
Let $P$ run through a family of integer Laurent polynomials without
nonunit factors of measure one (signed monomials count as units).
The following conditions are equivalent.
\begin{enumerate}
\item Some completions of the $P$ have bounded length.
\item The functions $\log|P|$ have bounded $L^1$ distance to the
integer span of binomial logs.
\item For every $P$ there is an integer Laurent polynomial $Q$ of
measure one with ${\mathcal{H}}(P,Q)$ bounded.
\item For every $P$ there is a nonzero coprime integer Laurent partner
$Q$ with ${\mathcal{H}}(P,Q)$ bounded.
\end{enumerate}
\end{corollary}
\begin{proof}
A bounded length polynomial $U$ satisfies
$\|\log|U|\|_1\le 2\log L(U)$ by integrality. By Boyd's multivariate
Kronecker theorem (J. Number Theory 13 (1981), 116--121), every measure-one multiplier is a product
of cyclotomic polynomials in primitive monomials up to a unit. Its
logarithm belongs to the indicated span by M\"obius inversion. This
proves (1) implies (2). Conversely (2) gives measure-one polynomials
$C_+,C_-$, which we can take coprime, such that
$\|\log|P C_+/C_-|\|_1$ is bounded. The tuple $(P C_+,C_-)$ is coprime
and its log height is at most
$\frac12\log 2+\int\log^+|P C_+/C_-|$, so Theorem~\ref{completion:main} gives (1).
Clearly (3) implies (4), and (4) gives (1) by Theorem~\ref{completion:main}.

It remains to show (1) implies (3). Write $U=CP$ for a short completion
with distinct exponents $a_1,\ldots,a_k$, and put $J=\prod_{p\le k}p$
over the primes. Then $C$ divides, in the Laurent ring,
\[
           R=\prod_{i<j}(1-X^{J(a_i-a_j)})^k .
\]
Indeed consider any factor $\Phi_m(X^v)$ of $C$ with $v$ primitive,
and make $X^v$ the first variable using lattice coordinates. Group
terms of $U$ by their exponents in all remaining variables. In any
nonempty group the univariate polynomial vanishes at a primitive
$m$th root $\zeta$. Take a minimal vanishing subsum. By Mann's theorem
(Mathematika 12 (1965), 107--117) the ratios of the roots of unity appearing in this subsum
have order dividing $J$, so some indicated binomial is divisible by
$\Phi_m(X^v)$. Its required multiplicity is at most $k-1$, by applying
the first $k$ powers of the Euler operator at $\zeta$ to a nonempty
group and using the Vandermonde determinant on distinct exponents.
This proves divisibility including multiplicities. Take $Q=R/C$.
It has measure one and ${\mathcal{H}}(P,Q)={\mathcal{H}}(U,R)$ is bounded by the lengths.
\end{proof}

For general integer $P$, bounded $\int\log^+|P|$ also suffices,
directly by the tuple $(P,1)$. For the reciprocal problem the
unresolved step is to bound the distance in (2) using only $M(P)$.
This would imply the length assertion for all irreducibles.

\begin{corollary}[Bounded width]\label{completion:width}
Let $P$ be irreducible of measure at most $T$ and positive width at most
$w$ in a primitive lattice direction. Some completion of $P$ has
length bounded solely in terms of $w,T$. The multiplier can be taken
independent of the width variable. In particular these classes satisfy
the analogue of Smyth's Conjecture 19, with reciprocity allowed.
\end{corollary}
\begin{proof}
Choose coordinates in which $P=\sum_{j=0}^l P_j(X)Y^j$ with
$1\le l\le w$ and both ends nonzero. Its nonzero coefficients form a
coprime tuple. For almost all fixed $X$ on the torus the sum of their
moduli is at most $2^l M_Y(P)$ by expanding the linear factors in $Y$.
Integrating logarithms gives joint height at most $2^w T$. Apply
Theorem~\ref{completion:main}. If the direction was given on the intrinsic
support lattice, first work in its coordinates. Any lattice injection
preserves the Haar integral by character orthogonality and preserves
the length.
\end{proof}

\section{Specializations and derived spectra}

\begin{proof}[Proof of Theorem~\ref{completion:spectra}]
Let $M(P_j)$ be a bounded sequence from ${\mathcal{S}}_r$.
Take bounded-length completions $U_j=C_jP_j$ and pass to a subsequence
as in Lemma~\ref{completion:lift}, so $U_j=U_{\phi_j}$.
Let $H$ be the primitive gcd of $U,U^*$, and set $V=U/H$.
Since the involution preserves the gcd up to units, $V,V^*$ are
coprime. The common divisor $H_{\phi_j}$ divides both $U_j,U_j^*$.
Their gcd over ${\mathbb{Q}}$ is $C_j$ up to associates because
$C_j^*$ is associate to $C_j$ by multivariate Kronecker, and
$\gcd(P_j,P_j^*)=1$. The specialized $H_{\phi_j}$ is primitive
for large $j$ by separation. Gauss's lemma thus gives
$C_j=H_{\phi_j}D_j$ with $D_j$ integral and both factors of measure one.
Consequently
\[
             V_{\phi_j}=D_jP_j,\qquad
             M(P_j)=M(V_{\phi_j})\longrightarrow M(V).
\]
The support dimension of $V$ is at least $r$ because the Newton
polytope of a product is the Minkowski sum, and a linear image cannot
increase dimension.

If $P_j$ were primitive irreducible, $V$ is primitive by separation.
Any factorization of $V$ into two nonunits would involve two factors
of measure strictly above one, as $V$ is coprime to its reciprocal.
By the specialization limit both factors would retain positive log
measure eventually, contradicting irreducibility of $P_j$ by the
display. Thus this same argument works for ${\mathcal{I}}_r$. This proves
closedness by taking any convergent sequence.

If the sequence consists of distinct values, dimension exactly $r$
for $V$ is impossible. In that case the support differences of $V$
span a rank $r$ lattice on which every sufficiently late $\phi_j$
is injective because its image has rank at least $r$. Hence
$M(V_{\phi_j})=M(V)$ by character orthogonality. This proves both
derived-set inclusions.

Bounded length already gives finite local rank, since a polynomial
of length at most $K$ has dimension at most $K-1$ and a multiplier
cannot lower dimension. Moreover every polynomial of bounded length
is a monomial specialization of one of finitely many linear forms
with bounded integer coefficients. The same holds for the measure
values of any family with bounded completion length. Thus any
bounded sequence of these values has a subsequence contained in
one fixed specialization family in the sense of Smyth, \emph{Closed sets of Mahler measures}, as required.
\end{proof}

\paragraph{Which spectrum is covered?}
A product of nonreciprocal irreducibles may include reciprocal pairs.
Replace all members of each such pair by a single orientation, preserving
multiplicities and measure. This preserves dimension by the Minkowski
sum rule. It follows that ${\mathcal{S}}_r$ allows all products composed only
of nonreciprocal irreducibles, up to content. A nonreciprocal product
containing an arbitrary reciprocal factor of positive log measure is
outside the scope of this argument. In particular Boyd's original
$L_0$ in \emph{Speculations concerning the range of Mahler's measure} is broader.

The closure of the univariate values of such products of positive
dimension is exactly ${\mathcal{S}}_1$. For any fixed $P$ representing a value
of ${\mathcal{S}}_1$, take separating univariate maps. By Lemma~\ref{completion:special}
applied to $P,P^*$ the gcd in one variable has measure one eventually,
so after discarding cyclotomic factors the resulting specialization
still has the same measure and is coprime to its reciprocal. The
limiting value is $M(P)>1$ and hence these polynomials have positive
dimension eventually. Indeed, when $P$ has nontrivial scalar content,
divide out that content before applying the last observation to its
primitive part and restore it afterwards. The other inclusion is
closedness. This argument makes no assertion that irreducibility is
preserved on specialization.

\section{A quantitative rank estimate by ordered coefficients}

\begin{proposition}\label{completion:rank}
For $M\in{\mathcal{S}}_r$ one has $M^4\ge1+r/2$. Consequently for
$j\ge0$ every member of ${\mathcal{S}}_1^{(j)}$ or ${\mathcal{I}}_1^{(j)}$ satisfies
$M^4\ge1+(j+1)/2$.
\end{proposition}
\begin{proof}
Order the support lattice by a real additive injection, so that
positive exponents have strictly positive weight. Translate $P$ and
$P^*$ separately to get $U,V$ with minimum exponent zero. The
nonzero constants $a,b$ are integers and $U,V$ are coprime. Form
$f=U/V$ by the geometric series on the monoid generated by the
nonzero exponents of $U,V$. That monoid has only finitely many
members below each fixed weight. The support of $f$ spans a space
of dimension at least $r$. Otherwise a rational linear functional
$\ell$, scaled to be integral, kills the support of $f$ but is
nonzero on some support exponent of $U$. Replacing $X^k$ by
$X^k Y^{\ell(k)}$ preserves $f$. Thus the transformed $U,V$ have
the same quotient as $U,V$ in the Laurent ring with $Y$ adjoined.
Both pairs are coprime, as this substitution extends to an automorphism
fixing $Y$. Unique factorization makes the common multiplier a unit.
It has no $X$ shift since the supports project to themselves, and
its scalar and $Y$ exponent are fixed by the constants. This contradicts
the choice of $\ell$.

Let $\lambda_i$ be the first exponent of $f$ outside the rational span
$W_{i-1}$ of $\lambda_1,\ldots,\lambda_{i-1}$, with $W_0=\{0\}$, for
$1\le i\le r$. Use the multiplier $D$ of the simultaneous completion proof for
$(U,V)$ with the present order, and write $A=DU$, $B=DV$.
For any sequence $Z$, let $Z_i$ be its restriction to $W_i$, and
put $S_i=\|A_i\|_2^2+\|B_i\|_2^2$. The relation $A=fB$ is valid
coefficientwise because $D$ is supported on nonnegative weights
and the monoid of $f$ is locally finite below any given weight.
Thus $A_{i-1}=fB_{i-1}$ at weights strictly below $\lambda_i$.
At $\lambda_i$ the difference $fB_{i-1}-A_{i-1}$ is $b f_{\lambda_i}$.
Therefore
\[
 [X^{\lambda_i}](A_i B_{i-1}-B_i A_{i-1})=b^2 f_{\lambda_i}.
\]
Indeed restriction to $W_i$ in the first factor is automatic for this
coefficient. The same computation for $U,V$ in place of $A,B$ shows
that the right side is a nonzero integer. Subtracting the previous
pair from the first factor and using Cauchy--Schwarz gives
\[
          1\le (S_i-S_{i-1})S_{i-1},\qquad S_i^2\ge S_{i-1}^2+2.
\]
We have $S_0=a^2+b^2\ge2$. Sending the regularization parameter
$t$ to zero gives $\limsup S_r\le2M(P)^2$, hence the first claim.
The second follows by iterating the inclusions in Theorem~\ref{completion:spectra}.
\end{proof}

\section{Removing the full cyclotomic part}
Write $\ell(P)=\min_C L(PC)$ over all completions and $h(P)=\int\log^+|P|$.
For integral $P$ without cyclotomic factors (including cyclotomic
polynomials in primitive monomials), bounded $\ell(P)$ is equivalent to
bounded $h(P)$; indeed it is equivalent to bounded positive and negative
moments of some fixed order $\delta>0$. The reverse implications use
Jensen and Theorem~\ref{completion:main} on $(P,1)$.

\begin{proof}

Suppose $U=PC$ has length at most $k$. We claim that $C$ is, up to a unit of constant modulus one on the torus, a product of boundedly many binomials $1-\omega\boldsymbol X^v$ and their inverses, where $\omega$ is a root of unity and $v\ne0$. All bounds in this proof depend solely on $k$.

First consider an ordinary one-variable rational Laurent polynomial $H$ with at most $k$ nonzero terms. Its torsion zeros are a union of boundedly many cosets $\xi\mu_m$, where $\mu_m$ denotes the $m$-th roots of unity. Indeed partition the terms at a torsion zero into minimal vanishing subsums. In each block fix one term and record the ratios of all its monomials to the chosen monomial. Mann's theorem on vanishing sums puts these ratios in $\mu_J$, $J=\prod_{p\le k}p$. There are boundedly many partitions and lists of ratios. For each list giving vanishing coefficient sums, the defining equations $X^a=\omega$ have solution set either empty or a single coset of roots of unity. An intersection of finitely many such cosets is again of this form. If $H$ is a monomial there are no torsion zeros. Vanishing to order at least $j$ is simultaneous vanishing of the first $j$ Euler derivatives, beginning with $H$ itself, ignoring any identically zero derivative. These conditions are of the same kind for $j\le k$, and higher multiplicities are impossible by Vandermonde.

In several variables fix a primitive direction $u$ up to sign and group the terms of $U$ modulo ${\mathbb{Z}} u$. Write each group as a monomial times a univariate Laurent polynomial in $\boldsymbol X^u$. A factor $\boldsymbol X^u-\xi$ occurs to order at least $j$ exactly when the corresponding condition holds in every group, by completing $u$ to a lattice basis. Thus for each $j$ the set of allowable torsion values $\xi$ is again a union of boundedly many such cosets. A direction contributing a factor must be parallel to some support difference, giving at most $\binom{k}{2}$ choices. For each direction and each $j$, inclusion-exclusion expresses the product of the linear factors over the union of cosets as a product of binomials and their inverses, since $\prod_{\lambda\in \xi\mu_m}(1-Y/\lambda)=1-\xi^{-m}Y^m$. Multiplying all these identities gives the claim, because $C$ contains the \emph{entire} cyclotomic part of $U$. The assumption on $P$ is used here.

For completeness a dimension-free sublevel estimate suffices to finish. If $V$ is a trigonometric polynomial with at most $s$ terms and a marked coefficient of modulus at least $a>0$, then
\[
           \Pr\{|V|\le y\}\le D_s(y/a)^{2^{-s}}\qquad(y>0)
\]
with explicit recursive constants. For $s=1$ the result holds with $D_1=1$. If there is more than one term, subtract a translate, multiplied by a scalar of modulus one to eliminate an unmarked term. At shift $h$ the marked coefficient of the difference has modulus at least $a|1-\chi(h)|$ for a nontrivial character $\chi$. Writing $p=\Pr\{|V|\le y\}$, the mean overlap of the sublevel set and its translate is $p^2$. Apply the induction hypothesis to the difference with threshold $2y$ and integrate in $h$. This gives
\[
 p^2\le D_{s-1}(2y/a)^{2^{1-s}}\int_{\mathbb{T}} |1-z|^{-2^{1-s}}\,dz
\]
where $dz$ denotes Haar probability. The integral is finite. We may enlarge constants to cover fewer terms. In particular $U$ and each binomial have a uniform negative moment of order $2^{-k-1}$ for $k\ge2$ by integration of the sublevel estimate, and their positive moments are bounded by their lengths. Apply H\"older to $P=U/C$ and its inverse using a common exponent equal to the number of factors in these representations. This proves the moment assertion. The monomial case is immediate.
\end{proof}

In one variable, these same binomial representations give a polynomial bound for the coefficient height of $P$ in terms of its degree $d$ for each fixed $k$. Orient all exponents of binomials positively and remove monomials. Each inverse binomial has coefficients of modulus at most one. If $b$ binomials and inverse binomials occur, the height is at most $k2^b(d+1)^b$ by direct convolution.

\section{A trace criterion for completion}

In one variable the distance condition of Corollary~\ref{completion:partner}
has a canonical quadratic version. For an integer polynomial $P$
of degree $d$ define its folded traces, Euler transform and centered
residues by
\[
 X_j=\sum_{P(\alpha)=0}
      \left(\frac{\alpha}{\max(1,|\alpha|)^2}\right)^j,\qquad
 b_n=\frac1n\sum_{j\mid n}\mu(n/j)X_j,\qquad
 \beta_n=b_n-\lfloor b_n+1/2\rfloor ,
\]
where $\mu$ is the arithmetic M\"obius function.
\begin{theorem}\label{completion:canonical}
For any family of univariate integer polynomials without cyclotomic
factors with bounded $M(P)$ the following are equivalent:
\begin{enumerate}
\item Some cyclotomic completions have uniformly bounded length.
\item The canonical residual energy is uniformly bounded,
\[
           \boxed{\quad
             \mathcal R(P)=\sum_{m,n\ge1}
              \frac{\gcd(m,n)^2}{mn}\,\beta_m\beta_n=O(1).
                    \quad}
\]
\end{enumerate}
For a Salem minimal polynomial with Salem number $\theta>1$, the centered
residues are obtained by centering the numbers
\[
            -\frac1n\sum_{j\mid n}\mu(n/j)(\theta^j-\theta^{-j}).
\]
\end{theorem}
\begin{proof}
Write $\ell_n=\log|1-X^n|$ on the unit circle.
For $a_j=X_j/j$, the Fourier series of the linear factors gives
\[
 \log|P(e^{it})|-\log M(P)=-\sum_{j\ge1}a_j\cos(jt)
                      =\sum_{n\ge1} b_n\ell_n(e^{it}),
\]
since $a_j=\sum_{n\mid j}b_n/(j/n)$. These equalities hold in
$L^2$. Indeed $|b_n|\le d\tau(n)/n$ with $\tau$ the divisor count.
In particular $b_n\to0$, and the absolute cosine coefficients after
summation are dominated by $d\tau(j)^2/j$, square summable by the
elementary divisor bound. The same applies to the centered series
since $|\beta_n|\le|b_n|$. Orthogonality gives
$\langle\ell_m,\ell_n\rangle=(\pi^2/12)\gcd(m,n)^2/(mn)$, with
absolute convergence of the quadratic sums by the same majorant.
Hence
\[
 \Big\|\log|P|-\log M(P)-\sum_n\lfloor b_n+1/2\rfloor\ell_n
     \Big\|_2^2=\frac{\pi^2}{12}\mathcal R(P).
\]
The displayed correction is finite. Thus (2) implies (1)
by Corollary~\ref{completion:partner} and Cauchy--Schwarz.

Conversely, the sublevel estimate of the preceding section, integrated
against the exponential tail of $\log^-|U|$, and $|U|\le L(U)$ give a
uniform bound on $\|\log|U|\|_2$ for integral $U$ of bounded length.
For any short completion $U=PC$, the coefficients $a_j(U)$ therefore
have bounded $\ell^2$ norm, say at most $A\ge1$. M\"obius inversion
gives
\[
       b_n(U)=\sum_{k\mid n}\frac{\mu(k)}k a_{n/k}(U).
\]
All these numbers have modulus at most $2A$, and the contribution of
$k>K$ is at most $A/\sqrt K$ by Cauchy--Schwarz. Fix $K>16A^2$.
Thus $|b_n(U)|\ge1/2$ implies some $k\le K$ dividing $n$
with $|a_{n/k}(U)|\ge1/(4K)$. There are at most $16 A^2K^3$
such $n$. The integer correction obtained by rounding the $b_n(U)$
therefore has bounded $L^2$ norm. This bounds $\mathcal R(U)$.
The identity $\mathcal R(P)=\mathcal R(U)$ follows because
multiplication by a cyclotomic polynomial adds a finite integer
combination of the $\ell_n$ and thus changes the $b_n$ by integers.

For a monic polynomial the original power sums give integral $b_n$
before folding. Indeed the polynomial $\prod_\alpha(1-\alpha X)$
has integral coefficients and constant one, and can be written
formally as $\prod_{n\ge1}(1-X^n)^{e_n}$ with $e_n$ integers,
by successively matching each coefficient. Logarithmic differentiation
gives the claimed integrality. For a Salem polynomial only the exterior
root $\theta$ changes under folding, proving the formula.
\end{proof}
\paragraph{Scope.}
If the displayed residual energy were uniformly bounded for Salem
numbers below a fixed $T>1$, then Smyth's bounded-length gap theorem
(\emph{Closed sets of Mahler measures}, Theorem 3) would bound them away from one. The analogous
statement for algebraic units would imply Lehmer. Neither bound on
the canonical energy is established here.

\section{Closed spectra at bounded width and nonempty derived levels}

For $w,r\ge1$ let $\mathcal W_{r,w}$ consist of the measures of
primitive irreducible integer Laurent polynomials of dimension at
least $r$ admitting a primitive direction of positive width at most $w$
on their support lattice. An irreducible polynomial remains irreducible
on the smaller support lattice. This passage preserves the measure.
We write $\mathcal W_{r,w}$ without any reciprocity condition.

\begin{theorem}\label{completion:levels}
Every $\mathcal W_{r,w}$ is closed and
$\mathcal W_{r,w}'\subseteq\mathcal W_{r+1,w}$.
For $E$ equal to ${\mathcal{S}}_1,{\mathcal{I}}_1$ or $\mathcal W_{1,w}$ and $j\ge1$,
\[
      c_w(j+1)^{1/4}\le \min E^{(j)}\le \sqrt{2j+2}.
\]
Thus the closedness, nonemptiness and escape of the successive
derived minima in the Thue set question of McKee, Oh and Smyth
(\emph{The Cassels heights of cyclotomic integers}, near Corollary 3) hold on these restricted spectra. We do not obtain the
requirement that every accumulation point be approached from both
sides, nor a conclusion for the unrestricted spectrum.
\end{theorem}
\begin{proof}
Take a bounded sequence from $\mathcal W_{r,w}$. Express its
polynomials as $P_j(X,Y)$ of common positive $Y$-degree at most $w$
after a subsequence and translation, with nonzero constant
$Y$-coefficient. By Corollary~\ref{completion:width} complete by multipliers
$C_j(X)$ of measure one and lift the tuple of nonzero coefficient
polynomials, passing to a fixed pattern of indices. Divide by the
common primitive gcd of that lifted tuple. Its images divide $C_j$
because the original coefficient tuples were coprime. They are
primitive eventually by separation, so are of measure one.
We obtain a fixed template $V(X,Y)$ specializing to $D_j(X)P_j(X,Y)$
with $M(D_j)=1$. The maps extended by leaving $Y$ fixed are separating,
so the limit is $M(V)$. The template is primitive and has no
nontrivial factor in $X$ alone. If it factored nontrivially,
each factor would have positive $Y$-width. This width persists by
separation, contradicting irreducibility of $P_j$ since $D_j$
has zero $Y$-width. Hence $V$ is irreducible. On its intrinsic lattice
the $Y$-direction can be divided by its divisibility, giving positive
width at most $w$. The dimension and strict dimension increase for
distinct converging values follow exactly as in
Theorem~\ref{completion:spectra}.

For dimension $n$ and $Y$-width $l\le w$ let $P_0$ be the
constant $Y$-coefficient. Then $P,P_0$ are coprime and their joint
height is at most $\sqrt{2}\,2^w M(P)$ by the slice estimate in
Corollary~\ref{completion:width}. In the proof of Proposition~\ref{completion:rank}
replace $U,V$ by separate translates of $P,P_0$ minimizing at
zero. That proof uses only coprimality, nonzero integral endpoints
and that the first polynomial has dimension $n$, giving
${\mathcal{H}}(P,P_0)^4\ge4+2n$. This proves the claimed lower bound by iteration.

For the upper bound we give the paired-variable argument directly.
Let $F=\sum_{a=0}^j(x_a-y_a)$. Impose the first $h$ relations
$x_a/y_a=(x_0/y_0)^{N_a}$ for $1\le a\le h$, where $N_a\ge2$.
Use Haar measure on the resulting torus. These tori are connected,
as is seen by eliminating the constrained $x_a$.
At $h=j$ the polynomial, with $t=x_0/y_0$, becomes
\[
        (t-1)\left(y_0+\sum_{a=1}^j y_a(1+t+\cdots+t^{N_a-1})\right).
\]
The factor in parentheses is primitive, linear in $y_0$ with
coefficient one, and has width one. It is nonreciprocal for $j\ge2$
since projection onto the $y$-exponents gives a simplex of dimension
$j$. For $j=1$ the two opposite layers have unequal numbers of terms.
Thus this terminal measure belongs to all three classes.

For completeness write $Z$ for the restricted polynomial and
$R=Z+\bar Z$. Invariance under common phase rotation gives
${\mathbb{E}}\log|R|={\mathbb{E}}\log|Z|$ by the mean-zero integral of $\log|2\cos t|$.
For real $s$ let $c_m(s)$ be the coefficient of $z^m$ in
$\exp(is(z+z^{-1}))$ on the unit circle. The absolutely convergent
Laurent expansion and the defining relations give
\[
  {\mathbb{E}} e^{isR}=
 \sum_{\substack{m_0+\sum_{a=1}^h N_am_a=0\\m_{h+1}=\cdots=m_j=0}}
                       \prod_{a=0}^j|c_{m_a}(s)|^2 .
\]
Indeed each pair has opposite frequencies and the two factors are
conjugates. The next restriction strictly increases the sum for all
sufficiently small positive $s$ by the term with $m_{h+1}=1$,
$m_0=-N_{h+1}$ and other indices zero, since
$c_m(s)=(is)^{|m|}/|m|!+O_m(s^{|m|+2})$.
For $\epsilon>0$ the identity
\[
 \tfrac12\log(\epsilon^2+R^2)=\log\epsilon+
      \int_0^\infty e^{-\epsilon s}(1-\cos(sR))\,ds/s
\]
shows that the restricted log measure decreases strictly. Take
expectations, subtract, and pass to $\epsilon\downarrow0$ using
logarithmic integrability on the left and strict positivity on a
compact subinterval on the right. As $N_{h+1}\to\infty$ the new
maps to the remaining variables are separating, so the measures
converge to the preceding value. Induction backwards yields
$M(F)\in E^{(j)}$. Finally Jensen and Parseval give
$M(F)\le\sqrt{2j+2}$. The closed derived sets thus have minima.
\end{proof}

\section{Counting at every regular threshold}

The argument yields asymptotic counting laws in one variable. In
particular, arithmetic restrictions on the exponents do not by
themselves prevent existence of a rational leading constant.
We count primitive integer polynomials in one variable with nonzero
constant term, of positive degree and positive leading coefficient.
Write $N_{\rm red}(D,T)$ for their count through degree $D$ and
measure at most $T$ subject to $\gcd(P,P^*)=1$, and $N_{\rm irr}(D,T)$
for the count subject to irreducibility and nonreciprocity. Here
``red'' means that the reversal quotient is reduced, not
that the polynomial is reducible. Each polynomial is counted once;
the two orientations are not identified.
\begin{theorem}\label{completion:asym}
Let $T>1$ be outside the closed countable set ${\mathcal{S}}_1$.
For either count that is not identically zero there are a positive
integer $r$ and a positive rational $c$ depending on the count and $T$
such that
\[
           N(D,T)=c D^r+O_T(D^{r-1}\log(2D)).
\]
For $N_{\rm red}$ the exponent is the maximum Newton dimension of
a primitive integer Laurent polynomial $F$ of positive dimension coprime to $F^*$ with $M(F)<T$.
For $N_{\rm irr}$ restrict the same maximum to templates admitting
a separating sequence of univariate specializations that are nonconstant and irreducible after
removal of cyclotomic factors. Here a separating sequence eventually avoids the kernel of every
fixed nonzero integral linear form. Both exponents are at most
$2(T^4-1)$. No claim is made at exceptional thresholds.
\end{theorem}

\paragraph{Intrinsic templates.}
A template $F$ of rank $l\ge1$ is a primitive integer Laurent polynomial
coprime to $F^*$ whose support differences generate ${\mathbb{Z}}^l$.
Templates are identified up to signed monomials and invertible integral
changes of coordinates. A given fixed polynomial of positive dimension
and coprime to its reciprocal can be written as a template by passing
to the lattice of support differences and removing scalar content.
Coprimality survives passage to this sublattice and also embedding in
a larger free lattice. For the latter assertion, an injection reduces
by Smith normal form to a diagonal substitution by positive powers,
followed by adjoining unused variables. The first map is finite
surjective on algebraic tori, so its inverse image of a variety of
codimension at least two still has codimension at least two. The
second map is a product with a torus, with the same property.

For $\lambda\in{\mathbb{Z}}^l$ denote the univariate Laurent specialization
by $F_\lambda$ and let
\[
       w_F(\lambda)=
        \max_{a\in\operatorname{supp} F}\lambda\cdot a
         -\min_{a\in\operatorname{supp} F}\lambda\cdot a .
\]
This is a norm on ${\mathbb{R}}^l$. Its unit ball is a rational polytope.
Outside a fixed finite union of proper rational linear subspaces,
$F_\lambda$ has distinct specialized exponents and the primitive gcd
of $F_\lambda,F_\lambda^*$ has measure one by Lemma~\ref{completion:special}.
Here and below the passage from a statement valid eventually on every
separating sequence to a finite exceptional union is by contradiction.
Failure would permit choices avoiding the first $j$ nonzero integral
relations at step $j$. For \emph{every} $\lambda$ with pairwise distinct specialized exponents,
remove all cyclotomic factors of $F_\lambda$, with multiplicities, and
normalize by a signed monomial to have lowest exponent zero and positive
leading coefficient. Denote the result by $p_F(\lambda)$, including the
constant $1$ when nothing remains (the specialization is primitive).
The gcd condition is not needed for this definition. Its measure tends to
$M(F)>1$ along any separating sequence, so we may enlarge the
exceptional union to ensure it is nonconstant.

\begin{lemma}[Irreducibility classes]\label{completion:classes}
For each template $F$ there are finitely many finite-index
sublattices $H_i$ of ${\mathbb{Z}}^l$ such that outside a finite union of proper
rational linear subspaces,
\[
   p_F(\lambda)\ \text{is irreducible}
       \quad\Longleftrightarrow\quad \lambda\notin\bigcup_i H_i .
\]
The right side may be empty. For irreducible $F$ one may take all
$H_i$ proper.
\end{lemma}
\begin{proof}
For rank $l$ consider the lattices $\Lambda$ between ${\mathbb{Z}}^l$ and
${\mathbb{Q}}^l$ containing ${\mathbb{Z}}^l$ with finite index, on which $F$ becomes
reducible over ${\mathbb{Q}}$. These are countably many at most.
If $F$ is already reducible, for a separating sequence each of two
nontrivial primitive factors of $F$ retains positive log measure
eventually, by coprimality with $F^*$ and specialization. The
irreducible set is generically empty. Use the whole lattice in this case.
For the remainder of the proof suppose $F$ irreducible.
For each such $\Lambda$ put
$H_\Lambda=\{\lambda\in{\mathbb{Z}}^l:\lambda\cdot\Lambda\subseteq{\mathbb{Z}}\}$.
This is proper and of finite index. Along a separating sequence in
$H_\Lambda$ the extensions to $\Lambda$ are separating by clearing
denominators. Every nontrivial primitive factor of $F$ on this lattice
has positive log measure because coprimality with its reciprocal
survives. Hence the corresponding $p_F(\lambda)$ are eventually
reducible.

If no finite list captures reducibility as claimed, there is a
separating sequence $\lambda_j$ with $p_F(\lambda_j)$ reducible
that eventually avoids each $H_\Lambda$ on the countable list.
Write $p_F(\lambda_j)=A_j B_j$ up to sign, with nontrivial primitive
factors. Both are coprime to their reciprocals. Both measures
are uniformly bounded since $M(F_{\lambda_j})\le L(F)$.
They have bounded-length completions by Theorem~\ref{completion:main} applied separately to each factor and its reciprocal. Lift
these two completions by Lemma~\ref{completion:lift}, adjoining the $l$ single
monomials with exponents the coordinates of $\lambda_j$ in the same
lifting. We obtain a fixed free lattice $\Gamma$, an injection
${\mathbb{Z}}^l\hookrightarrow\Gamma$ (by separation of $\lambda_j$), and
separating maps $\psi_j:\Gamma\to{\mathbb{Z}}$ extending $\lambda_j$.
Let $W$ be the product of the two lifted completions.

Remove from $W$ its primitive common divisor with $W^*$ to get $V$.
As in the proof of Theorem~\ref{completion:spectra}, its removed part has
measure one, and $V$ is primitive. Both lifted completions have
measure strictly above one since the specializations have measure
bounded below by $(3/2)^{1/4}$ from Proposition~\ref{completion:rank}. Thus
$V$ has at least two nontrivial factors. On specializing, the two
rational functions $F/F^*$ and $V/V^*$ agree up to a sign and a
monomial because the specialized polynomials differ only by
measure-one factors and units. It follows that
$FV^*$ and $VF^*$ are associates on $\Gamma$.
To see this explicitly, for late $j$ the maps $\psi_j$ separate
the finitely many exponents in each product. Pass to a fixed matching
of the terms under the translation, and subtract the matched
exponents of one fixed pair from all others. Separation forces
every resulting difference identity on $\Gamma$.
Both fractions are reduced on $\Gamma$, so $F$ and $V$ are associates.
In particular $F$ factors on $\Gamma$. It must already factor on
the saturation $\Lambda=\Gamma\cap{\mathbb{Q}}^l$, after identifying the rational
span of the injected lattice with ${\mathbb{Q}}^l$. Indeed every width transverse
to this span is zero and widths add. Thus each factor lies in that
lattice up to a translation, and translations can be matched on the
product. This contradicts the choice of $\lambda_j$, since they all
extend to $\Lambda$.
\end{proof}

\paragraph{Finite covering with controlled exponents.}
For either count there is a finite list of templates $F$ of
$M(F)<T$ such that every counted $P$ of degree $d$ has the form
$p_F(\lambda)$ with $\|\lambda\|_\infty\le C(T)d$. We may insist on
the generic conditions above, including the irreducibility test when
needed, and we may choose any further fixed finite set of forbidden
proper rational subspaces separately for each template.

To prove this claim, enumerate all eligible templates up to the stated
equivalence, and suppose there are examples $P_j$ avoiding the first
$j$ templates at exponents of size at most $j d_j$. Apply the entropy
argument \eqref{completion:wedge} to $P_j$ and its degree-normalized reversal
$\widetilde P_j=X^{d_j}P_j^*$. We obtain short $U_j,V_j$ with
$U_j\widetilde P_j=V_jP_j$. Partition the union of their supports at
each gap larger than $d_j$. The products arising from distinct blocks
then occupy disjoint intervals, so the identity holds in each block.
Choose one block and translate both members together. We may thus
assume that all exponents lie in $[0,K_0 d_j]$ with a fixed constant
$K_0$, and both members are nonzero.

Lift this pair by Lemma~\ref{completion:lift} and divide the fixed templates by
their common content and primitive gcd. As in Theorem~\ref{completion:main}, the
new specializations are $P_j C_j,\widetilde P_j C_j$ with $M(C_j)=1$.
All the new exponents remain $O(d_j)$ since each element of the
fixed lattice is an integer combination of the initial formal
exponents. From the first template discard the primitive gcd with
its reciprocal as in Theorem~\ref{completion:spectra}. Its specialized image
now differs from $P_j$ only by a unit and cyclotomic factors.
The fixed polynomial is primitive since its specializations are, and
has positive dimension because $P_j$ does. Its measure is at most $T$ by convergence, hence strictly less than $T$ by the choice
of threshold. Writing this polynomial in its intrinsic lattice
and changing to the enumerated representative preserve the
$O(d_j)$ bound, since the maps are fixed. The resulting sequence
of parameters is separating. In the irreducible count these same
specializations, stripped of cyclotomic factors, give $P_j$ and so
witness eligibility. The generic conditions thus hold for
large $j$, contradicting avoidance. This proves the claim.

\paragraph{Coincidences.}
For any fixed finite list of inequivalent templates, away from
finitely many proper rational linear subspaces in each parameter
space, the polynomials $p_F(\lambda)$ from different templates are
distinct and those from a single template coincide only on orbits
of $\operatorname{Aut}(F)$. This is the finite group of invertible
lattice maps sending $F$ to a signed monomial times itself, acting
dually on parameters. Finiteness follows because the support
differences form a finite generating set permuted by the group.
To prove the assertion, if no finite exceptions suffice choose a
sequence of failures in which both parameter sequences are separating,
by avoiding all short relations on both sides. Pass to fixed
templates $F,G$ and lift the two tuples of parameter coordinates
to one common lattice $\Gamma$ as in Lemma~\ref{completion:classes}.
Both template lattices embed in $\Gamma$. The same
cross-product argument shows $F$ and $G$ are associates there.
Their support differences generate their respective embedded lattices,
so these lattices coincide. The induced isomorphism identifies the
templates and matches their parameter sequences exactly, which is
the claimed orbit condition. The converse follows by substitution.

\paragraph{Control of cyclotomic degrees.}
For a template $F$ of rank $l\ge2$ and $\lambda$ outside the
subspaces excluding exponent collisions, one has
\begin{equation}\label{completion:loss}
  0\le w_F(\lambda)-\deg p_F(\lambda)
   \ll_F \sum_{u,v}
      \gcd\big(|\lambda\cdot u|,|\lambda\cdot v|\big),
\end{equation}
where the sum is over independent pairs of support differences.
Indeed, at a root of unity $\zeta$ of $F_\lambda$, partition its terms
into minimal vanishing sums. Within each block every support
difference $u$ gives $\zeta^{J\lambda\cdot u}=1$ with $J$ as in
Corollary~\ref{completion:partner}. These internal differences span at least
two dimensions. Otherwise they would all lie along one primitive
direction $v_0$. On grouping the terms of $F$ according to exponent
classes modulo ${\mathbb{Z}} v_0$, each group would vanish at
$X^{v_0}=\zeta^{\lambda\cdot v_0}$, yielding a cyclotomic factor of $F$.
This contradicts $\gcd(F,F^*)=1$. The order of each root of unity
thus divides $J$ times one of the indicated gcds, and multiplicities
are bounded by the number of terms by Vandermonde. This proves \eqref{completion:loss}. For $l=1$ the loss is zero because $F$ has no torsion root.

In a box $\|\lambda\|_\infty\le C D$, the number of cases with
$\deg p_F(\lambda)\le D<w_F(\lambda)$ is
$O_{F,C}(D^{l-1}\log(2D))$. Indeed the width is one of finitely
many forms $a\cdot\lambda$, and for some pair $u,v$ in \eqref{completion:loss} and
some $1\le h\ll D$ we need
\[
 h\mid u\cdot\lambda,\qquad h\mid v\cdot\lambda,\qquad
             D<a\cdot\lambda\le D+O_F(h).
\]
If $a,u,v$ are independent, their values admit
$O((D/h)^2h)$ possibilities, with $O(D^{l-3})$ preimages each,
by fixing all but three coordinates with nonzero minor. If $a$ is
in the rational span of $u,v$, choose one of the two quotients
$(u\cdot\lambda)/h,(v\cdot\lambda)/h$ in $O(D/h)$ ways, with nonzero
coefficient for the other in the expression for $a$. The width
restriction leaves only $O(1)$ options for that second quotient.
Each pair has $O(D^{l-2})$ preimages. In both cases the bound
$O(D^{l-1}/h)$ can be summed over $h$.

\begin{proof}[Proof of Theorem~\ref{completion:asym}]
Use the finite covering, dropping templates whose allowed
irreducibility classes are empty when counting irreducibles.
If desired one may adjoin any further eligible templates.
Let $r$ be the largest rank left. The list is nonempty since the
cover uses admissible parameters even before the exceptional sets are enlarged.
For each of rank $l$, let $\rho_F$ denote the periodic density of its
allowed parameter set (one for the unrestricted reduced case).
Any nonempty union of residue classes has positive rational density.
A nonempty periodic set contains a separating sequence, by
avoiding successive finite lists of hyperplanes. Conversely an
admissible separating sequence eventually avoids every fixed exceptional
union. On enlarging the exceptional subspaces as required above, all
remaining parameters give polynomials below the threshold by
specialization convergence. Excluded subspaces inside the finite
covering boxes account for $O_T(D^{r-1})$ values, so it is harmless
to enlarge the exceptions after the covering is proved.
Take the fixed box constant sufficiently large to contain
$w_F\le2D$ for each template.

Replacing the condition $\deg p_F(\lambda)\le D$ by $w_F(\lambda)\le D$
changes the count by $O(D^{l-1}\log(2D))$ by the preceding estimate.
Enlarge the exceptional subspaces by all their automorphic images.
The allowed residue classes are invariant under this action: outside
the exceptional subspaces the test depends only on the resulting
polynomial, and any contrary residue class would meet their complement.
A parameter fixed by a nonidentity automorphism satisfies
a proper linear condition, so the generic orbits have full size.
Counting in residue classes of a lattice and dividing by the orbit
sizes, using the elementary $O(D^{l-1})$ boundary error for a fixed rational polytope, gives
\[
 c=\sum_{F:\,\operatorname{rank}F=r}
 \frac{\rho_F\,\operatorname{vol}\{\lambda:w_F(\lambda)\le1\}}
 {|\operatorname{Aut}(F)|}.
\]
Volumes use Lebesgue measure with unit lattice covolume. All summands are positive and rational. Every eligible template
with a separating family of permitted parameters contributes at least
a positive constant times $D^l$ by this same calculation in isolation.
Hence no eligible rank exceeds $r$, proving the maximum assertions.
The numerical rank bound follows from Proposition~\ref{completion:rank}.
\end{proof}

\section{Degree of a shortest completion}
\begin{lemma}\label{completion:span}
For primitive irreducible noncyclotomic $P\in{\mathbb{Z}}[z]$ of degree $d$
with $P(0)\ne0$ and $\ell(P)\le k$, every shortest completion
$H$ with $H(0)\ne0$ has degree $O_k(d)$.
\end{lemma}

\begin{proof}
For integral $H$ of length at most $k$, positive $\log M(H)$
is bounded below by some $\rho(k)>0$. Otherwise Lemma~\ref{completion:lift}
would give a fixed polynomial of measure one with separating specializations
of measure greater than one. By multivariate Kronecker its finitely many
cyclotomic factors specialize eventually to cyclotomic polynomials in
nonconstant monomials, a contradiction. Consider a split
\[
                     H=U+X^N V,\qquad l=\deg U<N,
\]
with nonzero $U,V$ and $U(0)V(0)\ne0$. If $P$ does not divide $U$ it does not divide $V$ either. The nonzero integer resultant with $V$ gives, putting $a=|\operatorname{lc}P|$,
\[
  1\le |\mathrm{Res}(P,V)|
      \le a^{\deg V} k^d (M(P)/a)^{-(N-l)} .
\]
This follows by bounding $V(\alpha)$ at an exterior root via $-U(\alpha)/\alpha^N$ and using $|V(\alpha)|\le k$ at every other root. For monic $P$ this already bounds the gap. To include arbitrary leading coefficients, use the same estimates at each finite place, with Gauss norm at most one in place of $k$. The product formula for the resultant cancels the leading coefficient. At a finite prime $p$, the product of the exterior root moduli is $|a|_p^{-1}$ by primitivity and Gauss multiplicativity. Thus
\[
                    1\le k^d M(P)^{-(N-l)} .
\]
In particular $P$ divides $U$ whenever $N-l>d\log(k)/\rho(k)$.

In this case $U/P$ is integral. By the moment criterion above applied to $P$,
\[
           \int\log^+|U/P|\le\log k+\int\log^-|P|\ll_k1 .
\]
Theorem~\ref{completion:main} with $(U/P,1)$ yields a bounded-length cyclotomic completion of $U/P$ even if that polynomial has cyclotomic factors. Therefore either $M(U/P)=1$ or $\log M(U/P)\ge c_k>0$ by the same length gap.

On the other hand, $\log M(H)\ge\log M(U)-o_k(1)$ as $N/(l+1)\to\infty$, uniformly in both polynomials. To see it let $r=\exp(-1/\sqrt{N(l+1)})$ and $x=N/(l+1)$. Then
\[
       \sup_{|z|=1}|H(rz)-U(z)|\le k(x^{-1/2}+e^{-\sqrt x}).
\]
Both functions have at most $k$ terms with constant coefficient of modulus at least one. The sublevel estimate above bounds the difference between the logarithmic mean and its truncation below $-A$ by $D_k'2^k\exp(-2^{-k}A)$. The truncated logarithm is $e^A$-Lipschitz. Choose $A$ large then $x$ large to make the total error less than $c_k$. Jensen gives the desired comparison since $\int\log|H(rz)|\le \log M(H)$.

It follows that for some $J_k$ a split with $N>J_k(l+d)$ forces $M(U/P)=1$. This contradicts minimality of $H$, as $U$ is then a shorter cyclotomic completion up to sign. Ordering the nonzero exponents from zero, every successive exponent is thus at most $J_k$ times the preceding exponent plus $J_kd$. There are at most $k-1$ steps. This proves the claimed degree bound.

\end{proof}

\section{An integral recurrence test}

Let $P=\sum_{i=0}^d p_i z^i$ be primitive, irreducible and
noncyclotomic in ${\mathbb{Z}}[z]$, $P(0)\ne0$, $d\ge1$. Define
\[
 c(P)=\min\left\{\sum_{j=0}^{3d-1}|v_j|:
  0\ne v\in{\mathbb{Z}}^{3d},\
  \sum_{i=0}^d p_i v_{j-i}=0\quad(d\le j<3d)\right\}.
\]
There are $2d$ homogeneous equations over the integers and $3d$
unknowns. Let $\ell(P)$ be the minimum coefficient length $L(PC)$
over products $C$ of cyclotomic polynomials, with the empty product
allowed. Both minima exist.

\begin{theorem}\label{completion:rec}
On any family of such polynomials, uniform boundedness of $c(P)$
is equivalent to uniform boundedness of $\ell(P)$. Even restricting the
equations to a window of $\lceil(2+\delta)d\rceil$ entries in place of
$3d$ works for each fixed $0<\delta\le1$.
\end{theorem}

\begin{proof}
\emph{From completion to recurrence.}

Suppose $\ell(P)\le K$. Let $H=PC$ be a shortest completion of degree
$D$. By Lemma~\ref{completion:span}, $D\le D_K d$. Among the support
indices below $d$, with $d$ appended, take a longest consecutive gap.
It has length at least $d/K$ since $H(0)\ne0$. Split $H=A+S$ there,
so $u=\deg A<d$ and $w=\operatorname{ord}_0 S$ satisfies
$w-u\ge d/K$. In particular $P\nmid A$.

There is a polynomial $B$ divisible by $C$ with $L(B)=O_K(1)$,
$\deg B=O_K(d)$ and only torsion roots. In fact for the support
$n_1<\cdots<n_s$ of $H$, take
\[
      B=\prod_{i<j}(1-z^{J(n_j-n_i)})^{s},\qquad
          J=\prod_{p\le s,\ p\ {\rm prime}}p.
\]
At a torsion zero of $H$ a minimal vanishing subsum has two terms
whose monomial ratio is a $J$-th root of unity by Mann's theorem.
No nonzero root has multiplicity $s$ or more, by the Vandermonde
matrix on the exponents obtained from the first $s$ Euler derivatives,
starting at order zero. This proves divisibility.

Choose a bounded positive integer $k$ so large that
$k(w-u)>\deg B+3d$. Form
\[
 V=B\sum_{j=0}^{k-1} A^{k-1-j}(-S)^j,\qquad
 PV=(B/C)(A^k-(-S)^k).
\]
Here $L(V)\le L(B) kK^{k-1}$. The first block $(B/C)A^k$ has degree
$l=\deg(B/C)+ku$. The second starts after $l+3d$. If $l<d-1$
we use zero coefficients at negative indices. Take the $3d$ successive
coefficients of $V$ starting at $l+1-d$. Their convolution equations
use exactly the coefficients of $PV$ at indices $l+1,\ldots,l+2d$,
which vanish.
If all selected coefficients were zero, the terms of $V$ strictly
before this interval, multiplied by $P$, would be exactly the first
block of $PV$. This is impossible since $P$ divides neither $B/C$
nor $A$. This proves the claimed integer bound. A nonzero solution
stays nonzero on any consecutive subwindow of length at least $d$,
by propagation from either end using $p_0p_d\ne0$.

\emph{From recurrence to completion.}

Let $N=\lceil(2+\delta)d\rceil$ and use a solution $v$ of length $N$
and bounded cost. Set $V=\sum_{j<N}v_jz^j$. The equations give
\[
           PV=Q+O(z^N),\qquad \deg Q<d,\qquad Q\ne0.
\]
Indeed if $Q=0$, invertibility at zero gives $V=0$. Hence $Q,P$
are coprime. It suffices to find nonzero integral polynomials $A,B$
of bounded length with $AP+BQ=0$: Corollary~\ref{completion:reduce} then applies
to $(P,Q)$, whose common content is one since $P$ is primitive.

Let $S=\operatorname{supp} V\cup\{0\}$, $I=[0,N-d)\cap{\mathbb{Z}}$, $J=[0,N)\cap{\mathbb{Z}}$.
Choose $\eta>0$ with $(1+\eta)(2+\delta)/(1+\delta)<2$.
There exists a nonempty finite $G\subset{\mathbb{Z}}$ of bounded size with
$|G+S|\le(1+\eta)|G|$. Indeed the iterated sumsets $jS$ grow at
most as $(j+1)^{|S|}$, so some bounded step has the required ratio.
For $F_t=(G+t)\cap I$ one has
\[
 \sum_t|(F_t+S)\cap J|\le N|G+S|,\qquad
 \sum_t |F_t|=(N-d)|G|.
\]
Thus some nonempty $F=F_t$ satisfies $|(F+S)\cap J|<2|F|$.
The $2|F|$ columns $z^f,z^fV$ modulo $z^N$, $f\in F$, are supported
on fewer than $2|F|$ rows. They have bounded integer entries.
A minimal dependence has bounded integer coefficients by minors.
It gives $A+BV=O(z^N)$, with $A,B$ supported in $F$. Multiplication
by $P$ gives $AP+BQ=O(z^N)$, hence exact equality by degree.
Neither polynomial in the relation can vanish. This finishes the proof.

\end{proof}

A bound on $c(P)$ in terms of $M(P)$ alone would imply Smyth's
Conjecture 19 in every dimension. Indeed, bounded lengths give a
positive gap above one by Smyth's length theorem, so within a fixed
measure bound there could be only boundedly many noncyclotomic
factors, counted with multiplicity. Multiply their short completions,
discard cyclotomic factors and restore content. For a multivariate input,
specialize to one variable by separating maps and lift these bounded
representatives by Lemma~\ref{completion:lift}; their measures converge to the
original value. The desired finite lists of coefficients follow.
The bound on $c(P)$ itself remains open.

\subsection{Rational support and the first excess moment}
Extend $p_i$ by zero outside $[0,d]$. For $N>d$ put
\[
 A_N=(p_{j-i})_{d\le j<N,\ 0\le i<N},\qquad
 \sigma_N(P)=\min_{0\ne v\in\ker_{\mathbb Q} A_N}
                      |\operatorname{supp}v|.
\]
Thus $\sigma_N$ is the least number of dependent columns, unchanged
over $\mathbb C$. Over any coefficient ring we identify $v$ with
$V=\sum_{i<N}v_i z^i$; the equations say $PV\equiv Q\bmod z^N$ with
$\deg Q<d$. Write $[\,\cdot\,]_{<N}$ for truncation.

\begin{theorem}[Rational support]\label{completion:rational-support}
Let $P\in\mathbb Z[z]$ be primitive irreducible of degree $d\ge1$
with $P(0)\ne0$, allowing cyclotomic $P$ in this theorem. For fixed
$0<\delta\le1$, $s\in\mathbb Z_{\ge1}$ and $N=\lceil(2+\delta)d\rceil$,
\[
 \sigma_N(P)\le c(P),\qquad
 \sigma_N(P)\le s\ \Longrightarrow\ c(P)\le(2M(P))^{C(s,\delta)}
\]
with effective $C$. The output need not have the original support.
Thus on bounded-measure families of noncyclotomic inputs, bounded
$\sigma_N$, bounded $c(P)$ and bounded $\ell(P)$ are equivalent.
\end{theorem}

\begin{proof}
Restriction of a shortest integral solution gives the first inequality
by propagation. For the converse choose a rational solution $V$ of
support $I$, $|I|\le s$. Since $P(0)\ne0$, $Q\ne0$, so $(P,Q)=1$.
The translate argument in Theorem~\ref{completion:rec} uses only the
support to produce $GQ=AP$ with $G\ne0$, both degrees $<N-d\le2d$
and both term counts bounded. Indeed one may take at most
$\binom{J+s}{s}$ terms each, where $(1+\eta)^J>\binom{J+s}{s}$
for the $\eta$ chosen there, since $|j(I\cup\{0\})|\le\binom{j+s}{s}$.
In particular $P\mid G$.

We use the following height estimate twice. If a matrix over a number
field has rationally defined kernel, choose $r$ independent rows
spanning its row space. Suppose the entries of row $i$ at place $v$
have modulus at most $H_{iv}\ge1$, with
$\sum_v n_v\log H_{iv}\le b_i$ for normalized local degrees $n_v$.
There is a basis of primitive integral kernel vectors of length at most
$(r+1)!\exp(\sum b_i)$. Indeed adjoin one free column at a time to
the pivot columns. The signed minors define a projectively rational
vector by uniqueness; their maximum modulus is at most
$\prod_i H_{iv}$ times $r!$ at infinity and without the factorial
elsewhere. By the product formula the weighted product bounds the
largest primitive coordinate. For rank zero use coordinate vectors.

Take a minimal subsupport of $G$ carrying a multiple of $P$, shifted to
start at zero. Evaluation of its $t$ monomials at all conjugates $\alpha$
of a root of $P$ has rational kernel by division, of dimension one by
minimality. Each row costs at most $2d\,h_{\rm Weil}(\alpha)=2\log M(P)$
by primitivity and the Gauss norm formula. Hence we have
\[
 B=PR\in\mathbb Z[z]\ \text{primitive},\quad B(0)\ne0,\quad
 d\le b=\deg B<N-d\le2d,\qquad K=L(B)\le t!\,M(P)^{2(t-1)} .
\]
In particular $R$ is primitive and $P\nmid R$.

For later use let $B=PR$ be any such primitive $t$-term multiple
with $B(0)\ne0$, $P\nmid R$, and let $m>b$ be any window length.
For positions $I\subset[0,m)$ form $U_i=[z^iB]_{<m}$,
$U(w)=\sum_{i\in I}w_i U_i$, and impose
\begin{equation}\label{completion:cuts}
 [z^j]U(w)=0\quad(b\le j<m),\qquad
 \beta^{-m}U(w)(\beta)=0\quad(R(\beta)=0).
\end{equation}
The kernel is rational since the second condition means divisibility
by the squarefree part of $R$. All entries are algebraic integers
with every conjugate bounded by $K$: for $|\beta|_v\ge1$ use the
retained terms after scaling, for $|\beta|_v<1$ the negative of the
discarded terms, since $B(\beta)=0$. Thus each row costs at most $\log K$.

For $m=N$ and our original $I$, $U(v)=RQ$ by truncation, and $P\nmid RQ$.
Some basis vector $w$ of \eqref{completion:cuts} therefore satisfies
$P\nmid U(w)$ and $\|w\|_1\le s!K^{s-1}$. If $R$ is squarefree,
$U(w)=RQ'$ with $\deg Q'<d$; cancelling $R$ modulo $z^N$ gives an
integral solution on the allowed positions themselves.

In general, whenever such a $w$ exists, put $E=U(w)^{t-1}$.
By the Euler derivative Vandermonde bound, $R\mid E$ integrally,
$P\nmid E$, $\deg E<(t-1)b$ and $L(E)\le(K\|w\|_1)^{t-1}$.
Split $B=A+S$ as in Theorem~\ref{completion:rec} at a gap of size
$g\ge d/t$ with $u=\deg A<d$. Choose $kg>\deg E+3d$ and use
\[
 Z=E\sum_{j=0}^{k-1}A^{k-1-j}(-S)^j,\qquad
 PZ=(E/R)(A^k-(-S)^k).
\]
Starting at $1-d+\deg(E/R)+ku$, the same $3d$-coefficient argument
works: the first block is not divisible by $P$. Thus
$c(P)\le kK^{k-1}(K\|w\|_1)^{t-1}$. Here $b<2d$, so $k=t(2t+4)$
suffices. The equivalence follows from Theorem~\ref{completion:rec}.
\end{proof}

For the columns $a_i$ of $A_{3d}$, let $x$ be Haar uniform on
$(\mathbb R/\mathbb Z)^{2d}$ and $t_i$ independent uniform angles
modulo one. Put $Y=\sum_i2\cos(2\pi a_i\cdot x)$ and
$Y_0=\sum_i2\cos(2\pi t_i)$. Then
\[
 c(P)=\min\{j\ge1:\mathbb E Y^j>\mathbb E Y_0^j\}.
\]
Indeed expansion counts ordered signed words whose signed multiplicities
form a kernel vector; the independent model counts just the zero vector.
By character orthogonality $\sigma_{3d}$ is the smallest size of a
sublist of angles failing joint uniformity. Bounded size thus forces
bounded first excess order at bounded measure. The measure restriction
matters: for $P=z^d-b$ with $b$ prime the three blocks are
$(b^2u,bu,u)$, giving $\sigma_{3d}=3$ and $c(P)=b^2+b+1$.

\subsection{Transfer from one prime power}
\begin{theorem}[Local transfer]\label{completion:power-transfer}
Fix $T\ge1$, $s\in\mathbb Z_{\ge1}$, $0<\delta\le1$. Let $P$ be as in
Theorem~\ref{completion:rational-support}, now noncyclotomic with
$M(P)\le T$, and $N=\lceil(2+\delta)d\rceil$. There are $C,D\ge1$
depending only on $T,s,\delta$ such that, for a prime $p\nmid p_0p_d$
and an integer $e\ge1$,
\[
 p^e>D,\quad A_Nv=0\pmod {p^e},\quad
 |\operatorname{supp}_{\mathbb Z/p^e\mathbb Z}v|\le s,\quad
 v\not\equiv0\pmod p
 \quad\Longrightarrow\quad c(P)\le C .
\]
One prime power per polynomial suffices, without compatibility
between depths. In particular a single
sufficiently large prime suffices since $|p_0|,|p_d|\le T$.
No separability, irreducibility or discriminant condition modulo $p$
is imposed. Neither the positions nor the coefficients have to lift.
\end{theorem}

Retain the hypotheses on $P,p,e$ of Theorem~\ref{completion:power-transfer}
without any size condition on $p^e$. Bars denote residue-field reduction,
not reduction modulo $p^e$.
Use $v_p(p)=1$, $v_p(0)=+\infty$. In
$\mathcal A=\mathbb Z_p[z]/(P)$, free of rank $d$, suppose
$GQ\in p^e\mathcal A$ for $G,Q\in\mathbb Z_p[z]$. Then
\begin{equation}\label{completion:depth}
 \sum_{P(\alpha)=0}\min(e,v_p(G(\alpha)))\ge re,\qquad
 r=d-\deg\gcd(\overline P,\overline Q).
\end{equation}
Indeed multiplication by $Q$ has rank $r$ in reduction (its kernel
consists of multiples of $\overline P/\gcd(\overline P,\overline Q)$).
Extend $r$ images to an integral basis. In it the first $r$ columns of
multiplication by $G$ vanish modulo $p^e$, so every $j$-minor has
valuation at least $e\max(0,j-d+r)$. The same holds for the coefficient
of $Y^{d-j}$ in its characteristic polynomial $\prod_\alpha(Y-G(\alpha))$.
Substitution $Y=p^e X$ gives every coefficient valuation at least $re$;
Gauss multiplicativity gives \eqref{completion:depth} at any chosen
place above $p$.

\begin{lemma}\label{completion:many-roots}
Suppose $G\in\mathbb Z[z]$, $\overline G\ne0$, has at most $t$ terms
and degree $\le L_0d$, and the left side of \eqref{completion:depth}
is at least $\rho de$ at every place over $p$, with $0<\rho\le1$.
For $p^e$ sufficiently large in terms of $T,t,L_0,\rho$, $P$ has a
primitive integral multiple $H$ with $H(0)\ne0$, $L(H)=O(1)$ and
$\deg H=O(d)$ in those parameters. In particular for $e=1$ it suffices
that $\deg\gcd(\overline P,\overline G)\ge\rho d$.
\end{lemma}
\begin{proof}
For the last assertion lift $Q$ from $\overline P/\gcd(\overline P,\overline G)$
and use \eqref{completion:depth}. For the general assertion let
$n_1,\ldots,n_q$ be the exponents of $G$, and form rows
$x_i=(\alpha_i^{n_j})_j$ for all conjugates of a root of $P$.
At each place over $p$, all $\alpha_i$ are units and at least
$\rho d/2$ indices satisfy $v_p(G(\alpha_i))\ge\rho e/2$.
Some proper subspace in characteristic zero contains at least $\rho d/4$
rows, counting indices. Otherwise, sampling $q$ indices independently
and uniformly, the probability at each such place of selecting
independent rows all satisfying that bound is at least $(\rho/4)^q$:
at every step avoid the previous span. The determinant then has
valuation $\ge\rho e/2$, by replacing a column with unit coefficient
in $G$ by the combination given by $G$. Averaging over places with
normalized local weights (sum one over $p$), counting zero determinants
as contributing zero, gives a nonzero determinant with weighted
valuation at least $(\rho/2)(\rho/4)^q e$. Multiplication by $\log p$
contradicts its height bound $\log(q!)+qL_0\log T$ for large $p^e$,
by the product formula and $d\,h_{\rm Weil}(\alpha_i)=\log M(P)$.

Measure a space by the fraction of indices it contains. Starting with
the span of these rows and $a=\rho/4$, whenever a proper subspace has
mass $\ge a^2/2$, pass to the span of its rows and replace $a$ by
$a^2/2$. After at most $q$ steps the resulting space $W$ has mass
$b\ge a$, and distinct Galois translates intersect in mass $\le a^2/2$.
If there are $m$ translates, Cauchy--Schwarz on their indicators gives
$m^2b^2\le mb+m(m-1)a^2/2$, hence $m\le2/b$. They cover all indices
by transitivity. Choose the first available pivot columns for $W$
and express the first free column in them. This normalized relation
is fixed by the stabilizer of $W$ and has projective log height
$\le\log(q!)+qL_0\log T$ by the same minor estimate. As coefficients
on the $z^{n_j}$ it defines a polynomial vanishing on the associated
roots. Multiply its distinct-space translates: the product is rational,
vanishes on all roots, has at most $q^m$ terms and degree $\le mL_0d$.
Its projective height is bounded by submultiplicativity at finite places
and an extra factor at most $q^m$ at infinity. Primitive normalization
and removal of powers of $z$ give $H$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{completion:power-transfer}]
Work first modulo $p^e$. Write $PV\equiv Q\bmod z^N$, $\deg Q<d$.
The reduction of $Q$ is nonzero. The reduced fraction
$\overline Q/\overline P$ has denominator degree $r$ as in
\eqref{completion:depth}. Its recurrence of order $r$ propagates
$r$ consecutive zeros in both directions since both ends are nonzero.
Hence $N\le(s+1)r-1$ and $r\ge\lambda d$, $\lambda=1/(s+1)$.
The same translate argument as before gives
\begin{equation}\label{completion:local-fraction}
 PA=GQ\bmod p^e,\qquad \deg A,\deg G<N-d,\qquad \overline G\ne0,
\end{equation}
with bounded term counts. Indeed lift the matrix with fewer rows than
columns to $\mathbb Z_p$, solve over $\mathbb Q_p$ and scale to a
primitive integral relation before reducing. A zero $\overline G$
would force $\overline A=0$, contradicting primitivity. Lift $G$ on
its support to ordinary integers. By \eqref{completion:depth} and
Lemma~\ref{completion:many-roots} we obtain $H$.

\emph{Repeated factors.} We use the following consequence of
Amoroso--Sombra--Zannier, \emph{Unlikely intersections and multiple
roots of sparse polynomials}, Theorem 1.1. For a bounded-length
integral $H$ with $H(0)\ne0$, boundedly many primitive integral $W$
of bounded length, with $W(0)\ne0$ and $W^2\mid H$, cover all its
repeated noncyclotomic irreducible factors. Indeed for each fixed
coefficient list the theorem expresses the exponent vector at a
multiple nontorsion root as $Mv$ for one of finitely many integral
matrices of full column rank. The lifted root lies on a repeated
factor of the polynomial with the same coefficients and exponent
rows of $M$ (constant term unchanged). Collect conjugates, specialize
each primitive repeated rational factor along the uniquely determined
$v$, and remove monomials and content. No factor specializes to zero
since $H\ne0$. Length cannot increase on specialization and the
specialized square divides $H$ by Gauss's lemma. A common divisor $g$
of the exponents may first be removed: a nonzero multiple root maps
to a multiple root under $z\mapsto z^g$, and one then replaces $v$ by $gv$.

While $P^2\mid H$, replace $H$ by such a $W$ containing $P$.
The new degree is at most half the old one and stays $\ge d$, so after boundedly many
steps we have primitive $B=PR$, $P\nmid R$, $B(0)\ne0$, $K=L(B)=O(1)$,
$b=\deg B=O(d)$. There is also an integral $H_*$ coprime to $P$, of
bounded length and degree $O(d)$, containing every repeated factor of
$B$ to full multiplicity. Take the product of the $W$ just described
for $B$ and all $1-z^{m|i-j|}$ for distinct support pairs of $B$,
where $m$ is the product of primes $\le K$. Raise it to the power
$K$: Mann's theorem covers torsion roots and Vandermonde bounds their
multiplicities. No $W$ contains the now simple factor $P$.

\emph{Extending the window.} We give the argument for any identity
$PA=GQ$ as in \eqref{completion:local-fraction} with bounded term counts,
$\deg A,\deg G\le L_0 d$, $\deg Q<d$ and $r\ge\lambda d$. It works
also over $\mathcal O/p^e\mathcal O$ for the integers of a finite
extension of $\mathbb Q_p$, with bars denoting residue-field reduction.
Fix an integer $J\ge3$. Let $j_0$ be the first unit index of $G$.
The span of $\overline G$ is at least $\lambda d$ by divisibility by
the reduced denominator. Split $G=D_0+S$ at a gap $g$ between successive
supported indices at or beyond $j_0$, retaining earlier nonunits in $D_0$,
so that
\[
 g\ge c_0d,\qquad 0\le u-j_0\le\lambda g/(4(J+2+L_0)),
 \qquad u=\deg D_0 .
\]
Indeed otherwise each next offset from $j_0$ is at most
$(1+4(J+2+L_0)/\lambda)$ times the previous one plus $c_0d$.
Boundedly many steps cannot reach $\lambda d$ for sufficiently small
fixed $c_0>0$. Put $k=\lceil(J+2)d/g\rceil$ and form
\[
 Z=A\sum_{j=0}^{k-1}D_0^{k-1-j}(-S)^j,\qquad
 PZ=Q(D_0^k-(-S)^k).
\]
Read $m=Jd$ coefficients from $a=ku$ as $\widetilde V$. The two
blocks end before $a+d$ and start at or beyond $a+(J+2)d$,
respectively. Thus $P\widetilde V\equiv\widetilde Q\bmod z^m$ with
$\widetilde Q=z^{-a}(QD_0^k-P[Z]_{<a})$ of degree $<d$.
Modulo $\overline P$, $z$ is a unit and $z^{-j_0}\overline D_0$
has degree at most $u-j_0$. Hence
\begin{equation}\label{completion:extended}
 d-\deg\gcd(\overline P,\overline{\widetilde Q})
 \ge r-k(u-j_0)\ge\lambda d/2 .
\end{equation}
In particular $\widetilde V$ has a unit entry and bounded support,
since $k$ is bounded.

\emph{Lifting the cut equations.} Return to the base ring and take
fixed $J$ large enough that $m=Jd>b$. Use \eqref{completion:cuts} with
$I=\operatorname{supp}\widetilde V$ modulo $p^e$.
At every place above $p$ the lifted vector solves those equations to
valuation at least $e$. Indeed for integral lifts,
\[
 U(\widetilde V)=R\widetilde Q+p^e[RZ_1]_{<m},
 \qquad Z_1\in\mathbb Z_p[z],
\]
by truncating $P\widetilde V$ and using $\deg(R\widetilde Q)<b$.
Even if $|\beta|_p<1$, $\beta^{-m}[RZ_1]_{<m}(\beta)$ is integral:
use the discarded tail at the root $\beta$ of $R$; otherwise use the
retained part.

For a nonzero maximal rank minor $\Delta$ (one at rank zero), some
place above $p$ satisfies
$v_p(\Delta)\log p\le C_2=\log(|I|!\,K^{|I|})$ by integrality,
the conjugate bounds and the product formula. At that place keep the
free coordinates fixed and solve the pivot equations exactly. By the
adjugate formula the new solution $w$ differs from the lift by entries
of valuation at least $\xi=e-C_2/\log p>0$. It solves every row by rank.

Suppose all characteristic-zero solutions satisfy $P\mid U(w)$.
This condition extends to the local field by linearity. Then
$B\mid H_*U(w)$ by \eqref{completion:cuts} and the repeated factors
in $H_*$. The quotient $Y$ is integral locally by primitivity of $B$
and Gauss multiplicativity. Substitution of the lifted vector gives
$R(H_*\widetilde Q-PY)$ of coefficient valuations at least $\xi$.
Cancel the primitive $R$ by the Gauss norm, then divide by $P$,
whose leading coefficient is a unit. The remainder of $H_*\widetilde Q$
has coefficients in $\mathbb Z_p$, so their valuations are at least
$e'=\lceil\xi\rceil$ even at a ramified place. Applying
\eqref{completion:depth} and \eqref{completion:extended}, we obtain
\[
 \tfrac12\lambda d(e\log p-C_2)
 \le\log|\operatorname{Res}(P,H_*)|
 \le (\deg H_*)\log T+d\log L(H_*)=O(d).
\]
Indeed the nonzero integer resultant has $p$-valuation at least
$\lambda de'/2$ since $p\nmid p_d$. This is impossible for sufficiently
large $p^e$. Thus some primitive integral basis vector of
\eqref{completion:cuts} has $P\nmid U(w)$ and bounded length by the
minor estimate. The final construction in
Theorem~\ref{completion:rational-support} applies unchanged with
$b=O(d)$, choosing bounded $k$ so that $kg>\deg E+3d$.
\end{proof}

\paragraph{Smith factors and extensions.}
For a nonempty set $I$ of at most $s$ columns let $g_I$ be the gcd of
the full-column minors, zero at deficient rank. If $c(P)>C$ in
Theorem~\ref{completion:power-transfer}, then $g_I>0$ and its part
prime to $p_0p_d$ divides $\operatorname{lcm}(1,\ldots,\lfloor D\rfloor)^s$.
Indeed rank deficiency gives primitive relations at all depths;
otherwise a relation with a unit coordinate exists precisely when
the largest Smith factor is divisible by $p^e$. This follows by
unimodular diagonalization and holds even over $\mathcal O/p^e\mathcal O$:
a unit coordinate forces its diagonal entry into $p^e\mathcal O$,
so the corresponding coordinate vector works over the base ring.
Conversely, a shortest integral vector at $3d$ is primitive; at each
prime not dividing the endpoints its restriction to any $N$ consecutive
positions remains nonzero modulo $p$ by propagation. It therefore
provides witnesses at every depth with support at most $c(P)$.

\paragraph{Sparse Laurent fractions.}
In fact, for the same $P$ and unit endpoints at $p$, it suffices over
$\mathcal O/p^e\mathcal O$ to have $PA=GQ$ with $A,G$ Laurent
polynomials of at most $s$ terms each, $\overline G\ne0$,
$Q$ a polynomial of degree $<d$ and
$d-\deg\gcd(\overline P,\overline Q)\ge\lambda d$ for fixed $\lambda>0$.
The exponents are unrestricted. Split the union of the two supports
at gaps $>d$: the products occupy disjoint intervals, so each block
gives an identity. Keep one with $\overline G$ nonzero and shift
both lists together so their union starts at zero. The degrees are
now $\le2sd$. The window extension with $J=3$ gives a vector with a
unit entry on boundedly many positions. Descend by Smith form and use
Theorem~\ref{completion:power-transfer} with $\delta=1$: both the
threshold for $p^e$ and the bound on $c(P)$ depend only on $T,s,\lambda$.

\subsection{A local test for the Salem trace polynomial}
Let $P$ be the minimal polynomial of a Salem number $\tau\in(1,T]$,
$d=2n$, $P=z^n f(t)$ with $t=z+z^{-1}$. Count terms in the basis
$1,C_1,C_2,\ldots$, where $C_j(t)=z^j+z^{-j}$ for $j\ge1$.
These monic polynomials have degrees $j$; symmetric Laurent polynomials
expand uniquely in this basis over any ring by pairing opposite powers.

\begin{theorem}[Trace fractions]\label{completion:trace-local}
Fix $T>1$, $s\in\mathbb Z_{\ge1}$ and $0<\rho\le1$. For any prime $p$
and integer $e\ge1$, let $\mathcal O$ be the ring of integers of any
finite extension of $\mathbb Q_p$. Over $\mathcal O/p^e\mathcal O$
suppose there exist polynomials $A,B,U$ in $t$ with at most $s$ terms
each in $A,B$, arbitrary indices, and
\begin{equation}\label{completion:trace-fraction}
 fA=BU,\qquad \overline B\ne0,\qquad \deg U<n,\qquad
 n-\deg\gcd(\overline f,\overline U)\ge\rho n .
\end{equation}
For $p^e$ sufficiently large in terms of $T,s,\rho$ this implies
$c(P)=O_{T,s,\rho}(1)$. Conversely bounded $c(P)$ on a family gives
common $s,\rho$ for which \eqref{completion:trace-fraction} holds
at every prime and depth already over $\mathbb Z/p^e\mathbb Z$.
\end{theorem}
\begin{proof}
Substitution gives $PA(t)=B(t)Q$, $Q=z^n U(t)$ of degree $<d$.
The reduced denominator degree doubles exactly: coprimality survives
by B\'ezout in the Laurent ring, and a monic degree-$r$ polynomial
pulls back to span $2r$. Thus at least $\rho d$ degrees remain, with
multiplicity. The Laurent criterion applies since $M(P)=\tau$,
$p_0=p_d=1$ and $A(t),B(t)$ have at most $2s$ Laurent terms each.

Conversely suppose $c(P)\le h$. Reduce a primitive shortest vector
at $3d$ and use \eqref{completion:local-fraction} with $\delta=1$ and
remaining denominator degree at least $\lambda d$, $\lambda=1/(h+1)$.
Write $a=A$, $b=G$, $q=z^{-n}Q$;
then $f(t)a=bq$. With $*$ denoting inversion of $z$, for $j=0,1$ put
\[
 q_j=z^jq+z^{-j}q^*,\qquad
 f(t)(z^jab^*+z^{-j}a^*b)=bb^*q_j .
\]
The parenthesis and $bb^*$ are symmetric with bounded term counts,
and $\overline{bb^*}\ne0$. Since $q$ is supported in $[-n,n-1]$,
each $q_j$ has degree at most $n$ in $t$. Subtract its degree-$n$
coefficient times $f$ and the same scalar times $bb^*$ from the
parenthesis. This gives the required degree without division by two.
If the resulting denominator degrees after reduction are $r_0,r_1$,
then $2r_0+2r_1\ge\lambda d-2$: before adjustment,
$q_1-z^{-1}q_0=(z-z^{-1})q$, and multiplying by $z-z^{-1}$ cancels
at most two degrees, also in characteristic two. The adjustments
do not affect denominators, and the denominator of a sum divides
their product. Thus for $d\ge4/\lambda$ one choice gives
$r_j\ge(\lambda/4)n$; in smaller degrees take $A=U=1$, $B=f$.
\end{proof}

In particular a divisor $B$ of $f$ at that precision with unit leading
coefficient, degree $\ge\rho n$ and bounded term count suffices:
take $A=1$, $U=f/B$. The local density equivalence proved below
therefore reduces the interval question to existence of
\eqref{completion:trace-fraction} with uniform $s,\rho$ for each $T$,
at one sufficiently high precision per input, even with $p=2$ fixed.
The transfer does not establish this existence.

\paragraph{Checks.}
For $P=1+z-z^3-z^4-z^5-z^6-z^7+z^9+z^{10}$ one has
$f=t^5+t^4-5t^3-5t^2+4t+3$ and $(t-1)f=C_6-C_1-1$ by expansion,
so $U=1$ retains the entire denominator. Here $\sigma_{30}=c(P)=9$.
Indeed the vector with $+1$ at $1,5,12$, $-1$ at $13,20,24,26,27,29$
and zeros elsewhere solves the equations. For the lower bound enumerate
all nonzero vectors of ten initial entries over $\mathbb F_2$ or $\mathbb F_3$
and successively set $v_j=-\sum_{i=1}^{10}p_i v_{j-i}$ for $10\le j<30$.
Of $1023$ and $59048$ initial vectors respectively none gives fewer
than nine nonzeros, excluding smaller rational supports by primitive
normalization. Thus the primitive minimum support is also nine at
every depth at these two primes. A primitive nine-term relation
cannot lose a term modulo two. Only ten binary words have weight
nine. On their supports the rational column ranks are eight in
four cases and nine in six, so exactly four supports lift.

At shallow precision positions can fail to lift. For
$P=1-az+z^2-az^3+z^4$, $a=2,4,8,16,32,64$, repeating
$(1,0,-1,0,0,0)$ twice solves the equations modulo $a$.
Over $\mathbb Q$, exact elimination on the subsets of the twelve
columns gives rank six on all six-element sets and rank below seven
on $\{0,1,2,3,4,7,9\}$. This family has unbounded measure as
$a\to\infty$ since $a\le4M(P)$.

\section{Rational models of a prefix}

Write $m=\log M$ for logarithmic Mahler measure, $L$ for the sum of
absolute coefficients. We consider a primitive irreducible
$P\in{\mathbb{Z}}[z]$ of degree $d$ with $P(0)\ne0$, $m(P)\le T$. Given $k\le d$,
call $A/B$ a rational model of its prefix if $A,B\in{\mathbb{Z}}[z]$ are coprime
in ${\mathbb{Z}}[z]$, $B(0)\ne0$ and
\begin{equation}\label{completion:match}
         PB-A=O(z^k),\qquad \max(\deg A,\deg B)=r<k .
\end{equation}
This is a linear recurrence condition on the coefficients. No size
bound on the coefficients or measure of the model is part of the definition.
Let $R$ be the primitive polynomial with precisely the distinct roots
of $AB$, each once. Put $s=\deg R$.

\begin{theorem}\label{completion:prefixthm}
Fix $T,{\varepsilon},K>0$ and assume $k\ge{\varepsilon} d$. Each of the following
conditions on a model suffices for a cyclotomic completion of $P$
of uniformly bounded length.
\begin{enumerate}
\item $r\le K\sqrt d/\log(2d)$. Multiplicities are unrestricted.
\item $s\le Kd/\log(2d)$, $\deg B\le Kd/\log^3(2d)$, and each
noncyclotomic irreducible factor of $B$ has multiplicity at most $K$.
There is no restriction on multiplicities in $A$ or on $\deg A$
apart from \eqref{completion:match}.
\end{enumerate}
In the second case the condition on $\deg B$ can be dropped when $B$
is cyclotomic. It can also be replaced by $\deg B=o(d(\log\log d/\log d)^3)$
for a sequence, with the bound then uniform beyond a sequence-dependent threshold.
\end{theorem}

\section{An adelic Hankel bound}
\begin{proposition}\label{completion:hankel}
Even without irreducibility, for primitive integral $P$ with $P(0)\ne0$,
if $2s<k$ then
\[
  \boxed{\quad (k-2s)m(R)\ \le\ k m(P)+
     \log\!\left[\binom{k-s}{s}^{1/2}\binom ds(s!)^2\right].\quad}
\]
\end{proposition}
\begin{proof}
The assertion for $s=0$ is immediate. Write
$P=P(0)\prod_{l=1}^d(1-\lambda_l z)$ and
$A/B=P(0)\prod_{l=1}^s(1-\gamma_l z)^{e_l}$, where $\gamma_l$
are distinct and nonzero and $e_l$ are nonzero signed integers.
Taking the logarithmic derivative and multiplying by $-z$ gives
\[
 t_j=\sum_l\lambda_l^j=\sum_l e_l\gamma_l^j,\qquad 1\le j<k.
\]
Let $N=k-s$ and let $H=(t_{i+j+1})_{0\le i<N,\,0\le j<s}$. The second
formula factors $H$ into two Vandermonde matrices with a nonsingular
diagonal between them. Its rank is $s$, and its column space over
${\mathbb{C}}$ is spanned by $(1,\gamma_l,\ldots,\gamma_l^{N-1})^t$.
Its orthogonal complement for the bilinear pairing is therefore the
space of coefficient vectors of multiples of $R^*(z)=z^s R(1/z)$
of degree less than $N$.

The complementary space has an integral basis of shifts of $R^*$ by
$0,\ldots,N-s-1$. Their maximal minors have gcd one since reduction
modulo every prime preserves full column rank by primitivity. Complementary
Pl\"ucker coordinates agree up to signs and a common nonzero rational
scalar, by exterior duality. Thus, writing $\Delta$ for the vector of
maximal minors of $H$, its multiplicative height
$\|\Delta\|_2\prod_p\|\Delta\|_{p,\infty}$ equals the real volume of
these shifts. Here $|p|_p=p^{-1}$. The volume is at least
$\exp((N-s)m(R))$. Indeed each Gram--Schmidt distance is an $L^2$
norm of $R^*$ times a monic polynomial, at least $M(R)$ by Jensen.

Use instead the first formula for $t_j$. In a splitting field each minor
expands by Cauchy--Binet over $\binom ds$ subsets of indices. Each term
is a product of two determinants and expands into at most $(s!)^2$
monomials. Each chosen root occurs to a power at most $k-1$.
Consequently at every place its absolute value is bounded by
$\prod_{l=1}^d\max(1,|\lambda_l|_v)^k$, times the displayed combinatorial
factor $\binom ds(s!)^2$ at infinity only. There are $\binom Ns$
minors. The product of the local root bounds, with the usual normalized
weights on the field, is $M(P)^k$ by the product formula for $P(0)$,
Gauss multiplicativity and primitivity. This proves the estimate.
\end{proof}

In particular the radical of a rational prefix with
$s=O(d/\log d)$ and $k\gg d$ has bounded measure. The signed exponents
in the logarithmic derivative have disappeared. Only the denominator needs a multiplicity condition in our next argument.

\section{A second bound allowing arbitrary multiplicities}
First record an elementary estimate for the input. If $P$ is squarefree
and $m(P)\le T$, then
\begin{equation}\label{completion:size}
                    \log L(P)\ll_T\sqrt d\log(2d).
\end{equation}
Here are details. Fold each root $\alpha_i$ to
$b_i=\alpha_i/\max(1,|\alpha_i|)^2$. Write $\rho=e^{-1/d}$. The inequalities
\[
 |\alpha_i-\alpha_j|\le
  \max(1,|\alpha_i|)\max(1,|\alpha_j|)\rho^{-1/2}
          |1-\rho b_i\overline b_j|
\]
follow by squaring at $\rho=1$ and using
$|1-\rho z|^2-\rho|1-z|^2=(1-\rho)(1-\rho |z|^2)$.
Multiply over ordered pairs $i\ne j$ and use the nonzero integer
discriminant, including its leading coefficient. Restoring the diagonal
at cost $d\log(1/(1-\rho))$ gives
\[
 \sum_{j\ge1}\frac{\rho^j}{j}\left|\sum_i b_i^j\right|^2
       \le 2(d-1)T+(d-1)/2+d\log(1/(1-\rho)).
\]
On the unit circle the folded factors have the same normalized modulus.
Replacing each by its $\rho$-damping costs at most $1/2$ in total log
modulus by the same squared identity. The damped logarithm is bounded
above by $T$ plus the square root of the displayed energy times
$\sqrt{\log(1/(1-\rho))}$ by Cauchy--Schwarz. Bound every coefficient
by the sup norm to get \eqref{completion:size}.

\begin{lemma}\label{completion:res}
In \eqref{completion:match}, $B$ is primitive, and
\[
              (k-r)m(B)\le (\deg B)\log L(PB).
\]
\end{lemma}
\begin{proof}
Any prime dividing the content of $B$ would divide every coefficient
of $A$. At every root $\beta$ of $B$ use $A(\beta)=-(PB-A)(\beta)$.
For $|\beta|_v<1$ the right side is bounded by $|\beta|_v^k$, with a
factor $L(PB)$ at infinity. For $|\beta|_v\ge1$ use $A$ directly to
get $|\beta|_v^r$, again with that same archimedean factor.
The product of $|A(\beta)|_v$ over all places is one. Multiplying over
the roots, the inner and outer sums of absolute logs both equal
$m(B)$ by primitivity and the product formula. This proves the lemma.
\end{proof}

Suppose now that $r\le K\sqrt d/\log(2d)$. Since
$\log L(B)\le m(B)+r\log 2$, the lemma and \eqref{completion:size} show
$m(B)=O_{T,K,{\varepsilon}}(1)$ for large $d$. Set
\[
 u=\frac{\log L(PB)+10(r+1)\log(2d)}{k},\qquad t=e^{-u}.
\]
Then $ru=O(1)$ and $u=o(1)$. On $|z|=t$, the tail $PB-A$ has modulus
at most $(2d)^{-10(r+1)}$. If $|A|>(2d)^{-6(r+1)}$ on this circle,
then $\log|A|\le\log|PB|+\log 2$. Otherwise, for $r\ge1$, the integral
leading coefficient of $A$ shows that a root of $A$ is within
$(2d)^{-6}$ of the point in question. Thus the exceptional angles have
probability $O(r d^{-6})$, and for constant $A$ there are none.
The negative part of $\log|PB(tz)|$ has $L^2$ norm $O(d+r)$ on the
unit circle. Indeed its mean logarithm is nonnegative by the constant
term, and each centered linear log factor has bounded $L^2$ norm by
its Fourier series. On the exceptional set $\log|A|$ is negative.
Cauchy--Schwarz now gives
\[
 m(A)\le ru+m(A(tz))\le ru+m(PB)+\log 2+o(1)=O_{T,K,{\varepsilon}}(1),
\]
where the two radial comparisons follow from Jensen.

\section{From high order contact to a common completion}
First we show why a bound on just $3D$ coefficients suffices.
We then obtain that bound by moving the circle of integration
inwards near the interior roots.

\begin{lemma}\label{completion:finite}
Suppose $P,Q$ are nonzero integral polynomials of degree at most $D\ge1$
and $V\in{\mathbb{C}}[[z]]$ has $V(0)=1$. Put $H=VP,\ K=VQ$. If
\[
                   \sum_{j=0}^{3D-1}(|H_j|^2+|K_j|^2)\le T^2
\]
for $T\ge1$, then $P/Q=U/W$ for nonzero integral polynomials
with $L(U)+L(W)\ll_T1$. If $P,Q$ are coprime, they admit a common
cyclotomic multiplier giving lengths bounded in terms of $T$.
\end{lemma}
\begin{proof}
Set $I=\{0,\dots,2D-1\}$, $J=\{0,\dots,3D-1\}$. For any finite
$S\subset J$ containing zero choose a finite nonempty $G\subset{\mathbb{Z}}$
with $|G+S|\le(10/9)|G|$ and size bounded in terms of $|S|$. Indeed
the iterated sumsets $jS$ grow at most as $(j+1)^{|S|}$, so a
bounded step with this growth ratio exists, starting from $0S=\{0\}$.
For $l\in{\mathbb{Z}}$ let $F_l=(G+l)\cap I$. Summing over $l$ gives
\[
 \sum_l |(F_l+S)\cap J|\le 3D|G+S|,\qquad
 \sum_l |F_l|=2D|G|.
\]
Consequently some nonempty $F=F_l$ of bounded size satisfies
$|(F+S)\cap J|\le(5/3)|F|$.
This slicing step keeps all original columns $z^fP,z^fQ$,
$f\in F$, supported in $J$.

Start with $S=\{0\}$. If the $b=2|F|$ columns are independent,
select the $b$ rows of first rank increases in ascending order.
Their determinant is a nonzero integer. Applying the common series
$V$ preserves this determinant since each earlier unselected row
is a combination of earlier selected rows and $V$ acts by a lower unitriangular
matrix. Write $R\subset J$ for the selected rows. At least
$a\ge b/6$ of them are outside $F+S$. They only read normalized
coefficients from $S'=((R-F)\cap J)\setminus S$.
If $\delta$ is their available energy, the sum of $|H_j|^2+|K_j|^2$
over $S'$, the sum of squared row norms there is at most $|F|\delta$.
The corresponding bound for the other rows is $|F|T^2$.
Hadamard and arithmetic-geometric means, with empty products allowed,
give $1\le 2^b T^{2(b-a)}\delta^a$, hence
$\delta\ge2^{-6}T^{-10}$. Adjoin $S'$ to $S$. Its size remains
bounded in terms of the previous size since $|S'|\le 2|F|^2$.
The energy budget forces dependence in a bounded number of steps.

For a minimal dependent sublist choose first rank-increase rows as
before. The signed maximal minors give a nonzero integral dependence.
Their absolute values are at most $T^{b-1}$ by the same normalization.
Shifts of just one of the inputs are independent, proving the quotient
assertion. The common content is at most $T$ by looking at the
first nonzero coefficient of either normalized series. Apply
Corollary~\ref{completion:reduce} to the coprime case.
\end{proof}

\begin{lemma}\label{completion:distinct}
Let $U,V$ be coprime integral polynomials with the same nonzero
constant term. Write $D=\deg U+\deg V$, $U-V=O(z^k)$ with $k\gg D$,
and suppose $m(V)$ and the measure logarithm of the primitive radical
of $U$ are bounded. Then $U,V$ have a common cyclotomic completion
of bounded length. In particular every nonzero root of $U$ has
bounded multiplicity.
\end{lemma}

\begin{proof}
Use $P,Q$ for $U,V$ divided by their common constant term, whose
absolute value is at most $M(V)$. Write $B$ for a fixed upper
bound on $m(V)+m(\operatorname{rad}U)$ with primitive radical.
The sum of the depths $-\log|\alpha|$ of the \emph{distinct}
interior roots of $PQ$ is at most $B$, by Jensen at zero.
If $k$ is bounded, so is $D$. For this case, $V$ and the primitive
radical of $U$ have bounded length by expansion in roots, all
multiplicities are at most $D$, and the content of $U$ divides
the bounded constant. We can thus take $k$ arbitrarily large
relative to $B$; the case $P=Q$ is trivial by coprimality.

Write $z=e^{-s+iy}$ with $s>0$. Angular distance is $\delta(x,y)$.
The Poisson operator ${\mathcal{P}}_s$ at radius $e^{-s}$ is normalized for
circle probability and also acts on finite measures. For $s\le1$ its
kernel is comparable to $s/(s+\delta)^2$.
A Lipschitz function $\rho$ with $0<\rho\le1$ and Lipschitz constant
one will give our contour $s=\rho(y)$.

For each distinct interior root $\alpha=e^{-v+i\theta}$ put
mass $v$ at $\theta$, forming a measure $\nu$ of mass at most $B$.

Counting all roots with multiplicity, put mass $1/D$
at the angle of every root, including exterior and boundary ones,
obtaining a probability measure $\omega$. Use
\[
  J_\gamma(x,s)=\int\frac{d\gamma(\theta)}{(s+\delta(x,\theta))^2},
  \qquad T_s(x)=sJ_\omega(x,s).
\]
Choose a sufficiently small $\eta>0$ depending on $B$ and a large
constant $A$. Take $r(x)$ to be the nonnegative solution of
$J_\nu(x,r)=\eta k$, with zero if the threshold is never reached.
The triangle inequality gives Lipschitz constant one. Set
\[
       \rho(x)=\max(A/k,r(x)),\qquad \rho\le A/k+\sqrt{B/(\eta k)}.
\]
In particular $\rho\le 1$ and $\int\rho\ll_{A,\eta}(1+B)/k$. Indeed at every $x$ with $r>0$
some $j\ge0$ satisfies
$\nu(B(x,2^jr))\gg\eta k(2^jr)^2/(j+1)^2$ by summing the inner
ball and dyadic rings. For fixed $j$, the covering lemma for intervals
selects disjoint such balls whose fivefold enlargements cover the centers,
each covered center assigned to a selected radius $R$ at least half the
radius of its ball. Use successive maximal selections in decreasing
dyadic radius ranges. The contribution to $\int r$ per selected radius
is $O(2^{-j}R^2)$ even if a ball is the whole circle. Sum first over
the disjoint balls, then use $\sum_j(j+1)^2/2^j<\infty$.

The distinct interior roots contribute the nonnegative Green sum
\[
 b(y,t)=\sum_{v>0}\frac12\log
 \frac{\cosh(t+v)-\cos(y-\theta)}{\cosh(t-v)-\cos(y-\theta)} .
\]

\begin{lemma}\label{completion:paths}
Fix $x$, let $R=\rho(x)$ and $S=4(B+2)$. Constants in the contour estimates may depend on $B$.
For every $R\le s\le S$ form the rectangle
$|y-x|\le 2s$, $s/2\le t\le 3s$. Its horizontal and vertical parameters
may be viewed in the real covering space. Outside a set of parameters
of length at most $s/100$ in each coordinate, every corresponding
full horizontal or vertical line segment satisfies $b(y,t)\le kt/16$.
\end{lemma}
\begin{proof}
For either orientation the integral over the transverse parameter
of the supremum along each line is at most
$C s^3 J_\nu(x,s)$. Here are details for a single root.
If $\delta(x,\theta)>4s$ or $v\notin[s/4,6s]$, its summand is
$\ll sv/(s+\delta(x,\theta))^2$, by writing the log as
$\tfrac12\log(1+2\sinh t\sinh v/(\cosh(t-v)-\cos(y-\theta)))$.
For $v>8S$, use that this expression is $O(t)$ and $s\le S$.
In the remaining near case use
$\tfrac12\log(1+Cs^2/(\delta(y,\theta)^2+(t-v)^2))$.
Keeping the transverse distance alone gives integral $O(s)$
in either direction, also for the bounded number of turns when
$s$ is large. This is $O(s^3v/(s+\delta(x,\theta))^2)$ as needed.
Use $J_\nu(x,s)\le\eta k$ and choose $\eta$ sufficiently small.
Markov's inequality at $ks/32$ proves the assertion.
\end{proof}

\paragraph{Decay on the selected lines.}
Consider
\[
 W(z)=\frac{z}{D}\left(\frac{P'}{P}-\frac{Q'}{Q}\right)
   =D^{-1}\sum_\alpha\sigma_\alpha\frac{z}{z-\alpha},
 \qquad W_t(y)=W(e^{-t+iy})
\]
with $\sigma=1$ for $P$ and $-1$ for $Q$. This vanishes to order
at least $k$ at zero. Since its poles are covered by the roots counted
in $b$, multiply by one Blaschke factor per distinct interior pole
and divide by $z^k$. Subharmonicity for the resulting analytic function
(boundary poles are simple, so radial powers below one converge in
$L^1$ by domination near each pole) with $\gamma=1/2$ gives
\[
       |W_t(y)|^\gamma\le
        \exp(\gamma(b(y,t)-kt)){\mathcal{P}}_t |W_0|^\gamma(y).
\]
We prove that on $b(y,t)\le kt/16$, $kt\ge A/2$, $t\le3S$,
\begin{equation}\label{completion:fast}
                  |W_t(y)|\ll e^{-kt/2} T_t(y).
\end{equation}

The following elementary estimate applies to a subset of root terms of
total mass $a$ in $W$, on any arc $|h|\le L\le 10$:
\[
      \int_{-L}^L |W_0^{\rm sub}(y+h)|^\gamma\,dh
                \ll L^{1-\gamma}a^\gamma .
\]
Split the terms by sign and by the side of the circle. Their kernels
are $1/(1-\alpha e^{-iy})$ or $1-1/(1-e^{iy}/\alpha)$.
Within each group the nonconstant fractions, after removal of any
minus sign, sum to a holomorphic function $F$ of $e^{iy}$ or $e^{-iy}$
with positive real part in the disk. Since
$\Re(F^\gamma)\ge\cos(\pi\gamma/2)|F|^\gamma$,
the Poisson mean of the boundary $\gamma$th power at depth $L$ is
$\ll (a/L)^\gamma$ by Fatou's lemma and positivity. The kernel is
$\gg1/L$ on the arc, proving the bound. This already proves \eqref{completion:fast}
for $1\le t\le3S$ since $T_t(y)\gg1$ there.

For $t<1$ split the Poisson average into arcs where
$L\le t+|h|\le2L$, $L=2^jt$, $j\ge0$, with $|h|\le\pi$.
Call the roots of angular distance at most $8L$ from $y$ near. Their
mass is $\ll L^2 T_t(y)/t$. The preceding estimate bounds their mean
boundary $\gamma$th power, with normalization $1/L$, by
$O((LT_t(y)/t)^\gamma)$. Their contribution at $z=e^{-t+iy}$
is $\ll (L/t) T_t(y)+e^{b(y,t)}T_t(y)$.
Indeed for angles of distance at most $t$, the kernel is
$O(e^b/t)$: for interior roots use
$|z-\alpha|=|1-\bar\alpha z|\exp(-G_\alpha(z))$
with $G_\alpha$ its Green term, and otherwise use radial separation.
The mass there is $O(tT_t(y))$. At angular distances $\delta>t$
the kernel is $O(1/\delta)$ and
$1/\delta\ll L/(t+\delta)^2$ for the remaining near roots.
For far roots the difference of the kernels at $e^{i(y+h)}$ and $z$
is $\ll L/\delta^2$ by direct subtraction, uniformly in the modulus
of the root. Summing the $\gamma$th powers of the resulting bounds
with Poisson weights $O(t/L)$ yields
\[
  {\mathcal{P}}_t |W_0|^\gamma(y)
       \ll |W_t(y)|^\gamma+e^{\gamma b(y,t)} T_t(y)^\gamma .
\]
Thus on the stated region the first term can be absorbed by taking
$A$ large, which proves \eqref{completion:fast}.

\paragraph{Integrating along the lines.}

Fix $x$ as in Lemma~\ref{completion:paths}. Take the dyadic scales
$s=R,2R,\dots,s_*$ with $S/2<s_*\le S$. For each scale choose
a good horizontal segment of height in $[s,1.1s]$, and a good
vertical segment on $|y-x|\le s/2$ connecting it to the next
horizontal segment. At the final scale the chosen horizontal segment
covers the entire circle, since $2s_*>4$. At the bottom also take a good horizontal
segment at height in $[0.6R,0.8R]$ and two vertical sides at distances
in $[R/4,R/2]$ on opposite sides of $x$. To surround $(x,R)$
strictly choose the first upper segment with height in
$[1.02R,1.1R]$. All such choices are permitted by Lemma~\ref{completion:paths}.
They give a rectangle surrounding the point and paths from every
boundary point to the top with length $O(s)$ at scale $s$.

The top depth now exceeds $B$, so the mean of $\log|P/Q|$ there is zero
by Jensen at zero; its gradient is $O_B(D e^{-k})$ by \eqref{completion:fast}.

Thus $|\log|P/Q||\ll_B D e^{-k}$ throughout the top. Along the chosen paths the gradient of
$\log|P/Q|$ has magnitude $D|W|$. On the segment at scale $s$,
$T_t(y)\ll (s/R)T_R(x)$ by comparison of kernels.
Equation~\eqref{completion:fast} and the dyadic sum
$\sum_{s\ge R} s(s/R)e^{-ks/4}\ll 1/k$
give throughout the boundary of the bottom rectangle
\[
                  |\log|P/Q||\ll B+(D/k)T_R(x).
\]
Here $T_R(x)\gg R\ge A/k$ absorbs the exponentially small top term.

Write $u_Q(y)=\log|Q(e^{iy})|$. The subharmonic function
$\log|P(e^{-t+iy})|-{\mathcal{P}}_t u_Q(y)$ is at most $\log|P/Q|$
on the boundary, by Jensen. The maximum principle gives the same
upper bound at $(x,R)$. This step does not charge multiplicities
of the interior roots of the numerator. In particular the bound is
majorized on the contour by the Poisson extension of
$\eta=C_B(dx/(2\pi)+(D/k)\omega)$, of bounded mass.

Let $Q_o$ be the zero-free outer polynomial obtained by reflecting the
interior zeros of $Q$ and preserving its boundary modulus, with
$Q_o(0)=\exp m(Q)$. Thus $\log|Q_o|={\mathcal{P}}_s u_Q$. On this contour we thus have $\log|P/Q_o|\le{\mathcal{P}}_{\rho}\eta$
and $\log|Q/Q_o|\le0$. Since $\rho$ is Lipschitz,
${\mathcal{P}}_{\rho(y)}\rho(y)\ge c\rho(y)$ with an absolute $c>0$ by
integration on the arc of radius $\rho(y)/2$. Let $G$ be analytic
in the disk with real part the Poisson extension of
$\eta+(3D/c)\rho\,dy/(2\pi)$ and real value at zero.
Use the normalizing series $V=\exp(G(0)-G)Q_o(0)/Q_o$, now reusing the letter $V$. Its constant term is one, and $G(0)$ is bounded since $D\int\rho\ll_B D/k$. On the contour
\[
             |VP|+|VQ|\le C_B \exp(-3D\rho(y)).
\]
For $N=3D-1$, a list $a_0,\dots,a_N$ of squared norm one and
$F=VP$ or $VQ$, the contour formula gives
\[
  \left|\sum_{j=0}^N a_j F_j\right|
   \le 2C_B\int\left|\sum_{j=0}^N a_j z^{N-j}\right|\frac{dy}{2\pi}.
\]
Indeed $|dz/z|\le2\,dy$ almost everywhere and $|z|^{-N}$ was
absorbed by the exponential. The last integral is bounded by an
absolute constant by the radial maximal theorem in $H^2$.
Equivalently, dominate the polynomial by the Poisson average of its
boundary absolute value, then by a constant times its centered
Hardy--Littlewood maximal function using dyadic rings. Apply the
$L^2$ maximal inequality and Parseval. This proves the required finite
coefficient bound by duality. Undo the bounded constant normalization
and apply Lemma~\ref{completion:finite}. Multiplicities of nonzero roots are
smaller than the term count by the Euler derivative Vandermonde test.
\end{proof}

\section{Removing the denominator}
\begin{proof}[Proof of Theorem~\ref{completion:prefixthm}]
In case 1 we have proved $m(A)+m(B)=O(1)$. In case 2,
Proposition~\ref{completion:hankel} gives $m(R)=O(1)$ for sufficiently large
$d$. By the multiplicity hypothesis and primitivity of $B$ we get
$m(B)\le K m(R)$. The primitive radical of $A$ has bounded measure even if
$m(A)$ is a priori uncontrolled.

Now $PB,A$ are coprime by irreducibility and $\deg A<d$. Lemma~\ref{completion:distinct} applied with $U=A,V=PB$ supplies one cyclotomic polynomial product $C$ such that
\[
           L(PBC)+L(AC)\le H=O_{T,K,{\varepsilon}}(1).
\]
Write $B_1$ for the noncyclotomic part of $B$. Suppose it is nonconstant.
It is coprime with $AC$. To exploit the long gap we must avoid paying
the degree of $C$, which can be very large.

Write $AC=A_1 J$ with $J$ its full cyclotomic part. In both cases
$\deg A_1=o(k)$, by the bound on $r$ in the first case and by
$\deg A_1\le Hs$ in the second. By the binomial representation in the proof of the moment criterion, the polynomial $J$ is, up to sign, a product of at most
$b=b(H)$ factors $(1-\xi z^q)^{\pm1}$, $\xi$ a root of unity, $q>0$.
Put $\delta=1/(8(b+1))$. Form $D$ from the positive factors of this
representation with $q<\delta k$. Then $\deg D\le k/8$. Throughout
$|z|\le t_0=\exp(-1/k)$,
\[
 |D/J|\le 2^b(1-e^{-\delta})^{-b}=:C_H.
\]
This holds at every complex conjugate of the auxiliary coefficients.
Thus $A_1D$ has degree $l\le k/3$ for all large $d$ and modulus bounded
by $HC_H$ on that disk. At a root $\beta$ of $B_1$ in this disk, the
bound improves to $HC_H|\beta|^k$ because $AC$ agrees with $PBC$
through order $k-1$. Outside the disk, polynomial growth from $t_0$
gives $HC_H(|\beta|/t_0)^l$. In particular, at every archimedean place
\[
 |(A_1D)(\beta)|\le e^2 HC_H
      \min(1,|\beta|)^k\max(1,|\beta|)^l .
\]
At a finite place use $AC$ and its matching prefix on $|\beta|_v<1$,
where all the binomials are units. On $|\beta|_v\ge1$ use integrality
of $A_1D$. This gives the same estimate with constant one.
None of these evaluations vanishes. The product formula in a common
splitting field therefore yields
\[
                  (k-l)m(B_1)\le (\deg B_1)\log(e^2 HC_H).
\]
For nonconstant $B_1$, Dobrowolski's lower bound applied to one
irreducible factor gives $m(B_1)\gg(\log\log d/\log d)^3$ for large $d$,
with bounded degrees covered by the fixed-degree gap. This contradicts
the stated degree hypotheses in both cases. Thus $B$ is cyclotomic
for large $d$, so $BC$ already gives the required completion. Finitely
many remaining inputs are harmless by the elementary coefficient bound
$L(P)\le 2^d M(P)$.
\end{proof}

\section{Linear-scale prefixes and multiplicity separation}
The following refinement trades the logarithmic loss for a discriminant
condition. For $R$ as in
Proposition~\ref{completion:hankel} put $a=R(0)$ and $b=\operatorname{lc}(R)$.
For $1\le s<k/2$ one has
\begin{equation}\label{completion:disc}
 (k-2s)m(R)+\log\left|\frac{\operatorname{disc}(R)b\prod_i e_i}
                                      {a^{k-1}}\right|
 \le k m(P)+\log\left[\binom{k-s}{s}^{1/2}\binom ds\,s^s\right].
\end{equation}
Here $e_i$ are the signed exponents from the proof of the proposition.
Indeed the first $s$ rows of the Hankel matrix have determinant of
absolute value
\[
  \prod_i |e_i\gamma_i|\prod_{i<j}|\gamma_i-\gamma_j|^2
  = |\operatorname{disc}(R)b\prod_i e_i/a^{2s-1}|.
\]
The corresponding complementary minor of the shifts of $R^*$ has
absolute value $|a|^{k-2s}$. Their quotient is the exact scalar
relating the two Pl\"ucker vectors at infinity. The archimedean
Cauchy--Binet bound improves $(s!)^2$ to $s^s$ by normalizing each
Vandermonde column by the largest root power needed in that column
and using Hadamard twice. The sum of both exponents, with the single
extra factor $\lambda_l$, is at most $k-1$. The product of
$\max(1,|\lambda_l|)$ is at most $M(P)$. Comparing with the lower
volume bound proves \eqref{completion:disc}.

Consequently $m(R)=O(1)$ also holds if
\[
  k\gg d,\qquad 2s\le(1-\delta)k,\qquad
  |R(0)|=O(1),\qquad \log|\operatorname{disc}(R)|\ge s\log s-O(d)
\]
for a fixed $\delta>0$. In the polynomial-prefix case $B=1$ the
constant-term condition is automatic. This gives another way to
apply Lemma~\ref{completion:distinct}. In particular a polynomial prefix of
degree up to $(1-\delta)k/2$ with this discriminant bound on its
radical suffices for bounded completion length, irrespective of multiplicities.

\paragraph{Extraction by multiplicity.}
For a primitive univariate $H$ without cyclotomic factors, let
$E_j(H)$ be the product, once each, of its irreducible factors of
multiplicity exactly $j$. Assume $H(0)\ne0$.
If $\ell(H)$ is bounded then each $h(E_j(H))$ is bounded.
First, for two such inputs of bounded $h$, their gcd and quotients
by the gcd again have bounded $h$: dividing both entries by their
gcd does not increase joint height, so use Theorem~\ref{completion:main}
and the moment criterion on the quotients, then
$h(A/B)\le h(A)+h(B)$ for integral $B$ by Jensen. This also bounds
the $h$ of their least common multiple.

To prove the extraction assertion, choose a short completion $H C$.
For each repeated nontorsion root use Amoroso--Sombra--Zannier,
\emph{Unlikely intersections and multiple roots of sparse polynomials},
Theorem 1.1: writing $HC=c_0+\sum_{i=1}^n c_i z^{u_i}$, one has
$u=Bv$ for a matrix $B$ from a finite list depending only on the
coefficient list and an integral vector $v$, and the root lifted
by $v$ lies on a repeated factor of
$c_0+\sum c_i Y^{B_{i,*}}$. Take rational irreducible factors by
collecting conjugates. Since the matrices have full column rank, $v$ is fixed by $B,u$.
Thus boundedly many bounded-length polynomials
$W$, the primitive specializations of these repeated factors, cover all
repeated noncyclotomic factors of $H$ and satisfy $W^2\mid HC$.
No specialization used here vanishes identically since $HC\ne0$.

Induct on the maximum multiplicity $r$ in $H$, bounded by $L(HC)-1$
by Vandermonde. For $r\le1$ use the moment criterion. Removing the
cyclotomic parts of the $W$ leaves polynomials with bounded completion
length and maximum multiplicity at most $r/2$. By induction their
radicals have bounded $h$, as does their least common multiple
$R_0=\prod_{j\ge2}E_j(H)$. Now $J=H/R_0$ has bounded $h$ and
maximum multiplicity at most $r-1$. Recover $E_2(H)=\gcd(E_1(J),R_0)$,
$E_1(H)=E_1(J)/E_2(H)$ and $E_j(H)=E_{j-1}(J)$ for $j\ge3$.
This proves the assertion.

\begin{corollary}\label{completion:layer}
For $P$ as in Theorem~\ref{completion:prefixthm}, a bounded positive integer $b_0$ gives a further sufficient condition for bounded completion length: there are
coprime $A,B$ of degrees less than $k$, $B(0)\ne0$, with
\[
 P^{b_0}B-A=O(z^k),\qquad k\gg d,\qquad k\le d,
\]
such that the radical of $AB$ has degree $O(d/\log(2d))$ and every
noncyclotomic irreducible factor of $B$ has bounded multiplicity
different from $b_0$. In particular $b_0=2$ permits any squarefree
denominator satisfying the radical bound. Alternatively one can
use the linear-scale discriminant conditions above in place of
the radical degree bound.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{completion:hankel} or \eqref{completion:disc} with $P^{b_0}$ in
place of $P$. This controls $m(R)$, hence $m(B)$ by primitivity and
the denominator assumption. Since $P$ divides neither $A$ nor $B$,
Lemma~\ref{completion:distinct} gives bounded completion length for $P^{b_0}B$.

For noncyclotomic $P$, remove the cyclotomic part from $P^{b_0}B$;
the result still has bounded completion length and its layer of
multiplicity $b_0$ is $P$. Apply extraction and the moment criterion.
For cyclotomic $P$ write $B=B_1 B_c$ with $B_c$ cyclotomic and $B_1$
free of cyclotomic factors. The same short completion $H=P^{b_0}BC$
gives bounded $\ell(B_1)$ and hence bounded $h(B_1)$. Then
$h(H/B_1)\le\log L(H)+h(B_1)$, so Theorem~\ref{completion:main} on $(H/B_1,1)$
supplies a short cyclotomic multiple of $P$.
\end{proof}

\paragraph{Limits of the prefix criterion.}
Suppose for instance that the initial coefficients satisfy a recurrence
with rational coefficients and order $r$ starting immediately after
position $r$ and continuing to position $k-1$. Multiplication by its
connection polynomial and truncation give \eqref{completion:match}. Clearing
denominators and cancelling common factors preserve the order of
contact since the denominator has nonzero constant term.
For a polynomial prefix of degree $a$ take $B=1$. In particular if
$a=O(d/\log d)$ with arbitrary root multiplicities, its coefficients can
initially be arbitrary. The radical estimate and Lemma~\ref{completion:distinct} force its measure and even its
root multiplicities to be bounded. In fact it is enough for the prefix
to have $O(d/\log d)$ distinct roots.

For each family of unbounded completion length, neither model can
occur along a subsequence on which the length tends to infinity.
This is a necessary complexity bound. General Pad\'e approximation
alone only gives a linear scale for a length-$k$ prefix and does not
supply these hypotheses. Sparse completions can have far separated
terms, so no equivalence with this particular rank condition is claimed.

\section{Salem numbers and local density}
For Salem numbers $\tau$ let $T_\tau$ denote the minimal polynomial.
The Bertin--Boyd class $A_q$ consists of those obtained as roots of
\begin{equation}\label{completion:qconstruction}
 zP-\operatorname{sgn}(P(0))P^*,\qquad P^*=z^{\deg P}P(1/z),
\end{equation}
where $P$ is monic integral, $|P(0)|=q$ and all roots lie strictly
outside the unit circle. Such a $P$ is called expansive.
For any set of Salem numbers, bounded $\ell(T_\tau)$ is equivalent to
containment in finitely many $A_q$, even if $P(0)>0$ is required.
Indeed, in \eqref{completion:qconstruction} scaling the second summand by
$0\le t<1$ gives exactly one interior zero by Rouch\'e. At $t=1$
it is $\tau^{-1}$, and all roots other than the Salem conjugates
are cyclotomic by reciprocity and Kronecker. The pair $(P,P^*)$
is coprime of joint height $\sqrt2 q$, so Theorem~\ref{completion:main} yields
bounded completion length for $T_\tau$ when $q$ is bounded.

For the converse we construct expansive polynomials by residues.

\begin{lemma}\label{completion:residue}
Let $H$ be a monic integral polynomial with constant term $\pm1$,
equal to $T_\tau$ times a cyclotomic product. Suppose $J\in{\mathbb{Z}}[z]$,
$\deg J\le\deg H$, $J(0)=0$, and
\[
  \frac{J(z)}{z H(z)}=\sum_{\eta}\frac{r_\eta}{z-\eta}
\]
has only simple poles. Here $\eta$ ranges over distinct roots of $H$,
allowing zero coefficients. Suppose
\begin{enumerate}
\item $r_\eta$ are real and $r_{\eta^{-1}}=r_\eta$,
\item $r_\eta\ge0$ if $|\eta|=1$,
\item $r_\tau\ne0$.
\end{enumerate}
If $1+\delta\le\tau\le B$, $\sum|r_\eta|\le B$ and $|r_\tau|\ge\delta>0$,
then $\tau$ has a presentation \eqref{completion:qconstruction} with positive
$P(0)$ bounded only in terms of $B$ and $\delta$.
\end{lemma}
\begin{proof}
Put $W(z)=3-\operatorname{sgn}(r_\tau)(z^k+z^{-k})$, with $k$ large
depending only on $B,\delta$. Then $1\le W\le5$ on the circle and
$c_\tau=r_\tau W(\tau)$ can be made so negative that, setting
$c_\eta=r_\eta W(\eta)$, one has
\begin{equation}\label{completion:signatone}
  \sum_{\eta\ne1}c_\eta<-1 .
\end{equation}
Let $R$ be the unique remainder of $(1-z)W(z)J(z)/z$ modulo $H$
of degree less than $\deg H$. It has integer coefficients since $H$ is
monic with unit constant coefficient. Removing the Laurent polynomial
part of the rational function therefore gives
\[
  B_0(z)=\frac{R(z)}{H(z)}=\sum_{\eta\ne1}
        \frac{(1-\eta)c_\eta}{z-\eta}.
\]
In particular $B_0(1/z)=zB_0(z)$ by pairing inverse roots, and
$B_0(1)<-1$. Also
\[
  B_0(0)=\sum_{\eta\ne1}(1-1/\eta)c_\eta>0,
\]
since the circular terms have nonnegative combined contribution and
$(2-\tau-1/\tau)c_\tau>0$. This sum is bounded solely in terms of $B,\delta$.

Cancel the monic gcd and write $B_0=R_0/H_0$ with integral polynomials.
$H_0$ has simple roots, includes $T_\tau$ and has no root at one.
Thus it is reciprocal with constant term one, and $R_0$ is reciprocal of
degree $\deg H_0-1$, by the identity for $B_0$ and $B_0(0)>0$.
Set $P=H_0+R_0$. Then $zP-P^*=(z-1)H_0$ and $P(0)=1+B_0(0)>1$.

It remains to show expansivity. For real $t>0$ a circle zero of
$H_0+tR_0$ must satisfy $B_0(z)=-1/t$. But
$\overline{B_0(z)}=zB_0(z)$ on the circle, so the sole possible crossing
is at $z=1$ and $t_*=-1/B_0(1)\in(0,1)$.
For small positive $t$ all circular roots $\eta$ of $H_0$ have moved
outward, since their derivatives at $t=0$ are $-(1-\eta)c_\eta$
and the radial components are $(1-\Re\eta)c_\eta>0$ after cancellation.
There is just one interior zero. At $t_*$ it exits: differentiating
the symmetry gives $B_0'(1)=-B_0(1)/2$, hence $z'(t_*)=2/t_*>0$.
The number of interior roots stays zero up to $t=1$.
\end{proof}

The lemma also gives an individual presentation for every fixed
$\tau$ on taking $H=T_\tau$, $J=zH'$. The point is to replace the degree
in $\sum|r_\eta|$ by an absolute bound along the family.

\subsection{A fixed lift and its initial polynomial}
Consider a sequence of distinct Salem numbers $\tau_i$ with
$H_i=T_{\tau_i} C_i$ of length at most $K$. We pass to subsequences
without changing notation. Their degrees are unbounded and can be taken
to tend to infinity. We first obtain
\begin{equation}\label{completion:salemlift}
  H_i(z)=F(z,z^{m_{i1}},\ldots,z^{m_{ir}}),\qquad
  F(z,w)=\sum_{\beta\in{\mathbb{Z}}_{\ge0}^r} f_\beta(z) w^\beta
               \in{\mathbb{Z}}[z^{\pm1},w_1,\ldots,w_r],
\end{equation}
where $r\ge1$, $m_{ij}\to+\infty$ for each $j$,
and $|v\cdot m_i|\to\infty$ for each fixed $0\ne v\in{\mathbb{Z}}^r$.
Here $q(z)=F(z,0)$ is an ordinary polynomial with $|q(0)|=1$.

To see this, fix the coefficient list of the $H_i$ in increasing exponent
order. Pass diagonally to a subsequence such that every integer linear
combination of exponent sequences and the constant sequence $1$ is
eventually constant or tends to $+\infty$ or $-\infty$.
Modulo eventually zero sequences the generated group is free abelian
of finite rank, with $1$ primitive. Complete $1$ to a basis by $r$
sequences giving vectors $n_i$. The exponents thus have the form
$a_j+b_j\cdot n_i$. For every nonzero $b_j$ the latter scalar product
tends to $+\infty$. The $b_j$ span ${\mathbb{R}}^r$, so
$\{y:b_j\cdot y\ge0\ \forall j\}$ is a pointed full-dimensional rational
polyhedral cone. Subdivide into finitely many simplicial cones with
integral generators, for instance by triangulating a bounded rational
cross-section. Infinitely many $n_i$ lie in one such cone.
For its integer generator matrix $V$, write $n_i=V m_i+b$ by rounding
$V^{-1}n_i$ down coordinatewise and fixing the bounded integral remainder
on a subsequence. Every nonzero integral linear form on $m_i$ diverges
in modulus by the basis property and rational invertibility of $V$.
The new exponents $b_j V$ of $w$ are nonnegative, giving \eqref{completion:salemlift}.
All coefficient comparisons in this finite lift are faithful eventually.

\begin{lemma}\label{completion:face}
After removal of a fixed cyclotomic divisor in $z$ and passage to a
subsequence, one may suppose $q(z)$ has no circle zero, exactly one
simple interior zero $1/\tau$ with $\tau=\lim\tau_i>1$, and
\[
         M(F)=M(q)=\tau .
\]
Moreover for every $|z|=1$ and $|u_j|=1$,
$F(z,t u_1,\ldots,t u_r)$ has no zero for $|t|<1$.
\end{lemma}
\begin{proof}
By Boyd--Lawton, $\tau_i=M(H_i)\to M(F)=:\tau$.
If $\tau=1$ then $F$ is cyclotomic by multivariate Kronecker and
each nonzero specialization in \eqref{completion:salemlift} has no non-torsion root,
a contradiction. The $H_i$ converge uniformly on compact subsets of
the open disk to $q$. Since each has just one interior zero $1/\tau_i$,
Rouch\'e gives the stated interior root and its uniqueness and simplicity.
Jensen at zero gives $M(q)=\tau$. For $|z|=1$ with $q(z)\ne0$ and
$u\in{\mathbb{T}}^r$ the difference
\[
     \int_{|t|=1}\log|F(z,t u)|\,dt-\log |q(z)|
\]
is nonnegative by Jensen. The integral uses Haar probability measure.
Its mean is zero by $M(F)=M(q)$. A root strictly inside would persist
on an open set by Rouch\'e, so all these polynomials have no such root.
Their coefficients of $t^j$ are therefore bounded by $2^a |q(z)|$
for $a=\deg_w F$ (total degree). Taking Fourier coefficients in $u$
gives $|f_\beta(z)|\le2^a |q(z)|$ on the circle, also at zeros by continuity.
Consequently every circular zero of $q$, with its multiplicity, divides
all $f_\beta$ as Laurent polynomials. Its monic minimal polynomial is
integral, since the reversed $q$ is monic up to sign and both this root
and its inverse are conjugate. Such a common divisor must be cyclotomic,
as the noncyclotomic factors of the $H_i$ are distinct. Remove all these
fixed factors. The same Jensen argument gives the conclusion at every
point of the circle after removal. The adjusted specializations are still
monic $T_{\tau_i}$ times cyclotomic products.
\end{proof}

\subsection{A radial deformation in the lifted variables}
We record the quantitative continuity needed at multiple circle roots.
\begin{lemma}\label{completion:annulus}
There are $c>0$ and $r_0>1$ such that
\[
  F(z,t u)\ne0\qquad
  (1\le |z|\le r_0,\ u\in{\mathbb{T}}^r,\ |t|< |z|^{-c}).
\]
\end{lemma}
\begin{proof}
Take $r_0$ so $q$ has no zero on the closed annulus.
In the variable $y$ form the monic polynomial
$y^a F(z,u/y)/q(z)$ of degree $a$. Its companion matrix $A(z,u)$
is analytic in $z$ on the annulus and has spectral radius at most one
on the inner circle by Lemma~\ref{completion:face}. On the outer circle its norm
is bounded uniformly in $u$ by some $D>1$.
For fixed $u$ and $n\ge1$ apply Hadamard three circles to the matrix
$A^n$, by taking scalar pairings with unit vectors.
On the inner boundary $\|A^n\|\ll (1+n)^{a-1}$ uniformly:
in a unitary triangularization the diagonal entries have modulus at
most one, all entries are bounded, and a product contributing to the
power uses at most $a-1$ strictly upper triangular entries.
Taking $n$-th roots then $n\to\infty$ gives spectral radius at most
$|z|^{\log D/\log r_0}$. Take $c=\log D/\log r_0$.
\end{proof}

Fix an integer $L>c$. With Euler derivatives acting before specialization
put
\[
  J_i(z)=\left[\left(L\sum_{j=1}^r w_j\partial_{w_j}
                               -z\partial_z\right)F(z,w)
                    \right]_{w_j=z^{m_{ij}}}.
\]
This is an integer polynomial of degree at most $\deg H_i$ with
$J_i(0)=0$ for large $i$. To see its residue signs consider
\[
  H_{i,s}(z)=F(ze^{-s},e^{Ls}z^{m_{i1}},\ldots,e^{Ls}z^{m_{ir}})
\]
for real $s$ near zero, so $\partial_s H_{i,s}|_{s=0}=J_i$.
If $s<0$, Lemma~\ref{completion:annulus} applies on $|z|=1$ since $e^{Ls}<e^{cs}$.
Shrinking the $w$ arguments further to zero gives a zero-free homotopy
on the circle to $q(ze^{-s})$. Therefore for small $s<0$ there is
exactly one interior root, the continuation of $1/\tau_i$.

The $H_i$ are reciprocal up to sign. Write their leading exponent
in the fixed representation as $a_0+\beta_0\cdot m_i$. The identity
\[
   F(z,w)=\pm z^{a_0} w^{\beta_0} F(1/z,1/w)
\]
holds since every exponent identity among these finitely many terms
lifts by the independence in \eqref{completion:salemlift}. Consequently the zeros of
$H_{i,-s}$ are the inverses of those of $H_{i,s}$.
For $s>0$ small, all roots near each original circle root are therefore
strictly inside, whereas for $s<0$ they were strictly outside.

\begin{lemma}\label{completion:salemres}
For all large $i$, $J_i/(zH_i)$ satisfies Lemma~\ref{completion:residue} with
constants independent of $i$.
\end{lemma}
\begin{proof}
Fix $i$ and a circular root $\eta$ with its full multiplicity.
Write the nearby roots of $H_{i,s}$ as $\eta\exp(u_j(s))$ with logarithms
near zero, counted with multiplicity. For each $k\ge1$ the power sum
$\sum_j u_j(s)^k$ is analytic at $s=0$, by a contour integral of the
logarithmic derivative on a small circle around $\eta$.
All the real parts $\Re u_j$ have the same sign for either sign of $s$,
so each is $O(|s|)$ by the first power sum. The real part of the second
power sum is bounded above by $O(s^2)$ on both sides. By analyticity
its first derivative vanishes, and hence $\sum_j(\Im u_j)^2=O(s^2)$.
Thus each $u_j=O(|s|)$. The symbols $O$ here may depend on $i$.

Differentiate the product of the corresponding local linear factors
at $s=0$. Since terms with two changes are $O(s^2)$, the logarithmic
derivative in $s$, namely $J_i/H_i$, has at most a simple pole, of
residue $-\eta\,(\sum_j u_j)'(0)$. Thus the residue $r_\eta$ of
$J_i/(zH_i)$ has nonnegative real part by the sign just obtained.
The reciprocal identity above yields
\[
   J_i(z)/H_i(z)+J_i(1/z)/H_i(1/z)=L|\beta_0|_1-a_0.
\]
It follows that $r_{1/\eta}=r_\eta$, so conjugation makes each circular
residue real. The two off-circle residues are equal and real as well.
At $1/\tau_i$ we have
\[
 r_{1/\tau_i}=\frac{J_i(1/\tau_i)}{(1/\tau_i) H_i'(1/\tau_i)}
                \longrightarrow -1,
\]
by compact convergence $H_i\to q$, $J_i\to-zq'$ in the disk and simplicity
of the limiting root. Finally the sum of all residues equals the
coefficient of $1/z$ at infinity, $L|\beta_0|_1-a_0$. This is fixed.
Nonnegativity on the circle and the off-circle limit bound the sum
of absolute values, as required.
\end{proof}

If $\ell(T_\tau)$ stayed bounded while the least positive constant
term in an expansive presentation tended to infinity, the individual
construction would allow us to take distinct $\tau_i$. The preceding
subsequence and Lemma~\ref{completion:residue} contradict that divergence.
Thus the Local Density Conjecture of Guichard and Verger-Gaugry
(\emph{J. Th\'eor. Nombres Bordeaux} 27 (2015), 777) is equivalent
to bounded $c(T_\tau)$ on every bounded Salem interval, or equivalently
to bounded residual energy there. The prefix hypotheses above give
the bounded-class conclusion on the families satisfying them, not on
all Salem numbers.

%% file: chapters/V.tex
\section{Counting all integer polynomials}
Chapter~\ref{ch:IV} gives a rational leading constant away from the nonreciprocal
spectrum for two restricted counts. We now allow reciprocal factors
and arbitrary content, at every threshold. We then count reduced
quotients by a different method that does not require a regular threshold.

Fix $B\ge1$. Let $N(d,B)$ count \emph{all} nonzero integer polynomials
of degree at most $d$ and Mahler measure at most $B$, including
repeated factors and arbitrary leading coefficients. Here
$M(P)=|a|\prod_j\max(1,|\alpha_j|)$ for leading coefficient $a$
and roots $\alpha_j$ with multiplicities. Write $I(d,m)$ for the
number of primitive irreducible integer polynomials of positive degree
at most $d$, positive leading coefficient and $\log M(P)\le m$.

\begin{theorem}\label{counting:count}
For $d\ge2$,
\[
 \boxed{\quad \log N(d,B)\asymp_B\sqrt d .\quad}
\]
Uniformly for $0\le m\le\log B$,
\[
 \boxed{\quad \log(1+I(d,m))\ll_B\sqrt{dm}+\log(2d).\quad}
\]
For every \emph{fixed} positive integer $b$ the logarithm of the number
of integer polynomials of degree exactly $d$ and Mahler measure exactly
$b$ is also $\asymp_b\sqrt d$.
\end{theorem}

\noindent The exact-degree assertion follows directly from the first:
multiply each product of a subset of the first $\lfloor\sqrt d\rfloor$
cyclotomic polynomials by $b$ and pad its degree by powers of $X$.
The same construction with $b=1$ gives the general lower bound.
This leaves the question of the leading constant. For a shrinking
window we get the following consequence.

\begin{corollary}\label{counting:window}
For any nonnegative $m_d\to0$, including arbitrarily slow convergence,
\[
 \log N(d,\exp m_d)=
 \left(\frac{\sqrt{105\,\zeta(3)}}{\pi}+o(1)\right)\sqrt d .
\]
\end{corollary}

\paragraph{Strategy.}
At step $j$ the true power sum lies on a known lattice translate of
spacing $j/a$. The power sums can grow exponentially. We first reflect
the exterior roots into the disk. Integer resultants make the resulting
vectors have small off-diagonal inner products. A polynomial in a
\emph{projected} Gram matrix controls the energy in each initial
block for all but a small exceptional family. A prediction algorithm
then encodes the true sums. The filter used to bound its loss does
not need to be known to the decoder.

\section{A projection bound using symmetric tensors}

\begin{lemma}\label{counting:pack}
Let $v_1,\ldots,v_N$ be vectors in a real Hilbert space such that
$\|v_i\|^2\le D$ and $\langle v_i,v_j\rangle\le U$ for $i\ne j$,
with $D,U>0$. Let $\Pi$ be an orthogonal projection of rank $L\ge1$.
Suppose $\|\Pi v_i\|^2\ge E>0$ for every $i$. For every integer $k\ge1$ put
$h=\binom{L+k-1}{k}$. Then
\[
             E\,h^{-1/(2k)}
             \ \le\ 2U+\frac{2Dh^2}{N}.
\]
\end{lemma}
\begin{proof}
Divide $v_i$ by $\|\Pi v_i\|$ and call the result $y_i$,
with unit projection $w_i$. Put $t_{ij}=\langle w_i,w_j\rangle$
and $M_a=N^{-2}\sum_{ij}t_{ij}^a$. Every $M_a$ is nonnegative,
being the squared norm of the mean of $w_i^{\otimes a}$.
In particular $M_{2k}\ge1/h$: the Gram matrix of
$w_i^{\otimes k}$ has rank at most $h$ and trace $N$, so
the sum of squares of its entries is at least $N^2/h$.
Set
\[
 c=\sqrt{M_{2k+2}/M_{2k}},\qquad
 K_{ij}=t_{ij}^{2k}(1+t_{ij}/c)^2 .
\]
Then $1\ge c\ge M_{2k}^{1/(2k)}\ge h^{-1/(2k)}$ by the
power mean inequality. The entries of $K$ are nonnegative and
$K$ is positive semidefinite by its expansion in tensor powers.
Write ${\mathbb{E}}$ for the uniform average over ordered pairs. We have
\[
 {\mathbb{E}} K=2M_{2k}+2M_{2k+1}/c,\qquad
 {\mathbb{E}}(Kt)=M_{2k+1}+2c M_{2k}+M_{2k+3}/c^2 .
\]
Hence ${\mathbb{E}}(Kt)\ge2c M_{2k}$ and ${\mathbb{E}} K\le4 M_{2k}$
by nonnegativity and Cauchy--Schwarz. The matrix of
$\langle y_i,y_j\rangle-t_{ij}$ is positive semidefinite,
being the Gram matrix of the residual projections. Its trace
pairing with $K$ is therefore nonnegative. It follows that
\[
 2c M_{2k}\le{\mathbb{E}}(Kt)\le{\mathbb{E}}(K_{ij}\langle y_i,y_j\rangle)
 \le\frac{4U}{E}M_{2k}+\frac{4D}{E N c^2}.
\]
Divide through and use $c^{-2}\le h^{1/k}\le h$.
\end{proof}

The dimension $h$ involves only the projected space. In particular
there is no $k$th power of $D/U$ in this estimate.

\section{Applying the projection bound to integral orbits}
Fix $0\le m\le\log B$ and consider the family defining $I(d,m)$.
Put
\[
 \delta=\max(m,d^{-1}),\qquad R=\sqrt{d\delta}+\log(2d),
 \qquad b(z)=z/\max(1,|z|)^2.
\]
Use folded sums $X_j(P)=\sum_{\alpha:P(\alpha)=0} b(\alpha)^j$,
which are real, and the real Hilbert space vectors
\[
           v(P)_j=e^{-\delta j/d}X_j(P)/\sqrt j,\quad j\ge1 .
\]
They satisfy
\begin{equation}\label{counting:cross}
 \|v(P)\|^2\ll d^2\log(2d),\qquad
 \langle v(P),v(Q)\rangle\le 3d\delta \quad(P\ne Q).
\end{equation}
The first estimate follows from $|X_j|\le d$ and the geometric
logarithmic series. For the second, put $r=e^{-2\delta/d}$.
For any roots $\alpha,\beta$ of $P,Q$,
\[
 |\alpha-\beta|
 \le\max(1,|\alpha|)\max(1,|\beta|)e^{\delta/d}
                     |1-r b(\alpha)\overline{b(\beta)}|.
\]
To see this, first omit the damping and the exponential prefactor
and square on each side of the circle. Then use
$|1-rz|^2-r|1-z|^2=(1-r)(1-r|z|^2)\ge0$ for $|z|\le1$.
Sum logarithms over the root pairs. The product of distances,
multiplied by the absolute leading coefficients each raised to
the other degree, is the absolute value of a nonzero integer
resultant. The leading coefficients enter precisely the Mahler
measures. Expanding the last logarithm now gives \eqref{counting:cross}.

For each $L\le d$ there are at most $\exp(O_B(R))$ exceptional
polynomials outside of which
\begin{equation}\label{counting:prefix}
              \sum_{j\le L}\frac{|X_j(P)|^2}{j}
                  \ll_B R^2(1+L/R)^{3/4}.
\end{equation}
Here $W_L=R^2(1+L/R)^{3/4}$. Indeed project onto the first $L$
coordinates, where the damping is bounded below in terms of $B$.
Take $k=\lceil R/\log(2+L/R)\rceil$. With $h$ as in
Lemma~\ref{counting:pack}, the elementary binomial bound gives
\[
 \log h\le k\log(e(1+L/k))\ll R,\qquad
 h^{1/(2k)}\ll\sqrt{1+(L/R)\log(2+L/R)}\ll(1+L/R)^{3/4}.
\]
The first inequality uses $\log(2+L/R)=O(R)$.
Apply the lemma just to those violating \eqref{counting:prefix} with a
sufficiently large fixed constant. Its diagonal term forces their
number to be at most $O(d^2\log(2d))h^2$, which suffices.
All prefixes can be imposed simultaneously by a union bound, since
$\log d\le R$.

\section{Predicting the actual traces}
It remains to count polynomials satisfying \eqref{counting:prefix} at all
prefixes. Let $a$ be the positive leading coefficient and write
\[
 A(z)=\prod_\alpha(1-\alpha z)=\sum c_i z^i,\quad
 F(z)=\prod_{|\alpha|>1}\frac{1-\alpha z}{1-z/\overline\alpha}
       =\sum f_i z^i .
\]
Both have real coefficients, $c_0=f_0=1$, and $ac_i\in{\mathbb{Z}}$.
The filter $F$ is analytic on a neighborhood of the closed disk
and has constant boundary modulus at most $e^m$, so
$\sum_{j\ge1}|f_j|^2\le e^{2m}-1\ll_B\delta$.
For $S_j=\sum_\alpha\alpha^j$, $S(z)=\sum_{j\ge1} S_jz^j$
and $X(z)=\sum_{j\ge1} X_jz^j$ we have, as formal series,
\[
        S=-zA'/A,\qquad F S=F X-z F' .
\]
Indeed $A/F$ has precisely the reflected factors.
Multiplication by $F$ on square-summable Taylor coefficients has
operator norm at most $B$ by Parseval. Truncating the input at $L$
first gives
\begin{equation}\label{counting:loss}
 \sum_{i\le L}|[z^i]FS|^2
 \le 2 B^2\sum_{i\le L}|X_i|^2+
                         2\sum_{i\le L} i^2 |f_i|^2
 \ll_B L W_L+L^2\delta\ll_B L W_L .
\end{equation}
In particular the derivative term costs only $O_B(L^2\delta)$,
regardless of the number of exterior roots.

\paragraph{Prediction identity.}
For a real sequence $y_1,\ldots,y_L$ let
$x_i=(y_{i-1},\ldots,y_1,0,\ldots,0)^t\in{\mathbb{R}}^L$. Fix $\gamma>0$.
Put
\[
 R_n=\min_w\Big(\gamma\|w\|^2+
                    \sum_{i\le n}(y_i-x_i^t w)^2\Big)
\]
with minimizer $w_n$, including $w_0=0$.
Then for $\widehat y_i=x_i^t w_{i-1}$,
\begin{equation}\label{counting:online}
     (y_i-\widehat y_i)^2=(R_i-R_{i-1})(1+R_{i-1}/\gamma).
\end{equation}
Indeed, with $G=\gamma I+\sum_{j<i} x_j x_j^t$, completing the
square at $w_{i-1}$ yields $R_i-R_{i-1}=
(y_i-\widehat y_i)^2/(1+x_i^tG^{-1}x_i)$.
A second least-squares identity is
\[
 \gamma x_i^tG^{-1}x_i=
 \min_{(a_j)_{j<i}}\left(\left\|x_i-\sum_{j<i}a_jx_j\right\|^2
                                +\gamma\sum_{j<i}a_j^2\right).
\]
Substitute $a_j=x_j^tG^{-1}x_i$ to verify the normal equations
and the value. Reading the first $i-1$ coordinates in reverse,
$x_i$ gives $y_1,\ldots,y_{i-1}$ and $x_j$ the same list delayed by
$i-j$, with leading zeros. Thus this minimum equals $R_{i-1}$,
on setting $w_{i-j}=a_j$ and unused coordinates to zero.
This proves \eqref{counting:online}.

Take $y_i=S_i$, $\gamma=L W_L$. Testing $w_j=-f_j$ and using
\eqref{counting:loss} gives $R_L\ll_B\gamma$. Summing \eqref{counting:online} gives
\[
                 \sum_{i\le L}(S_i-\widehat S_i)^2\ll_B L W_L.
\]
The predictor itself uses only the preceding traces and known
parameters. This distinction matters since the filter depends on $P$.

\section{Encoding the lattice steps}
Use as horizons the powers of two up to $d$, with $d$ itself
adjoined. For index $i$ use the least such $L\ge i$, so $i>L/2$.
Recompute the preceding fit at that horizon's regularization
parameter, using all the previous terms.
Given the degree and $a$, the relation
\[
           S_i=-i c_i-\sum_{j=1}^{i-1} c_j S_{i-j}
\]
puts $S_i$ in a known translate of $(i/a){\mathbb{Z}}$ once earlier
coefficients have been recovered. From the point of this translate
nearest to the prediction, breaking ties towards the smaller point,
record the signed number $z_i$ of steps to $S_i$.
This code is injective by induction. At every nonzero step,
$|z_i|\le(2a/i)|S_i-\widehat S_i|$, since the initial rounding
uses at most half a step. Thus
\[
  \sum_{i\text{ assigned to }L} z_i^2
     \ll_B W_L/L\ll
        \begin{cases}
           R^2/L,&L\le R,\\
           R(L/R)^{-1/4},&L>R .
        \end{cases}
\]
The bound on the right after the first $\ll_B$ is absolute.
If a block of at most $L$ integers has squared norm at most $V$,
the log of the number of possibilities is at most
\[
             \tau V+L\log\sum_{j\in{\mathbb{Z}}}e^{-\tau j^2}
                   \qquad(\tau>0)
\]
by exponential weighting. For $L\le R$ take $\tau=(L/R)^2$.
The sum in the logarithm is $O(R/L)$ by integral comparison,
giving log count $O_B(L(1+\log(R/L)))$.
For $L>R$ take $\tau=1+2\log(L/R)$ and use
$\sum e^{-\tau j^2}=1+O(e^{-\tau})$. This gives
$O_B(R(L/R)^{-1/4}(1+\log(L/R)))$.
Both geometric sums are $O_B(R)$, also allowing the final block.
Recording degree and leading coefficient costs $O_B(\log(2d))$.
Including the exceptional set in \eqref{counting:prefix} therefore proves
the asserted bound for $I(d,m)$.

\section{Factorization and the shrinking window}

We spell out the uniformity needed to sum over irreducible factors.
Write $m\in[0,\log B]$ and let $t\le d$ be the degree available
for the product of the noncyclotomic primitive factors of positive
logarithmic measure. Factors are counted with multiplicity.
By Dobrowolski's theorem (Acta Arith. 34 (1979), 391--401) in the weak form
$m_i=\log M(P_i)\gg (\log(2d))^{-3}$, there are at most
$O_B((\log(2d))^3)$ such factors. Nonmonic irreducibles have
$m_i\ge\log 2$, and the degree-one cases are immediate.
Record their degrees $d_i$ and round each $m_i$ up to a power of
two $u_i<2m_i$, allowing equality $u_i=m_i$.
These records and the number of factors cost $O_B((\log(2d))^4)$
in log count. Apply the irreducible estimate with a fixed bound
$B^2$ and degree $\max(2,d_i)$. Using $\sum d_i\le t$ and
$\sum u_i\le2m$, the log count is at most
\begin{equation}\label{counting:part}
 C_B\left((\log(2d))^4+\sum_i\sqrt{d_i u_i}\right)
                 \le C'_B\left((\log(2d))^4+\sqrt{tm}\right).
\end{equation}
This includes repeated factors by overcounting ordered lists.
The content and sign cost $O_B(1)$.

For an elementary bound on the remaining factors, the number of
indices with Euler totient $\varphi(n)\le y$ is $O(y)$ for $y\ge1$.
Indeed $\sum_{n\le x}(n/\varphi(n))^2\ll x$ by expanding
$\prod_{p|n}(1+a_p)$ with $a_p=(1-1/p)^{-2}-1=O(1/p)$ and
using the convergent product $\prod_p(1+a_p/p)$.
Apply this to $2^j y<n\le2^{j+1}y$, and sum $O(2^{-j}y)$.
Consequently $\sum_n e^{-v\varphi(n)}\ll v^{-1}$ by integration,
and
\[
 \log\prod_{n\ge1}(1-e^{-v\varphi(n)})^{-1}
   =\sum_{r\ge1}\frac1r\sum_n e^{-vr\varphi(n)}\ll v^{-1}.
\]
Putting $v=d^{-1/2}$ bounds the log count through degree $d$
by $O(\sqrt d)$. An extra monomial costs $O(\log(2d))$.
Together with \eqref{counting:part} this proves Theorem~\ref{counting:count}.

For the finer assertion use the Boyd--Montgomery asymptotic for
monic products of cyclotomic polynomials of exact degree $l$,
in the form $\log C(l)=(\kappa+o(1))\sqrt l$,
$\kappa=\sqrt{105\zeta(3)}/\pi$, as recorded in
Dubickas, New York J. Math. 30 (2024), Proposition 1.2. Taking all degrees through $l$
and including monomials and signs leaves this leading term
unchanged. For $m=m_d\to0$, \eqref{counting:part} costs $o(\sqrt d)$,
so the upper and lower bounds coincide on this scale.
This proves Corollary~\ref{counting:window}. In fact for each fixed $0<\delta<1$
the proportion in this window having noncyclotomic degree
at least $\delta d$, after discarding monomials, is at most
\[
 \exp\big(-(\kappa(1-\sqrt{1-\delta})-o(1))\sqrt d\big).
\]
Indeed only $(1-\delta)d$ degrees remain available to the cyclotomic part.
The same assertions hold with exact degree $d$, since products of degree $d$ alone already supply the lower bound.

\section{Allowing the measure bound to grow}

\begin{theorem}\label{counting:vary}
Uniformly for $B\ge1$ and $d\ge2$,
\[
           \log N(d,B)\ll B^2\sqrt{d(1+\log B)}
\]
with an absolute constant. In particular $\log N(d,B)=o(d)$ if
$B=o((d/\log d)^{1/4})$.
\end{theorem}
\begin{proof}
We detail the changes to avoid any dependence on implicit
fixed-bound constants. For irreducibles write $b=\log B$ and
choose damping $\delta=1$. The first bound of \eqref{counting:cross}
holds absolutely and the second becomes $(1+2b)d$.
Set
\[
 R=B^2\sqrt{d(1+b)},\qquad W_L=d(1+b)(1+L/R)^{3/4}.
\]
The same rank argument gives \eqref{counting:prefix} with right side
$O(W_L)$ and exceptional set of size $\exp(O(R))$, now with
absolute constants. Indeed $R\ge\sqrt d$ and the damping in
the first $d$ coordinates is at least $e^{-1}$.
The filter has boundary modulus at most $B/a$.
Its derivative contributes at most $2L^2(B/a)^2$ to
\eqref{counting:loss}, so the loss and the minimum at $\gamma=L W_L$
are $O((B/a)^2 L W_L)$.
The identity \eqref{counting:online} bounds the sum of prediction errors
squared by $O((B/a)^4 L W_L)$. After lattice rounding, the block
budget for $\sum z_i^2$ is thus at most
\[
      C a^2(B/a)^4 W_L/L\le C R^2(1+L/R)^{3/4}/L.
\]
The same Gaussian counts apply with absolute constants. There
are at most $dB$ choices of degree and positive leading coefficient,
and their logarithm is $O(R)$.

For the factorization, use \eqref{counting:part} with the fixed cap $e$ (rounding individual bounds up within $e^2$)
for the factors satisfying $m_i\le1$. Their logarithmic cost
is $O((1+b)(\log(2d))^4+\sqrt{db})$ since there are at most
$O(b(\log(2d))^3)$ of them by Dobrowolski. This cost is $O(R)$.
The remaining factors number at most $b$. For each of these
record its degree and the integer $\lceil m_i\rceil$ at total cost
$O((1+b)\log(2d(1+b)))=O(R)$.
The variable irreducible estimate just proved gives a further cost
\[
 \ll\sum_{m_i>1}e^{2\lceil m_i\rceil}
                     \sqrt{d_i(1+\lceil m_i\rceil)}
 \ll B^2\sqrt{d b}
\]
by Cauchy--Schwarz, since $\sum_{m_i>1}e^{4\lceil m_i\rceil}\le e^4 \sum_{m_i>1}e^{4m_i}\le e^4 B^4$ and $\sum_{m_i>1}(1+\lceil m_i\rceil)\le3b$.
As before the cyclotomic factors, monomial, sign and content cost
$O(\sqrt d+b)$. This proves the claim.
\end{proof}

\section{Counting rational functions by prediction}

Write $M(F)=\exp\int\log |F|\,d\mu$, with normalized Haar measure
on the appropriate torus. All irreducibilities are over ${\mathbb{Q}}$, in
the Laurent ring if several variables occur. The dimension $n$ of
a polynomial is the affine dimension of its support. Two Laurent
polynomials are associates if they differ by a nonzero constant
and a monomial. Call $F$ reciprocal if $F(\mathbf x^{-1})$ is
associate to $F(\mathbf x)$.

\begin{theorem}[Counting]\label{counting:quotcount}
For fixed $T>1$, the number of primitive irreducible nonreciprocal
integer polynomials with positive leading coefficient, nonzero
constant term, degree at most $d$ and $M\le T$ is
\[
   O_T\big((1+d)^{\lceil 2T^4-2\rceil-1}\big).
\]
In particular the bound is $O(d^{29})$ at $T=2$.
The same bound holds for the number of distinct rational functions
$P/P^*$ for arbitrary such integer polynomials, with reducibility
and repeated factors allowed. Here $P^*=X^{\deg P}P(1/X)$.
\end{theorem}

\begin{theorem}[Dimension]\label{counting:dim}
Let $F$ be an irreducible integer Laurent polynomial of dimension
$n\ge1$. Then
\[
 \boxed{\begin{array}{ll}
 M(F)^4>1+n/2 &\text{if $F$ is nonreciprocal},\\[2pt]
 M(F)^4>1/4+n/(2w^2)&\text{if $F$ is reciprocal}.
 \end{array}}
\]
Here $w$ is the smallest positive width of the support in an
integer direction, measured in the lattice of support differences.
\end{theorem}

In particular the minimum measure tends to infinity for the
nonreciprocal class, and also for reciprocal polynomials of
width $o(\sqrt n)$. For the general growth question addressed in Chapter~\ref{ch:I} see Amoroso~(Bull. London Math. Soc. 40 (2008), 619--630).
The example $1+X_1+\cdots+X_n$ has $M\le\sqrt{n+1}$ by
Parseval. For the one-variable problem Dubickas and Jankauskas
(Acta Arith. 157 (2013), 357--364) proved a lower bound $\gg d^5$ for $M<2$. Our exponents
leave a substantial gap.

\paragraph{Mechanism.}
Match one more Taylor coefficient of a quotient by two polynomials
of least joint squared norm. A discrepancy costs the square of a
determinant divided by the current norm. At a new independent
exponent that determinant is a nonzero integer. This yields a
dimension bound even when no degree bound is available.

\section{Prediction with a two-component vector}
Let $A,B\in{\mathbb{Z}}[z]$, $b=B(0)\ne0$, $a=A(0)$,
$f=A/B=\sum_{j\ge0}f_jz^j$. Define
\[
 {\mathcal{E}}(A,B)=\exp\int_{{\mathbb{T}}}\log (|A|^2+|B|^2)\,d\mu .
\]
For $N\ge0$ minimize $S=\|J\|_2^2+\|K\|_2^2$ over real
polynomials of degree $\le N$ with $K_0=b$ and
$J=fK\pmod {z^{N+1}}$. The coefficient norm is used.
The unique minimum is $S_N$ and $S_0=a^2+b^2$.
\begin{lemma}\label{counting:step}
One has $S_N\le{\mathcal{E}}(A,B)$. For $N\ge1$ let $J,K$ denote the
previous minimizer, extended by zeros, and put
$r=b[z^N](fK-J)$. Then
\[
 S_N=S_{N-1}+r^2/S_{N-1},\qquad
 S_N^2-S_{N-1}^2=2r^2+r^4/S_{N-1}^2 .
\]
\end{lemma}
\begin{proof}
By scalar polynomial spectral factorization, $|A|^2+|B|^2=|C|^2$
on the circle with $C$ real, zero-free in the open disk and
$C(0)>0$. Indeed the roots of the Laurent polynomial on the left,
written with $z^{-1}$ for conjugation, come in reciprocal pairs.
Keep the outside roots and half the multiplicities of the circle
roots, which are even by nonnegativity, and adjust the scale.
Circle roots of $C$ cancel in both $A$ and $B$ by the sum of
squares. The pair $C(0)(A,B)/C$ is analytic on the closed disk,
has the required constants and quotient and has squared norm
$C(0)^2={\mathcal{E}}(A,B)$ by Jensen. Truncation proves the bound.

Write $S=S_{N-1}$. In the affine space with the previous constraints
the new equation is $[z^N](J'K-K'J)=r$. Indeed replacement of $J'$
by $fK'$ gives $r$ at that index since $K'_0=b$, and the converse
uses $K_0=b$. The normal vector for that equation is
$V=z^N(K(z^{-1}),-J(z^{-1}))$, of squared norm $S$.
It is tangent to the previous constraints. In fact variations of
$K_i$ for $1\le i<N$ give the equations
$K_i+\sum_{h=0}^{N-1-i}f_hJ_{i+h}=0$ at the minimum.
These are exactly $V_1=fV_2$ through order $N-1$, with the
constant equation automatic. Both components of $V$ vanish at zero.
The previous minimizer remains minimal in the larger coordinate
space before the new equation is imposed. Thus the new minimizer
is $(J,K)+(r/S)V$ by orthogonal projection. This proves both
identities.
\end{proof}
\noindent The predictor chooses the real value of $f_N$ making
$r=0$. The signed error in $f_N$ is $r/b^2$.
Different feasible next values with the same preceding coefficients
and the same constants give values of $r$ differing by a nonzero
integer. Indeed the difference equals $[z^N](A_1B_2-A_2B_1)$.

\section{From the energy budget to a polynomial count}
\begin{theorem}[Projective counting]\label{counting:project}
Fix $a,b\in{\mathbb{Z}}$ with $b\ne0$, $s\ge a^2+b^2$ and $q\ge1$.
Consider pairs of integer polynomials as above with these constants,
degrees at most $d$ and ${\mathcal{E}}\le s$. Suppose for every two members
the coefficients of $A_1B_2-A_2B_1$ belong to $q{\mathbb{Z}}$.
Then there are $O_{s,q}((1+d)^k)$ distinct quotients, where
\[
 R=\frac{s^2-(a^2+b^2)^2}{2q^2},\qquad
 k=\max(0,\lceil R\rceil-1).
\]
\end{theorem}
\begin{proof}
A quotient is determined by the coefficients through $2d$ since
the cross product has degree at most $2d$. At any node of the
tree of realizable prefixes, the residuals are spaced by at least
$q$ and $|r|\le s$. Choose $0<\eta<q/2$ so small that
\[
 (k+1)\left(2(q-\eta)^2+(q-\eta)^4/s^2\right)>
 s^2-(a^2+b^2)^2.
\]
This is possible even at integer $R$ by the strictly positive
fourth-power term. Record the positions where $|r|\ge q-\eta$
and the branch taken there. There are at most $k$ such positions.
At all other positions ignore branches with $|r|\ge q-\eta$.
If there is more than one remaining branch, every one has
$|r|\ge\eta$ by spacing. Record only the chosen branch number,
in order, in this case. Their number is bounded by
$s^2/(2\eta^2)$ by Lemma~\ref{counting:step}. Each branch number is bounded
by $1+2s/q$. The code is injective by traversal of the fixed tree.
This is a counting argument, with no algorithmic assumption about
testing membership in the tree.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{counting:quotcount}]
Take $A=P$, $B=P^*$. Their moduli agree on the circle, so
${\mathcal{E}}=2M(P)^2$. Both nonzero end coefficients are at most $T$
in absolute value by the product formula for $M(P)$. Apply
Theorem~\ref{counting:project} with $q=1$ and sum over the finitely many
choices, using $a^2+b^2\ge2$. For irreducible nonreciprocal $P$
the quotient is reduced, so primitive normalization and the sign
condition recover $P$.
\end{proof}

\paragraph{Another application.}
For fixed $h$ the nonzero integer polynomials of degree at most $d$ with
$\int\log^+|P|\,d\mu\le h$ are polynomially numerous.
Indeed take $(A,B)=(P,1)$, giving $s\le 2e^{2h}$ and
$|P(0)|\le e^h$. This includes arbitrary repeated factors. More
generally the same proof applies to quotients of pairs with
$\int\log\max(|A|,|B|)\,d\mu\le h$ and $B(0)\ne0$.
Allowing $h$ to grow, the simpler rule of recording every
$|r|\ge1/2$ yields a log count $O(e^{4h}(1+h+\log(2d)))$,
including the choices of constants. No bound of this size in
terms of $\log M(P)$ alone follows for reciprocal $P$.

\section{The specialization principle}
Work in the Laurent ring of rank $n\ge1$. Let $A,B$ be nonzero coprime
integer Laurent polynomials (coprime over ${\mathbb{Q}}$), with supports
whose union affinely spans ${\mathbb{Q}}^n$. Choose a generic real linear
form $u$ on ${\mathbb{Z}}^n$, injective on the lattice, and translate both
supports by the same vector so their union has first exponent $0$.
Exchange the two if needed so $b=B_0\ne0$, and put $a=A_0$.

\begin{theorem}[Specialization principle]\label{counting:bridge}
There are $\gg_{A,B,u} D^n$ distinct quotients
\[ A(z^{v_1},\ldots,z^{v_n})/B(z^{v_1},\ldots,z^{v_n}) \]
of degree $O_{A,B,u}(D)$, with the specified constants, for integer
$v$ near $Du$. The specialized joint energies can all be taken
$\le{\mathcal{E}}(A,B)+\epsilon$ for any fixed $\epsilon>0$ and all
sufficiently large $D$. Here ${\mathcal{E}}$ in several variables uses
the full torus.
\end{theorem}
\begin{proof}
Expand $f=A/B$ in the additive monoid generated by the nonzero
exponents of $A,B$, by the geometric series for $1/B$ at $b$.
The monoid has only finitely many elements below any fixed $u$-level,
since the generators have strictly positive weight. Its series
operations therefore make sense.

The support of $f$ spans ${\mathbb{Q}}^n$ linearly. Otherwise some nonzero
integer form $\ell$ vanishes on it. The substitution of $t^{\ell(v)}X^v$
for $X^v$ fixes $f$, so $A_t B=B_t A$. Coprimality implies that
$A_t$ and $B_t$ are obtained by multiplying $A$ and $B$ by a common
Laurent polynomial over ${\mathbb{Q}}(t)$. To see this without extension of
scalars, compare each coefficient of $t$ separately and use
coprimality in the original ring. The common multiplier has
zero width in every coordinate by additivity of widths under
products. Its monomial shift is zero since the supports are unchanged.
Its scalar is one by the constant coefficient of $B$. Hence
$\ell$ vanishes on the whole union, a contradiction.

Choose a finite initial segment of the expansion containing $n$
independent exponent vectors. On a sufficiently small open box about
$u$ this same segment, including the order of its exponents,
persists under specialization by $v/D$. Indeed each generator
retains at least half its weight, so one need only separate
finitely many monoid elements. Thus one recovers $v$ from the
positions of the nonzero coefficients of the specialized quotient:
the $n$ independent scalar products determine $v$. The box
contains $\gg D^n$ such integer vectors after scaling. All
specialized degrees are $O(D)$.

Finally majorize $\log(|A|^2+|B|^2)$ by its continuous regularization
with a positive constant added inside the logarithm. Its mean
decreases to the desired integral, by integrability of the log
of a nonzero polynomial. Approximate the regularization uniformly
by a trigonometric polynomial and discard the $O(D^{n-1})$
vectors orthogonal to one of its finitely many nonzero frequencies.
On every remaining circle its average is the torus average.
This proves the upper bound. Only the upper half of the usual
Boyd--Lawton specialization is needed.
\end{proof}

\section{A strict dimension inequality}
\begin{lemma}\label{counting:rank}
In the notation of Theorem~\ref{counting:bridge}, suppose that for any
two support exponents $i,j$ the integer $A_iB_j-A_jB_i$ is
divisible by $q\ge1$, interpreting absent coefficients as zero.
Then
\[
 (a^2+b^2)^2+2nq^2<{\mathcal{E}}(A,B)^2.
\]
\end{lemma}
\begin{proof}
For two specializations with respective exponent vectors $v,v'$,
the cross product equals
$\sum_{i,j}(A_iB_j-A_jB_i)z^{v\cdot i+v'\cdot j}$.
If the conclusion fails, put $s={\mathcal{E}}(A,B)+\epsilon$.
For sufficiently small fixed $\epsilon,\eta>0$ we have
\[
 n\left(2(q-\eta)^2+(q-\eta)^4/s^2\right)>
 s^2-(a^2+b^2)^2.
\]
The proof of Theorem~\ref{counting:project} with $k=n-1$ now gives
$O(D^{n-1})$ quotients, contradicting Theorem~\ref{counting:bridge}.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{counting:dim}]
Translate a support point to zero and choose coordinates on the
group generated by the differences. Passing to these independent
monomials preserves Haar integration by orthogonality of characters.
Irreducibility is preserved in the smaller lattice, since a
factorization there gives one in the original ring.

First take $A=F$ and $B=\mathbf x^v F(\mathbf x^{-1})$,
where $v$ is the sum of the two opposite extreme exponents
for a generic ordering. Thus their minima coincide. Nonreciprocity
makes them coprime. Both endpoint constants are nonzero and
${\mathcal{E}}=2M(F)^2$. Apply Lemma~\ref{counting:rank} with $q=1$.

For reciprocal $F$ choose a primitive integer direction of positive
width $w$ and complete it to lattice coordinates so $F$ has powers
$0$ through $w$ in $t$, with possible gaps. Use
\[
           A=t F_t,\qquad B=wF-t F_t.
\]
The coefficients of $A$ are obtained by multiplying each coefficient
of $F$ by its $t$-index $j$, those of $B$ by $w-j$. Every two-column
minor is divisible by $w$. The pair is coprime since $A+B=wF$,
$F$ is irreducible and $F_t$ is nonzero of smaller $t$-degree with
$F$ not divisible by $t$. Reciprocity gives $|A|=|B|$ on the torus.
Use a generic ordering whose least exponent has $t$-index zero,
so $a=0$ and $|b|\ge w$. We have $M(A)\le wM(F)$ by the
derivative inequality proved below. Thus
$w^4+2nw^2<4w^4M(F)^4$, as asserted.
\end{proof}

\paragraph{Derivative inequality.}
For a complex slice $f(t)$ of degree $w$, reflect all exterior
roots $\alpha$ into $1/\bar\alpha$, adjusting the leading
coefficient to preserve the circle modulus. Write $g$ for this
polynomial. On $|t|=1$, the summands $t/(t-\alpha)$ of $tf'/f$
have imaginary parts unchanged by reflection. Each real part
is $1/2$ plus a signed deviation that becomes nonnegative under
reflection. Hence $|f'|\le |g'|$ there. All roots of $g'$ are
in the closed disk by Gauss--Lucas. Thus $M(f')\le M(g')=wM(f)$.
Integrate in the other variables, omitting the null set of degree drops.

\section{Consequences and examples}
\paragraph{A second bound for arbitrary irreducibles.}
For a polynomial $F$ of dimension $n$ translate its support to
make the first exponent zero. Use $A=F$, $B=1$. The joint
energy satisfies ${\mathcal{E}}\le 2\exp(2h)$, where
$h=\int\log^+|F|\,d\mu$. Therefore
\[
               h>\tfrac14\log(1+n/2).
\]
This bound holds even for reducible $F$ of dimension $n\ge1$.
It concerns the positive part, which can be large for products
of cyclotomic polynomials. To use it for the original measure,
one would need to control the negative part.

\paragraph{A quantitative obstruction to almost-invariance.}
Let $F$ be irreducible of dimension $n$ and $G$ its image by a
monomial lattice automorphism, with arbitrary monomial translation
and sign changes of variables. If they are nonassociate they are
coprime. After a common shift at least one of the two extremal
constants is a nonzero integer. Using
$2\max(u,v)=u+v+|u-v|$ for the logarithms gives
\[
 \log M(F)+\tfrac12\int\big|\log|F|-\log|G|\big|\,d\mu
     >\tfrac14\log((1+2n)/4).
\]
In particular a high-dimensional bounded-measure family must
have average absolute change of log modulus at least
$\tfrac12\log n-O(1)$ for \emph{every} such nontrivial transform.
The same reasoning applies to two distinct irreducibles of equal
measure and joint support dimension $n$.

\paragraph{A numerical scale.}
For $n=100$ the nonreciprocal bound is $M>51^{1/4}>2.67$.
For reciprocal $F$ of width two it gives $M>(12.75)^{1/4}>1.88$.
For example $1+\sum_{i=1}^{100}(X_i+X_i^{-1})$ is reciprocal
of width two. Irreducibility follows by regarding it, after
multiplication by $X_1$, as a monic quadratic with discriminant
$(C-2)(C+2)$, where $C=1+\sum_{i>1}(X_i+X_i^{-1})$.
These factors are coprime, and each has simple zeros as a
function of $X_2$ over ${\mathbb{Q}}(X_3,\ldots,X_{100})$. Thus their
product is not a square. The univariate reciprocal conclusion
is weak for large width. In particular it makes no improvement
to the universal Lehmer bound.

\section{An exact algorithm for the minimum house}
Write $H(P)=\max_{P(z)=0}|z|$. In this section all polynomials
are monic of degree $d\ge2$ with integral coefficients and nonzero
constant term. We exclude roots of unity.
\begin{theorem}
The smallest house among nonreciprocal irreducibles of degree $d$,
and all its minimizers, can be computed in a number of bit operations
polynomial in $d$. For odd $d$ this solves the unrestricted optimization
problem at that degree. Here the size parameter is the degree itself.
\end{theorem}
\begin{proof}
The polynomial $X^d-2$ is irreducible by Eisenstein. Thus one need
only test $H^d\le2$, so $M\le2$. Any nonunit with this property
has all roots of modulus $2^{1/d}$, by its nonzero integral norm.
Its degree-$j$ coefficient and the opposite one obey
$a_j= a_0 a_{d-j} H^{-2j}$, by pairing each root with its conjugate
$H^2/\alpha$. Thus $d\mid 2j$ whenever $a_j\ne0$.
There are only the binomials and, for even $d$, a possible middle
term of absolute coefficient at most $2\sqrt2$ by the quadratic in
$X^{d/2}$. These can all be tested directly.

For the units normalize $P(0)=1$, write $e=\operatorname{lc}(P)=\pm1$,
and use $f=P/(eP^*)$ with integral coefficients and $f_0=1$.
Generate the tree of integral prefixes through index $d$, retaining
all children for which $S_N\le8$ by Lemma~\ref{counting:step}. This does
not require a test of extendibility. Consecutive candidate residuals
are spaced by one. The coding proof of Theorem~\ref{counting:project} applies
at each depth to this larger tree with the same $s=8$ and $q=1$.
It has at most $O((1+d)^{29})$ nodes per level. There are at most
17 children to test within $|r|\le8$, found by rounding the forecast.
All retained coefficients have polynomial bit size: the minimizing
pair has coefficients bounded by $\sqrt8$ and $K_0=1$, so formal
division gives $|f_j|\le 4^{j+1}$ by induction. Solving the rational
normal equations from scratch at any node has polynomial bit cost
by the determinant bound and fraction-free elimination.

For each sign solve $P=e f P^*$ through order $d$, with the
two end coefficients fixed. Two solutions have zero cross product:
it vanishes through order $d$ and is anti-reciprocal in length $2d$.
If an irreducible nonreciprocal solution exists, coprimality
therefore forces uniqueness, so singular systems may be discarded.
Test integrality and irreducibility by rational linear algebra and
polynomial-time factorization over ${\mathbb{Q}}$ by Lenstra, Lenstra and Lov\'asz (Math. Ann. 261 (1982), 515--534). For exact
comparison, $H^2$ is the largest real root of the characteristic
polynomial of the tensor square of the companion matrix. Its roots are
the products of two roots, including the product of a largest one
with its complex conjugate. Standard polynomial-time real root
isolation and gcd tests suffice. Finally a reciprocal irreducible of
odd degree greater than one is impossible, by pairing inverse roots.
\end{proof}

\section{Small-degree computations and the powers of five}

For an exact check in odd degree restrict the tree to units. For a strict radius $R$ with
$R^d\le h\le2$, one may cap the energy at any rational number at
least $2h^{2(d-1)/d}$ since at least one root is interior.
Use $2R^{2(d-1)}$ in degrees $3,5,9$ and $6.562683$
in degree $7$ (an upper bound on $2\cdot2^{12/7}$ by integer powers).
In degree $7$ the tighter cap $2R^{12}$ instead gives $30\,415$
prefixes and $1\,872$ candidates with the same two survivors.
The table records the finite calculation for these strict radii. The fourth column
counts the integral nonreciprocal solutions of the linear system prior
to disk and irreducibility tests.
\[
\begin{array}{rcrrr}
d&R&\text{prefixes}&\text{candidates}&\text{survivors}\\ \hline
3&1.151038&25&8&2\\
5&1.121730&1109&140&2\\
7&1.093000&72675&3288&2\\
9&1.048004&12121&1704&2
\end{array}
\]
For the strict disk test substitute $Rz$, clear denominators and
write $U$ for the resulting polynomial. Reject if
$|U_0|\ge|U_n|$. Otherwise replace it by $(U_nU-U_0U^*)/z$.
On the circle the two summands have strictly ordered moduli except
at common circle zeros, which persist. In the absence of such zeros
Rouch\'e gives equivalence of the two disk tests, accounting for
the removed zero. This proves correctness by induction.

\paragraph{A dichotomy independent of the counting theorem.}
Let $p$ be prime, $p\ne3$, and let $H_{\min}$ denote the minimum over all admissible irreducibles. Set $b_j=p^j\log H_{\min}(p^j)$.
For $j\ge1$ the sequence $b_j$ is nonincreasing. Either a tail is constant, contradicting
Boyd's prediction (Math. Comp. 45 (1985), \S2) that the proportion of exterior conjugates of
extremizers tends to $2/3$, or there are infinitely many strict
decreases, each forcing all minimizers at the new degree to be
primitive with respect to power substitution.

Indeed if $P$ minimizes in degree $d>1$ then $P(X^p)$ is irreducible.
Otherwise for a root $\alpha$ of $P$ some $p$th root $\beta$
has degree $s<p$ over $K={\mathbb{Q}}(\alpha)$. Its relative norm $u$ satisfies
$u^p=\alpha^s$. By B\'ezout, $K$ contains a $p$th root of $\alpha$.
That root is integral and generates $K$, with strictly smaller house,
a contradiction. Substitution now proves monotonicity and preserves
the exterior proportion. A constant tail would thus give a sequence
with fixed proportion of denominator dividing $p^j$ for one fixed
$j$, necessarily different from $2/3$. A substitution at a strict
drop would be a substitution by $p$ already, contradicting the
previous minimum.

In particular for $p=5$ the two survivors are obtained from
$X^5-X^3-X^2+X+1$ by replacing $X$ by $-X$ and restoring monicity.
For this polynomial the disk recursion at radius $1.01$
gives one interior root (when the constant dominates, reverse and
subtract the reversed count from the degree; the strict comparisons
exclude boundary roots). Sturm division gives one real root. The four others are exterior and the remaining real one is interior by the unit norm. Thus substitution
forever from degree five would give proportion $4/5$. The dichotomy
does not determine which alternative holds.

\section{The first multivariate nonreciprocal value}
We determine the support and all equality cases in higher dimension.
The bounded-length conclusion of Chapter~\ref{ch:IV} does not prescribe
three terms. Here we need the computer-assisted trinomial theorem
of Chapter~\ref{ch:II}, at its full strict threshold
\[
  \Lambda=7710970/5579403,\qquad \gamma=M(1+X+Y).
\]

With the ordinary reversal used here, that theorem says that for a
primitive irreducible nonreciprocal $P\in{\mathbb{Z}}[z]$, $P(0)\ne0$ and
$M(P)<\Lambda$, the quotient $P/P^*$ is, up to sign and inversion,
the quotient of a signed height-one trinomial by its reversal.
Indeed both ends are units by Jensen, and changing the normalization
of the reversal therefore introduces only a sign. The multiplier may
be $1$ or a cyclotomic product after a power substitution.
\begin{theorem}[Using the trinomial theorem of Chapter~\ref{ch:II}]

If $F$ is an irreducible nonreciprocal Laurent polynomial over
${\mathbb{Z}}$ of dimension $n\ge2$ and $M(F)<\Lambda$, it is a
trinomial with unit coefficients and $n=2$. In particular the
minimum in these dimensions is $\gamma$, with no further value
in $[\gamma,\Lambda)$.
\end{theorem}
\begin{proof}
Normalize the exponents and the reversed polynomial $G$ as in
the proof of Theorem~\ref{counting:dim}. Choose integer specializations
$v$ preserving the ordering and escaping every fixed rational
hyperplane, with $M(F_v)<\Lambda$. This is precisely the upper
semicontinuity construction in Theorem~\ref{counting:bridge} applied
with successively longer finite lists of excluded hyperplanes.
For all large indices $F_v$ is nonreciprocal: the normalized reversed support has the same extreme positions, so separation on the union would lift reciprocity to $F$. It has exactly one nonreciprocal irreducible
factor, counted with multiplicity. Indeed every such factor has
measure at least $(1+\sqrt{17})/4$ as shown next.
For such a factor both ends are units, so its normalized quotient has integral Taylor coefficients. Write this
quotient as $J/K$ with $J(0)=K(0)=1$ and both moduli
equal to $M$ on the circle, by the spectral factor construction
of Lemma~\ref{counting:step}. Each positive-order Taylor coefficient of either
has modulus at most $M-1/M$, by averaging over roots of unity of
its index and applying Schwarz--Pick to the resulting function
of that power. At the first discrepancy this gives
$1\le2(M-1/M)$, proving the stronger bound whose square exceeds
$\Lambda$. Reciprocal factors cancel in $F_v/G_v$ up to sign.
Remove monomials and normalize the sign of the unique
nonreciprocal factor. It is primitive, of positive degree and nonzero
constant, and its measure is at most $M(F_v)<\Lambda$, since all the
other integral factors have measure at least one. It is this factor,
not the possibly reducible specialization, to which Chapter~\ref{ch:II} applies.
We obtain
\[
                   F_v V_v=\pm G_v U_v,
\]
where $U_v$ is a signed trinomial with exponents $0,k_v,l_v$
and $V_v$ its reversal. We may interchange the trinomials.
Pass to a subsequence with fixed signs.

\paragraph{Lifting the identity.}
Take the finitely generated group of integer sequences generated
by the $n$ coordinate sequences of $v$ and by $k_v,l_v$, modulo
eventual equality. Pass first to a diagonal subsequence on which
each fixed integer relation holds eventually or fails eventually.
This group is free abelian. The coordinate sequences give an
embedded copy of ${\mathbb{Z}}^n$. The cross product identity holds in
the group ring since its finitely many monomial collisions have
stabilized.

Map this group linearly over ${\mathbb{Q}}$ back to ${\mathbb{Q}}^n$ by a retraction
fixing the coordinate subgroup. Choose it generically so that
the three exponents of $U$ remain distinct. This is possible
because any nonzero difference inside the coordinate span is
already preserved, while the other differences exclude finitely
many proper affine subspaces of the available maps. Clear
denominators with a common $N\ge1$. The resulting Laurent identity is
\[
          F(\mathbf X^N)V'=\pm G(\mathbf X^N)U'.
\]
The two polynomials $F(\mathbf X^N),G(\mathbf X^N)$ remain coprime.
Indeed if they have a common nonunit divisor over ${\mathbb{Q}}$, take the
product of that divisor under all coordinatewise twists by $N$th
roots of unity. This is a nonunit with rational coefficients in
$\mathbf X^N$, by invariance under the twists and Galois.
It divides powers of both substitutions, with invariant quotients,
contradicting coprimality downstairs.

Consequently $F(\mathbf X^N)$ divides $U'$. The dimension of a
factor cannot exceed the dimension of a product, by additivity of
Newton widths. Thus $n=2$ and the two differences in the support
of $U'$ are independent. Such a trinomial is absolutely irreducible
in the Laurent ring. Indeed after a unimodular change of coordinates
and multiplication by a unit it has the form
$1\pm X^a\pm X^bY^c$, $a,c>0$. Apply Eisenstein in $Y$
at a simple zero of $1\pm X^a$, over ${\mathbb{C}}[X^{\pm1}]$.
This proves the assertion about $F$, since its content is one.
The monomial map defined by two independent differences preserves
Haar measure, and signs can be absorbed by phase shifts.

Finally Jensen gives $\log\gamma=\int\log^+|1+z|\,d\mu$.
Integrating the series for $\log |1+r e^{it}|$ on
$0\le t\le2\pi/3$ and taking $r\uparrow1$ gives
$\sqrt3/(2\pi)\sum_{j\ge1}a_j/j^2$ with period
$(1,1,0,-1,-1,0)$. Integration gives a summable majorant.
The first 30 terms of the sum are less than $1.171$ and the
tail is at most $2/31^2$ by partial summation.
Thus $\log\gamma<0.3234<\log\Lambda$, the latter inequality
following already from the first three terms of the
$2\operatorname{arctanh}((\Lambda-1)/(\Lambda+1))$ series.
\end{proof}

%% file: chapters/VI.tex
\section{A variance bound for reversal quotients}
We refine the prediction bound of Chapter~\ref{ch:V}. The index in the exponent
of the count records a choice in a Taylor expansion; it is not a bound
on the number of monomials. The later sections concern actual sparse
polynomials and Salem multiples.

For an integer polynomial $P$ of degree $d$ with both end coefficients
units, normalize $P(0)=1$ and put
\[
 A(z)=z^d P(1/z)/\operatorname{lc}(P),\qquad
 F=P/A,\qquad m=\log M(P).
\]
We count distinct rational functions $F$. This counts irreducible
nonreciprocal polynomials up to sign, since they are coprime to their
reversals. Reciprocal factors cancel.

\begin{theorem}\label{short:five:count}
For $d\le D$ and each of the following restrictions,
the number of quotients is $O(D^b)$ with the indicated $b$.
\[
\begin{array}{c|ccccc}
m\le & .3207&.3558&.3862&.574&\log 2\\ \hline
 b&3&4&5&15&27 \\
 T&3.799&4.075&4.330&6.306&8
\end{array}
\]
Here $T$ bounds $2M(P)^2$ from above. The finite verification below uses integer arithmetic.
\end{theorem}

For instance, with $H$ the house as in Chapter~\ref{ch:III}, monic irreducible nonreciprocal competitors at
$d\log H\le.574$ with at most $.672d$ exterior roots have
$m\le .574\cdot .672<.3862$. Their total number through degree $D$
is $O(D^5)$. This applies eventually if their exterior fraction tends
to $2/3$. It does not exclude any particular degree. Applied to the
specialization principle of Chapter~\ref{ch:V},
the same exponents bound the ranks of multivariate polynomials coprime to
their reversals in the strict measure windows: for unit extreme
coefficients the specialization principle gives the same number of
distinct quotients up to a fixed factor for signs, and a nonunit
vertex already forces measure at least two.

\section{Prediction on the circle}
All integrals below use probability Haar measure. Write $f_i=[z^i]F$
for the integral coefficients. There are analytic functions $J_*,K_*$
with constant terms one, $J_*=F K_*$ near zero and
$|J_*|=|K_*|=M(P)$ almost everywhere on the circle.
Indeed, split $P=P_i P_o P_c$ into constant-one factors for the
interior, exterior and circle roots respectively. The circle factor
is its own normalized reversal. Then
$J_*=P_i/P_i^*$ and $K_*=P_o^*/P_o$ work, with $*$ denoting normalized
reversal. The leading coefficient moduli of $P_i,P_o$ are $M(P)$
and $M(P)^{-1}$ by the unit ends.

After $f_1,\ldots,f_{n-1}$, let $V=(J,K)$ be the real polynomial
pair of least squared Hardy norm $S$ with constant terms one and
$J=F K\pmod {z^n}$. Its entries have degree less than $n$.
The initial pair is $(1,1)$, $S=2$. Always $S\le T$ by truncation.
Define the forecast $\tau=[z^n]J/K$, the residual $r=f_n-\tau$
and $a=r/S$.

\begin{lemma}
On the circle $|J|^2+|K|^2=S$ pointwise. The next minimizer and energy
are
\[
 V'=V+a z^n(\overline K,-\overline J),\qquad
 S'=S+r^2/S.
\]
\end{lemma}
\begin{proof}
Induct on $n$. The added direction $W=z^n(\overline K,-\overline J)$
is polynomial with zero constant terms and is pointwise orthogonal
to $V$. Its determinant with $V$, in the order $W,V$, equals $S z^n$.
Consequently $V'$ fits the new prefix and has constant squared norm
$S'$. If $U$ is tangent to the new constraints, it has zero constant
terms and $U_1=F U_2\pmod {z^{n+1}}$. It is orthogonal to the old
minimizer and to $W$, since $[z^n](U_1 K-U_2 J)=0$.
This proves minimality.
\end{proof}

\section{Variance of the two squared moduli}
Define
\[
 g=(|J|^2-|K|^2)/S,\qquad y=JK/S,\qquad v=\int_{\mathbb{T}} g^2.
\]
Then $4|y|^2=1-g^2$. The scalar product of $V$ with $(J_*,K_*)$
is $S$ by minimality. Cauchy--Schwarz gives
\[
 S^2\le M(P)^2\left(\int_{\mathbb{T}} (|J|+|K|)\right)^2
 \le M(P)^2 S(1+\sqrt{1-v}).
\]
Thus every prefix satisfies
\begin{equation}\label{short:five:cap}
 2S\le T(1+\sqrt{1-v}).
\end{equation}

For any later minimizer $V_1$ with energy $S_1$ and variance $v_1$,
\begin{equation}\label{short:five:loss}
 \sqrt{v_1}\ge\max\{0,\sqrt v-2\sqrt{1-S/S_1}\}.
\end{equation}
Indeed, for two complex unit vectors $u,w$ in dimension two, the
difference of their rank-one projections has eigenvalues
$\pm\sqrt{1-|\langle u,w\rangle|^2}$. The change in the difference of the
two diagonal entries is at most twice this quantity. Use the pointwise
unit vectors $V/\sqrt S,V_1/\sqrt{S_1}$, whose integrated scalar product
is $\sqrt{S/S_1}$ by minimality, and apply Cauchy--Schwarz and the
triangle inequality.

Put ${\varepsilon}=10^{-5}$. Call $n$ a free index if the chosen integer $f_n$
differs from the nearest integer to $\tau$ (break ties downwards) and
\begin{equation}\label{short:five:test}
 \operatorname{dist}(\tau,\mathbb Z)<{\varepsilon},\qquad
 |\widehat{gy}(n)|<{\varepsilon},\qquad |\widehat{y^2}(2n)|<{\varepsilon}.
\end{equation}
Here $\widehat{p}(k)=\int p(z)z^{-k}$.
At a free index put $h=(1-a^2)/(1+a^2)$ and $w=2a/(1+a^2)$.
The update gives $g'=h g+2w\Re(z^{-n}y)$, hence
\begin{equation}\label{short:five:gain}
 v'\ge (1-3w^2/2)v+w^2/2-4{\varepsilon}.
\end{equation}
Indeed the error is the real part of
$4hw\widehat{gy}(n)+2w^2\widehat{y^2}(2n)$, and
$4|hw|+2w^2\le4$. The main terms follow from $4|y|^2=1-g^2$.

\section{How many choices require an index?}
Forecasting the nearest integer gives a deterministic continuation
from each prefix. End it at $2D$ or just before the energy would
exceed $T$. On any such continuation the number of positions failing
\eqref{short:five:test} is bounded independently of $D$.
For the first test use $S'-S\ge{\varepsilon}^2/T$ at each failure.
For the other tests divide the energies into intervals of length
$\delta={\varepsilon}^2/10^4$. On each interval the normalized pairs
$V/\sqrt S$ are within $\sqrt{\delta}$ in $L^2$ of the first one,
since $2(1-\sqrt{S/S_1})\le S_1-S$.
For unit vectors the functions $gy$ and $y^2$ are Lipschitz with
constant at most $8$ by the product rule. Each of their Fourier
coefficients therefore changes by less than ${\varepsilon}/2$. By Parseval
there are at most $4/{\varepsilon}^2$ frequencies for each of the two
reference functions with coefficient modulus at least ${\varepsilon}/2$.
This proves the assertion.

Every departure from a nearest forecast costs at least $1/(4T)$
in energy, so their total number is bounded by $4T(T-2)$.
Every alternative integer is within $T$ of the forecast. At a
departure, the initial segment of the deterministic continuation
up to and including that position is admissible, since the nearest
integer costs no more. Thus the place of a departure failing
\eqref{short:five:test} can be specified by its ordinal among a bounded
list. Other departures cost one index in $[1,2D]$ each.
If there are at most $b$ free indices we obtain $O(D^b)$ prefixes.
Agreement through $2D$ determines the quotient by cross multiplication.

\section{Bounding the number of free indices}
Suppose there are $N=b+1$ free indices. Write $r_0=1-{\varepsilon}$.
At these indices $|r|\ge r_0$ and in fact $|r|\le1+{\varepsilon}$.
Otherwise one has $|r|\ge2-{\varepsilon}$ at one of them, which is impossible
since $S'^2\ge S^2+2r^2$ and in every row
\[
 4+2((N-1)r_0^2+(2-{\varepsilon})^2)>T^2 .
\]
Thus $1-3w^2/2>0$ using $S\ge2$.
Between free indices apply \eqref{short:five:loss} once, however long
the interval. Maintain states $(x,V_0)$ meaning
$S\ge x$ and $\sqrt v\ge V_0$ immediately after the previous free
index, starting with $(2,0)$.

Partition possible energies immediately before the next free index
into boxes $[l,u]$. From each previous state with $x\le u$ carry over
the lower bound $\max(0,V_0-2\sqrt{1-x/u})$ for $\sqrt v$.
Take the smallest such bound $b_0$ in each box.
Keep all variance bounds capped at $1/3$ before taking square roots.
Since $s+r_0^2/s$ increases for $s\ge2$ and $2a/(1+a^2)$ increases
on $0\le a\le1$, we can use
\[
 x'=l+r_0^2/l,\quad W=\frac{4r_0^2 u^2}{(r_0^2+u^2)^2},
 \quad v_{\rm low}=\max\{0,b_0^2+(1-3b_0^2)W/2-4{\varepsilon}\}.
\]
This uses \eqref{short:five:gain} first with $v$ replaced by $b_0^2$
and then with $w^2$ replaced by $W$. Discard the state if
\eqref{short:five:cap} fails already at $x',v_{\rm low}$.
Otherwise keep $(x',\sqrt{v_{\rm low}})$, taking the smaller bound
if an energy key repeats.

\paragraph{Finite verification.}
Use the integer scale $G=10^8$ for energies and square roots,
$G^2$ for variance, rounding lower bounds down. Partition energies
at multiples of $0.001$ (in row four, $0.0002$), starting at $2$.
For $j$ free indices still to come the upper endpoint is bounded by
$t_j$, starting from $t_0=T$, where
\[
 t_{j+1}=\left\lceil G(t_j+\sqrt{t_j^2-4r_0^2})/2\right\rceil/G .
\]
This inverts the smallest possible energy increase. A negative radicand
means no predecessor. Intersect each box with this upper cutoff; skip
boxes without a predecessor. To round a subtracted square root of $q$
upward use $(1+\lfloor\sqrt{\lfloor G^2q\rfloor}\rfloor)/G$.
Compute $x'$ and $v_{\rm low}$ by the displayed rational formulas,
rounding them down to their respective grids; take the square root
of the latter rounded down, capped at $\lfloor G/\sqrt3\rfloor/G$.
Test the cap inequality with these lower bounds by squaring only
when $2x'>T$. Drop states also if $x'>t_{j-1}$. Iterating from
$j=b+1$ down to $1$ gives zero surviving states in each of the five
rows. The energy caps follow by summing the exponential series through
order 20 with a geometric tail of ratio $2m/22$ in the first four
rows, and directly in the last. This proves Theorem~\ref{short:five:count}.

At $M\le2$, the same exponent $27$ bounds the irreducible
nonreciprocal count without the unit restriction: in Chapter~\ref{ch:V}'s
projective count, nonunit ends imply $a^2+b^2\ge5$, so their exponent
is at most $\lceil(64-25)/2\rceil-1=19$.

\section{Eight terms near measure two}

For an integral Laurent polynomial $F$ let $m(F)$ be the mean of
$\log|F|$ on its unit torus with Haar probability, and $M(F)=\exp m(F)$.
Rank means affine dimension of the support. Reciprocity means association in the Laurent ring with the image under inversion.
We count short representatives and the irreducible nonreciprocal factors
that occur in them.

\begin{theorem}\label{short:short}
Let $2\le T\le 2\exp(1/200000)$. Let $\mathcal P_D$ be the set of
nonzero integral polynomials with nonzero constant coefficient, degree
at most $D$, at most eight nonzero terms and $M\le T$. Let $\mathcal I_D$
be the set of primitive irreducible nonreciprocal polynomials of degree
at most $D$, with positive leading coefficient, dividing at least one
member of $\bigcup_{E\ge1}\mathcal P_E$. The representative may have
arbitrarily large degree. Then
\[
          \boxed{\,\#\mathcal P_D\asymp D^5,\qquad
                   \#\mathcal I_D\asymp D^5.\,}
\]
Both conclusions hold with strict $M<T$. In both lower bounds six
terms in the representative suffice.
\end{theorem}
\begin{proof}
First, every integral Laurent polynomial in rank at least six with
at most eight terms satisfies
\begin{equation}\label{short:gap} m\ge\log2+10^{-5}.\end{equation}
To include nonunit vertex coefficients, argue as follows. In the
simplex case (seven or eight affinely independent terms) and in the
unequal-height case of Theorem~\ref{short:eight}, Jensen gives at least the
expectation of the positive logarithm of the modulus of the bottom sum. Its coefficients
may be arbitrary nonzero integers. This expectation is nondecreasing in
each modulus by the subharmonic mean inequality for $\log^+|z|$ after
fixing the other phases. Extra independent summands can be removed
the same way. Thus Certificate I suffices. In the equal-height case
all points are vertices. If a coefficient has modulus at least three,
directional Jensen suffices. Unit vertices were treated by Certificate II.

Suppose a coefficient of modulus two lies in the support of the
relation. Choose it and one opposite sign of the relation as the two
upper points. The binomial contributes mean $\log2$. When all five
bottom phase differences after absorbing signs have arguments in
$[-1/2,1/2]$, the bottom sum has modulus above five and the top has
modulus at most four. The extra contribution is at least
$(2\pi)^{-5}\log(5/4)>10^{-5}$.
If the coefficient of modulus two lies outside the relation, it is
an apex over the remaining seven points. Jensen gives the mean of
$\log\max(2,|B|)$ for their sum $B$. Here ${\mathbb{E}}|B|^2\ge7$ by Parseval
and $|B|\le14$. Thus $\Pr(|B|\ge9/4)\ge(7-81/16)/196$,
again more than sufficient after multiplication by $\log(9/8)$.
This proves \eqref{short:gap}.

Fix the term count $k\le8$ and coefficient list. Only finitely many
lists occur by the Dobrowolski--Smyth height inequality [DS],
$H\le 2^{k-2} M$ for $k\ge2$ (constants are immediate).
Write the exponents as $(0,a_1,\ldots,a_{k-1})$. We claim that all
admissible vectors $a$ are contained in finitely many rational linear
subspaces of dimension at most five.

Otherwise enumerate the rational subspaces of dimension at most five,
choosing at step $j$ an admissible vector outside the first $j$.
By diagonal extraction every integer relation on these vectors is either
eventually true or eventually false. The eventually true relations form
a saturated subgroup $H$ of ${\mathbb{Z}}^{k-1}$. Its quotient has rank at least
six, since a finite basis of $H$ annihilates all sufficiently late
vectors. In this quotient form the Laurent polynomial $G$ on the images
of zero and the coordinate vectors with the fixed coefficient list.
The exponents remain distinct, and the rank of the support equals
the rank of the quotient. The specialization vectors in quotient
coordinates have shortest nonzero relation tending to infinity,
since each fixed nonzero relation eventually fails. Boyd--Lawton
therefore gives $m(G)\le\log T$, contradicting \eqref{short:gap}.
Projecting each subspace injectively to at most five coordinates now
gives $O((D+1)^5)$ vectors. This proves the first upper bound.
The finite collection of subspaces is independent of the degree bound.

\noindent\textit{Removing the degree bound on the representative.}
For each factor $P$ of degree at most $D$, take any allowed
representative $Q=PV$, and form $R=P^*V$ with
$P^*(z)=z^{\deg P}P(1/z)$. Then
\[
  Q(z)Q(1/z)=R(z)R(1/z),\qquad Q/R=P/P^* .
\]
The two ordered coefficient lists have only finitely many possibilities:
for $Q$ this follows from [DS], and for $R$ from equality of sums of
squares at the constant coefficient. This argument puts no degree
restriction on either list.

Fix both lists, a subspace of dimension at most five for the exponents
$a$ of $Q$ as just proved, and the partition into equal differences of
exponents within each list, including comparisons between differences
of the two lists. There are finitely many such patterns. Take the
rational vector space of pairs of exponent lists $(a,b)$ satisfying
the subspace condition and the recorded difference equalities,
with both initial exponents zero. Impose no inequalities. We show that projection to $a$
is injective. It is important here to preserve all terms as formal
monomials, including terms that would merge on a single kernel vector.

Choose a rational basis of the solution space and regard every exponent
as its coordinate linear functional, clearing a common denominator.
These vectors define two Laurent polynomials $\mathcal Q,\mathcal R$
with the same autocorrelation: each recorded difference class has equal sums of coefficient products on both sides, and merging classes preserves equality. No two terms within
one list merge identically, since the original exponent lists are a
solution. Along any vector in the kernel of projection to $a$,
$\mathcal Q$ has width zero. Width is additive under multiplication,
so the autocorrelation identity gives twice the width of $\mathcal R$
equal to zero as well. Since its initial exponent is the zero functional,
every $b$ coordinate vanishes on the kernel. This proves injectivity.

Thus all joint exponent lists in this pattern belong to a subspace of
dimension at most five. Choose which terms have exponents $\le2D$
in each list. The corresponding projection has at most $(2D+1)^5$
possible integral vectors, by further projection to independent
coordinates. These entries determine both polynomials modulo $z^{2D+1}$
and hence their quotient there, since $R(0)\ne0$. They determine
$P/P^*$ exactly by cross multiplication and the degree bound on $P$.
Coprimality with $P^*$ and primitive normalization recover $P$.
This proves the upper bound for the factors.

For the lower bound use Dubickas--Jankauskas [DJ], Lemma 3.3 and
Section 4 with $k=5$. Their box contains $\gg D^5$ distinct
$1+\sum_{i=1}^5z^{a_i}$, each with a unique nonreciprocal irreducible
factor, distinct across the box. By Certificate I the five-dimensional
simplex measure is strictly below two. Boyd--Lawton therefore puts the
whole representative below two except possibly when a relation of
bounded length holds. Those exceptional vectors lie in finitely many
proper hyperplanes and contribute $O(D^4)$. This proves both lower
bounds.
\end{proof}
\paragraph{Scope.}
The factors may be dense. For the factor count the degree bound applies
only to the factor. The term and measure bounds apply to its representative. The number of all nonreciprocal
irreducibles of bounded measure is a separate problem.

Here the height bound is due to Dobrowolski and Smyth [DS],
\emph{Mahler measures of polynomials that are sums of a bounded
number of monomials}, arXiv:1606.04376; [DJ] denotes Dubickas and
Jankauskas, Acta Arith. 157 (2013), 357--364.

\subsection{The low-rank obstruction}
\begin{theorem}[Computer-assisted]\label{short:eight}
Every integral Laurent polynomial of affine support dimension six
with at most eight nonzero terms has $M\ge2$. Irreducibility is not
required. Moreover $M(1+X_1+\cdots+X_5)<2$.
\end{theorem}
\begin{proof}
Assume $M<2$. Every vertex coefficient is a unit by directional Jensen.
If six affinely independent support points are the entire bottom level
and the top is a singleton, Jensen along the levels gives at least
${\mathbb{E}}\log^+|Z_1+\cdots+Z_6|$ for independent uniform phases $Z_i$.
Indeed the five phase differences are independent by surjectivity of
the torus homomorphism, and one may add a common random rotation.
The lower bound exceeds $\log2$ by Certificate I below.
This covers seven terms.

With eight terms let $\lambda$ be the primitive affine relation.
Whenever two entries of opposite signs differ in absolute value, omit
their points. The other six are affinely independent by uniqueness
of the relation. A form constant on these six puts the omitted points
strictly on the same side at distinct heights, by the relation.
This gives the forbidden configuration. In the remaining case every
nonzero entry is $\pm1$, with $r+1$ entries of each sign and
$1\le r\le3$. All points are vertices: a nonvertex would give a
relation with one side a singleton. Omit opposite signs again.
The upper level now contains two terms at equal height. Its ratio of
phases, up to inversion and a sign $\sigma$, is the product of $r$
lower phases divided by $r$ other lower phases, by the relation.
Thus the logarithmic measure is exactly
\[
  {\mathbb{E}}\log\max(X,Y),\qquad X=\left|\sum_{j=1}^6 Z_j\right|,\qquad
  Y=|1+\sigma Z|,\qquad
  Z=\frac{Z_1\cdots Z_r}{Z_{r+1}\cdots Z_{2r}} .
\]
This follows by Jensen on the two levels, also if their spacing is
greater than one. Certificate II excludes all six cases.

\noindent\textbf{Certificate I.}
For $n=5,6$ put $x=|\sum_{j=1}^nZ_j|^2$. The logarithmic measure $m_n$ of
the $n$-dimensional simplex polynomial is ${\mathbb{E}} f(x)$ with
$f(x)=\tfrac12\log^+ x$ by Jensen. Take integer vectors $c$ of length 45. With $C=10^{10}$ write
\[
 p(x)=\sum_{j=0}^{44}(c_j/C)T_j(2x/n^2-1),\qquad
 \sigma_6=1,\quad \sigma_5=-1.
\]
Bound from above $p-\sigma_n f$ at all
mesh points $i/1024$ in $[0,n^2]$. The vectors in increasing order
of $j$, first $n=5$ and then $n=6$, are
{\footnotesize
\begin{verbatim}
-10446165642 -7458639785 2527977861 -971404076 284245833 44055217 -188449950 230115754
-214316778 168778509 -111868969 56055259 -8618824 -26226157 47252599 -55352060 52656673
-42295897 27590999 -11614393 -2927597 14267839 -21355240 23913662 -22507257 17983567
-11619336 4720147 1653733 -6536550 9458566 -10374197 9255988 -6835390 3545050 56582
-3104620 5442868 -7005059 7046099 -6618554 5712321 -3530099 2646621 -1444441

12018449792 7895450285 -2970739351 1335697444 -596725124 183571330 32399396 -150293520
198381580 -203647358 183968257 -146232720 104731776 -59419300 20318317 14009512 -38604913
54715731 -62195816 61147732 -54728270 42670338 -29111574 13933205 -68047 -11468292
20607571 -24745031 27396792 -24121140 20957685 -13199205 6751605 1048154 -8788542
12054970 -20283514 15313078 -25921291 10765412 -26042576 1063275 -22365969 -4296909 -9921020
\end{verbatim}
}
Between mesh points add
\[
 \left(\frac{4\sum |c_j|j^4}{Cn^4}+\frac{\mathbf1_{n=5}}2\right)
 / (8\cdot1024^2).
\]
Indeed two applications of Markov's inequality bound $|T_j''|$ by
$j^4$, and linear interpolation needs only a lower bound for
$(p-\sigma_n f)''$. The corner at one is a mesh point.
To integrate $p$ exactly use $a_{1,k}=1$ and
$a_{n,k}=\sum_{j=0}^k\binom{k}{j}^2 a_{n-1,j}$ for ${\mathbb{E}} x^k$, by
independent phases. After subtracting the certified slack the rational
bounds give $m_6-\log2>0.0067$ and $\log2-m_5>0.0644$.
Specifically, ${\mathbb{E}} p>-0.628607$ for $n=5$ and ${\mathbb{E}} p>0.699970$ for $n=6$,
and the respective total upper errors are less than $0.000025,0.000034$.

For clarity, the mesh arithmetic uses downward integer rounding at
scale $U=10^{12}$. The error in $T_j$ is at most $j(j+1)/(2U)$:
the impulse response of the recurrence is the second-kind Chebyshev
polynomial of order $k$, bounded by $k+1$ on $[-1,1]$.
To enclose $\tfrac12\log x$ for $x\ge1$, extract powers of two
and use $\operatorname{arctanh}((y-1)/(y+1))$ for $1\le y\le2$.
Twelve terms at argument $z\le1/3$ leave at most
$3^{-25}/(25(1-1/9))$. Errors of successively rounded odd powers
are bounded by $(1+3j)/U$ for the power $2j+1$, by induction.
The total logarithm error is below $1000/U$, including the
extracted powers of two (at most five); add also
$\sum_j |c_j|j(j+1)/(2CU)$ for the rounded recurrence.

\noindent\textbf{Certificate II.}
The variables $X,Y$ are dependent. Set $t=1-X^2/36$, $y=Y^2/4$,
$N=72$, $K=256$, $L=K-N$, and use
\[
 b_i=\binom Ni(1-t)^i t^{N-i},\quad
 q_i(y)=\sum_{0\le j\le6,\ jN\ge54i}\binom6j y^j(1-y)^{6-j},
 \qquad p=\sum_{i=0}^8 b_i q_i.
\]
These weights give $0\le p\le1$ and $q_0=1$, hence the integrand
is bounded below by $(1-p)\log X+p\log Y$.

To evaluate a lower bound without numerical quadrature first use
\[
 (1-t^N)\log X\ \ge\
 (1-t^N)\log6-\sum_{j=1}^N\frac{t^j}{2j}
      +\sum_{j=N+1}^K\frac{N t^j}{2j(j-N)} .
\]
This follows by expanding $\log(1-t)$ and dropping a positive tail.
For each remaining subtracted term $b_i q_i\log X$, $i>0$, use the
upper bound $\log X\le\log6-\sum_{j=1}^L t^j/(2j)$.
Collect the coefficient ${\mathbb{E}}(1-p)$ before rounding $\log6$ down.
For $\log Y$, the Fourier coefficients in the argument of $\sigma Z$
are zero at zero and $(-1)^{|h|+1}/(2|h|)$ elsewhere, in $L^2$.
Multiply by the finite Laurent polynomial $q_i$ first.
Only frequencies $|h|\le N/r$ contribute against $b_i$.

Here is the complete moment rule for the computation. For
$h\ge0$ put $\nu_i=h$ for $1\le i\le2r$ and zero otherwise. Then
\[
 {\mathbb{E}} X^{2j}Z^h=(j!)^2
   \sum_{\substack{e_i\ge0\\\sum e_i=j-rh}}
      \prod_{i=1}^6\frac{1}{e_i!(e_i+\nu_i)!}.
\]
It follows by matching phase exponents in the two multinomial powers.
Negative frequencies give the same numbers. One can convolve
the six sequences after multiplying the term of index $a$ by
$a!(a+\sum\nu_i)!$ with the sum taken over processed coordinates.
The convolution weights are therefore products of two binomial
coefficients. The binomial theorem gives all moments of $t$.
All final comparisons use integers and fractions. The resulting
strict lower bounds for $m-\log2$, rounded down, are
\[
 \begin{array}{c|cc}
 r &\sigma=+1&\sigma=-1\\\hline
 1&.01159&.06865\\
 2&.05440&.02579\\
 3&.01716&.05858
 \end{array}
\]

Here one may use $1.791759469228$ as a lower bound on $\log6$ and
$0.693147180559<\log2<0.693147180560$ by the same series.
\end{proof}

\section{Salem polynomials of length six}

We use the convention of McKee and Smyth in \emph{Short Salem polynomials} (arXiv:2605.19013). A Salem
polynomial is the minimal polynomial of a Salem number $\tau$ times
a monic product of cyclotomic polynomials, with no restriction on
repetition. Its length is the sum of the absolute values of its
coefficients. In particular it has only one root outside the unit
circle, and that root is real and positive.

\begin{theorem}\label{short:main}
Every Salem polynomial of length six has $\tau>101/100$.
\end{theorem}
\begin{corollary}
Taking Theorem 2 of McKee--Smyth, \emph{Short Salem polynomials} (arXiv:2605.19013) in its computed range as input, the
twelve families and 126 tabulated polynomials there exhaust length six
without any assumption of Lehmer's conjecture.
\end{corollary}

The corollary counts polynomials, not distinct Salem numbers.
The smaller enumeration proves the bound on $\tau$ independently of the classification; the larger one gives the optimal degree ratio.

\section{A short-multiple version of the prime test}
Let $H$ have degree $N$ and the minimal polynomial $P$ of $\tau$
have degree $d$. For any prime $p$, $H(\tau^p)$ is divisible by $p$ in
the algebraic integers by reduction of $H(\tau)^p$.
It is nonzero since $\tau^p>\tau$. Taking its absolute norm gives
\[
             p^d\le 6^d\tau^{pN}.
\]
Indeed each conjugate contributes at most six times the $pN$-th
power of the maximum of one and the modulus of that conjugate.
This is the prime argument of Mignotte (S\'eminaire Delange--Pisot--Poitou, 1977--78, Proposition 5),
retaining the degree ratio for a multiple.
For $p=17$ we have $17/6>(101/100)^{102}$ by integer arithmetic.
Thus it suffices to treat
\begin{equation}\label{short:large}
                   N-d>5N/6 .
\end{equation}
The left side counts precisely the roots of unity of $H$ with multiplicities.

\paragraph{Normal form.}
The polynomial is reciprocal or antireciprocal. Splitting coefficients
into repeated terms gives
\begin{equation}\label{short:shape}
 H=X^N-X^{N-a}-X^{N-b}+e(1-X^a-X^b),\qquad
 0<a\le b\le N/2,\quad e=\pm1 .
\end{equation}
Indeed, after division by $2X^{N/2}$ at $X>1$ the three symmetric
pairs become three hyperbolic cosines for $e=1$, or three hyperbolic
sines for $e=-1$, evaluated at the half-gaps times $\log X$. The
first is strictly largest, so the two other signs must both be negative
to give a root. Central terms in the symmetric case have even combined
coefficient. The antisymmetric case cannot have central terms, and
requires $N>2(a+b)$ by strict superadditivity of $\sinh$ on positive
arguments. Finally $\gcd(N,a,b)=1$ since a power substitution would
give more than one exterior root. We always have $N\ge4$.

\section{Counting the possible torsion classes}
Call a root of unity exceptional if its order divides $30$ or $4$.
There are $32$ such points and their total multiplicity is at most
$160$. Indeed six or fewer distinct powers have contact multiplicity
at most five at any nonzero point by the Vandermonde determinant
for $X\,d/dX$.

For a nonexceptional root $\zeta$ group the six signed terms of
\eqref{short:shape} by exponent modulo $m=\operatorname{ord}(\zeta^{30})>1$.
Every class sums to zero. This follows by partition into minimal
zero sums and applying Mann's theorem (Mathematika 12 (1965), 107--117) to each one:
the order of any quotient of the roots of unity in a minimal relation
of at most six terms divides $2\cdot3\cdot5$. Signs may be treated
as rational coefficients. There is more than one class by primitivity.
Hence the sizes are $2+2+2$, $2+4$ or $3+3$.

All these roots are simple. In the case of a multiple root the same
class sums must vanish with each coefficient weighted by its exponent,
by applying the argument to the Euler derivative. A cancelling pair has
different exponents and cannot do this. In a zero triple the signed
values form an equilateral triangle about zero, so the only real
linear relation is a multiple of their sum. Its three exponent weights
cannot be equal.

The involution interchanging each term with its opposite partner
permutes the classes. In the case of three pairs it preserves a matching.
In the $2+4$ case the four unit complex numbers summing to zero
split into two cancelling pairs (their monic quartic is even, since
both their sum and the sum of their inverses vanish). Any matching
on those four labelled terms is preserved by the fixed-point-free
involution. In either case the matching has at least one pair fixed
as a set. If all three are fixed then
$\zeta^N=\zeta^{N-2a}=\zeta^{N-2b}=-e$, forcing $\zeta^4=1$
by primitivity. Otherwise one opposite pair cancels and the four
remaining terms cancel across the two other opposite pairs.

\paragraph{Six pair rows.}
The following are therefore all possibilities in the pair cases.
The columns indicate $\zeta^u=-e$ and $\zeta^v=s$.
The vector $l_i$ will be used to count simultaneous large contributions.
\[
\begin{array}{c|ccc|c}
i&u&v&s& l_i\\\hline
0&N&b-a&-1&(0,1,1)\\
1&N&N-a-b&-e&(0,1,-1)\\
2&N-2a&b&1&(2,1,0)\\
3&N-2a&N-b&e&(2,1,2)\\
4&N-2b&a&1&(2,0,1)\\
5&N-2b&N-a&e&(2,2,1)
\end{array}
\]
A zero exponent in this table makes that row impossible in the
allowed cases. In every row set $g_i=\gcd(u,v)$ and assign zero contribution to impossible rows. The contribution
$t_i$ is zero unless $(-e)^{v/g_i}=s^{u/g_i}$, in which case we use the
upper bound $t_i=g_i$. This follows by taking the two indicated powers
and noting that any two solutions differ by a $g_i$-th root of unity.

\paragraph{Four triple rows.}
In the case $3+3$ the involution must exchange the two odd classes.
The triple containing exponent zero has exponents $0,u,v$, choosing
one from each of the other pairs. For $i=6+2j+k$, $j,k\in\{0,1\}$, put
\[
 l_i=(1,j,k),\qquad
 u=\begin{cases}a&j=0\\N-a&j=1,\end{cases}
 \quad
 v=\begin{cases}b&k=0\\N-b&k=1.\end{cases}
\]
After normalizing the constant term, its equation is
$1-e^j\zeta^u-e^k\zeta^v=0$. Thus for a primitive cube root $\omega$
one needs $\zeta^u=-e^j\omega$, $\zeta^v=-e^k\omega^{-1}$, or the
conjugate system. Write $g_i=\gcd(u,v)$. If the cross powers disagree
we put $t_i=0$. Otherwise put $t_i=2g_i$ to allow both orientations.
We have proved the bound
\begin{equation}\label{short:upper}
               N-d\le160+\sum_{i=0}^9 t_i .
\end{equation}

\section{Why the degree cutoff is absolute}
Let $w=(N,a,b)$. For every row, $g_i$ is the gcd of the three
coordinates of $w\times l_i$, as is checked from the table.
Thus $g_i g_j$ divides $\det(w,l_i,l_j)$ by the vector triple
product identity and $\gcd(N,a,b)=1$.
Write $c_i=1$ for pair rows and $c_i=2$ for triple rows.
The inequalities
\[
           c_i c_j|\det(w,l_i,l_j)|\le 4N
\]
follow by linearity from testing the three vertices of
$0\le a/N\le b/N\le1/2$. For clarity, the following lists all
possible zero determinant planes meeting this triangle away from
$a=0$, with the indices whose lines lie on them. For each pair take the cross product of the two listed vectors and evaluate it against the three vertices; retain planes with both signs or two zero evaluations.
\[
\begin{array}{c|c|l}
 \text{plane}&\text{indices}&\text{reason for vanishing contributions}\\\hline
 2b=N&4,5&e=1,\ u=0\\
 a=b&0,6,9&\text{equal signed terms}\\
 b=2a&3,6&u=v\text{ in row 3, or }v=2u\text{ in row 6}\\
 N=a+2b&4,8&e=1,\ u=v\text{ in row 4, or }u=2v\text{ in row 8}\\
 N=2a+b&2,7&e=1,\ u=v\text{ in row 2, or }v=2u\text{ in row 7}\\
 N=2(a+b)&1,2,4&e=1,\ u=2v
\end{array}
\]
In each listed row the defining powers are inconsistent. For example
in the triple rows where one exponent is double the other and both
signs are positive before the leading minus, squaring $-\omega$
gives $\omega^{-1}$ instead of $-\omega^{-1}$. In row 6 both signs
are independent of $e$. A plane touching only a vertex with $a>0$
would require $N=2a=2b$, impossible for a primitive triple with
$N\ge4$. Hence $t_i t_j\le4N$ for distinct rows.

Every pair row contributes at most $N/2$, since unequal positive
exponents at most $N$ have gcd at most $N/2$, and the equal-exponent
case with common value greater than $N/2$ can only occur in row 3
with $b=2a$, already excluded. In the triple rows distinct positive
exponents less than $N$ have gcd at most $N/3$ unless their ratio
is two. Equal exponents are excluded as above. If the ratio is two
and the smaller exponent exceeds $N/3$, the larger must be a reflected
exponent and the smaller an unreflected one, or both are reflected.
Two reflected exponents cannot have ratio two. The mixed cases of
large gcd are $N=a+2b$ or $N=2a+b$, excluded above. Thus $t_i\le2N/3$.

If $t=\max t_i\le2\sqrt N$, their sum is at most $20\sqrt N$.
Otherwise it is at most $t+36N/t$. Convexity on $[2\sqrt N,2N/3]$
bounds this by $\max(20\sqrt N,2N/3+54)$. For $N>1500$ even after
adding $160$ this is less than $5N/6$, contrary to \eqref{short:large}.

\section{The remaining integers}
Test every primitive triple
$4\le N\le1500$, $1\le a\le b\le N/2$. Keep triples with $6(160+\sum c_i g_i)>5N$.
For each allowed sign keep only $6(160+\sum t_i)>5N$.
Finally replace $160$ in this test by the following modular upper bound. In $\mathbb F_{61}$, $2$ has order $60$,
as $2^{30},2^{20},2^{12}$ are all different from $1$ modulo $61$. For each divisor $q$ of 30 and for $q=4$,
test the successive Euler derivatives of orders $0,\ldots,4$ at
$2^{60/q}$. Each initial vanishing derivative gives an allowance
of $\varphi(q)$. Indeed an actual primitive $q$-th root of
multiplicity $m$ forces the cyclotomic polynomial $\Phi_q$ to
divide each of the first $m$ derivative polynomials over ${\mathbb{Z}}$.
Reduction preserves these vanishings, so the modular test can
only overcount. No modular division or approximate roots are used.
\[
\begin{array}{lr}
\text{primitive triples}&117161689\\
\text{after the coarse bound}&1412281\\
\text{signed cases reaching the exceptional test}&440274\\
\text{signed cases retained}&109\\
\text{largest remaining degree}&57
\end{array}
\]
Finally evaluate $100^N H(101/100)$ by integer
arithmetic. All 109 values are strictly negative. Since $H$ is
monic with just one root above one, this proves Theorem~\ref{short:main}.
The numerical certificate concerns only the lower interval and does
not assume any lower bound for Salem numbers in general.
\section{The optimal degree ratio}
\begin{theorem}
For every Salem polynomial of length six we have
\[
             \frac Nd\le\frac{18}{5}.
\]
Equality holds precisely for $(N,a,b,e)=(36,1,8,-1)$ and
$(36,1,11,-1)$ in \eqref{short:shape}. In particular every such Salem
number satisfies $\tau\ge (17/6)^{5/306}>1.017$.
\end{theorem}
\begin{proof}
It remains to consider only $18(N-d)\ge13N$. The bound proved
in the degree cutoff argument gives
\[
       N-d\le160+\max(20\sqrt N,2N/3+54)<13N/18
                 \qquad(N>3860).
\]
Here the final strict inequality holds at 3861 and the ratios to
$N$ decrease. Repeat the preceding enumeration with the new cutoff, retaining
equality at every filter. The complete enumeration
gives the following counts.
\[
\begin{array}{lr}
\text{primitive triples}&1994823966\\
\text{after the coarse bound}&7073128\\
\text{signed cases reaching the exceptional test}&686428\\
\text{signed cases retained}&227
\end{array}
\]
To finish without any test of approximate roots form the polynomial
\[
 D=(1-X^{60})^5
   \prod_{\substack{0\le i<6\\g_i>0}}(1-X^{2g_i})
   \prod_{\substack{6\le i<10\\g_i>0}}(1-X^{6g_i}).
\]
The entire cyclotomic part of $H$ divides $D$. The first factor
handles all exceptional points with their multiplicities. Every
other point is simple, and the two powers of the point in its row
are signs or sixth roots of unity. B\'ezout's identity gives the
corresponding factor. The monic cyclotomic divisor retains its degree
modulo 1009. Thus
\[
   N-d\le \deg\gcd_{\mathbb F_{1009}[X]}(H,D).
\]
Reduce the successive products modulo $H$ and use the Euclidean algorithm. In each retained
case the right side is at most $13N/18$, with equality only at the two
tuples stated in the theorem.

For existence, division at the two tuples gives respectively the factors
\[
 X^{10}-X^7-X^5-X^3+1,\qquad
 X^{10}+X^9-X^7-X^6-X^5-X^4-X^3+X+1.
\]
Both are irreducible, with cyclotomic complementary factor.
Their trace polynomials in $t=X+X^{-1}$ are
$t^5-5t^3-t^2+5t+1$ and $t^5+t^4-5t^3-5t^2+4t+3$.
Each has four roots in $(-2,2)$ and is negative at two,
so its last root exceeds two. These assertions can be checked by Sturm division and rational
factorization. More explicitly the complementary cyclotomic indices
are $1,2,3,10,9,21$ and $1,2,6,4,3,12,14,15$, respectively.
Finally use $17^d\le6^d\tau^{17N}$ from the prime test.
\end{proof}

\section{The first two values at length six}\label{sa48:section}

We use the enumeration of J.~McKee and C.~Smyth, \emph{Short Salem
polynomials}, \href{https://arxiv.org/abs/2605.19013v1}{arXiv:2605.19013v1}
(18 May 2026), Theorem~2 and Tables~2--3. We use their list for
$\tau\ge1.01$ as a union, not as a disjoint union.
Theorem~\ref{short:main} removes the restriction on $\tau$.

\paragraph{The overlap.}
Write $H_{N,a,b,e}$ for \eqref{short:shape}. The parameters are unique:
the constant term gives $e$, and the two inner pairs give the ordered
distances $a,b$ from the nearer end, counted with multiplicity.
Call the families \emph{normalized} when
\[
 (a,b)\in\mathcal B=\{(1,1),(1,2),(1,3),(2,3),(1,4),(1,5)\},
 \quad N\ge\max(4,2b),\quad N>2(a+b)\ \text{if }e=-1.
\]
These are the family polynomials $X^sP+eP^*$ with $P=X^b-X^{b-a}-1$,
$P^*=X^bP(1/X)$ and $s=N-b\ge b$, using the starts in Table~3
($X^5-X^4-1=\Phi_6(X)(X^3-X-1)$).
Table~2 sends $[n,k,d,\varepsilon]$ to $(N,a,b,e)=(n+k,d,k,-\varepsilon)$.
Its $126$ distinct tuples are sporadic in this normalization:
all have $(a,b)\notin\mathcal B$. Of these, $87$ are
reciprocal and $39$ antireciprocal, with maximum degree $67$.
For $1\le s<b$ only $e=1$ occurs, and the normalized pair is obtained
by sorting $a,s$. It lies in $\mathcal B$ except for $(a,b,s)=(2,3,2)$:
\[
 H_{5,2,2,1}=X^5-2X^3-2X^2+1=X^2(X^3-X-1)+(1-X^2-X^3).
\]
This is the last entry $[3,2,2,-1]$ of Table~2. Thus exactly $125$
entries lie outside the families with the starting indices of Table~3.

\begin{corollary}\label{sa48:first}
The only Salem numbers at most $6/5$ represented at length six are
Lehmer's number $\lambda_0=1.17628081\ldots$ and
$\sigma_1=1.18836814\ldots$ (notation of McKee--Smyth, Table~4).
They have respectively $15$ and $4$ monic representatives of length six.
The least Salem number of cyclotomic shortness exactly six
(minimum length among such cyclotomic multiples) is $\sigma_1$, of degree $18$.
\end{corollary}
\begin{proof}
Put $x=6/5$. Since $\tau$ is the only root above one and is simple,
$\tau\le x$ if and only if $H(x)\ge0$. For each table tuple sum
$c_j6^j5^{N-j}$ over the six signed terms $c_jX^j$ of \eqref{short:shape}.
Precisely seventeen tuples pass: $13$ multiples of $L$ and $4$ of $R$,
respectively, by monic division, where
\[
 L=\frac{H_{11,2,3,-1}}{X-1},\qquad
 R=\frac{H_{19,4,6,1}}{X+1}
   =\frac{X^{19}-X^{15}-X^{13}-X^6-X^4+1}{X+1}.
\]
The four tuples for $R$ are $(33,1,10,-1)$, $(32,1,12,1)$,
$(23,2,10,1)$ and $(19,4,6,1)$.
For the six bases $P(x)<0$ and $P^*(x)<0$. Thus only $e=-1$ can pass
and $H(x)$ decreases with $N$. Substitution at $N=2(a+b)+1$ and at
the next integer leaves only $H_{11,2,3,-1}$ and $H_{13,1,5,-1}=\Phi_6 H_{11,2,3,-1}$.

For $F=L,R$ respectively put $(u,v)=(32,2),(512,8)$. Squaring and
Euclidean division modulo two give $F\mid X^u-X$ and
$\gcd(F,X^v-X)=1$. Hence every irreducible factor modulo two has
degree $5$, respectively $9$. The Salem factor has even degree, so
it is all of $F$. Substitution at the displayed truncations and at
their successors in steps of $10^{-8}$ gives signs $-,+$.

Now $\Phi_6L=X^{12}-X^7-X^6-X^5+1$. Length at most four is impossible
by dominance of the outer pair. At length five symmetry forces a
central term and reciprocity; the inner pair and centre must both
oppose the outer pair. Thus a representative of $\sigma_1$ would give
\[
 D_{h,j}(\sigma_1)=1,\qquad
 D_{h,j}(y)=y^h+y^{-h}-y^{h-j}-y^{j-h},\qquad
 h\ge9,\quad 1\le j\le h,
\]
where $2h$ is its degree. This includes a central coefficient $-3$.
For $y>1$ the difference increases with $j$, and its factorization
$(y^j-1)(y^{h-j}-y^{-h})$ shows that it increases with $h$ and $y$. But
\[
 D_{10,1}(1.19)<1<
 \min\{D_{11,1}(1.188),D_{9,2}(1.188)\}.
\]
This excludes every case.
\end{proof}

\section{Short integral relations at powers of Salem numbers}\label{salpower:section}

For an algebraic integer $y$ write $P_y$ for its monic minimal polynomial and put
\[
 L\Bigl(\sum_j h_jz^j\Bigr)=\sum_j|h_j|,\qquad
 \lambda(y)=\min_{0\ne H\in\mathbb Z[z],\,H(y)=0} L(H).
\]
Thus we allow \emph{every} nonzero integral multiple of $P_y$. In particular,
if $y=x^n$, the multiplier may itself vanish at smaller powers of $x$.

\begin{theorem}\label{salpower:main}
Let $x$ be a Salem number, $n\ge1$ an integer and $K=\lambda(x^n)$. Then
\[
 \log n\ll K\log K\log\log(3K),\qquad
 p\ll K^2(\log K)^2\quad\text{for every prime }p\mid n .
\]
The constants are absolute. Both bounds therefore hold with $K=L(H)$
for any nonzero $H\in\mathbb Z[z]$ vanishing at $x^n$.
\end{theorem}

We use the prime argument of Mignotte (S\'eminaire Delange--Pisot--Poitou,
1977--78, Proposition~5) in two directions. At the first zero $x^m$
with $m\mid n$, testing $x^{m/p}$ for primes $p\mid m$ bounds $m$.
If $n/m$ were large, testing $x^{mr}$ for auxiliary primes $r$ would
force too many further zeros. To count repeated prime factors we need
the following congruence. For a monic integral polynomial $P$ with roots
$\alpha_1,\ldots,\alpha_d$ counted with multiplicity, write
$P^{[k]}(z)=\prod_i(z-\alpha_i^k)$.

\begin{lemma}[Gauss congruence]\label{salpower:gauss}
For every prime $p$ and integer $a\ge1$,
\[
 P^{[p^a]}\equiv P^{[p^{a-1}]}\pmod {p^a}
 \quad\text{coefficientwise in }\mathbb Z[z].
\]
\end{lemma}
\begin{proof}
Let $C$ be the matrix of multiplication by $z$ on $\mathbb Z[z]/(P)$
in the basis $1,z,\ldots,z^{d-1}$. This integral companion matrix has
characteristic polynomial $P$. The matrix $B_j=\bigwedge^j C$ is integral
since its entries are minors of $C$. Triangularizing $C$ over $\mathbb C$
shows that for $1\le j\le d$,
\[
 [z^{d-j}]P^{[k]}=(-1)^j\sum_{i_1<\cdots<i_j}
   (\alpha_{i_1}\cdots\alpha_{i_j})^k
   =(-1)^j\operatorname{tr}(B_j^k).
\]
For any integral square matrix $B$, expand $\operatorname{tr}(B^{p^a})$
over cyclic words $i_0,\ldots,i_{p^a-1}$ with a marked starting position,
each contributing $\prod_\nu B_{i_\nu,i_{\nu+1}}$ with indices read cyclically.
Group the words by rotation. An orbit of least period $p^b$ has $p^b$
distinct words and contributes $p^b w^{p^{a-b}}$, where $w$ is the
product over one period. For $b=a$ this is divisible by $p^a$.
For $b<a$ the same primitive period occurs at length $p^{a-1}$,
contributing $p^b w^{p^{a-1-b}}$; every orbit at length $p^{a-1}$
arises exactly once this way.
The two contributions agree modulo $p^a$, since
$w^{p^k}\equiv w^{p^{k-1}}\pmod{p^k}$ for $k\ge1$:
start with Fermat's congruence and use the binomial theorem to raise
a congruence modulo $p^k$ to one modulo $p^{k+1}$ by taking $p$th powers.
Applying this trace calculation to each $B_j$ proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{salpower:main}]
Put $F=\mathbb Q(x)$, $d=[F:\mathbb Q]$, $y=x^n$, and denote the norm
from $F$ to $\mathbb Q$ by $N$. For every $b\ge1$ the only embedding of
$F$ fixing $x^b$ is the identity: $x$ is the only conjugate of modulus $x$.
Thus $\mathbb Q(x^b)=F$, $P_{x^b}=P_x^{[b]}$, and $x^b$ is again Salem.
All its conjugates other than itself have modulus at most one. Hence
for $0\ne V\in\mathbb Z[z]$ the norm of $V(x^b)$ is an integer satisfying
\begin{equation}\label{salpower:norm}
 |N(V(x^b))|\le L(V)^d x^{b\deg V}.
\end{equation}

\emph{Controlling the degree.}
Choose $J$ of length $K$ vanishing at $y$, removing any initial power
of $z$. We have $K\ge3$, since no integral polynomial of length one
or two vanishes at a real number greater than one. At a gap $g$ between
successive exponents write $J=U+z^c V$ with $\deg U=c-g$ and $V(0)\ne0$.
Minimality gives $V(y)\ne0$, while $|V(y)|=y^{-c}|U(y)|\le K y^{-g}$.
The other $d-1$ factors in the norm are at most $K$ in modulus, so
$1\le |N(V(y))|\le K^d y^{-g}$. Summing over at most $K-1$ gaps gives
\begin{equation}\label{salpower:degree}
 \deg J\le (K-1)d\log K/(n\log x).
\end{equation}

\emph{Descending to a first zero.}
Let $m$ be the least positive divisor of $n$ with $J(x^m)=0$.
If $p^a\Vert m$, apply Lemma~\ref{salpower:gauss} to $P_{x^{m/p^a}}$.
It gives $P_{x^m}\equiv P_{x^{m/p}}\pmod{p^a}$. Since $P_{x^m}$
divides $J$ in $\mathbb Z[z]$ by monic division,
$J(x^{m/p})\in p^a\mathbb Z[x^{m/p}]$, and this element is nonzero
by the choice of $m$. Taking norms and using
\eqref{salpower:norm}--\eqref{salpower:degree} yields
\[
 p^{ad}\le K^d x^{(m/p)\deg J},\qquad
 a\log p\le \left(1+\frac{(K-1)m}{pn}\right)\log K .
\]
In particular $p\le X=2K\log K$, since otherwise the right side is
less than $\log K+1/2<\log p$. Summing over the distinct primes gives
\[
 \log m\le\left(\pi(X)+K\sum_{p\le X}\frac1p\right)\log K
 \ll K\log K\log\log(3K).
\]
Here $\pi(u)\asymp u/\log u$ for $u\ge2$, and partial summation gives
the reciprocal prime sum $\ll\log\log(3X)$. To recall the elementary
bounds, for integers $l\ge2$ we have
\[
 l^{\pi(2l)-\pi(l)}\le \binom{2l}{l}\le 4^l,\qquad
 4^l/(2l+1)\le \binom{2l}{l}\le (2l)^{\pi(2l)} .
\]
Every prime in $(l,2l]$ divides the central coefficient, and each
power $p^j\le2l$ contributes at most one to its $p$-adic valuation
by the factorial formula. The second pair gives the lower bound;
summing the first over dyadic intervals above $\sqrt u$ and counting
smaller primes trivially gives the upper bound.

\emph{Recovering the exponent.}
For an absolute $C$ there are at least $K$ primes $r$ in
$(2K,CK\log K]$ by the lower bound just proved, increasing $C$ for
bounded $K$. Suppose $n/m\ge 2CK^2(\log K)^2$. For each such prime,
Lemma~\ref{salpower:gauss} gives $P_{x^{mr}}\equiv P_{x^m}\pmod r$,
so $J(x^{mr})\in r\mathbb Z[x^{mr}]$ even though $mr$ need not divide $n$.
But
\[
 |N(J(x^{mr}))|
 \le \left[K\exp\left(\frac{(K-1)mr\log K}{n}\right)\right]^d
 \le (K e^{1/2})^d<r^d .
\]
Each norm must vanish. This gives $K$ distinct positive roots of $J$,
contradicting Descartes' rule of signs since $J$ has at most $K$ terms.
Hence $n/m\ll K^2(\log K)^2$. Together with the estimates for $m$
and its prime divisors this proves both claims.
\end{proof}

\subsection{Fixed Bertin--Boyd classes}
For an integer $q\ge2$, a Salem number $y$ belongs to $A_q$ if there is
a monic $U\in\mathbb Z[z]$ with all roots strictly outside the unit
circle, $|U(0)|=q$, and
\[
 yU(y)=\operatorname{sgn}(U(0))U^*(y),\qquad U^*(z)=z^{\deg U}U(1/z).
\]
For the classes and the Local Density Conjecture see C.~Guichard and
J.-L.~Verger-Gaugry, \emph{On Salem numbers, expansive polynomials and
Stieltjes continued fractions}, J.~Th\'eor. Nombres Bordeaux \textbf{27}
(2015), 769--804, pp.~775--777. We give a direct proof of the length
bound needed here; no restriction on the extra factors is required.

\begin{lemma}\label{salpower:fixed}
There is a finite $K(q)$ such that $\lambda(y)\le K(q)$ for every $y\in A_q$.
\end{lemma}
\begin{proof}
Write $u=U(0)$ and $f=U^*/U=\sum_{j\ge0}c_j z^j$. The function $f$ is
analytic on a neighbourhood of the closed unit disk and has modulus one
on its boundary. Thus $\sum_j|c_j|^2=1$ by Parseval.

Start with $S=\{0\}$. Given the current finite $S\subset\mathbb Z_{\ge0}$
of size $s$, choose a nonempty set $F$ of nonnegative integers with
\[
 t=|F|\le32^s,\qquad |F+S|\le 3t/2 .
\]
Indeed, the set $jS$ of sums of $j$ elements of $S$ grows from
$0S=\{0\}$ by successive addition of $S$. Since $0\in S$ these sets
are nested, and counting multiplicities gives
$|(10s)S|\le \binom{11s}{s}\le(11e)^s<32^s<(3/2)^{10s}$.
Some $F=jS$ with $0\le j<10s$ therefore works.

Consider the integral coefficient columns of $z^iU,z^iU^*$ for $i\in F$,
indexed by rows of increasing degree starting at zero. Multiplication
by the power series $u/U$ changes the columns to $uz^i,uz^i f$, each
of Euclidean norm $q$. For any subfamily of columns, select rows in
order whenever they increase the rank. On these selected rows all
maximal minors of full row size are unchanged: the transformation adds
to each row a linear combination of earlier rows, each already spanned
by earlier selected rows. Its restriction to the selected rows is thus
unit lower triangular, even though the new columns may be infinite.

If the columns are dependent, take a minimal dependent subfamily
of $b+1$ columns. On its $b$ selected rows the signed maximal minors
give a nonzero integral relation, valid on every row by the rank choice.
By Hadamard's inequality on the transformed columns each coefficient
has modulus at most $q^b$. Thus
\[
 VU^*=WU,\qquad L(V)+L(W)\le 2tq^{2t-1}
\]
for integral $V,W$ not both zero. The roots of $U$ and $U^*$ are
disjoint, so $V=DU$ and $W=DU^*$ for a nonzero polynomial $D$.
Consequently $zV-\operatorname{sgn}(u)W$ vanishes at $y$, is nonzero
by degree and has length at most $2tq^{2t-1}$.

Otherwise let $I$ be the $2t$ selected rows. The transformed determinant
on $I$ is a nonzero integer. On the $h=|I\setminus(F+S)|\ge t/2$
rows outside $F+S$ the monomial columns vanish, and the sum of squared
row norms is at most $tq^2\delta$, where
\[
 E=\{k-i:k\in I,\ i\in F,\ k\ge i\}\setminus S,\qquad
 \delta=\sum_{j\in E}|c_j|^2 .
\]
Indeed, each shifted copy of $uf$ uses only indices in $E$ there,
without repetition within that column. In particular $\delta>0$.
Scale these $h$ rows by $\delta^{-1/2}$. The sum of squared row norms
is now at most $2tq^2+tq^2$, while the squared determinant is at least
$\delta^{-h}$. Hadamard's inequality and the arithmetic--geometric mean
inequality give
\[
 \delta^{-h}\le (3q^2/2)^{2t},\qquad \delta\ge (3q^2/2)^{-4}.
\]
Replace $S$ by $S\cup E$. Each independent step uses this much new
squared mass, so there are at most $(3q^2/2)^4$ such steps. At each
step $s$ increases by at most $2t^2\le 2\cdot32^{2s}$. Thus dependence
occurs with $t$ bounded in terms of $q$ alone, as required.
\end{proof}

For comparison, T.~A.~Salem,
\href{https://doi.org/10.5281/zenodo.24662277}{\emph{Salem's construction at a bounded
level: limit points and the gap at 1}} (2026), proves a gap at one and
only Pisot limit points at bounded level, including for finitely many
classes $A_q$. The qualitative implication from local density is already
known. Our argument instead bounds the exponent directly from the length
of an arbitrary integral relation.

\begin{corollary}\label{salpower:classes}
For every integer $Q\ge2$ there exists $N(Q)$ such that for all Salem
numbers $x$ and all $n>N(Q)$,
\[
 x^n\notin\bigcup_{2\le q\le Q}A_q .
\]
If Salem numbers accumulate at one, then in every interval $[A,B]$ with
$1<A<B$ the Salem numbers outside this union are dense. In particular,
containment of all Salem numbers in even one such interval in finitely
many classes would imply a uniform Salem gap at one.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{salpower:main} with the maximum of the bounds in
Lemma~\ref{salpower:fixed} for $2\le q\le Q$. As $x$ tends to one from
above, every power in $[A,B]$ has exponent at least $\log A/\log x$,
which tends to infinity. The logarithms of successive powers are spaced
by $\log x\to0$, so every open subinterval is met.
\end{proof}

%% file: chapters/VII.tex
\section{Expanding polynomials and positive Fourier moments}
Use Haar probability on every compact group, write $\mathbb T$ for the
unit circle and put $m(P)=\int\log|P|$, $M(P)=\exp m(P)$. In one variable
$M(P)$ is the absolute leading coefficient times the product of the
moduli of the \emph{exterior} roots ($|z|>1$), with multiplicities.
Let $E(d)$ count monic integer polynomials of degree $d$ with constant
term $\pm2$ and all roots exterior. They have measure two and are
irreducible: every nonconstant monic integral factor has constant
term of modulus greater than one. Zaitseva and Protasov
\cite[\S10, Problem 2]{exp:zp} gave a quadratic lower bound;
Dubickas \cite{exp:du} obtained an upper bound
$\exp(O(d^{2/3}(\log d)^{4/3}))$ for the larger integral-measure class.

\begin{theorem}\label{exp:count}
Let $N(d)$ count affine equivalence classes of two-digit attractors
as in \cite{exp:zp}. For $F=E$ and $F=N$,
\[
 d^2\ll F(d)\ll d^2\log\log(3d)\quad(d\ge3),\qquad
 0<\limsup_{d\to\infty}\frac{F(d)}{d^2\log\log d}<\infty .
\]
Moreover,
\[
 \sum_{d\le D}E(d)=\tfrac{10}{9}D^3+O(D^2\log(2D)),\qquad
 \sum_{d\le D}N(d)=\tfrac59 D^3+O(D^{5/2}).
\]
The corresponding leading constant for orbits of polynomials under
$P(z)\mapsto(-1)^dP(-z)$ is $5/8$, not $5/9$.
\end{theorem}

\begin{lemma}\label{exp:mom}
The polynomials counted by $E(d)$ correspond bijectively to positive
measures $\mu$ of mass three supported at exactly $d$ roots of unity
with $s_n=\int\zeta^{-n}\,d\mu(\zeta)\in\mathbb Z$ for all $n$.
\end{lemma}
\begin{proof}
Choose the sign of the polynomial $B$ so $B(0)=2$, write
$\tau=\operatorname{lc}(B)$ and $A=\tau z^dB(1/z)$. The degree-$d$
Blaschke product $A/B$ takes the value one at $d$ simple circle points:
its argument derivative is a sum of positive Poisson kernels with
total integral $2\pi d$. They are roots of unity by Kronecker, since
$D=B-A$ has leading coefficient $-\tau$. Partial fractions give
\begin{equation}\label{exp:herg}
 R=\frac{B+A}{B-A}=1+\frac{2A}{D}
 =\sum_{D(\zeta)=0}\frac{1}{\zeta(A/B)'(\zeta)}
                  \frac{\zeta+z}{\zeta-z}
 =3+2\sum_{n\ge1}s_nz^n .
\end{equation}
Indeed the weights are positive, the residues agree, and the constant
remainder is imaginary on the circle and real at zero. Since $D(0)=1$,
the moments are integral, also at negative indices by conjugation.

Conversely periodic integral moments give a rational $R$ over
$\mathbb Q$ with precisely the prescribed simple poles. Its reduced
denominator $D$, normalized at zero, is a signed product of distinct
cyclotomics. Thus $B=D(R+1)/2$, $A=D(R-1)/2$ are integral with
constants $2,1$; $R(\infty)=-3$ gives $\operatorname{lc}(B)=\pm1$.
The real part of $R$ is positive inside and zero on the circle off
the poles; the residues there are nonzero. Hence $B$ is zero-free on
the closed disk. Coprimality and $|A|=|B|$ on the circle force
$A=\tau z^dB(1/z)$ by multiplying by the reversals. Restore the monic sign.
\end{proof}

\subsection{A finite set of positive trigonometric polynomials}
Write $\mu_H=\{\zeta:\zeta^H=1\}$. For a finitely generated abelian
group $\Gamma$ let $T$ be its torsion subgroup and let
$P(x)=\sum_{a\in\Gamma}c_a x(a)$ on its dual, with finitely many
nonzero $c_a\in\mathbb Z$.

\begin{lemma}\label{exp:templates}
There is a finite list of pairs $(\Gamma,P)$ with $P\ge0$, mean
$c=c_0\in\{1,2,3\}$, and support generating $\Gamma$, such that every
measure in Lemma~\ref{exp:mom} is a sum of terms
\begin{equation}\label{exp:template}
 H^{-1}\sum_{\zeta\in\mu_H}P(x_\zeta)\delta_\zeta,\qquad
 x_\zeta(a)=\zeta^{\rho(a)},\qquad \rho:\Gamma\longrightarrow\mathbb Z/H\mathbb Z .
\end{equation}
Here $\rho$ is a homomorphism injective on $T$ and on
$\operatorname{supp}P\cup\{0\}$. Each term has mass $c$ and $H\ll d$.
\end{lemma}
\begin{proof}
It suffices to extract from any sequence a subsequence represented
by fixed pairs: otherwise enumerate the countably many possibilities
and successively avoid the first $j$. For fixed pairs the mass and
atom bound $\|P\|_\infty/H$ imply $H\ll d$ by positivity.

On a common period of the moments of one measure the normalized
Fourier transform has $\ell^1$ norm three by positivity. Green and
Sanders \cite[Theorem 1.3]{exp:gs} express the integral function $s$
as a bounded number of signed coset indicators. The progression
$n\equiv a\bmod h$ corresponds to weights $\zeta^a/h$ on $\mu_h$.
Extract so that signs and number of terms are fixed and each ordered
ratio $h/\gcd(h,k)$ is fixed or tends to infinity. Group moduli for
which both ratios are bounded; transitivity follows by multiplying
subgroup indices along an intersection chain. Within each group the
lcm $H$ is a bounded multiple of every modulus. Split progressions
modulo $H$, collect, discard zero groups and extract again. The
weights are $H^{-1}\sum_{j=1}^s c_j\zeta^{a_j}$ with distinct residues
and fixed nonzero integers $c_j$. For different groups
$\gcd(H,K)/\max(H,K)\to0$ since enlargements were bounded.

The sum over atoms of the distances of one group's weights to
$[0,\infty)$ tends to zero: at each point the distance is bounded by
both its own modulus and the sum of the other moduli. Summing pairwise
minima costs $O(\gcd(H,K)/\max(H,K))$ per pair.
Pass diagonally so each relation $\sum u_ja_j=0\bmod H$ is eventually
true or eventually false. The true relations form a subgroup $L$ of
$\mathbb Z^s$. By Fourier approximation the laws of $(\zeta^{a_j})_j$
converge to Haar on the dual of $\Gamma=\mathbb Z^s/L$: the limiting
Fourier coefficients are ${\bf1}_L$. Finite generation of $L$ gives
the maps $\rho$ on a tail; eventual nonrelations give both injectivities.
The continuous distance just considered has integral zero for
$P(x)=\sum c_j x(e_j+L)$, so $P\ge0$ everywhere. It is nonzero by
distinctness. Its positive integral mean equals the finite averages
on a tail. The means sum to three. This compactness argument gives
no effective list.
\end{proof}

\begin{lemma}\label{exp:rigidity}
For these pairs $r=\operatorname{rank}(\Gamma/T)\le c-1$. At equality,
for lifts $a_i$ of a basis of $\Gamma/T$, signs $\sigma_i$ and a
character $\chi:T\to\{\pm1\}$,
\[
 P(x)=\Big(\sum_{t\in T}\chi(t)x(t)\Big)
          \Big|1+\sum_{i=1}^r\sigma_i x(a_i)\Big|^2 .
\]
\end{lemma}
\begin{proof}
At mean one every nonzero coefficient is $\pm1$, and equality in the
triangle inequality makes its character constant with that sign on
$\{P>0\}$. These characters form a finite subgroup, with signs
multiplicative. This settles $c=1$.

For $r>0$ let $K$ be the centrally symmetric convex hull of the support
in $(\Gamma/T)\otimes\mathbb R$. At a vertex $v$ choose a support
lift $a$. Conditioning on $x(a)=z$ leaves $c+c_a(z+z^{-1})$,
since higher multiples are absent; hence $c_a=\sigma=\pm1$.
On $x(a)=-\sigma$ the mean is $c-2$. After translation each Fourier
coefficient is a unit phase times a signed integer sum over a coset
of $\mathbb Za$. At mean zero all vanish; at mean one a nonzero
coefficient has modulus one and its character is constant on a
nonempty open set, hence has finite order. Thus every term projecting
to $w$ not parallel to $v$ has a cancelling partner in its coset.
There are only two terms there: two points differing by $2v$ must be
$v,-v$ by symmetry and extremality. The partner projects to $w\pm v$
and its coefficient is $\sigma$ times the original.

Choose one $v$ per opposite vertex pair. Every vertex belongs to a
translate of $[0,v]$ in $K$ (use zero for $\pm v$), so
$K=(K\cap(K-v))+[0,v]$. Consequently
\begin{equation}\label{exp:segments}
 \sum_v |u(v)|\le2h_K(u)
\end{equation}
for the support function $h_K$. Indeed $h_K-\tfrac12\sum_v|u(v)|$
is convex on generic lines: at a break of a subtracted term no other
such term breaks and its slope jump is covered by that segment
decomposition. By continuity this holds on all lines. The difference
is even and vanishes at zero. A facet functional of maximum one takes
value one on $r$ independent vertices, so $r\le2$.

In dimension two take adjacent vertices $v,w$. Pairing gives $w-v\in K$.
By \eqref{exp:segments} every remaining vertex is parallel to $w-v$;
the diamond on $\pm v,\pm w$ misses $w-v$. Thus there is just one more
pair $\pm\lambda(w-v)$, $\lambda\ge1$. Taking $u(w)=1$,
$u(v)=1-1/\lambda$ forces $\lambda=1$. In coordinates $v,w$ we have
$|s|,|t|,|s+t|\le1$. Only zero and the vertices can occur: for
$s,t>0$ there is no partner along $w-v$, and for $0<s<1$ the partner
of $(s,0)$ at $(s,-1)$ has none along $v$. Symmetry covers all sectors.
The projections thus form a lattice basis. Take lifts $a,b$ at $v,w$,
put $X=c_a x(a),Y=c_b x(b)$ and note $c_{b-a}=c_a c_b$.
At fixed torsion character, cancellation at $X=-1$, $Y=-1$, $Y/X=-1$
equates respectively the coefficients of $Y,Y/X$; $X,X/Y$; and $X,Y$.
Reality gives a common real function $J$ for all six coefficients.
It has integral Fourier coefficients and mean one. Thus
$P=C+J(|1+X+Y|^2-3)$ with $C$ depending only on torsion.
Taking the two primitive cube roots gives $C\ge3J$, hence $c=3$ and
$C=3J$ everywhere. Now $J\ge0$ and the mean-one argument applies;
its support must generate $T$ since the two free projections are independent.

Finally if $r=1,c=2$, both $P$ and its derivative along the free
circle vanish at $x(a)=-\sigma$ by nonnegativity. On each coset of
$\mathbb Za$ the signed coefficient sum and first moment therefore
vanish. Nonempty cosets need three terms, necessarily at $-v,0,v$,
in signed ratio $1:-2:1$. Hence $P=J|1+\sigma x(a)|^2$ and the
same mean-one argument finishes the proof.
\end{proof}

\section{Counting the three families}
For $C(h,\epsilon)=\{\zeta:\zeta^h=\epsilon\}$ and distinct residues
$0,a_1,\ldots,a_{c-1}$ in $[0,h)$ put
\[
 W_c=\frac1h\sum_{\zeta\in C(h,\epsilon)}
       |1+\textstyle\sum_i\sigma_i\zeta^{a_i}|^2\delta_\zeta,
 \qquad \epsilon,\sigma_i\in\{\pm1\}.
\]
These have integral moments and mass $c$ by orthogonality, so $h\le cd$
by the atom bound. At equality in Lemma~\ref{exp:rigidity} the torsion
sum in \eqref{exp:template} is $|T|$ on such a coset with $h=H/|T|$
and zero elsewhere. Reducing exponents absorbs signs; distinctness
follows from injectivity on all torsion translates in the support.
The three possibilities at full rank are therefore
\[
 \mathrm{I}:\ W_1+W_1+W_1,\qquad
 \mathrm{II}:\ W_2+W_1,\qquad \mathrm{III}:\ W_3 .
\]
Parameters of different components are independent; the degree is
the cardinality of the union of positive supports. For fixed $H$ a
rank-$r$ pair gives $O(H^r)$ maps, since torsion has boundedly many
images. If any inequality is strict, $\sum(1+r)\le2$, hence all other
cases together cost $O(D^2)$ through degree $D$.

\subsection{Exact degrees}
Two cosets of sizes $h,k$ intersect in zero or $(h,k)=\gcd(h,k)$
points. In I let $g=(h_1,h_2,h_3)$ and let $a,b,c$ be the pairwise
gcds for $12,23,13$ divided by $g$. They are pairwise coprime.
Write $(h_1,h_2,h_3)=g(acx,aby,bcz)$. Inclusion-exclusion gives
$g\mid d$ and, for binary $e_i$,
\[
 acx+aby+bcz=L+e_1a+e_2b+e_3c-e_4,\qquad L=d/g .
\]
Reduction modulo $b,c,a$ fixes one residue each for $x,y,z$.
The first two together have $O((1+L/(abc))^2)$ choices and determine
the third. There are $O(L^{3/2})$ triples with $ab,bc,ac\le L$
(order $a\le b\le c$ and sum $b(L/b)$ for $b\le\sqrt L$).
Summability of $(abc)^{-2}$ gives $O(L^2)$, hence $O(d^2)$ overall.

In III the signed powers at a zero are the two primitive cube roots.
Each ordering gives zero or $g=(a,b,h)$ solutions, so $h=d+jg$,
$0\le j\le2$. For fixed $j,g$ there are $O((d/g)^2)$ pairs, again
giving $O(d^2)$. In II write $h,k$ for the sizes, $a$ for the free
exponent, $g=(a,h)$, $t=(h,k)$, $r=(g,t)$. The first zero set is
empty or a coset of size $g$, whence
\[
 d=h+k-eg-ft+jr,\qquad e,f,j\in\{0,1\},\quad j\le ef .
\]
With $g=rG,t=rT$ we have $h=rGTx,k=rTy$, $r\mid d$ and
$T\mid d/r+eG-j$, a positive integer at most $3d$. For fixed $r,G,T$
there are $O(d/(rGT))$ choices of $h$, determining $k$, and
$O(d/(rG))$ of $a$. Since $\sum_{T\mid n}T^{-1}\ll\log\log(3n)$,
the bound is $O(d^2\log\log(3d))$ after summing $(rG)^{-2}$.
For the divisor estimate use Mertens' product up to $\log(3n)$;
the $O(\log(3n))$ larger prime factors contribute a bounded multiplier.

\paragraph{Lower bounds.}
In III on $\mu_d$ take positive signs and coprime
$0<a<b<d/3$, both $1\bmod6$, with $b\ne2a$. Two disjoint fixed
subintervals after scaling by $d$ give $\gg d^2$ pairs by
inclusion-exclusion (relative density $\prod_{p>3}(1-p^{-2})$,
error $O(d\log d)$ in the count). The support is full: if both powers
were primitive cube roots, the 3-part of the order of $\zeta$ would be
three and the two powers would agree. Fourier inversion recovers
$\{a,b,b-a\}$, leaving at most two choices. Small degrees are covered
by $2+z^d$ with the monic sign.

For $d=(m!)^2$ and odd $t\le m$ put $n=d/t$. Choose odd
$n/4\le x\le n/3$ coprime to $n+1$, and set $h=tx$, $k=t(n+1-x)$.
There are uniformly $\gg n$ choices: $n+1$ has no prime factor
$\le m$ and has $O(m)$ distinct prime factors, so its totient ratio
is bounded below and inclusion-exclusion including 2 costs $2^{O(m)}=o(n)$.
Use II with positive signs and odd $t<a\le h/4$ coprime to $t$,
giving $\gg h\varphi(t)/t$ choices by complete periods. There are no
zeros since $h$ is odd; $(h,k)=t$, $h+k-t=d$. The two maximal element
orders under divisibility recover $h,k$, and subtracting the uniform
component recovers $a$. Thus
\[
 E(d)\gg d^2\sum_{t\le m,\ t\ {\rm odd}}\varphi(t)/t^2
       \gg d^2\log m\gg d^2\log\log d .
\]
The middle estimate follows by expanding $\varphi(t)/t$ by M\"obius
inversion and using the odd harmonic sum.

\subsection{Summatory count and uniqueness}
Let $L$ be the sum of the component sizes. All sizes are at most $3D$
if $d\le D$. Replacing $d\le D$ by $L\le D$ costs $O(D^2\log(2D))$
lists: $L-d$ is bounded by the sum of pairwise gcds plus twice the
within-component gcds just used. For a boundary list $0<L-D\ll g$
for one such gcd. In the pairwise case, fixing any third size leaves
$O(D/g)$ pairs of multiples of $g$ with sum in an interval of length
$O(g)$; the third size or free exponent costs $O(D)$. For the internal
gcd in II the counts for $h,a,k$ are $O(D/g),O(D/g),O(g)$;
in III they are $O(1),O(D/g),O(D/g)$ for $h,a,b$. Sum over $g$.

Fix $\epsilon_0=10^{-4}$. At the same cost discard lists with
$(h,k)\ge\epsilon_0\min(h,k)$ between components, a nontrivial relation
$\sum u_i a_i=0\bmod h$ with $|u_i|\le10$, or at least $\epsilon_0 h$
zero weights on a component. Indeed for $h\le k$ the first condition
bounds $h/(h,k)$, giving $O(D\log(2D))$ size pairs. Each relation
costs $O(h^{r-1})$ choices of $r$ exponents, and many zeros force
them all to be multiples of a divisor of bounded index in $h$.

Compare two remaining descriptions of the same measure and choose
a largest size $h$ on either side. At most one opposite component
can meet its coset in more than $h/50$ points, since otherwise
$(k,l)\ge(h,k)(h,l)/h>h/2500$. Covering $(1-\epsilon_0)h$ points
thus forces one intersection larger than $0.9h$, hence the same
coset. Its two weights coincide off at most $4\epsilon_0 h$ points.
Their difference has at most 14 Fourier frequencies and, unless zero,
support at least $h/14$ by Parseval and Cauchy--Schwarz. Subtract the
identical components and repeat. Their masses recover their types.

On a fixed coset $W_2$ has two descriptions by exponent reversal.
For $W_3$ new exponents $p,q$ and $q-p$ must belong to
$\{\pm a,\pm b,\pm(b-a)\}$. Short relations being excluded, this
test is in the free lattice: for $p=a$ only $q=b,a-b$ work, and
hexagonal symmetry gives twelve possibilities. All arise by reordering
$0,a,b$, translating the first to zero and optionally negating.
Signs are fixed by the Fourier coefficients, including the known
wrap sign. Discard also the images of exceptional lists under these
finite symmetries. The respective counts up to the preceding error are
\[
 \tfrac86\binom D3,\qquad
 \tfrac82\sum_{h+k\le D}(h-1),\qquad
 \tfrac8{12}\sum_{h\le D}(h-1)(h-2).
\]
Their cubic coefficients $2/9,2/3,2/9$ sum to $10/9$.
Opposition fixes precisely $Q(z^2)$ in even degrees and nothing in
odd degrees. Burnside's formula gives $(10/9)(1+2^{-3})/2=5/8$.

\begin{corollary}
Every polynomial counted by $E(d)$ has a cyclotomic multiple of
degree $O(d)$ and bounded coefficient $\ell^1$ norm. Its own
coefficients are bounded by a fixed power of $d+1$.
\end{corollary}
\begin{proof}
Multiply $(R+1)/2$ by the product of the at most three denominators
$1-z^H$ in \eqref{exp:template}: each term gives boundedly many
progressions, and the reduced denominator divides this product.
For each weight sum $\sum c_j\zeta^{a_j}$ its zero set on $\mu_H$
is a union of boundedly many cosets. Partition into minimal vanishing
subsums; by Mann \cite{exp:mann} each ratio within a block has order
dividing the product of primes up to the number of terms. Enumerate
partitions and ratios giving vanishing blocks: each consistent system
of power equations gives a coset. The pole set is a Boolean combination
of these cosets. Inclusion-exclusion expresses $D$ as a quotient of
boundedly many $1-\omega z^b$, $|\omega|=1$. Inverse series have
coefficients bounded by one, so convolution in $B=D(R+1)/2$ suffices.
\end{proof}

\subsection{Finite enumeration}
The exact $E(d)$ for $1\le d\le18$, in order, are
\[
 2,6,14,36,58,128,190,366,384,\quad
 758,678,1270,1052,1742,1384,2444,1554,3052 .
\]
In particular 366 exceeds the lower bound 362 in \cite[\S10]{exp:zp}.
The sum $15118$ divided by $18^3$ is still about $2.59$; these data
do not verify the asymptotic constant.

Here is the exact recursion. For a prefix through $s_{k-1}$ take
the least-norm polynomial $p$ in $L^2(\mu)$ with constant one and
degree $<k$, initially $1$. Both $p$ and $q=z^kp(1/z)$ are orthogonal
to the middle powers $z,\ldots,z^{k-1}$ and have squared norm
$V=\langle p,1\rangle$. Try each integer $-3\le s_k\le3$;
require $|T|\le V$ for $T=\langle p,z^k\rangle=\langle p,q\rangle$.
The update $p-(T/V)q$ kills the last inner product and has squared
norm $V-T^2/V$. By Vandermonde independence the first equality is
at $k=d$ and gives the null polynomial $D$ normalized at zero.
Require integrality, reconstruct $B$ through degree $d$ by
\eqref{exp:herg}, and check its leading unit and exterior roots.
For the latter require $|b_d|<|b_0|$ and replace $B$ by
$b_0B-b_d z^d B(1/z)$ until constant. Rouch\'e preserves the disk
count, and boundary zeros persist in both directions. Thus no valid
branch is lost and the final test accepts only expanding polynomials.

\section{From digit series to affine classes}
For an expanding integer dilation $M$ of determinant $\pm2$, the
digit difference $e\ne0$ is cyclic by irreducibility. Up to translation
the attractor consists of $\tfrac12\sum_{j\ge1}\pm A^j e$ with
independent signs, $A=M^{-1}$. A cyclic basis gives $N(d)\le E(d)$;
each polynomial is realized by its companion and the cyclic first
vector, nonzero modulo the image. Opposition leaves a centered series
unchanged. The converse needs care: $z^2-2$ and $z^2+2$ both give
parallelograms by separating even and odd indices.

\begin{lemma}\label{exp:recover}
If one polynomial has no torsion quotient of distinct roots, affine
equivalence implies equality or opposition of the two polynomials.
\end{lemma}
\begin{proof}
For $d\ge2$ align the centered sets and write $v_j=A^je$, $w_j=B^jf$
for the two vector sequences. Twice the support function of their
convex hull is $\sum_j|\langle u,v_j\rangle|$ and likewise for $w$.
On the hyperplane perpendicular to any occurring line choose a point
avoiding the other countably many hyperplanes. The jump in derivative
along the line is twice its total vector length by absolute summability.
No $v_j$ repeat a line by cyclicity and the hypothesis; a repetition
for $w_j$ would give only finitely many lines. Thus
$w_j=\pm v_{\pi(j)}$ for a permutation. In eigenbases,
$\|v_j\|\asymp\rho(A)^j$ and similarly for $B$, by simplicity and
cyclicity. Hence $\pi(j)=cj+O(1)$ and counting forces $c=1$.
Consequently $Bv_l=\pm A^a v_l$ with finitely many signed shifts.
Van der Waerden's theorem gives $d$ indices in arithmetic progression
with the same choice. Their vectors form a basis by Vandermonde on
the powered eigenvalues. Thus $B=\pm A^a$ and absolute determinants
$1/2$ force $a=1$. Degree one is immediate.
\end{proof}

Call a polynomial \emph{weakly primitive} if its support has gcd one.
For such an expanding polynomial not square modulo two the hypothesis
of Lemma~\ref{exp:recover} holds. Indeed for a root $\alpha$ the ideal
$(\alpha)$ has norm two in $L=\mathbb Q(\alpha)$; reducing a geometric
sum excludes roots of unity of odd prime order. If $i\in L$, the
polynomial is a norm from $\mathbb Z[i]$ and reduces to a square
modulo $1+i$. Thus only $\pm1$ occur. For $K=\mathbb Q(\alpha^q)$,
$s=[L:K]$, the relative norm is $\alpha^s$ times a root of unity in
$L$. Hence $\alpha^s\in K$, the relative polynomial is $z^s-\alpha^s$,
and taking its norm forces $s=1$ for every $q$.

In the first lower construction the six distinct nonconstant interior
exponents $\pm a,\pm b,\pm(b-a)$ modulo $d$ have coefficient one
by \eqref{exp:herg}. In the second,
\[
 D=\frac{(1-z^h)(1-z^k)}{1-z^t},\qquad
 \frac BD=2+\frac{2z^h+z^a+z^{h-a}}{1-z^h}+\frac{z^k}{1-z^k}.
\]
Thus $[z^t]B=2$ and $[z^a]B$ is odd. Both constructions qualify,
so at most two polynomials per class suffice for the pointwise bounds.

\paragraph{Exceptional primitive polynomials.}
Through degree $D$ only $O(D^{5/2})$ weakly primitive examples are
squares modulo two. Discard lower ranks and lists with $L-d>\sqrt D$.
The latter have a gcd $\gg\sqrt D$ among two parameters, costing
$O(D\sum_{g\gg\sqrt D}(D/g)^2)=O(D^{5/2})$. Denote the pole
denominator by $D_0$ and put $C=\prod_i(1-\epsilon_i z^{h_i})/D_0$,
$W=BC$. Then $C(0)=1$, $\deg C=L-d$. Multiplying the moment series
by the binomials gives before cancellation modulo two the exponents
\[
 \begin{array}{c|l}
 \mathrm I&h_1,h_2,h_3,h_1+h_2+h_3\\
 \mathrm{II}&a,h-a,a+k,h-a+k,k,h+k\\
 \mathrm{III}&h,a,h-a,b,h-b,b-a,h-b+a\quad(a<b).
 \end{array}
\]
Indeed diagonal terms contribute $c_i\epsilon_i z^{h_i}$ and
ordered differences their positive residues with signs. Discard pairs
of forms within $\sqrt D$ of each other at cost $O(D^{5/2})$ by
varying one parameter. If $B'=0$ modulo two, $(zW')C=W(zC')$.
The translates of $[0,\deg C]$ by the listed exponents are disjoint,
so comparison at each exponent makes it even. Each row then forces
all parameters even. The measure is invariant under negation, hence
$R,D_0,B$ are even over $\mathbb Q$, contrary to weak primitivity.

\paragraph{Products.}
Write uniquely $P(z)=Q(z^s)$ with weakly primitive $Q$. Linear or
exceptional $Q$ cost $O(\sum_{s\le D}(D/s)^{5/2})=O(D^{5/2})$.
Otherwise put $b=\deg Q$. Grouping indices modulo $s$ gives a direct
product of $s$ copies of the centered series for $Q$: the first $sb$
iterates form a basis, $Q(M^s)=0$, and the digits are independent.
No vector lines repeat. A strand cannot lie in a finite union of
proper subspaces of its $b$-space, by the progression and Vandermonde
argument of Lemma~\ref{exp:recover}. Equality of the aligned vector
sets therefore puts each strand space in one on the other side;
applying this both ways and using directness matches the spaces.
The lemma on one strand recovers $Q$ up to opposition. Its opposite
is distinct and still qualifies, so each retained class has exactly
two retained polynomials. The exceptional set changes the count by
at most its size, proving Theorem~\ref{exp:count}.

\section{Reciprocal collisions and the least degree of a Salem measure}
Coyston's Problems 6.1.1 and 6.2.6 \cite{exp:co} concern uniqueness
of the measure among monic weakly primitive irreducible reciprocal
integer polynomials, in the second case comparing one exterior root
at minimum degree with two exterior roots. Quartic coincidences and
large sets of units of equal measure already occur in Staines
\cite[Lemma 3.30, Example 3.31 and Ch.~4]{exp:st}. We give the
counterexample explicitly to check all the hypotheses, then impose
prescribed exterior counts and exclude torsion quotients.

\paragraph{A quartic pair.}
Put $T=X+X^{-1}$. The polynomials
\[
 f=X^4-X^3-3X^2-X+1=X^2(T^2-T-5),\quad
 g=X^4+X^3+3X^2+X+1=X^2(T^2+T+1)
\]
are irreducible: at $y=(1+\sqrt{21})/2$ the discriminant $y^2-4$
has negative conjugate, and for $w^2+w+1=0$ the norm of $w^2-4$ is
21. Thus $f$ has one exterior root $\eta>1$, whereas $g$ has an
exterior conjugate pair $\beta,\bar\beta$. For
$Y=|\beta|^2+|\beta|^{-2}$, $Z=\beta/\bar\beta+\bar\beta/\beta$,
expansion gives $Y+Z=1$, $(Y+2)(Z+2)=1$. Hence $Y=y$ and
$M(g)=|\beta|^2=\eta=M(f)$. In degrees at most three a subset product
has at most three Galois images, so degree four is minimal. Both
linear terms are nonzero. Neither polynomial has a torsion quotient:
for $f$ use transitivity and the unique largest modulus, and for $g$
the only candidates up to inversion are $\beta/\bar\beta$, a conjugate
of $\eta$ since $Z=1-y$. Thus both questions as stated have negative answers.

\begin{proposition}
Fix a quartic Salem number $u$ and $h\ge2$. For all large $k$ the
value $u^{kh}$ has a least-degree quartic realization with one exterior
root and $\gg_{u,h}k^{h-1}$ distinct monic irreducible reciprocal
realizations of degree $4h$ with $h$ positive exterior roots. None has
a torsion quotient of distinct roots. A common multiple of finitely
many prescribed $h$ gives simultaneous examples.
\end{proposition}
\begin{proof}
All positive powers of $u$ have degree four by the unique maximum
argument. Set $J=\mathbb Q(u)$, $K=\mathbb Q(u+u^{-1})$. Take a totally
real extension $E/K$ of degree $h$, for instance by adjoining the
degree-$h$ subfield of $\mathbb Q(\zeta_p)$ for a prime
$p\equiv1\bmod 2h$ unramified in $K$. It is real and disjoint from
$K$ by ramification. Then $W=E(u)$ is quadratic over $E$ by the
negative discriminant at the other place of $K$. Its signature is
$(2h,h)$. Norm-one units for $W/E$ have rank $h$ by Dirichlet, since
the norm image contains squares. Their logarithms at the $h$ embeddings
extending the given place of $J$ form a full lattice in $\mathbb R^h$:
the other real logs are their negatives and complex logs vanish.
The coordinate sum is the logarithm of the absolute norm to $J$,
in the rank-one relative unit group for $J/K$, and is nonzero on $u$.
The kernel, after squaring, gives totally positive real images and
norm one to $J$, with a full lattice in the sum-zero hyperplane.

Take its points $x$ with distinct coordinates $|x_i|<k\log u/2$.
A dilated open box off the equality hyperplanes gives $\gg k^{h-1}$
points. For the corresponding unit $e$, the images of $u^k e$ are
$u^k\exp x_i>1$, their inverses, and $2h$ circle values. A simple
largest modulus forces generation of $W$ and excludes torsion quotients
by transitivity. The involution over $E$ gives reciprocity and the
exterior product is $u^{kh}$. Each polynomial occurs at most $4h$ times.
\end{proof}

\subsection{Sign characters and equal-degree partners}
Let $\eta$ be a Salem number of degree $2s\ge4$: its conjugates are
$\eta,\eta^{-1}$ and $2s-2$ points on the unit circle. Put
$T=\eta+\eta^{-1}$ and $K=\mathbb Q(T)$.

\begin{theorem}\label{exp:salem}
If $s\ne3$, the least degree of a nonzero integer polynomial of
measure $\eta$ is $2s$. Apart from the minimal polynomials of
$\pm\eta$, the monic reciprocal realizations at that degree are exactly
\[
 N_{V/\mathbb Q}\big(X^4-SX^3+(T+\tau(T)+2)X^2-SX+1\big),
 \quad S^2=(T+2)(\tau(T)+2),\quad S\in V=K^\tau ,
\]
where $\tau$ is a nonidentity involution of $K$ and both signs of
$S$ are allowed. The norm multiplies coefficientwise conjugates.
These partners are irreducible and weakly primitive. In particular
there are none if $s\ge4$ and the action on inverse pairs is primitive.
\end{theorem}
\begin{proof}
Write the conjugates as $\alpha_i^{\pm1}$ with $\alpha_1=\eta$.
The splitting field $L$ of a realizing polynomial contains the
splitting field $F$ of $\eta$ by the exterior product formula.
In $\operatorname{Gal}(F/\mathbb Q)$ the normal subgroup generated
by complex conjugation consists of the flips of all inverse pairs
except one and their products. Every omitted index occurs by
transitivity, so this group is $\mathbb F_2^s$ for even $s$ and
the even-weight hyperplane for odd $s$ (add two generators).
Let $H$ be its preimage in $G=\operatorname{Gal}(L/\mathbb Q)$
and $\chi_i$ its coordinate signs.

In $L^\times\otimes_{\mathbb Z}\mathbb Q$ written additively,
$[\alpha_i]\ne0$ transforms by $\chi_i$. These classes lie in the
span of the nonzero root classes and the rational leading coefficient
by conjugating the exterior product. Projection by signed averaging
kills the leading coefficient. Thus each $\chi_i$ occurs in the
permutation representation on distinct nonzero roots and has nonzero
image under the map to root classes. On an $H$-orbit supporting $l$
of them the stabilizer is contained in their common kernel, so its
size as an orbit is a multiple of $2^b$ for their binary rank $b$.
Any proper sublist is independent. Hence $2^b\ge2l$ also for the
whole list except when $s=3$. Summation gives the degree bound,
attained by the minimal polynomial.

At equality for $s\ne3$ all roots are distinct and nonzero, each
sign occurs on just one orbit and the orbits have sizes two or four,
supporting one or two signs. Normality gives a $G$-invariant partition
of the indices, all parts of equal size. On each orbit the indicated
signs act regularly since the stabilizer equals their common kernel.
Inversion for a reciprocal realization commutes with $H$, so preserves
each orbit and acts there by translation. It flips every supported
sign: its action on the nonzero image of each sign line is negation.
Any lift fixing $\eta$ preserves the exterior set, the unique subset
of its cardinality of maximal product modulus. A simultaneous flip
on any part away from 1 therefore puts its roots on the circle
(for singletons use two nondistinguished indices, or one when $s=2$).
In the singleton case the only exterior root is then $\pm\eta$.

Otherwise the distinguished part is $\{1,2\}$. Complex conjugation
flips only the second sign there and differs from inversion. Hence the
exterior roots are a nonreal conjugate pair $\beta,\bar\beta$ of product
$\eta$. A group element taking 1 to 2 exchanges these indices and
takes this second-sign orbit to a first-sign orbit, of product
$\beta/\bar\beta$ or its inverse. Thus the paired trace is
$T'=\beta/\bar\beta+\bar\beta/\beta$. The stabilizer of $T$ fixes
$T'$, so $T'\in K$ and exchange induces an involution $\tau$ of $K$.
The four-root sum $S$ is fixed by the part stabilizer, hence lies in
$V$. Expansion gives the two displayed coefficients and the square
condition. The other orbits are its conjugates. A primitive action
of degree $s\ge4$ excludes this pairing.

Conversely $S$ is integral since its square is. At each embedding of
$V$ write the two traces as $a+a^{-1},b+b^{-1}$. The four products
$a^{\pm1/2}b^{\pm1/2}$ give the stated quartic, choosing a sign for
the sum. Only the pair of traces containing $T>2$ gives exterior roots,
a conjugate pair of modulus $\sqrt\eta$. Its common irreducible factor
already realizes $\eta$, forcing full degree. Their ratio is a
nontorsion circle conjugate of $\eta$, ruling out a power substitution.
\end{proof}

\paragraph{Degree six.}
The quartic phenomenon is known: see Dixon and Dubickas
\cite[Example 5]{exp:dd} for $X^4-X+1$. Za\"imi
\cite[p.~878]{exp:za} reports an earlier characterization of sextic
Salem measures of nonreciprocal 2-Pisot numbers. We derive the quartic
test here to include arbitrary integer realizations of degree below
six and to separate the reciprocal case.

\begin{proposition}
If $s=3$ and the minimal polynomial is $X^3q(X+X^{-1})$,
$q(t)=t^3-At^2+Bt+C$, the least degree is four if both $-q(2)$
and $-q(-2)$ are integer squares, and six otherwise. For reciprocal
polynomials the minimum is six; the only monic reciprocal realizations
there are the minimal polynomials of $\pm\eta$.
\end{proposition}
\begin{proof}
The three signs have product one. An orbit supporting all three
in degree at most six has size four and is $G$-stable by uniqueness
of its size. No other orbit can support a sign, by transitivity and
the two remaining places. Inversion would have to negate all three
sign lines in the regular four-group, impossible. Without such an
orbit the degree and singleton arguments apply, since three indices
cannot be partitioned into pairs.

Below degree six the four-orbit thus gives a primitive irreducible
quartic; the remaining factor has measure an integer $m$. Only
two-element subsets can have six images. If $b_4,b_0$ are its end
coefficients, the conjugates of $\eta$ are up to a common sign $mb_4$
times all six pair products. Taking norms gives $1=m^6|b_4 b_0|^3$.
Normalize to monic. The complementary pair must give the conjugate
$\eta^{-1}$ after the same sign, so the constant is $+1$. All cross
products have modulus one, forcing equal exterior moduli. A negative
exterior product would require real opposite roots and likewise a
real opposite interior pair, giving a cross product $\pm1$.
Thus the exterior product is $\eta$.

For $X^4-aX^3+bX^2-cX+1$ the three sums of complementary products
have polynomial $t^3-bt^2+(ac-4)t+4b-a^2-c^2$ by expansion. Hence
$b=A$, $-q(2)=(a-c)^2$, $-q(-2)=(a+c)^2$. Conversely the two square
roots have the same parity and give integral $a,c$; matching at
$\pm2$ and the two highest coefficients recovers $q$. The pair
products are the six conjugates, so the two roots of product $\eta$
both have modulus $\sqrt\eta$ by the four unit cross products.
\end{proof}

\subsection{Two exterior roots and Lehmer's number}
\begin{proposition}
For a monic irreducible reciprocal $g$ of measure $\eta$ with two
exterior roots $\beta,\gamma$, put $t=[\mathbb Q(\eta):\mathbb Q]$.
Then $\deg g=2t$ or $\deg g=t$ with $4\mid t$. In the first case
either $\beta/\gamma$ is torsion or, after ordering, $|\beta/\gamma|$
is a Salem number or reciprocal quadratic unit in $(1,\eta)$ of
degree at most $t$.
\end{proposition}
\begin{proof}
The Galois orbit of the edge $\{\beta,\gamma\}$ is a regular graph
on the roots. There are $t$ edges: the stabilizer of the product
$\pm\eta$ fixes the unique maximizing pair. The inverse edge belongs
to the orbit by unique minimality, hence inversion preserves the graph.
Apart from $\gamma$ only $\gamma^{-1}$ can neighbor $\beta$:
the product must have modulus one and cannot equal one. At valency
two the exterior moduli agree and these four vertices form a cycle;
all components are four-cycles. At valency one we have a matching.
Ratios on inverse edges give the same two ordered values, so the
ratio has degree at most $t$. The other edges are on the circle.
Apply Kronecker if all ratios have modulus one; otherwise the exterior
roots are real of unequal moduli, and the larger absolute ratio is
less than their absolute product. Its only possible off-circle
conjugates are itself and its inverse, both required by the unit norm.
\end{proof}

Let $\lambda$ denote Lehmer's Salem number, with trace polynomial
$q=X^5+X^4-5X^3-5X^2+4X+3$. No such weakly primitive $g$ exists for
$\eta=\lambda$. Indeed $t=10$, $\lambda$ is least among Salem numbers
through degree ten (certificate below), and the least reciprocal
quadratic unit above one is $(3+\sqrt5)/2$. Thus $\zeta=\beta/\gamma$
is torsion, $\zeta\ne1$. Both $a=\beta+\gamma$ and $s=\zeta+\zeta^{-1}$
belong to $\mathbb Q(\lambda)$ by the edge stabilizer. Inverting
$\lambda$ inverts the edge, fixing $s$; hence $s\in\mathbb Q(T)$,
$T=\lambda+\lambda^{-1}$. This quintic field is not Galois since
$\operatorname{disc}q=36497$ is nonsquare and a group of order five
acts by even permutations. The abelian subfield generated by $s$
is therefore rational. Of $s=-2,-1,0,1$, the first gives opposite
pairs throughout, excluded. Otherwise $\beta,\gamma$ are nonreal
conjugates, $a^2=\lambda(2+s)$, and $a(1+\lambda^{-1})$ is in the
trace field. Its square $(2+s)(2+T)$ has norm $(2+s)^5$ since
$q(-2)=-1$. Thus $2+s=1$, giving $\sqrt\lambda\in\mathbb Q(\lambda)$,
a smaller degree-ten Salem number.

By contrast the minimal polynomials of $\lambda^2$ and
$\lambda\zeta_3$, for $\zeta_3$ a primitive cube root, have measure
$\lambda^2$ and one and two exterior roots respectively. The powers
retain degree ten; cubing the latter element generates
$\mathbb Q(\lambda)$, which is real and misses $\zeta_3$. Hence its
twenty conjugates are all the products with either primitive cube
root. Both polynomials are reciprocal with root sum one by the first
two coefficients of the lift of $q$, so weakly primitive. The first
is of least degree by Theorem~\ref{exp:salem}.

\paragraph{Finite certificate.}
Put $U=2027/1000$, $C_0=2,C_1=X,C_{i+1}=XC_i-C_{i-1}$.
Since $C_i(z+z^{-1})=z^i+z^{-i}$ and $C_i(U)<3$ for $1\le i\le5$,
the sums of $C_i$ over $j$ trace roots, one in $(2,U)$ and the
others in $(-2,2)$, are integers in $[-2j-2,2j+2]$. Try these sums
through $i=j$; monicity recovers power sums successively. Newton's
recursion rejecting fractional coefficients leaves respectively
$9,85,827,8197,82325$ lists for $j=1,\ldots,5$. For each resulting
monic $p$ require $(-1)^jp(-2)>0$, $p(2)<0<p(U)$ and Sturm count
$j-1$ on $(-2,2)$. Only $q$ survives. A proper factor containing the
exterior trace would occur earlier, and the lift is irreducible by a
negative discriminant at another real place. This proves the input.

\section{Counting a fixed monic fibre}
Let $\eta>1$ occur as the measure of a monic integer polynomial.
Put $K=\mathbb Q(\eta)$, $t=[K:\mathbb Q]$, let $r$ be the number of
real embeddings, and write $\lambda=1-r/t$,
$\theta=\lambda/(1+\lambda)<1/2$. Let $A_\eta(d)$ count monic integer
realizations through degree $d$ without zero roots or cyclotomic factors,
and $N_\eta(d)$ all monic realizations of exact degree $d$.

\begin{theorem}
With $\kappa=\sqrt{105\zeta(3)}/\pi$, $W=d\log(2d)$, as $d\to\infty$,
\[
 \log(1+A_\eta(d))\ll_\eta W^\theta+\log(2d),\qquad
 \log N_\eta(d)=\kappa\sqrt d+O_\eta(W^\theta+\log(2d)).
\]
In particular the first count is polynomially bounded for totally
real $K$. The second estimate also holds excluding zero roots. In both
exact-degree counts the proportion with degree at least $\delta d$
after removing monomials and cyclotomics is at most
$\exp(-(\kappa(1-\sqrt{1-\delta})-o(1))\sqrt d)$ for fixed $0<\delta<1$.
\end{theorem}
\begin{proof}
The exterior multiset uniquely maximizes the absolute product at its
cardinality, so is preserved by every automorphism fixing $\eta$.
Intersecting with each irreducible factor $Q$ gives its monic exterior
part $H\in\mathcal O_K[z]$, $M(Q)=\pm H(0)$. Every conjugate of this
algebraic integer has modulus $\le\eta$, hence only finitely many
values occur by bounded coefficients. Thus only boundedly many factors
with $M(Q)>1$ occur, counting multiplicity. The rest are cyclotomic
or $z$ by Kronecker.

For a factor $Q$ with $M(Q)>1$ put $A=H$, $B=z^{\deg H}H(1/z)$, $a=A(0)$,
$Y=A/B$. Its Taylor coefficients are in $\mathcal O_K$ and those
through $2d$ determine $Y$ by cross multiplication. The coprime pair
is recovered since $B(0)=1$, then $Q$ from any root of $A$.
At each embedding use the same letters for the images; $A\mid Q$,
$|a|,M(A),M(B)\le\eta$. We predict the coefficients sequentially.

\paragraph{Real places.}
Minimize $\|J\|_2^2+\|D\|_2^2=S_n$ in coefficient norm for real pairs
of degree $\le n$, $D(0)=1$, $J=YD\bmod z^{n+1}$. Then
$S_n\le2\eta^2$: reflect inside roots of $A$ to get a zero-free
outer $C$ with $|C|=|A|=|B|$ on the circle and $C(0)=M(A)$.
There are no boundary roots by reality and coprimality. Truncate
$C(0)(A,B)/C$ and use Parseval. From the previous minimizer $(J,D)$
predict $[z^n]J/D$. The updated pair $(J',D')$ differs in squared
distance $S_n-S_{n-1}$ by orthogonality. The error
$[z^n](J'D-D'J)$ is linear in this difference with squared functional
norm $S_{n-1}$. Hence total squared error is at most $4\eta^4$.

\paragraph{Complex places.}
Write $y_j=[z^j](-zY'/Y)$, the power sum for the roots of $B$ minus
that for $A$. On a dyadic block $L/2<j\le L$, $L\le4d$, we seek
total squared error $O_\eta(W/L)$ for the coefficients of $Y$.
For either root list put $b(\alpha)=\alpha/\max(1,|\alpha|)^2$,
$X_j=\sum b(\alpha)^j$. Then
\begin{equation}\label{exp:energy}
 \sum_{j\le4d}|X_j|^2/j\ll_\eta W .
\end{equation}
Indeed with $\rho=e^{-1/d}$ the left side is at most $e^4$ times
$-\sum_{\alpha,\beta}\log|1-\rho b(\alpha)\overline{b(\beta)}|$.
The diagonal costs $O(W)$ and
\[
 |\alpha-\beta|\le\max(1,|\alpha|)\max(1,|\beta|)
 \rho^{-1/2}|1-\rho b(\alpha)\overline{b(\beta)}|
\]
by $|u-v|\le|1-u\bar v|$ in the disk, inversion outside, and
$|1-\rho x|^2-\rho|1-x|^2=(1-\rho)(1-\rho|x|^2)$.
For $A$ this bounds the logarithmic sum by
$O_\eta(W)-\log|\sigma(\operatorname{disc} H)|$ at embedding $\sigma$.
Sum over embeddings: the nonzero integral discriminant has absolute
norm at least one and the energies are nonnegative. For $B$ the folded
list is the conjugate list, proving \eqref{exp:energy}.

Write $X$ for the series of differences of the folded sums and
$y=\sum_{j\ge1}y_jz^j$. For each list take
$F=\prod_{|\alpha|>1}(1-\alpha z)/(1-z/\bar\alpha)$.
Both filters have constant one and circle modulus $\le\eta$:
for the reciprocal list use $M(Q)/|Q(0)|\le\eta$. Logarithmic
differentiation gives
\[
 (F_BF_A)y=(F_BF_A)X-zF'_BF_A+zF'_AF_B.
\]
The squared coefficient norm through $L$ is $O_\eta(LW+L^2)$ by
\eqref{exp:energy} and Parseval: multiplication costs at most $\eta$
per filter, and truncated differentiation costs at most $L$.

The unknown filters serve only for comparison. Put $\gamma=LW$,
$x_i=(y_{i-1},\ldots,y_1,0,\ldots,0)^t\in\mathbb C^L$ and let $w_n$
minimize
\[
 R_n=\min_w\left(\gamma\|w\|^2+\sum_{i\le n}|y_i-x_i^tw|^2\right).
\]
Testing the negatives of the nonconstant coefficients of $F_BF_A$
gives $R_L\ll_\eta\gamma$. Predict $x_j^tw_{j-1}$ for $y_j$.
Completing squares gives squared error
$(R_j-R_{j-1})(1+x_j^tG^{-1}\bar x_j)$,
$G=\gamma I+\sum_{i<j}\bar x_i x_i^t$. By the normal equations,
\[
 \gamma x_j^tG^{-1}\bar x_j
 =\min_c\left(\|x_j-\sum_{i<j}c_ix_i\|^2+\gamma\sum_{i<j}|c_i|^2\right)
 =R_{j-1},
\]
the last equality by reversing the first $j-1$ coordinates and
indexing coefficients by lag $j-i$. Thus total squared error is
$O_\eta(\gamma)$. Since $y_j$ depends affinely on $[z^j]Y$ with
slope $-j/a$, this proves the block estimate.

\paragraph{Lattice count.}
Use conjugate predictions at conjugate places. Set $U_L=1+W/L$,
$V_L=U_L^\lambda$. Scale real coordinates by $\sqrt{V_L}$, others
by $\sqrt{V_L/U_L}$. The product over embeddings is one, so the
scaled lattice has minimum root-mean-square distance at least one
by the norm and arithmetic-geometric means. The squared error budget
on the block is $O_\eta(V_L)$. Encode a nearest point by zero with
fixed tie breaking. For a different true point at distance $e$ from
the prediction put $j=\lceil2e\rceil$; $e\ge1/2$ and at most
$(1+2j)^t$ points qualify by packing. Thus $\sum j^2\ll_\eta V_L$.
Decoding sequentially, exponential weighting bounds the logarithm of
the number of possibilities by
\[
 C_\eta s V_L+L\log\left(1+\sum_{j\ge1}(1+2j)^t e^{-s j^2}\right)
 \quad(s>0).
\]
For $\lambda>0$ put $R=W^\theta$. For $L\le R$ take $s=L/V_L$;
integral comparison gives $O_\eta(L(1+\log(R/L)))$. For $L>R$ take
$s=1+2\log(L/R)$ to get $O_\eta(R(L/R)^{-\lambda}(1+\log(L/R)))$
since $V_L\ll R(L/R)^{-\lambda}$ for $L\le4d$. Both dyadic sums
are $O_\eta(R)$. For $\lambda=0$ use the real budget on all indices
at once with $s=1+2\log(2d)$. This proves the first bound.

Finally the number $C_j$ of monic cyclotomic products of degree $j$
satisfies $\log C_j=\kappa\sqrt j+O(\log(2+j))$ by Boyd--Montgomery
as recorded in \cite[Proposition 1.2]{exp:du}. Multiply a fixed
realization stripped of zero roots by such products for the lower
bound, and use $A_\eta(d)\sum_{j\le d}C_j$ for the upper, padding
with powers of $z$. Replacing the summation limit by $(1-\delta)d$
gives the proportion bound. Monicity matters: e.g.\ $2z^2+z+2$
is invisible to the exterior root list.
\end{proof}

\section{A parity constraint on the reciprocal quotient}
For an integral $P$ with unit end coefficients normalize $P(0)=1$,
and put $P^*=z^{\deg P}P(1/z)/\operatorname{lc}(P)$. Write
\[
 U=1+z-z^2,\qquad V=1+z-z^2-z^3+z^4,\qquad
 \varphi=M(U)=\tfrac{1+\sqrt5}2,\qquad \beta=M(V)=1.7220838\ldots .
\]
Indeed $V/z^2=t^2-t+1$ for $t=z-z^{-1}$, and $t^2+4=t+3$ has
norm 13, proving irreducibility. The exterior pair has common modulus
$r$; resolving real and imaginary parts of $t=(1+i\sqrt3)/2$ gives
$1/(4(X-2))+3/(4(X+2))=1$ for $X=r^2+r^{-2}$. Thus
$\beta=r^2$, $\beta+\beta^{-1}=(1+\sqrt{13})/2$.

\begin{theorem}\label{exp:parity}
If $P\ne P^*$, $P\equiv P^*\pmod2$ and $M(P)^2\le T=297/100$,
then up to normalized reversal
\[
 P=W(z^k)C,\qquad W\in\{U,V\},\quad k\ge1,\quad C=C^*\in\mathbb Z[z].
\]
Thus $\varphi,\beta$ are the only measures of irreducibles in this range.
\end{theorem}
\begin{proof}
Put $A=(P-P^*)/2$, $B=(P+P^*)/2$,
$f=A/B\in z\mathbb Z[[z]]$. Then $f(1/z)=-f(z)$ and
$|A\pm B|=|P|$ on $\mathbb T$. Reverse to make the first nonzero
coefficient positive.

\paragraph{Prediction and variance.}
Before index $n$ minimize the squared coefficient norm $S$ of real
pairs $(J,K)$ of degree $<n$ with $K(0)=1$ and $J=fK\bmod z^n$.
Start with $(0,1)$ at $n=1$. Pointwise on $\mathbb T$ we have
$|J|^2+|K|^2=S$, and for $r=[z^n]fK$ the update is
\begin{equation}\label{exp:update}
 (J',K')=(J,K)+(r/S)z^n(\bar K,-\bar J),\qquad S'=S+r^2/S .
\end{equation}
Indeed the added direction has determinant $Sz^n$ against the pair
and is pointwise orthogonal to it. This corrects the residual and
propagates the pointwise identity. Each new tangent pair $(L,N)$ has
$N(0)=0$, $L=fN\bmod z^{n+1}$; it is orthogonal to the direction by
$[z^n](LK-NJ)=0$ and to the old pair by truncation. This proves minimality.

Put $v=\int_{\mathbb T}|J\bar K+K\bar J|^2/S^2$. Then
\begin{equation}\label{exp:variance}
 2S\le M(P)^2(1+\sqrt{1-v}).
\end{equation}
Reflect the inside zeros to obtain an outer $D$ with $D(0)=M(P)$,
$|D|=|P|$. The pair $(J_*,K_*)=M(P)(A,B)/D$ is analytic on the
closed disk (circle zeros cancel with multiplicity), satisfies the
constraints, and has $|J_*\pm K_*|=M(P)$ on the circle. Its inner
product with the minimizer is $S$, by truncation. Cauchy--Schwarz
and concavity of the square root give
\[
 S^2\le\tfrac14 M(P)^2\int(|J+K|+|J-K|)^2
 \le\tfrac12 M(P)^2 S(1+\sqrt{1-v}).
\]
In particular $S\le T$. For any comparison quotient $A/B$ with the
same constants, the outer factor of $|A|^2+|B|^2$ similarly gives
$S\le\exp\int\log(|A|^2+|B|^2)$ by Parseval. This factor is obtained
by choosing exterior roots and half the circle multiplicities of the
Laurent sum of squares, then scaling; common circle zeros cancel.

\paragraph{A deviation before the third position.}
By \eqref{exp:update} the first nonzero coefficient, at $k$, is one.
A second exists by inversion; write its index as $k+h$. Its value
$a$ is $\pm1$, giving
$J=z^k+(a/2)z^{k+h}$, $K=1-(a/2)z^h$, $S=5/2$.
If the next nonzero term occurs at $k+h+t$, $0<t<h$, the intervening
residuals vanish. Its coefficient $b$ is $\pm1$, $S'=29/10$, and
\[
 J'=z^k+\tfrac a2z^{k+h}+\tfrac{2b}5z^{k+h+t}-\tfrac{ab}5z^{k+t},
 \qquad K'=1-\tfrac a2z^h-\tfrac{2b}5z^{h+t}-\tfrac{ab}5z^t .
\]
The following rational enumeration gives just
$(x,y,a,b)=(1/2,1/2,-1,-1)$ for $x=t/h,y=2k/h$.
Scale frequencies by $1/h$; those in $J'\bar K'$ are $y/2+i+jx$
with $i,j\in\{-1,0,1\}$. Merge these and their negatives, sum
squares of merged coefficients and divide by $(S')^2$ for $v$.
Equal-sign coincidences in $0<x<1$ require $x=1/2$; opposite signs
give $y=i+jx$, $|i|,|j|\le2$. Test all interior reduced fractions
of denominator $\le4$ and midpoints between successive fractions
including endpoints $0,1$ in the subdivision: these cover all line
crossings, including with zero. At each $x$ test every positive
height on these lines, all intervening midpoints starting at zero,
and one above the last height. With the four sign choices this gives
972 tests of $(2S'-T)^2\le T^2(1-v)$.

Hence $h=4k,t=2k$. The quotient for $V(z^k)$ is
$(z^k-z^{3k})/(1-z^{2k}+z^{4k})=z^k-z^{5k}-z^{7k}+O(z^{9k})$.
At a first later discrepancy both residuals would have modulus at
most $\sqrt{2.9(T-2.9)}<1/2$ by monotonicity of $S(T-S)$ there,
yet differ by a nonzero integer. Thus this quotient is forced.

\paragraph{The progression case.}
Otherwise at $k+2h$ the residual is $[z^{k+2h}]f-1/2$, hence
$\pm1/2$ by \eqref{exp:update}, giving $S=13/5$. Thereafter
$f=z^kq(z^h)$: the update at progression indices preserves
$J=z^k U_0(z^h),K=V_0(z^h)$, and any first departure costs an
integral nonzero residual, impossible since $13/5+5/13>T$.
Rotational invariance of $f/z^k$ makes $q$ rational (multiply the
denominator by its other rotations). Inversion forces $s=2k/h$
integral since $q(z^{-h})/q(z^h)=-z^{2k}$.

Here is the second finite enumeration. Start with
$(q_0,q_1)=(1,a)$, $U_0=1+aw/2$, $V_0=1-aw/2$. For $j=2,\ldots,5$
try every integer $q_j$ with
\[
 r=q_j+\sum_{i=1}^{j-1}q_i[w^{j-i}]V_0,\qquad r^2\le S(T-S).
\]
Update $(U_0,V_0)$ by \eqref{exp:update} with $w^j$ in place of
$z^n$. Before and after each step apply \eqref{exp:variance} with
$T$ in place of $M(P)^2$, using exponents $s+2i,2i$ for the two
components and the same merging rule. For $s>10$ opposite lists
cannot overlap, so $s=11$ covers the tail. The surviving prefix
counts for $s=1,2,3$ are $2,2,3$; each $4\le s\le11$ gives four.
All have $S=s_0=233/89$ and agree with $q=1+aw$ or $q=1/(1-aw)$.
Both model quotients have $S\le\varphi^2$ by the comparison bound,
factoring $3\pm z^h\pm z^{-h}$. At a first later difference the sum
of residual moduli is at most
\[
 \sqrt{s_0(T-s_0)}+\sqrt{s_0(\varphi^2-s_0)}<1
 \qquad(\varphi^2<2.61804).
\]
Thus a model is exact. The polynomial model violates inversion; the
other gives $q(1/w)/q(w)=-aw$, hence $a=1,h=2k$, the quotient for
$U(z^k)$. Now $P/P^*=(1+f)/(1-f)=W(z^k)/W^*(z^k)$. The model pair
is coprime by its even and odd parts. Gauss's lemma and cancellation
give the stated reciprocal factor.
\end{proof}

\begin{corollary}
For nonreciprocal integer polynomials with every coefficient odd
and no cyclotomic factor, only $U,V$ occur up to sign and reversal
through $\sqrt{2.97}$. This includes Littlewood polynomials.
\end{corollary}
\begin{proof}
The golden-ratio minimum is due to Borwein, Hare and Mossinghoff
\cite{exp:bhm}. Both ends are units since $M(P)<2$. Let
$N=1+\deg P$, and $l=3,5$ for $U,V$ respectively. Modulo two
$(z^{lk}-1)/(z^k-1)$ divides $(z^N-1)/(z-1)$, so $lk\mid N$:
for $k=2^au$ with $u$ odd a primitive $lu$th root has multiplicity
$2^a$ in the former. If $D=\deg C=N-1-(l-1)k>0$, then
$D/N\ge1/(2l)$ (use $N\ge2l$ when $k=1$).
In $\mathbb Z[z]/(C)$ one has $z^N\equiv1\bmod2$, hence
$1-z^{2N}\equiv0\bmod4$. For $F(x)=(1-x^2)^4(1+x^2)$ from
\cite[\S6]{exp:bdm}, multiplication by $F(z^N)$ on this free
rank-$D$ ring is divisible by $2^9$. Its determinant is nonzero
by hypothesis, and
\[
 2^{9D}\le|\operatorname{Res}(C,F(z^N))|
 \le(2^9/5^{5/2})^D M(C)^{10N}.
\]
Maximize $32|\sin\theta|^4|\cos\theta|$ and use the maximum principle
on $F$ and its reversal for the upper bound. Thus
$M(P)\ge M(W)5^{1/(8l)}>\sqrt{2.97}$, impossible. So $D=0$, forcing $k=1$.
\end{proof}

\begin{corollary}
An irreducible integral Laurent polynomial $F$ of affine support
rank at least two, nonassociated to $F(X^{-1})$ but associated to
it by a monomial modulo two, has $M(F)\ge\sqrt{2.97}$.
\end{corollary}
\begin{proof}
Otherwise specialize along $v=(1,N,\ldots,N^{n-1})$. Lawton
\cite{exp:law} gives convergence since no fixed nonzero relation
persists. The order on every fixed finite support stabilizes strictly.
For the first and last exponents $u_-,u_+$ the coefficients $c_-,c_+$
are units since the specialized measures are eventually below two.
Put $L=X^{-u_-}F/c_-$, $D=X^{u_+}F(X^{-1})/c_+$. Their specializations
are distinct normalized reversals, equal modulo two as both have
constant one. On a subsequence Theorem~\ref{exp:parity} gives, after
possible exchange, $L_v/D_v=W(z^{k_N})/W^*(z^{k_N})$ with fixed $W$.
The first exponent in $L_v-D_v$ is $k_N=v\cdot b$ for fixed $b$.
Hence $LW^*(X^b)-DW(X^b)=0$ by injectivity on its finite support.
Thus $L\mid W(X^b)$, impossible since Newton polytopes add under
products (multiply unique extreme terms in each generic direction).
\end{proof}

\subsection{Strictly skew-reciprocal matrices}
For $\mathrm{GL}_{2g}(\mathbb Z)$ call the spectrum reciprocal or
skew-reciprocal if invariant with multiplicity under $z\mapsto1/z$
or $z\mapsto-1/z$, respectively. Write $R(g)$ for the reciprocal
minimum spectral radius above one, $R(0)=\infty$.

\begin{theorem}
In the skew but not reciprocal class the minimum is
\[
 \tau_g=\begin{cases}\beta^{1/g}&g=2,6,\\
 \varphi^{1/g_o}&\text{otherwise},\end{cases}
 \qquad g_o=\text{largest odd integer at most }g .
\]
The unrestricted skew minimum is
$\min\{\tau_g,\sqrt{R(\lfloor g/2\rfloor)}\}$. Thus the strict
comparison in \cite[Question 1.3]{exp:lie} holds at $g$ precisely
when $R(g)>\tau_g$; the comparison for all $g$ remains open.
\end{theorem}
\begin{proof}
Companion matrices realize all monic integral polynomials with unit
constant. After sign normalization $P^*=P(-z)$, hence parity holds
and $M(P)\le H(P)^g$ by inverse pairing, with $H$ the largest root
modulus. Theorem~\ref{exp:parity} gives $M(P)\ge\varphi$ in the strict
class. Use $U(z^{g_o})$ padded by $1-z^2$ for even $g$, or
$V(z^{g/2})$ for $g=2,6$. Odd substitution exponents give strict
skewness, proving the odd case. For even $g\ge10$ a better polynomial
would have $M(P)<\varphi^{g/(g-1)}\le\varphi^{10/9}<\beta$, so contains
$U(z^k)$ up to reversal. Its quotient $f$ is odd, hence $k$ odd and
$k\le g-1$, already forcing the asserted radius.

For $g=2,4,6,8$ the common roots of $P,P^*$ form a multiset invariant
under negation and inversion. Removing any nonempty such gcd leaves
a strict skew polynomial of degree $\le2(g-1)$, giving
$H(P)\ge\varphi^{1/(g-1)}\ge\tau_g$. Otherwise the leading coefficient
is $e=(-1)^g$, since evaluation of $P^*(i)=P(-i)$ would force a common
root. The following exact enumeration uses rational $r>\tau_g$.
Generate odd integral series prefixes through $2g$ by
\eqref{exp:update}, trying every integer with residual squared
$\le S(r^{2g}-S)$, including the forced zeros at even indices.
For each nonzero prefix solve
\[
 p_0=1,\quad p_{2g-j}=e(-1)^jp_j,\qquad
 P_{\rm odd}=fP_{\rm even}\pmod {z^{2g+1}}.
\]
These are $g$ linear equations after symmetry. Discard singular
systems: two solutions $P,Q$ make $PQ^*-QP^*$ vanish through $2g$,
and antisymmetry in length $4g$ makes it zero identically. Coprimality
would force equality. For integral solutions test $L=P(rz)$ for all
roots inside the disk. At degree $m$ require $|a_0|<|a_m|$ and replace
$L$ by $(a_mL-a_0z^mL(1/z))/z$ until constant, by Rouch\'e as before.
\[
\begin{array}{c|c|rrr}
g&r&\text{prefixes}&\text{integral solutions}&\text{survivors}\\\hline
2&1.3123&9&6&2\\
4&1.1740&89&54&2\\
6&1.0949&193&108&2\\
8&1.0712&553&308&2
\end{array}
\]
Each pair is the candidate and its reflection. Finally simultaneous
reciprocity and skew reciprocity mean exactly $Q(z^2)$ for reciprocal
$Q$ of degree $g$. In odd degree one can remove or add a root $\pm1$.
This gives the other minimum, which already competes for $R(g)$.
\end{proof}

\section{The prescribed specializations \texorpdfstring{$(x,x^n)$}{(x,x to the n)}}
For a nonzero complex Laurent polynomial in two variables set
$d_n=m(P(x,x^n))-m(P)$ whenever the specialization is nonzero.
Smyth \cite[Problem 1]{exp:nij} asks for a lower bound at nonzero
indices and about approach from both sides. We keep this particular
sequence fixed. The bounds below do not cover arbitrary torus intersections.

Remove monomials and factors in $x$ alone; they do not affect $d_n$.
Write $P=\sum_{j=0}^b A_j(x)y^j$, $A_0 A_b\ne0$, and
$P^\dagger=y^b\overline{P(1/\bar x,1/\bar y)}$.
On $|x|=1$ select the roots in $|y|<1$ of $PP^\dagger$, counting
boundary roots with half multiplicity. Denote their power sums by
$p_l(x)$. We allow torus zeros under the following continuation hypothesis:
on a fixed annulus about the circle the $p_l$ are single-valued
holomorphic sums of powers of the same algebraic branches with constant
weights off the discriminant, agreeing almost everywhere with this
selection, and $|p_l|\le CA^l$ there. Without torus zeros this follows
from the contour integral of $y^l\partial_y\log(PP^\dagger)$;
the selected roots then stay uniformly inside the disk.

\begin{theorem}\label{exp:progressions}
Under this hypothesis some integer $D\ge1$ has the following property
on each class $n=Dk+a$, $0\le a<D$. Either $d_n$ vanishes eventually
on the class or
\[
 d_{Dk+a}=R^{-k}k^\xi\left(\sum_{i=1}^s c_i\lambda_i^k+o(1)\right)
\]
for $R>1$, $\xi\in\mathbb Q$, nonzero $c_i$ and unit-modulus $\lambda_i$
with no torsion quotient between distinct terms. In the latter case
$|d_{Dk+a}|\ge R^{-k}e^{-\delta k}$ for each $\delta>0$ on a set
of $k$ of density one, and $|d_{Dk+a}|\gg R^{-k}k^\xi$ somewhere in
each sufficiently late block of $s$ consecutive indices $k$.
If all $p_l$ are rational functions over $\overline{\mathbb Q}$,
the first bound holds for every sufficiently large $k$.
\end{theorem}
\begin{proof}
Write $\bar p_l(x)=\overline{p_l(\bar x)}$. The Fourier coefficient
$\int_{\mathbb T}\log|P(x,y)|\,y^l\,d\mu(y)$ is $-p_l(x)/(2l)$
for $l\ge1$: each folded linear factor contributes the real part
of a logarithm, and a boundary root is counted twice with half weight.
Thus with $g_l=-(p_l+\bar p_l)/(2l)$,
\begin{equation}\label{exp:average}
 H_l(X)=\frac1l\sum_{x^l=X}g_l(x),\qquad
 d_n=\sum_{l\ge1}[X^n]H_l=\sum_{l\ge1}[x^{nl}]g_l(x)
\end{equation}
for large $n$. Indeed Cauchy's estimates give
$|[X^n]H_l|\le C A^l u^{-|n|l}$ for some $u>1$.
To justify evaluation at torus zeros first Poisson smooth in $y$,
multiplying orders $\pm l$ by $r^l$. After subtracting the slice mean,
the logarithms become $\log|1-rw|$, $|w|\le1$, bounded above by
$\log2$ and below by $\log|1-w|+\tfrac12\log r$. Their original sum
at $y=x^n$ is integrable as the difference of the specialized
logarithm and the slice mean; collisions of distinct exponents cease
for large $n$. Dominated convergence and the coefficient bound prove
\eqref{exp:average}.

Increase $A$ to at least one and choose $N$ with $Au^{-N}<1/2$.
Subtract from each $H_l$ its Laurent terms of orders $|n|\le N$
and call the sum of the remainders $H$; it converges on an annulus.
Let $S$ be a finite exceptional set in $|x|>1$ for the algebraic
branches of $g_l$, independent of $l$: take poles of coefficients,
leading zeros and discriminant zeros of distinct irreducible factors
and their coefficient conjugates. Let $D$ annihilate the torsion
of the multiplicative group generated by $S$. Form
\[
 H^{[a]}(Y)=D^{-1}\sum_{X^D=Y}X^{-a}H(X).
\]
Its coefficients for large $k$ are $d_{Dk+a}$. Before the Laurent
subtractions its $l$th term is the sum of
$(Dl)^{-1}x^{-la}g_l(x)$ over $x^{Dl}=Y$.

\paragraph{Excluding an entire nonpolynomial tail.}
If the positive Laurent part is entire, $H^{[a]}$ is single-valued
holomorphic for $|Y|>1$. We prove polynomial growth. On $|Y|=R$
large put $L=\lceil C_0\log R\rceil$. For $C_0$ large the regularized
tail $l>L$ is bounded on $1\le|Y|\le R^2$: use
$R^2u^{-L}\le1/2$ and $R^{2(N+1)}(Au^{-N-1})^L\le1$ in the geometric
bound. The finite Laurent subtractions cost $O(LR^{2N}A^L)$.
Continue the finite sum along a path of increasing modulus avoiding
$\alpha^{Dl}$ for $\alpha\in S$, $l\le L$, initially avoiding these
endpoints too.

For $\alpha\in S$ set $b_\alpha=\log|\alpha|$. Choose $0<e<1/4$
so the charts $x=\alpha\exp(b_\alpha t)$, $|t|\le2e$, are injective,
disjoint and exterior. Outside the smaller charts $|t|<e$ all
continued roots are bounded by $C|x|^m$ for fixed $m$: near the
circle use the selected germs, elsewhere the algebraic root bound
on compacta and at infinity. Near a circle discriminant the selected
branches are bounded as well: a pole would give unbounded power
sums, by Newton's identities after doubling the half weights.
The $l$th powers therefore grow at most polynomially in $R$.

Inside a smaller chart group terms by $(Y_0,t)$ where
$Y_0=\alpha^{Dl}$ and $Y=Y_0\exp(t\log|Y_0|)$. The members are exactly
those with $\beta^{Dq}=Y_0$, $\beta\in S$, at
$x=\beta\exp(b_\beta t)$, one per such preimage. All $q\le L$ by
increasing $C_0$, since $|Y_0|\le R^{1/(1-e)}$. As $t$ moves to zero
every other preimage moves by the corresponding exponential with
exponent $\log|Y_0|/(Dq)$; no other term meets $S$ at zero.
Approach zero avoiding the other finitely many exceptional preimages.
Subtract those regular germs and the tail from $H^{[a]}(Y)$:
the group has a regular germ at zero, since throughout the larger
chart $1<|Y|\le R^{(1+2e)/(1-e)}<R^2$. Each member continues along
every path in this punctured chart, so the regular germ kills its
sum's only possible monodromy. On $|t|=2e$ all root branches are
bounded on fixed compacta, giving $O(|S|C_1^L)$ for the group by
the maximum principle. There are $O_D(L^2)$ terms. Continuity covers
exceptional endpoints, proving polynomial growth and hence eventual
vanishing by Laurent estimates.

\paragraph{Finite radius.}
Otherwise the positive part has radius $R>1$ finite. Near its circle
of convergence a long tail and the negative Laurent part are regular.
The finite algebraic terms have Puiseux expansions at the possible
singularities $\zeta=\alpha^{Dl}$. Distinct such points have nontorsion
ratio by the choice of $D$. Let $\nu$ be the smallest exponent outside
$\mathbb Z_{\ge0}$ with nonzero coefficient at a dominant singularity.
Subtract at each point the singular powers $c(1-Y/\zeta)^\gamma$
through integer order $B>|\nu|+2$ with the inward branch. The remaining
boundary function is $C^B$, contributing $O(R^{-k}k^{-B})$ by
integration by parts. The binomial formula gives the leading terms
$c\zeta^{-k}k^{-\nu-1}/\Gamma(-\nu)$, giving $\xi=-\nu-1$.

The next $s$ leading sums are an invertible Vandermonde transform of
$(c_i\lambda_i^k)_i$, proving the block assertion. Powers of
$(\lambda_i)_i$ are Haar equidistributed on their compact subgroup
closure by character sums. On each connected component the coordinate
characters are distinct up to constants by nontorsion of the ratios.
Their linear combination therefore has zero set of measure zero
by induction for Laurent polynomials. Shrinking neighborhoods of this
set and using the $o(1)$ error proves the density claim.

In the rational algebraic case the root averages are rational over
$\overline{\mathbb Q}$ and the subtractions algebraic by residues.
Complete dominant principal parts give exactly
$G_k=\sum_i p_i(k)\zeta_i^{-k}$ with nonzero algebraic polynomials,
up to $O(R_1^{-k})$ for some $R_1>R$. Multiply by $A_1^k$ for an
integer $A_1>R$ clearing denominators of the characteristic roots.
The nondegenerate recurrence estimate \cite[Appendix A, Theorem A.1]{exp:fh}
gives $|G_k|\ge R^{-k}e^{-\epsilon k}$ eventually for every
$\epsilon>0$. Take $\epsilon<\min(\delta,\log(R_1/R))$.
\end{proof}

\begin{corollary}\label{exp:poles}
Suppose almost every unit $x$ has all $y$-roots of modulus $\le1$
or almost every such $x$ has all of modulus $\ge1$. In the first
case test whether $A_b$ has a finite zero of modulus $>1$; in the
second test whether $A_0$ has a zero in $0<|x|<1$. If not, $d_n=0$
eventually. If so, every class in Theorem~\ref{exp:progressions}
has the second behavior; for algebraic coefficients $|d_n|\ge e^{-Cn}$
for all sufficiently large $n$.
\end{corollary}
\begin{proof}
Use $B=P$ or $P^\dagger$, respectively. The leading coefficient
cannot vanish on the circle: all coefficient ratios to it are bounded
almost everywhere by the binomial bounds, so a zero would be common
to all coefficients. The full root list gives the selected power sums,
rational and regular there, also at boundary roots. Without an exterior
leading zero the sums have no exterior pole and growth $O_l(|x|^{cl})$
at infinity, so \eqref{exp:average} gives eventual equality.

At each exterior leading zero some branch has a pole in a Puiseux
parameter, else all elementary symmetric functions would be bounded.
Include also coefficient conjugates, and list the pole branches as
$u_\beta(1-x/\beta)^{-r_\beta}$ to leading order, $r_\beta>0$ rational.
Choose $\alpha$ maximizing $r_\alpha/\log|\alpha|$. At
$Y_0=\alpha^{Dl}$ only terms with $\beta^{Dq}=Y_0$ can contribute a
pole; $r_\beta q\le r_\alpha l$. In $1-Y/Y_0$ at equality the
leading coefficient from this branch is
\[
 -\frac{(Dq)^{r_\beta q}}{2Dq^2}(u_\beta\beta^{-a})^q ,
\]
by substituting $x=\beta(Y/Y_0)^{1/(Dq)}$. Take $l$ a multiple of
all denominators of orders and ratios $r_\alpha/r_\beta$. The top
order is integral and $q=lr_\alpha/r_\beta$ there. By simultaneous
recurrence on a finite torus, along unbounded such $l$ the phases of
all these powers tend to one. The top coefficients then have negative
real part and at least the chosen branch occurs. This gives a genuine
pole in each class, as required.
\end{proof}

\begin{theorem}\label{exp:mixed}
Suppose $P$ is real, absolutely irreducible, of affine support rank
two and without torus zeros. If a generic slice over $|x|=1$ has
roots on both sides of the circle, then $|d_n|\ge e^{-Cn}$ on a set
of density one and somewhere in every sufficiently late interval of
fixed length. This includes reciprocal $P$. In the remaining cases
Corollary~\ref{exp:poles} applies.
\end{theorem}
\begin{proof}
First assume the support differences generate $\mathbb Z^2$.
Continue the inside multisets of $P$ and $P^\dagger$ from the circle.
At least one has nontrivial local monodromy at a finite exterior point.
Otherwise their symmetric functions would extend meromorphically to
the exterior including infinity by the algebraic root bound. Inverting
the selected roots of $P^\dagger$ at $1/x$ gives the complement for
$P$ in the interior. Monic division then extends the selected factor
of $P$ there too, giving a proper factor over $\mathbb C(x)$.
Choose the first obstruction $\alpha$ by expanding the annulus,
allowing meromorphic poles.

Assume initially that $P^\dagger$ is not associated to any diagonal
unitary translate of $P$. We exclude eventual vanishing on every
class of Theorem~\ref{exp:progressions}, also for
the auxiliary series $\sum_{l\ge1}[x^{Nl}]g_{pl}$ at any fixed
positive integer $p$. The preceding continuation proof applies
unchanged with power $pl$ and $l$th-root average (bounds may depend
on $p$). At $Y_0=\alpha^{Dl}$ for large prime $l$, terms of index
$q>l$ have trivial monodromy by minimality of $|\alpha|$. For $q<l$
an exceptional preimage would require $q/l=\log|\alpha|/\log|\beta|$
in a fixed finite set of proper fractions, impossible for large primes.
Continue outwards avoiding earlier exceptional points, keeping the
tail regular. At $q=l$ the exceptional preimages are $\omega\alpha$
with $\omega^D=1$ by the choice of $D$. In the local coordinate
$Y=x^{Dl}$ the change on a loop, up to a common nonzero scalar, is
\[
 \sum_{\omega,f}\epsilon_{\omega,f}(\omega x)^{-la} f(\omega x)^{pl},
 \qquad \epsilon_{\omega,f}=\pm1 ,
\]
listing entering and leaving branches; at least one occurs at $\omega=1$.
No two listed branches have ratio of constant modulus one. Such a
ratio is constant by holomorphy and gives a common branch of diagonal
translates. Irreducibility makes them associates, excluded between
the two polynomials; within one the common finite support leaves
only a scalar associate and the full difference lattice makes the
translation trivial. At a generic point of a common local sector the
finitely many possible branches therefore have distinct absolute
values. The largest present dominates for large $l$, proving nontrivial
monodromy. An entire positive part would preclude this.

If $P^\dagger$ is associated to $P(\sigma x,\tau y)$ for unit scalars,
reality and the same trivial stabilizer give $\sigma,\tau=\pm1$.
For $b_l=-\sum_{f\ {\rm inside}\ P}f^l/l$ one has
$g_l(x)=b_l(x)+\tau^{-l}b_l(\sigma x)$. At coefficient $Nl$ of
$g_{pl}$ the multiplier is $1+(\sigma^N\tau^{-p})^l$. Fix parity
of $N$: either double the series for $b_{pl}$ or retain only even
$l$, doubling the series for $b_{2pl}$ at $2N$. The inside roots of
$P$ themselves have an exterior obstruction, since they supply the
translated selection too. The same argument now uses just one list.
Reciprocity gives mixed slices by inverse conjugate pairing.

Finally choose a basis $(u,0),(v,w)$ of the difference lattice,
$u,w>0$. Up to a monomial $P=P_0(x^u,x^v y^w)$; irreducibility
descends, the torus map is onto, and mixed slices are preserved by
rotation and taking $w$th roots. On each class modulo $u$ put
$h=(u,v+wn)$, $p=u/h$, $N=(v+wn)/h$. Then $p$ is fixed, $N$ runs
through a progression, and the measure equals that of $P_0(x^p,x^N)$.
The frequency equation $pi=Nj$ gives exactly the auxiliary series
above. Enlarge $D$ by the progression step when necessary, since it
need only kill torsion. Combining finitely many classes proves both
conclusions.
\end{proof}

\subsection{One-sided limits and very small deviations}
For integers $a\ge2$ and $\sigma=\pm1$ put $P_\sigma=ay-xy-\sigma$.
These absolutely irreducible polynomials on a unimodular triangle have
$m(P_\sigma)=\log a$ by Jensen and a torus zero at $(1,\sigma)$ when
$a=2$. Yet for every $n\ge1$,
\[
 -\sigma d_n\ge\tfrac12a^{-n-1},\qquad -\sigma d_n\sim a^{-n-1}.
\]
Indeed expand $\log|a-x-\sigma x^{-n}|$ for $a>2$ and extract constants:
\[
 -d_n=\sum_{j\ge1}\sigma^j b_j,\qquad
 b_j=\frac{\binom{(n+1)j}{j}}{(n+1)j\,a^{(n+1)j}},\qquad
 \frac{b_{j+1}}{b_j}\le\frac j{j+1}
 \frac{(n+1)(1+1/n)^n}{a^{n+1}}\le\frac j{j+1}.
\]
The first inequality bounds each of the $n$ ratios
$((n+1)j+s)/(nj+s)$ by $1+1/n$; the second is the binary entropy
bound at $1/(n+1)$. At $a=2$ use continuity of univariate measure,
monotone convergence for the positive series and the uniform alternating
remainder $b_j\le b_1/j$ otherwise. Now $b_1-b_2\ge b_1/2$ and the
ratio bound tends uniformly to zero with $n$.

The reciprocal $Q=a-x-x^{-1}-y-y^{-1}$ for integers $a\ge4$ satisfies,
for every primitive pair $(p,q)$ and $l=|p|+|q|$,
\[
 m(Q)-m(Q(z^p,z^q))\ge 2\binom l{|p|}/(l a^l)>0 .
\]
The log series for $a>4$ counts square-lattice walks. Specialization
retains all closed walks and adds walks to nonzero multiples of
$(q,-p)$; count only the shortest to $\pm(q,-p)$. Decrease $a$ to
four by monotone convergence of shifted negative logarithms.
The discriminant of $-yQ$ is
$(a-2-x-x^{-1})(a+2-x-x^{-1})$ with simple unshared zeros of the
second factor, proving absolute irreducibility. Lawton gives genuine
convergence from below as the primitive directions grow.

With unrestricted complex coefficients even an arbitrary prescribed
rate can fail. Given $\epsilon_n>0$, take $a\ge3$ and
$P_\theta=ay-e^{i\theta}xy-1$. Then
$-d_n(\theta)=\sum b_j\cos(jn\theta)$ is real analytic, taking
opposite signs at $n\theta=0,\pi\bmod 2\pi$. Every angle interval
contains zeros for all large $n$, hence also points with
$0<|d_n|<\epsilon_n$. The union of these open conditions over
$n\ge N$ is dense for each $N$. Intersect them by Baire together
with the dense open nonvanishing conditions for every $n$.
The resulting torus-zero-free irreducible example has no zero
deviation but violates the prescribed rate infinitely often.

\section{Iterated limits within one specialization family}
Let $\mathcal T$ be the set of multiplicative measures of nonzero
integral Laurent polynomials in any number of variables and $S(F)$
the measures of nonzero restrictions of $F$ to connected subtori,
including the trivial torus. Write $E^{(j)}$ for the $j$th derived
set, taking limits of distinct values. In connection with the Thue-set
question of McKee, Oh and Smyth \cite{exp:mos}, distinguish
$\bigcup_F S(F)^{(j)}$ from $\mathcal T^{(j)}$.

\begin{proposition}
For $j\ge1$,
\[
 \min\mathcal T^{(j)}\le\inf\bigcup_F S(F)^{(j)}
 \le M(X_1+\cdots+X_{2j+2})\le\sqrt{2j+2}.
\]
The middle example is an iterated limit from below within one family.
Conversely every $x\in S(F)^{(j)}$ is attained by a restriction $G$
whose product of rational irreducible factors of rank at least two
has affine support rank at least $j+1$.
\end{proposition}
\begin{proof}
Use $F=\sum_{a=0}^j(x_a-y_a)$, whose unrestricted measure is
unchanged by the signs. Impose successively
$x_a/y_a=(x_0/y_0)^{N_a}$ for $1\le a\le h$, $N_a\ge1$. These
subtori are connected by elimination. For the Haar value $Z$ of $F$
put $R=Z+\bar Z$. Common phase invariance gives
$\mathbb E\log|R|=\mathbb E\log|Z|$ since $m(z+z^{-1})=0$.
Let $c_m(t)$ be the Fourier coefficients of $e^{it(z+z^{-1})}$.
Pairing opposite frequencies in its absolutely convergent expansion
gives
\[
 \mathbb E e^{itR}=
 \sum_{\substack{m_0+\sum_{a=1}^hN_am_a=0\\m_{h+1}=\cdots=m_j=0}}
 \prod_{a=0}^j|c_{m_a}(t)|^2 .
\]
Indeed the annihilator has coordinates $(m_a,-m_a)$ with precisely
these relations. Adding the next constraint increases the sum
strictly for small positive $t$: take $m_{h+1}=1,m_0=-N_{h+1}$
and use $c_m(t)=(it)^{|m|}/|m|!+O_m(t^{|m|+2})$. The identity
\[
 \tfrac12\log(\epsilon^2+r^2)=\log\epsilon+
 \int_0^\infty e^{-\epsilon t}(1-\cos tr)\,dt/t
\]
shows a strict decrease of log measure: subtract expectations and
let $\epsilon\downarrow0$ by log integrability, retaining a positive
difference on a fixed compact interval. As $N_{h+1}\to\infty$ the
previous measure is recovered by Lawton. Indeed the new primitive
relation in the free coordinates tends to infinity in length; choose
a univariate specialization on the new subtorus approximating its
measure within $1/N_{h+1}$ and avoiding all shorter nonzero relations
on the previous one, possible by finite avoidance and Lawton. Apply
Lawton again there. Backward induction gives membership from below.
Parseval and Jensen give the last bound; the nonempty derived sets
are closed and bounded below by one.

For the converse denote the indicated rank by $r(G)$, zero for the
empty product. Take distinct $x_i\to x$ in $S(F)^{(j-1)}$ represented
on $H_i$, with $r(F|_{H_i})\ge j$ by induction if $j\ge2$.
Extract diagonally so every character is eventually always trivial
or always nontrivial on $H_i$. The eventual relations form a saturated
lattice; its annihilator $H$ is connected and contains the $H_i$ on a
tail by finite generation. Thus $G=F|_H\ne0$ and $M(G)=x$ by the
same univariate approximation since no fixed nonzero relation on $H$
persists. Rank-one factors have eventually constant measure on $H_i$
by surjectivity of each nontrivial character. If the span of support
differences of the remaining product did not drop in rank, its measure
would also be unchanged by surjectivity on that character torus.
Excluding $x_i=x$, rank must drop. Hence $r(G)\ge2$ and
$r(F|_{H_i})\le r(G)-1$: rank-one factors cannot create higher ranks
and Newton polytopes add under factorization. This proves the induction
without interchanging an infinite union with differentiation of sets.
\end{proof}

%% file: chapters/VIII.tex
\section{Inverse images and independence}

An inverse problem for Mahler measure has two sides: how the conjugates of
a proposed value are distributed, and how they can arise from the roots of
a polynomial. For a Salem number $\tau$ of degree $2s\ge4$ the conjugates
are $\tau_i^{\pm1}$, with $\tau_1=\tau>1$ and $|\tau_i|=1$ for $i>1$.
They give a useful independence principle. In a multiplicative relation
among the $\tau_i$ modulo roots of unity, send the $i$th representative
to $\tau$ and take absolute values. Only its exponent survives, so every
exponent vanishes. In particular positive powers retain degree $2s$.
We first use this principle to study inverse images and simultaneous
angles, then turn to prescribing the trace and to restrictions near one.

\subsection{The cost of a nonreciprocal inverse image}

Write $M$ for multiplicative Mahler measure and $h$ for absolute logarithmic
Weil height. Let $\mathcal L$ consist of measures of nonreciprocal integral
polynomials in one variable, testing reciprocity up to sign after removing
monomials. Let $\mathcal I$ be the subset obtained from irreducible
nonreciprocal units. The following construction adds a cubic unit to the
half-product construction of Dubickas \cite{dist:D}; see also Dixon and
Dubickas \cite{dist:DD}.

\begin{theorem}
If $\tau\in\mathcal L$, then
$\log\tau\gg 2^s/(s^2\log^4(2s))$. Conversely, there is
$N\in\{2^{s-1},2^s\}$ depending only on $\tau$ such that
$\tau^{3bN/2}\in\mathcal I$ whenever $b$ is a positive integer and
$\tau^b>\theta$, the real root of $X^3-X-1$. All higher integral powers
then belong to $\mathcal L$. In either set the least Salem value $A_s$
of degree $2s$ satisfies $\log\log A_s=s\log 2+O(\log(2s))$.
\end{theorem}

\begin{proof}
We will also need the following energy estimate for angular distribution.
For nonzero $\beta$ of degree $q$, with conjugates $z_i$, set
$w_i=z_i/\max(1,|z_i|)^2$, $u_j=q^{-1}\sum_i w_i^j$ and $r=e^{-1/q}$.
Then
\begin{equation}\label{dist:energy}
 \sum_{j\ge1}\frac{r^j}{j}|u_j|^2
 \le 2h(\beta)+O(\log(2q)/q).
\end{equation}
Indeed
$|z_i-z_l|\le\max(1,|z_i|)\max(1,|z_l|)r^{-1/2}|1-rw_i\bar w_l|$:
square first at $r=1$ (equality for opposite sides of the circle), then
use $|1-rw|^2-r|1-w|^2=(1-r)(1-r|w|^2)$. Sum logs over distinct ordered
pairs. The discriminant of the primitive minimal polynomial, including
the leading coefficient to power $2q-2$, has modulus at least one.
Restoring the diagonal costs at most $-q\log(1-r)$; expanding the logarithm
and dividing by $q^2$ proves the estimate.

If $\beta$ is a nontorsion unit and at least $q/s$ conjugates are positive,
then $h(\beta)\gg s^{-2}\log^{-4}(2s)$. In fact, for $J=8s\le q$ average
the nonnegative Poisson extension $1+2\Re\sum_{j<J,\,j\ge1}(1-j/J)w^j$
of the Fej\'er kernel over the $w_i$. Each positive conjugate contributes
at least $J-J^2|\log |z_i||$. The mean is thus at least
$8-2J^2h(\beta)$ by the product formula. Unless $h(\beta)\ge J^{-2}$,
Cauchy--Schwarz and \eqref{dist:energy} give
$1\ll J^2(h(\beta)+\log(2q)/q)$, sufficient for
$q\ge C s^2\log(2s)$ with $C$ large. Below this cutoff use Dobrowolski's
bound $h(\beta)\gg1/(q\log^3(2q))$ \cite{dist:Dob}.

Suppose a polynomial has measure $\tau$ and nonzero constant term.
Its exterior product times the leading coefficient equals $\pm\tau$.
Applying $g$ with $g\tau=\tau^{-1}$ and comparing with the minimum
absolute subproduct gives
\[
  \tau^{-1}\ge |a|\prod_{|\beta|<1}|\beta|=|a a_0|/\tau
\]
for leading and constant coefficients $a,a_0$. Thus $|a|=|a_0|=1$.
The full exterior multiset is preserved by the stabilizer of $\tau$,
by uniqueness of the maximum at its cardinality. The map $g$ sends it
to the interior multiset: equality at the minimum allows extra circle
roots, but applying $g$ to the interior product $\pm\tau^{-1}$ gives
the reverse cardinality inequality. Both conclusions hold factorwise.

Fix an irreducible noncyclotomic factor $Q$. Transport its exterior and
interior sets to each pair $\tau_i,\tau_i^{-1}$ by any automorphism taking
$\tau$ to $\tau_i$. Mark a root of $Q$ by $+1,-1,0$ at position $i$
according as it belongs to the first, second or neither set. These words
form one signed permutation orbit of size $N$, with constant support size
$k$. The products $u_v$ of the roots of each word $v$ belong to the
splitting field $F$ of $\tau$, since the kernel fixes each fibre. They
are distinct: after transport back from any position the sign of the log
modulus recovers that entry. No fibre mixes positive and negative logs,
so $Nh(u_v)=\log M(Q)\le\log\tau$.

On $F$, complex conjugation $\sigma$ flips all signs except the first.
Its conjugates therefore generate all double flips. A nonreciprocal
polynomial has a nonreciprocal irreducible factor $Q$, necessarily without
circle roots by comparison with its reversal. Thus $k=s$, $N\ge2^{s-1}$.
Choose $u_v$ exterior. Then $u_v\sigma(u_v)>1$ has at least a proportion
$1/s$ of positive conjugates, since the stabilizer of the first pair
commutes with $\sigma$ on $F$. Its height is at most $2\log\tau/N$,
giving the lower bound.

Conversely $U=\prod_i\tau_i$ has $N=2^{s-1}$ or $2^s$ conjugates by
independence and the double flips, equally divided between moduli
$\tau^{\pm1}$. The cubic $X^3-X-1$ stays irreducible over $F$: otherwise
normality puts its splitting field in $F$, whereas the conjugates of
complex conjugation there are noncommuting transpositions in $S_3$
(discriminant $-23$). Hence all $3N$ products of conjugates of $\theta$
and $U^b$ occur. They are distinct: the two groups lie on opposite sides
of the circle, the real cubic root has different modulus from the other
two, and the ratio of the latter cannot be in $F$, since a cubic
permutation over $F$ would send it to a ratio of different modulus.
The extreme moduli $\theta\tau^b,\theta^{-1/2}\tau^{-b}$ are not inverse.
Multiplying the exterior triples gives $M(\theta U^b)=\tau^{3bN/2}$.
Multiplication of its minimal polynomial by the reciprocal minimal
polynomial of $\tau$ advances the exponent without restoring reciprocity.

For each $s\ge2$ use $X^{2s-1}(X-3)+1-3X$. It changes sign between
3 and 4 and is reciprocal. The summands have equal modulus on the circle;
increasing the first by a factor $1+\varepsilon$ and using Rouch\'e,
then passing to the limit, leaves at most one exterior root. A torsion
root $\zeta$ of order $m$ would give $3-\zeta\mid8$, hence
$\Phi_m(3)\mid8$ by reduction modulo $3-\zeta$. This fails for
$\varphi(m)\ge4$ by the product of distances, and for $m=3,4,6$ by
the values $13,10,7$; $\pm1$ are not roots. The factor containing the
interior root must contain the exterior one by its constant term, and
Kronecker excludes any other factor. Taking $b=1$ now gives
$\log A_s\le3\cdot2^{s-1}\log4$; minima exist by bounded coefficients
at fixed degree and measure. Varying $b$ gives infinitely many values
in each degree.
\end{proof}

In particular a bounded interval contains only finitely many Salem
values in $\mathcal L$. On $1<\tau\le X$ the first successful exponents
$p,p_I$ in $\mathcal L,\mathcal I$ satisfy
\[
 \frac{2^s}{s^2\log^4(2s)}\ll p\log\tau\le p_I\log\tau\ll_X 2^s
\]
by choosing $b=\lfloor\log\theta/\log\tau\rfloor+1$. The exponents for
$\mathcal L$ are exactly the integers from $p$ onwards.

\begin{proposition}
Let $\tau\le X$ have sufficiently large degree $d=2s$ in terms of $X$.
For an exterior root $\beta$ of a monic irreducible integral polynomial
$Q$ of degree $D$ and measure $\tau$, one has
$\mathbb Q(\tau)\subseteq\mathbb Q(\beta)$ and
$\tau=|N_{\mathbb Q(\beta)/\mathbb Q(\tau)}\beta|$. Either
$\beta^{D/d}=\zeta\tau$ with $\zeta$ torsion, or
$D\ge\exp(c_X d^{1/26})$. If $\tau$ is not a proper power of a Salem
number, any representation reduces to one such factor of multiplicity
one after removing signs, monomials and cyclotomics.
\end{proposition}

\begin{proof}
We use Pontreau's product estimate \cite[Corollaire I.1]{dist:P}:
independent algebraic numbers of joint degree $L$ satisfy
\begin{equation}\label{dist:pair}
 h(v)h(w)\gg 1/(L\log^{26}(3L)).
\end{equation}
If $k\ge2$ in the word construction, flip one active sign using an
inactive position, or two if $k=s\ge4$. The two products are independent
since their log signs agree somewhere and disagree elsewhere. Their
joint degree is at most $Nk^2$ by counting the changed positions.
Thus $N\ll_X k^2\log^{26}(3Nk^2)$, incompatible with $N\ge2^{k-1}$
and $Nk\ge s$ for large $s$. The words are therefore signed singletons.
The stabilizer of $\beta$ fixes $\tau$, and the stabilizer of $\tau$
acts transitively on the exterior fibre. This proves the field and norm
claims. Applying \eqref{dist:pair} to $\beta,\tau$ gives
$d\ll_X\log^{26}(3D)$ if independent; otherwise their heights
$\log\tau/D,\log\tau/d$ and exterior moduli give the asserted relation.

For any irreducible factor of positive log measure, its measure $\rho$
lies in $\mathbb Q(\tau)$ by exterior-set invariance, and inversion of
$\tau$ takes $\rho$ to $\pm\rho^{-1}$. At a nonreal embedding inversion
is conjugation, forcing the plus sign and modulus one. Only the identity
embedding gives $\rho>1$, so $\rho$ generates the field and is Salem.
Positive units satisfying these inversion and modulus conditions form
a group with discrete logarithms at the identity: bounded logs bound
all conjugates. Its least positive log thus generates it and corresponds
to a Salem number. Under the stated primitivity assumption this number
is $\tau$, leaving room for just one factor.
\end{proof}

\subsection{Simultaneous angular distribution}

For a probability measure $\nu$ on $(\mathbb R/\mathbb Z)^m$ let
$\Delta(\nu)$ be its maximum discrepancy (supremum over products of
half-open arcs) relative to Haar probability $\lambda$. For a tuple
$\xi$ of nonzero algebraic numbers take the uniform simultaneous Galois
orbit and project to arguments in turns. Put
$H=\sum_i h(\xi_i)$ and
$D=\min_{0\ne u\in\mathbb Z^m}\|u\|_1\deg(\xi^u)$.

\begin{theorem}
For any $\nu$, the bounds $|\widehat\nu(u)|\le A\sqrt{\|u\|_1}$ for
$u\ne0$ imply $\Delta(\nu)\ll_m A^{2/3}$. For the algebraic orbit,
\[
 \Delta(\nu)\ll_m (H+\log(2D)/D)^{1/3},
 \qquad \Delta(\nu)\ll_m H^{1/3}\quad\text{under multiplicative independence}.
\]
In particular $m$ Salem conjugates, at most one per inverse pair, give
error $O_m((\log\tau/(2s))^{1/3})$.
\end{theorem}

\begin{proof}
To avoid a dimension-dependent logarithm in the box bound
of Carneiro and Das \cite[Theorem 10]{dist:CD}, use different resolutions
at faces and corners. Choose a smooth increasing cutoff $\rho$, zero up
to 1 and one from 2 onwards. Inside an arc of length $\ell$ put
$b_j(t)=\rho(2^jt)\rho(2^j(\ell-t))$, extending by zero, and
$f_j=b_j-b_{j-1}$ for $j\ge1$. These are nonnegative, $b_0=0$,
and the sum fills the open arc, also for a cut full circle. The support
of $f_j$ lies within $4\cdot2^{-j}$ of the ends, so integration by parts
gives $|\widehat f_j(n)|\ll_a2^{-j}(1+2^{-j}|n|)^{-a}$ for any fixed
positive integer $a$. The absolute Fourier sum is $O(1)$, or $O(2^{j/2})$
weighted by $\sqrt{|n|}$.

For a box take the products of these pieces with indices $j_i$. Write
$p=\max j_i$, $l=\sum j_i-p$, and sum only those with $p+l/2\le J$
to obtain a pointwise minorant $F$. Each product has integral
$O_m(2^{-p-l})$ and Fourier sum weighted by $\sqrt{\|u\|_1}$ of order
$O_m(2^{p/2})$. There are at most $m(1+l)^m$ choices for fixed $p,l$.
Summing geometrically in $p$ over omitted and retained terms respectively
gives
\[
 \lambda(B)-\int F\,d\lambda\ll_m 2^{-J},\qquad
 \sum_u\sqrt{\|u\|_1}|\widehat F(u)|\ll_m2^{J/2},
\]
since the remaining polynomial factors in $l$ are multiplied by
$2^{-l/2}$ and $2^{-l/4}$. The lower error is $O_m(2^{-J}+A2^{J/2})$;
partition the complement by the first failed coordinate for the upper
error, even with boundary atoms. Balance at $2^J\asymp A^{-2/3}$
for $0<A<1$; the endpoints follow by a limit or trivially.

For $\beta=\xi^u$ of degree $q$, embedding fibres are equal. Replacing
the folded first moment in \eqref{dist:energy} by the angular one costs
at most $q^{-1}\sum|\log|z_i||\le2h(\beta)$. Hence, using the trivial
bound for large heights,
\[
 |\widehat\nu(u)|\ll \sqrt{H\|u\|_1}+\sqrt{\log(2q)/q}.
\]
Since $q\ge D/\|u\|_1$ this gives the first orbit estimate.

For independent coordinates put $K=H^{-1/3}$, assumed large, and
$2^J\asymp K$. With $a=100$ the absolute Fourier tail beyond
$\|u\|_\infty>K^{1.05}$ costs $O_m((1+J)^mK^{-99/20})$. Summing the
coordinate bounds with $a=2$ over all scales separately also gives
$|\widehat F(u)|\ll_m\prod_i(1+|u_i|)^{-1}$. The height term costs
$O_m(\sqrt{HK})$ by the weighted estimate, and the degree term for
$q\ge K^{2.1}$ costs $O_m(K^{-1.05}(\log K)^{m+1/2})$.

For the remaining nonzero frequencies,
$1/(q\log^3(2q))\ll h(\xi^u)\le H\|u\|_1\le mK^{-1.95}$ by
Dobrowolski. Thus $q\ge K^{1.9}$ and $\|u\|_\infty\ge K^{0.85}$ for
large $K$. We bound their number on each coordinate line.

On an axis write $\gamma=\xi_i$, $d=\deg\gamma$, and
$r(n)=d/\deg(\gamma^n)$ for $n\ge1$. This is the common size of the
fibres of the $n$th power map on conjugates. In particular $r(n)\le n$
and
\[
 r(\operatorname{lcm}(n,l))\ge r(n)r(l)/r(\gcd(n,l)).
\]
Indeed a single $n$-fibre meets $r(n)/r(\gcd(n,l))$ distinct $l$-fibres,
all contained in one lcm-fibre, since nonempty intersections are
gcd-fibres. If any exceptional $n=|u_i|$ occurs, then
$K^{2.95}\le d\le K^{3.15}$ by Dobrowolski applied to $\gamma$ and
$d=r(n)q$. Thus $r(n)\ge K^{0.85}$ for each such $n$.
If there were more than $K^{0.75}$ choices, we could select seven
successively with gcd at most $K^{0.35}$ with the preceding lcm $l$,
starting at $l=1$. Indeed at most $K^{0.70+o(1)}$ integers up to
$K^{1.05}$ are multiples of divisors of $l$ exceeding $K^{0.35}$,
by the divisor bound since $l\le K^{7.35}$. The final lcm would have
fibre size at least $K^{7(0.85-0.35)}>d$, impossible. Thus the axes
cost $O_m(K^{0.75-0.85-0.95}\sqrt{\log K})$ by the envelope and moment
bound. This treats the one-dimensional case directly; compare
Baker and Masser \cite{dist:BM}.

Off the axes assign each frequency to a largest coordinate and fix the
others, not all zero. Two such frequencies $u,v$ at distance at most
$K^{1/2}$ would give independent $\xi^u,\xi^{v-u}$ of joint degree at
most $K^{4.2}$ and height product at most $mK^{-4.45}$, contradicting
\eqref{dist:pair}. Each line therefore costs at most $O(K^{0.55})$
terms of weight $O(K^{-0.85})$ in that coordinate. Summing the other
weights costs $O_m((1+\log K)^{m-1})$; the moment bound contributes
$O_m(K^{-0.95}\sqrt{\log K})$. This is more than sufficient. The Salem
case follows from independence and $h(\tau)=\log\tau/(2s)$.
\end{proof}

The independence restriction matters: $(2^{1/n},2^{1/n})$ misses a
box of measure $1/4$ formed by disjoint semicircles. Conversely the atom
of mass at least $1/(2s)$ in one Salem marginal yields only a bound of
order $s^{-2}$ for $\log\tau$ by this argument.

\subsection{Prescribing the trace}

The first angular moment alone does not describe which integral traces
can occur at a given degree. We use the interlacing and prime padding
of McKee--Smyth and Roy--Yatsyna \cite{dist:MS,dist:RY}, allowing labels
to share arbitrarily many poles. Write $\operatorname{Tr}$ for the sum
of the distinct conjugates, and put
\[
 \delta=\frac{35}{32\pi^2},\qquad
 C_*=\frac{1+11^{-2}}{2\delta(1/2-1/11)^2}=27.1823\ldots .
\]
\begin{theorem}
For $C>C_*$ and every sufficiently large even $d$, each integer
$t\ge-\sqrt{d/C}$ occurs as the trace of at least $\exp(c_C\sqrt d)$
distinct Salem numbers $\alpha\asymp_C\sqrt d+\max(t,0)$ of degree $d$.
Thus the least degree for trace at most $-T$ is at most
$(C_*+o(1))T^2$ as $T\to\infty$, also for exact trace $-T$ when
$T$ is integral.

For every $\eta>0$ and all sufficiently large integers $T$, exact trace
$-T$ is possible with $\alpha\le(1/2+\eta)\log_2 T$ at every even
$d\ge\exp(C_\eta\log T\log\log T)$. Without a degree target one can
attain $\alpha=\tfrac12\log_2 T+\tfrac14\log_2\log_2 T+O(1)$.
\end{theorem}

\begin{proof}
Take an even number $h\ge2$ of positive labels $l_i$, with repetitions
allowed and at least one even. Let $\mathcal D$ be the union of their
divisor sets, $U=\sum_{j\in\mathcal D}\mu(j)$, and set
\[
 B=\mathop{\rm lcm}_i(X^{l_i}-1)=\prod_{j\in\mathcal D}\Phi_j(X),
 \qquad P=XB\left(X-X^{-1}-\frac12\sum_i\frac{X^{l_i}+1}{X^{l_i}-1}\right).
\]
The half sum is $h/2+\sum_i(X^{l_i}-1)^{-1}$. Thus $P$ is monic integral,
of degree $2+\deg B$ and root sum $h/2+U$; it is reciprocal since $B$
is anti-reciprocal of even degree. Residues $\zeta/l_i$ at a common pole
$\zeta$ add without cancellation. On the circle the bracket divided by
$i=\sqrt{-1}$ is $2\sin t+\tfrac12\sum_j\cot(l_jt/2)$, going from
$+\infty$ to $-\infty$ across every gap. For $X>1$ the increasing
$X-X^{-1}$ meets the decreasing half sum once, at
$h/2<\alpha=h/2+O(1)$ (bound the sum of reciprocals by
$h/(h/2-1)$ for $h\ge4$, and test 4 for $h=2$). With its inverse this
accounts for the full degree in simple roots. As before only cyclotomic
factors can split off.

\emph{Uniform exclusion of torsion.}
Every torsion root has absolutely bounded order. In fact, let $\zeta$
have order $m$ and be a root, so $m$ divides no label. Put
$H(w)=(w+1)/(w-1)$. Normally take $q=m,\xi=\zeta$; if $m\equiv2\bmod4$
take $q=m/2,\xi=-\zeta$ and use $H(-w)=2H(w^2)-H(w)$ for the odd
labels with $w=\xi^l\ne1$, and $H(-1)=0$ otherwise. In either case
\[
 \sum_{q\nmid j}a_jH(\xi^j)=\pm2(\xi-\xi^{-1}),\qquad a_j\in\mathbb Z,
\]
for every primitive $q$th root $\xi$ by conjugation.
For large $q\not\equiv2\bmod4$ there is a primitive odd nonreal character
$\chi$ modulo $q$. On an odd prime power of totient at least six the
first two powers of a generating character give both parities, primitive
and nonreal; on $2^a$, $a\ge4$, use order $2^{a-2}$ on $5$ and either
sign on $-1$. Other components admit primitive characters, and without
a large component $q$ is bounded.

Take $\xi=e^{2\pi i/q}$, multiply the equations at $\xi^b$ by $\chi(b)$
and sum over units. Using $H(w)=1+(2/q)\sum_{r=1}^{q-1}rw^r$ for
$w^q=1\ne w$ and cancelling the primitive Gauss sum gives
\[
 \left(q^{-1}\sum_{r=1}^{q-1}r\bar\chi(r)\right)
 \sum_j a_j\bar\chi(j)=\pm2 .
\]
The first factor has modulus $\sqrt q\,|L(1,\chi)|/\pi$ by the sine
series of $x-1/2$ and the Gauss sum formula. This tends uniformly to
infinity: $3+4\cos t+\cos(2t)\ge0$ in the Euler products gives
$\zeta(\sigma)^3|L(\sigma,\chi)|^4|L(\sigma,\chi^2)|\ge1$ for
$\sigma>1$. Both characters are nonprincipal; splitting at $q$ and
partial summation with sums bounded by $q$ give
$|L(\sigma,\chi^2)|\ll\log q$, $|L'(\sigma,\chi)|\ll\log^2q$ on $[1,2]$.
At $\sigma=1+\log^{-12}q$ this gives $|L(\sigma,\chi)|\gg\log^{-37/4}q$,
with loss $O(\log^{-10}q)$ in passing to 1. Every conjugate character
has the same hypotheses. Thus every conjugate of the second factor,
a nonzero algebraic integer, would have modulus below one, impossible.
Fix $A=\operatorname{lcm}(1,\ldots,K)$ with $K\ge2$ bounding $m$.
Including $A$ makes every possible torsion root a pole, hence excludes it.

\emph{Degree and multiplicity.}
Among integers coprime to 210 each sign of $\mu$ has density $\delta$
in the full integers: the squarefree density with these exclusions is
$(6/\pi^2)\prod_{p<11}p/(p+1)=2\delta$, and the signed sum is $o(x)$
by the prime number theorem (convolve $\mu$ with the indicator of
integers supported on $2,3,5,7$, whose reciprocal sum converges).
Choose $\lambda<1$ and $\kappa<\sqrt{2/(\delta(1+11^{-2}))}$ close
enough to the endpoints that $\kappa\delta(\lambda/2-1/11)>C^{-1/2}$.
For $x=\kappa\sqrt d$ choose $\lfloor\lambda\delta x\rfloor$ such
negative-sign labels in $(A,x]$, forming a set $J$. There are
$\exp(\Omega_C(x))$ choices by Stirling. With $A$ included, the initial
pole sum and degree satisfy
\[
 U_0\le-|J|+\delta x/11+o(x),\qquad
 d_0=2+\deg B_0\le\tfrac12\delta(1+11^{-2})x^2+o(x^2).
\]
Indeed proper divisors are at most $x/11$; sum $\varphi(j)\le j$ by
partial summation over both signs with their respective cutoffs.

The even gap $d-d_0\gg_C d$ can be filled by three distinct primes
above $x$ with sum $d-d_0+3$. Vinogradov's asymptotic \cite{dist:V}
gives $\gg n^2/\log^3 n$ ordered triples for large odd $n$, while
repetitions or a term $O_C(\sqrt n)$ cost only $O_C(n^{3/2})$.
These labels add degrees $p-1$ and give $U=U_0-3$. Pad to $h=2(t-U)$
with ones: their number is at least
$2t+\delta(\lambda-2/11)x+o(x)\gg_C x$, and $h=2t+O_C(x)$.
This proves the trace and size claims. Fix one triple per $J$ and keep
a largest class with equal $h$ among $O_C(x)$ possibilities. Equal
$\alpha>2$ would force equal labels: after cancellation the smallest
differing label $l$ outweighs all larger ones, since
$\sum_{j>l}(\alpha^j-1)^{-1}\le((\alpha-1)(\alpha^l-1))^{-1}$.
For a real threshold $T$ use $t=-\lceil T\rceil$ and let $C$ decrease
to $C_*$.

\emph{Encoding a small exterior root.}
For a simplicial complex $\Delta$ on $N$ positions (unused positions
allowed) let $R(\Delta)=\sum_{I\in\Delta}(-1)^{|I|}$, including the
empty set. Give each maximal face a different prime above $A$ and label
each position by the product of primes of faces containing it. Common
poles for a nonempty set of positions have sum zero if their labels
have gcd greater than one, and one otherwise. The first case is exactly
membership in $\Delta$, so inclusion-exclusion gives $U=R(\Delta)$.
Adding $A$ and optionally three fresh prime labels lowers $U$ by one
per label since each meets the previous poles only at one. Round the
label count up to even by a one. With $j=1$ or $4$ added labels,
\[
 h=2\lceil(N+j)/2\rceil,\qquad
 \operatorname{Tr}\alpha=h/2+R(\Delta)-j .
\]
Without degree constraints take $j=1$, all subsets of size below an
odd $k=N/2+O(1)$, and $a$ subsets of size $k$. The values
$R=\binom{N-1}{k-1}-a$ run down to $-\binom{N-1}k$. Stirling therefore
allows $R=-T-h/2+1$ with
$N=\log_2 T+\tfrac12\log_2\log_2 T+O(1)$, giving the claimed size.

To control the degree take $j=4$ and use the dual
$\Delta=\{I:I^c\notin\Gamma\}$. Its maximal faces correspond to minimal
nonfaces, and $R(\Delta)=(-1)^{N+1}R(\Gamma)$. Fix a large even $k$,
an odd $r=k/2+O(1)$ and $B_*=\binom{k-1}r$. We realize all integers of
modulus at most $(B_*^s-1)/(B_*-1)$ as $R(\Gamma)$ on $N=1+(k+3)s$
positions with $O_k(s)$ minimal nonfaces. Start with a simplex on one
marked vertex, with sum $S=0$ and sum after deleting the mark equal to
one. At each step add a $k$-set $W$ with $w\in W$, two vertices $a,b$
and a new mark $z$. Combine every old face with the following local faces:

\begin{itemize}
\item Without $z$, use the union of the simplex on $W$ and the boundary
of the triangle $w,a,b$. Its sum is one, entirely accounted for by the
edge $ab$, which requires omission of the old mark.
\item With $z$, adjoin it to every subset of $W$ of size at most $r$,
and to $l$ selected subsets of size $r+1$; these last choices also
require omission of the old mark.
\end{itemize}
These rules are hereditary and introduce only local minimal nonfaces
or ones involving the old mark and local vertices. Deleting $z$ again
gives sum one, and $S$ becomes $B_*S+1-l$ by the alternating binomial
identity. Since $\binom{k}{r+1}\ge B_*-1$, the consecutive digits
$2-B_*,\ldots,1$ give the stated interval by translated radix expansion.

Take $s=\lceil\log T/\log B_*\rceil+3$ and
$R(\Gamma)=(-1)^N(T+h/2-4)$. The resulting
$\alpha\le (k+3)\log_2 T/(2\log_2 B_*)+O_k(1)$ suffices since
$\log_2 B_*=k-O(\log k)$. The first $O_k(s)$ primes above $A$ have
product, including $A$, at most $X=\exp(O_k(\log T\log\log T))$ by the
prime number theorem. All pole orders before padding divide this product,
so the initial degree is at most $X+2$. For $d\ge4X^2$ the same
three-prime argument fills the gap with labels above $X$.
\end{proof}

Taking $d=2n$, the numbers $2+\alpha+\alpha^{-1}$ give as many totally
positive integers of degree $n$ and trace $2n+t$, with one conjugate
above four and all others in $(0,4)$: precisely inverse pairs coalesce.

\begin{proposition}
Within this label family, even after removing cyclotomic factors,
$\operatorname{Tr}\alpha\le-T$ implies
\[
 d\ge(1-o(1))T^2,\qquad
 \alpha\ge\tfrac12\log_2 T+\tfrac14\log_2\log_2 T-O(1).
\]
If $\alpha=O(\log T)$, then $d\ge\exp(c\log T\log\log T)$.
\end{proposition}

\begin{proof}
The simple torsion roots have bounded total degree. For either sign
$\#\{n:\mu(n)=\pm1,\ \varphi(n)\le y\}\sim y/2$. Indeed truncate
$a(n)=n/\varphi(n)$ to primes $\le z$, obtaining $a_z$. Counting
$n\le ya_z(n)$ by divisibility patterns gives limiting count divided
by $y$ equal to
$(2\zeta(2))^{-1}\prod_{p\le z}(1+1/(p^2-1))\to1/2$:
on squarefree integers each fixed prime divides with probability
$1/(p+1)$ independently for finitely many primes, and signs balance
as above. Expanding the positive products and counting multiples gives
$\sum_{n\le L}a(n)^2\ll L$ and $\sum_{n\le L}(a-a_z)(n)\ll L/z$,
since the mean local increments are $O(p^{-2})$. Thus $n>Hy$ with
$n\le ya(n)$ cost $O(y/H)$ by dyadic summation; below $Hy$ discard
$O(Hy/(z\varepsilon))$ exceptions and replace $y$ by $(1+\varepsilon)y$
for the upper estimate. Let $z,H\to\infty$ successively, then
$\varepsilon\to0$. At least $T-O(1)$ negative orders are needed;
their ordered totients are at least $(2-o(1))j$ at position $j$.

For the complex of label subsets with gcd greater than one, including
the empty face, $R=U$ as above. The fractions of subsets that are faces
decrease with size by double counting. Thus $U$ is a convex combination
of partial alternating binomial sums, of modulus at most
$\binom{h-1}{\lfloor(h-1)/2\rfloor}\ll2^h/\sqrt h$. Since
$|U|\ge T-O(1)$ and $\alpha>h/2$, taking logs twice in succession gives
the second bound. Finally $l_i\le\deg B\le d+O(1)$, so each label has
at most $\exp(O(\log d/\log\log d))$ squarefree divisors (a product of
$j$ distinct primes is at least $j!$). Multiplying by $h=O(\log T)$
must cover $T-O(1)$ orders, proving the last assertion.
\end{proof}

\subsection{Integral interlacing at the small end}

The preceding construction makes large negative traces, not small
Salem numbers. For a restriction near one, let $x$ be Salem of degree
$2d$ and let $p$ be the minimal polynomial of $y=x+x^{-1}$. Its roots
are $y$ and $d-1$ points in $(-2,2)$. An interlacer is a monic integral
polynomial of degree $d-1$ with a root strictly between every two
consecutive roots of $p$. We do not require its roots to lie in $[-2,2]$.

\begin{theorem}[Computer-assisted]
If $p$ has an interlacer then $x>1.055$. If moreover $x$ is below
Lehmer's number $1.1762808\ldots$, there is an interlacer $q_0$ with
\[
 (z^{-1}-z)\frac{q_0(z+z^{-1})}{p(z+z^{-1})}=1+O(z^{33}).
\]
\end{theorem}

\begin{proof}
Assume $x$ is below Lehmer's number. By the degree-$44$ exclusion
\cite{dist:MRW} we have $d\ge23$, and $y<Y=2026419/10^6$ by substitution
in Lehmer's trace polynomial $X^5+X^4-5X^3-5X^2+4X+3$.
For an interlacer $q$ write $q/p=\sum_i c_i/(X-x_i)$, where
$x_i=z_i+z_i^{-1}$ run over the roots of $p$. Alternation and monicity
give $c_i>0$, $\sum c_i=1$. On $\mathbb Z[x]$ put
\[
 (v,w)=\sum_i c_i\big(v(z_i)w(z_i^{-1})+v(z_i^{-1})w(z_i)\big).
\]
This lattice has signature $(2d-1,1)$ by the embeddings, with only
the real plane indefinite. Multiplication by $x$ is an isometry $g$.
The pairing is integral: the pairings of powers are weighted moments
of $U_j(z+z^{-1})=z^j+z^{-j}$, integral by expansion of $q/p$ at
infinity since $U_j\in\mathbb Z[X]$.

Among vectors of square two choose $e$ maximizing
$W(v)=c_yv(x)v(x^{-1})$. The vector 1 qualifies with positive value.
For $W(v)>0$ we have $W(v)\le1$, and a power of $g$ makes the real
moduli comparable within a factor $x^2$; all embeddings are then bounded,
leaving finitely many lattice points. The new weights
$c'_i=c_i e(z_i)e(z_i^{-1})$ are strictly positive by irreducibility
and sum to one. They give an integral interlacer $q_0$: reduce
$q(X)e(z)e(z^{-1})$ modulo $p(X)$ with $X=z+z^{-1}$. The residues
give monicity and interlacing. Write $W=W(e)$, $u_j=x^j+x^{-j}$ and
\[
 s_j=(e,g^je)=W u_j+\sum_{x_i\ne y}c'_i U_j(x_i).
\]
Here $s_0=2$, $s_{-j}=s_j$, $s_j\to+\infty$, and geometric summation
gives the series in the theorem as $1+\sum_{j\ge1}s_jz^j$.

\emph{Growth rules.} For $j,k>0$ one has
\begin{align*}
 &0\le s_j\le u_j,\\
 &s_{j+k}\ge\max(s_j,s_k,s_j+s_k-1) &&(s_j,s_k>0),\\
 &s_{j+k}+s_{|j-k|}\ge2s_k+2s_j-3 &&(s_j\ge2).
\end{align*}
Reflection in a square-two vector $v$ sends $w$ to $w-(w,v)v$.
If $s_j<0$, reflection of $e$ in $g^je$ increases both real moduli;
the upper bound follows from the weights. For $s_j,s_k>0$ and
$s_{j+k}=0$, reflecting in the orthogonal pair $g^je,g^{-k}e$ multiplies
$W$ by
\[
 (s_jx^j+s_kx^{-k}-1)(s_jx^{-j}+s_kx^k-1)
 \ge3-u_j-u_k+u_{j+k}>1
\]
by the hyperbolic addition formula. Thus $s_{j+k}\ge1$. If $s_k=1$
and $a=s_j-s_{j+k}>0$, reflecting $g^je$ in $e-g^{-k}e$ multiplies
$W$ by $1+a(u_{j+k}-u_j)-a^2(u_k-2)>1$, since
$a\le u_j-1<x^j<(u_{j+k}-u_j)/(u_k-2)$. Both increases are impossible.
For $s_j\ge2$, $v_j=e-g^je$ has square $4-2s_j\le0$. All such vectors
and their translates are in the same causal cone by their real signs.
Strict reverse Cauchy--Schwarz and integrality give
$(v_j,g^k v_j)\le3-2s_j$ and, if $s_k\ge2$,
$(v_j,g^{-k}v_k)\le-1$. Indeed the absolute ratios of their two real
coordinates relative to that of $e$ are $x^j,x^{j+2k},x^{-k}$,
respectively, so equality by proportionality is excluded. Expansion
gives the remaining rules.

\emph{Finite exclusion.} We give the test underlying the accompanying
calculation. Set $K=32$, $L=2K+4=68$. Suppose the first positive index
$m$ is at most $K$. Then $s_j\ge b_j=\mathbf1_{m\mid j}$ for $j>0$
and there is a first departure $s_n>b_n$. For any extension at $n\ge2$
use the four weights $1,X+2,Y-X,(X+2)(Y-X)$, clearing denominators.
Write $F(z+z^{-1})=\sum_{h=-r}^r f_hz^h$. Skip $2r>n$; otherwise put
\[
 k=\min\!\left(K,\left\lfloor\frac{n-2r}{2}\right\rfloor\right),
 \qquad a=\frac{n-r}{2}-k,\qquad
 A_{ij}=\sum_{h=-r}^r f_h
 \left(s_{|i-j+h|}+s_{n-r-2k+i+j+h}\right),\quad 0\le i,j\le k .
\]
This is the Gram matrix of $U_{a+i}$ with weights $c'_lF(x_l)$:
use positive real powers at $x$ and arguments in $(0,\pi)$ on the
circle, then apply the cosine product formula and $f_h=f_{-h}$.
The least second index is $n-2r-2k\ge0$ and only the last diagonal
entry contains $s_n$, with coefficient $f_r$. For $n\le44$ the matrix
is positive definite: the functions are polynomials of distinct degrees
at most 22 or $\sqrt{X+2}$ times such polynomials, evaluated at $d\ge23$
points. Otherwise use only semidefiniteness.

For reproducibility the search sets $s_n=0$ provisionally and writes
the resulting matrix as $\left(\begin{smallmatrix}E&b\\b^t&c\end{smallmatrix}\right)$.
With $M=\max|f_h|$, round $-10^{10}(E+10^{-12}MI)^{-1}b$ to integers
and append $10^{10}$ (use the last unit vector for an empty block or
failed solve). If the least eigenvalue of $E$ is below $10^{-6}M$, also
try a unit eigenvector scaled by $10^{10}$, rounded and extended by zero.
For each resulting nonzero vector $v$, retain only integers satisfying
\[
 v^t A(0)v+f_r v_k^2s_n\ge\mathbf1_{n\le44}.
\]
Both signs of $f_r$ occur. Only these integer evaluations and the growth
rules prune; numerical linear algebra merely suggests witnesses.

Start with $s_0=2$, $s_1\in\{0,1,2\}$, enforcing all growth lower
bounds for each new term. Discard branches without a positive index
through 32 and, after 68, those still equal to $b_j$ throughout.
The counts at lengths indexed by $97,98,99,100$ are $6,3,1,0$.
For a first departure $n>68$ the matrices use only the first $K+2$
indices and the last $L$ predecessors. These are known from $m$ and
$n\bmod m$, so test $s_n\ge b_n+1$ with semidefiniteness alone.
At offsets $1\le i\le\min(2m+11,L)$ impose
$s_{n+i}\ge s_{n+i-m}$, also $s_{n+i}\ge s_n$ if $m\mid i$, and
$s_{n+i}\ge2b_i+2s_n-3-b_{n-i}$ if $s_n\ge2$. All
$\sum_{m=1}^{32}m=528$ classes terminate empty. This proves
$s_1=\cdots=s_{32}=0$ for every maximizing $e$, without a bound on $n$.

\emph{Rectangular correlations.} Suppose $1<x\le1.055$. Now put
$m=33$, $l=13$, and let $u=(x^i)_{|i|\le16}$, $v=(x^j)_{|j|\le6}$,
with tildes denoting reversal. Write $D=\|u\|^2-m$, $E=\|v\|^2-l$.
The circle projections of $m$ consecutive translates have Gram matrix
$G_m=2I-W(u\tilde u^t+\tilde u u^t)$ with eigenvalues $2+WD$,
$2$ repeated $m-2$ times, and $2-W(2m+D)$, by taking the sum and
difference of the two vectors. Hence $W\le1/m$. Similarly obtain $G_l$.

Choose $n$ so $a=Wx^n\in[0.32,0.32\cdot1.055]$, put $b=W^2/a$ and
write $S=(s_{n+i+j})=A+R$, $A=auv^t+b\tilde u\tilde v^t$. The circle
cross Gram matrix for indices $-i,n+j$ factors as
$R=G_m^{1/2}C G_l^{1/2}$ with $C$ a contraction by polar decomposition.
Therefore
\[
 \|R\|_{\rm op}\le K_0=\sqrt{(2+D/m)(2+E/m)},\qquad
 \|R\|_F^2\le4l+2W(D-2l)+W^2DE\le4l .
\]
For the middle bound pair the $l$ largest eigenvalues in order:
the squared entries of $C$ in eigenbases have row and column sums at
most one, so rearrangement applies. The last inequality uses
$2(D-2l)+DE/m<0$, checked below.

Summing $S_{ij}(S_{ij}-1)\ge0$ gives
$4l\ge\sum A_{ij}(1-A_{ij})-K_0\|\mathbf1-2A\|_*$, where
$\mathbf1$ is the all-ones matrix and the star denotes nuclear norm.
Let $P,Q$ be the means of $u,v$ and $P_2,Q_2$ their second moments.
Put $M=PQ$, $Z=P_2Q_2$, $V=\sqrt{(P_2-P^2)(Q_2-Q^2)}$ and
$B=1/(0.32m^2)\ge b$. Dividing by $l$ yields
\[
 4\ge m(aM-a^2 Z)-K_0\sqrt{m/l}
       \left(\sqrt{1-4aM+4a^2 Z+4aV}+2B\sqrt Z\right).
\]
Indeed the omitted term $mb(M-2a-bZ)$ is nonnegative. For
$\mathbf1-2auv^t$ the product of the two singular values is $2amlV$
by the two Gram determinants; add twice this product to the squared
Frobenius norm and use the triangle inequality for the $b$ term.
The right side is concave in $a$ by the norm formula. At both endpoints
its lower bound exceeds $4.0486$: on each of the 550 intervals of length
$10^{-4}$ from 1 to $1.055$, take means at the left and second moments
at the right (pair opposite powers). This bounds $M$ below and
$Z,V,K_0,D,E$ above, also verifying $M-2(0.32)(1.055)-BZ\ge0$ and
the preceding sign test. Use rational arithmetic, rounding each square
root in a loss upwards to the next multiple of $10^{-10}$ by integer
square root. This contradiction proves the bound.
\end{proof}

The hypothesis is substantive: the reflection argument needs integral
pairings as well as positive weights. It does not give an interlacer for
an arbitrary Salem trace.

\subsection{Power phases determine the trace field}

There is a way to detect the trace field without first choosing any
algebraic weights. Keep $x,y$ as above, write $T$ for the minimal
polynomial of $x$, $\eta_j,\bar\eta_j$ for its circle pairs and
$e(t)=\exp(2\pi it)$. For a two-sided sequence put
\[
 \|f\|_{\mathcal B}=\sup_{b\ne0}
 \frac{|\sum b_nf(n)|}{\sup_{|z|=1}|\sum b_nz^n|},
 \qquad f_c(n)=e(c(x^n+x^{-n})),
\]
using finitely supported coefficients. By density and the representation
theorem this norm is finite exactly for $f(n)=\int z^n\,d\mu(z)$ with
a finite complex measure on the circle, and then equals its total variation.

\begin{theorem}
For real $c$, $\|f_c\|_{\mathcal B}<\infty$ exactly when
$c\in\mathbb Q(y)$. The measure is then purely atomic. If its norm is
at most $B$, the images $c_j$ under $y\mapsto\eta_j+\bar\eta_j$ satisfy
$\sum_j|c_j|\ll_B1$ independently of the degree.
\end{theorem}

\begin{proof}
Write $S$ for shift and $T(z)=\sum t_jz^j$. First consider any
circle-valued Fourier--Stieltjes sequence $g$ satisfying
$\prod_j g(n+j)^{t_j}=1$, as $f_c$ does. Projection onto the atomic
part commutes with convolution, conjugate reflection and modulation,
since a convolution with an atomless factor has no atoms. Applying it
to $g\bar g=1$ and to the recurrence shows that the atomic sequence
$g_0$ is unimodular and obeys the recurrence. So does
$g\bar g_0=1+\int z^n\,d\nu$ with $\nu$ atomless.

Suppose $\nu\ne0$. On $L^2(|\nu|)$ let $U$ multiply by $z$,
$\ell(v)=\int v\,d\nu$, and let $D$ be the weak closure of the orbit
of 1 under all powers of $U$. It is compact metrizable in the weak
topology by separability and boundedness. For $v\in D$ the sequence
$g_v(n)=1+\ell(U^nv)$ is unimodular and obeys the recurrence by passage
to limits. The symmetric mean square of $g_v-1$ vanishes: integrate the
normalized geometric sum against $v\nu$ and its conjugate, using zero
diagonal mass.

Every nonzero $v\in D$ has $|\ell(U^nv)|>\delta$ somewhere for a common
$\delta>0$. Otherwise, for $\delta$ small, the branch $g_v=e(h)$ near
one has $\|h\|_\infty<1/(2\sum|t_j|)$, so the integral sequence $T(S)h$
vanishes. A bounded two-sided solution is a sum of circle modes since
$T$ has simple roots. Its mean square vanishes by the Lipschitz bound
for the argument, so $h=0$ and $v=0$ by Fourier uniqueness.
Minimize the Hilbert norm on $D\cap\{|\ell(v)|\ge\delta\}$ by weak
lower semicontinuity. This set is nonempty by the excursion property.
Shifting shows that a minimizer $v$ has least norm among all nonzero
members of $D$. Thus every nonzero weak limit of shifts of $v$ has
the same norm and convergence to it is strong.

In fact $U^nv\rightharpoonup0$ as $|n|\to\infty$. Otherwise a nonzero
strong cluster point gives arbitrarily large positive returns close
to $v$ by differencing times. In the norm orbit closure $Y$ every
positive semiorbit is then dense: this holds from each translate of
$v$ by the returns, and extends by isometry. The relative closed ball
$E$ about $v$ of radius $\|v\|/2$ is compact, since weak subsequential
limits there cannot be zero and hence are strong limits. A finite
subcover of $E$ by $U^{-j}\operatorname{int}_Y E$, $j\ge1$, gives
bounded gaps between visits to $E$. Thus $Y$ is covered by finitely
many translates of $E$, impossible since zero is a weak subsequential
limit by the same mean-square argument for a countable dense set of
test vectors, while norms are constant and positive.

Now $g_v=e(h)$ with principal argument in turns tending to zero at both
ends. The integer sequence $w=T(S)h$ has finite support. On the two
tails the homogeneous recurrence and decay to zero force exponential
decay, so $\sum w(n)z^{-n}=T(z)\sum h(n)z^{-n}$ on the circle.
A circle root and irreducibility give divisibility by $T$ over
$\mathbb Z[z^{\pm1}]$. Hence $w=T(S)k$ for a finitely supported integral
$k$; the homogeneous solution $h-k$ vanishes at both ends and is zero.
This contradicts the excursion. Thus $g=g_0$.

An absolutely convergent character sum $f_c$ admits arbitrarily accurate
uniform almost periods $k>0$ by simultaneous approximation on finite
partial sums. As above write $f_c(n+k)/f_c(n)=e(h(n))$ with $h$ small
and $T(S)h=0$. The integral solution
\[
 c(x^k-1)x^n+c(x^{-k}-1)x^{-n}-h(n)
\]
has Galois-equivariant mode coefficients by solving the Vandermonde
system on $\deg T$ consecutive terms. Since $h$ is bounded, the first
coefficient is in $\mathbb Q(x)$ and inversion takes it to the second.
Hence $c$ belongs to the fixed field $\mathbb Q(y)$.

Conversely for such $c$ the sequence
$A_n=\operatorname{Tr}_{\mathbb Q(x)/\mathbb Q}(cx^n)$ is periodic
modulo one: clear a common denominator and use the invertible integral
recurrence modulo that denominator. Thus
\[
 f_c(n)=e(A_n)\prod_j e(-c_j(\eta_j^n+\bar\eta_j^n)),\qquad
 \|f_c\|_{\mathcal B}=\|e(A_\bullet)\|_{\mathcal B}\prod_j V(c_j),
\]
where $V(u)$ is the absolute Fourier sum of $e(-2u\cos t)$. The
exponential series gives $V(u)\le e^{4\pi|u|}$, and independence modulo
torsion prevents collisions with each other or the periodic frequencies.
Parseval gives $V(u)>1$ for $u\ne0$ since the function is not a character;
at zero $V(u)=1+4\pi|u|+O(u^2)$. For $|u|\ge1$ every coefficient is
$O(|u|^{-1/3})$: discard $|\cos t|\le |u|^{-1/3}$, then the second
derivative of the phase with its linear Fourier term has fixed sign
on each remaining interval and size $\gg|u|^{2/3}$. Discard also where
the first derivative is smaller in modulus than $|u|^{1/3}$, of length
$O(|u|^{-1/3})$, and integrate by parts on the rest. Parseval now gives
$V(u)\gg|u|^{1/3}$. Thus $V(u)\le B$ restricts $u$ to a compact interval
on which continuity and the expansion give $\log V(u)\gg_B|u|$.
Taking logarithms proves the assertion.
\end{proof}

\subsection{Positive kernels and expansive polynomials}

For the local density question \cite[pp.~775--777]{dist:GV}, let $a(x)$
be the least $q=|P(0)|$ for a monic integral polynomial $P$ with every
root strictly outside the unit disk and
$xP(x)=\operatorname{sgn}(P(0))P^*(x)$, $P^*(z)=z^{\deg P}P(1/z)$.
The following test allows the data to change at every truncation.

\begin{theorem}
For real $x>1$ let $b(x)$ be the infimum of $B$ such that for every
$N\ge0$ there exist $1\le c\le B$ and integers $u_0,\ldots,u_N$ with
\[
 u_0\le B,\qquad [u_{|i-j|}-cx^{|i-j|}]_{0\le i,j\le N}\succeq0 .
\]
Finite $b$ characterizes Pisot and Salem numbers, and its sublevel
sets are relatively closed in $(1,\infty)$. For Salem $1<x\le X$,
\[
 b(x)\le8a(x)+2X,\qquad a(x)\ll_X b(x),\qquad
 a(x)\ge\frac1{8\pi}\log\frac1{\log x}-O(1)
\]
with an absolute last constant.
\end{theorem}

\begin{proof}
For any feasible bound, two-by-two minors give $|u_n-cx^n|\le B$.
Compactness in $c$ and diagonal selection give one infinite sequence
and
\[
 u_n=cx^n+\int \xi^n\,d\rho(\xi)\quad(n\ge0),\qquad
 \rho\ge0,\quad\rho(\mathbb T)\le B,
\]
where $\mathbb T$ is the unit circle. Indeed take a weak limit of the
nonnegative Haar densities
$(N+1)^{-1}\sum_{i,j=0}^N(u_{|i-j|}-cx^{|i-j|})z^{i-j}$.
Since $c\le u_0$, feasible bounds round down to integers. At fixed $N$
on compact intervals only finitely many integer lists occur, so
compactness in $c$ gives closedness, preserved by intersection over $N$.

The integral power series $R=\sum_{n\ge0}u_nz^n=c/(1-xz)+H(z)$ is
rational by Cantor's theorem \cite{dist:Can}: it is a quotient of bounded
analytic functions on the disk, since
$H=\int(1-\xi z)^{-1}\,d\rho$ has nonnegative real part and both
$1/(1+H)$ and $H/(1+H)$ are bounded. Write $R=A/D$ in lowest terms
over $\mathbb Q$ (solve the rational recurrence equations), with $D$
primitive integral. If a prime divides $D(0)$ then $D$ has a root of
$p$-adic modulus below one: otherwise factoring out $D(0)$ leaves a
product of $1-z/\alpha$ with integral local coefficients, contrary to
primitivity. Evaluating $DR=A$ there contradicts coprimality. Thus
$D(0)=\pm1$ and $A$ is integral. The reversal of $D$ is monic up to sign
with sole exterior root $x$, simple. Hence $x$ is Pisot or Salem
(a circle conjugate forces reciprocity). Conversely traces of $x^n$
give feasible data with $c=1$ and $B=\deg x$ for both types: each
remaining conjugate contributes a point mass or the Poisson measure
at that point.

\emph{From a kernel to a polynomial.}
For Salem $x$, $D$ consists up to sign of $T$ and cyclotomic factors
by Kronecker. Every circle pole is simple with coefficient
$\rho(\{\xi\})$ at $(1-\xi z)^{-1}$, by multiplying by $1-r$ at
$z=r/\xi$ and using dominated convergence. Inverse circle coefficients
agree by reality; transporting a circle pair of $T$ to the real pair
shows that both real coefficients equal $c$. Discard the polynomial
part. The resulting moments
\[
 v_n=c(x^n+x^{-n})+\sum_{|\xi|=1}b_\xi\xi^n,\qquad
 b_\xi=b_{\bar\xi}>0,\quad\sum b_\xi\le B
\]
are integral for all $n\in\mathbb Z$ by backward recurrence from the
unchanged tail, since both end coefficients of $D$ are units.

Take the first $k\ge1$ with $c(x^k+x^{-k}-2)>2B+1$, of size $O_X(B)$
on the left by minimality. Multiply the weights at every base $\xi$
by $2-\xi^k-\xi^{-k}$ and discard zeros. The new symmetric weights
$r_\xi$ are negative at the real pair, positive on the remaining
circle bases, absent at one, of total $<-1$ and variation $O_X(B)$.
Their moments $2v_n-v_{n+k}-v_{n-k}$ are integral. Form
\[
 R_0(z)=\sum_\xi\frac{(1-\xi)r_\xi}{z-\xi}=\frac{J(z)}{D_1(z)},
 \qquad D_1(z)=\prod_\xi(z-\xi).
\]
Whole Galois orbits remain, so $D_1$ is integral and reciprocal; the
expansion at infinity gives integrality of $J$. Inverse pairing gives
$R_0(1/z)=zR_0(z)$, $R_0(1)<-1$ and
$0<R_0(0)=\sum(1-\xi^{-1})r_\xi\ll_X B$. Thus $J$ is reciprocal of
degree $\deg D_1-1$, and $P=D_1+J$ satisfies
$zP-P^*=(z-1)D_1$ and $1<P(0)\ll_X B$.
For $D_1+tJ$ each circle root initially moves outward with radial
velocity $(1-\Re\xi)r_\xi>0$, leaving one interior root. A crossing
requires $R_0(z)=-1/t$, hence $z=1$ by symmetry and reality.
At $t_*=-1/R_0(1)\in(0,1)$ this root exits simply:
$R_0'(1)=-R_0(1)/2$ gives $z'(t_*)=2/t_*>0$. This proves expansivity.

\emph{From a polynomial to a kernel.}
Choose a minimizing $P$, put $s=\operatorname{sgn}P(0)$ and
$f=sP^*/P$. This finite Blaschke product fixes $1/x,x$ and has
$f(0)=1/q$, $q=a(x)$. Its degree is at least two since $T$ divides
$zP-sP^*$. Conjugate by a real disk automorphism sending $1/x$ to zero.
The resulting product has a factor $z$ and at least one more factor.
At a boundary fixed point the derivative is greater than one (sum of
Poisson kernels including one), and at zero it has modulus below one
by Schwarz's lemma. Thus all fixed points are simple, with just one
inside and one outside. Matching residues gives
\[
 \frac{f(z)+z}{f(z)-z}=\sum_{\xi}d_\xi\frac{\xi+z}{\xi-z},
 \qquad d_\xi=(1-f'(\xi))^{-1},
\]
summed over fixed points: $d_\xi=d_{1/\xi}$ and inversion antisymmetry
kills the constant. The real-pair weight $d_x$ is positive and circle
weights are negative. The even moments $s_n=\sum d_\xi\xi^{-n}$ have
$s_0=1$, $s_1=q$, and for $n\ge1$ are integral as coefficients of
$z^{n-1}$ in $1/(f-z)=P/(sP^*-zP)$. Consequently
\begin{equation}\label{dist:positive}
 s_{n+1}+s_{n-1}-2s_n
 =v_n=b(x^n+x^{-n})+\sum_{|\xi|=1}w_\xi\xi^n,\quad
 2b+\sum w_\xi=2(q-1),
\end{equation}
where $b=d_x(y-2)>0$ and $w_\xi=d_\xi(\xi+\xi^{-1}-2)\ge0$.
If $b\ge1$ take $u=v$, $c=b$. Otherwise choose the least $k\ge0$ with
$c=b(2+x^k+x^{-k})\ge1$ and take $u_n=2v_n+v_{n+k}+v_{n-k}$.
Then $c\le\max(4,X)$ and the circle multipliers lie in $[0,4]$.
In either case $u_0\le8q+2X$ and the remainder after subtracting
$cx^n$ has positive moments in the sense required, using the Poisson
measure at $1/x$ for $cx^{-n}$.

\emph{The price near one.}
Let $t=\log x<1/10$. For $n\ge0$, \eqref{dist:positive} gives
$e(-bx^n)=e(bx^{-n}+\sum w_\xi\xi^n)$. Replacing $x^{-n}$ on the right
by $x^{-|n|}$ extends the sequence to norm at most $\exp(4\pi(q-1))$
by the Poisson measure and the convolution exponential series.
If $b>1/t$, use $q-1\ge b$. Otherwise take the least $N\ge0$ with
$bx^N\ge1/t$, and $L=\lfloor1/t\rfloor$. For $\phi(u)=bx^{N+u}$,
$t\le\phi''\le4t$ on $[0,L]$. Uniformly in $\alpha$,
\[
 \left|\sum_{j=0}^{L-1}e(\phi(j)+\alpha j)\right|\ll t^{-1/2}.
\]
Indeed consecutive phase increments increase in steps between $t$ and
$4t$ over a range at most four. Discard the $O(t^{-1/2})$ within
$\sqrt t$ of an integer; on each remaining run sum by parts with
$1/(e(v)-1)$ at increments $v$, of maximum and total variation
$O(t^{-1/2})$. Testing the norm at $N+j$ with coefficients $e(\phi(j))$
gives $\exp(4\pi(q-1))\gg L\sqrt t\gg t^{-1/2}$. Taking logarithms
proves the last bound, trivially extended to $t\ge1/10$.
\end{proof}

Thus uniform boundedness of the expansive index on a bounded Salem
interval is equivalent to a common bound for the finite positive tests.
Neither the phase rigidity nor the kernel construction supplies that
uniform bound, and the numerical gap above assumes an integral interlacer.

%% file: chapters/IX.tex
\section{Relative heights and local contacts}
Let $E/\mathbb Q$ be abelian, possibly infinite, and let $x$ be a nonzero
algebraic number of infinite multiplicative order. Write $h$ for the
absolute logarithmic Weil height. Set
\[
 K=\mathbb Q(x),\quad F=K\cap E,\quad G=\operatorname{Gal}(F/\mathbb Q),\qquad
 R=[E(x):E]=[K:F],\quad H=R h(x).
\]
The degree equality follows by restricting the group fixing $E$ to
the normal closure of $K$ and taking the orbit of $x$. Put
$d=[K:\mathbb Q]$, $s=[F:\mathbb Q]$, $m=d h(x)=sH$ and
$r=[\mathbb Q^{\mathrm{ab}}(x):\mathbb Q^{\mathrm{ab}}]$. Thus $r\mid R$. Unless specified otherwise,
the asymptotic notation is
\[
 D=\log R,\qquad L=\log D,\qquad T=D/L,\qquad
 \Psi(u)=\frac{\log\log(5u)}{\log(2u)}\quad(u\ge1).
\]
All logarithms are natural; $\Psi(R)\sim T^{-1}$ as $R\to\infty$.

We use a relative determinant as in the approach of Amoroso and
Delsinne and of Rovera \cite{ht:AD,ht:R}. Two features will matter: several
primes can contribute to the same pair of conjugate sets, and a
whole subgroup of translates costs only one logarithmic diagonal
term after averaging. For any abelian base $E$, Theorem~\ref{ht:ranks}
gives $R h(x)\gg_\Sigma\Psi(R)^3$ if the Sylow ranks of the finite
group $G=\operatorname{Gal}((\mathbb Q(x)\cap E)/\mathbb Q)$ are at
most eleven outside a fixed set $\Sigma$ with
$\sum_{\ell\in\Sigma}1/\ell<\infty$. No such bound on the whole
base is needed. Without a rank restriction the $3+\varepsilon$
estimate uses the prime-predecessor hypothesis of
Corollary~\ref{ht:twoversions}. Finally we examine what approaching
the absolute constant $9/4$ would force on short polynomial multiples.

\subsection{The determinant and the squared contact test}
Take a finite Galois field containing all the points under
consideration. Use $|p|_v=p^{-1}$ and local weights $n_v$ equal to
the local degree divided by the global degree. At a finite place put
\[
 \lambda_v(z,w)=\log\frac{\max(1,|z|_v)\max(1,|w|_v)}{|z-w|_v}\ge0,
 \qquad
 C(U,V)=\frac1R\sum_{v\text{ finite}} n_v
       \sum_{z\in U,\ w\in V}\lambda_v(z,w).
\]
Use disjoint sets $A_i$, each of at most $R$ points of height
$b_i h(x)$. For positive integer weights $a_i$ write
$S=\sum a_i$, $Z=\sum b_i a_i$ and $V=\sum a_i^2$. Then
\begin{equation}\label{ht:det}
 2\sum_{i<j}a_i a_j C(A_i,A_j)\le V\log(RS)+2HSZ .
\end{equation}
Indeed, on the monomials of degrees $0$ through $N-1$, where
$N=\sum a_i|A_i|$, use divided derivatives of orders $0\le j<a_i$
at each node $z\in A_i$. The confluent Vandermonde determinant is,
up to sign, the product of differences over unordered pairs of nodes
with exponents the products of their multiplicities. This follows by
taking divided differences before coalescing nodes. At infinity an
order-$j$ row has norm at most $N^{j+1/2}\max(1,|z|_v)^{N-1}$.
In twice the logarithm, the coefficients of $\log N$ sum to $a_i^2$
per node. At finite places a node contributes
$2a_i(N-a_i)\log^+|z|_v$ before subtracting the contacts.
Apply Hadamard's inequality and the product formula, discard
within-set contacts and divide by $R$, using $N\le RS$.

\begin{proposition}\label{ht:criterion}
Use a set $A$ of height $h(x)$ as centre and finitely many disjoint leaves $A_i$ of heights
$b_i h(x)$ with $b_i\ge1$. Suppose $0\le c_i\le C(A,A_i)$,
$W=\sum c_i^2>0$. Put $u_i=c_i/\sqrt W$, $P=1+\sum u_i$,
$Q=1+\sum b_i u_i$. If the number of leaves is polynomial in $D$, then
\[
 (1-D^{-3})\sqrt W\le D+O(\log D)+ H P Q .
\]
In particular $\sqrt W\ge(1+\varepsilon)D$ and $P Q\ll DT^3$
for fixed $\varepsilon>0$ imply $H\gg T^{-3}$.
\end{proposition}
\begin{proof}
Use central weight one and weights $u_i$. To justify real weights
multiply by $\lceil D^3(1+n)\rceil$, where $n$ is the number of leaves,
round down and divide \eqref{ht:det} by the square of that multiplier.
Then $V\le2$, $\log(RS_{\rm integer})=D+O(\log D)$, and
the normalized left side is at least $2(1-D^{-3})\sqrt W$ by
Cauchy--Schwarz. Rounding down does not increase $P$ or $Q$.
\end{proof}

In particular, with $n$ leaves and $1\le b_i\le Y$ one has
$P Q\le Y(1+\sqrt n)^2$. Whenever $W\ge 2D^2$ this gives
\begin{equation}\label{ht:leaves}
 H\gg D/(Yn).
\end{equation}

\subsection{Local comparison and the power map}
Let $A$ consist of the $R$ conjugates of $x$ over $F$. The
coefficients of their monic polynomial generate $F$, since over any
smaller field in $F$ the degree of $x$ is larger. Thus the sets
$gA$, $g\in G$, are distinct, and disjoint as orbits over the
normal field $F$. Write $I_p\subseteq G$ for inertia at $p$ and
$e_p=|I_p|$. A coefficient comparison of depth $u$ means that
each difference has valuation at least $u$, normalized by $v_p(p)=1$.
At $v\mid p$ a binary form with these roots is normalized to have
maximum coefficient norm one. The product of primitive linear factors
has this norm by the Gauss lemma. If two normalized forms of degree $R$
are congruent up to a unit to valuation at least $u$ (at the given place),
the sum of contacts between their two lists is at least $Ru\log p$.
Evaluate the second form at each primitive root vector of the first.
If the congruence holds at all $v\mid p$, this gives $u\log p$ in
$C(A_i,A_j)$.

Let $[p]A$ denote the list of $p$th powers with multiplicities. On
binary forms use the homogeneous coefficient operation induced by
raising both coordinates of each root to the $p$th power. More
explicitly, for a binary form $f$ take $\prod_{\zeta^p=1}f(\zeta X,Y)$ for odd $p$ and
replace $X^p,Y^p$ by $X,Y$. This is an integral polynomial operation
homogeneous of degree $p$ on coefficients. The product is invariant
under $X\mapsto\zeta X$ for a primitive $p$th root $\zeta$, and its coefficients are rational algebraic
integers in the universal coefficient ring. Reduction at $1-\zeta$
shows that each output coefficient is the $p$th power of the
corresponding input coefficient modulo $p$. This congruence is in
$\mathbb Z[\mathrm{coefficients}]$ since $(1-\zeta)\cap\mathbb Z=p\mathbb Z$.
Consequently normalization is preserved, including at a pole.
For $p=2$ the same congruence holds after adjusting the overall
sign of the product.

If $p$ is odd, $p\nmid R$ and $\mu_p\not\subset K$, powering by $p$
is injective on all absolute conjugates. Indeed,
$\mathbb Q^{\mathrm{ab}}(x)/\mathbb Q^{\mathrm{ab}}(x^p)$ has degree dividing both $p$ and $r$, as the
base contains $\mu_p$. Hence $K/\mathbb Q(x^p)$ is a subextension of the
abelian extension $\mathbb Q^{\mathrm{ab}}(x^p)/\mathbb Q(x^p)$. If nontrivial, an automorphism
sends $x$ to $\zeta_p^i x$ with $p\nmid i$, a contradiction.

Over $\mathbb Q^{\mathrm{ab}}$ one can instead avoid the cyclotomic exclusion. By
Kronecker--Weber the full inertia factor at $p$ is
$\mathcal I_p=\mathbb Z_p^\times$ in $\operatorname{Gal}(\mathbb Q^{\mathrm{ab}}/\mathbb Q)=\prod_p\mathcal I_p$.
For $E=\mathbb Q^{\mathrm{ab}}$, multiply $x$ by a root of unity minimizing
$\prod_p e_p$, a positive integer. This changes neither $R$ nor $H$;
use $A,F,G$ for the new representative.
\begin{lemma}\label{ht:rotation}
If $p$ is odd and $p\nmid R$, the $\mathcal I_p$-orbit of $[p]A$ has size $e_p$.
The points of $[p]A$ are all distinct.
\end{lemma}
\begin{proof}
The extension obtained by adjoining $x$ to $\mathbb Q^{\mathrm{ab}}(x^p)$ is Galois
of degree dividing $p$ since the field contains $\mu_p$. Its degree
also divides $R$, hence is one. If $U$ is the stabilizer of $[p]A$
in $\mathcal I_p$, then for each $\sigma\in U$ one has
$\sigma A=\zeta_\sigma A$ with $\zeta_\sigma\in\mu_p$.
Indeed a lift sends one root to a $p$th root of the $p$th power
of another, and $\mu_p$ is fixed by the group over $\mathbb Q^{\mathrm{ab}}$.
The multiplier is unique by injectivity of powering.
Thus $\zeta_{\sigma\tau}=\zeta_\sigma\sigma(\zeta_\tau)$.

The open subgroup $U$ is procyclic. For odd $p$ the finite groups
$(\mathbb Z/p^j\mathbb Z)^\times$ are cyclic, and the same is true of the images
of $U$, with compatible generators by compactness. Take a topological
generator $\gamma$ of $U$, viewed as a $p$-adic unit different from
one. The map $\eta\mapsto\gamma(\eta)/\eta$ on $\mu_{p^\infty}$ is
surjective, being exponentiation by $\gamma-1\ne0$. Choose $\eta$
with value $\zeta_\gamma^{-1}$. Then $\eta A$ is fixed by $\gamma$
and thus by $U$. Every $\mathcal I_\ell$ with $\ell\ne p$ fixes $\eta$.
If $U$ were strictly larger than the stabilizer of $A$ this would
decrease the minimal product. This proves the assertion.
\end{proof}

For a finite selection of odd $p\nmid R$ one can make just the
necessary local corrections, starting from the original $x$.
If the stabilizer enlarges, $\sigma A=\zeta A$ for some
$1\ne\zeta\in\mu_p$. Taking products puts $\zeta^R$ in $F$, hence
$\mu_p\subset F$. The new coefficient field lies in $F(\eta)$,
of $p$-power degree over $F$, so no Sylow rank at $\ell\ne p$
increases. Repeat a correction whenever the powered stabilizer
is still larger. Each step strictly decreases the product of indices.
Every other inertia factor fixes $\eta$, so corrections at different
primes do not interfere.

\subsection{The three comparisons}
By Kronecker--Weber the tame index at an odd prime divides $p-1$.
Use an odd prime for which $[p]A$ has size $R$ and has $e_p$
distinct inertia images, as ensured by either argument above.
\begin{enumerate}
\item If $e_p=1$, choose the inverse arithmetic Frobenius twist
$A_p=\phi_p^{-1}[p]A$ on coefficients in $F$. Since $F/\mathbb Q$ is abelian,
the same Frobenius works at all $v\mid p$. Locally one may divide the
form by a coefficient of largest modulus in $F_v$ before applying the
coefficient operation. The resulting powered form agrees with the
Frobenius transform modulo $p$. Equivalently, apply powering to
$\phi_p^{-1}A$ and compare with $A$. This gives $C(A,A_p)\ge\log p$.
\item If $e_p>1$, all other $e_p-1$ images $\tau A$ under
inertia satisfy $C(A,\tau A)\ge(\log p)/e_p$ from this prime alone.
Indeed the images of every locally integral coefficient agree in
the residue field, and the positive value group starts at $1/e_p$.
The same normalization works because inertia fixes the place.
\item In the tame case all $e_p$ images of $[p]A$ are pairwise
congruent in normalized coefficients modulo $p$. The preceding
congruence for $A$ has depth $1/e_p$, and raising coefficients to
the $p$th power gives depth at least $\min(1,p/e_p)=1$.
If $p\mid e_p$, there are at least $p$ distinct images of $[p]A$
with this pairwise congruence. Indeed put $F$ in a cyclotomic field
of conductor $p^a n$ with $(n,p)=1$ and $a$ minimal. Here $a\ge2$.
The last subgroup of order $p$ acting trivially at level $p^{a-1}n$
acts faithfully on $F$ by minimality. At each place over $p$ its
elements change integral coefficients to depth at least $1/(p-1)$,
as the local integers are generated over the unramified integers by
$\zeta_{p^a}$, whose images differ by multiples of $1-\zeta_p$.
Powering now gives depth at least one.
\end{enumerate}
In each orbit considered here distinct sets are disjoint, since they
are orbits of the normal subgroup fixing $F$. Lists from different
powers of $x$ are disjoint by height. In the second case the same
noncentral list may occur for several primes. Use it only once and
sum the contributions from all those primes in its contact with $A$.

In particular, $l$ powered images from the last comparison give,
with all weights one,
\begin{equation}\label{ht:clique}
 (l-1)\log p\le\log(Rl)+2Hlp .
\end{equation}
For a selection of primes using the first two comparisons, merge
identical leaves and add their local lower bounds before squaring.
Expansion gives the exact squared norm of these lower bounds:
\begin{equation}\label{ht:overlap}
 W_0=\sum_{p\ \mathrm{unram.}}\log^2p+
 \sum_{p,q\ \mathrm{ram.}}
   \frac{\log p\log q}{e_pe_q}\bigl(|I_p\cap I_q|-1\bigr).
\end{equation}

Here and below, log weight means the sum of $\log p$ over the
indicated primes. At $X=cD^2/L$ for fixed $c>0$, primes up to $X$
give $\sum c_i\ll X$ and $\sum b_i c_i\ll X^2$ by the prime number
theorem. Thus $W_0\ge(1+\varepsilon)D^2$ suffices for $H\gg T^{-3}$
by Proposition~\ref{ht:criterion}, since $X^3/D^2\asymp DT^3$.
In particular, $\gg cT^2$ primes in a fixed proportional interval
with $e_p\le M$ suffice for large enough fixed $c$, provided the
count has a constant independent of $c$. Each prime contributes
at least $(\log p)^2/(2M)$ to the diagonal of \eqref{ht:overlap}.

For later use, applying \eqref{ht:det} with weight one to all $gA$
for $g$ in a subgroup $U\subseteq G$ gives
\begin{equation}\label{ht:eq:subineq}
  \sum_p\frac{|U\cap I_p|-1}{e_p}\log p
             \ \le\ \log(R|U|)+2|U|H .
\end{equation}
Indeed each $1\ne\sigma\in U\cap I_p$ gives $|U|$ ordered pairs
$(gA,g\sigma A)$ of contact at least $(\log p)/e_p$ at $p$,
even for wild inertia. Divide by $|U|$.

\section{Prime predecessors and relative degree}
\subsection{Transfer without a rank restriction}
Write $P^+(n)$ for the largest prime factor of $n>1$. For a fixed
$1/2<\theta<1$ consider the estimate
\begin{equation}\label{ht:primes}
 \#\{2<p\le X:\ p\text{ prime},\ P^+(p-1)>p^\theta\}
 \gg_\theta X/\log X
\end{equation}
for all sufficiently large $X$. Constants below may depend on this
estimate whenever it is assumed.

\begin{theorem}\label{ht:main}
Under \eqref{ht:primes},
\begin{equation}\label{ht:rel}
 r h(x)\gg_\theta
 \frac{(\log\log(5r))^{2+1/\theta}}
 {(\log(2r))^{1+2/\theta}} .
\end{equation}
The same bound holds with $R$ in place of $r$ for any abelian base.
\end{theorem}
\begin{proof}
It suffices to treat $E=\mathbb Q^{\mathrm{ab}}$, since $R\ge r$ and the right hand
side is eventually decreasing. Use the minimizing representative
of Lemma~\ref{ht:rotation}. Choose
\[
 X=A_0(D^2/L)^{1/\theta},\qquad B=X^{1-\theta}.
\]
Restrict \eqref{ht:primes} to $cX<p\le X$ for small fixed $c>0$,
using the prime number theorem to bound the loss. Discard the
$O(D)$ divisors of $2R$. The number $n$ left satisfies
$n/B\gg_\theta X^\theta/L=A_0^\theta T^2$ up to a constant,
and $\log p\asymp_\theta L$. For $q=P^+(p-1)$ a tame $e_p$
either is divisible by $q$ or divides $(p-1)/q<B$. The first
case, or any wild prime, gives $l\gg X^\theta$ in
\eqref{ht:clique}, so $H\gg L/X$.

Otherwise at least half the primes are unramified or at least
half have $2\le e_p\le B$. Fix a large constant $C$, then choose
$A_0$ large enough. In the first case use $\lceil CT^2\rceil$
Frobenius leaves of height at most $Xh(x)$. In the second use
$\lceil CBT^2\rceil$ primes, giving at most $O(CB^2T^2)$
unpowered leaves. In either case the diagonal of \eqref{ht:overlap}
is $\gg CD^2$. Since $B^2\le X$, \eqref{ht:leaves} gives
\[
 H\gg \frac D{XT^2}=\frac1{A_0}
       \frac{L^{2+1/\theta}}{D^{1+2/\theta}} .
\]
For bounded $R$ replace $D$ by a sufficiently large fixed upper
bound on $\log R$ in the construction and diagonal estimates.
This also covers bounded degrees in subsequent order-of-magnitude
bounds by taking $\theta=0.677$ below.
\end{proof}

\begin{corollary}\label{ht:twoversions}
Unconditionally one may take $\theta=0.677$ in \eqref{ht:rel}, with
denominator exponent $2677/677$. If \eqref{ht:primes} holds for
fixed thresholds $\theta$ arbitrarily close to one, then for every
fixed $\varepsilon>0$ and every abelian base $E$,
\[
 r h(x)\gg_\varepsilon\Psi(r)^{3+\varepsilon},\qquad
 R h(x)\gg_\varepsilon\Psi(R)^{3+\varepsilon}.
\]
A sufficient distributional hypothesis is the prime-predecessor
law \cite{ht:PD}: the ranked logarithms of the prime factors of $p-1$,
counted with multiplicity and divided by $\log(p-1)$, converge in law
to $\mathrm{PD}(1)$ over the primes.
\end{corollary}
\begin{proof}
For the first assertion see \cite[Lemma 19]{ht:KP}, which records the
positive-proportion consequence of Baker and Harman. For the second,
choose a fixed available $\theta$ with $1+2/\theta<3+\varepsilon$
and absorb the remaining logarithms in Theorem~\ref{ht:main}.
To see that the distributional law suffices, note that the largest
component of $\mathrm{PD}(1)$ has positive
probability of exceeding any fixed $\theta'<1$. Indeed the first
size-biased stick is uniform on $[0,1]$ and the largest is at least
that large. Take $\theta<\theta'<1$ to pass from $p-1$ to $p$.
The prime number theorem gives the required count.
There is no uniformity assertion as $\theta$ tends to one.
\end{proof}

Thus fixed-threshold convergence alone does not give exponent three
by this selection. For comparison, Rovera \cite[Theorem~1.2]{ht:R}
gives an explicit fourth-power bound. The estimates here do not
provide explicit constants.

\subsection{Whole subgroups under a rank hypothesis}
Write $G[j]=\{g\in G:g^j=1\}$ and call
$\dim_{\mathbb F_\ell}G[\ell]$ the Sylow $\ell$-rank. Fix a set
$\Sigma$ of primes with $\sum_{\ell\in\Sigma}1/\ell<\infty$.
Only the ranks of $G$ are needed; a bound for all finite quotients
of $\operatorname{Gal}(E/\mathbb Q)$ is sufficient. For an integer $n$ let $n_\Sigma$
denote its part supported on $\Sigma$.

\begin{lemma}\label{ht:exclude}
Suppose all ranks outside $\Sigma$ are at most a fixed $t$.
For $X=cD^2/L$ with fixed $c>0$, we may discard $p\mid2R$,
primes with $\mu_p\subset K$, and primes with
$e_p\mid p-1$, $e_p\le\sqrt X$, $(e_p)_\Sigma>M$, losing
at most $\epsilon X/\log X$ primes up to $X$, for large $R$.
Here $M$ depends on $\epsilon,\Sigma$ but not on $c$.
If the rank at $2$ has a fixed bound, the cyclotomic exclusion
alone costs $O(1+D)$ primes.
\end{lemma}
\begin{proof}
Choose a finite set $J_0$ of odd primes outside $\Sigma$ with
$\prod_{\ell\in J_0}(1-1/(\ell-1))$ as small as desired. This is possible
by divergence of the sum of prime reciprocals outside $\Sigma$.
Keep only $p$ with some $\ell\in J_0$ dividing $p-1$. The prime number
theorem in fixed progressions bounds the proportion discarded by
the indicated product plus $o(1)$.
Discard divisors of $2R$ and all remaining $p$ with $\mu_p\subset K$.
The latter exclusion costs $O_{J_0,t}(1+D)$ primes. In fact for each
fixed $\ell\in J_0$ the degree-$\ell$ subfields of $\mathbb Q(\mu_p)$ for
distinct such $p$ are independent by the Chinese remainder theorem.
Their compositum is contained in $F'=K\cap\mathbb Q^{\mathrm{ab}}$. The group of $F'$
has a subgroup of order $[F':F]\le R$ with quotient $G$. Its elementary
abelian $\ell$-quotients have dimension at most $t+\log_\ell R$,
by restricting to that subgroup and then passing to $G$.
When the rank at $2$ is bounded, use just $\ell=2$ for all odd $p$.
For the exceptional part, Brun--Titchmarsh bounds the loss to
$\ell\in\Sigma$, $z<\ell\le\sqrt X$, $\ell\mid p-1$ by
\[
 \frac{4X}{\log X}\sum_{\ell\in\Sigma,\ \ell>z}\frac1{\ell-1}.
\]
Take $z$ sufficiently large. For each remaining $\ell\in\Sigma$
up to $z$, exclude $p\equiv1\bmod\ell^{a_\ell}$ with fixed large
$a_\ell$ by the prime number theorem in progressions. Take
$M=\prod_{\ell\in\Sigma,\ \ell\le z}\ell^{a_\ell-1}$.
\end{proof}

\begin{theorem}\label{ht:subgroups}
Under the rank hypothesis of Lemma~\ref{ht:exclude} and \eqref{ht:primes},
\begin{equation}\label{ht:eq:subclaim}
 H\gg_{t,\Sigma,\theta}
 \min\bigl\{ T^{-3},\ (D^2/L)^{1-(t+1)(1-\theta)}\bigr\},
\end{equation}
where the implicit constant also depends on the prime estimate.
In particular, if $(t+1)(1-\theta)<5/2$, we have
\[
 H\gg_{t,\Sigma,\theta}
 \left(\frac{\log\log(5R)}{\log(2R)}\right)^3 .
\]
Thus $\theta=0.677$ from \cite[Lemma~19]{ht:KP} suffices for
$t\le6$. The rank range will be extended below by counting
prime divisors of the inertia indices.
\end{theorem}
\begin{proof}
Take $X=C_0D^2/L$, $B=X^{1-\theta}$ and retain $\gg X/\log X$
primes in a fixed proportional interval as in Theorem~\ref{ht:main},
using Lemma~\ref{ht:exclude} with sufficiently small $\epsilon$.
The count has a constant independent of fixed $C_0$. A wild prime
or $e_p$ divisible by $P^+(p-1)$ gives $H\gg L/X$ by
\eqref{ht:clique}, since $X^\theta L/D\to\infty$. Otherwise
$e_p\le B$ and $b_p=(e_p)_\Sigma\le M$. If at least half
have $e_p=b_p$, the bounded-index consequence of \eqref{ht:overlap}
applies once $C_0$ is large enough.
In the remaining case $\gg X/\log X$ primes have
$j_p=e_p/b_p>1$. Group them by the integer $j=j_p$, and put
$W_j=\sum_{p:\,j_p=j}\log p$, with the sum restricted to this case.
The subgroup
\[
 U_j=G[j]=\{\sigma\in G:\sigma^j=1\}
\]
has size at most $j^t$ by the hypothesis outside $\Sigma$. It contains
the order-$j$ subgroup of each corresponding tame inertia group.
Consequently \eqref{ht:eq:subineq} gives
\[
 \frac{W_j}{2M}\le D+t\log B+2j^t H .
\]
Indeed $(j-1)/e_p\ge1/(2M)$. Summing over the distinct $j\le B$ gives
\[
 X\ll_{t,\Sigma,\theta} B(D+\log B)+H B^{t+1}.
\]
The first term is $o(X)$ because $\theta>1/2$. This gives
$H\gg X/B^{t+1}$ and proves \eqref{ht:eq:subclaim}.
\end{proof}
\paragraph{Why the power $5/2$ occurs.}
The cost of using a complete subgroup is $H|U_j|$ after division by
its size, while the logarithmic diagonal is just $D+\log|U_j|$.
The permissible total size of these subgroups at the target
$H\asymp T^{-3}$ is on the scale $XT^3\asymp X^{5/2}/L^{3/2}$.
The method in fact only needs $\sum_{j:W_j>0}|G[j]|\ll XT^3$
and $B=o(X/D)$ in the last case, with no bound on unused groups.

\section{Leading constants and higher contacts}
\subsection{A common triangular weighting}
For this section only let $D$ be any parameter tending to infinity
with $D\ge\log R$, and put $L=\log D$, $T=D/L$ as before.
Fix $c>0$ and set $X=cD^2/L=cDT$. A selection of primes below $X$
has density $\rho$ on this scale if every fixed subinterval
$(uX,vX]\subseteq(0,X]$ contains
$(\rho(v-u)+o(1))X/\log X$ selected primes.

\begin{lemma}\label{ht:triangle}
Suppose the selection has density $\rho>0$ and there are disjoint
leaves $A_p$ of height $ph(x)$ with
\[
 C(A,A_p)\ge c_p\ge0,\qquad c_p\ll\log p,\qquad
 \sum_{p}(1-p/X)c_p\ge(\rho\lambda-o(1))X/2
\]
for fixed $\lambda>0$. Then
\[
 H T^3\ge 6\lambda^2/c-4/(\rho c^2)-o(1).
\]
For $c=4/(3\rho\lambda^2)$ this reads
$H T^3\ge(9/4)\rho\lambda^4-o(1)$.
\end{lemma}
\begin{proof}
Use weight $k=\rho\lambda cT/2$ at $A$ and $y_p=1-p/X$ on the
leaves. Multiply by $\lceil D^3\rceil$, round down, omit zero weights
and divide \eqref{ht:det} by the square of the multiplier. $\log(RS_{\rm integer})$ is at most $D+O(L)$. In normalized
weights the rounding errors are $O(D^{-3})$ each and are negligible,
including in the contact lower bound since $\sum c_p\ll X$.
As $\log X\sim2L$, the integrals of $1-u$, $u(1-u)$ and $(1-u)^2$
give
\[
 S\sim\frac{\rho c}4T^2,\qquad Z\sim\frac{\rho c^2}{12}DT^3,\qquad
 V\sim\left(\frac{\rho^2\lambda^2 c^2}4+\frac{\rho c}6\right)T^2.
\]
Hence $2HSZ\ge(\rho^2\lambda^2c^2/4-\rho c/6-o(1))DT^2$,
which gives the claim.
\end{proof}
For ordinary Frobenius leaves $\lambda=1$ works: use $c_p=\log p$
and integrate on $[\epsilon,1]$, then let $\epsilon\downarrow0$.
Discarding primes of log weight $o(X)$ costs $o(X/\log X)$ primes
by splitting at $\sqrt X$.

\subsection{The ambient degree}
Here and in the rest of this section take $D=\log d$. The abelian
field $F$ may be any abelian subfield of $K$, by taking $E=F$.
Denote the root discriminant of a number field by $\operatorname{rd}$.
For $s=1$ the following constant is the classical one of
Louboutin \cite{ht:Louboutin}.
\begin{theorem}\label{ht:absbound}
Uniformly along sequences with $d\to\infty$ and $m=o((\log d)^2/\log\log d)$,
\[
 \boxed{\quad m\ge (9/4-o(1))s
             \left(\frac{\log\log d}{\log d}\right)^3 .\quad}
\]
In particular a fixed positive multiple of
$(\log d/\log\log d)^3$ for $s$ suffices for a uniform positive lower bound for $m$.
If $s\gg(\log d/\log\log d)^\eta$ for a fixed $0<\eta<3$ the
logarithmic exponent for that class is at most $3-\eta$.
\end{theorem}
\begin{proof}
Set $X=(4/3)D^2/L$.
The absolute discriminant of the primitive integral minimal polynomial of $x$ is
at most $d^d\exp(2(d-1)m)$ by the ordinary Vandermonde bound
after including the leading coefficient. The field discriminant divides
this integer. To see the latter even for a nonmonic polynomial
$u_0 X^d+u_1 X^{d-1}+\cdots+u_d$, use the integral elements
$1,b_1,\ldots,b_{d-1}$ with $b_j=\sum_{i=0}^{j-1}u_i x^{j-i}$.
At a place where $x$ has a pole use the complementary expression
$b_j=-\sum_{i=j}^d u_i x^{j-i}$ to see integrality. The triangular
basis change gives precisely the polynomial discriminant.
Consequently
\[
 \tfrac12\sum_{p\ {\rm ramified\ in}\ F}\log p
 \le\log\operatorname{rd}(F)\le\log\operatorname{rd}(K)\le D+2m .
\]
The first inequality uses the different exponent at least $e-1$
and the common ramification index $e\ge2$ in the Galois field $F$.
Omit primes ramified in $F$, divisors of $2R$ and odd $p$ with
$\mu_p\subset K$. The latter cost at least
$(1-1/(p-1))\log p$ each in $\log\operatorname{rd}(K)$ by the cyclotomic
discriminant and the tower formula applied at $p$. Thus the total
log weight lost is $O(D+m)=o(X)$. Absolute injectivity gives
Frobenius leaves at all remaining primes. Apply Lemma~\ref{ht:triangle}
with $\rho=\lambda=1$ and multiply by $s$. For the consequences,
it suffices to treat $m\le1$ and use Northcott's theorem at bounded
degree.
\end{proof}

\subsection{Iterated powers at a fixed prime}
For a nontorsion algebraic unit $x$ of degree $d$ fix a rational prime
$p$ and regard all its conjugates $x_i$ as $p$-adic numbers. Let
$\omega_i$ be the unique root of unity of order prime to $p$ reducing
to the residue of $x_i$. Put
\[
 \delta_{p,i}=v_p(x_i-\omega_i),\qquad
 J_p=\frac1d\sum_i\delta_{p,i},\qquad
 J'_p=\frac1d\sum_{\delta_{p,i}>1/(p-1)}\delta_{p,i}.
\]
Here $v_p(p)=1$. No bound on a residue degree or ramification index
is imposed. Write $m=d h(x)$, $D=\log d$, $L=\log D$.

\begin{proposition}
For every integer $N\ge2$,
\[
 2m\,\frac{p^N-1}{p-1}\ge (N-1)J'_p\log p-D-\log N.
\]
At fixed $p$, the hypothesis $J_p\ge D/(L-\log L)$ along a
sequence with $d\to\infty$ implies
$\liminf m\ge(p-1)\log p/(2p^3)$.
More generally $J_p\ge cD/L$ for fixed $c>0$ implies
$m\gg_{p,c}D^{1-1/c}/L$.
\end{proposition}
\begin{proof}
Use the distinct conjugates of $x^{p^j}$ for $0\le j<N$. Different
lists are disjoint by height. A single list can have fewer than $d$
members. Apply \eqref{ht:det} with list bound $d$, all weights one
and height coefficient $m$.
The selected conjugates with
$\delta_{p,i}>1/(p-1)$ stay distinct under all $p$-powers. Indeed
two colliding ones would have the same Teichm\"uller lift, and
their nontrivial $p$-power root of unity quotient would have
distance valuation above $1/(p-1)$ from one, impossible by the
cyclotomic polynomial at one. Take a Frobenius lift $\sigma$ at
$p$ in a local splitting field. For $s<t$ match $x_i^{p^t}$ with
$(\sigma^{t-s}x_i)^{p^s}$ in the other list. They have the same
powered Teichm\"uller lift and each is within depth at least
$\delta_{p,i}$ of it. Thus each pair of lists contributes at least
$J'_p\log p$ to the normalized contact, at every place over $p$.
Summing over pairs and dividing by $N$ gives the finite bound.
Use $J'_p\ge J_p-1/(p-1)$. In the first limit take
$N=\lceil (L-\log L)/\log p\rceil+2$, so $p^N\le p^3 D/L$
and the right-hand side of the finite inequality is at least
$(1-o(1))D\log p/L$. In the second use
$N=\lceil L/(c\log p)\rceil+2$ in the same calculation.
\end{proof}

\subsection{A correction visible modulo the square of a prime}
Continue to assume that $x$ is a nontorsion algebraic unit.
Let $P$ denote the minimal polynomial, and
$P_{[p]}=\prod_i(X-x_i^p)$, counting repetitions.
For odd $p$ put
\[
 u_p=\deg\gcd_{\mathbb F_p[X]}\left(\overline P,\overline{\frac{P_{[p]}-P}{p}}\right) ,
\]
where the gcd is in $\mathbb F_p[X]$. The polynomial quotient
is integral by the Frobenius congruence.
\begin{proposition}
Fix $b\in[0,1)$, $k=4/(3(1+b)^2)$, $X=kD^2/L$ and $w_p=1-p/X$
for $2<p<X$. Suppose along a sequence with $d\to\infty$ that
\[
 \sum_{2<p<X} w_p u_p\log p \ge (b-o(1))\,d X/2.
\]
Then $\liminf m(D/L)^3\ge (9/4)(1+b)^4$.
If also $m=o(D^2/L)$, the same inequality holds with $m/s$ in
place of $m$ for any abelian subfield $F$ as above.
\end{proposition}
\begin{proof}
For the absolute claim it suffices to consider subsequences with
$m\le1$ and take $F=\mathbb Q$. Thus in both cases $m=o(D^2/L)$.
At a simple residue root, Hensel lifting gives the corresponding
$x_i$ in an unramified extension, hence $\delta_{p,i}\ge1$.
There is exactly one $x_j$ whose $p$th power has the same residue as
$x_i$, since Frobenius permutes the simple roots. A Frobenius lift
carries $x_j$ to $x_i$, so $\delta_{p,j}=\delta_{p,i}$ and
$v_p(x_j^p-\omega_i)>\delta_{p,i}$ by the binomial theorem.
Consequently $v_p(P_{[p]}(x_i))=\delta_{p,i}$. If that simple root
is also a root of the reduced quotient, it contributes at least two
to the depth. The nonsimple roots counted with their multiplicities
number at most $2v_p(\operatorname{disc}P)$, since each multiplicity
$m_0\ge2$ contributes at least $m_0-1$ to the degree of the gcd of
$P,P'$ modulo $p$. This degree is the corank of the Sylvester matrix
with the original degree bounds, even if the reduced derivative
drops in degree, by the description of the kernel via coprime
cofactors. The corank is at most the valuation of the determinant
by Smith reduction. Therefore
\[
 d J'_p\ge d+u_p-4v_p(\operatorname{disc}P).
\]
The weighted sum of the discriminant deductions after division by
$d$ is at most $4D+8m=o(X)$ by the Vandermonde bound.
Make the exclusions of Theorem~\ref{ht:absbound} at this new $X$;
their cost in the sum with $1+u_p/d\le2$ is $o(X)$.
At an allowed prime and a place $v\mid p$ choose a Frobenius lift $\phi_v$ in
a common Galois field. Match each member $z$ of the orbit over $F$
with $(\phi_v^{-1}z)^p$ in the twisted leaf. The latter is the
prescribed global leaf because the restriction of $\phi_v$ to $F$
does not depend on $v$, and the matching is injective by the degree
condition. Its contact at $v$ is at least
$v_p(z-\omega(z))\log p$ in the local embedding. Averaging over the
places above $p$ gives $J_p\log p$ for each fixed $z$. Indeed
averaging over the Galois group at a fixed place visits all places
equally often, and the same averaging sends $z$ equally often to
each absolute conjugate.
Consequently $C(A,A_p)\ge J_p\log p$ and we may take
\[
 c_p=\max\{0,1+u_p/d-4v_p(\operatorname{disc}P)/d\}\log p.
\]
The hypothesis and the prime number theorem now give the weighted
lower bound of Lemma~\ref{ht:triangle} with $\rho=1$, $\lambda=1+b$.
\end{proof}
No positive density of nonzero $u_p$ is asserted.

\section{The cubic exponent at fixed ranks}
Return to $D=\log R$, $L=\log D$, $T=D/L$. We use the fixed set
$\Sigma$ of Lemma~\ref{ht:exclude}. An individual bound at each exceptional
prime means a fixed finite bound $t_\ell$ for each $\ell\in\Sigma$,
not necessarily uniform in $\ell$.

\begin{theorem}\label{ht:ranks}
Suppose the Sylow ranks of $G$ outside $\Sigma$ are at most $t$.
For $4\le t\le11$, without any restriction on exceptional ranks,
\[
 H\gg_{\Sigma,t}\Psi(R)^3 .
\]
If in addition there is an individual bound at each exceptional prime,
then, uniformly for these fixed bounds,
\begin{equation}\label{ht:sharpR}
 H\ge(9\rho_t/4-o(1))T^{-3},\qquad
 \rho_t=1-\log(t/4)+\frac{\max\{0,\log(t/8)\}^2}{5}.
\end{equation}
Here $\rho_{11}>0.0086$ and one may replace it by
\[
  \rho'_{11}=1-\log(11/4)
    +\frac15\int_{4/11}^{7/11}\log\big((1-u)11/4\big)\frac{du}{u}.
\]
In particular the leading coefficient is $9/4$ for ranks at most
four off $\Sigma$ with individual bounds on $\Sigma$, with no
hypothesis on $m$. For $12\le t\le14$, even with unrestricted
exceptional ranks, one has
\[
 H\gg_{\Sigma,t}T^{1-44t/125},
\]
giving denominator exponents $3.224$, $3.576$ and $3.928$.
\end{theorem}
For example, the order-of-magnitude cubic bound applies to the
compositum of all abelian extensions of $2$-power degree with a
cyclic extension. The rank at two need not be bounded in this example.

\subsection{Eliminating ramified primes}
\label{ht:reduction}
Put $X=cD^2/L$ for fixed $c>0$. We can work along sequences with
$H=O(T^{-3})$: any failure of a claimed cubic lower bound has a
subsequence of this kind. Restrict to $X/L\le p\le X$ with the full
inertia orbit after powering and with $[p]A$ of size $R$.
Then $e_p<2T$ and inertia is tame. Indeed, otherwise one may take
$2T\le l\le p$ in \eqref{ht:clique}; after division by $l$ the
left side is $(2+o(1))L$ and the right side is at most
$L/2+o(L)$ since $HX=O(L/T)$.

Among these primes the range $T/L^2<e_p<2T$ costs $o(X/\log X)$
primes. Indeed $e_p\mid p-1$. Apply Ford's shifted-prime estimate
and divisor-interval estimate \cite[Theorems~6 and 1(v)]{ht:Ford}
with shift $-1$, $y=T/L^2$, $z=2T$; here $y\le\sqrt X$,
$2y\le z\le y^2$ and $\log(z/y)/\log y\to0$.

For any remaining ramified prime assign it, when possible, to one
prime divisor $\ell\mid e_p$ with $\ell\le T^a$ and
$|G[\ell]|\le C\ell^t$, for fixed $0<a\le1$ and $C$.
The contribution at $p$ to \eqref{ht:eq:subineq} with $U=G[\ell]$
is at least $\ell L^2\log p/(2T)$, because the tame inertia
group is cyclic. Thus, provided $HT^{at}=O(T)$,
\begin{equation}\label{ht:assign}
 \sum_{p\ \mathrm{assigned}}\log p
 \ll_{C,t}\frac{T}{L^2}
  \sum_{\ell\le T^a,\ \ell\ \mathrm{prime}}
     \left(\frac{D}{\ell}+H\ell^{t-1}\right)
 \ll_{C,t}\frac{T}{L^2}(DL+HT^{at})=o(X).
\end{equation}

Call a prime admissible if $p-1$ has no prime factor in
$(T^a,2T]$; when $a=1$ take all primes, since after the Ford
exclusion $e_p\le T/L^2$ anyway. Suppose that in every fixed
subinterval of the $X$-scale the lower proportion of admissible
primes is at least $\rho>0$, independently of fixed $c$.

With individual exceptional bounds, remove $p\mid2R$ and the
cyclotomic collisions as in Lemma~\ref{ht:exclude}, at cost $o(X)$
in log weight. After the preceding reductions, discard at most
$\epsilon X$ more in log weight to impose $(e_p)_\Sigma\le M$.
Every remaining ramified admissible prime can be assigned:
any exceptional $\ell\mid e_p$ belongs to a fixed finite set
and hence admits the required bound with $C=C_\epsilon$.
By \eqref{ht:assign} and then $\epsilon\downarrow0$, the total
ramified log weight among admissible primes is $o(X)$.
Consequently we may extract unramified primes asymptotically
distributed on the $X$-scale with density $\rho$ relative to
the primes. Explicitly, partition $(0,1]$ into $n$ equal intervals
and keep $\lfloor(\rho-1/n)X/(n\log X)\rfloor$ primes per interval
for each sufficiently large fixed $n$, then let $n$ grow sufficiently
slowly with $R$. Riemann sums give the required weighted asymptotics.
Use Lemma~\ref{ht:triangle} with $\lambda=1$ and $c=4/(3\rho)$.

Without individual bounds work in $(X/2,X]$. Choose $\epsilon$
in Lemma~\ref{ht:exclude} so small that its exclusions, applied to the
cyclotomic collisions before the reductions and to the exceptional
part afterwards, leave a positive proportion of admissible primes.
Assign only primes with a nonexceptional divisor of $e_p$ and take
$C=1$ in \eqref{ht:assign}. The remaining positive proportion has
$e_p\le M$. Choosing $c$ sufficiently large in the bounded-index
consequence of \eqref{ht:overlap} gives $H\gg T^{-3}$.

\subsection{Counting admissible primes}
For $4\le t\le11$ use $a=4/t$; for $12\le t\le14$ use
$a=44/125$ and suppose $H\le T^{1-at}$. This ensures both height
conditions above. The resulting cubic bound contradicts that
supposition for large $R$ when $t\ge12$. For $t=4$ the proportion
is one. Otherwise $6a>2$ and $a<1$.
For primes $p$ in any fixed subinterval $(uX,vX]$ of $(0,X]$, with
$0\le u<v\le1$, write $k(p)$ for the number of distinct prime factors
of $p-1$ in $(T^a,2T]$. Averages over the primes in this interval give
\[
  \mathbb E k(p)=\log(1/a)+o(1).
\]
Indeed, up to $T/L^B$ the Bombieri--Vinogradov theorem for sufficiently
large fixed $B$ gives the sum of $1/(\ell-1)$ with error $o(1)$.
Beyond that point Brun--Titchmarsh costs
$O(\sum_{T/L^B<\ell\le 2T}1/\ell)=o(1)$, summing over primes.
These sums are evaluated by Mertens' estimate.
If $a<1/2$, let $B$ be as above and let $q(p)$ count unordered
pairs of distinct prime divisors of $p-1$ exceeding $T^a$ whose
product is at most $T/L^{2B}$. At most five factors larger than
$T^a$ occur, since $6a>2$. Hence
\[
 {\bf1}_{k(p)>0}\le k(p)-\tfrac25 q(p).
\]
For $a\ge1/2$ take $q(p)=0$. Otherwise each modulus occurs only
once, so Bombieri--Vinogradov gives
\[
 \mathbb E q(p)=
 \tfrac12\int_a^{1-a}\log((1-u)/a)\,\frac{du}{u}+o(1).
\]
Indeed, each pair has main term $1/((\ell_1-1)(\ell_2-1))$.
By Mertens' estimate the measure with masses $1/(\ell-1)$
at $\log\ell/\log T$ on $[a,1]$ converges weakly to $du/u$.
In the product measure the diagonal has negligible mass and the
boundary $u+v=1$ has limiting measure zero. This yields the integral.
Restricting to $u,v\le1/2$ gives the simpler lower bound
$\tfrac12\log^2(1/(2a))+o(1)$ for $\mathbb E q(p)$ when $a<1/2$.
These bounds give \eqref{ht:sharpR} and its refinement at eleven.

For $a=44/125$ the lower proportion is at least
\[
 1+\log a+\tfrac15\int_a^{1-a}\log((1-u)/a)\,du/u>1/2000 .
\]
For the integral take the right Riemann sum on $1000$ equal intervals
(the integrand is decreasing). For $\log x$ with $x\ge1$ put
$r=(x-1)/(x+1)$ and use $2\sum_{j=0}^8r^{2j+1}/(2j+1)$ as a lower
bound. For the upper bound on $\log(1/a)$ add
$2r^{19}/(19(1-r^2))$ by the geometric series. The resulting rational
lower bound exceeds $1/2000$ even after rounding the integrand values
down to $12$ decimal places.
The same check gives $\rho'_{11}>0.0254$.
This proves Theorem~\ref{ht:ranks}.

\subsection{A conditional density for every fixed rank}
Under the distributional hypothesis of Corollary~\ref{ht:twoversions},
write $\mathcal F(z)$ for the probability that the largest component
of $\mathrm{PD}(1)$ is at most $z$. For every fixed $t\ge4$, take
$a=4/t$ and $b=2/t$. The same cubic conclusions, with the same
distinction concerning exceptional ranks, hold with
\[
 \rho=\rho^{\mathrm{PD}}_t=
 \mathcal F(b)+\int_{1/2}^1 \mathcal F\!\left(\frac b{1-y}\right)\frac{dy}{y}
 \ \ge -\log(1-b)>0 .
\]
Indeed the law also holds in fixed proportional subintervals by
subtraction. The forbidden log interval tends to $(b,1/2]$. There
are almost surely no components at the endpoints since the individual
sticks in size-biased order have continuous laws. Only boundedly many
components can exceed $b/2$. Hence the density is the probability
that all components are at most $b$ or one is larger than $1/2$ and
all the others are at most $b$. For the latter event, select a component
by size bias and give weight $1/y$ when the selected component $y$
is larger than $1/2$ and the residual condition holds. Conditional on
the ranked components the expected weight is the indicator of the
event, by uniqueness. In the size-biased stick construction of
$\mathrm{PD}(1)$, $y$ is uniform and the remaining components divided
by $1-y$ have the original law independently. This gives the integral.
The lower bound uses just $1-b<y<1$.

\section{Varying ranks and a necessary condition for small height}
Take $E=\mathbb Q^{\mathrm{ab}}$. Use either the minimizing representative of
Lemma~\ref{ht:rotation} or the original coefficient field. In the
second case first select the primes in the window, then make the
local corrections following the lemma. All those primes exceed
$2T$, so ranks at $\ell\le2T$ cannot increase.

\subsection{A sieve for varying exceptional sets}
\begin{theorem}\label{ht:variable}
Define the squarefree integer
\[
 b=\prod_{\substack{\ell\le 2T\\
        \dim_{\mathbb F_\ell}G[\ell]>4}}\ell,\qquad J=b/\varphi(b).
\]
Here $\varphi$ denotes Euler's totient. No hypothesis is made on the
other primes. Fix $0<\delta<1/2$. For large $R$ one has
\begin{equation}\label{ht:eq:variable}
 \boxed{\quad \log b\le D^{1/2-\delta}
  \quad\Longrightarrow\quad
  H\gg_\delta \frac{1}{JT^3}\gg_\delta\frac{L^2}{D^3} .\quad}
\end{equation}
In particular $\log [F:\mathbb Q]\le D^{1/2-\delta}$ suffices for
the last bound, since $b$ divides the degree. Bounded $J$ under
the displayed hypothesis gives the cubic bound.
\end{theorem}
\begin{proof}
Put $X=C_0 J D^2/L$ for a large fixed constant $C_0$.
Mertens' estimate gives $1\le J\ll L$ and $\log X\sim2L$.
There are
\begin{equation}\label{ht:eq:roughcount}
 \gg_\delta\frac{X}{J\log X}
\end{equation}
primes in $(X/2,X]$ with $p\equiv3\bmod 4$ and no odd prime
divisor of $b$ dividing $p-1$.
To see this first sieve just the odd divisors $\ell$ of $b$ up to
$z=D^{1/2-\delta/2}$. The sequence consists of $p-1$ for primes in
this interval congruent to $3\bmod4$, and the sifting density at
$\ell$ is $1/(\ell-1)$ for these selected primes, zero otherwise.
For odd squarefree products $a$ of the selected primes, the condition
$a\mid p-1$ specifies one reduced progression modulo $4a$ together
with $p\equiv3\bmod 4$. The main term for divisibility by $a$ is
$(\operatorname{li}(X)-\operatorname{li}(X/2))/(2\varphi(a))$.
By Bombieri--Vinogradov the total absolute remainder for
$a\le X^{1/2-\delta/4}$ is $O_\delta(X/\log^4X)$.
The dimension-one sieve product condition is uniform over this subset
of primes by Mertens' estimates for the full set of odd primes.
The ratio of log level to $\log z$ tends to
$(1-\delta/2)/(1/2-\delta/2)>2$, so the lower linear sieve
has a strictly positive constant. Its product
$\prod_{\ell\mid b,\,2<\ell\le z}(1-1/(\ell-1))$ is $\gg1/J$
by convergence of $\prod_{\ell>2}(1-1/(\ell-1)^2)$.
For the sieve inputs see \cite{ht:Sieve}.
Finally, the larger divisors $\ell\mid b$ cost by Brun--Titchmarsh at
most
\[
 O\left(\frac{X}{\log X}\frac{\log b}{z\log z}\right)
    =o\left(\frac{X}{J\log X}\right)
\]
since $\ell\le2T\le\sqrt X$ for large $R$. This proves
\eqref{ht:eq:roughcount}, uniformly in $C_0$ for large enough $R$.

Discard divisors of $2R$, costing $O(D)$ primes.
The rotation lemma ensures the full inertia size after powering
for every remaining $p$. We can assume $H\le 1/(JT^3)$.
As in Section~\ref{ht:reduction}, every retained prime is
then tame with $e_p<2T$ since $HX\ll C_0 L/T$.
Write $j_p$ for the part of $e_p$ coprime to $b$.
Then $e_p/j_p\le2$ by the construction of the primes.
For each $2\le j\le 2T$ with $j=j_p$ for some retained $p$,
$|G[j]|\le j^4$. Thus \eqref{ht:eq:subineq} gives
\[
 \sum_{p:\,j_p=j}\log p\le4\left(D+4\log(2T)+2j^4 H\right).
\]
Summing yields $O(TD+HT^5)=O(TD)$ with an absolute constant.
The retained total log weight in \eqref{ht:eq:roughcount} is
$\gg_\delta C_0 TD$. Hence choosing $C_0$ large leaves
$\gg_\delta C_0 T^2$ primes with $j_p=1$ and $e_p\le2$.
Take $\asymp_\delta C_0 T^2$ such primes. Use one Frobenius leaf
for each unramified prime and the other unpowered translate for
each prime of index two, merging repetitions. Each prime contributes
at least $(\log p)/2$ to its leaf. Thus $W_0\gg_\delta C_0D^2$
and \eqref{ht:leaves} gives $H\gg_\delta D/(T^2X)\gg_\delta1/(JT^3)$.
\end{proof}

\subsection{Large elementary subgroups in the tail}
\begin{theorem}\label{ht:tail}
Define
\[
  \mathcal B_T=\{\ell\le2T:\ell\text{ prime and } |G[\ell]|>T^4\}.
\]
Suppose along a sequence that $H=o(T^{-3})$ and $R\to\infty$.
Then for every fixed $y\ge2$,
\begin{equation}\label{ht:eq:tail}
   \liminf\sum_{\substack{\ell\in\mathcal B_T\\ \ell>y}}
        \frac1{\ell-1}\ \ge\ 1 .
\end{equation}
More generally, in a fixed window $(X/2,X]$ with $X=cD^2/L$
and $H=O(T^{-3})$, all but $o(X/\log X)$ ramified primes have
$e_p$ supported entirely on $\mathcal B_T$. These statements hold
with the coefficient field computed before rotating, if the
ramification in the second assertion is measured after making
the local corrections in the window as described above.
\end{theorem}
\begin{proof}
Discard $p\mid 2R$ at cost $O(D)$ primes. The reductions of
Section~\ref{ht:reduction} leave tame index $e_p\le T/L^2$
apart from $o(X/\log X)$ primes. For each remaining
ramified prime with a divisor $\ell$ of $e_p$ outside $\mathcal B_T$,
assign $p$ to one such $\ell$. By \eqref{ht:eq:subineq} as in \eqref{ht:assign},
\[
 \sum_{p\ \mathrm{assigned}}\log p
   \ \le\ \frac{2T}{L^2}
       \sum_{\ell\le2T,\,\ell\ {\rm prime}}
       \frac{D+4\log T+2HT^4}{\ell}=o(X).
\]
Here $HT^4=O(T)$, and even the sum over all integers would suffice.
This proves the assertion about ramification.

Suppose \eqref{ht:eq:tail} fails by a margin $\epsilon>0$ on a
subsequence. Restrict the primes in the window to the fixed
reduced progression $p\equiv3\bmod4$, $p\equiv2\bmod\ell$
for all odd primes $\ell\le y$. The expected number of
$\ell\in\mathcal B_T$ larger than $y$ dividing $p-1$ is at most
$1-\epsilon+o(1)$. Indeed, if $m$ is the fixed modulus,
Bombieri--Vinogradov for moduli $m\ell$, $\ell\le T/L^B$,
gives the sum of $1/(\ell-1)$ over that part with $o(1)$ error.
The remaining range costs $o(1)$ by Brun--Titchmarsh and Mertens'
estimate as in the admissible-prime count. Thus a positive proportion of primes in
the window have no such divisor, with proportion bounded below
independently of fixed $c$ for all sufficiently large $R$.
By the ramification assertion all but a negligible share of these primes
satisfy $e_p\mid 2$. The bounded-index contact estimate following \eqref{ht:overlap} gives $H\gg_{\epsilon,y}T^{-3}$ upon
choosing $c$ large enough. This contradiction proves \eqref{ht:eq:tail}.
\end{proof}

\section{How far can the prescribed contacts alone go?}
In this model $m$ denotes a powering index, not the logarithmic Mahler measure.
We allow every positive index $m$, every
abelian translate $g$ and arbitrary nonnegative multiplicities. It
keeps only the elementary inertia and Frobenius lower bounds.
Write $G=\prod_{p\le Y} I_p$ with cyclic $I_p$ of order $e_p\mid p-1$,
and use $I_p=\{1\}$ beyond $Y$. Fix any translations $\phi_p\in G$
representing residue Frobenius. The labels are $(m,g)$, of cost $m$.
Write $w_p(m)=(\operatorname{ord}_p(m)+1/e_p)\log p$.
The symmetric matrix $\mathcal M$ has zero diagonal and the following entries.
\begin{itemize}
\item Within layer $m$, distinct labels $g,h$ in the same $I_p$-coset
have weight $w_p(m)$. No two different coordinates can connect the same
two distinct labels.
\item Between $m$ and $mp^j$, $j\ge1$, connect $g$ to all
$h\in\phi_p^{-j}g I_p$ with weight $w_p(m)$.
\item All remaining entries are zero.
\end{itemize}
These rules include the basic first-layer congruences, the powered
cliques, and all their translates and common powers. For example, on
normalized coefficients the $p$th power operation is a coordinatewise
$p$th power plus $p$ times integral polynomials. It raises a congruence
of depth $u\ge 1/(p-1)$ to depth at least $u+1$ by the binomial theorem.
At tame primes $1/e_p\ge 1/(p-1)$. The initial comparison with a twisted
$p^j$-power has depth at least $1/e_p$ by matching reductions.
The model neither imposes nor bounds additional divisibility in an
actual resultant.

\begin{theorem}\label{ht:wall}
For every sufficiently large $D=\log R$, there is a finite abelian
field with the above inertia data such that for every finitely supported
vector $a=(a_{m,g})\ge0$, uniformly in the Frobenius translations,
\[
 \boxed{\quad a^{\mathsf T}\mathcal M a\le
 \tfrac12 D V+C\,\frac{L^2}{D^3} S Z,\quad}
\]
where $V=\sum a_{m,g}^2$, $S=\sum a_{m,g}$ and $Z=\sum m a_{m,g}$.
Here $C$ is absolute. Thus these data substituted in \eqref{ht:det}
are compatible with $H=(C/2)L^2/D^3$ for every choice of integer
weights. They cannot alone force $H\gg (L/D)^3$.
\end{theorem}
The obstruction concerns the numerical comparison. It does not assert
that the putative small $H$ or exact contact values are realized by an
algebraic number. The field realizing the indices can depend on $D$.

\subsection{Constructing the inertia groups}
Take $Y=\beta D^2$, where $\beta>0$ is a small absolute constant to
be fixed. Let $z=Y^{1/1000}$. For $p\le Y$ let $e_p$ be the largest
prime divisor of $p-1$ at most $z$, with default value one.
Take the degree-$e_p$ subfield of $\mathbb Q(\mu_p)$ for each $p$ and their
compositum. By the Chinese remainder theorem the Galois group is the
direct product above, with precisely the indicated inertia factors.

\begin{lemma}\label{ht:sieving}
For this choice,
$\sigma^2:=\sum_{p\le Y}(\log p)^2/e_p\ll Y$.
\end{lemma}
\begin{proof}
For $2\le u\le z$, primes $z<p\le Y$ with $e_p\le u$ avoid the class
zero at all primes $\ell\le z$ and also the class one for $u<\ell\le z$.
We show their count is $\ll Y\log(2u)/(\log Y)^2$.
Write $\rho(\ell)$ for the number of forbidden classes, extend it
multiplicatively on squarefree integers, and put $g(d)=\rho(d)/d$,
$h(\ell)=g(\ell)/(1-g(\ell))$, with $h$ also multiplicative.
All divisors below divide $\prod_{\ell\le z}\ell$.
For $U=Y^{1/10}$ write $J=\sum_{d\le U}h(d)$ and use Selberg weights
\[
 \lambda_d=\frac{\mu(d)h(d)}{g(d)J}
       \sum_{\substack{s\le U/d\\(s,d)=1}}h(s)
       \quad(d\le U).
\]
Here $\mu$ is the M\"obius function. Then $\lambda_1=1$ and
$|\lambda_d|\le1$ by including all multiples $sr$, $r\mid d$, in $J$.
Square the sum of $\lambda_d$ over $d$ for which the integer being
sieved hits a forbidden class at every prime dividing $d$.
Survivors contribute one. Counting the residue classes gives the
upper bound
\[
 Y\sum_{d,e\le U}\lambda_d\lambda_e g([d,e])+O(U^4)=Y/J+O(U^4).
\]
Indeed $\rho([d,e])\le U^2$, and the quadratic form is
$\sum_{r\le U} h(r)^{-1}(\sum_{r\mid d,\ d\le U}\lambda_d g(d))^2$
by expansion of $1/g((d,e))$. The inner sum is $\mu(r)h(r)/J$
by M\"obius inversion.

Under the probability proportional to $h(d)$ on all divisors, the
mean of $\log d$ is $\sum_{\ell\le z}g(\ell)\log\ell\le2\log z+O(1)$.
Markov's inequality places at least half the mass below $U$.
Therefore $J\ge\tfrac12\prod_{\ell\le z}(1-g(\ell))^{-1}
\gg(\log z)^2/\log(2u)$ by Mertens' estimates. This proves the count.
The primes up to $z$ are negligible. Sum the count over dyadic ranges
of $e_p$ with weights $O(2^{-j})$ for $2^j\le e_p<2^{j+1}$, using
$\sum_{j\ge0}(j+1)2^{-j}<\infty$. Multiplication by $\log^2Y$
proves the lemma.
\end{proof}

\subsection{Allowing all translates}
Let $A_p$ denote the adjacency operator joining each group element to
all other members of its $I_p$-coset with edge weight $(\log p)/e_p$.
Put $A=\sum_{p\le Y}A_p$ and $b=\log Y$.

\begin{lemma}\label{ht:walk}
For every vector $v\ge0$ on $G$,
\[
 v^{\mathsf T}Av\ll(\sigma+b)\|v\|_2^2+
             b\|v\|_1^{1/3}\|v\|_2^{5/3}.
\]
\end{lemma}
\begin{proof}
Normalize $\|v\|_2=1$ and put $M_j=v^{\mathsf T}A^jv$.
The operators commute and
\[
 A_p^2=\frac{(e_p-1)\log^2p}{e_p^2}\,\mathrm{id}+
           \frac{(e_p-2)\log p}{e_p} A_p
 \qquad(e_p>1).
\]
In the expansion of $A^6$, paths with six distinct coordinates have
each matrix entry at most $6!\,b^6$. The endpoints specify all changed
coordinates and each new coordinate value, leaving at most $6!$ orders.
Every other path has a pair of equal coordinate indices. Bounding by
the sum over the fifteen possible pairs and using entrywise positivity,
\[
 M_6\le 6! b^6\|v\|_1^2+15(\sigma^2 M_4+b M_5).
\]
By the spectral theorem and H\"older, $0\le M_j\le M_6^{j/6}$
for $1\le j\le6$. Hence $M_1\le M_6^{1/6}\ll
\sigma+b+b\|v\|_1^{1/3}$, by considering which term dominates.
Rescale to conclude.
\end{proof}

\subsection{Bounding the contribution of all layers}
Let $N=D^6$. Any two distinct labels with larger index $n>N$
have weight at most $2\log n$. All such terms cost at most
$4(\log N)SZ/N=o(L^2/D^3)SZ$. We can therefore work with $m,n\le N$.

\paragraph{Equal indices.}
Write $v_m=(a_{m,g})_{g\in G}$. The excess over $A$ in a single
layer has row sums at most $z\sum_{p\mid m}\operatorname{ord}_p(m)\log p
\le z\log N=o(D)$. Lemma~\ref{ht:walk} and H\"older give
\begin{align*}
 \sum_m v_m^{\mathsf T}A v_m
 &\ll (\sigma+b)V+b S^{1/3}V^{5/6}\\
 &\ll (\sigma+b+bD^{4/6})V + bD^{4/6-4}S^2 .
\end{align*}
For the second line apply $u^{1/6}\le 1+u$ to $u=S^2/(D^4 V)$
when $V>0$. Thus the equal-index contribution is bounded by
\[
  (O(\sqrt\beta)+o(1))D V + o(L^2/D^3)SZ .
\]

\paragraph{Ratios $p^j$ with $p\le\sqrt Y$.}
Orient edges from smaller to larger index. The outgoing row sums
are $O(\sqrt Y\,z\log^2 N)$, since each prime has at most
$\log_2N$ choices of $j$, each connecting at most $z$ labels of
weight $\le 2\log N$. The incoming column sums are $O(z\log^2 N)$
since $\sum_{p\mid n}\operatorname{ord}_p(n)\le\log_2 N$.
Cauchy--Schwarz bounds the operator norm by the geometric mean,
$O(Y^{1/4}z\log^2N)=o(D)$. The symmetric contribution is $o(D)V$.

\paragraph{Ratios $p^j$ with $\sqrt Y<p\le Y$.}
Each index occurs as child for $O(1)$ choices of $(p,j)$ since
$\log N/\log\sqrt Y$ is bounded. Similarly, edges with $p\mid m$
have bounded outgoing index count, hence cost $O(z\log N)V=o(D)V$.
For the remaining edges the block is $(\log p)P_p$ up to a
translation, where $P_p$ averages over $I_p$.
The sum of squared norms of all outgoing images of all $v_m$ is
at most a fixed constant times
\[
 \sum_m\sum_{p\le Y}(\log p)^2\|P_p v_m\|_2^2
 \le \sigma^2 V+b\sum_m v_m^{\mathsf T}A v_m ,
\]
because $P_p$ is an orthogonal projection and
$(\log p)P_p=A_p+(\log p/e_p)\mathrm{id}$. The bounded incoming index count
and Cauchy--Schwarz give a contribution at most a constant times
\[
 \sigma V+\sqrt{bV\sum_m v_m^{\mathsf T}A v_m}.
\]
Using $2\sqrt{bVU}\le bV+U$ for the last term shows this is at most
$(O(\sqrt\beta)+o(1))DV+o(L^2/D^3)SZ$.

\paragraph{Ratios $p^j$ with $p>Y$.}
Here $e_p=1$ and each child label has at most $O(1)$ parents.
For the oriented edges $(i,k)$, the sum of child weights is
$\sum_{(i,k)}a_k\ll S$ and also $\ll Z/Y$.
Since $\max_i a_i\le\sqrt V$, the symmetric contribution is bounded by
\[
 O\left(\log N\sqrt{VSZ/Y}\right)
 \le \tfrac14 DV+ O\left(\frac{\log^2 N}{DY}\right)SZ.
\]
Choose $\beta$ small enough to make all earlier coefficients of $DV$
sum to at most $1/4$ for large $D$. Since $\log^2 N/(DY)\ll_\beta L^2/D^3$,
this proves Theorem~\ref{ht:wall}.

\paragraph{A conditional scale check.}
Suppose for all large $X$ there were $\gg X/\log^2 X$ primes
$p=2q+1\in[X/2,X]$ with $q$ prime. Take $X=C_0 D^2$. Over $\mathbb Q^{\mathrm{ab}}$
apply Lemma~\ref{ht:rotation} and omit divisors of $2R$.
Any wild or large orbit gives $H\gg L/X$ as above. Otherwise $e_p$
equals one or two, so $W_0\gg X$ by its diagonal.
Retain only $\asymp X/\log^2 X$ primes, with the implied count large
enough after choosing $C_0$ to have $W_0>2D^2$. Then for the weights
of Proposition~\ref{ht:criterion}, $P Q\ll X^2/\log^2 X$ by
Cauchy--Schwarz, giving $H\gg L^2/D^3$. Thus even this conjectural
prime supply would fit the scale of the obstruction.
\section{Contacts beyond the inertia lower bounds}
\subsection{A discriminant identity}
For a collection of distinct nonidentity $g\in G$ set
$c_g=C(A,gA)$. For an algebraic integer $x$ with
relative monic polynomial $f$ these are computable as
\[
 c_g=\frac{\log |N_{F/\mathbb Q}\operatorname{Res}(f,gf)|}{R[F:\mathbb Q]} .
\]
This follows by expanding the resultant into differences and using
integrality. For the unpowered leaves write
$N_{\rm eff}=(\sum c_g)^2/\sum c_g^2$ when the denominator is positive.
If $\sum c_g^2\ge(1+\varepsilon)D^2$ and $N_{\rm eff}\ll DT^3$
for a collection of polynomial size in $D$, Proposition~\ref{ht:criterion}
gives the exact cubic exponent, since $P=Q=1+\sqrt{N_{\rm eff}}$.
A corresponding test holds for a mixture with powered leaves using
$P Q$ itself.

For integral $x$ let $P_x$ be its monic absolute minimal polynomial,
and put
$I=[\mathcal O_F[x]:\mathbb Z[x]]$. Then
\begin{equation}\label{ht:index}
 \boxed{\quad\sum_{g\ne1} C(A,gA)=
     \log\operatorname{rd}(F)+\frac{2\log I}{d}.\quad}
\end{equation}
Indeed $P_x=\prod_{g\in G}gf$. Factoring the discriminant of this product
and taking absolute values gives
\[
 |\operatorname{disc}P_x|=|N_{F/\mathbb Q}(\operatorname{disc}f)|
     \prod_{g\ne1}|N_{F/\mathbb Q}\operatorname{Res}(f,gf)|.
\]
Every unordered pair of factors occurs twice in the product of norms.
On the other hand, using an integral basis of $F$ times $1,x,\ldots,x^{R-1}$
gives $|\operatorname{disc}\mathcal O_F[x]|=
|\operatorname{disc}F|^R |N_{F/\mathbb Q}(\operatorname{disc} f)|$.
The ratio of the two order discriminants is $I^2$.
Taking logarithms and dividing by $d$ proves \eqref{ht:index}.
For a tame $F$, the inertial contributions $(\log p)/e_p$ summed
over $I_p\setminus\{1\}$ give exactly $\log\operatorname{rd}(F)$ when summed over
all ramified primes. Thus the index measures the entire excess in this
first moment. The distribution across $g$ still matters for the square.
\paragraph{Example with two independent inertia groups.}
Let $F=\mathbb Q(\sqrt5,\sqrt{17})$, $u=(1+\sqrt5)/2$, $v=(1+\sqrt{17})/2$,
$y=1+uv$, and $x>1$ satisfy $f=X^2-yX+1=0$. The four conjugates
of $y$ are distinct. One exceeds two and three lie strictly between
$-2$ and $2$, as seen by $2.236<\sqrt5<2.237$ and
$4.123<\sqrt{17}<4.124$. Thus $y$ generates $F$, and $y^2-4$
cannot be a square in this totally real field. The Salem polynomial is
\[
 P_x=X^8-5X^7+7X^4-5X+1.
\]
Write $\sigma,\tau$ for the respective sign changes of $\sqrt5,\sqrt{17}$.
Since $\operatorname{Res}(f,gf)=(y-gy)^2$, the three contacts are
\[
 c_\sigma=\tfrac12\log20,\qquad c_\tau=\tfrac12\log17,\qquad
 c_{\sigma\tau}=\tfrac12\log3 .
\]
Indeed the differences are $\sqrt5 v$, $\sqrt{17}u$ and
$(\sqrt5+\sqrt{17})/2$, of absolute norms $400,289,9$.
The field discriminant is $85^2$ by the coprime quadratic discriminants.
The inertia subgroups at 5 and 17 account for $\frac12\log85$.
The excess is $\frac12\log12$ and $I=144$.
In particular $\sigma\tau$ has genuine contact at 3, invisible to both inertia
subgroups.

\subsection{Examples of relative degree and contact depth}
Write $S_0=2$, $S_1(Y)=Y$, $S_{n+1}=YS_n-S_{n-1}$, so that
$S_n(x+x^{-1})=x^n+x^{-n}$. For the real root $x>1$ of
$X^4-X^3-X^2-X+1$, the trace $y=x+x^{-1}=(1+\sqrt{13})/2$
has conjugate $1-y$ in $(-2,2)$. Hence $x$ has nonreal conjugates
and is not in $\mathbb Q^{\mathrm{ab}}$: every real element of $\mathbb Q^{\mathrm{ab}}$ is totally real.
Its relative polynomial is $X^2-yX+1$. Frobenius at $5$ interchanges
the traces, and $S_5(y)-(1-y)=5+5y$. At $13$ the trace difference
has depth $1/2$ before powering and $3/2$ afterwards, since
$S_{13}(y)=423+325y$.

For $p=101$ the $50$ traces $y_i=1+\zeta_p^i+\zeta_p^{-i}$
($1\le i\le50$) differ pairwise to depth $2/(p-1)$ by factoring
their differences. All reduce to $3$. After applying $S_p$ every
depth increases by exactly one. Indeed $S_p(Y)-Y^p\in p\mathbb Z[Y]$,
and for $u=y_i$, $v=y_j$, $i\ne j$, the quotient
$(S_p(u)-S_p(v))/(p(u-v))$ reduces to $S'_p(3)/p$:
in expanding $(v+(u-v))^p$ even the last term after division
has positive valuation. Differentiating the trace identity gives
$S'_p(3)/p=(z^p-z^{-p})/(z-z^{-1})$ for $z+z^{-1}=3$,
a unit since $(z-z^{-1})^2=5$.

For Lehmer's number the trace polynomial
$Y^5+Y^4-5Y^3-5Y^2+4Y+3$ is irreducible modulo two and has
factorization type $1+4$ modulo three. Its signs at
$-2,-3/2,-1,0,2,3$ alternate. Thus the trace generates a
totally real nonnormal quintic, and the real root $x>1$ above the
largest trace has degree ten and nonreal conjugates. A quadratic
subfield of $\mathbb Q(x)$ would compose with the trace field to make
$\mathbb Q(x)$ totally real. A Galois quintic subfield would be preserved
and fixed pointwise by the reciprocal involution, hence would equal
the trace field. Both possibilities are excluded, so $r=10$.
In contrast, for $x=2^{1/d}$ one has $m=\log2$ and the maximal
abelian subfield has degree $\gcd(2,d)$. Indeed reality under all
embeddings, by Fourier inversion on the $d$th roots of unity,
forces the coefficients $a_j x^j$ and $a_{d-j}x^{d-j}$ of a real
power-basis expansion to agree for $1\le j<d$; by irreducibility
only the middle term can survive besides the constant.

\subsection{Consequences and limitations}
For the product fields in Theorem~\ref{ht:wall}, elements moving two
independent coordinates have zero prescribed contact with the centre.
The actual resultants are unconstrained by that observation. The next
question is whether small height forces appreciable contacts at these
elements or forces the abelian part to be smaller after torsion
normalization. A lower bound involving only nonidentity translates
cannot hold universally, as $G$ can be trivial. The useful formulation
is a dichotomy with the unramified branch.
Whether such a dichotomy forces the unrestricted cubic bound is open
in this argument. The model obstruction is not a counterexample to
a height inequality.

\section{Short multiples at the absolute constant}
Here $x$ is a nonzero algebraic integer of infinite order, $P$ its
monic minimal polynomial, $d=\deg P$ and $m=\log M(P)=d h(x)$.
We use $D=\log d$, $L=\log D$, $T=D/L$ and let $d\to\infty$.
The argument uses only integer polynomials, not the assumptions on
the abelian base or the distribution of prime predecessors.

\subsection{A norm law for successive minima}
Take integers $k$ with $k/T\to\infty$, for instance $k=\lceil D^2\rceil$.
Put $N=\lfloor kdT/2\rfloor$, $n=N-kd$ and consider the lattice
\[
 \mathcal L=\{P^k B:B\in\mathbb Z[X],\ \deg B<n\}\subset\mathbb Z^N
\]
in coefficient coordinates, including zero. Let $\lambda_i$ be its
successive minima for the Euclidean coefficient norm and put
$w_i=\log\lambda_i/(kL)$.

\begin{theorem}\label{ht:normlaw}
Suppose $T^3m\to\tau<\infty$. Then $\tau\ge9/4$ and, writing
$w_*(u)=2-\tfrac32\sqrt{1-u}$, one has
\[
 \limsup\left(
 \frac1n\sum_{i=1}^n |w_i-w_*(i/n)|
 +\frac{\log|\operatorname{disc}P|}{dD}\right)
 \le \frac43\left(\sqrt\tau-\frac32\right).
\]
Thus a mean absolute deviation at least $\delta>0$ forces
$\tau\ge(3/2+3\delta/4)^2$. At $\tau=9/4$, for every $i/n\to u\in[0,1)$,
$\lambda_i^{1/k}=D^{w_*(u)+o(1)}$. In particular the shortest
nonzero multiple has $\lambda_1^{1/k}=D^{1/2+o(1)}$.
\end{theorem}

\begin{proof}
First bound the mean. Let $B$ now denote the basis matrix with rows
$X^jP^k$, $0\le j<n$, in ascending coefficient order. The matrix
$V$ of divided derivatives of orders $0\le h<k$ at the roots $z$ of
$P$ on the first $N$ monomials satisfies $VB^{\mathsf T}=0$.
Its first $kd$ columns have absolute determinant
$|\operatorname{disc}P|^{k^2/2}$ by the confluent Vandermonde formula;
the last $n$ columns of $B$ are unimodular. Reducing the two matrices
to $[I\mid W]$ and $[-W^{\mathsf T}\mid I]$ identifies their
complementary minors up to sign. Cauchy--Binet gives
\[
 \operatorname{covol}(\mathcal L)
 =\sqrt{\det(VV^*)}\,|\operatorname{disc}P|^{-k^2/2},
\]
where $V^*$ is the conjugate transpose. The row at $(z,h)$ has norm
at most $\sqrt N\binom Nh\max(1,|z|)^N$, and
$\sum_{h<k}\log\binom Nh\le(k^2/2)(\log(N/k)+O(1))$
by $\binom Nh\le(eN/h)^h$ for $h>0$. Hadamard and Minkowski's
second theorem (using the inscribed cube in dimension $n$) give
\[
 \sum_i\log\lambda_i\le
 \tfrac n2\log n+\tfrac{kd}2\log N+
 \tfrac{dk^2}2(\log(N/k)+O(1))+kNm
 -\tfrac{k^2}2\log|\operatorname{disc}P|.
\]
Since $\log(N/k)=D+O(L)$, $\log N=o(kL)$ and $n\sim kdT/2$,
\begin{equation}\label{ht:mean}
 \frac1n\sum_i w_i\le1-\frac{\log|\operatorname{disc}P|}{dD}+o(1).
\end{equation}

Next we bound how many independent multiples can be short. Call $p$
good if $[\mathbb Q(x^p):\mathbb Q]=d$, so
$P_p=\prod_{P(z)=0}(X-z^p)$ is irreducible.
At most $\log_2 d$ primes are not good: a pair of roots
with quotient of order $p$ stays distinct with quotient of order $p$
after powering by any product of other primes. Applying the bad
primes successively thus cuts the current degree by at least half
at each step, by transitivity.

For $U\ge1$ and each good prime define
\begin{equation}\label{ht:orders}
 j_p=\min\left\{h\in\{0,\ldots,k\}:
 \log\binom Nh+h\log p\ge k\log p-\log(U\sqrt N)-Npm/d\right\}.
\end{equation}
Every nonzero $Q\in\mathcal L$ with $\|Q\|_2\le U$ is divisible by
$P^k\prod_{p\ {\rm good}}P_p^{j_p}$. Indeed, for $h<j_p$ the
coefficient $Q^{[h]}(X)$ of $Y^h$ in $Q(X+Y)$ is divisible by
$P^{k-h}$. Since $P_p\equiv P\bmod p$, the algebraic integer
$Q^{[h]}(z^p)$ is divisible by $p^{k-h}$. Its absolute norm is at
most $(U\sqrt N\binom Nh)^d e^{Npm}<p^{d(k-h)}$, so it vanishes.
The different orbits are disjoint by height. Thus the span of these
multiples has dimension at most $(n-d\sum_p j_p)_+$, where
$v_+=\max(v,0)$. This argument works for any integers $k\ge1$, $N>kd$.

Take $U=e^{wkL}$, $0\le w<2$. Uniformly for good $p=tDT$ with
$t$ in compact subintervals of $(0,\infty)$,
\[
 Tj_p/k\ge(2-w-\tau t/2)_+-o(1).
\]
Indeed $\log p=(2+o(1))L$, $Npm/(dkL)=\tau t/2+o(1)$, and for
$0\le h\le vk/T$ with $v>0$ fixed,
$\log\binom Nh+h\log p\le(vk/T)\log(eNpT/(vk))=(v+o(1))kL$.
Use a finite mesh in $v$. The prime number theorem gives
$(1+o(1))T^2/2$ primes per unit of $t$, with $O(D)=o(T^2)$
exceptions. If $\tau=0$, integrating over arbitrarily long fixed
intervals forces $\liminf w_1\ge2$, contrary to \eqref{ht:mean}.
For $\tau>0$, along any subsequence with $w_i\le w$ the dimension
bound gives, by exhausting compact intervals,
\[
 \limsup i/n\le 1-\int_0^\infty(2-w-\tau t/2)_+\,dt
 =1-(2-w)^2/\tau .
\]
Passing to subsequences with $i/n$
convergent gives the uniform bound
\begin{equation}\label{ht:quantile}
 w_i\ge 2-\sqrt{\tau(1-i/n)}-o(1).
\end{equation}
Its mean is at least $2-2\sqrt\tau/3-o(1)$, so $\tau\ge9/4$.
The mean negative part of $w_i-w_*(i/n)$ is at most
$2(\sqrt\tau-3/2)/3+o(1)$. Since $\int_0^1 w_*=1$, adding twice
this bound to the signed mean from \eqref{ht:mean} proves the
inequality. At equality, monotonicity and continuity give the upper
limit at every $u<1$ from the vanishing mean error; \eqref{ht:quantile}
gives the lower limit even at zero.
\end{proof}

\subsection{Tests using a single multiple}
\begin{corollary}
If $T^3m\to\tau<\infty$ and $w_1\to b$, then $0\le b<1$ and
\[
 \tau\ge\max\left\{(2-b)^2,\ \frac{(2-b)^3}{3(1-b)}\right\}.
\]
For $k=\lceil D^2\rceil$, fixed $0<\eta<1$ and $C>0$, even without
bounded $T^3m$,
\[
 w_1\ge1-CD^{-\eta}\quad\Longrightarrow\quad
 m\gg_{\eta,C}D^\eta T^{-3}.
\]
\end{corollary}
\begin{proof}
By integrality, \eqref{ht:mean} and \eqref{ht:quantile},
$0\le b\le1$ and $b\ge2-\sqrt\tau$. Averaging the two lower bounds gives
$1\ge\int_0^1\max\{b,2-\sqrt{\tau(1-u)}\}\,du
=b+(2-b)^3/(3\tau)$, proving the first assertion.

For the second assume $T^3m\le D^\eta$ and put
$q=\min(1,1/(T^3m))$, $c=(1-\eta)/10$. The explicit mean estimate
before \eqref{ht:mean} gives an upper bound $1+O(L/D)$ here.
There are $\gg_\eta qT^2$ good primes in $[cqDT,2cqDT]$ since
$q\ge D^{-\eta}$ and $D=o(qT^2)$. For these primes
$\log p\ge(2-\eta-o(1))L$ and $Npm/d\le ckL$. With
$U=e^{(1+2c)kL}$, \eqref{ht:orders} gives $j_p\ge ck/T$ by the
same binomial bound. Hence a fraction $\gg_\eta q$ of the $w_i$
exceed $1+2c$. Comparing means gives
$q\ll_{\eta,C}D^{-\eta}+L/D\ll_{\eta,C}D^{-\eta}$, as required.
\end{proof}

\begin{proposition}
Fix $0<\gamma<1$, $C\ge1$ and $0<\delta<1+\gamma$.
If for some integer $k\ge1$ a nonzero integral multiple $Q$ of $P^k$
satisfies
\[
 \deg Q\le CkdD^\gamma,\qquad
 \log\max_{|z|=1}|Q(z)|\le(1+\gamma-\delta)kL,
\]
then $m\gg_{\gamma,C,\delta} L/D^{1+2\gamma}$.
\end{proposition}
\begin{proof}
Raise $Q$ to a power to arrange $k\ge D^2$ without changing the
normalized bounds. Take $N=\lfloor CkdD^\gamma\rfloor+1$ and
$U=e^{(1+\gamma-\delta)kL}\ge\|Q\|_2$ by Parseval.
Suppose $m\le\epsilon L/D^{1+2\gamma}$. For primes in
$[BD^{1+\gamma},2BD^{1+\gamma}]$, first fix
$B>4C(1+\gamma)/\delta$, then choose $\epsilon$ small enough that
$Npm/d\le\delta kL/4$. Since $\log N=o(kL)$, \eqref{ht:orders}
gives $j_p\ge\delta k/(3T)$ at each good prime.
There are $(B/(1+\gamma)+o(1))D^{1+\gamma}/L$ such primes.
Thus $d\sum j_p>N$, a contradiction.
\end{proof}

\subsection{The forced factor at equality}
Return to $N=\lfloor kdT/2\rfloor$, $k/T\to\infty$.
Suppose $T^3m\to9/4$ and choose any nonzero $Q\in\mathcal L$
with $\log\|Q\|_2\le(1/2+o(1))kL$, possible by
Theorem~\ref{ht:normlaw}. With $U=\|Q\|_2$ in \eqref{ht:orders} put
$A=P^k\prod_{p\ {\rm good}}P_p^{j_p}$ and $B=Q/A$. Then
\[
 \deg B=o(N),\qquad \log M(B)=o(kL),\qquad
 \int_0^1\left|\log|Q(e^{2\pi it})|-\log M(Q)\right|\,dt=o(kL).
\]
Indeed, for $f(t)=(3/2-9t/8)_+$ the same prime count gives
\[
 \liminf\frac{\sum j_p}{kT}\ge\tfrac12\int_0^\infty f(t)\,dt=\tfrac12,
 \qquad
 \liminf\frac{m\sum p j_p}{kL}\ge\tfrac98\int_0^\infty t f(t)\,dt=\tfrac12.
\]
Since $\log M(P_p)=pm$, integrality of $B$ and Jensen's inequality
$\log M(A)\le\log M(Q)\le\log\|Q\|_2$ force
$\deg A\sim N$ and $\log M(A)\sim kL/2$. The centred boundary
logarithm has mean zero and is bounded above by
$\log(\sqrt N\|Q\|_2)-\log M(Q)=o(kL)$, proving the integral estimate
for the full multiple.

For a Salem number $x>1$, remove initial powers of $X$ from $Q$.
Then on the open unit disk
\[
 \frac{\log|Q(z)|}{kL}\longrightarrow-\Re\frac{z}{1-z}
 \quad\text{in local area }L^1,
\]
with the corresponding upper bound locally uniform up to $o(1)$.
Indeed the normalized Poisson extension of the boundary logarithm
tends locally uniformly to $1/2$. In Poisson--Jensen the interior
zeros of $A$ are $x^{-1}$ and $x^{-p}$ with their prescribed
multiplicities. They approach one uniformly: $j_p>0$ requires
$\log p>Npm/(kd)$, whence $p=O(DT)$ and $pm=o(1)$.
Their total depth $\sum -\log|r|$ is $\log M(A)\sim kL/2$, and
for real $r\uparrow1$ the Green function
$G(z,r)=\log|(1-\overline r z)/(z-r)|$ divided by $-\log r$
tends locally uniformly to $(1-|z|^2)/|1-z|^2$.
The remaining zeros have total depth at most $\log M(B)=o(kL)$
after stripping monomials, since the constant term is a nonzero
integer. Their Green terms are nonnegative with circular means
$-\log\max(\rho,|r|)\le-\log|r|$ on $|z|=\rho$. Subtracting the
Green terms proves both claims. In particular the multiples decay
exponentially in $kL$ on compact subsets of $|z-1/2|<1/2$.

%% file: chapters/X.tex
\section{Solvable Galois groups and radicals}
There are two different questions about radicals. If a number is expressible
by radicals, how small can its height be? Conversely, for a Salem number
of small height, how large a field is needed to extract radicals of all
its conjugates at once? In the first question the relevant permutations
act on conjugates modulo torsion and inversion. In the second, inversion
isolates individual coordinates, leaving only a question about square classes.

Let $\mathbb Q\subseteq E\subseteq\mathbb Q^{\rm ab}$, possibly infinite,
and let $x\in\overline{\mathbb Q}^{\,\times}$ have infinite order. Write
$h$ for absolute logarithmic Weil height and put
\[
 R=[E(x):E],\qquad H=R h(x),\qquad m=\log M(x)=[\mathbb Q(x):\mathbb Q]h(x).
\]
Call two $E$-conjugates $z,w$ equivalent if $z/w$ or $zw$ is a root
of unity. Let $n$ be the number of classes, called lines, and $G$ the
permutation group induced on them. Normality of $E(x)/E$ is not assumed.

\begin{theorem}\label{rad:sol}
If $G$ is solvable, then $H\gg_\varepsilon n^{1-\varepsilon}$ for
$0<\varepsilon<1$, uniformly in $E,x$ and the derived length.
In particular, for nontorsion numbers expressible by radicals over
$\mathbb Q$,
\[
 [\mathbb Q^{\rm ab}(x):\mathbb Q^{\rm ab}]h(x)\ge c>0
\]
with an absolute $c$. Their Mahler measures meet every bounded interval
in a finite set.
\end{theorem}

\subsection{Descent and short orbits}
First identify only torsion quotients. The classes $C$ have common size
$t$ by transitivity. Their products $y_C=\prod_{z\in C}z$ equal $z^t$
times a root of unity for any $z\in C$; distinct products thus remain
distinct modulo torsion. They form one orbit. Inversion modulo torsion
pairs either all classes or none by transitivity, with no fixed class. Thus
\[
 [E(y_C):E]=R/t\in\{n,2n\},\qquad h(y_C)=t h(x),\qquad
 [E(y_C):E]h(y_C)=H.
\]
Choose one product $y_i$ per line and denote its image in
$\langle y_C:C\rangle\otimes_{\mathbb Z}\mathbb Q$ by $v_i$, in additive
notation. The finite Galois action permutes these vectors up to sign.
They are pairwise nonproportional: if $y_i^a y_j^b$ is torsion with
$ab\ne0$, equality of positive heights gives $|a|=|b|$, hence the same line.

\begin{lemma}\label{rad:orbit}
For an independent ordered $k$-tuple of these vectors let $N$ be the
size of the $G$-orbit of its ordered indices. Then
\begin{equation}\label{rad:lower}
 N\gg_k (n/H)^k(\log(2n))^{-C_k}.
\end{equation}
For $E=\mathbb Q$ one may take $C_k=k^2(k+1)^2$.
\end{lemma}
\begin{proof}
The joint degree $\Delta$ of the corresponding products over
$\mathbb Q^{\rm ab}$ is at most their joint degree over $E$, itself
at most $2^kN\le(2n)^k$ by lifting the lines. Multiplicative independence
excludes a proper torsion subvariety. Delsinne \cite[Theorem~1.6]{rad:de}
therefore gives
$(H/n)^k\ge\prod h(y_i)\gg_k\Delta^{-1}(\log(3\Delta))^{-C_k}$,
with the product over the tuple. For $E=\mathbb Q$ use the absolute
joint degree and Amoroso--Viada \cite[Corollary~1.6]{rad:av} instead.
\end{proof}

A block is a nonempty set whose translates are equal or disjoint.
Its setwise stabilizer acts transitively on it. More generally, any
transitive subset of $b$ lines under a subgroup spans rank $r$ with
$b\le3^{r^2}$. Indeed the lifted signed action on the integral span
gives a finite subgroup of $\operatorname{GL}_r(\mathbb Z)$ of order
at least $b$. Reduction modulo three is injective on this subgroup:
for a kernel element $I+3^j W$ of prime order $p$, $j\ge1$ and
$W\not\equiv0\bmod3$, the linear term in the $p$th power minus $I$
has valuation $j+v_3(p)$, strictly below every higher term.

\begin{lemma}\label{rad:grid}
Suppose a block of $b$ lines is partitioned into $q$ parts of size $a$
on which its stabilizer induces a group with a regular normal subgroup.
For $k\le s^2$ and $b$ sufficiently large in terms of $k$, some independent
ordered $k$-tuple has at most $(n/b)q^{2s+1}a^k$ images under $G$.
\end{lemma}
\begin{proof}
Identify the parts with the regular group $U$. Normalizing its translations
forces maps $u\mapsto c\phi(u)$ with $\phi\in\operatorname{Aut}(U)$.
For independent uniform $u_i,w_j\in U$ ($1\le i,j\le s$) take the first
$k$ cells $u_iw_j$ in row order and lift each independently to a uniform
point of its part. The samples are pairwise independent uniform points
of the block, by conditioning on any shared variable. The images of
the parts are determined by those of $1,u_i,w_j$, since the maps preserve
$uv^{-1}w$. Counting lifts and translates gives the asserted bound.

Average a Euclidean metric on the real span over the lifted stabilizer.
In orthonormal coordinates set $D=\sum v_i v_i^{\mathsf T}$ over the block
and $z_i=\sqrt{b/r}\,D^{-1/2}v_i$. Since $D$ commutes with the action,
the $z_i$ have equal norm, necessarily one by
$\sum z_i z_i^{\mathsf T}=(b/r)I$. Hence each sampled pair has expected
squared inner product $1/r$. The probability of any absolute inner product
at least $1/(2k)$ is at most $4k^2\binom{k}{2}/r<1$ for large $b$.
Strict diagonal dominance of the resulting Gram matrix gives independence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rad:sol}]
Choose $k=s^2$ with $(2s+1)/k<\varepsilon/2$, and let $B$ exceed the
threshold in Lemma~\ref{rad:grid}. For $n>B$ take a maximal chain of
blocks through a point, from the singleton to the whole set. In the first
block of size $b>B$ the translates of its predecessor have size $a\le B$
and form a primitive system of parts: an intermediate block would lift
to a union of parts, also a block for $G$. A minimal nontrivial normal
subgroup in the induced solvable group is abelian by minimality and
transitive by primitivity, hence regular by faithfulness. The lemma gives
$N\le B^k n^{2s+1}$. Apply \eqref{rad:lower} and absorb the logarithm
in $n^{\varepsilon/2}$; for bounded $n$ use $k=1$.

For radicals the normal closure is solvable, so restriction and passage
to the line action preserve solvability. Take $E=\mathbb Q^{\rm ab}$ for
the gap and $E=\mathbb Q$ for finiteness: bounded $m$ bounds $n$, and
the descent realizes $m$ in degree at most $2n$. Apply Northcott's theorem.
Torsion adds only $M=1$. For $x=2^{1/d}$ all conjugates give just one
line and $m=\log2$.
\end{proof}

\begin{corollary}\label{rad:power}
Let $x$ be nontorsion and expressible by radicals over $\mathbb Q$.
For $M(x)\le B$ the primitive minimal polynomial of $x$ has the form
$Q(X^k)$ for an integer $k\ge1$ and one of finitely many $Q$ depending
only on $B$. For Perron numbers in this class,
$\log M(x)\gg_\varepsilon d^{1-\varepsilon}$, where $d=\deg x$.
\end{corollary}
\begin{proof}
Take $E=\mathbb Q^{\rm ab}$. The automorphisms over $E$ taking $x$
to a root-of-unity multiple of itself form a subgroup. Since they fix
all roots of unity, $\sigma\mapsto\sigma(x)/x$ maps this subgroup
homomorphically onto a finite group $\mu_k$. Thus the torsion-quotient
class of $x$ is $x\mu_k$. Conjugating over $\mathbb Q$ shows that all
roots come in complete fibres of the $k$th power map. Hence the primitive
polynomial is $Q(X^k)$ with $Q$ the primitive minimal polynomial of $x^k$,
$M(Q)=M(x)$ and $\deg Q=d/k$. Since $R/k\le2n$,
\[
 \log M(x)=(d/R)H\gg_\varepsilon(d/R)n^{1-\varepsilon}
 \gg_\varepsilon (d/k)^{1-\varepsilon}.
\]
Northcott gives the finite list. A Perron number has no other conjugate
of the same modulus, so $k=1$.
\end{proof}

\section{Alternating groups on blocks}
\paragraph{Prior result.}
Xinpeng Zhang \cite{rad:zhang} already obtains independent alternating
groups on blocks of size at least $n/(\log n)^C$ for monic irreducible
noncyclotomic reciprocal integral polynomials of degree $2n$ with no
torsion quotient of distinct roots and $M<2$, for large $n$. He gives
the lower bound $n!/(\log n)^{Cn}$ for half the splitting-field degree
and a further result for primitive actions with a real root. We claim
no priority for the alternating-block conclusion in this range. Here
we work with arbitrary bounded logarithmic measure after the descent
above, give a quantitative primitive estimate and treat abelian bases.

\begin{theorem}\label{rad:blocks}
Use the lines above and fix $0<\varepsilon<1/4$.
If $G$ is primitive and does not contain $A_n$, then
$H\gg_\varepsilon n^{1/2-\varepsilon}$, or
$H\gg_\varepsilon n^{1-\varepsilon}$ if the $v_i$ are independent.
If $H\le M_0$ and $n$ is sufficiently large in terms of $M_0$, then
for any minimal nonsingleton block of size $b$, with $\ell=n/b$,
\[
 \ell\ll H^2(\log(2n))^{C_2},\qquad
 A_b^\ell\le G\le S_b\wr S_\ell,\qquad
 \log|G|\sim n\log n .
\]
The factors act independently on the translates of the block;
$C_2=36$ suffices over $\mathbb Q$.
\end{theorem}

For a reciprocal number of degree $2n$ without torsion quotients, over
$\mathbb Q$ the lines are the inverse pairs, equivalently the conjugates
of $x+x^{-1}$. This applies to a Salem number: moving one member of a
putative torsion quotient to the unique exterior conjugate contradicts
uniqueness. Its representatives are independent, since moving any one
to that conjugate and taking absolute values in a relation leaves just
its exponent. In particular $m$ tends to infinity with degree for Salem
numbers with solvable trace group or with primitive trace group other than
$A_n,S_n$. Each class has a positive gap by Northcott. For bounded $m$
the logarithm of the splitting-field degree is asymptotic to $n\log n$,
since the kernel on pairs has order at most $2^n$. Thus a fixed fractional
saving in this logarithm forces divergence of $m$.

\subsection{A primitive orbit estimate}
\begin{lemma}\label{rad:primitive}
For a finite signed action on rational vectors with distinct lines,
suppose the action $G$ on the $n$ lines is primitive and $A_n\nleq G$.
For fixed $k\ge4$ and $n$ sufficiently large in terms of $k$ there is
an independent ordered $k$-tuple with at most $n^{k/2+O(\sqrt{k})}$
images on lines. If all representatives are independent the bound is
$n^{O(\sqrt{k})}$. The implied constants are absolute.
\end{lemma}
\begin{proof}
Put $s=\lceil\sqrt{k}\rceil$, $B=3^{k^2}$. A transitive subset of size
$>B$ supplies the required rank. A minimal nontrivial normal subgroup
$U$ of $G$ is transitive. If regular, apply Lemma~\ref{rad:grid} with
singleton parts. Otherwise $U=T^a$ for a nonabelian simple $T$, by the
structure of finite characteristically simple groups. Its factors are
permuted transitively by $G$, hence by a point stabilizer $G_i$ since
$G=UG_i$.

\paragraph{Several factors.}
Let $a\ge2$. If the projections $H_j$ of $U_i$ to the factors are proper,
$D=\prod H_j$ is normalized by $G_i$ and $DG_i\cap U=D$. Maximality of
$G_i$ gives $D=U_i$. The cosets now form a product of $a$ sets of size
$t=[T:H_1]$, so $n=t^a$; $U$ acts coordinatewise and $G_i$ permutes
coordinates with bijections on their entries. If $t>B$, a coordinate
fibre supplies a tuple with at most $na t^k\le n^{2+k/2}$ images.
Under full independence vary two coordinates in an $s$ by $s$ grid:
there are at most $na^2 t^{2s}$ images. If $t\le B$, vary
$j=\lceil\log_2(B+1)\rceil$ coordinates, possible for large $n$.
This transitive subset supplies a tuple with at most
$na^j t^{jk}\le n^2$ images, since $a=O(\log n)$.

If the projections are full, $U_i$ is a product of diagonals, twisted by
automorphisms, on a partition of the factors. Indeed, on deleting the last
factor the kernel there is normal in $T$, hence full or trivial. In the
latter case the last coordinate is a surjection from the projected product
of diagonals (by induction) to $T$, coming from just one factor since
the images are commuting normal subgroups. No singleton part is possible:
such a factor would be normal in $U$ and fix every point. Thus
$n\ge |T|^{a/2}$. For $a\le s$, conjugation gives
$|G|\le n a!|\operatorname{Aut}(T)|^a\le n^6$ for large $n$:
the centralizer of a transitive group acts freely and
$|\operatorname{Out}(T)|\ll\log |T|$ by \cite{rad:ko}.
For $a>s$, $|T|>B$, a single factor orbit has size $|T|$, giving
$na|T|^k\le n^{2+2k/s}$ images. If $|T|\le B$, choose $j$ factors
as above, omitting at least one per part, possible since $a\to\infty$.
Their product acts freely at $i$, giving $|T|^j>B$ points and at most
$na^j|T|^{jk}\le n^2$ images of a chosen tuple.

\paragraph{One factor.}
For $a=1$, $C_G(T)$ is trivial, since otherwise it is transitive and
$T$ regular. Thus $T\le G\le\operatorname{Aut}(T)$. The classification-based
base theorem \cite[pp.~1--2]{rad:bu} gives $|G|\le n^7$ outside standard
actions: seven points suffice to determine a permutation. It remains to
treat alternating socles on subsets or partitions, and classical socles.

For $T=A_r$ with $r>6$, $G=A_r$ or $S_r$. For subsets take complements
so the size satisfies $2\le t\le r/2$ (the natural action is excluded).
Fix $t-1$ letters and vary the last. This transitive set supplies a tuple
with at most $\binom r{t-1}r^k\le n(2\sqrt n)^k$ images. For full
independence fix $t-2$ letters and add one from each of two disjoint
$s$-sets, giving at most $nr^{2s}$ images. For unequal part sizes the
union of parts of one size is preserved by the stabilizer, reducing to
subsets by maximality. For $b$ parts of size $c$, $b,c\ge2$,
$n\ge(b!)^{c-1}\ge 2^{r/4}$ by matching each of $c-1$ rows of $b$
letters to the first; a transposition inside a part preserves the partition,
so all partitions are in the same $A_r$-orbit. Act by the alternating
group on $L=2B+10$ letters. Take one from one part and the rest from a
second if $c\ge L$, otherwise one from each of $L$ parts for large $r$.
The orbit has at least $L$ points (in the latter case the unmoved letters
distinguish the parts). The partition and images of the chosen letters
determine the tuple image by conjugation, giving at most $nr^L\le n^2$.

\paragraph{Classical socles.}
Let $d$ be the natural dimension and $q$ the field parameter (field
size $q^2$ for unitary groups). A nontrivial complex representation of
$\operatorname{SL}_a(q)$ for $a\ge3$ has dimension at least $q^{a-1}-1$:
the last-column additive group cannot act trivially since its conjugates
generate, and the block $\operatorname{SL}_{a-1}(q)$ permutes all its
nontrivial characters transitively by the trace pairing. For $a=2$ the
diagonal torus gives at least $(q-1)/2$ characters via nonzero squares.
Consequently for large $n$,
\[
 n\ge q^{d/6},\qquad [G:T]\le q^d,\qquad |T|\le q^{2d^2}.
\]
Indeed for $d\ge6$ map $\operatorname{SL}_a(q)$ into $T$ nontrivially,
with $a=\lfloor d/2\rfloor$ or the orthogonal Witt index
($a\ge3$, $a\ge d/2-1$, using the low-dimensional orthogonal
isomorphisms). Use a coordinate block in linear type, otherwise $h$
and $h^{-\mathsf T}$ on paired totally isotropic spaces over the natural
field. This lies in the derived isometry group by perfectness, and
elementary unipotents survive projectivization. Apply the character
bound to the permutation module minus constants. For $d\le5$ and large
$q$ use $\operatorname{SL}_2(q)$ on a coordinate block or symplectic
plane, or $\operatorname{SU}_2(q)\simeq\operatorname{SL}_2(q)$ on a
Hermitian plane. The order bounds follow from matrix counting and
\cite{rad:ko}; bounded $d,q$ give bounded $n$.

Set $w=\lceil2\log_2(2k)\rceil+2$. If $d<2w+4$ then $|G|\le n^{O(w)}$.
Otherwise let $V$ be the image of $\operatorname{SL}_w(q)$ as above.
Its centralizer $C$ in $T$ has index at most $q^{4wd}$: it suffices to
fix the $w$ basis vectors and their dual covectors in linear type, or the
$2w$ basis vectors of the nondegenerate summand in form types, even
over $\mathbb F_{q^2}$. Count their images before projectivization.
Choose $i$ moved by $V$. The distinct tensors $v_j\otimes v_j$ for
$j\in Vi$ span a nontrivial representation of $V$ since signs disappear.
Thus the $v_j$ span dimension at least $\sqrt{q^{w-1}-1}>k$.
As $C\cap G_i$ fixes $Vi$ pointwise, a selected tuple has at most
$n[G:T][T:C]\le n^{24w+7}$ images.
\end{proof}

\subsection{Independence between blocks}
\begin{proof}[Proof of Theorem~\ref{rad:blocks}]
For a primitive group use Lemma~\ref{rad:primitive} in \eqref{rad:lower},
choosing $k$ large enough to absorb the error in the exponent into
$k\varepsilon/2$, then absorbing the logarithm. For any block of size
$b>1$ an ordered pair inside it has at most $n(b-1)$ images. The case
$k=2$ gives the claimed bound on $\ell$. Hence for bounded $H$ we have
$b=n^{1-o(1)}$. On a minimal nonsingleton block the setwise stabilizer
induces a primitive group $P$, since any subblock would also be a block
for $G$. If $A_b\nleq P$, Lemma~\ref{rad:primitive} inside the block
gives at most $\ell b^{3k/4}$ images under $G$ for large fixed $k$,
contradicting \eqref{rad:lower}.

The kernel $J$ on blocks projects normally and nontrivially to every $P$:
otherwise transitivity gives $J=1$ and $b!/2\le |G|\le\ell!$, impossible.
Thus $J'$ projects onto $A_b$ in each coordinate and is a product of
diagonals by the preceding induction. A diagonal linking two blocks
would identify their alternating groups by a bijection of points
($\operatorname{Aut}(A_b)=S_b$ for $b\ge7$). Corresponding points have
equal stabilizers in $J'$. This relation is $G$-invariant and selects
at most one point per other block, since point stabilizers within a
block are distinct. The resulting orbit has size at most $n(\ell-1)$,
again contradicting \eqref{rad:lower}. Thus $J'=A_b^\ell$. Stirling's
formula between $(b!/2)^\ell$ and $n!$ proves the asymptotic.
\end{proof}

For independent representatives, if $A_b\nleq P$ and $b$ tends to
infinity, the same argument with $\ell b^{O(\sqrt k)}$ gives
$H\gg_\varepsilon n^{1-\varepsilon}$ even in the imprimitive case.
For bounded $b$ the pair estimate gives
$H\gg_b\sqrt n/(\log(2n))^{C_2/2}$.
If the absolute normal closure groups in a family have no composition
factor $A_j$ above a fixed index, their Mahler measures are locally finite
and there is a uniform relative gap over $\mathbb Q^{\rm ab}$. Indeed
restriction over the abelian base gives a normal subgroup of the
absolute group, and the line action is a quotient. Unbounded $n$ at
bounded $H$ would force the excluded factors through $J'$. For bounded
$n$ use \eqref{rad:lower} with $k=1$, and in the absolute case use
descent and Northcott.

\paragraph{Sharpness of the half exponent.}
Let $u_1,\ldots,u_r$ be the roots of $X^r-X-1$, $r\ge5$, with group
$S_r$ by Nart--Vila \cite{rad:nv}. Their only rational relations modulo
torsion are constant vectors: the norm supplies these, while subtracting
a transposition from a nonconstant relation would give all coordinate
differences by conjugation, forcing every root to be torsion despite the
real root above one. Thus $x=u_1/u_2$ has $r(r-1)$ distinct conjugates
even modulo torsion, with $n=\binom r2$ lines. The pair action is primitive:
either intersecting or disjoint distinct pairs in a block force the entire
connected graph of that relation into the block (intersecting pairs
have a common disjoint neighbour). Yet $r!<n!/2$ and
$m(x)\le2(r-1)\log\sqrt3=O(\sqrt n)$ by the height triangle inequality
and the coefficient $L^2$ bound for Mahler measure.

\section{Simultaneous division of Salem conjugates}
Now let $x>1$ be Salem of degree $d=2n\ge4$, $K=\mathbb Q(x)$,
$N$ its normal closure and $E=N\mathbb Q^{\rm ab}$. In this section $G$
always acts on the $n$ \emph{absolute} inverse pairs. Choose representatives
$x_1=x,x_2,\ldots,x_n$ and put
\[
 D_k(x)=[E(x_i^{1/k}:1\le i\le n):E],\qquad
 s=\max\{a\ge1:x^{1/a}>0\text{ belongs to }K,\ a\in\mathbb Z\}.
\]
The degree is independent of the choices since $E$ contains all roots
of unity. Northcott gives the maximum. Write $u=x^{1/s}>0$ and
$u_i$ for its image under $x\mapsto x_i$. Then $\mathbb Q(u)=K$ and
$u$ is a unit by integrality of $u$ and $u^{-1}$. The moduli of its
conjugates are the $s$th roots of those for $x$. A unit-circle conjugate
has its inverse among the conjugates, so irreducibility implies reciprocity.
Thus $u$ is Salem with the same pair action. Define
\[
 r=\dim_{\mathbb F_2}\langle [u_1],\ldots,[u_n]\rangle
 \quad\text{in }E^\times/(E^\times)^2,\qquad
 f(d)=\left(\frac{\log\log d}{\log d}\right)^3 .
\]

\begin{theorem}\label{rad:degree}
For every $k\ge1$, with $q=k/\gcd(k,s)$, one has
\[
 \boxed{D_k(x)=q^n\gcd(2,q)^{\,r-n}},\qquad r\le n-1 .
\]
If $n\ge5$ and $A_n\le G$, the alternatives are:
\begin{itemize}
\item $r=0$, $u$ is square-rootable over $\mathbb Q$ and
 $\log x\ge s(9/2-o(1))f(d)$;
\item $r=n-1$, $u$ is not square-rootable over $\mathbb Q$,
 $D_k(x)=q^n/\gcd(2,q)$ and $\log x\ge s(9/4-o(1))f(d)$.
\end{itemize}
All asymptotic errors are uniform as $d\to\infty$.
\end{theorem}

\subsection{Isolating one coordinate}
\begin{lemma}\label{rad:axis}
Take $z_i^q=u_i$, $z_1>0$, and identify
$\operatorname{Gal}(E(z_1,\ldots,z_n)/E)$ with a subgroup $H_q$ of
$(\mathbb Z/q\mathbb Z)^n$ via $z_i\mapsto\zeta_q^{a_i}z_i$ for a
primitive $\zeta_q$. Then $2(\mathbb Z/q\mathbb Z)^n\subseteq H_q$.
\end{lemma}
\begin{proof}
The binomial $X^q-u$ is irreducible over $K$. Otherwise $z_1$ has
degree $h<q$ there and the absolute value of the constant term of
its minimal polynomial is $u^{h/q}\in K$, since $K\subset\mathbb R$.
B\'ezout gives $u^{\gcd(h,q)/q}\in K$, contradicting maximality of $s$.
Choose an absolute Galois element $g$ fixing $K$ and sending $z_1$ to
$\zeta_q z_1$, and let $c$ be complex conjugation. For $j>1$ both
$z_j$ and $g(z_j)$ have modulus one, since $g$ fixes the two real
conjugates of $u$. Thus $cg$ and $gc$ agree there, whereas at $z_1$
they give $\zeta_q^{-1}z_1$ and $\zeta_q z_1$ respectively. The commutator
$(gc)^{-1}cg$ fixes $\mathbb Q^{\rm ab}$ and all $u_j$, hence $E$.
It acts only at coordinate one, with exponent twice a unit modulo $q$.
Taking powers gives $2e_1$. The radical field is normal over $\mathbb Q$,
since every conjugate is a root-of-unity multiple of some $z_i^{\pm1}$.
Conjugation transports this coordinate to any other, up to a unit.
\end{proof}

\begin{proof}[Proof of the degree formula]
The numerator $s/\gcd(k,s)$ is coprime to $q$, so B\'ezout identifies
the field defining $D_k(x)$ with $E(z_1,\ldots,z_n)$. For odd $q$
the lemma gives the full group. For even $q$ reduction modulo two acts
on $z_i^{q/2}$, and its orthogonal complement consists of the subsets
whose product of $u_i$ is a square in $E$: precisely their products
of square roots are fixed. Thus the image has order $2^r$, with full
even-coordinate kernel by Lemma~\ref{rad:axis}. This gives the formula.
If $P$ is the minimal polynomial of $u$ and $\beta_i=u_i+u_i^{-1}$, then
\[
 u_i=(1+u_i)^2/(\beta_i+2),\qquad
 \prod_i(\beta_i+2)=P(-1)\in\mathbb Q^\times\subseteq (E^\times)^2.
\]
This is the universal relation giving $r\le n-1$.
\end{proof}

\subsection{When the leading constant doubles}
Following \cite{rad:ert,rad:blmt}, a Salem number $u$ is
\emph{square-rootable over $\mathbb Q$} if
\[
 P(Z^2)=Q(Z)Q(-Z)
\]
with $Q$ monic palindromic of degree $d$, even coefficients in $\mathbb Q$
and odd coefficients in $\sqrt b\,\mathbb Q$ for a positive squarefree
integer $b$, allowing $b=1$. This condition concerns a coherent choice
of half the roots, not merely an individual square root in $E$.

\begin{theorem}\label{rad:double}
For every square-rootable Salem number $u$ of degree $d$,
$\log u\ge(9/2-o(1))f(d)$. No pair-group hypothesis is needed.
\end{theorem}
\begin{proof}
Here $u$ need not be primitive. Let $v=\sqrt u>0$, changing $Q$ to
$Q(-Z)$ if necessary so $Q(v)=0$.
Write $Q(Z)=A(Z^2)+\sqrt b\,Z B(Z^2)$ with $A,B\in\mathbb Q[Z]$.
Since $P(Z^2)$ is separable, $Q$ and $Q(-Z)$ cannot both vanish at $v$,
so $B(u)\ne0$. Hence $\sqrt b=-A(u)/(vB(u))\in\mathbb Q(v)$.
Thus $F=\mathbb Q(\sqrt b)$ is an abelian subfield of $\mathbb Q(v)$
and $R=[\mathbb Q(v):F]\le d$ by $Q(v)=0$; equality is not needed.
The absolute degree $d'$ of $v$ is $d$ or $2d$. We may assume $\log u\le1$,
so $d'h(v)\le1=o((\log d')^2/\log\log d')$. The ambient-degree estimate
of Chapter~\ref{ch:IX} for $v$ and $F$ therefore gives
\[
 \tfrac12\log u=d h(v)\ge R h(v)
 \ge (9/4-o(1))f(d')=(9/4-o(1))f(d).
\]
Here $d h(u)=\log u$ by the Salem property.
\end{proof}

\paragraph{Direct determinant check.}
For completeness the same calculation works with the roots of $Q$
even without irreducibility over $F$. They are units, one above each
root of $P$, so $Q\in\mathcal O_F[Z]$ and its logarithmic measure at
each embedding is $m'=(\log u)/2$. For odd $p\mid b$ ramification
and conjugation kill the odd coefficients in the residue field.
Thus $P$ reduces to a square, and $\deg\gcd(P,P')\ge d/2$ modulo $p$.
The Sylvester matrix has at least this corank (multiply the coprime
cofactor relation by successive monomials), so Smith reduction gives
$p^{d/2}\mid\operatorname{disc}P$. Hadamard on the Vandermonde gives
$|\operatorname{disc}P|\le d^d u^{2(d-1)}$; thus $\log b\le2\log d+O(1)$
when $\log u\le1$.

For odd $p\nmid b$ raise the roots to the $p$th power and twist the
resulting polynomial by inverse Frobenius of $F$, obtaining $Q_p$.
Symmetric functions give $Q_p\equiv Q$ at every prime above $p$, hence
modulo $p$ by unramifiedness. Thus $p^d\mid\operatorname{Res}(Q,Q_p)$
in $\mathcal O_F$, by evaluating $Q_p-Q$ on the roots of $Q$.
Each layer is simple by squaring and the absence of torsion quotients
for Salem conjugates; different layers are disjoint by height. At every
embedding $Q_p$ has logarithmic measure $pm'$, since the twist only
changes signs. For multiplicities $a_j$ at $Q_1=Q$ and these $Q_p$, put
$S=\sum a_j$, $B=\sum j a_j$, $V=\sum a_j^2$. Then
\[
 2a_1\sum_p a_p\log p\le V\log(dS)+2m'SB.
\]
Indeed the lists have size $d$ and point heights $jm'/d$; the resultant
divisibility at every place above $p$ supplies normalized contact at least
$\log p$. This is the determinant inequality of Chapter~\ref{ch:IX} with list bound
$d$: in the squared confluent Vandermonde each pairwise resultant occurs
to exponent $2a_i a_j$, and each discriminant to exponent $a_j^2$.
Average logarithms over embeddings, bound the divided derivative row of
order $l$ at $z$ by $(dS)^{l+1/2}\max(1,|z|)^{dS-1}$ in Euclidean norm,
and divide by $d$.

For $D=\log d$, $X=(4/3)D^2/\log D$, the excluded primes have log
weight $O(D)=o(X)$ and number $O(D)=o(X/\log X)$. Thus the triangular
weighting of Chapter~\ref{ch:IX} applies with density and contact coefficient both
one. Explicitly, for $T=D/\log D$ use $a_1=2T/3$, $a_p=(1-p/X)_+$,
scaling by $\lceil D^3\rceil$ and rounding down. The original logarithm
is $D+O(\log D)$; after removing the scale, errors per weight are
$O(D^{-3})$. By the prime number theorem and partial summation,
$S\sim T^2/3$, $B\sim4DT^3/27$, $V\sim2T^2/3$ and
$\sum a_p\log p\sim2DT/3$. Substitution gives
$m'\ge(9/4-o(1))f(d)$. Using $P$ over $\mathbb Q$ instead
gives the ordinary bound $\log u\ge(9/4-o(1))f(d)$ for every Salem number.

\subsection{From square classes to coherent signs}
Choose $y_i^2=u_i$ and set $w_i=y_i+y_i^{-1}$. All $w_i$ are totally
real and nonzero since $w_i^2=\beta_i+2$ and all traces exceed $-2$.
Square-rootability is equivalent to being able to choose their signs
so every absolute Galois element acts by $w_i\mapsto\epsilon w_{\sigma i}$
with a common sign. Indeed $Q(Z)=\prod_i(Z^2-w_i Z+1)$ then goes to
$Q(Z)$ or $Q(-Z)$ and $Q(Z)Q(-Z)=P(Z^2)$. The even coefficients are
rational and the nonzero odd ones have rational ratios and positive
rational squares. Conversely, choose the roots $y_i$ of the defining
factor $Q$; palindromicity includes their inverses and the coefficient
condition gives common signs. In this case $r=0$: fixing $E$ fixes
$Q$ and each $u_i$, hence its unique square root in $Q$.

\begin{proof}[Completion of Theorem~\ref{rad:degree}]
Suppose $A_n\le G$, $n\ge5$, and $r<n-1$. Besides the full relation
there is a nonempty proper subset giving a square product. The relation
space is $G$-stable since inversion preserves square classes. Subtract
its transform by a three-cycle meeting both sides of the subset: exactly
two memberships change. Transitivity on pairs yields $u_i u_j\in(E^\times)^2$
for all $i,j$, hence $w_iw_j\in E$.

Let $\Gamma=\operatorname{Gal}(\overline{\mathbb Q}/\mathbb Q^{\rm ab})$.
It induces $G'=A_n$ on the indices, by the maximal abelian subfield of
the trace splitting field. An element of $\Gamma$ fixing the indices
inverts an even number of pairs since flip parity is an abelian character.
Conjugates of complex conjugation fix one pair pointwise and invert
all others, while fixing every $w_i$ by total reality. Products of two
such conjugates belong to $\Gamma$ and invert any prescribed two pairs.
After removing the inversions the element fixes $E$, hence every
$w_iw_j$. Thus the kernel on indices acts on the $w_i$ by a common sign.

Write the signs of a lift of $\sigma\in A_n$ additively as $a_i$, so
$w_i\mapsto(-1)^{a_i}w_{\sigma i}$. The relative sign $a_i+a_j$ depends
only on $\sigma$. On the pointwise stabilizer of $i,j$ it is a homomorphism
to $\mathbb F_2$, zero since $A_{n-2}$ is generated by three-cycles.
Define $e_{ij}$ as the relative sign at $1,2$ of a lift taking $(1,2)$
to $(i,j)$; this is well defined by the stabilizer argument. A lift of
$(12)(34)$ squares to a common sign, positive at a fixed fifth index,
so its relative sign at $1,2$ vanishes and $e_{ij}=e_{ji}$. Composition gives
\[
 a_i+a_j=e_{\sigma i,\sigma j}+e_{ij}.
\]
Thus $e_{ij}+e_{jk}+e_{ki}$ is constant on distinct triples by transitivity.
Adding this constant to every $e_{ij}$ kills the triple sums, yielding
$e_{ij}=t_i+t_j$ with $t_1=0$, $t_i=e_{1i}$ for $i\ne1$. Replacing
$w_i$ by $(-1)^{t_i}w_i$ makes the signs common on $\Gamma$.
By normality, conjugating this action by any absolute Galois element
with signs $a_i$ makes $a_i+a_{\sigma i}$ constant in $i$ for every
$\sigma\in A_n$. Three-cycles with fixed points force all $a_i$ equal.
The criterion gives square-rootability and $r=0$. The height assertions
now follow from $\log x=s\log u$ and the two determinant bounds.
\end{proof}

\begin{corollary}\label{rad:test}
If $n\ge5$, $A_n\le G$ and $D_k(x)<k^n/\gcd(2,k)$ for even one
$k\ge2$, then $\log x\ge(9/2-o(1))f(d)$, uniformly even for varying $k$.
It suffices to detect failure at a prime index. Thus below
$(9/2-\varepsilon)f(d)$, for fixed $\varepsilon>0$ and large $d$,
all these degrees are maximal simultaneously under the group hypothesis.
\end{corollary}
\begin{proof}
Failure implies $s\ge2$ or $r=0$. In the former case use a prime
dividing $s$ and the ordinary bound for $u$; otherwise use $k=2$
and Theorem~\ref{rad:double} via the sign criterion just proved.
\end{proof}

Without a group hypothesis the formula gives, uniformly in $k$,
\[
 \log x\ge(9/8-o(1))f(d)\, kD_k(x)^{-1/n},
\]
since $kD_k^{-1/n}\le2s$. For odd $q$ the coefficient doubles since
the ratio is at most $s$. It also doubles for all $k$ under the group
hypothesis: use the stronger height bound for $r=0$ and absorb $2^{1/n}$
for $r=n-1$. An unbounded saving in this ratio requires unbounded $s$.

\subsection{Mixed indices and branch averages}
\begin{corollary}\label{rad:mixed}
Suppose $s=1$, $r=n-1$. For $I\subseteq\{1,\ldots,n\}$ and
integers $k_i\ge1$ one has
\[
 [E(x_i^{1/k_i}:i\in I):E]=\prod_{i\in I} k_i
\]
except when $I$ is the full set and all $k_i$ are even, in which case
the degree is half this product.
\end{corollary}
\begin{proof}
At a common multiple $k$ the image is full for odd $k$, and for even
$k$ consists precisely of vectors of even sum: the full square relation
forces parity and the degree proves equality. Reduce modulo the $k_i$.
Any omitted coordinate or any odd modulus allows free adjustment of parity.
\end{proof}

With compatible choices of radicals and roots of unity, the inverse-limit
image in $\widehat{\mathbb Z}^{\,n}$ is exactly the subgroup of even sum:
every finite set of conditions is realized at a common multiple, so use
compactness. For $s=1$, $r=0$ the same argument gives
$2\widehat{\mathbb Z}^{\,n}$. In the former case every function of a
proper subset of radicals, with coefficients fixed over $E$, has the
same average under Galois substitutions as under independent uniform
branch choices, by equal fibres of restriction. This remains true for
sums of such functions, but not for the product of all square roots:
it is fixed and nonzero, whereas its independent average is zero.

\subsection{Lehmer's number at every index}
Specialize to $x=\lambda$, the real root greater than one of
\[
 P_0=X^{10}+X^9-X^7-X^6-X^5-X^4-X^3+X+1=X^5 T(X+X^{-1}),
 \qquad T(Y)=Y^5+Y^4-5Y^3-5Y^2+4Y+3 .
\]
Modulo two $T$ has no linear factor and is not divisible by $Y^2+Y+1$,
hence is irreducible. Its signs at $-2,-3/2,-1,0,2,3$ alternate,
giving four interior traces in $(-2,2)$ and one above two. The quadratic
lift is irreducible because its discriminant is negative at an interior
real embedding. Thus $\lambda$ is Salem. Modulo five the factorization is
$(Y^2-2Y-1)(Y^3-2Y^2+2Y+2)$ with distinct irreducible factors.
Cubing Frobenius gives a transposition. Its conjugates generate $S_5$:
their edge graph is connected by primitivity in prime degree.

Since $P_0(-1)=1$, square-rootability would give
$i^{-5}Q(i)\in\sqrt b\,\mathbb Q$ by palindromicity, with square
$Q(i)Q(-i)=1$, forcing $b=1$. Thus $\sqrt\lambda$ would have degree
at most ten and belong to $\mathbb Q(\lambda)$. For any such square
root the positive choice is Salem by the earlier reciprocity argument.
Hence $\sqrt\lambda+1/\sqrt\lambda$ is fixed by reciprocal involution,
so $Y+2$ is a square in the trace field for $Y=\lambda+\lambda^{-1}$.
But $T$ has a simple zero at zero modulo three. Hensel lifting gives
an embedding into $\mathbb Q_3$ with $Y+2\equiv2\bmod3$, impossible.
This excludes both square-rootability and an ordinary square in the field.
If $v=\lambda^{1/s}\in\mathbb Q(\lambda)$ for $s\ge3$, its degree-ten
Salem polynomial satisfies $1\le |P_v(1)|\le4^4(v+v^{-1}-2)$ by the
four unit-circle pairs. Yet $\lambda<59/50$ by substitution and
$(53/50)^3>59/50$, giving $4^4(v+v^{-1}-2)<1$. Therefore $s=1$,
$r=4$ and
\[
 D_k(\lambda)=k^5/\gcd(2,k)\quad(k\ge1),\qquad
 (D_2,D_3,D_4,D_6)=(16,243,512,3888).
\]

\begin{proposition}
The splitting field $S_k$ of $P_0(X^k)$ over $\mathbb Q$ has degree
\[
 [S_k:\mathbb Q]=
 \frac{3840\,\varphi(k)\,k^5}
 {\gcd(2,k)\,[\mathbb Q(i,\sqrt{36497})\cap\mathbb Q(\zeta_k):\mathbb Q]}.
\]
\end{proposition}
\begin{proof}
The kernel on pairs contains all even flips by products of conjugates
of complex conjugation. For the trace roots $t_j$ the product of
square roots of $t_j^2-4$ has square $P_0(1)P_0(-1)=-1$. If only
even flips occurred this imaginary element would lie in the totally
real trace splitting field. Thus $N$ has full signed group of order
$2^5 5!=3840$. Its abelianization has order four since all single flips
are conjugate and flip parity and permutation sign are independent.
As $\operatorname{disc}T=\operatorname{Res}(T,T')=36497$, the maximal
abelian subfield is $\mathbb Q(i,\sqrt{36497})$. Powers and ratios
put $N(\zeta_k)$ in $S_k$. The remaining degree is at least $D_k$
by base extension, and at most $D_k$ since $\prod x_j$ is already
a square in $N$ by $\prod(t_j+2)=P_0(-1)=1$. This proves the formula;
the first three degrees are $3840,61440,1866240$.
\end{proof}

This example realizes the maximal division degrees. It does not show
that $9/4$ is optimal for Salem numbers. Neither a universal doubling
nor an unrestricted Salem gap follows: a large alternating action alone
does not force the extra square relation.